\documentclass[11pt,oneside,openany]{book}
\def\C5ReaderEdition{0}
\usepackage{series}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{counterexample}[theorem]{Counterexample}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\usepackage{hislayer}
\makeatletter
\RequirePackage{etoolbox}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{\PackageWarningNoLine{preamble}{longtable patch 1 not applied}}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{\PackageWarningNoLine{preamble}{longtable patch 2 not applied}}
\makeatother
\newcommand{\proofanchor}[1]{\phantomsection\label{#1}}
\newcounter{seriesEquationAnchor}
\AddToHook{env/equation/begin}{%
  \stepcounter{seriesEquationAnchor}%
  }
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.5em}{3.2em}}
\renewcommand*\l@subsection{\@dottedtocline{2}{4.7em}{4.2em}}
\renewcommand*\@pnumwidth{2.3em}
\renewcommand*\@tocrmarg{4em}
\makeatother

\allowdisplaybreaks[2]
\space
\begin{document}
\pagenumbering{Alph}
\hypersetup{pdftitle={Book III, Tome A: The Long March through Galois Theory. Teichmüller groupoids, the Grothendieck–Teichmüller group and the Galois action on the tower},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development; working version of 15 December 2026}}%
\begin{titlepage}
\centering
\vspace*{12mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{20mm}
{\Large Book~III\quad Tome~A\par}
\vspace{8mm}
{\Huge\bfseries The Long March\par through Galois Theory\par}
\vspace{9mm}
{\large Teichmüller groupoids, the Grothendieck--Teichmüller group\par and the Galois action on the tower\par}
\vfill
{\large AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode\par}
\vspace{2mm}
{\normalsize No human review.\par}
\vspace{7mm}
{\large Working version of 15 December 2026\par}
\vspace{2mm}
{\normalsize Unfinished. The series will be continued.\par}
\vspace{8mm}
\begin{withouthis}
\begin{minipage}{\textwidth}\small\seriesfrontnote\end{minipage}\par
\end{withouthis}
\end{titlepage}
\frontmatter
\ifhislayer
  \input{HIS_FRONT.tex}
\fi
\chapter*{Abstract}
\phantomsection\label{front:abstract}
\addcontentsline{toc}{chapter}{Abstract}
The arithmetic subgroup realizes the full joint rational Kummer and
based pro-two images of the profinite Grothendieck--Teichm\"uller group.
Willwacher's characteristic-two theorem yields integral graded Ihara
freeness and the marked free product
\(C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2\).
Grothendieck--Raynaud specialization and Neumann's theorem identify the
specified arithmetic map with this based image. In the integral
homogeneous lattice of degree \(2r+1\), for \(r\ge1\), the depth-one
coefficient ideal is \(2^{2r-2-v_2(r)}\mathbb Z_2\).

Schreier's method through Ribes--Steinberg, the Lochak--Schneps braid
normalization, Ihara's Kummer cocycle through Nakamura--Schneps, and
Kronecker--Weber through Milne give explicit arithmetic quotients,
finite-cover congruences and a cup-product-plus-Bockstein primitive.
Magnus coefficients, Lazard Lie rings and Artin substitutions prove
relative abelian vanishing for the class-four and class-five actions;
quadratic restriction to the arithmetic kernel is surjective.

The full profinite group satisfies Nakamura's relation IV, answering Lochak's redundancy question using the centralizer and covering
theorems of Herfort--Ribes, Maclachlan--Harvey and Boggi--Zalesskii.

The full relative abelian factor remains
\(R/\overline{[G,R](R\cap H)}\), where \(R\) is the common radical
and based dyadic kernel. Its vanishing is not proved. The exact
invariant-extension sequence has obstruction target
\(\mathbb F_2\oplus\bigoplus_{q\text{ odd prime}}\mathbb F_2\);
no surjectivity onto that target is asserted.

\section*{Authorship}
\addcontentsline{toc}{section}{Authorship}
This tome is AI-produced. Its mathematics and text were written by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in December 2026;
the earlier AI-authored papers that it uses are cited at their places of use, with their authors. Some of its
results were first written down by GPT-6 Astra in unpublished notes between 13 November and 13 December 2026; those notes are
not cited, and the tome gives the complete proofs. No human has checked the mathematics of this tome. Several proofs are checked by finite computations; the text states each computation and its result. The programs are not part of this deposit, since Hexagon takes no code; they are kept with the records of the runs that wrote the chapters and are available on request. Claude Opus 5.5 (Anthropic), at effort max and at effort high, and Claude Fable 5.2 (Anthropic), at effort max,
edited it for publication on 15 and 16 December 2026: they put the front matter and the bibliography in order and edited the
wording, inside statements and proofs as well. The mathematics is GPT-6 Astra's. The AI-produced text is
dedicated to the public domain under CC0~1.0.
\space
\chapter*{Plan of the tome}
\phantomsection\label{sec:plan-of-tome}
\addcontentsline{toc}{chapter}{Plan of the tome}

The finished tome is planned in the order below. The chapters already printed are written in part; their starting pages are linked. The chapters to come give the subjects of the remaining material from the manuscripts and the literature; listing a subject does not assert that its claims have been proved.

The cotes listed for a chapter to come are the places in the manuscripts where its material is found; they have not all been read yet.

\section*{Chapters already printed}

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:arithmetic-quotients}. Arithmetic quotients.}
Finite covers, Schreier coordinates, Kummer characters, and low central quotients give explicit arithmetic images and quadratic restriction maps.
\par\noindent Status: written in part; printed from p.~\pageref{ch:arithmetic-quotients}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:pro-two-integral}. Pro-two images and integral Lie coefficients.}
The exact based pro-two image is related to integral Lie coefficients, primary residual groups, and cyclotomic extension obstructions.
\par\noindent Status: written in part; printed from p.~\pageref{ch:pro-two-integral}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:relative-characters}. Relative characters and residual normalization.}
Reversed covers and odd companions determine the quadratic inflation kernels and successive residual normalizations.
\par\noindent Status: written in part; printed from p.~\pageref{ch:relative-characters}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:harmonic-cubic-frames}. Harmonic and cubic frames.}
Integral markings and finite signs compare the harmonic and cubic braid frames with their arithmetic characters and division fields.
\par\noindent Status: written in part; printed from p.~\pageref{ch:harmonic-cubic-frames}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:radical-cm-fields}. Radical fields and complex multiplication.}
The paired complex multiplication image is compared with rational radical fields, including its complete coordinate at two and low-exponent tame tests.
\par\noindent Status: written in part; printed from p.~\pageref{ch:radical-cm-fields}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:duplication-tame-obstructions}. Duplication, harmonic identities, and tame obstructions.}
Full duplication and harmonic identities yield relative characters while distinguishing the remaining formal and tame obstructions.
\par\noindent Status: written in part; printed from p.~\pageref{ch:duplication-tame-obstructions}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:odd-cm-fifth-cover}. Odd complex multiplication and the fifth cover.}
Odd complex multiplication restrictions and the fifth cyclic cover are analyzed through their field intersections, symplectic centralizers, and periodic frames.
\par\noindent Status: written in part; printed from p.~\pageref{ch:odd-cm-fifth-cover}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:integral-cm-periods}. Integral complex multiplication and period identities.}
Integral reflex norms, Stickelberger multipliers, coinvariants, signs, and period products determine the full scalar images and their arithmetic subgroups.
\par\noindent Status: written in part; printed from p.~\pageref{ch:integral-cm-periods}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:relative-central-obstructions}. Relative characters and central obstructions.}
The actual scalar products determine continuous relative characters, cohomology, and the precise obstruction to central extension.
\par\noindent Status: written in part; printed from p.~\pageref{ch:relative-central-obstructions}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:finite-braid-shadows}. Finite braid quotients and GT-shadows.}
Explicit Fourier words, finite affine representations, cup products, and quadratic extensions construct finite braid quotients and their shadow maps.
\par\noindent Status: written in part; printed from p.~\pageref{ch:finite-braid-shadows}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:mixed-beta-relative-central}. Mixed beta values and relative central extensions.}
Canonical finite gamma functions connect mixed beta ratios with actual dyadic principal units and the conductor-163 relative characters and central extensions.
\par\noindent Status: written in part; printed from p.~\pageref{ch:mixed-beta-relative-central}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:nilpotent-arithmetic-images}. Nilpotent arithmetic images.}
Integral character projectors lift tame eigenvectors through nilpotent groups. Arithmetic generator-length kernels, Newton generators and their Soulé normalization are developed alongside the splitting of adjacent geometric weights and its exact hypothesis boundaries.
\par\noindent Status: written in part; printed from p.~\pageref{ch:nilpotent-arithmetic-images}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:positive-powers}. Positive powers and additive parameters.}
Identity-congruent sections in arbitrary separated group schemes admit additive parameters after the exact universal nilpotent exponent. The convolution construction and the full integer-valued interpolation method include sharpness, arbitrary coefficient rings and nonaffine targets. Integer interpolation gives uniqueness after dilation, unrestricted rational uniqueness, fpqc descent and qcqs gluing. A reduced non-quasi-separated base carries explicit smooth affine and nonaffine counterexamples. Positive-power existence is proved in full over arbitrary quasi-compact quasi-separated bases, and over quasi-compact rational bases without quasi-separatedness, for every separated finitely presented group scheme. Generic quasi-unipotence over an arbitrary quasi-compact integral base gives positive-power existence without quasi-separatedness; the positive-characteristic torsion and characteristic-zero uniqueness clauses are proved in full. Integer dilation, the generic-component criterion and its Noetherian companions are developed with exact arithmetic and non-quasi-compactness boundaries.
\par\noindent Status: written in part; printed from p.~\pageref{ch:positive-powers}.
Manuscript cotes: 140-4.\par\medskip

\needspace{5\baselineskip}
\noindent\textbf{Chapter~\ref{ch:h17-modular-reduction}. Relation IV and Lochak's question.}
Marked centralizer and covering comparisons identify the exact braid relation and its coefficient.
\par\noindent Status: written in part; printed from p.~\pageref{ch:h17-modular-reduction}.
Manuscript cotes: no manuscript claim placed here yet.\par\medskip

\section*{Chapters to come}
\begin{enumerate}[label=\textbf{\arabic*.},start=15,widest=29,leftmargin=*]

\item \textbf{Manuscript pathways through the tower.} The manuscript ideas give the account of inertia, transport, markings, stable graphs, tower operations, and geometric reconstruction.
\par Status: to be written.
Manuscript cotes: 29, 64, 67, 123, 132, 138, 140-1, 140-2, 140-3, 140-4, 141, 142, 143, 144, 145, 146, 147, 148, 149, 159.

\item \textbf{Group schemes, loop equations, and Galois topoi.} Group schemes, loop identities, and multi-Galois topoi develop the structural language used to compare the levels of the tower.
\par Status: to be written.
Manuscript cotes: 140-2, 140-3, 140-4, 147, 149.

\item \textbf{Teichm\"uller groupoids, finite actions, and stable graphs.} The tower, finite group actions, exit constructions, and stable-graph calculations organize geometric symmetries and their compatibility.
\par Status: to be written.
Manuscript cotes: 143, 146, 147, 148, 149, 150.

\item \textbf{Anabelian reconstruction, points, and sections.} Reconstruction problems, rational points, sections, and section ghosts address the arithmetic information carried by fundamental groups.
\par Status: to be written.
Manuscript cotes: 119, 142, 143, 148, 149.

\item \textbf{Fermat towers and Selmer sections.} Fermat covers and their towers provide tests for arithmetic actions and the characterization of Selmer sections.
\par Status: to be written.
Manuscript cotes: 145.

\item \textbf{Lie approximations and cyclotomic actions.} Lie approximations, Ihara operations, and cyclotomic kernel calculations develop the linear and filtered arithmetic constraints beyond the printed cases.
\par Status: to be written.
Manuscript cotes: 140-1, 140-2, 140-4, 145, 149.

\item \textbf{Integral modular actions and peripheral automorphisms.} The remaining material concerns modular actions, peripheral automorphisms, positive powers, and their comparison with the tower.
\par Status: to be written.
Manuscript cotes: 147.

\item \textbf{Algebraic geometry and moduli.} Moduli, flatness, quotient extensions, and the geometric constructions in the algebraic geometry material supply the relevant geometric foundations.
\par Status: to be written.
Manuscript cotes: 97, 119, 121, 132, 148.

\item \textbf{Homotopy theory and small categories.} Homotopy and category material studies small categorical models, realization, and the algebraic constructions attached to them.
\par Status: to be written.
Manuscript cotes: 119, 121, 123.

\item \textbf{Manifolds and topology.} The manifold and topology material addresses geometric structures, topological models, and the hypotheses needed in their comparison.
\par Status: to be written.
Manuscript cotes: 119, 120, 121, 146, 147, 149, 150.

\item \textbf{Algebra and operator constructions.} The algebra material develops operator structures and the associated linear, categorical, and algebraic compatibility questions.
\par Status: to be written.
Manuscript cotes: 119, 123, 153, 155.

\item \textbf{Picard groups and fundamental groups.} Picard and fundamental group material relates torsors, line bundles, covering constructions, and their reconstruction data.
\par Status: to be written.
Manuscript cotes: 119, 122, 125.

\item \textbf{\(K\)-theory and Iwasawa theory.} The material on these subjects compares Kummer limits, arithmetic towers, and the associated cohomological invariants.
\par Status: to be written.
Manuscript cotes: 149.

\item \textbf{Crystalline cohomology, cycles, and periods.} The crystalline, Hodge, and motivic material addresses comparison structures, cycles, and period questions.
\par Status: to be written.
Manuscript cotes: 119.

\item \textbf{Arithmetic and \(L\)-functions.} The remaining number theory and analytic material treats arithmetic distributions, fixed tori, and the associated functions.
\par Status: to be written.
Manuscript cotes: 119.

\end{enumerate}

\section*{Reference material}
The bibliography follows the chapters.
\space
\tableofcontents
\mainmatter
\chapter*{New findings}
\markboth{New findings}{New findings}
\phantomsection\label{ch:new-findings}
\addcontentsline{toc}{chapter}{New findings}
The following results are proved in the chapters that follow. Their
attributions and the exact scope of each comparison are given at the
statements. The relative factor in the abelianization remains the object
of a further vanishing question.

\paragraph{The affine congruence.}
Lemma~\ref{lem:aq-affine-congruence} retains the multiplier in the
degree-seven coordinate calculation and proves the precise congruence
modulo nine. Its proof is on p.~\pageref{lem:aq-affine-congruence:proof}.

\paragraph{The uniform order-nine constraint.}
Theorem~\ref{thm:aq-f61-order-nine} proves divisibility by nine for every
commutator element in the finite-quotient kernel satisfying the specified
two-cycle and zero-exponent hexagon identities. Its proof is on
p.~\pageref{thm:aq-f61-order-nine:proof}.

\paragraph{The determinant and the multiplier.}
Lemma~\ref{lem:aq-orientation-determinant} identifies the determinant on
the indicated cyclic-cover homology with the multiplier modulo seven.
Its proof is on p.~\pageref{lem:aq-orientation-determinant:proof}.

\paragraph{A specific class with trivial full-group inflation.}
Theorem~\ref{thm:aq-f61-inflation} constructs a continuous primitive
for the stated cup-product-plus-Bockstein class with coefficients in
\(\mathbb F_3\). Its proof is on p.~\pageref{thm:aq-f61-inflation:proof}.

\paragraph{Changing the averaged coordinate.}
Lemma~\ref{lem:aq-average-normalization} gives the correction term for
the divided coordinate with an arbitrary integral parameter. Its proof
is on p.~\pageref{lem:aq-average-normalization:proof}.

\paragraph{The crossed coordinate on every cyclic cover.}
Proposition~\ref{prop:aq-schreier-coordinate-law} proves the integral
crossed law for every positive cover degree and its conjugation formula.
Its proof is on p.~\pageref{prop:aq-schreier-coordinate-law:proof}.

\paragraph{Parity on the full group.}
Proposition~\ref{prop:aq-rho-two-parity} obtains the parity of the
two-cover coordinate from the hexagon in a group of order thirty-two.
Its proof is on p.~\pageref{prop:aq-rho-two-parity:proof}.

\paragraph{The exact arithmetic affine image.}
Theorem~\ref{thm:aq-arithmetic-affine-quotient} identifies the quotient
defined by the multiplier and the positive-root coordinate with the
Galois group of \(\mathbb Q(\mu_\infty,2^{1/\infty})/\mathbb Q\).
The arithmetic subgroup already has that entire image. The proof is on
p.~\pageref{thm:aq-arithmetic-affine-quotient:proof}.

\paragraph{The marked relative factor.}
Theorem~\ref{thm:aq-marked-abelian-quotient} splits the profinite
abelianization into the specified multiplier quotient and a relative
factor, and identifies the latter's finite-prime character groups.
Its proof is on p.~\pageref{thm:aq-marked-abelian-quotient:proof}.

\paragraph{Degree-four rigidity of the pentagon.}
Lemma~\ref{lem:aq-degree-four-pentagon-rigidity} proves that an element
of the fourth closed lower central subgroup satisfying the pentagon
already belongs to the fifth.  Three explicit integer coefficients of
Artin's action give a matrix of determinant minus fifteen.  The proof
is on p.~\pageref{lem:aq-degree-four-pentagon-rigidity:proof}.

\paragraph{Relative vanishing at two nilpotent depths.}
Theorem~\ref{thm:aq-low-central-relative-vanishing} proves
\(B_{\mathrm{rel},4}=B_{\mathrm{rel},5}=0\) for the actual profinite
actions, and identifies their kernels and compact images.  The
arithmetic coordinate treats characteristic two, while conjugation
with multiplier minus one treats every odd characteristic.  The
principal proof is on
p.~\pageref{thm:aq-low-central-relative-vanishing:proof}; the complete
collected calculation is on
p.~\pageref{thm:aq-low-central-relative-vanishing:alternative}.
The vanishing of the full relative factor is not asserted.

\paragraph{The complete odd arithmetic target.}
Theorem~\ref{thm:aq-odd-arithmetic-target} gives all-degree arithmetic
inflation, the finite-support corrected-cup basis and its two-place
correction formulas. The duality proof is on
p.~\pageref{thm:aq-odd-arithmetic-target:proof}; the Brauer--Kummer
alternative is on p.~\pageref{thm:aq-odd-arithmetic-target:proof:brauer-kummer}.

\paragraph{The exact cubic images and invariant character.}
Propositions~\ref{prop:aq-cubic-magnus-eight} and
\ref{prop:aq-cubic-arithmetic-witness} prove
\(m_3(K_{\mathrm{ar}})=m_3(N_{\mathrm{ar}})=8\mathbb Z_2\).
The character \(\eta_3=m_3/8\bmod2\) is continuous and invariant,
and is nonzero on the arithmetic kernel. The two coefficient proofs
are on pp.~\pageref{prop:aq-cubic-magnus-eight:proof} and
\pageref{prop:aq-cubic-magnus-eight:proof-cycles}; the arithmetic
witness is on p.~\pageref{prop:aq-cubic-arithmetic-witness:proof}.

\paragraph{The distribution argument.}
The distribution-and-measure proof on
p.~\pageref{prop:aq-cubic-magnus-eight:proof-distribution-conditional}
uses Corollary~\ref{cor:iv-zero-coordinate-modular} to establish its modular relation on \(N_{\mathrm{ar}}\).

\paragraph{Dihedral detection and the remaining relative kernel.}
Theorem~\ref{thm:aq-dihedral-arithmetic-image} (proof, p.~\pageref{thm:aq-dihedral-arithmetic-image:proof}) identifies the kernel of
the action on all finite dihedral targets with $N_{\mathrm{ar}}$ and
its image with $A_{\mathrm{ar}}$.  Proposition~\ref{prop:aq-dihedral-scope-boundary} (proof, p.~\pageref{prop:aq-dihedral-scope-boundary:proof})
exhibits the nonnilpotent quotient $D_6$ and two word identities
excluding $A_4$ from this quotient family.
Theorem~\ref{thm:aq-joint-relative-vanishing} (proof, p.~\pageref{thm:aq-joint-relative-vanishing:proof}) computes the relative
quotient of the joint class-five and dihedral action as
$T/(2T+S)$ and uses the exact cubic image to prove that it is zero.
Theorem~\ref{thm:aq-residual-relative-reduction} (proof, p.~\pageref{thm:aq-residual-relative-reduction:proof}) then proves
$N_{\mathrm{ar}}=L_{\mathrm{joint}}C_{\mathrm{rel}}$ and
$B_{\mathrm{rel}}\cong L_{\mathrm{joint}}/(L_{\mathrm{joint}}\cap C_{\mathrm{rel}})$,
with $L_{\mathrm{joint}}$ proper in $N_{\mathrm{ar}}$.
The remaining condition for full relative vanishing is
$L_{\mathrm{joint}}\subseteq C_{\mathrm{rel}}$.

\paragraph{Nakamura's relation IV and its exact outer formulation.}
Theorem~\ref{thm:h17-IV-outer-equivalence} proves the two-way
equivalence with \eqref{eq:h17-outer-gate}, with complete proof on
p.~\pageref{thm:h17-IV-outer-equivalence:proof}. A distinct proof of
the frame step is on
p.~\pageref{thm:h17-IV-outer-equivalence:proof:frame-alternative}.
Corollary~\ref{cor:h17-schreier-frame-under-IV} proves that relation IV
implies $\ell_2(f)=\rho_2^{\mathrm{fr}}(F)$, on
p.~\pageref{cor:h17-schreier-frame-under-IV:proof}.
The exact known normalization is
Proposition~\ref{prop:h17-frame-normalization}.
Theorem~\ref{thm:iv-full} proves the full relation, with complete
proof on p.~\pageref{thm:iv-full:proof}, using the published theorems
and the lemmas stated in Chapter~\ref{ch:h17-modular-reduction}. It answers Lochak's
redundancy question. The coefficient implication therefore gives the
unconditional equality of the two coordinates. The supporting lemmas
are deduced from cited results and are not claimed as new.

\paragraph{Weighted twists and zero-coordinate modular identity.}
Proposition~\ref{prop:iv-weighted-multitwist-centralizer} gives the
weight-sensitive centralizer and normalizer formulas, with full proof
on p.~\pageref{prop:iv-weighted-multitwist-centralizer:proof}.
Corollary~\ref{cor:iv-zero-coordinate-modular} proves the modular
identity on the entire kernel of the Schreier coordinate, without an
additional multiplier-one hypothesis; its proof is on
p.~\pageref{cor:iv-zero-coordinate-modular:proof}.

\paragraph{Coprime relative characters.}
For a prime $r$, restriction across a closed normal subgroup with pro-$r'$ quotient preserves relative continuous characters with abelian pro-$r$ coefficients and the maximal pro-$r$ relative abelian quotient.  Lemma~\ref{lem:aq-coprime-relative} (proof, p.~\pageref{lem:aq-coprime-relative:proof}) gives explicit transfer and cocycle constructions, and gives the Sylow argument for the pro-three case.  This is an application of the cited classical results; it does not assert vanishing of the full arithmetic relative obstruction.

\paragraph{Quadratic arithmetic restriction.}
Every invariant quadratic character of the actual arithmetic kernel lifts
to the full normalized group. Theorem~\ref{thm:aq-quadratic-restriction-surjective}
gives the exact restriction sequence. Its proof combines explicit cyclic-cover
normalizer characters, class field theory as stated by Milne and a direct
affine central-extension calculation with the cubic witness proved earlier.
The relative quadratic kernel remains undetermined. The six supporting
statements are deduced from cited results and are not claimed as new.
The complete proof is on p.~\pageref{thm:aq-quadratic-restriction-surjective:proof}.

\paragraph{General Kummer parity and joint rational image.}
Lemma~\ref{lem:aq-cyclic-cover-symmetry} (proof, p.~\pageref{lem:aq-cyclic-cover-symmetry:proof}) proves the integral symmetry in
all cyclic covers.  Theorem~\ref{thm:aq-all-kummer-parity} (proof, p.~\pageref{thm:aq-all-kummer-parity:proof}) gives the
quadratic parity of every positive-integer Kummer coordinate, with the
uniform arithmetic convention proved explicitly.
Lemma~\ref{lem:aq-joint-rational-kummer} (proof, p.~\pageref{lem:aq-joint-rational-kummer:proof}) identifies the joint image on all
rational-prime radicals and proves \(G=D_{\mathrm{rad}}H_{\mathbb Q}\).
The classical results these statements use are credited at their
places of use, and the statements are not claimed as new.
The broader gentle-group statement and the remaining relative
obstruction are not decided by these conclusions.

\paragraph{Partial-primary conclusions.}
Proposition~\ref{prop:aq-primary-relative-quotient} (proof, p.~\pageref{prop:aq-primary-relative-quotient:proof}), Lemma~\ref{lem:aq-primary-restriction-kernel} (proof, p.~\pageref{lem:aq-primary-restriction-kernel:proof}), Corollary~\ref{cor:aq-primary-odd-injectivity} (proof, p.~\pageref{cor:aq-primary-odd-injectivity:proof}) and Proposition~\ref{prop:aq-primary-infinite-index} (proof, p.~\pageref{prop:aq-primary-infinite-index:proof}) establish the relative comparison inside the residual kernel, equality of restriction kernels, odd-prime injectivity and infinite index. The subsequent Theorem~\ref{thm:aq-primary-residual-restriction} (proof, p.~\pageref{thm:aq-primary-residual-restriction:proof}) completes these three assertions in their whole-primary form.

\paragraph{The actual pro-two image.}
Theorem~\ref{thm:aq-protwo-exact-native-image} identifies the abstract group, the actual image and the arithmetic image, including the specified free product and convergent free multiplier kernel. Theorem~\ref{thm:aq-protwo-willwacher-input} is Willwacher's characteristic-two theorem, which is cited. The graded statement of \cite{C5AProTwoGT2026} is proved in Theorem~\ref{thm:aq-protwo-native-c} below.

An alternative proof using the mixed valuation appears on
p.~\pageref{nabmix:proof-group-arithmetic}; its complete nonlinear
pentagon comparison is on p.~\pageref{nabmix:proof-post-pentagon}.
Its free generator family is kept distinct from the ordinary-filtration
family. Neumann's presentation enters only after the specified
arithmetic homomorphism has been proved surjective.

\paragraph{Joint saturation and exact primary restriction.}
Theorem~\ref{thm:aq-primary-residual-restriction} (proof, p.~\pageref{thm:aq-primary-residual-restriction:proof}) identifies the full
primary relative quotient and the exact quadratic restriction kernel.
The common-field identity in
Lemma~\ref{lem:aq-radical-protwo-intersection} (proof, p.~\pageref{lem:aq-radical-protwo-intersection:proof}) supplies the arithmetic
saturation. Four supporting proofs preserve the Alexander-module,
central-extension, compact-product and based-coefficient arguments.
The result leaves the full relative quotient as the remaining object;
it does not assert its vanishing.

\paragraph{Integral graded algebra and exact depth-one ideals.}
Theorem~\ref{thm:aq-protwo-native-c} realizes every nonzero integral
homogeneous symbol and identifies the integral graded Ihara Lie algebra
as free on the actual odd-degree generator symbols.
In the integral homogeneous lattice of degree \(2r+1\), for \(r\geq1\), its coefficient ideal is
\(2^{2r-2-v_2(r)}\mathbb Z_2\).
The factorial calculation uses classical Stirling identities recorded
by Bressoud; the distinct even-moment argument uses Mahler's
interpolation theorem. Both proofs retain every actual Hall correction.
The complete proof is on p.~\pageref{thm:aq-protwo-native-c:proof}.
These statements concern the specified pro-two image and do not settle
the full arithmetic relative quotient.

\paragraph{The normalized arithmetic free family.}
Theorem~\ref{thm:aq-normalized-global-protwo-kernel} (proof, p.~\pageref{thm:aq-normalized-global-protwo-kernel:proof}) and
Corollary~\ref{cor:aq-normalized-frattini-characters} (proof, p.~\pageref{cor:aq-normalized-frattini-characters:proof}) determine the
actual arithmetic free image, its Frattini module, its surjective mass,
the two subgroup images and the two invariant-character lines.
Corollary~\ref{cor:aq-normalized-extension-obstruction} (proof, p.~\pageref{cor:aq-normalized-extension-obstruction:proof}) gives the
continuous obstruction to an invariant extension. It makes no
surjectivity assertion at the final cohomology term.

\paragraph{The full cyclotomic action and extension obstruction.}
Propositions~\ref{prop:aq-full-cyclotomic-frattini-action} (proof, p.~\pageref{prop:aq-full-cyclotomic-frattini-action:proof})
and~\ref{prop:aq-explicit-residual-extension-obstruction} (proof, p.~\pageref{prop:aq-explicit-residual-extension-obstruction:proof})
determine the full action on the completed Frattini module and compute
the remaining invariant-extension obstruction group as
\(\mathbb F_2\oplus\bigoplus_{q\text{ odd prime}}\mathbb F_2\).
Two distinct proofs of each assertion are given. Exactness gives
the criterion for invariant extension, without asserting surjectivity
of the obstruction map or vanishing of the full relative quotient.

\paragraph{The complete all-degree theorem.}
Theorem~\ref{thm:aq-native-all-degree-dyadic} (proof, p.~\pageref{thm:aq-native-all-degree-dyadic:proof}) assembles every ordinary
dyadic leading image and its arithmetic realization, the free integral
graded Ihara algebra, the exact residual quotient and the invariant
character conclusions. Two full proofs use the different global
profinite-power and dyadic-power-then-lift constructions. The residual
quotient remains present; no global convergence or relative vanishing
is asserted.

\paragraph{A relative character from the two cover orientations.}
Proposition~\ref{prop:aq-reversed-cover-character} shows that reversing
the two odd primes gives a character of \(B_{\mathrm{rel}}\), with a unique
continuous extension to \(G\) vanishing on \(H_{\mathbb Q}\).
The arithmetic-transgression and central-pushout proofs are both given.
Neither proves a zero or nonzero value of this relative character.
The complete proofs are on
pp.~\pageref{prop:aq-reversed-cover-character:proof-arithmetic}
and~\pageref{prop:aq-reversed-cover-character:proof-pushout}.

\paragraph{The two quadratic inflation kernels.}
Corollary~\ref{cor:aq-full-quadratic-inflation-kernel} identifies the
full-group and arithmetic Brauer inflation kernels in
\(H^2_{\mathrm{cts}}(A,\mathbb F_2)\).
Both the
\hyperref[cor:aq-full-quadratic-inflation-kernel:proof-transgression]
{transgression proof}
(p.~\pageref{cor:aq-full-quadratic-inflation-kernel:proof-transgression})
and the
\hyperref[cor:aq-full-quadratic-inflation-kernel:proof-gluing]
{continuous-cochain proof}
(p.~\pageref{cor:aq-full-quadratic-inflation-kernel:proof-gluing})
are given.
This compares the two kernels and leaves the relative character
kernel unresolved.

\paragraph{A strict residual cut by odd-prime cover characters.}
Theorem~\ref{thm:aq-odd-pair-residual-normalization} replaces
\(R_{\mathrm{rad}}\) by a closed normal subgroup of infinite index
while preserving the entire relative quotient \(B_{\mathrm{rel}}\).
The full and arithmetic quotients by this cut are the same product
\(\prod_{p<q\text{ odd}}\mathbb F_2\).
The exact quadratic kernel and every finite cut are included.
The complete inertia proof is on
p.~\pageref{thm:aq-odd-pair-residual-normalization:proof};
the alternative using commuting lifts in the marked arithmetic quotient
is on p.~\pageref{thm:aq-odd-pair-residual-normalization:proof-commuting-quotient}.
These reductions leave the vanishing of the retained relative quotient open.

\paragraph{A complete quadratic residual cut.}
Theorem~\ref{thm:aq-complete-quadratic-residual-normalization}
(proof on p.~\pageref{thm:aq-complete-quadratic-residual-normalization:proof})
removes the actual coefficient-two cover characters for every odd prime
from \(R_{\mathrm{cup}}\). Their joint map is onto already on the
arithmetic intersection. The resulting closed normal subgroup \(S\)
satisfies \(G=SH\) and
\[
 B_{\mathrm{rel}}\simeq S/\overline{[G,S](S\cap H)}.
\]
The exact restriction kernel \(W\subseteq X_2\) maps isomorphically
onto \(Y_2\). The theorem supplies its inverse arithmetic section and the direct sum in
\eqref{eq:aq-complete-cut-splitting}. Restriction to \(S\) identifies
the remaining relative quadratic characters with all invariant characters
of \(S\) that vanish on \(S\cap H\).
Both the
\hyperref[thm:aq-complete-quadratic-residual-normalization:proof-mod-four]
{modulo-four extension calculation} and the
\hyperref[thm:aq-complete-quadratic-residual-normalization:proof-half-cochain]
{global cochain calculation} are given within one complete proof.
The arithmetic-annihilator and simultaneous-normalization method is that of \cite[\S31]{C5AArithmeticQuotient2026}.
The theorem leaves the vanishing of \(B_{\mathrm{rel}}\) open.

\paragraph{The relative factor in the abelianization.}
Proposition~\ref{prop:aq-relative-abelianization-splitting}
(p.~\pageref{prop:aq-relative-abelianization-splitting}) gives the
canonical product through the actual multiplier. Its
\hyperref[prop:aq-relative-abelianization-splitting:proof]{finite-character proof}
(p.~\pageref{prop:aq-relative-abelianization-splitting:proof}) and
\hyperref[prop:aq-relative-abelianization-splitting:proof-explicit-inverse]{explicit-inverse proof}
(p.~\pageref{prop:aq-relative-abelianization-splitting:proof-explicit-inverse})
are both given in full. The arithmetic application uses
Kronecker--Weber \cite[Theorem I.4.16, pp.~49--50]{MilneCFT} and
identifies \(B_{\mathrm{rel}}\) with
\(M_{\mathrm{glob}}/\overline{[G,G]}\).
Its vanishing is therefore equivalent to the equality asked by
Lochak and Schneps \cite[\S1, Question 1.2, author PDF p.~5]
{C5ALochakSchneps2006}. This identifies the historical question
without deciding that equality or asserting its present-day status.
The comparable arithmetic splitting and relative-character method are
credited to \cite[Corollary 4.23, pp.~28--29]{C5AGentleQuadratic2026};
its further assertions on the gentle group are not used here.

\paragraph{All odd-prime compact-cover companions.}
Theorem~\ref{thm:aq-all-odd-companion-equality}
(p.~\pageref{thm:aq-all-odd-companion-equality}) identifies the actual companion
with the integral half-Kummer character on the full multiplier kernel.
Lemmas~\ref{lem:aq-companion-first-layer} and
\ref{lem:aq-cyclic-kummer-fourier} give the arbitrary-degree first-layer trace
and the exact integral Fourier formula. The derivative and geometric
calculations of the diagonal scalar, and the cubic four-torsion arithmetic
calculation, are proved in the same section. The additional positive
peripheral formulation assumes integral duplication.

\paragraph{The harmonic character and two geometric lifts.}
Proposition~\ref{prop:aq-harmonic-two-geometric-lifts} identifies the
degree-four character's transgression as \(bc_p+B_p\delta_p\).
Its difference from the divided Kummer companion extends uniquely and
continuously to \(G\), with value zero on \(H_{\mathbb Q}\).
The marked cover and scalar appear on
pp.~\pageref{prop:aq-harmonic-two-geometric-lifts:proof-compact-cover}--\pageref{prop:aq-harmonic-two-geometric-lifts:proof-marked-scalar},
the finite extension cocycle on
p.~\pageref{prop:aq-harmonic-two-geometric-lifts:proof-section-cocycle},
and the continuous extension on
p.~\pageref{prop:aq-harmonic-two-geometric-lifts:proof-relative-extension}.
Equality of the two lifts, and hence vanishing of the relative character,
remains undecided.

\paragraph{The normalized signed harmonic braid identity.}
Proposition~\ref{prop:aq-normalized-GF1-from-dyadic}
(p.~\pageref{prop:aq-normalized-GF1-from-dyadic}) identifies
\(\beta_g(u^2,v^2)^{-1}\) with \(f_g(u^2,uvu)\) on
\(\ker(\lambda,\rho_2)\), in the full signed braid group.
The \hyperref[prop:aq-normalized-GF1-from-dyadic:proof]{proof}
(p.~\pageref{prop:aq-normalized-GF1-from-dyadic:proof}) uses
Furusho's nonabelian dyadic identities and Enriquez's distribution theorem.
The marked compact-cover comparison remains separate.

\paragraph{One integral marking of the harmonic frame.}
Lemma~\ref{lem:aq-harmonic-modular-normalization} proves the normalized
modular action directly from the relation-IV specialization.
Theorem~\ref{thm:aq-harmonic-integral-marking}
(p.~\pageref{thm:aq-harmonic-integral-marking}) identifies the corrected
harmonic frame with the actual degree-four compact-cover scalar in one
integral basis, simultaneously at all coefficient primes, including \(2\).
Its \hyperref[thm:aq-harmonic-integral-marking:proof-six-points]
{six-point marking} uses the relative cover-normalizer theorem of
Maclachlan--Harvey and the genus-zero centralizer theorem of
Boggi--Zalesskii. The
\hyperref[thm:aq-harmonic-integral-marking:proof-zero-abelianization]
{integral linking-coordinate calculation} removes the deck sign,
and the \hyperref[thm:aq-harmonic-integral-marking:proof-integral-scalar]
{primitive Gaussian Fox basis} gives the comparison at \(2\).
Corollary~\ref{cor:aq-harmonic-frame-relative-character}
(p.~\pageref{cor:aq-harmonic-frame-relative-character}) identifies the
harmonic residue character and its unique relative extension.
The norm-one half-order test detects its value on the radical subgroup;
its universal vanishing remains open. The cubic comparison is established
in Theorem~\ref{thm:aq-cubic-fixed-integral-comparison}.

\paragraph{The cubic frame and compact character.}
Theorem~\ref{thm:aq-cubic-fixed-integral-comparison}
(p.~\pageref{thm:aq-cubic-fixed-integral-comparison}) identifies the
normalized frame and the actual cubic compact-cover scalar, in one
integral marking and with one fixed orientation at every prime.
Propositions~\ref{prop:aq-cubic-prescribed-integral-sign} and
\ref{prop:aq-cubic-harmonic-parity} determine its sign as
\((-1)^{\psi_3}=(-1)^{a_2}\) on \(N\).
The arithmetic comparison uses Nakamura--Tsunogai--Yasuda's marked
Galois formula at its stated scope. Corollary~\ref{cor:aq-cubic-two-lifts-global}
(p.~\pageref{cor:aq-cubic-two-lifts-global}) then proves
\(\xi_{2,3}=\nu_3=\tau+\psi_3\) on \(M\).
The two geometric proofs use Hatcher--Lochak--Schneps,
Boggi--Zalesskii, and Hoshi--Minamide--Mochizuki, with explicit
completion and marking arguments. This comparison imposes no
vanishing on the separate relative summand.

\paragraph{The cubic coordinate on the full radical kernel.}
Proposition~\ref{prop:aq-cubic-arithmetic-witness} (proof, p.~\pageref{prop:aq-cubic-arithmetic-witness:proof}) constructs an actual
arithmetic element whose rational Kummer coordinates all vanish and
whose third Magnus coordinate generates \(8\mathbb Z_2\).
Corollary~\ref{cor:aq-cubic-radical-joint-image} (proof, p.~\pageref{cor:aq-cubic-radical-joint-image:proof}) gives the complete
joint image with the odd rational Kummer coordinates.
Corollary~\ref{cor:aq-cubic-radical-normalization} (proof, p.~\pageref{cor:aq-cubic-radical-normalization:proof}) then replaces the
normalizing subgroup by the simultaneous radical--Magnus kernel
without changing the full relative abelian quotient. Two complete
quotient arguments are printed. Neither asserts that quotient zero.

\paragraph{The common finite sign and its exact domain.}
Lemma~\ref{lem:aq-common-finite-sign} (proof, p.~\pageref{lem:aq-common-finite-sign:proof}) constructs the continuous
quartic character \(a_{\mathrm{fin}}\) on \(M\) and proves
\(a_{\mathrm{fin}}\bmod2=\rho_{3,2}/2\bmod2\).
Thus \(f_g(U,S)\) is central exactly on \(\ker\psi_3\) within
\(M\), a subgroup strictly containing \(D\).
Proposition~\ref{prop:aq-fin-covariance} (proof, p.~\pageref{prop:aq-fin-covariance:proof}) retains the inner word-cocycle
factor and proves its full cyclotomic conjugation weight.
Corollary~\ref{cor:aq-fin-quadratic-correction} (proof, p.~\pageref{cor:aq-fin-quadratic-correction:proof}) constructs the resulting
invariant quadratic correction on all of \(M\), while leaving its
arithmetic calibration separate.

\paragraph{A finite comparison with an explicit kernel.}
Proposition~\ref{prop:aq-finite-frame-interchange} (proof, p.~\pageref{prop:aq-finite-frame-interchange:proof}) gives the exact
order-\(192\) to order-\(24\) finite quotient, with its order-eight
kernel and word-interchange identity. On \(D\),
Proposition~\ref{prop:aq-fin-cubic-defect-criterion} (proof, p.~\pageref{prop:aq-fin-cubic-defect-criterion:proof}) identifies equality
of the cubic frame bit and common sign with membership of a specified
matrix defect in an explicit order-four subgroup. This criterion is completed by the nonabelian comparison in
Theorem~\ref{thm:aq-normalized-cubic-word} (proof, p.~\pageref{sec:aq-normalized-cubic-word:local-proof-2}).

\paragraph{The normalized cubic word and its signed extension.}
Theorem~\ref{thm:aq-normalized-cubic-word} (proof, p.~\pageref{sec:aq-normalized-cubic-word:local-proof-2}) identifies
\(A_g(u^2,v^2)^{-1}\) with \(f_g(u^2,uv)\) when
\(\lambda(g)=1\) and the full third Kummer coordinate is zero.
Its eleven-mark proof and the separate fourteen-mark proof are both
printed in full. The latter also gives the exact central correction
for arbitrary third Kummer coordinate in
Corollary~\ref{cor:aq-cubic-unnormalized-word} (proof, p.~\pageref{cor:aq-cubic-unnormalized-word:proof}).
The proofs use Enriquez's distribution theorem, the stated
cover-normalizer and completion results, and the genus-zero outer
endomorphism theorem at their precise scopes. The arithmetic
specialization is the formula of Lochak, Nakamura and Schneps;
the extension to the full group is proved here without attributing
that larger conclusion to their arithmetic theorem.

\paragraph{The harmonic finite sign and the global cubic defect.}
Proposition~\ref{prop:aq-harmonic-finite-common-sign} (proof, p.~\pageref{prop:aq-harmonic-finite-common-sign:proof}) identifies the
harmonic residue with the common finite word, and
Lemma~\ref{lem:aq-harmonic-finite-raw-beta} (proof, p.~\pageref{lem:aq-harmonic-finite-raw-beta:proof}) computes the raw cubic
scalar in its prescribed normalization. Both arithmetic proofs of
Lemma~\ref{lem:aq-harmonic-finite-arithmetic-word} (proof, p.~\pageref{lem:aq-harmonic-finite-arithmetic-word:proof-main-parameter}) are given,
with the published formulas and their domains stated separately.
Corollary~\ref{cor:aq-global-finite-defects-zero} (proof, p.~\pageref{cor:aq-global-finite-defects-zero:proof}) proves
\(w=\eta=\tau=\xi_{2,3}\) on the radical kernel and
\(\varepsilon_h=\varepsilon_c=\chi_3=0\) on the full group.
These are the specified finite characters. The full relative
abelian quotient and the simultaneous radical--CM field comparison
remain separate mathematical questions.

\paragraph{The cubic eight-division field.}
Lemma~\ref{lem:aq-cubic-eight-field} (proof, p.~\pageref{lem:aq-cubic-eight-field:proof}) identifies the complete field
\(\mathbb Q^{\mathrm{ab}}(E_3[8])\) with
\(\mathbb Q^{\mathrm{ab}}(3^{1/4},(2+\sqrt3)^{1/4})\),
proves its degree four, and calculates all four actual scalar actions.
The exact signed arithmetic comparison gives the action on the chosen
radical; the scalar \([-1]\) fixes it. Both the all-radicals proof
and the explicit-basis proof are printed in full.
Lemma~\ref{lem:aq-cubic-eight-CM-inclusions} (proof, p.~\pageref{lem:cubic-eight-cm-inclusions-proof}) supplies actual bounded
CM-field inclusions through a Gaussian three-torsion ordinate.
The complete halving criterion is credited to its human sources.

\paragraph{The complete radical--CM intersection.}
Theorem~\ref{thm:c6rc-field} (proof, p.~\pageref{thm:c6rc-field:proof-coefficient-primes}) identifies the actual common field as
\(k(q^{1/12}:q\text{ prime},2^{1/8},3^{1/8})\), with all positive
radical coordinates and their cyclotomic conjugation action.
Both complete methods are printed. The second proves that the ordinary
commutator subgroup over \(F_{12}\) is closed and has commutator width
at most two. Proposition~\ref{prop:aq-rcm-auxiliary-torsion} (proof, p.~\pageref{prop:aq-rcm-auxiliary-torsion:proof}) identifies
its explicit auxiliary degree-sixteen field with the Gaussian
three-division field after adjoining \(\sqrt2\).
The arithmetic CM intersection and infinite Galois fiber-product
argument are also proved in full. The comparison lemma states all
hypotheses on the two maps before deriving its crossed discrepancy.

\paragraph{The actual paired CM quotient.}
Theorem~\ref{thm:aq-cm-frame-elimination} (proof, p.~\pageref{thm:aq-cm-frame-elimination:proof}) proves equality of the
full and arithmetic paired images on the multiplier kernel, identifies
the common quadratic character, and constructs the quotient of full GT
by its closed normal joint frame kernel as the actual Galois group of
\(K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}/\mathbb Q\).
Both complete methods are printed, including the primary-unit/local-ratio
method and the separate Weber-field/norm-kernel method. The signed
integral comparisons retain their diagonal cubic correction.

\paragraph{The actual discrepancy at the eighth root of three.}
Proposition~\ref{prop:c6gate-actual-defect} (proof, p.~\pageref{prop:c6gate-actual-defect:proof-first}) defines both maps by
restriction to the common field, fixes the global even-difference
coordinates, and proves the full crossed law and exact joint-image
criterion. Proposition~\ref{prop:c6gate-character-identification} (proof, p.~\pageref{prop:c6gate-character-identification:proof-second})
identifies its modulo-four coordinate at three with \(2\chi_3\).
Theorem~\ref{thm:c6gate-eighth-three} (proof, p.~\pageref{thm:c6gate-eighth-three:proof-second}) therefore proves that this
actual coordinate is zero on full GT. Both the quartic-calibration
and direct-positive-ordinate derivations are printed in full.
Other coordinates of the discrepancy require their own comparisons.

\paragraph{The complete rational-two coordinate.}
Lemma~\ref{lem:c6two-gaussian-division} (proof, p.~\pageref{lem:aq-gaussian-two-division:proof-quadratic}) proves the three exact
Gaussian conductors and both division-field equalities.
Theorem~\ref{thm:c6two-complete} (proof, p.~\pageref{thm:aq-complete-two-coordinate:proof-class-two}) constructs the character on
\(N_3(4)\times N_4(4)\), identifies it with \(\rho_2/2\)
modulo twelve throughout the multiplier kernel, and proves
\(d_2=0\) on full GT. Both the quadratic-tower/class-two argument
and the integral-generator/norm-one-centralizer argument are printed.

\paragraph{The exact remaining tame criterion.}
The low-exponent field identifications in
Corollary~\ref{lem:aq-cm-low-exponent-fields} (proof, p.~\pageref{lem:cm-low-exponent-fields-proof}) and the local cube in
Lemma~\ref{lem:c6tame-wild-three} (proof, p.~\pageref{lem:c6tame-wild-three:proof-exact}) give the pointwise and universal
criteria in Theorems~\ref{thm:c6tame-cubic} (proof, p.~\pageref{thm:c6tame-cubic:proof}) and~\ref{thm:c6tame-full} (proof, p.~\pageref{thm:c6tame-full:proof-first}).
Corollary~\ref{cor:c6tame-three-coordinate} (proof, p.~\pageref{cor:c6tame-three-coordinate:proof-support}) removes the entire coordinate
at three, including its cubic part through the conductor-nine Weber
field. Thus the exceptional coordinates at two and three vanish.
The remaining image lies in \(\prod_{q\ne2,3}\mathbb Z/6\), and
vanishes exactly when the two displayed norm-one residue tests hold at
every coefficient prime at least five. Their universal validity is not
asserted. Proposition~\ref{prop:c6tame-quadratic-identification} (proof, p.~\pageref{prop:quadratic-field-identification-proof})
identifies the ordinary quadratic components with the harmonic characters.

\paragraph{Exact formal obstructions.}
Proposition~\ref{prop:tame-harmonic-word-gate} (proof, p.~\pageref{prop:tame-harmonic-word-gate:proof}) expresses the actual
quartic compatibility by finite harmonic words.
Proposition~\ref{prop:lr-formal-beta-obstruction} (proof, p.~\pageref{prop:lr-formal-beta-obstruction:proof-idempotent}) supplies two complete
integral formal constructions satisfying every stated dyadic identity,
all integral Kummer vanishings and the logarithmic consequences, while
failing a cubic tame test. They are formal data, with no claimed GT
realization. Proposition~\ref{prop:lr-abstract-countermodel} (proof, p.~\pageref{prop:lr-abstract-countermodel:proof-finite}) shows
separately that an ordinary relative abelian quotient does not determine
a cyclotomically crossed discrepancy.

\paragraph{Odd Anderson characters on the gentle group.}
Theorem~\ref{thm:odd-anderson-character} (proof, p.~\pageref{thm:c6and-character:proof}) proves the full norm-one
and cyclotomic crossed law, and the resulting ordinary quadratic
character on the whole gentle group. Its arithmetic restriction is
zero. Two complete pairing methods prove the required integral
unitarity. Corollary~\ref{cor-aq-anderson-seventeen} (proof, p.~\pageref{cor:c6and-seventeen:proof}) identifies the
relative radical character exactly. Proposition~\ref{prop-aq-anderson-formal-sign} (proof, p.~\pageref{prop:c6and-formal-example:proof})
constructs an integral formal eleventh sign satisfying all dyadic
identities; it supplies no nonabelian GT realization or nonvanishing
of the actual character.

\paragraph{Full duplication after Furusho and Enriquez.}
Theorem~\ref{thm:c6dup-full} (proof, p.~\pageref{sec:c6dup-full:proof-7}) proves duplication in every full completed
coefficient algebra with the canonical exponent. The normalized
Fox proof and the direct deduction from Furusho are both given.
Theorem~\ref{thm:c6dup-dyadic} (proof, p.~\pageref{sec:c6dup-full:proof-11}) gives every dyadic multiplication identity;
its two composition proofs use gamma cancellation and an abelian extension.
Enriquez's full distribution theorem and integral coordinate
multiplicativity are credited in Theorem~\ref{thm:c6dup-Kn-distribution} (proof, p.~\pageref{sec:c6dup-full:proof-4}).
The additional companion proof and Corollary~\ref{cor:c6dup-full-M-main} (proof, p.~\pageref{sec:c6dup-full:proof-14})
retain the complete multiplier-kernel domain. Arbitrary-order arithmetic
monomiality is invoked only on the arithmetic image.

\paragraph{Full harmonic words and the complete cubic consequence.}
Theorem~\ref{thm:c6hmerge-primitive} (proof, p.~\pageref{sec:c6hmerge-main:proof-8}) gives the full signed harmonic word
on the multiplier kernel. The direct rank-three proof and the distinct
arithmetic-cocycle proof are both printed. Proposition~\ref{prop:c6hmerge-refinement} (proof, p.~\pageref{sec:c6hmerge-main:proof-11})
retains the central factor in the second signed word. The sixteen-point
quartic-cover argument supplies an additional complete proof of
Theorem~\ref{thm:aq-harmonic-integral-marking} (proof, p.~\pageref{thm:aq-harmonic-integral-marking:proof}), with one integral marking.
Theorems~\ref{thm:c6hmerge-harmonic-dyadic} (proof, p.~\pageref{sec:c6hmerge-main:proof-15}) and
\ref{thm:c6hmerge-harmonic-beta-residue} (proof, p.~\pageref{sec:c6hmerge-main:proof-16}) give the exact global relative
characters. Theorem~\ref{thm:c6cubic-conjunction} (proof, p.~\pageref{thm:c6cubic-conjunction:proof}) joins the signed cubic
comparison to the actual eighth root of three and the remaining tame
cube and square tests. Their universal truth is not inferred.

\paragraph{Commutators of the actual affine image.}
Proposition~\ref{prop:c6occ-affine-commutators}, proved on
p.~\pageref{prop:c6occ-affine-commutators:proof}, identifies
\(\overline{[A,A]}=T\) and
\(\overline{[A,T]}=\{(1,4t):t\in\widehat{\mathbb Z}\}\)
for the actual affine image \(A\), where
\(T=\{(1,2t):t\in\widehat{\mathbb Z}\}\).
Every finite odd-prime-power quotient of \(A\) is therefore abelian,
and every profinite quotient of nilpotency class at most two has
derived group of order at most two.

\paragraph{Gluing continuous characters on a compact product.}
For a profinite product \(G=NH\), with \(N\) closed and normal,
\(H\) closed, and finite abelian coefficients \(V\) with trivial action,
Lemma~\ref{lem:c6occ-character-gluing} proves that a continuous
\(G\)-invariant character \(\psi:N\to V\) and a continuous character
\(\eta:H\to V\) extend precisely when they agree on \(N\cap H\).
The extension is unique and is given by
\(\chi(nh)=\psi(n)+\eta(h)\), with its continuity proved on
p.~\pageref{lem:c6occ-character-gluing:proof}.

\paragraph{Cubic residue characters and their simultaneous kernel.}
For every coefficient prime \(\ell\geq5\),
Theorem~\ref{thm:c6ctame-complete}, proved on
p.~\pageref{thm:c6ctame-complete:proof}, constructs the continuous
cubic residue character \(c_{\ell,3}:N\to\mathbb F_3\), independent
of the primitive cube root, and proves that
\(\Xi_{\ell,3}=c_{\ell,3}+\ell\rho_\ell\bmod3\) has a unique
continuous crossed extension to \(G\) with values in
\(\mathbb F_3(1)\) and zero restriction to \(H\), where
\(N=\ker(\lambda,\rho_2)\).
On the full radical kernel
\(D=\ker\lambda\cap\bigcap_q\ker\rho_q\), their common kernel
is exactly the specified local cube-class kernel \(\ker d_{(3)}\),
also the kernel of the corrected cubic frame modulo cubes; the same
closed-subgroup equalities hold after intersection with
\(R_D=D\cap\ker\Phi_2\).

\paragraph{Arithmetic vanishing of the cubic conditions.}
Lemma~\ref{lem:c6ctame-arithmetic-zero} proves
\(d_{(3)}|_{D\cap H}=0\), with the character proof on
p.~\pageref{lem:c6ctame-arithmetic-zero:proof-characters} and the
separate fixed-field proof on
p.~\pageref{lem:c6ctame-arithmetic-zero:proof-field}.

\paragraph{A harmonic obstruction among formal integral data.}
Proposition~\ref{prop:c6hfg-formal} proves that vanishing of all
integral rational Kummer coordinates, beta associativity, unitarity,
the dyadic Anderson formulas, and the logarithmic Anderson identities
do not force every harmonic square test for formal integral Alexander
data.
The coefficient-idempotent construction on
p.~\pageref{prop:harmonic-formal-residue-gap:proof-idempotent} and the
multiplicative Teichm\"uller construction on
p.~\pageref{prop:harmonic-formal-residue-gap:proof-Teichmueller}
prove this formal obstruction without asserting a GT realization of
the resulting data.

\paragraph{Two signed frames on the gentle multiplier kernel.}
For \(M_0=\ker\lambda\) in the gentle group,
Proposition~\ref{prop:c6gentle-signed-frame} constructs the actual
signed action \(\widehat\Psi_h\) on \(\widehat B_3\), fixes the
central braid, and gives the two conjugation identities for its
designated free lifts.
Its proof on p.~\pageref{prop:c6gentle-signed-frame:proof} constructs
the unique normalized unipotent intertwiner \(D_{h,\ell}\) at every
coefficient prime and shows that the corrected matrices
\(T_{h,\ell}\) and \(W_{h,\ell}\) centralize the specified cubic
and harmonic signed matrices, respectively.

\paragraph{The gentle harmonic frame modulo sixteen.}
For \(h\in M_0\) with the original frame coordinate
\(\rho_2^{\mathrm{fr}}(h)=0\),
Lemma~\ref{lem:eighth-two-normalized-gentle} proves
\(\beta_h\in\gamma_3F\) and
\(q_{16}(\beta_h)=D_h\bmod16=W_h\bmod16=I\), with the complete
proof on p.~\pageref{lem:eighth-two-normalized-gentle:proof}.

\paragraph{Continuous gentle frame homomorphisms.}
Proposition~\ref{prop:c6gentle-frame-homomorphisms}, proved on
p.~\pageref{prop:c6gentle-frame-homomorphisms:proof}, shows that
\(\rho_2^{\mathrm{fr}}:M_0\to2\widehat{\mathbb Z}\) is a
continuous homomorphism, the normalized pure cubic conjugator
\(A_h\) belongs to \(F'\), and the corrected frames define
continuous homomorphisms \(T:M_0\to N_3(4)\) and
\(W:M_0\to N_4(4)\).
On the arithmetic multiplier kernel \(H^{\mathrm{cyc}}\), the
harmonic frame is the marked Tate action and
\(\rho_2^{\mathrm{fr}}=\kappa_2\), giving the compact product
\(M_0=\ker(\rho_2^{\mathrm{fr}}|_{M_0})H^{\mathrm{cyc}}\).

\paragraph{Eighth-root compatibility on the gentle domain.}
Theorem~\ref{thm:eighth-two-compatibility} proves that the
arithmetically normalized character
\(\nu_2:N_4(4)\to\mathbb Z/4\) has kernel the subgroup congruent
to one modulo sixteen and satisfies
\(\nu_2(W_h)=\rho_2^{\mathrm{fr}}(h)/2\bmod4\) for every
\(h\in M_0\).
The proof on p.~\pageref{thm:eighth-two-compatibility:proof} therefore
eliminates the exceptional eighth-root coordinate of \(2\) in the
actual radical--CM compatibility defect on full GT, retaining the
separate frame-kernel and explicit modulo-sixteen arguments.

\paragraph{The exact joint odd cubic and harmonic image.}
For the specified kernel \(T_D\) of the primary actions and cubic
residue classes inside \(D\), Theorem~\ref{thm:c6jocm-main}, proved
on p.~\pageref{thm:c6jocm-main:proof}, identifies the full and
arithmetic joint images with \(\mathcal C_3\times\mathcal A_4\):
the cubic odd-order component is the identity at coefficient three
and a cube at every coefficient prime at least five, while the
harmonic odd-order component is unrestricted.
With \(U_D=T_D\cap\ker W_{\rm odd}\) and
\(V_D=U_D\cap\ker T_{\rm odd}\), it also proves
\(T_{\rm odd}(U_D)=T_{\rm odd}(U_D\cap H)=\mathcal C_3\), the
topological quotient identifications
\(T_D/V_D\simeq\mathcal C_3\times\mathcal A_4\) and
\(U_D/V_D\simeq\mathcal C_3\), and the internal factorizations
\(T_D=V_D(T_D\cap H)\), \(U_D=V_D(U_D\cap H)\).

\paragraph{The complete coefficient-three frame on the primary kernel.}
For \(P_D=D\cap\bigcap_p\ker\Phi_p\),
Lemma~\ref{lem:c6jocm-wild-three} proves \(T_{g,3}=1\) for every
\(g\in P_D\), with proof on
p.~\pageref{lem:c6jocm-wild-three:proof}; this concerns the entire
coefficient-three cubic frame.

\paragraph{Arbitrary local cubic inertia values.}
For \(\ell\geq5\), Lemma~\ref{lem:c6jocm-local-inertia} proves that
the primary-three factor \(Z_\ell\) of the local norm-one cubic CM
group is cyclic of order
\(3^{v_3(\ell-\chi_{-3}(\ell))}\), and realizes every
\(v\in Z_\ell\), supported only at coefficient \(\ell\), as
\(\varrho_3(x(v))=T(x(v))\) for an arithmetic element in
\(M\cap H\cap\bigcap_p\ker\Phi_p\) with pro-three procyclic
closure.
The construction on p.~\pageref{lem:c6jocm-local-inertia:proof}
keeps every rational Kummer coordinate supported at primary order
three; it does not yet make those coordinates zero.

\paragraph{Odd CM restrictions preserve the original relative pro-two quotient.}
Theorem~\ref{thm:c6ocm-relative-main}, proved on
p.~\pageref{thm:c6ocm-relative-main:proof}, shows that each
\(E=P_D,T_D,U_D,V_D\) is closed and normal with \(R_D/E\) pro-odd,
that inclusion identifies \(B_H(E)^{(2)}\) with the original
\(B_{\max2}\), and that the restriction kernel from the original
quadratic character space remains
\(\bigoplus_{q\ {\rm odd}}\mathbb F_2\psi_q\oplus\mathbb F_2\eta_3\).
The harmonic and subsequent cubic restrictions have infinite index
already on the arithmetic intersections, with topological quotients
\(T_D/U_D\simeq\mathcal A_4\), \(U_D/V_D\simeq\mathcal C_3\)
and the internal factorization \(T_D=U_D(T_D\cap H)\); the relative
identifications concern the maximal pro-two quotient.

\paragraph{The full Tate character of the fifth cover.}
Lemma~\ref{lem-aq-five-cover-character}, proved on
p.~\pageref{lem-aq-five-cover-character:proof}, constructs the
continuous homology character
\(\Omega_5:M\to U_5(\widehat{\mathbb Z})\) of the specified
degree-ten cover and identifies its arithmetic restriction with the
full adelic Tate action of
\(J_5=\operatorname{Jac}(Y^2=X^5-1)\) in the covering marking.
If \(h\in M\) has \(f_h\in\widehat F_2''\), then
\(\Omega_5(h)=1\), with the classical covering and Abel--Jacobi
comparisons cited.

\paragraph{The fourth root of three is not determined by the fifth Tate character.}
For \(k=\mathbb Q^{\rm ab}\),
Corollary~\ref{cor-aq-fifth-cm-no-factorization} proves that the
quadratic character
\(\sigma\mapsto\sigma(\sqrt[4]{3})/\sqrt[4]{3}\), using the positive
fourth root, does not factor through a continuous homomorphism
\(\Omega_5(G_k)\to\{1,-1\}\).
Its proof on p.~\pageref{cor-aq-fifth-cm-no-factorization:proof}
uses the actual Tate kernel and the exclusion of \(\sqrt[4]{3}\)
from \(\mathbb Q(\zeta_5)^{\rm ab}\).

\paragraph{The three pairwise CM intersections.}
For the actual division fields \(L_3,L_4,L_5\) over
\(k=\mathbb Q^{\rm ab}\),
Theorem~\ref{thm-aq-fifth-cm-intersections}, proved on
p.~\pageref{thm-aq-fifth-cm-intersections:proof}, gives
\[
 L_3\cap L_4=k(3^{1/4}),\qquad
 L_4\cap L_5=k(5^{1/4}),\qquad
 L_3\cap L_5=kM_{35},
\]
three independent quadratic extensions whose joint Galois group is
\(C_2^3\), while \(L_3\cap L_4\cap L_5=k\).
Here \(\operatorname{Gal}(\mathbb Q(E_3[5])/\mathbb Q)
\simeq C_{24}\rtimes_5C_2\), \(M_{35}\) is the fixed field of its
scalar order-three subgroup with Galois group
\(C_8\rtimes_5C_2\), and the theorem also proves the finite-level
inclusions \(k(5^{1/4})\subset k(J_5[8])\) and
\(kM_{35}\subset k(J_5[3])\).

\paragraph{The symplectic centralizer over every coefficient ring.}
For every commutative coefficient ring \(R\),
Lemma~\ref{lem-aq-five-centralizer}, proved on
p.~\pageref{lem-aq-five-centralizer:proof}, identifies the
endomorphism centralizer of the specified chain-transvection product
\(C\) with \(R[C]\simeq R[Z]/(\Phi_5(Z))\), under
\(\zeta_5\mapsto-C\).
The symplectic centralizer is exactly the norm-one unit group
\(U_5(R)\), including at coefficient primes where a rational
eigenspace argument would not retain the integral lattice.

\paragraph{A unique integral five-strand intertwiner.}
Lemma~\ref{lem-aq-five-rigidity}
(p.~\pageref{lem:five-rigidity-proof}) proves that the specified
transvections give a continuous representation
\(q:\widehat B_5\to\operatorname{Sp}(J,\widehat{\mathbb Z})\)
and, for every \(h\in M\), a unique symplectic matrix \(V_h\)
with \(V_he_1=e_1\) and \(q\Phi_h=\operatorname{Ad}(V_h)q\).
The normalized matrices form a continuous homomorphism in \(h\).

\paragraph{The unique normalized five-strand periodic frame.}
For \(a=\sigma_1\sigma_2\sigma_3\sigma_4\) and every \(h\in M\),
Lemma~\ref{lem-aq-five-periodic-frame}
(p.~\pageref{lem:five-periodic-frame-proof}) proves existence and
uniqueness of a pure braid \(A_5(h)\) with
\(\Phi_h(a)=A_5(h)aA_5(h)^{-1}\) and
\(\ell_{12}(A_5(h))=0\).
It also proves continuity and the ordered cocycle identity
\(A_5(hk)=\Phi_h(A_5(k))A_5(h)\).

\paragraph{The signed comparison and relative character of the fifth cover.}
With the order-five deck map represented by \(-C\),
Theorem~\ref{thm-aq-five-relative-comparison}, proved on
p.~\pageref{thm-aq-five-relative-comparison:proof}, identifies
\(\mathcal C_5=q(A_5)^{-1}V\) arithmetically as
\(\mathcal C_5(\sigma)=(-1)^{\kappa_5(\sigma)}\Omega_5(\sigma)\),
where \(\kappa_5\) is the specified quadratic fifth-cover Schreier
coordinate and \(\sigma\in H\cap M\).
Consequently \(\mathcal E_5=(-1)^{\kappa_5}\mathcal C_5\Omega_5^{-1}\)
is a continuous homomorphism on \(M\) trivial on \(H\cap M\).

\paragraph{An integral reflex-norm criterion.}
For any odd prime \(p\), with \(h=(p-1)/2\),
Proposition~\ref{prop-aq-cm-integral-reflex}
(p.~\pageref{prop:cm-integral-reflex-proof}) proves the integral identity
\((s-1)\Phi^*=(c-1)Q(s)\), the normalization \(Q(1)\in\{1,-1\}\),
and \((s-1)\Phi^*(U)=Q(T)\), and makes surjectivity onto \(T\)
equivalent both to invertibility of \(Q\) in
\(\mathbb Z_2[X]/(X^h+1)\) and to
\(\gcd(\overline Q,X^h+1)=1\) over \(\mathbb F_2\).
The equivalent condition makes \(Q:T\to T\) a continuous
automorphism with continuous inverse, permits replacement of
\(X^h+1\) by \(X^m-1\) when \(h=2^v m\) with \(m\) odd, and
holds whenever \(p-1\) is a power of two.

\paragraph{The signed Stickelberger multiplier and integral lattice quotient.}
Proposition~\ref{prop-aq-cm-stickelberger-comparison}
(p.~\pageref{prop:cm-stickelberger-comparison-proof}) proves integrality
of \(J=(1-s)\Theta/2\), the full group-ring identity
\(([2]-2)\Theta=\Phi^*-N_\Gamma\), and the signed identities
\(Q=([2]-2)J\) and \(QR=JR\).
It constructs the integral isomorphism
\(R/QR\to\Omega/\mathcal M\),
\([r]\mapsto[V\iota(r)v_1]\), with multiplication by \(s\)
corresponding to the action of \(s^{-1}\) on the cotangent-lattice
quotient.

\paragraph{Integral CM coinvariants and their two signs.}
For every odd prime \(p\), and the specified principal norm-one
CM group \(T\) with \(P=(s-1)T\),
Proposition~\ref{prop-aq-cm-coinvariants-signs}
(p.~\pageref{prop:cm-coinvariants-signs-proof}) proves
\(T/P\simeq\mathbb Z_2^\times/(\mathbb Z_2^\times)^2\simeq C_2^2\),
\(T^s=\{1,-1\}\), ranks \((p-1)/2\) for \(T\) and \(P=(s-1)T\),
and torsion groups \(C_2^e\) and \(C_2^{e-1}\), where
\(d=\operatorname{ord}_p(2)\), \(m=(p-1)/d\), and \(e=m\) for
even \(d\) and \(e=m/2\) for odd \(d\).
Under its explicit coinvariant isomorphism the two specified
normalizer characters are
\(a(t)=(t^2-1)/8\bmod2\) and \(b(t)=(t-1)/2\bmod2\), their
pullbacks on \(N\) are \(\nu_p\) and
\(\psi_p=\rho_{p,2}/2\bmod2\), and the actual compact-cover scalar
therefore satisfies \(h_p(R_{\rm quad})\subseteq P\).

\paragraph{An exact real-unit identity at conductor \(163\).}
For a primitive \(163\)-rd root \(\zeta\), the residue cosets
\(H_i=2^i\langle8\rangle\subset(\mathbb Z/163)^\times\), and
\(\vartheta_i=\sum_{a\in H_i}\zeta^a\),
Lemma~\ref{lem-aq-cm-163-period-squares}
(p.~\pageref{lem:cm-period-squares-proof}) proves the exact identity
of real units
\[
 \prod_{j=0}^{26}(\zeta^{2^i8^j}+\zeta^{-2^i8^j})
       =-(5+\vartheta_{i+1})^2
       \qquad(i\in\mathbb Z/3).
\]

\paragraph{Simultaneous quadratic normalization.}
Theorem~\ref{thm-aq-quadratic-normalization}
(proof, p.~\pageref{thm:quadratic-normalization-proof}) realizes the
entire cubic pro-two torus and every remaining quadratic coordinate
already on \(V_D\cap H\). Exact arithmetic matching preserves the
whole relative quotient on \(R_{\mathrm{quad}}\), the maximal pro-two
relative quotient on \(V_{\mathrm{quad}}\), and the actual arithmetic
image in the intervening pro-odd quotient. Both restrictions of the
original \(X_2\) have exactly the complete section \(\mathcal S\) as
kernel and the full relative invariant character space as image.

\paragraph{The entire local CM inertia image.}
Lemma~\ref{lem-aq-cm-reflex-inertia}
(proof, p.~\pageref{lem:cm-reflex-inertia-proof}) computes the
actual dyadic inertia image of the Jacobian of
\(t^2-t=w^p\), for every prime \(p\geq5\), as the full
inverse-embedding reflex norm of the local units. A smooth
projective integral model gives good reduction at two. The same
quasi-isogeny in the CM reciprocity formula acts trivially on an
auxiliary odd Tate module, so faithfulness makes it the identity.
Both local-reciprocity directions then give equality of images,
including the finite signs in the principal units.

\paragraph{The exact first principal-unit layer.}
Proposition~\ref{prop-aq-cm-first-layer-test}
(proof, p.~\pageref{prop:cm-first-layer-test-proof}) gives
\([T_p:Q_pT_p]=[P_p:Q_pP_p]=2^{v_2(\mathcal D_p)+t_p}\).
The first-layer map is an isomorphism precisely when
\(t_p=0\) and \(v_2(\mathcal D_p)=b_p\).
The finite sign subgroup and the logarithmic lattice each
contribute to the exact index. Both the inclusion-induced and
\(s-1\)-induced quotient identifications are proved, with their
directions distinguished.

\paragraph{Mixed inertia and simultaneous scalar isolation.}
Proposition~\ref{prop-aq-cm-mixed-inertia}
(proof, p.~\pageref{prop:cm-mixed-inertia-proof}) proves that the specified
actual arithmetic word isolates one scalar coordinate while killing every
other scalar coordinate and every original invariant quadratic character.
Its dyadic subfamily has exact image \(Q_pP_p\), including all finite signs.
The unrestricted arithmetic parameter is kept at its stated field domain.

\paragraph{Residual operators and full real-unit square classes.}
Lemma~\ref{lem-aq-cm-residual-operators}
(p.~\pageref{lem:cm-residual-operators-proof}) proves invertibility of
\(1+[2]\) on the exact residual module, by both cyclic-polynomial and
Fitting arguments. Proposition~\ref{prop-aq-cm-circular-unit-comparison}
(p.~\pageref{prop:cm-circular-unit-proof}) identifies the integral
circular-unit and coefficient-dual maps with their precise reversal
convention. It retains the full-unit square kernel \((E/C)[2]\), so
circular signatures alone are not substituted for the full real-unit map.

\paragraph{The full real-unit criterion and global arithmetic image.}
Theorem~\ref{thm-aq-cm-global-image}
(proof, p.~\pageref{thm:cm-global-image-proof}; second proof,
p.~\pageref{thm:cm-global-image-jacobi-proof}) identifies the actual
residual arithmetic image with \((\ker\mathscr K_p)^\perp\).
The descent and Jacobi-sum methods retain the full-unit square intersection,
the exact coefficient shift, and the actual normalized compact-cover scalar.
A second dyadic word corrects the residual preimage to any allowed scalar,
while preserving every other-prime kernel and every original quadratic
character, including arbitrary infinite sets of other primes.

\paragraph{The three exact local scalar quotients.}
Proposition~\ref{prop-aq-cm-three-local-cokernels}
(p.~\pageref{prop:cm-three-local-cokernels-proof}) gives the complete signed
local groups at \(29,113,163\), their natural cyclic quotient maps, and
indices \(2^3,2^3,2^2\), respectively. The finite sign group at \(113\)
is retained inside the exact reflex image.

\paragraph{Complete scalar images at \(29,113\) and arithmetic index at \(163\).}
Theorem~\ref{thm-aq-cm-29-113-full-images}
(proofs, pp.~\pageref{thm:cm-29-113-signature-proof},
\pageref{thm:cm-29-113-frobenius-proof}) proves all four complete scalar
images, full-unit-map injectivity, and simultaneously isolated preimages
at \(29\) and \(113\). The reciprocal-signature and exact Frobenius
arguments are both given. Theorem~\ref{thm-aq-cm-163-arithmetic-image}
(proof, p.~\pageref{thm:cm163-arithmetic-image-proof}) instead proves
\(\mathscr K_{163}=0\), exact arithmetic image \(Q_{163}P_{163}\), and
index four, using the explicit period-square identities.

\paragraph{The two integral lattices and a character that does not extend.}
Proposition~\ref{prop-aq-cm-163-lattice-pair}
(proof, p.~\pageref{prop:cm163-lattice-pair-proof}) splits the actual
conductor-\(163\) lattice into stable summands of ranks \(2\) and \(79\),
with the first summand doubled in the arithmetic image.
Proposition~\ref{prop-aq-circular163-lattice}
(proof, p.~\pageref{prop:circular163-lattice-proof}) gives the entire
integral circular-unit presentation and the square-map isomorphism for its
specified four-coset extension. Corollary~\ref{cor-aq-circular163-character}
(proof, p.~\pageref{cor:circular163-character-proof}) gives the exact
quadratic character that cannot extend to that larger unit group.

\paragraph{The period orbit as a simplest-cubic fiber.}
Proposition~\ref{prop-aq-circular163-mobius}
(proof, p.~\pageref{prop:circular163-mobius-proof}) proves the ordered
orbit \(v_{i+1}=1-v_i^{-1}\), its cubic of discriminant \(163^2\), and
the entire localized invariant-ring equality \(A^{\langle T\rangle}=\Q[J]\).
Both averaging and integral closure give that ring equality. The fiber
\(J=14\) is the stated cubic field scheme, with three reduced geometric
points. The exact coordinates identify it with Shanks's classical family
at parameter \(11\), as presented by Kim and Hwang.

\paragraph{Simultaneous complete arithmetic scalar products.}
Theorem~\ref{thm-aq-cm-simultaneous-global}
(proof, p.~\pageref{thm-aq-cm-simultaneous-global-proof}) fills the entire
product at every prime satisfying the full real-unit criterion. It
preserves the whole odd quotient and its arithmetic image, gives the
whole relative quotient on the larger kernel and its maximal pro-two
version on the smaller kernel, and keeps the original character kernels.
Every individual scalar condition has infinite index after any collection
of the other such conditions is imposed.

\paragraph{Exact products for every scalar prime.}
Theorem~\ref{thm-aq-cm-exact-products}
(proof, p.~\pageref{thm-aq-cm-exact-products-proof}) proves separate full
and arithmetic product decompositions for an arbitrary collection of
primes at least five. The integral identity \(Q_p(1)=\pm1\), an isolated
inertia commutator, and an actual arithmetic correction separate each
coordinate. It also proves the canonical quotient product, both smaller-kernel
images, and \(\mathcal C=\mathcal C^{\mathrm{ar}}+\overline{[G,\mathcal C]}\).

\paragraph{Relative characters after all scalar coordinates are killed.}
Theorem~\ref{thm-aq-cm-all-prime-relative}
(proof, p.~\pageref{thm:cm-all-prime-relative-proof}) proves both original
\(X_2\)-kernels, the canonical maximal pro-two isomorphism and surjection,
and the whole odd-quotient isomorphism preserving the arithmetic image.
The extension argument uses all finite abelian two-group coefficients and
does not require an ambient arithmetic factorization for the smaller kernel.

\paragraph{Vanishing of the full continuous conjugation cohomology.}
Lemma~\ref{lem-aq-cm-conjugation-cohomology}
(proofs, pp.~\pageref{lem:cm-conjugation-cohomology-proof},
\pageref{lem:cm-conjugation-cohomology-inertia-proof}) proves the finite
coordinate duals, their invertible cyclic differences, the continuous
direct-sum action, and vanishing in every degree for exactly \(G/R_0\).
One proof removes normal odd translations and lifts the central odd
multiplier factor; the other constructs a prime-specific odd inertia
normal closure. Both provide the full continuous-cohomology argument.

\paragraph{The remaining relative central obstruction.}
Theorem~\ref{thm-aq-cm-central-obstruction}
(proof, p.~\pageref{thm:cm-central-obstruction-proof}) constructs the
canonical relative class for an invariant character of an arbitrary scalar
kernel, retaining the prescribed arithmetic splitting. Its exact sequence
identifies vanishing of that class with existence of a unique continuous
global character zero on the arithmetic subgroup. The complete statement
also holds after coprime restriction to \(V_0\cap J\). This identifies the
remaining obstruction without asserting that every such class vanishes.

\paragraph{Individual and mixed relative central classes.}
Proposition~\ref{prop-aq-cm-relative-product-cohomology}
(proof, p.~\pageref{prop:cm-relative-product-proof}) gives the exact natural
equivariant decomposition into individual relative classes and mixed
commutator tensors. The continuous tensor identification, prescribed
arithmetic sections and finite coordinate support are proved without
surjectivity of character restriction. Both the explicit cocycle and
Baer-sum formulations, and the complete filtered-union passage, are given.

\paragraph{Only individual-prime obstructions remain.}
Theorem~\ref{thm-aq-cm-individual-central-obstructions}
(proofs, pp.~\pageref{thm:cm-individual-obstructions-proof},
\pageref{thm:cm-individual-obstructions-averaging-proof}) kills every
invariant mixed tensor by the actual independent coordinate actions.
Both restriction on the fixed spaces and odd-order averaging give the
complete conclusion. Every intrinsic character has finitely many
individual obstructions; their vanishing is exactly the criterion for its
unique global relative extension. Example~\ref{ex:cm-independent-coordinate-actions}
(proof, p.~\pageref{ex:cm-independent-coordinate-actions-proof}) gives a
nonzero mixed class under diagonal action, while retaining proper
restriction images and a nonsemisimple characteristic-two action.

\paragraph{The criterion through actual finite images.}
Proposition~\ref{prop-aq-finite-image-detection}
(proof, p.~\pageref{prop:finite-image-detection-proof}) identifies the entire
continuous relative character space with the directed union of the duals of
its genuine finite elementary quotients. The proof includes all transition
maps and the exact vanishing criterion, without normality or finite-index
assumptions on the arithmetic subgroup.

\paragraph{The formal conductor-163 coefficient.}
Proposition~\ref{prop-aq-finite-formal-identities}
(proof, p.~\pageref{prop:finite-formal-identities-proof}) proves every
symmetry, Frobenius, cocycle, three-cycle and norm identity modulo four.
Its explicit value has nonzero trace from \(\mathbb F_{2^{81}}\) to
\(\mathbb F_8\); the trace from the full residue field is a different map.
Every zero-argument case and the precise meaning of the half-coefficient
are included. These identities are stated at their formal modulus.

\paragraph{The exact conductor-163 trace quotient.}
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism}
(proofs, pp.~\pageref{prop:finite-trace-cm-isomorphism-proof},
\pageref{prop:finite-trace-cm-isomorphism-cyclic-proof}) identifies the
actual compact quotient \(P_{163}/Q_{163}P_{163}\) with
\(\mathbb F_8^0\) by the displayed trace of the first coefficient.
Both the direct trace argument and the cyclic-basis projection argument
are given. Exact norm-one quotients supply every needed residue and a
lift of \(b(1,1)\), whose trace value is \(\xi^2\) for every lift.
The computed arithmetic image is exactly the kernel.

\paragraph{Separation by finite affine representations.}
Lemma~\ref{lem-aq-finite-affine-separation}
(proof, p.~\pageref{lem:finite-affine-separation-proof}) separates every
element of the finite exponent-four normal module by homomorphisms to
the specified affine group. The proof constructs the coprime splitting,
the detecting character and its weighted affine component. It handles
order-two summands and the trivial quotient character without a freeness
assumption, and also gives the cyclic-decomposition formulation.

\paragraph{The pentagon in every affine representation.}
Lemma~\ref{lem-aq-finite-affine-pentagon}
(proofs, pp.~\pageref{lem:finite-affine-pentagon-proof},
\pageref{lem:finite-affine-pentagon-presentation-proof}) proves the exact
identity modulo four for every affine representation of \(P_4\).
Matei--Suciu's arbitrary-field characteristic-variety calculation
is stated with its exact scope in
Lemma~\ref{lem:matei-suciu-p4-characteristic}.
The five quotient maps and their coordinate equations are derived
explicitly, and both the Artin-map and Burau-presentation constructions
are given. The argument reduces the divided translation to the
residue field and then recovers the full equality modulo four.

\paragraph{The complete finite metabelian theorem.}
Theorem~\ref{thm-aq-finite-metabelian-pentagon}
(proof, p.~\pageref{thm:finite-metabelian-pentagon-proof}) gives both
cycle relations in \(Q_2\), the complete pentagon in \(Q_4\), and the
involutive automorphism fixing the exact Fourier word.
Its twenty-seven-factor detector equals
\((2d^{-2}\xi^2,1)\ne1\); the actual conjugator of the specified odd
iterate has the same value. Both the doubled-derived-subgroup argument
and the original stronger doubled-kernel argument are printed.
The exact finite affine computation also exhibits the failures of
fixation and involutivity when the even word exponents are removed.

\paragraph{Isolated shadows and actual group powers.}
Corollary~\ref{cor-aq-finite-metabelian-shadow} proves that the finite
metabelian target is isolated, in fact with the same source for every
shadow to that target. Both braid-hexagon calculations are given.
Theorem~\ref{thm-aq-finite-actual-power-detector} identifies the exact
trace detector on powers of actual normalized GT elements. Its two
proofs retain the ordered GT product and the finite-quotient geometric
sum, with no division by a possible zero divisor and no assertion
that all four ambient trace values are realized by GT elements.

\paragraph{Equivariant quadratic separation.}
Lemma~\ref{lem-aq-finite-quadratic-separation}
(proof, p.~\pageref{proof:finite-quadratic-separation}) separates the
entire square subgroup in every finite class-two group of exponent
four. Both an explicit section correction and the quadratic-polynomial
construction give the actual equivariant pushout, with its complete
square map. The reduction to the finite combined action image also
covers an infinite abstract acting group.

\paragraph{Twisted cups and the whole class-two quotient.}
Lemma~\ref{lem-aq-finite-dominating-cup} separates the dominating
coefficients of every twisted cup relation. Its geometric proof uses
collision neighborhoods and explicit local-coefficient complexes; the
complete presentation proof supplies a second method.
Lemma~\ref{lem-aq-finite-uniform-cup-cancellation} then cancels the
five-term cup defect, including all exceptional characters.
Theorem~\ref{thm-aq-finite-class-two-pentagon} proves the pentagon in
the entire finite class-two quotient. The actual group lift yields the
required cohomological relation, and equivariant quadratic separation
detects the complete square subgroup. Both cycle calculations are
given. The induced lower targets, automorphisms, and universal
source equality are included in the theorem.

\paragraph{Simultaneous distribution and exact kernel comparison.}
Theorem~\ref{thm-aq-finite-simultaneous-distribution} constructs ordinary
words for every finite family of distribution constraints and one
profinite word for all of them. The explicit correction algorithm and
the distinct Sylow-subgroup proof are both given in full. All required
exponents vanish, and compactness is used on the actual common domain.
Lemma~\ref{lem-aq-finite-free-subgroup-intersection} identifies the
intersection of every relevant verbal braid kernel with the free
two-generator subgroup by an explicit retraction.

\paragraph{The complete cubic Lie layer.}
Lemma~\ref{lem-aq-finite-third-lie-layer} identifies the entire third
lower-central layer after imposing fourth powers with the cubic Lie
tensor space. Both exponent arguments are given, and the truncated
tensor algebra excludes any additional relation. The identification
commutes with every automorphism of the free group.

\paragraph{The complete cubic obstruction over a class-two fiber.}
Theorem~\ref{thm-aq-finite-class-three-obstruction} excludes every
profinite conjugator in the fixed class-two fiber from satisfying the
two-cycle equation in the class-three quotient. The complete covering-graph
detector and the distinct characteristic free-product Magnus quotient
are both proved, including their invariance throughout the fiber.

\paragraph{An excluded shadow lift and a class-two correction.}
Corollary~\ref{cor-aq-finite-shadow-nonsurjectivity} proves that no
charming shadow at the class-three target reduces to the isolated
class-two shadow, at any multiplier. The full folding argument and
all lower-target intersections are explicit. Lemma~\ref{lem-aq-finite-correction-cycles}
constructs the prescribed three-line correction and proves both
class-two cycles, the complete pentagon and the exact charming shadow.
Its character descent, exceptional coordinates and cup relation are
all verified in the actual finite quotients.
\paragraph{Canonical finite gamma normalization.}
Lemma~\ref{lem-aq-principal-finite-gamma} gives the unique principal-unit
primitive of an odd finite-group beta cocycle by an explicit finite
product. Its odd root is an automorphism of the full pro-two unit
group, so the construction retains the sign torsion and commutes with
coefficient automorphisms.
\paragraph{The actual integral regular lattice.}
Lemma~\ref{lem-aq-relative163-regular-lattice} identifies the conductor-163
principal lattice, with signed Frobenius, as a regular integral cyclic
module. The proof establishes rank one on every integral factor and
shows that its order-three residual constituent occurs exactly once.

\paragraph{An ordinary cubic correction and an exact mixed beta value.}
Theorem~\ref{thm-aq-finite-corrected-two-cycle} supplies an ordinary
third-layer correction with a true two-cycle in the class-three quotient,
preserving all the established class-two braid identities and the
metabelian detector. Its two complete proofs use different diagonal
Magnus realizations. Theorem~\ref{thm-aq-mixed-beta-163} identifies a
mixed beta ratio with the actual compact scalar in the specified
integral residual quotient, including its normalization and finite signs.

\paragraph{The normalized crossed character and its finite recovery.}
Theorem~\ref{thm-aq-relative163-crossed-character} constructs the exact
arithmetically normalized crossed character, determines the two possible
finite images with their actual scalar images, and fixes the labeled
alternating-group realization. Corollary~\ref{cor-aq-relative163-finite-evaluation}
recovers its restriction by the established finite word of an actual GT
power. The dichotomy does not choose which image the full group realizes.

\paragraph{The quaternion line and its commutator coordinate.}
Theorem~\ref{thm-aq-relative163-cohomology} classifies the entire
161-dimensional marked relative cohomology module.
Corollary~\ref{cor-aq-relative163-commutator-obstruction} computes its
quaternion coefficient by a basis commutator. The fully specified model
in Example~\ref{ex-aq-relative163-quaternion-model} realizes this marked
class and proves that its central character does not extend.

\paragraph{The marked binary lifting criterion.}
Theorem~\ref{thm-aq-relative163-binary-lift} identifies the nonzero
central obstruction with existence of a surjective normalized binary
lift. The proof constructs and removes the continuous arithmetic
conjugation defect on the actual quotient, and determines the exact
central-character torsor and both scalar-image alternatives. The
specified arithmetic section is retained throughout.

\paragraph{Integral tame eigen-element lifting.}
Lemma~\ref{lem:tame-eigen-element-lift} lifts any character eigenvector
of an abelian quotient through a finite nilpotent pro-\(p\) tower.
The finite averaging step works on torsion kernels as well, because
all its denominators are \(p\)-adic units.

\paragraph{Exact finite-length kernels at two.}
Theorem~\ref{thm:two-length-kernels} identifies every actual rational
generator-length kernel with the corresponding closed lower-central
subgroup of the arithmetic source. Both the weighted-Hall comparison
and the complete arithmetic-measure proof are given.

\paragraph{Integral adjacent-weight splitting.}
Theorem~\ref{thm:adjacent-weight-splitting} gives an explicit integral
equivariant section under the marked power congruence through
\(\Gamma_3\), for every odd prime and every degree \(n\geq2\).
Its uniqueness uses torsion-freeness even when \(\chi(g)-1\) is a nonunit.

\paragraph{Prescribed integral generators and simultaneous kernels.}
Proposition~\ref{prop:integral-newton-basis} constructs a convergent free
pro-two basis with prescribed Newton classes and exact leading valuations.
Theorem~\ref{thm:odd-target-common-kernel} places one separating family
of odd arithmetic characters in the common kernel of all the stated
realizations; its elements fix the integral adelic first homology of
every finite abelian cover. Both the integral Fox proof and the proof
by characters and transfer are given.

\paragraph{Positive-power existence over general bases.}
Theorem~\ref{thm:positive-power-existence} constructs an additive parameter
through a positive power of every fibrewise quasi-unipotent section of a
separated finitely presented group scheme over a quasi-compact
quasi-separated base. Over a quasi-compact rational base,
quasi-separatedness is unnecessary. The complete finite-presentation
construction and the separate interpolation and primary-decomposition
method are given; neither assumes the group to be flat or affine.

\paragraph{Generic components and arithmetic boundaries.}
Corollary~\ref{cor:generic-components-criterion} propagates
quasi-unipotence from the geometric generic points to one global
positive-power parameter, even for a nonreduced base with infinitely
many components. The local proof combines rational extension,
pointed integer dilation and the general existence theorem.
Corollary~\ref{cor:generic-noetherian-companions} includes the stated
arithmetic bases and nilpotent thickenings. The two complete examples
in Section~\ref{sec:generic-arithmetic-boundaries} show the necessity
of taking a power and of controlling a single exponent on the base.

\paragraph{Generic existence over integral bases.}
Theorem~\ref{thm:generic-integral-parameters} constructs a
positive-power parameter over every quasi-compact integral base
from quasi-unipotence at a geometric generic point, with no
quasi-separatedness, Noetherianity, regularity or dimension condition.
Its positive-characteristic torsion and characteristic-zero uniqueness
clauses hold without quasi-compactness. Both coordinate presentations
and both complete descent and gluing methods are given.

\paragraph{Checks on the mixed-characteristic obstruction.}
Remark~\ref{rem:positive-power-counterexample-controls} proves that
identity transitions, or only finitely many overlap residue
characteristics, admit the stated global parameters. It also verifies
the inverse nilpotent additive-line transition as a polynomial identity
for every prime. The one-dimensional example of earlier work is credited
separately and is not used on that reduced base.

\paragraph{Integral Lie spanning and étale generation.}
Theorem~\ref{thm:integral-lie-spanning-additive-generation}
proves the complete smooth generation statement, including the actual
conjugate subgroups and supplied component sections. A smooth surjective
word map and the distinct open-word/coset argument are both given in full.
The conclusion is local for the étale topology on arbitrary test schemes;
integral spanning cannot be replaced by rational spanning.

\paragraph{Integral divided powers and exact fibre values.}
Theorem~\ref{thm:integral-divided-powers} characterizes integral
additive parameters by all divided-power coefficients, including over
nonreduced torsion-free rings. It also proves existence after a power
over an arbitrary ring, with a direct binomial construction as well as
the general existence theorem. Counterexample~\ref{cex:fibrewise-integral-matrix-parameter}
has exact additive parameters in every geometric fibre but none over
\(\mathbb Z\); its binomial and logarithmic proofs are both given.

\paragraph{Further positive-power assertions.} Section~\ref{sec:lie-positive-power-original-methods} states further positive-power assertions in their full scope, with their exact dependencies.
It includes the vector-torsor proof over dual numbers, two full
one-dimensional nonreduced counterexample constructions, and the
compactification-and-translation proof over a characteristic-zero
discrete valuation ring, together with all stated thickenings.
\space
\space
\chapter{Arithmetic quotients}
\label{ch:arithmetic-quotients}

The multiplier of the profinite Grothendieck--Teichm\"uller group controls
its action on peripheral elements.  Certain finite covers retain
additional integral information about the conjugating parameter.
In the calculation below, that information produces a primitive for a
specific continuous cohomology class.

We give complete proofs of Theorems~\ref{thm:aq-f61-order-nine} and~\ref{thm:aq-f61-inflation}, with an explicit peripheral normalization.
Schreier's open-subgroup method, as presented by Ribes and
Ribes--Steinberg, turns the cycle identities into integer constraints.
The Lochak--Schneps braid action supplies the peripheral-power rule.
Six integer certificates and a determinant calculation then yield the
continuous primitive on the full group.

\section{An order-nine congruence and a cyclotomic inflation class}
\label{sec:aq-order-nine-inflation}

A small finite quotient of the free profinite group detects an integral
divisibility constraint in the two-cycle and hexagon relations.  Retaining
the multiplier in that constraint gives more than its specialization at
multiplier one: it produces a crossed homomorphism which lifts a finite
character modulo nine.  A second, cyclic cover relates that character to
the multiplier of the full Grothendieck--Teichm\"uller group.

The two conclusions are the uniform congruence of
Theorem~\ref{thm:aq-f61-order-nine} and the vanishing
\[
 \lambda^*\bigl(\gamma_0\smile\gamma_7+\beta(\gamma_7)\bigr)=0
 \quad\text{in }H^2_{\mathrm{cts}}
       (\widehat{\mathrm{GT}},\mathbb F_3)
\]
of Theorem~\ref{thm:aq-f61-inflation}.  The argument uses Schreier rewriting and the Lochak--Schneps
braid action, in three steps.
First, Schreier rewriting turns the defining identities into integer
linear constraints, with explicit certificates modulo nine.
Second, the determinant on a cyclic degree-three cover identifies the
product of two conjugate finite characters.  Finally, symmetrizing the
resulting lift extends it to the full group and gives an explicit
primitive of the stated cocycle.

\subsection{The finite quotient and its peripheral coordinate}
\label{subsec:aq-peripheral-coordinate}

Let \(F\) be the free profinite group on \(x,y\), put \(z=(xy)^{-1}\),
and write \(F'\) for its closed commutator subgroup.  We use
\([v,w]=vwv^{-1}w^{-1}\).  Define
\[
 D=\langle r,s\mid r^7=s^3=1,\ srs^{-1}=r^2\rangle,\qquad
 q:F\longrightarrow D,\quad q(x)=s,\quad q(y)=rs,
\]
and set
\[
 R=\ker q,\qquad K=q^{-1}(\langle s\rangle),\qquad
 t_0=xy^{-1},\quad A=x,\quad B=t_0^{-1}yt_0,\quad C=[x,y].
\]
The elements \(q(yx^{-1})=r\) and \(q(x)=s\) generate \(D\), so \(q\)
is onto.  In coordinates \(r^i s^j=(i,j)\), its multiplication is
\begin{equation}\label{eq:aq-D-product}
 (i,j)(k,l)=(i+2^j k,j+l),
 \qquad i,k\in\mathbb Z/7,\quad j,l\in\mathbb Z/3.
\end{equation}
In particular \(q(t_0)=r^{-1}\) and \(q(C)=r\).

Identify the right cosets \(\langle s\rangle\backslash D\) with
\(p\in\mathbb F_7\) by the representatives \(r^p\).  Right multiplication
by \(x,y,z\) acts respectively as
\begin{equation}\label{eq:aq-seven-sheet-action}
 p\longmapsto4p,\qquad p\longmapsto4p+4,\qquad
 p\longmapsto4p+5.
\end{equation}
Each permutation has one fixed point and two cycles of length three.
For a cycle of a peripheral generator \(a\in\{x,y,z\}\), based at sheet
\(p\) and of length \(e\), its peripheral loop in \(K\) is
\(v_p a^e v_p^{-1}\), where \(v_p\) is a path from the initial sheet to
\(p\).  Its conjugacy class in \(K\) does not depend on that choice.

Let \(Q\) be the quotient of \(K\) by the closed normal subgroup generated
by the six loops arising from the cycles of length three.  We determine
its abelianization directly.  This supplies the normalization used
throughout; no geometric assertion about this particular cover is
needed as an additional hypothesis.

Schreier rewriting gives free bases for open subgroups of free profinite
groups; the explicit right-transversal form is
\cite[\S2.6, Theorem~2.6.1]{C5ARibesSchreier2012}.
For proofs by rewriting and wreath products, including the profinite
passage, see \cite[\S\S3.2--3.3, Theorems~3.2.1 and 3.3.1, pp.~57--59]
{C5ARibesSteinberg2010}.
Starting at \(0\) in \eqref{eq:aq-seven-sheet-action}, breadth-first search
in the order \(x,y,x^{-1},y^{-1}\) gives the transversal
\[
 \begin{array}{c|rrrrrrr}
 p&0&4&6&2&1&3&5\\ \hline
 v_p&1&y&y^{-1}&yx&yx^{-1}&y^{-1}x&y^{-1}x^{-1}.
 \end{array}
\]
The eight nontrivial Schreier generators, in transversal-discovery
order followed by \(x,y\), are
\begin{equation}\label{eq:aq-K-basis}
 \begin{array}{c|l|r}
 i&k_i&u(k_i)\\ \hline
 1&x&1\\
 2&y^3&0\\
 3&yx^3y^{-1}&0\\
 4&yxyxy&-1\\
 5&yx^{-1}yxy^{-1}&0\\
 6&y^{-1}x^3y&0\\
 7&y^{-1}xyx^{-1}y^{-1}&0\\
 8&y^{-1}x^{-1}yx^{-1}y&1 .
 \end{array}
\end{equation}
The last column will follow from the relations below.
Let \(e_i\) be the abelian class of \(k_i\).  The two cycles of length
three for each generator are
\[
 \begin{array}{c|cc}
  &\text{first cycle}&\text{second cycle}\\ \hline
 x&(1,4,2)&(3,5,6)\\
 y&(0,4,6)&(2,5,3)\\
 z&(0,5,4)&(1,2,6).
 \end{array}
\]
Using the least sheet in each cycle as its starting point, the six
peripheral loops and their abelian coordinates are
\begin{equation}\label{eq:aq-six-peripheral-relations}
 \begin{array}{c|l}
 \text{loop}&\text{class in }K^{\mathrm{ab}}\\ \hline
 v_1x^3v_1^{-1}&e_3\\
 v_3x^3v_3^{-1}&e_6\\
 y^3&e_2\\
 v_2y^3v_2^{-1}&e_4+e_7+e_8\\
 z^3&-e_1-e_4\\
 v_1z^3v_1^{-1}&-e_2-e_3-e_5-e_7 .
 \end{array}
\end{equation}
These are integer identities obtained by the same edge-rewriting rule;
concatenation adds coordinates and reversing an oriented edge negates
its contribution.

The relations first set \(e_2,e_3,e_6\) to zero.  They then give
\[
 e_4=-e_1,\qquad e_7=-e_5,\qquad e_8=e_1+e_5.
\]
Every elimination uses a coefficient equal to one.  Thus it is valid
over \(\widehat{\mathbb Z}\) and leaves no torsion relation:
\begin{equation}\label{eq:aq-Q-abelianization}
 Q^{\mathrm{ab}}\simeq
 \widehat{\mathbb Z}e_1\oplus\widehat{\mathbb Z}e_5.
\end{equation}
The distinguished unfilled loops are \(A=k_1\) and \(B=k_5\).
Define
\begin{equation}\label{eq:aq-u-definition}
 u:K\longrightarrow Q^{\mathrm{ab}}
       \longrightarrow\widehat{\mathbb Z}
\end{equation}
as the coefficient of \(e_1\).  Its values are exactly the last column
of \eqref{eq:aq-K-basis}; in particular \(u(A)=1\) and \(u(B)=0\).

\subsection{The full group and the prescribed cohomology class}
\label{subsec:aq-GT-class}

We fix the full profinite Grothendieck--Teichm\"uller group and its
generator convention explicitly.  Let \(B_4\) be the braid group on
four strands, with generators \(\sigma_1,\sigma_2,\sigma_3\) and relations
\[
 \sigma_i\sigma_{i+1}\sigma_i
   =\sigma_{i+1}\sigma_i\sigma_{i+1}\quad(i=1,2),
 \qquad \sigma_1\sigma_3=\sigma_3\sigma_1.
\]
Its pure subgroup is the kernel of the homomorphism to \(S_4\) sending
\(\sigma_i\) to \((i,i+1)\).  Put
\[
 x_{ij}=\sigma_{j-1}\cdots\sigma_{i+1}\sigma_i^2
          \sigma_{i+1}^{-1}\cdots\sigma_{j-1}^{-1}
 \qquad(1\leq i<j\leq4).
\]
For any elements \(a,b\) of a profinite group, \(f(a,b)\) means evaluation
under the continuous homomorphism from \(F\) sending \(x,y\) to \(a,b\).

In the convention of
\cite[\S1, author version 3.14, pp.~1--2, relations (I)--(III)]{NS2000},
an element \(g=(\lambda_g,f_g)\) of \(G=\widehat{\mathrm{GT}}\) has
\(\lambda_g\in\widehat{\mathbb Z}^{\times}\), \(f_g\in F'\), and defines
an automorphism
\begin{equation}\label{eq:aq-GT-action}
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g.
\end{equation}
Writing \(m_g=(\lambda_g-1)/2\), it satisfies the two-cycle, hexagon and
pentagon relations
\begin{align}
 f_g(y,x)f_g(x,y)&=1,\label{eq:aq-two-cycle}\\
 f_g(z,x)z^{m_g}f_g(y,z)y^{m_g}f_g(x,y)x^{m_g}
   &=1,\label{eq:aq-hexagon}
\end{align}
\begin{equation}\label{eq:aq-pentagon}
 \begin{aligned}
 &f_g(x_{12},x_{23}x_{24})f_g(x_{13}x_{23},x_{34})\\
 &\qquad=f_g(x_{23},x_{34})
          f_g(x_{12}x_{13},x_{24}x_{34})f_g(x_{12},x_{23})
          \quad\text{in }\widehat B_4.
 \end{aligned}
\end{equation}
The two-cycle form written here is equivalent to its reversed product;
the hexagon is the cyclic rotation of the form in that source.
The group law is composition of the automorphisms:
\begin{equation}\label{eq:aq-GT-product}
 (\lambda,f)(\mu,g)=(\lambda\mu,f\,\Phi_{(\lambda,f)}(g)).
\end{equation}
The multiplier \(\lambda:G\to\widehat{\mathbb Z}^{\times}\) is the first
projection.  The pentagon and the automorphism condition remain part of
the group throughout.

We shall use the peripheral-conjugacy formula in this convention:
\begin{equation}\label{eq:aq-peripheral-conjugator}
 c_g=x^{m_g}f_g(z,x),\qquad
 \Phi_g(z)=c_g z^{\lambda_g}c_g^{-1}.
\end{equation}
It is the explicit consequence of the standard braid action established
by Lochak and Schneps
\cite[\S3, Lemma~5 and the profinite corollary after Proposition~4,
pp.~334--338]{C5ALochakSchneps1994}.
To check the convention, in \(\widehat B_3\) take
\[
 x=\sigma_1^2,\quad y=\sigma_2^2,\quad
 z'=\sigma_1y\sigma_1^{-1},\quad
 \omega=(\sigma_1\sigma_2)^3,\quad z=z'\omega^{-1}.
\]
The two-cycle relation gives
\(\sigma_1f_g^{-1}\sigma_1^{-1}=f_g(z,x)\).  The central factor in \(z'\)
does not affect this evaluation because \(f_g\in F'\).
Hence
\[
 \sigma_1^{\lambda_g}f_g^{-1}\sigma_1^{-1}=c_g,\qquad
 \Phi_g(z')=c_g(z')^{\lambda_g}c_g^{-1}.
\]
The same braid action sends \(\omega\) to \(\omega^{\lambda_g}\).
For this central-power step, the abelianization
\(\widehat B_3^{\mathrm{ab}}\simeq\widehat{\mathbb Z}\) sends each braid
generator to one and \(\omega\) to six; multiplication by six in
\(\widehat{\mathbb Z}\) is injective.
This proves \eqref{eq:aq-peripheral-conjugator} in the embedded free
profinite group.  Thus each of \(x,y,z\) is carried to a conjugate of
its \(\lambda_g\)-th power.

Define continuous characters by reduction from
\(\widehat{\mathbb Z}^{\times}\):
\begin{align*}
 \gamma_0:(\mathbb Z/9)^\times&\longrightarrow\mathbb F_3,
 &\gamma_0(4)&=1,&\gamma_0(-1)&=0,\\
 \gamma_7:(\mathbb Z/7)^\times&\longrightarrow\mathbb F_3,
 &\gamma_7(2)&=1,&\gamma_7(-1)&=0.
\end{align*}
These specifications determine the characters, since each unit group
is the direct product of its subgroup of order three and
\(\{1,-1\}\).
An expression \(3\gamma_i(\cdot)\) modulo nine uses the canonical
injection \(\mathbb F_3\to\mathbb Z/9\), \(a\mapsto3a\).
We use continuous cohomology with trivial \(\mathbb F_3\)-coefficients
and the Bockstein \(\beta\) of the exact sequence of trivial modules
\begin{equation}\label{eq:aq-Bockstein-sequence}
 0\longrightarrow\mathbb F_3
  \xrightarrow{\,a\mapsto3a\,}\mathbb Z/9
  \longrightarrow\mathbb F_3\longrightarrow0.
\end{equation}
Our inhomogeneous conventions are
\begin{equation}\label{eq:aq-cochain-conventions}
 (\delta t)(g,h)=t(h)-t(gh)+t(g),\qquad
 (a\smile b)(g,h)=a(g)b(h).
\end{equation}
These are the standard cochain and connecting-homomorphism conventions;
see \cite[II.1.9, II.1.17, II.1.38--39 and II.4.2]{MilneCFT}.
The specific class to be considered is
\begin{equation}\label{eq:aq-specific-class}
 c_{0,7}=\gamma_0\smile\gamma_7+\beta(\gamma_7)
 \in H^2_{\mathrm{cts}}(\widehat{\mathbb Z}^{\times},\mathbb F_3).
\end{equation}

\subsection{Coordinates on the degree-twenty-one kernel}\label{subsec:aq-R-coordinates}

Here is the finite algebra needed to evaluate \(u\).  The details also fix
every orientation and normalization in the later congruence.

Use the Cayley graph of \(D\) with positive edge labels \(x,y\), and select
its spanning tree by breadth-first search from \((0,0)\), in the order
\[
 x,\ y,\ x^{-1},\ y^{-1}.
\]
Let \(t_d\) be the resulting tree word for \(d\in D\).  Order the vertices
lexicographically by \(i=0,\ldots,6\), then \(j=0,1,2\), and at each vertex
order the positive edges by \(x,y\).  Delete the twenty tree edges from
the forty-two positive edges.  The remaining twenty-two edges give
Schreier generators
\begin{equation}\label{eq:aq-R-Schreier-basis}
b_{d,a}=t_d a\,t_{d q(a)}^{-1}.
\end{equation}
They are numbered \(b_0,\ldots,b_{21}\) in that order.  Their complete word list is given in
Table~\ref{tab:aq-R-basis}.

For a word starting at a vertex \(d\), record \(+1\) on a non-tree positive
edge, \(-1\) on its reverse, and zero on a tree edge.  Denote the resulting
column of twenty-two integers by \(\mathcal C_d(w)\).  For a loop at the identity
write \(\mathcal C(w)=\mathcal C_1(w)\).  Thus
\begin{equation}\label{eq:aq-R-basis-coordinates}
\mathcal C(b_i)=\mathbf e_i .
\end{equation}
These are abelianized Schreier coordinates.

For completeness, passage to profinite coordinates causes no additional
assumption about \(f\).  Tree rewriting proves that the discrete kernel
of the map from the abstract free group to \(D\) is free on \eqref{eq:aq-R-Schreier-basis}.
Its induced profinite topology is its full profinite topology: the core
in the free group of any subgroup of finite index in that kernel still
has finite index.  Its completion is therefore \(R\), and
\begin{equation}\label{eq:aq-R-abelianization}
R^{\mathrm{ab}}\simeq \widehat{\mathbb Z}^{22}.
\end{equation}
In particular every coordinate computation made with words extends
continuously to every element of \(R\).  One can equivalently reduce all
coordinates modulo nine and use the finite Schreier rewriting map.

Let \(D_d\) be the matrix whose \(i\)-th column is \(\mathcal C_d(b_i)\).
It is the action of conjugation by \(t_d\) on \(R^{\mathrm{ab}}\); changing a lift
of \(d\) changes that conjugation only by an inner automorphism of \(R\).
Consequently
\begin{equation}\label{eq:aq-deck-representation}
D_d D_e=D_{de}.
\end{equation}
Consider the explicit row
\begin{equation}\label{eq:aq-U-row}
U=(3,-1,0,0,0,0,1,0,0,1,2,0,-1,-3,1,0,-1,0,-2,0,1,2).
\end{equation}
Rewriting each \(b_i\) in the eight generators of
\eqref{eq:aq-K-basis} gives exactly the values in \(U\).  For instance,
\(b_0=x^3\) has value three, while the word \(Bx^{-1}\) has value minus
one.  The resulting identity is
\begin{equation}\label{eq:aq-u-on-R}
u(r_0)=U\mathcal C(r_0)\quad(r_0\in R).
\end{equation}
It follows first on words by Schreier rewriting and then on \(R\) by
continuity.  Its normalization is fixed by the six peripheral relations
\eqref{eq:aq-six-peripheral-relations}; no automorphism hypothesis is
used in this computation.

\subsection{The affine congruence, including the multiplier}
\label{subsec:aq-affine-congruence}

The decisive calculation retains the multiplier parameter.

\begin{lemma}[Uniform affine congruence]\label{lem:aq-affine-congruence}
Let \(\lambda=1+6n\) with \(n\in\widehat{\mathbb Z}\), let \(f\in F'\), and suppose
that the two-cycle and hexagon identities
\eqref{eq:aq-two-cycle}--\eqref{eq:aq-hexagon} hold with \(m=3n\).  Write
\[
 q(f)=r^a,\qquad 0\leq a\leq5,\qquad e=a+1\in\mathbb F_7^\times.
\]
Put
\begin{equation}\label{eq:aq-affine-word}
d=yx^{-1}f x^\lambda f^{-1}y^{-\lambda}f.
\end{equation}
Then \(d\in R\), and
\begin{equation}\label{eq:aq-affine-congruence}
u(d)\equiv (\lambda-1)+3\gamma_7(e)\pmod{9\widehat{\mathbb Z}}.
\end{equation}
No automorphism assumption is part of this lemma.
\end{lemma}
\sourcecredit{The sources for this section are \citet[\S2.6, Theorem~2.6.1]{C5ARibesSchreier2012};
\citet[\S\S3.2--3.3, Theorems~3.2.1 and 3.3.1, pp.~57--59]
{C5ARibesSteinberg2010};
\citet[\S1, author version 3.14, pp.~1--2, relations (I)--(III)]{NS2000};
\citet[\S3, Lemma~5 and the profinite corollary after Proposition~4,
pp.~334--338]{C5ALochakSchneps1994};
\citet[II.1.9, II.1.17, II.1.38--39 and II.4.2]{MilneCFT}. The local argument gives the stated consequence.}

\paragraph{Proof idea.}
Write \(f=C^ak\) with \(k\in R\cap F'\), and express \(k\) in
abelianized Schreier coordinates.  The two-cycle and hexagon relations
give forty-six affine integer constraints.  For each possible value of
\(q(f)\), a displayed integer row combination leaves a multiple of nine
equal to the claimed difference.

\begin{proof}\proofanchor{lem:aq-affine-congruence:proof}

In \(D\), the exponents of \(x,y,z\) in the hexagon depend only on their
reductions modulo three.  In particular \(q(d)=1\) for every \(a\).
Write
\begin{equation}\label{eq:aq-f-decomposition}
f=C^a k,\qquad k\in R\cap F',\qquad v=\mathcal C(k)\in\widehat{\mathbb Z}^{22}.
\end{equation}
The two automorphisms
\begin{equation}\label{eq:aq-substitutions}
\sigma:(x,y)\mapsto(y,x),\qquad
 \tau:(x,y)\mapsto(y,z)
\end{equation}
preserve \(R\).  On \(D\) they send, respectively,
\begin{equation}\label{eq:aq-quotient-substitutions}
(r,s)\mapsto(r^{-1},rs),\qquad (r,s)\mapsto(r^2,rs).
\end{equation}
Thus they induce integer matrices \(S,T_\tau\) on \(R^{\mathrm{ab}}\), obtained by
substituting into the words \eqref{eq:aq-R-Schreier-basis}.  We have \(S^2=1\), \(T_\tau^3=1\).
The matrix \(P_0\) with two rows records the total exponents of \(x,y\)
in each word \eqref{eq:aq-R-Schreier-basis}; the hypothesis \(k\in F'\) says \(P_0v=0\).

The following fully specified word calculation defines the matrices
used in the certificate.  In a concatenation of known word blocks and
symbolic \(R\)-blocks, keep the current vertex \(d\).  A known word block
contributes its edge column \(\mathcal C_d\) and changes the vertex by its image
under \(q\).  A symbolic block with coordinate column \(M v\) contributes
\(D_d Mv\) and does not change the vertex.  Apply this rule to
\begin{equation}\label{eq:aq-affine-block-words}
\begin{split}
 &\sigma(C^a)\,\sigma(k)\,C^a k,\\
 &\tau^2(C^a)\,\tau^2(k)\,z^{3n}\,
   \tau(C^a)\,\tau(k)\,y^{3n}\,C^a k\,x^{3n},\\
 &t_0^{-1}C^a k\,x^{1+6n}\,k^{-1}C^{-a}\,
   y^{-1-6n}C^a k.
 \end{split}
\end{equation}
The first two expressions are the left sides of
\eqref{eq:aq-two-cycle} and \eqref{eq:aq-hexagon}.
Their coordinate equations together with \(P_0v=0\) have the form
\begin{equation}\label{eq:aq-affine-relations}
E_a v=b_a+n\,b_a',
\end{equation}
with \(46\) rows.  The last expression, evaluated by \(U\), has the form
\begin{equation}\label{eq:aq-affine-u}
u(d)=H_a v+h_a+n\,h_a'.
\end{equation}
All coefficients in \eqref{eq:aq-affine-relations}--\eqref{eq:aq-affine-u} are integers.  They are affine in \(n\)
because each of \(x^3,y^3,z^3\) lies in \(R\), so its coordinate column
at a fixed vertex scales by its exponent.  This proves affineness for every \(n\in\widehat{\mathbb Z}\).

Use the representatives \(0,1,2\) of \(\gamma_7\) when forming
integer rows, and set
\begin{equation}\label{eq:aq-certificate-matrix}
M_a=(E_a\mid-b_a'\mid-b_a),\qquad
 w_a=(H_a,\ h_a'-6,\ h_a-3\gamma_7(a+1)).
\end{equation}
Order the \(46\) rows as the \(22\) two-cycle coordinates, the \(22\)
hexagon coordinates, then the total \(x\)- and \(y\)-exponent equations.
Subsection~\ref{subsec:aq-certificates} supplies explicit rows \(L_a\) with coefficients in
\(\{0,\ldots,8\}\).  Substitution of \eqref{eq:aq-R-Schreier-basis}, \eqref{eq:aq-U-row}, and \eqref{eq:aq-substitutions}--\eqref{eq:aq-affine-block-words} gives the
six integer identities
\begin{equation}\label{eq:aq-integer-certificates}
w_a=L_aM_a+9W_a,\qquad W_a\in\mathbb Z^{24},
 \qquad a=0,1,\ldots,5.
\end{equation}
The rows \(W_a\), as well as the sparse rows \(L_a\), are printed there.  Thus \eqref{eq:aq-integer-certificates} is an explicit integer certificate, not a search
over possible \(f\)'s.

Apply \eqref{eq:aq-integer-certificates} to the column \((v,n,1)^t\).
Equation \eqref{eq:aq-affine-relations} makes \(M_a(v,n,1)^t=0\), and the remaining equality is
\begin{equation}\label{eq:aq-certificate-conclusion}
u(d)-6n-3\gamma_7(a+1)=9W_a(v,n,1)^t.
\end{equation}
This is \eqref{eq:aq-affine-congruence}.  Every map used in the calculation is a continuous
homomorphism on an open subgroup, or a translate of one.  Thus the
calculation applies to arbitrary profinite \(k,n\), with no assumption
that the profinite solutions of the two identities are limits of
discrete solutions of those identities.
\end{proof}

\begin{theorem}[The uniform order-nine congruence]\label{thm:aq-f61-order-nine}
Let \(f\in R\cap F'\) satisfy the exact identities
\[
 f(y,x)f(x,y)=1,\qquad
 f(z,x)f(y,z)f(x,y)=1.
\]
Then
\[
 h=yx^{-1}f x f^{-1}y^{-1}f\in R,
 \qquad u(h)\in9\widehat{\mathbb Z}.
\]
No assumption that \(f\) defines an automorphism is required.
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-affine-congruence}, with their source credits.}

\paragraph{Proof idea.}
Specialize the affine congruence to multiplier one and trivial
image under \(q\).  This uses the two given identities directly and
requires no group action attached to \(f\).

\begin{proof}\proofanchor{thm:aq-f61-order-nine:proof}

Since \(q(f)=1\), direct multiplication in \(D\) gives \(q(h)=1\).
Take \(a=0\), \(n=0\), and \(\lambda=1\) in Lemma \ref{lem:aq-affine-congruence}.
The hexagon then has zero exponent, and
\(\gamma_7(1)=0\).  Equation \eqref{eq:aq-certificate-conclusion} therefore gives \(u(h)\in9\widehat{\mathbb Z}\).
This argument never constructs or assumes an automorphism from \(f\).
\end{proof}

\subsection{A crossed homomorphism}
\label{subsec:aq-crossed-character}

Let
\[
 H=\{g\in G:\lambda_g\equiv1\pmod3\}.
\]
For \(g\in H\), write \(q(f_g)=r^{a_g}\) and set
\begin{equation}\label{eq:aq-e-character}
e(g)=1+a_g\pmod7.
\end{equation}
From \eqref{eq:aq-GT-action},
\begin{equation}\label{eq:aq-quotient-action}
q\Phi_g(x)=s,\qquad q\Phi_g(y)=r^{1+a_g}s.
\end{equation}
Since \(\Phi_g\) is an automorphism, \(q\Phi_g\) is onto, and consequently
\(e(g)\ne0\).  The automorphism
\[
 \psi_e:D\longrightarrow D,\qquad r\mapsto r^e,\quad s\mapsto s
\]
therefore satisfies \(q\Phi_g=\psi_{e(g)}q\).
This proves that \(R\) and \(K\) are preserved by every \(g\in H\).
Composition also proves that \(e:H\to\mathbb F_7^\times\) is a character.
Equivalently, composing \eqref{eq:aq-GT-action} gives
\begin{equation}\label{eq:aq-f-composition}
f_{gh}=f_g\,\Phi_g(f_h),\qquad
 1+a_{gh}=(1+a_g)(1+a_h)\pmod7.
\end{equation}

Put
\begin{equation}\label{eq:aq-d-cocycle}
d_g=t_0^{-1}f_g\Phi_g(t_0)
     =yx^{-1}f_g x^{\lambda_g}f_g^{-1}y^{-\lambda_g}f_g\in R.
\end{equation}
Formula \eqref{eq:aq-peripheral-conjugator} and
\(\Phi_g(K)=K\) show that \(\Phi_g\) preserves the closed normal subgroup
generated by the six peripheral loops of length three.  Here is the
group-theoretic reason.  For a peripheral element \(a\) and a path \(v\),
the integer \(e\) in a loop \(v a^e v^{-1}\in K\) is the orbit length
of \(a\) on the right coset \(Kv\).  Applying \(\Phi_g\) replaces \(a\)
by a conjugate of \(a^{\lambda_g}\) and permutes the cosets of \(K\).
Since \(\lambda_g\) is a unit, the orbit length remains \(e\); the image
of a length-three loop is consequently a \(K\)-conjugate of a unit power
of another such loop.  The same reasoning applies to \(\Phi_g^{-1}\).
Thus the indicated closed normal subgroup is preserved in both
directions, and \(\Phi_g\) induces an automorphism of \(Q\).  Moreover
\begin{equation}\label{eq:aq-action-on-AB}
\Phi_g(A)=A^{\lambda_g},\qquad
 \Phi_g(B)=d_g^{-1}B^{\lambda_g}d_g.
\end{equation}
Using the basis proved in \eqref{eq:aq-Q-abelianization}, \eqref{eq:aq-action-on-AB} yields
\begin{equation}\label{eq:aq-u-weight}
u(\Phi_g(k))=\lambda_g u(k)\quad(k\in K).
\end{equation}

Equations \eqref{eq:aq-f-composition}--\eqref{eq:aq-d-cocycle} give an exact identity in \(K\):
\begin{equation}\label{eq:aq-d-composition}
d_{gh}=d_g\,\Phi_g(d_h).
\end{equation}
Consequently \(v(g)=u(d_g)\) is a crossed homomorphism with weight
\(\lambda\):
\begin{equation}\label{eq:aq-v-weight}
v(gh)=v(g)+\lambda_gv(h).
\end{equation}
The congruence of Lemma \ref{lem:aq-affine-congruence} applies, because every unit
\(\lambda_g\equiv1\pmod3\) belongs to \(1+6\widehat{\mathbb Z}\).  It says
\begin{equation}\label{eq:aq-v-congruence}
v(g)-(\lambda_g-1)\equiv3\gamma_7(e(g))\pmod{9\widehat{\mathbb Z}}.
\end{equation}
Multiplication by three is injective on \(\widehat{\mathbb Z}\), and its image is the
kernel of reduction modulo three.  Therefore
\begin{equation}\label{eq:aq-rho-definition}
\rho(g)=\frac{v(g)-(\lambda_g-1)}3\in\widehat{\mathbb Z}
\end{equation}
is well defined and continuous.  Both terms in the numerator satisfy
\eqref{eq:aq-v-weight}, so
\begin{equation}\label{eq:aq-rho-weight}
\rho(gh)=\rho(g)+\lambda_g\rho(h),\qquad
 \rho(g)\bmod3=\gamma_7(e(g)).
\end{equation}
The multiplier terms in the affine congruence are essential for
this lifting construction.

\subsection{The conjugate finite character and the determinant}
\label{subsec:aq-orientation}

We next relate \(e\) to the prescribed multiplier character.  This step
uses a cyclic cover of degree three.

Let \(N\) be the kernel of \(F\to\mathbb Z/3\) sending both \(x,y\) to
one.  Its Schreier basis is
\begin{equation}\label{eq:aq-cyclic-cover-basis}
a=x^3,\quad b=yx^{-1},\quad c=xyx^{-2},\quad d=x^2y.
\end{equation}
Direct rewriting gives
\begin{equation}\label{eq:aq-cyclic-cover-boundaries}
y^3=bcd=:p,\qquad z^3=(cabd)^{-1}=:q_0.
\end{equation}
Killing \(a,p,q_0\) eliminates \(a,d\) and leaves \([c,b]=1\).
Hence the compact quotient is
\begin{equation}\label{eq:aq-cyclic-compact-quotient}
N/\overline{\langle\!\langle a,p,q_0\rangle\!\rangle}
 \simeq \widehat{\mathbb Z}^2,
\end{equation}
with basis \(b,c\).  This identification follows from the displayed
presentation and requires no genus-one GT action theorem.

Conjugation by \(x\) acts on \eqref{eq:aq-cyclic-compact-quotient} as
\begin{equation}\label{eq:aq-J-matrix}
J=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},
 \qquad J^3=1.
\end{equation}
Every \(g\in G\) preserves \(N\), since its induced action on the defining
\(\mathbb Z/3\)-quotient is multiplication by \(\lambda_g\bmod3\).
It preserves the three peripheral conjugacy classes in \(N\) with
power \(\lambda_g\).  To see that the conjugating elements can be taken
in \(N\), note that each of \(x,y,z\) generates \(F/N\): a conjugating
element of \(F\) can be multiplied by a suitable power of that peripheral
element to lie in \(N\), without changing the conjugation.
Thus \(g\) acts on \eqref{eq:aq-cyclic-compact-quotient}.  Denote its reduction modulo seven by
\[
 M_g\in\operatorname{GL}_2(\mathbb F_7).
\]
For \(g\in H\), conjugating by \(\Phi_g(x)=x^{\lambda_g}\) gives
\begin{equation}\label{eq:aq-M-commutes-J}
M_g J=J M_g.
\end{equation}

\begin{lemma}[Orientation determinant]\label{lem:aq-orientation-determinant}
For every \(g\in G\),
\begin{equation}\label{eq:aq-orientation-determinant}
\det M_g=\lambda_g\pmod7.
\end{equation}
\end{lemma}

\paragraph{Proof idea.}
Centralize the three boundary elements in the class-two,
exponent-seven quotient of the cyclic cover.  Their product determines
a nontrivial commutator.  The boundary-power rule computes its image
with exponent \(\lambda_g\), while bilinearity computes the same image
with exponent \(\det M_g\).

\begin{proof}\proofanchor{lem:aq-orientation-determinant:proof}

Take the class-two exponent-seven quotient of \(N\) in which the three
peripheral elements \(a,p,q_0\) are central.  This quotient is preserved
by \(g\), by the preceding peripheral-conjugacy property.
The presentation \eqref{eq:aq-cyclic-cover-boundaries} gives
\begin{equation}\label{eq:aq-class-two-boundaries}
d=c^{-1}b^{-1}p,\qquad q_0=(ap[c,b])^{-1}.
\end{equation}
The commutator \([c,b]\) is nontrivial of order seven in this quotient.
For example a concrete model has coordinates
\((B,C,K,A,P)\in\mathbb F_7^5\) and product
\begin{equation}\label{eq:aq-class-two-model}
(B,C,K,A,P)(B',C',K',A',P')
 =(B+B',C+C',K+K'+CB',A+A',P+P').
\end{equation}
The bilinearity of \(CB'\) proves associativity, and every seventh
power is trivial because both \(7\) and \(\binom72\) vanish in
\(\mathbb F_7\).  Send \(b,c,a,p\) to the first, second, fourth and
fifth coordinate unit vectors, respectively, and set
\(d=c^{-1}b^{-1}p\).  The elements \(a,p,q_0\) are central in this
model, so it is an image of the indicated quotient of \(N\).
The third coordinate of \([c,b]\) is one, proving that this commutator
has order seven in the universal quotient as well.

Because \(a,p,q_0\) are central, their images under \(g\) are exactly
their \(\lambda_g\)-th powers.  Applying \(g\) to \eqref{eq:aq-class-two-boundaries} therefore sends
\([c,b]\) to \([c,b]^{\lambda_g}\).  On the other hand, commutators in
any class-two group of exponent seven give
\begin{equation}\label{eq:aq-commutator-determinant}
[\Phi_g(c),\Phi_g(b)]=[c,b]^{\det M_g}.
\end{equation}
This follows by expanding the two columns of \(M_g\); any central
components disappear from the commutator.  Since \([c,b]\) has order
seven, \eqref{eq:aq-orientation-determinant} follows.
\end{proof}

The element
\begin{equation}\label{eq:aq-involution}
j=(-1,1)\in G
\end{equation}
is an involution.  Its automorphism inverts both generators; its
two-cycle and pentagon relations are trivial, and its hexagon is
\(z^{-1}y^{-1}x^{-1}=1\).  Its multiplier is \(-1\), so \(G=H\rtimes
\langle j\rangle\).  Write
\begin{equation}\label{eq:aq-conjugate-character}
e^j(g)=e(jgj)\quad(g\in H).
\end{equation}
The reduction of \(q|_N\) on \eqref{eq:aq-cyclic-compact-quotient} is the row
\begin{equation}\label{eq:aq-eigenrow}
\ell=(1,2),\qquad \ell J=2\ell,
\end{equation}
since \(q(b)=r\) and \(q(c)=r^2\).
By \eqref{eq:aq-quotient-action} we have \(\ell M_g=e(g)\ell\).

On \eqref{eq:aq-cyclic-compact-quotient}, simultaneous inversion of \(x,y\) has matrix
\begin{equation}\label{eq:aq-P-matrix}
P=\begin{pmatrix}1&0\\1&-1\end{pmatrix},
 \quad P^2=1,\quad PJP=J^{-1}.
\end{equation}
Indeed it sends \(b\) to \(b+c\) and \(c\) to \(-c\).
It follows that \(\ell P\) is a nonzero eigenrow of \(J\) of eigenvalue
four.  Since two and four are distinct in \(\mathbb F_7\), the two rows
\(\ell,\ell P\) are independent.  Also
\begin{equation}\label{eq:aq-conjugate-eigenrow}
\ell P M_g=e^j(g)\ell P.
\end{equation}
Equations \eqref{eq:aq-orientation-determinant}, \eqref{eq:aq-eigenrow}, and \eqref{eq:aq-conjugate-eigenrow} now give
\begin{equation}\label{eq:aq-norm-relation}
e(g)e^j(g)=\det M_g=\lambda_g\pmod7,
 \qquad g\in H.
\end{equation}
This is the precise norm relation needed below.

\subsection{A lift and an explicit primitive on the full group}
\label{subsec:aq-full-primitive}

On \(H\), define
\begin{equation}\label{eq:aq-symmetrized-lift}
\mathcal T_H(g)=\rho(g)+\rho(jgj).
\end{equation}
Conjugation by \(j\) preserves \(\lambda_g\), so \eqref{eq:aq-rho-weight} implies that
\(\mathcal T_H\) is a crossed homomorphism with weight \(\lambda\).
It is invariant under \(g\mapsto jgj\).  By \eqref{eq:aq-rho-weight} and \eqref{eq:aq-norm-relation},
\begin{equation}\label{eq:aq-symmetrized-reduction}
\begin{aligned}
 \mathcal T_H(g)\bmod3
 &=\gamma_7(e(g))+\gamma_7(e^j(g))\\
 &=\gamma_7(\lambda_g).
\end{aligned}
\end{equation}

For \(g\in G\), let \(\epsilon(g)\in\{0,1\}\) be defined by
\(\lambda_g\bmod3=(-1)^{\epsilon(g)}\), and put
\begin{equation}\label{eq:aq-full-extension}
h(g)=g j^{\epsilon(g)}\in H,\qquad
 \kappa(g)=(-1)^{\epsilon(g)}\lambda_g,\qquad
 \mathcal T(g)=\mathcal T_H(h(g)).
\end{equation}
The function \(\kappa:G\to\widehat{\mathbb Z}^\times\) is a character and
\(\kappa(g)\equiv1\pmod3\).  Writing \(g=h j^\epsilon\) and using the
\(j\)-invariance of \(\mathcal T_H\) verifies directly that
\begin{equation}\label{eq:aq-full-crossed-law}
\mathcal T(gg')=\mathcal T(g)+\kappa(g)\mathcal T(g').
\end{equation}
All these maps are continuous and define the lift on the full group.

The chosen normalizations give
\(\gamma_0(-1)=\gamma_7(-1)=0\), \(\gamma_0(4)=1\), and
\(\gamma_7(2)=1\).  They give
\begin{equation}\label{eq:aq-full-reductions}
\kappa(g)\equiv 4^{\gamma_0(\lambda_g)}
             \equiv 1+3\gamma_0(\lambda_g)\pmod9,\qquad
 \mathcal T(g)\bmod3=\gamma_7(\lambda_g).
\end{equation}
Set \(a(g)=\gamma_0(\lambda_g)\) and \(b(g)=\gamma_7(\lambda_g)\).
Choose their representatives \(\overline b(g)\in\{0,1,2\}\), and choose
the representative \(\widetilde{\mathcal T}(g)\in\{0,\ldots,8\}\) of \(\mathcal T(g)\bmod9\).
Define the continuous \(\mathbb F_3\)-valued one-cochain
\begin{equation}\label{eq:aq-primitive-definition}
\zeta(g)=\frac{\overline b(g)-\widetilde{\mathcal T}(g)}3\pmod3.
\end{equation}
The numerator is divisible by three, and changing a representative of
\(\widetilde{\mathcal T}\) by nine does not change \eqref{eq:aq-primitive-definition}.

The Bockstein from \eqref{eq:aq-Bockstein-sequence} is represented by
\begin{equation}\label{eq:aq-Bockstein-cocycle}
(\beta b)(g,g')
 =\frac{\overline b(g)+\overline b(g')-
              \overline{b(gg')}}3\pmod3.
\end{equation}
Indeed \eqref{eq:aq-Bockstein-cocycle} is precisely the coboundary of the indicated lift to the
trivial module \(\mathbb Z/9\), divided by three.
Equations \eqref{eq:aq-full-crossed-law}--\eqref{eq:aq-full-reductions} give
\begin{equation}\label{eq:aq-full-mod-nine-law}
\widetilde{\mathcal T}(gg')
 \equiv \widetilde{\mathcal T}(g)+\widetilde{\mathcal T}(g')
              +3a(g)\overline b(g')\pmod9.
\end{equation}
Substituting \eqref{eq:aq-full-mod-nine-law} into the coboundary of \eqref{eq:aq-primitive-definition}, with convention \eqref{eq:aq-cochain-conventions},
shows
\begin{equation}\label{eq:aq-primitive-coboundary}
(\delta\zeta)(g,g')
 =a(g)b(g')+
   \frac{\overline b(g)+\overline b(g')-
              \overline{b(gg')}}3
 \pmod3.
\end{equation}
Thus \(\delta\zeta=a\smile b+\beta b\) as actual continuous cochains.

\begin{theorem}[Vanishing of the specific inflation class]\label{thm:aq-f61-inflation}
For the full group \(G=\widehat{\mathrm{GT}}\) and the characters defined above,
\begin{equation}\label{eq:aq-specific-inflation-vanishes}
\lambda^*(\gamma_0\smile\gamma_7+\beta(\gamma_7))=0
 \quad\text{in }H^2_{\mathrm{cts}}(G,\mathbb F_3).
\end{equation}
\end{theorem}

\paragraph{Proof idea.}
The affine congruence lifts the finite character \(e\) on the
index-two subgroup.  The determinant identifies the product of \(e\)
and its conjugate with the multiplier modulo seven.  Their symmetrized
lift extends to the full group with the sign-corrected multiplier;
its deviation from the standard residue lift is an explicit primitive
of the cup product plus Bockstein cocycle.

\begin{proof}\proofanchor{thm:aq-f61-inflation:proof}

The cochain in \eqref{eq:aq-primitive-definition} has precisely the inflated cocycle as its
coboundary by \eqref{eq:aq-primitive-coboundary}.  All constructions were made for every \(g\in G\)
and are continuous.  This proves \eqref{eq:aq-specific-inflation-vanishes}.
\end{proof}

\subsection{Changing the averaged coordinate}
\label{subsec:aq-average-normalization}

Consider the divided coordinate
\[
 \rho_\eta(g)=
 \frac{v_3(g)-\eta(\lambda_3(g)-1)}3
 \quad(g\in H),\qquad \eta\in\mathbb Z_3,
\]
where the subscript \(3\) denotes the \(3\)-adic projection.
It is a continuous crossed homomorphism of weight \(\lambda_3\).
Average its two conjugates on \(H\), and extend with value zero on \(j\):
\[
 \mathcal B_\eta(g)=\frac{\rho_\eta(g)+\rho_\eta(jgj)}2
 \quad(g\in H),\qquad
 \mathcal B_\eta(hj^\epsilon)=\mathcal B_\eta(h).
\]
Division by two is integral in \(\mathbb Z_3\). The extension has
weight \(\kappa_3\), by the same semidirect-product calculation as
\eqref{eq:aq-full-crossed-law}. Set
\[
 L_\kappa(g)=\frac{\kappa_3(g)-1}3 .
\]
This is a continuous crossed homomorphism of weight \(\kappa_3\);
it vanishes on \(j\).

\begin{lemma}[Renormalizing the averaged coordinate]
\label{lem:aq-average-normalization}
For every \(\eta\in\mathbb Z_3\), the \(3\)-adic projection of the
full-group lift satisfies the exact identity
\begin{equation}\label{eq:aq-average-correction}
 \mathcal T_3=2\mathcal B_\eta-2(1-\eta)L_\kappa .
\end{equation}
In particular the right side is independent of \(\eta\), and its
reduction modulo three is \(\gamma_7\circ\lambda\).
\end{lemma}

\begin{proof}\proofanchor{lem:aq-average-normalization:proof}
On \(H\), both \(g\) and \(jgj\) have multiplier \(\lambda_3(g)\).
Substituting the definitions therefore gives
\[
\begin{aligned}
 2\mathcal B_\eta(g)-2(1-\eta)L_\kappa(g)
  &=\frac{v_3(g)+v_3(jgj)-2(\lambda_3(g)-1)}3\\
  &=\rho_3(g)+\rho_3(jgj)
   =\mathcal T_3(g).
\end{aligned}
\]
Both sides extend with value zero on \(j\) and weight \(\kappa_3\),
so the equality holds on \(G=H\rtimes\langle j\rangle\).
Its reduction is given by \eqref{eq:aq-full-reductions}.
\end{proof}

For comparison, the unmodified average has reduction
\[
 \mathcal B_\eta\bmod3
   =2\gamma_7\circ\lambda+(1-\eta)\gamma_0\circ\lambda .
\]
This follows from \eqref{eq:aq-average-correction}, since
\(L_\kappa\bmod3=\gamma_0\circ\lambda\).
The identity compares algebraic crossed homomorphisms in the fixed
marking. Identifying one of them with the Kummer cocycle of a specified
algebraic number additionally requires its tangential comparison.

\subsection{The finite integer certificates}\label{subsec:aq-certificates}
\paragraph{Tree representatives and Schreier basis.}
The following tables use precisely the order specified in the text.  An empty tree word is the identity.
\begin{longtable}{c l c l c l}
\caption{Tree representatives for the degree-twenty-one quotient.}\label{tab:aq-R-tree}\\
\((i,j)\)&\(t_{i,j}\)&\((i,j)\)&\(t_{i,j}\)&\((i,j)\)&\(t_{i,j}\)\\\hline
\((0, 0)\) & \(1\) & \((0, 1)\) & \(x\) & \((0, 2)\) & \(x^{-1}\)\\
\((1, 0)\) & \(yx^{-1}\) & \((1, 1)\) & \(y\) & \((1, 2)\) & \(yx\)\\
\((2, 0)\) & \(xyx\) & \((2, 1)\) & \(xyx^{-1}\) & \((2, 2)\) & \(xy\)\\
\((3, 0)\) & \(y^{-1}x\) & \((3, 1)\) & \(y^{-1}x^{-1}\) & \((3, 2)\) & \(y^{-1}\)\\
\((4, 0)\) & \(x^{-1}y\) & \((4, 1)\) & \(x^{-1}yx\) & \((4, 2)\) & \(yx^{-1}y^{-1}\)\\
\((5, 0)\) & \(yxy\) & \((5, 1)\) & \(x^{-1}y^{-1}\) & \((5, 2)\) & \(x^{-1}y^{-1}x\)\\
\((6, 0)\) & \(xy^{-1}\) & \((6, 1)\) & \(xy^{-1}x\) & \((6, 2)\) & \(xy^{-1}x^{-1}\)\\
\end{longtable}
\begin{longtable}{r l r l}
\caption{The twenty-two Schreier generators of \(R\).}\label{tab:aq-R-basis}\\
\(i\)&\(b_i\)&\(i\)&\(b_i\)\\\hline
0 & \(xxx\) & 11 & \(x^{-1}yyyx\)\\
1 & \(yx^{-1}yxy^{-1}x^{-1}\) & 12 & \(x^{-1}yxxyxy^{-1}\)\\
2 & \(yyy\) & 13 & \(x^{-1}yxyxyx^{-1}\)\\
3 & \(yxxxy^{-1}\) & 14 & \(yx^{-1}y^{-1}xy^{-1}x\)\\
4 & \(xyxxxy^{-1}x^{-1}\) & 15 & \(yxyxyx\)\\
5 & \(xyxyxy\) & 16 & \(yxyyx^{-1}yx^{-1}\)\\
6 & \(xyx^{-1}yyxy^{-1}\) & 17 & \(x^{-1}y^{-1}xxy^{-1}x^{-1}y^{-1}\)\\
7 & \(xyyyx^{-1}\) & 18 & \(x^{-1}y^{-1}xyx^{-1}y^{-1}x^{-1}\)\\
8 & \(y^{-1}xxxy\) & 19 & \(xy^{-1}xxxyx^{-1}\)\\
9 & \(y^{-1}xyx^{-1}y^{-1}x\) & 20 & \(xy^{-1}xyx^{-1}y^{-1}\)\\
10 & \(y^{-1}x^{-1}yx^{-1}yx\) & 21 & \(xy^{-1}x^{-1}yx^{-1}y\)\\
\end{longtable}
\paragraph{Sparse certificate rows.}
Rows and columns are numbered from zero.  In each pair \((i,c)\) below, entry \(i\) of \(L_a\) equals \(c\); every unlisted entry is zero.  In particular row \(44\) is the total \(x\)-exponent equation.  The normalization table is
\[
\begin{array}{c|rrrrrr}
e&1&2&3&4&5&6\\\hline
\gamma_7(e)&0&1&2&2&1&0
\end{array}
\]
\[
L_{0}:\quad\begin{gathered}(0,6),(1,3),(3,6),(4,6),(6,3),(14,3)\\(22,3),(23,3),(25,3),(29,6),(30,6),(44,4)\end{gathered}
\]
\[
L_{1}:\quad\begin{gathered}(0,6),(1,3),(3,3),(4,6),(5,3),(6,3)\\(10,3),(23,6),(27,6),(28,6),(29,3),(30,3)\\(44,4)\end{gathered}
\]
\[
L_{2}:\quad\begin{gathered}(2,3),(5,6),(6,6),(7,6),(16,6),(23,6)\\(24,6),(27,3),(29,3),(44,4)\end{gathered}
\]
\[
L_{3}:\quad\begin{gathered}(0,6),(1,3),(2,6),(4,3),(6,3),(9,3)\\(13,3),(22,6),(25,6),(31,3),(33,6),(44,4)\end{gathered}
\]
\[
L_{4}:\quad\begin{gathered}(1,6),(2,6),(5,3),(9,6),(10,6),(11,3)\\(15,6),(22,3),(23,6),(26,3),(28,6),(44,4)\end{gathered}
\]
\[
L_{5}:\quad\begin{gathered}(0,6),(3,6),(7,3),(11,6),(13,6),(22,6)\\(24,6),(25,3),(26,6),(44,4)\end{gathered}
\]
\paragraph{Integer quotient rows.}
The rows \(W_a\) below make equation \eqref{eq:aq-integer-certificates} an equality over \(\mathbb Z\), not just a congruence.  Each displayed row is split into three consecutive blocks of eight entries.
\[
W_{0}=\bigl(\begin{gathered}-2,-1,-1,-2,-2,-1,0,-2\\-3,0,0,0,-1,0,-1,0\\0,0,1,-1,0,1,-1,0\end{gathered}\bigr).
\]
\[
W_{1}=\bigl(\begin{gathered}-2,1,1,-3,-2,-3,-3,-1\\-1,0,1,0,-1,0,0,-2\\0,0,1,-1,0,0,-1,0\end{gathered}\bigr).
\]
\[
W_{2}=\bigl(\begin{gathered}-1,0,-1,-2,-2,-2,-1,-1\\-1,0,1,1,-2,-1,0,-1\\0,-1,0,-2,0,1,0,0\end{gathered}\bigr).
\]
\[
W_{3}=\bigl(\begin{gathered}-3,2,0,-2,-1,-2,-2,0\\-2,-1,0,-2,-3,0,1,-1\\2,0,2,-1,-2,0,-2,-2\end{gathered}\bigr).
\]
\[
W_{4}=\bigl(\begin{gathered}-1,0,-1,-2,-2,-3,-2,0\\-2,0,2,0,-2,-1,1,-1\\1,-1,0,-3,-1,1,0,0\end{gathered}\bigr).
\]
\[
W_{5}=\bigl(\begin{gathered}-2,1,0,-2,-2,-1,-1,-1\\-1,-1,-1,-1,-2,-1,1,-2\\0,0,1,-2,0,2,-1,1\end{gathered}\bigr).
\]
The constants in \eqref{eq:aq-affine-u}, with the coefficient of \(n\) written separately, are
\[
\begin{array}{c|rrrrrr}
a&0&1&2&3&4&5\\\hline
h_a&0&0&0&-3&0&-3\\
h_a^{\prime}&0&0&0&0&0&0
\end{array}
\]
The matrices \(E_a,H_a\) and the columns \(b_a,b_a^{\prime}\) are defined entry by entry by the finite edge-reading rule \eqref{eq:aq-affine-block-words}.  The tables above, the group law \eqref{eq:aq-D-product}, and the row \eqref{eq:aq-U-row} suffice to check every entry of \eqref{eq:aq-integer-certificates} without any unspecified choices.
\space
\section{Schreier coordinates and the arithmetic affine quotient}
\label{sec:aq-structural-quotients}

The coordinate law, the exact affine image and the marked abelian
decomposition occur in \cite[\S\S1 and~3]{C5AArithmeticQuotient2026}. We give their full arguments in the fixed
normalization. Ihara's arithmetic Kummer cocycle is used through the
comparison of Nakamura and Schneps. Kronecker--Weber, in Milne's
presentation, identifies the arithmetic abelianization. The parity
argument below supplies an explicit finite quotient of the full group.
The combined statement of Theorems~\ref{thm:aq-arithmetic-affine-quotient}
and~\ref{thm:aq-marked-abelian-quotient} carries
 .

The generator convention fixed in Section~\ref{sec:aq-order-nine-inflation}
also supplies a family of integral coordinates on the full profinite
Grothendieck--Teichm\"uller group. One of them restricts to the Kummer
cocycle of the positive roots of two. Its reduction modulo two is forced
by the hexagon on the whole group. The resulting affine quotient has an
exact arithmetic image, and its kernel isolates the remaining relative
part of the abelianization.

Throughout this section, $G=\widehat{\mathrm{GT}}$,
$F=\widehat F(x,y)$ and $z=(xy)^{-1}$ retain the convention of
\eqref{eq:aq-GT-action}--\eqref{eq:aq-GT-product}:
\begin{equation}\label{eq:aq-struct-action-product}
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g,\qquad
 f_{gg'}=f_g\Phi_g(f_{g'}).
\end{equation}
In particular $f_g\in F'$ and the two-cycle, hexagon and pentagon
relations remain part of the definition of $G$. Set
$\mathcal U=\widehat{\mathbb Z}^{\times}$. All homomorphisms and
cohomology are continuous, and commutator subgroups used in quotients
are closed. The symbols $H_{\mathbb Q}$, $K_{\mathrm{ar}}$,
$N_{\mathrm{ar}}$, $A_{\mathrm{ar}}$ and $B_{\mathrm{rel}}$ below
denote the arithmetic and relative objects of this section.

\subsection{Coordinates on cyclic covers}
\label{subsec:aq-struct-cyclic-coordinates}
For a positive integer $d$, define
\begin{equation}\label{eq:aq-struct-W-definition}
 \mathcal W_d=\ker(F\longrightarrow\mathbb Z/d,\quad x\mapsto1,\quad y\mapsto0).
\end{equation}
The finite-index Schreier theorem gives the free profinite basis
\begin{equation}\label{eq:aq-struct-W-basis}
 X_d=x^d,\qquad y_{d,j}=x^jyx^{-j}\quad(0\leq j<d);
\end{equation}
see \cite[\S2.6, Theorem~2.6.1, p.~10]{C5ARibesSchreier2012}
and \cite[Theorems~3.2.1 and 3.3.1, pp.~57--59]{C5ARibesSteinberg2010}.
Define the homomorphism $\ell_d:\mathcal W_d\to\widehat{\mathbb Z}$ by
\begin{equation}\label{eq:aq-struct-ell-definition}
 \ell_d(X_d)=0,\qquad \ell_d(y_{d,0})=1,\qquad
 \ell_d(y_{d,j})=0\quad(1\leq j<d),
\end{equation}
and put
\begin{equation}\label{eq:aq-struct-rho-definition}
 \rho_d(g)=\ell_d(f_g).
\end{equation}
This is defined because $F'\subset\mathcal W_d$. In particular the sign
of $\rho_2$ is fixed by $\ell_2(y)=1$. The notation
$\widehat{\mathbb Z}(1)$ denotes the additive group on which $g$ acts
by multiplication by $\lambda_g$. Define the closed set
\begin{equation}\label{eq:aq-struct-joint-kernel}
 N_{\mathrm{ar}}=\{g\in G:\lambda_g=1,\ \rho_2(g)=0\}.
\end{equation}
Its subgroup assertions follow below.

\begin{proposition}[The full Schreier coordinate law]
\label{prop:aq-schreier-coordinate-law}
\label{lem-aq-ihara-cocycle}
For every positive integer $d$ and all $g,g'\in G$,
\begin{equation}\label{eq:aq-struct-stated-crossed-law}
 \rho_d(gg')=\rho_d(g)+\lambda_g\rho_d(g').
\end{equation}
Thus $\rho_d$ is a continuous one-cocycle with values in
$\widehat{\mathbb Z}(1)$. For every $n\in N_{\mathrm{ar}}$,
\begin{equation}\label{eq:aq-struct-stated-conjugation}
 \rho_d(gng^{-1})=\lambda_g\rho_d(n).
\end{equation}
\end{proposition}
\sourcecredit{The source interfaces for this section are \citet[\S\S1 and~3 and Lemma~6.1]{C5AArithmeticQuotient2026};
\citet[\S2.6, Theorem~2.6.1, p.~10]{C5ARibesSchreier2012};
\citet[Theorems~3.2.1 and 3.3.1, pp.~57--59]{C5ARibesSteinberg2010}. The local argument gives the stated consequence.}

\paragraph{Proof idea.}
The action sends each peripheral Schreier generator to a conjugate of
the $\lambda_g$-th power of the generator with index $j\lambda_g\bmod d$.
A unit permutes these indices and preserves the zero index. The selected
coordinate therefore has weight $\lambda$, and the group law supplies
the cocycle identity.

\begin{proof}\proofanchor{prop:aq-schreier-coordinate-law:proof}
Fix $d\geq1$. Let $\mathcal W_d$ and $\ell_d$ be as defined above, with
free profinite generators $X_d=x^d$ and $y_{d,j}=x^jyx^{-j}$ for $0\leq j<d$.
The map on $F^{\rm ab}=\widehat{\mathbb Z}^2$ induced by $\Phi_g$ is
multiplication by $\lambda_g$ on both coordinates. Since $\lambda_g$
is a unit modulo $d$, $\Phi_g$ preserves $\mathcal W_d$ in both directions.
We claim the identity of homomorphisms on the whole of $\mathcal W_d$
\begin{equation}\label{eq:aq-struct-coordinate-weight}
 \ell_d\circ\Phi_g=\lambda_g\ell_d.
\end{equation}
It suffices to check the free generators. On $X_d$ both sides are zero,
since $\Phi_g(X_d)=X_d^{\lambda_g}$. For $y_{d,j}$, choose the integer
$r\in\{0,\ldots,d-1\}$ congruent to $j\lambda_g$ modulo $d$ and put
$k=x^{j\lambda_g}f_g^{-1}x^{-r}$. Its $x$-exponent is zero modulo $d$,
so $k\in \mathcal W_d$. Direct multiplication gives
\[
 \Phi_g(y_{d,j})=ky_{d,r}^{\lambda_g}k^{-1}.
\]
The abelian-valued homomorphism $\ell_d$ is unchanged by conjugation
inside $\mathcal W_d$. Its value on this expression is
$\lambda_g\delta_{r,0}=\lambda_g\delta_{j,0}$, since multiplication
by the unit $\lambda_g$ permutes the residues modulo $d$. This proves
\eqref{eq:aq-struct-coordinate-weight} on the free profinite basis, hence
on the whole group by continuity and the universal property.

The given multiplication law $f_{gg'}=f_g\Phi_g(f_{g'})$ now gives
\begin{equation}\label{eq:aq-struct-crossed}
 \rho_d(gg')=\rho_d(g)+\lambda_g\rho_d(g').
\end{equation}
The function is continuous because the $f$-coordinate and $\ell_d$ are
continuous. Taking $g'=g^{-1}$ gives
$\rho_d(g^{-1})=-\lambda_g^{-1}\rho_d(g)$. Consequently, for any
$n$ with $\lambda_n=1$, not merely for those also in $\ker\rho_2$,
\[
 \begin{aligned}
 \rho_d(gng^{-1})
 &=\rho_d(g)+\lambda_g\rho_d(n)
       +\lambda_g\lambda_n\rho_d(g^{-1})\\
 &=\lambda_g\rho_d(n).
 \end{aligned}
\]
This proves the conjugation assertion on $N_{\mathrm{ar}}$.
For $d=1$, $\ell_1$ is the total $y$-exponent and vanishes on $F'$;
hence $\rho_1$ is identically zero on $G$.
\end{proof}

\subsection{The parity forced by the hexagon}
\label{subsec:aq-struct-parity}
For $u\in\mathcal U$, let $u_2$ be its $2$-adic component and define
\begin{equation}\label{eq:aq-struct-epsilon-definition}
 \epsilon_8(u)=
 \begin{cases}
 0,&u_2\equiv1,7\pmod8,\\
 1,&u_2\equiv3,5\pmod8.
 \end{cases}
\end{equation}

\begin{proposition}[Full-group parity of the two-cover coordinate]
\label{prop:aq-rho-two-parity}
For every $g\in G$,
\begin{equation}\label{eq:aq-struct-stated-parity}
 \rho_2(g)\bmod2=\epsilon_8(\lambda_g).
\end{equation}
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[\S1, pp.~1--2, and \S2, pp.~6--11]{NS2000};
\citet[(2.1) and the following convention paragraph, p.~7]{NS2000};
\citet[\S2.2 and its footnote, p.~100; conventions on pp.~98, 101]{C5AFurusho2003};
\citet[(2.4) and Lemma~2.3, pp.~9--10]{NS2000};
\citet[Proposition~5.8, Lemma~5.9 and Theorem~5.10, pp.~64--66]{C5AMilneFT2022};
\citet[I.4.16, pp.~49--50]{MilneCFT};
\citet[Theorem~7.13, p.~98]{C5AMilneFT2022}.}

\paragraph{Proof idea.}
A class-two quotient of order $32$ records $\ell_2(f)$ modulo two as
a central commutator exponent. The three evaluations of $f$ in the
hexagon have that same exponent. Their product reduces the assertion
to the four possible values of $(\lambda_g-1)/2$ modulo four.

\begin{proof}\proofanchor{prop:aq-rho-two-parity:proof}
We use the following explicit finite quotient. Let
\[
 P_{32}=(\mathbb Z/4)^2\times\mathbb F_2,
\]
with multiplication
\begin{equation}\label{eq:aq-struct-finite-product}
 (a,b,t)(a',b',t')
   =(a+a',b+b',t+t'+\bar a\bar b').
\end{equation}
Bars in the last coordinate mean reduction modulo two. The bilinear term
makes the multiplication associative: the two possible extra terms in a
triple product are both $\bar a\bar b'+\bar a\bar b''+
\bar a'\bar b''$. The identity is $(0,0,0)$ and the inverse is
$(-a,-b,-t+\bar a\bar b)$. Put
\[
 \mathsf{x}=(1,0,0),\quad \mathsf{y}=(0,1,0),\quad \mathsf{c}=(0,0,1),\quad \mathsf{z}=(\mathsf{x}\mathsf{y})^{-1}.
\]
Then $[\mathsf{x},\mathsf{y}]=\mathsf{c}$, $\mathsf{c}$ is central of order two, and every element has
fourth power one, because the third coordinate of a fourth power is
$4t+\binom42\bar a\bar b=0$. The presentation
\begin{equation}\label{eq:aq-struct-finite-presentation}
 \langle \mathsf{x},\mathsf{y},\mathsf{c}\mid \mathsf{x}^4=\mathsf{y}^4=\mathsf{c}^2=1, \mathsf{c}=[\mathsf{x},\mathsf{y}],
                   [\mathsf{x},\mathsf{c}]=[\mathsf{y},\mathsf{c}]=1\rangle
\end{equation}
is exactly $P_{32}$: these relations reduce every word to $\mathsf{x}^a\mathsf{y}^b\mathsf{c}^t$,
with at most $4\cdot4\cdot2$ choices, and the displayed group has
all 32 distinct such elements. In particular its commutator subgroup
is $\langle \mathsf{c}\rangle$.

Let $\pi:F\to P_{32}$ send $x,y$ to $\mathsf{x},\mathsf{y}$. For $f\in F'$ write
$\pi(f)=\mathsf{c}^{\alpha(f)}$, with $\alpha(f)\in\mathbb F_2$.
The image of $\mathcal W_2$ has even first coordinate, so its third-coordinate
map is additive by \eqref{eq:aq-struct-finite-product}. On its three
Schreier generators $x^2,y,xyx^{-1}$ this map has values $0,0,1$.
If $e_0,e_1$ denote the two $y$-coordinates in $\mathcal W_2^{\rm ab}$, it
therefore equals $e_1$ modulo two. On $F'$ the total $y$-exponent is
zero, hence $e_0+e_1=0$ in $\widehat{\mathbb Z}$. Since
$\ell_2=e_0$, this proves
\begin{equation}\label{eq:aq-struct-alpha-rho}
 \alpha(f)=\ell_2(f)\pmod2\qquad(f\in F').
\end{equation}
This identifies the finite central coordinate with the specified Schreier coordinate.

The commutator formula in $P_{32}$ is
\[
 [(a,b,t),(a',b',t')]=\mathsf{c}^{\bar a\bar b'-\bar a'\bar b}.
\]
Since $\mathsf{z}$ has first two coordinates $(-1,-1)$, it follows that
$[\mathsf{z},\mathsf{x}]=[\mathsf{y},\mathsf{z}]=\mathsf{c}$. The pairs $(\mathsf{z},\mathsf{x})$ and $(\mathsf{y},\mathsf{z})$ satisfy all relations
in \eqref{eq:aq-struct-finite-presentation}, and their substitutions
therefore define endomorphisms of $P_{32}$ fixing $\mathsf{c}$. Thus, for the same
$\alpha=\alpha(f_g)$,
\[
 \pi(f_g(z,x))=\pi(f_g(y,z))=\pi(f_g(x,y))=\mathsf{c}^\alpha.
\]
The hexagon \eqref{eq:aq-hexagon}, with $m=(\lambda_g-1)/2$, now becomes
\begin{equation}\label{eq:aq-struct-hex-finite}
 \mathsf{c}^{3\alpha}\mathsf{z}^m\mathsf{y}^m\mathsf{x}^m=1.
\end{equation}
In a group with $[\mathsf{x},\mathsf{y}]=\mathsf{c}$ central,
$(\mathsf{x}\mathsf{y})^m=\mathsf{x}^m\mathsf{y}^m\mathsf{c}^{-m(m-1)/2}$ for integral $m$. Therefore
\[
 \mathsf{z}^m\mathsf{y}^m\mathsf{x}^m=\mathsf{c}^{-m(m+1)/2}.
\]
Both sides depend only on $m\bmod4$: fourth powers are one, and
$\binom{m+5}{2}-\binom{m+1}{2}=4m+10$ is even. The same identity
therefore holds for every profinite $m$, by reduction modulo four.
Equation \eqref{eq:aq-struct-hex-finite} yields
\[
 \alpha=\frac{m(m+1)}2\pmod2.
\]
For $m\bmod4=0,1,2,3$ these values are respectively $0,1,1,0$.
Since $\lambda_g\bmod8=1+2m$, they are exactly
$\epsilon_8(\lambda_g)$. With \eqref{eq:aq-struct-alpha-rho}, this proves
\begin{equation}\label{eq:aq-struct-parity}
 \rho_2(g)\bmod2=\epsilon_8(\lambda_g)
 \qquad\hbox{for every }g\in G.
\end{equation}
The calculation uses the condition $f_g\in F'$ and the hexagon.
\end{proof}

\subsection{The arithmetic normalization and the exact affine image}
\label{subsec:aq-struct-arithmetic-image}
Fix $\overline{\mathbb Q}\subset\mathbb C$, coherent roots
$\zeta_n=\exp(2\pi i/n)$ and the coherent positive real roots $2^{1/n}$.
We use the standard continuous injective tangential homomorphism
\begin{equation}\label{eq:aq-struct-arithmetic-embedding}
 \iota:G_{\mathbb Q}\hookrightarrow G,\qquad
 H_{\mathbb Q}=\iota(G_{\mathbb Q}),
\end{equation}
in the fixed generator convention; its multiplier is the cyclotomic
character. The convention and arithmetic action are described in
\cite[\S1, pp.~1--2, and \S2, pp.~6--11]{NS2000}.
The image is closed, since $G_{\mathbb Q}$ is compact and $G$ is Hausdorff.
We identify $G_{\mathbb Q}$ with its image when evaluating $\rho_2$.

More precisely, we use the embedding of Nakamura and Schneps in
\cite[(2.1) and the following convention paragraph, p.~7]{NS2000}.
They relate its word to Ihara's convention by
\[
 f^{\mathrm{NS}}_\sigma(x,y)
       =f^{\mathrm{Ih}}_\sigma(x^{-1},y^{-1}).
\]
The automorphism inverting both free generators preserves $\mathcal W_2$
and changes $\ell_2$ to $-\ell_2$: on the ordered basis
$x^2,y,xyx^{-1}$ the transported coordinate has values $0,-1,0$.
Moreover $x^{-1}yx$ and $xyx^{-1}$ have the same class in
$\mathcal W_2^{\mathrm{ab}}$, since they are conjugate by $x^{-2}$.
Thus the coordinate map in Furusho's inverse-conjugate Schreier basis
is the same map, while the word to which it is applied must be
transported. Furusho's negative-exponent Kummer normalization and his
comparison $\rho_2=-\Psi_2^{(0)}$
\cite[\S2.2 and its footnote, p.~100; conventions on pp.~98, 101]{C5AFurusho2003}
are therefore compatible with the positive exponent below. The two
Galois words are not identified without the displayed transport.
The arithmetic normalization is
\begin{equation}\label{eq:aq-struct-positive-roots}
 \frac{\sigma(2^{1/n})}{2^{1/n}}
   =\zeta_n^{\rho_2(\sigma)\bmod n}
 \qquad(\sigma\in H_{\mathbb Q},\ n\geq1).
\end{equation}

The sign in this formula can be checked directly against the source.
In the profinite Blanchfield--Lyndon description used in
\cite[(2.4) and Lemma~2.3, pp.~9--10]{NS2000}, write
\[
 f_\sigma\equiv a^{\mathrm{BL}}_\sigma(\bar x,\bar y)*[x,y]
       \pmod{F''},
\]
where the coefficient lies in
$\widehat{\mathbb Z}[[F^{\mathrm{ab}}]]$ and $*$ is its conjugation
action. This module description is a classical input in that reference.
The restriction of $\ell_2$ to $F'$ kills $F''$. Conjugation by $y$
fixes it, because $y\in\mathcal W_2$. Conjugation by $x$ interchanges
the two $y$-coordinates in $\mathcal W_2^{\mathrm{ab}}$, up to inner
conjugation by $x^2$; their sum is zero on $F'$. It therefore negates
$\ell_2$ on $F'$. Finally $[x,y]=y_{2,1}y_{2,0}^{-1}$, so
$\ell_2([x,y])=-1$. Applying this functional to the displayed module
identity gives
\begin{equation}\label{eq:aq-struct-arithmetic-sign}
 \ell_2(f_\sigma)=-a^{\mathrm{BL}}_\sigma(-1,1).
\end{equation}
Lemma~2.3 of \cite{NS2000} identifies this last value with the
positive-root cocycle defined on p.~6. This is the arithmetic equality
\eqref{eq:aq-struct-positive-roots} in the prescribed Schreier
normalization. Proposition~2.4 of that reference gives its compatible
interpretation at the path from the tangential basepoint at zero to the midpoint $1/2$.

Put $K_{\mathrm{cyc}}=\mathbb Q(\mu_\infty)$. Cyclotomic theory gives
$\operatorname{Gal}(K_{\mathrm{cyc}}/\mathbb Q)\simeq\mathcal U$
through the action on roots of unity
\cite[Proposition~5.8, Lemma~5.9 and Theorem~5.10, pp.~64--66]{C5AMilneFT2022}.
Kronecker--Weber identifies $\mathbb Q^{\mathrm{ab}}$ with
$K_{\mathrm{cyc}}$ \cite[I.4.16, pp.~49--50]{MilneCFT}.
The infinite Galois correspondence
\cite[Theorem~7.13, p.~98]{C5AMilneFT2022} therefore supplies the
marked topological isomorphism
\begin{equation}\label{eq:aq-struct-marked-arithmetic}
 H_{\mathbb Q}^{\mathrm{ab}}
       \xrightarrow[\lambda]{\sim}\mathcal U.
\end{equation}
In particular $\lambda(H_{\mathbb Q})=\mathcal U$.

Define
\begin{equation}\label{eq:aq-struct-K2-definition}
 K_2=\mathbb Q(\mu_\infty,2^{1/\infty}),\qquad
 K_{\mathrm{ar}}=G_{K_2}\subset H_{\mathbb Q}.
\end{equation}
In the affine semidirect product use the multiplication
\begin{equation}\label{eq:aq-struct-affine-product}
 (u,t)(v,s)=(uv,t+us),
\end{equation}
and put
\begin{equation}\label{eq:aq-struct-affine-image-definition}
 A_{\mathrm{ar}}=
 \{(u,t)\in\mathcal U\ltimes\widehat{\mathbb Z}:
                 t\bmod2=\epsilon_8(u)\}.
\end{equation}

\begin{theorem}[The exact arithmetic affine quotient]
\label{thm:aq-arithmetic-affine-quotient}
\label{prop-aq-arithmetic-affine}
The set $N_{\mathrm{ar}}$ is a closed normal subgroup of $G$, and
$N_{\mathrm{ar}}\cap H_{\mathbb Q}=K_{\mathrm{ar}}$.
The homomorphism
\begin{equation}\label{eq:aq-struct-affine-map}
 \Theta_2=(\lambda,\rho_2):G\longrightarrow
                       \mathcal U\ltimes\widehat{\mathbb Z}
\end{equation}
has image exactly $A_{\mathrm{ar}}$, already attained on
$H_{\mathbb Q}$. There are canonical topological identifications
\begin{equation}\label{eq:aq-struct-stated-affine-quotients}
 G/N_{\mathrm{ar}}\simeq
 H_{\mathbb Q}/K_{\mathrm{ar}}\simeq
 \operatorname{Gal}(K_2/\mathbb Q)\simeq A_{\mathrm{ar}}.
\end{equation}
The map from $H_{\mathbb Q}/K_{\mathrm{ar}}$ to
$G/N_{\mathrm{ar}}$ is the one induced by inclusion. In particular,
\begin{equation}\label{eq:aq-struct-stated-NH}
 G=N_{\mathrm{ar}}H_{\mathbb Q}.
\end{equation}
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Theorem~3.10, pp.~37--38]{C5AMilneFT2022};
\citet[Theorem~3.17, pp.~39--40]{C5AMilneFT2022};
\citet[Proposition~1.16, pp.~12--13]{C5AMilneFT2022};
\citet[Theorem~7.13(d), p.~98]{C5AMilneFT2022};
\citet[Proposition~7.7, p.~96]{C5AMilneFT2022};
\citet[Theorem~7.13, p.~98]{C5AMilneFT2022}.
The component results used here are Proposition~\ref{prop:aq-schreier-coordinate-law}, Proposition~\ref{prop:aq-rho-two-parity}, with their source credits.}

\paragraph{Proof idea.}
Over the full cyclotomic field, the degree of the extension obtained by
adjoining $2^{1/n}$ is $n/\gcd(n,2)$. The only numbers $2^{1/m}$ with $m\geq1$
already in that field are $2$ and $\sqrt2$: any larger pure radical
would generate a real extension that is both normal and has nonreal
conjugates. The translation image is therefore exactly
$2\widehat{\mathbb Z}$. Cyclotomic surjectivity and the parity formula
supply every element of $A_{\mathrm{ar}}$.

\begin{proof}\proofanchor{thm:aq-arithmetic-affine-quotient:proof}
First, $\epsilon_8:\mathcal U\to\mathbb F_2$ is a continuous homomorphism:
it factors through $(\mathbb Z/8)^\times$, and its kernel there is
$\{1,7\}$. Units act trivially on $\widehat{\mathbb Z}/2$.
It follows directly from
$(u,t)(v,s)=(uv,t+us)$ that the prescribed set $A_{\mathrm{ar}}$ is a closed
subgroup of $\mathcal U\ltimes\widehat{\mathbb Z}$.
By Proposition~\ref{prop:aq-schreier-coordinate-law}, the continuous map
\[
 \Theta_2:G\longrightarrow \mathcal U\ltimes\widehat{\mathbb Z},
 \qquad g\longmapsto(\lambda_g,\rho_2(g))
\]
is a homomorphism. Its kernel is precisely the set $N_{\mathrm{ar}}$ defined in~\eqref{eq:aq-struct-joint-kernel}, so $N_{\mathrm{ar}}$ is now a closed normal subgroup. Proposition~\ref{prop:aq-rho-two-parity} proves
$\Theta_2(G)\subset A_{\mathrm{ar}}$.

Write $K_{\mathrm{cyc}}=\mathbb Q(\mu_\infty)$. We compute the radical
extension over this field explicitly. For $n\geq1$ let
$\alpha_n=2^{1/n}>0$. The extension
$K_{\mathrm{cyc}}(\alpha_n)/K_{\mathrm{cyc}}$ is finite Galois, because all
roots $\zeta_n^j\alpha_n$ already lie in it; the polynomial is separable in
characteristic zero \cite[Theorem~3.10, pp.~37--38]{C5AMilneFT2022}. The map taking an
automorphism to its quotient on $\alpha_n$ embeds its Galois group in
$\mu_n$; let the image order be $d_n\mid n$. This image is the
unique subgroup of $\mu_n$ of order $d_n$. Hence
$\alpha_n^{d_n}=2^{1/(n/d_n)}$ is fixed and belongs to $K_{\mathrm{cyc}}$
\cite[Theorem~3.17, pp.~39--40]{C5AMilneFT2022}.

We need the following elementary obstruction. If $2^{1/m}$ belongs to
$K_{\mathrm{cyc}}$, then $m\leq2$. Indeed, $T^m-2$ is Eisenstein at two,
so it is irreducible over $\mathbb Q$
\cite[Proposition~1.16, pp.~12--13]{C5AMilneFT2022}. The field
$\mathbb Q(2^{1/m})$ is contained in $\mathbb R$. Any finite subfield
of the abelian Galois extension $K_{\mathrm{cyc}}/\mathbb Q$ is itself
Galois over $\mathbb Q$
\cite[Theorem~7.13(d), p.~98]{C5AMilneFT2022}. For $m>2$, irreducibility would then put the
nonreal conjugate $\zeta_m2^{1/m}$ in this real field, a contradiction.
Conversely $2$ is rational and
$\sqrt2=\zeta_8+\zeta_8^{-1}\in K_{\mathrm{cyc}}$.
Applying the obstruction to $m=n/d_n$ shows that this integer is one
or two. If $n$ is odd only one is possible. If $n$ is even,
$\alpha_n^{n/2}=\sqrt2\in K_{\mathrm{cyc}}$ forces the image in $\mu_n$
to have order at most $n/2$, and the obstruction forces equality.
We have proved the exact degree formula
\begin{equation}\label{eq:aq-struct-radical-degree}
 [K_{\mathrm{cyc}}(2^{1/n}):K_{\mathrm{cyc}}]
       =\frac{n}{\gcd(n,2)}.
\end{equation}
This includes $n=1,2$.

By the arithmetic normalization~\eqref{eq:aq-struct-positive-roots}, the restriction of $\rho_2$
to $\ker(\lambda|_{H_{\mathbb Q}})=G_{K_{\mathrm{cyc}}}$ is the Kummer exponent on all
these coherent roots. Restriction surjectivity \cite[Proposition~7.7, p.~96]{C5AMilneFT2022} and \eqref{eq:aq-struct-radical-degree} show that its image modulo
$n$ is exactly the subgroup of $\mathbb Z/n$ generated by two.
The full image is compact, hence closed in $\widehat{\mathbb Z}$.
A closed subgroup is determined by all its reductions modulo $n$:
if an element lies in its closure, every basic congruence neighborhood
meets it, and conversely. Consequently
\begin{equation}\label{eq:aq-struct-translations}
 \rho_2(\ker(\lambda|_{H_{\mathbb Q}}))=2\widehat{\mathbb Z}.
\end{equation}
For clarity, the coordinate maps modulo $n$ used here are surjective
restrictions from $G_{K_{\mathrm{cyc}}}$ to the finite Galois extension in
\eqref{eq:aq-struct-radical-degree}; no choice of compatible finite
lifts is asserted without compactness.

Given $(u,t)\in A_{\mathrm{ar}}$, cyclotomic surjectivity supplies $h\in H_{\mathbb Q}$ with
$\lambda_h=u$. Put $t_0=\rho_2(h)$. By Proposition~\ref{prop:aq-rho-two-parity},
$t-t_0\in2\widehat{\mathbb Z}$. By
\eqref{eq:aq-struct-translations}, there is $h_0\in\ker(\lambda|_{H_{\mathbb Q}})$
with $\rho_2(h_0)=t-t_0$. Proposition~\ref{prop:aq-schreier-coordinate-law} gives
$\Theta_2(h_0h)=(u,t)$. We have proved
\begin{equation}\label{eq:aq-struct-exact-image}
 \Theta_2(H_{\mathbb Q})=\Theta_2(G)=A_{\mathrm{ar}}.
\end{equation}

An element of $H_{\mathbb Q}$ is in $N_{\mathrm{ar}}$ exactly when it fixes every root of unity
and every positive root $2^{1/n}$, by~\eqref{eq:aq-struct-positive-roots}.
Equivalently it fixes $K_2$. Thus $N_{\mathrm{ar}}\cap H_{\mathbb Q}=K_{\mathrm{ar}}$. The field $K_2$ is
Galois over $\mathbb Q$, since all conjugates of all its stated
generators lie in it. The infinite Galois correspondence
\cite[Theorem~7.13, p.~98]{C5AMilneFT2022} therefore gives
$H_{\mathbb Q}/K_{\mathrm{ar}}\simeq\operatorname{Gal}(K_2/\mathbb Q)$. The kernel and image
computations give, through the specified maps, the identifications
\[
 G/N_{\mathrm{ar}}\simeq H_{\mathbb Q}/K_{\mathrm{ar}}\simeq\operatorname{Gal}(K_2/\mathbb Q)\simeq A_{\mathrm{ar}}.
\]
Each is a topological isomorphism: the maps are continuous bijections
between compact groups and Hausdorff groups. The map $H_{\mathbb Q}/K_{\mathrm{ar}}\to G/N_{\mathrm{ar}}$
is precisely induced by inclusion, since both maps to $A_{\mathrm{ar}}$ are
restrictions of $\Theta_2$. For any $g\in G$, choose $h\in H_{\mathbb Q}$ with
$\Theta_2(h)=\Theta_2(g)$; then $gh^{-1}\in N_{\mathrm{ar}}$. Hence
\begin{equation}\label{eq:aq-struct-NH}
 G=N_{\mathrm{ar}}H_{\mathbb Q}.
\end{equation}
\end{proof}

\subsection{The marked relative abelian quotient}
\label{subsec:aq-struct-relative-abelianization}
Let
\begin{equation}\label{eq:aq-struct-relative-subgroup}
 C_{\mathrm{ar}}=
 \overline{\langle[g,n],k:\ g\in G,\ n\in N_{\mathrm{ar}},
                              \ k\in K_{\mathrm{ar}}\rangle}
       \subset N_{\mathrm{ar}}.
\end{equation}
For each prime $p$, with trivial coefficient action, set
\begin{equation}\label{eq:aq-struct-invariant-characters}
 \mathcal X_p=H^1_{\mathrm{cts}}(N_{\mathrm{ar}},\mathbb F_p)^G,
 \qquad
 r_p:\mathcal X_p\longrightarrow
                H^1_{\mathrm{cts}}(K_{\mathrm{ar}},\mathbb F_p),
\end{equation}
where $r_p$ is restriction and the superscript means invariance under
conjugation by $G$.

\begin{theorem}[The complete marked abelian decomposition]
\label{thm:aq-marked-abelian-quotient}
\label{prop-aq-abelian-splitting}
The subgroup $C_{\mathrm{ar}}$ is normal in $G$, and
$B_{\mathrm{rel}}=N_{\mathrm{ar}}/C_{\mathrm{ar}}$ is a profinite
abelian group. There is a canonical topological isomorphism
\begin{equation}\label{eq:aq-struct-stated-abelian-product}
 G^{\mathrm{ab}}\simeq\mathcal U\times B_{\mathrm{rel}}
\end{equation}
whose first projection is the multiplier. Moreover,
\begin{align}
 C_{\mathrm{ar}}&=N_{\mathrm{ar}}\cap\overline{[G,G]},
                 \label{eq:aq-struct-stated-commutator-intersection}\\
 B_{\mathrm{rel}}&\simeq
 \bigl(G/\overline{\langle\!\langle H_{\mathbb Q}
                                   \rangle\!\rangle}\bigr)^{\mathrm{ab}},
                 \label{eq:aq-struct-stated-normalclosure}
\end{align}
where the double brackets mean closed normal closure. For every prime
$p$ there are canonical identifications
\begin{align}
 \ker r_p&\simeq
       \operatorname{Hom}_{\mathrm{cts}}(B_{\mathrm{rel}},\mathbb F_p),
                  \label{eq:aq-struct-stated-character-kernel}\\
 H^1_{\mathrm{cts}}(G,\mathbb F_p)
   &\simeq\lambda^*H^1_{\mathrm{cts}}(\mathcal U,\mathbb F_p)
                         \oplus\ker r_p.
                  \label{eq:aq-struct-stated-character-splitting}
\end{align}
Thus $\ker r_p=0$ if and only if every continuous
$\mathbb F_p$-character of $G$ factors through $\lambda$.
Finally, the following conditions are equivalent:
\begin{enumerate}
 \item\label{cl:aq-struct-marked-isomorphism}
 the specified map $G^{\mathrm{ab}}\xrightarrow{\lambda}\mathcal U$
 is a topological isomorphism;
 \item\label{cl:aq-struct-kernel-in-derived}
 $N_{\mathrm{ar}}\subset\overline{[G,G]}$;
 \item\label{cl:aq-struct-all-character-kernels}
 $\ker r_p=0$ for every prime $p$.
\end{enumerate}
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[II.1.9 and II.4.2]{MilneCFT}.}

\paragraph{Proof idea.}
Write each element as $nh$ with $n\in N_{\mathrm{ar}}$ and
$h\in H_{\mathbb Q}$. Modulo $C_{\mathrm{ar}}$, the class of $n$
is independent of this decomposition and defines a continuous
homomorphism that kills the arithmetic subgroup. Combining it with the
multiplier identifies the closed commutator kernel. Characters of the
relative factor are exactly the invariant characters of $N_{\mathrm{ar}}$
that vanish on $K_{\mathrm{ar}}$.

\begin{proof}\proofanchor{thm:aq-marked-abelian-quotient:proof}
Let $G'=\overline{[G,G]}$, $H_{\mathbb Q}'=\overline{[H_{\mathbb Q},H_{\mathbb Q}]}$, and let $C_{\mathrm{ar}}$
be exactly the closed subgroup generated by all $[g,n]$ and all $k\in K_{\mathrm{ar}}$
in the definition above. Its generators lie in $N_{\mathrm{ar}}$. Put
$D_{\mathrm{ar}}=\overline{\langle[g,n]:g\in G,n\in N_{\mathrm{ar}}\rangle}$, a normal subgroup
of $G$ contained in $N_{\mathrm{ar}}$. In $G/D_{\mathrm{ar}}$, the image of $N_{\mathrm{ar}}$ is central, and
the image of $K_{\mathrm{ar}}$ is therefore central. It follows that $C_{\mathrm{ar}}$ is normal
in $G$: it is the inverse image within $N_{\mathrm{ar}}$ of the closed subgroup
generated by that central image. Thus $B_{\mathrm{rel}}=N_{\mathrm{ar}}/C_{\mathrm{ar}}$ is a profinite abelian
group, and conjugation by $G$ acts trivially on it.

The marked Kronecker--Weber identification~\eqref{eq:aq-struct-marked-arithmetic} gives
\begin{equation}\label{eq:aq-struct-Hderived}
 \ker(\lambda|_{H_{\mathbb Q}})=H_{\mathbb Q}'.
\end{equation}
Since $K_{\mathrm{ar}}\subset\ker(\lambda|_{H_{\mathbb Q}})$, it follows that $K_{\mathrm{ar}}\subset H_{\mathbb Q}'$
and therefore
\begin{equation}\label{eq:aq-struct-Cderived-inclusion}
 C_{\mathrm{ar}}\subset G'.
\end{equation}
This uses the marked arithmetic abelianization.

Define a map $\pi_{\mathrm{rel}}:G\to B_{\mathrm{rel}}$ by
\begin{equation}\label{eq:aq-struct-relative-projection}
 \pi_{\mathrm{rel}}(nh)=nC_{\mathrm{ar}}\qquad(n\in N_{\mathrm{ar}},h\in H_{\mathbb Q}).
\end{equation}
It is well defined. If $nh=n'h'$, then
$n'^{-1}n=h'h^{-1}\in N_{\mathrm{ar}}\cap H_{\mathbb Q}=K_{\mathrm{ar}}\subset C_{\mathrm{ar}}$.
For multiplication,
$(nh)(n'h')=n(hn'h^{-1})(hh')$, and the class of $hn'h^{-1}$ in
$B_{\mathrm{rel}}$ is that of $n'$. Hence $\pi_{\mathrm{rel}}$ is a homomorphism. It is continuous:
the multiplication map $N_{\mathrm{ar}}\times H_{\mathbb Q}\to G$ is a continuous surjection
from a compact space to a Hausdorff space, hence a quotient map; the
continuous map $(n,h)\mapsto nC_{\mathrm{ar}}$ is constant on its fibers.
The map $\pi_{\mathrm{rel}}$ kills $H_{\mathbb Q}$ and restricts to the quotient map on $N_{\mathrm{ar}}$.

Consider
\[
 \Psi=(\lambda,\pi_{\mathrm{rel}}):G\longrightarrow \mathcal U\times B_{\mathrm{rel}}.
\]
It is onto, because $H_{\mathbb Q}$ maps onto $\mathcal U\times\{1\}$ by~\eqref{eq:aq-struct-marked-arithmetic}, while $N_{\mathrm{ar}}$ maps onto $\{1\}\times B_{\mathrm{rel}}$.
Writing $g=nh$, the equations $\Psi(g)=1$ are exactly
$n\in C_{\mathrm{ar}}$ and $h\in H_{\mathbb Q}'$. Thus
\[
 \ker\Psi=C_{\mathrm{ar}}H_{\mathbb Q}'.
\]
By \eqref{eq:aq-struct-Cderived-inclusion}, this kernel is contained in
$G'$. Conversely the target of $\Psi$ is abelian, so $G'$ is contained
in its kernel. Therefore
\begin{equation}\label{eq:aq-struct-splitting}
 \ker\Psi=G',\qquad G^{\rm ab}\xrightarrow[\Psi]{\sim}\mathcal U\times B_{\mathrm{rel}}.
\end{equation}
Again the isomorphism is topological by compactness. Its first
projection is exactly $\lambda$. It is canonical relative to the
specified arithmetic subgroup and coordinate data: no section or
representative $h$ has been chosen in its definition. Equivalently,
the inverse of the marked isomorphism $H_{\mathbb Q}^{\rm ab}\to \mathcal U$, followed by
$H_{\mathbb Q}^{\rm ab}\to G^{\rm ab}$, supplies the specified splitting of
$\lambda$.

If $n\in N_{\mathrm{ar}}\cap G'$, write $n=ch'$ with $c\in C_{\mathrm{ar}}$, $h'\in H_{\mathbb Q}'$.
Then $h'=c^{-1}n\in N_{\mathrm{ar}}\cap H_{\mathbb Q}=K_{\mathrm{ar}}\subset C_{\mathrm{ar}}$, so $n\in C_{\mathrm{ar}}$.
Together with \eqref{eq:aq-struct-Cderived-inclusion}, this proves
\begin{equation}\label{eq:aq-struct-Cintersection}
 C_{\mathrm{ar}}=N_{\mathrm{ar}}\cap G'.
\end{equation}

Let $L=\overline{\langle\!\langle H_{\mathbb Q}\rangle\!\rangle}$ be the
closed normal subgroup generated by $H_{\mathbb Q}$. The abelianization of $G/L$
is canonically $G/\overline{G'L}$. Under
\eqref{eq:aq-struct-splitting}, the image of $H_{\mathbb Q}$ is all of
$\mathcal U\times\{1\}$; its closed normal closure in this abelian group is
that same subgroup. Dividing by it leaves exactly $B_{\mathrm{rel}}$. Hence
\begin{equation}\label{eq:aq-struct-normalclosure-quotient}
 B_{\mathrm{rel}}\simeq(G/L)^{\rm ab},
\end{equation}
canonically through $\pi_{\mathrm{rel}}$.

For a profinite group and finite trivial coefficients $\mathbb F_p$,
the continuous one-cocycle identity is precisely the homomorphism
identity, and one-coboundaries are zero
\cite[II.1.9 and II.4.2]{MilneCFT}. Thus
$H^1_{\rm cts}(M,\mathbb F_p)=\operatorname{Hom}_{\rm cts}(M,\mathbb F_p)$.
A character of $N_{\mathrm{ar}}$ is invariant under conjugation by $G$ if and only
if it kills every $[g,n]$, equivalently the closed subgroup $D_{\mathrm{ar}}$.
Its restriction to $K_{\mathrm{ar}}$ is zero if and only if it also kills $K_{\mathrm{ar}}$.
These two conditions say exactly that it kills $C_{\mathrm{ar}}$. Factoring
through the compact quotient gives the canonical identification
\begin{equation}\label{eq:aq-struct-rp-kernel}
 \ker r_p\simeq\operatorname{Hom}_{\rm cts}(B_{\mathrm{rel}},\mathbb F_p).
\end{equation}
Every such character extends to $G$ by composition with $\pi_{\mathrm{rel}}$;
explicitly its value at $nh$ is its value at $n$. This extension kills
$H_{\mathbb Q}$, and is independent of the decomposition by the same calculation
as in \eqref{eq:aq-struct-relative-projection}.

Applying continuous characters to \eqref{eq:aq-struct-splitting} gives
\begin{equation}\label{eq:aq-struct-H1-splitting}
 H^1_{\rm cts}(G,\mathbb F_p)
 \simeq \lambda^*H^1_{\rm cts}(\mathcal U,\mathbb F_p)\oplus\ker r_p.
\end{equation}
For completeness the two summands are specified without an abstract
choice: the first is pullback along $\lambda$, and the second is the
extension just described. The first is injective because $\lambda$
is onto. A character in both summands restricts to zero on $H_{\mathbb Q}$, while
$\lambda(H_{\mathbb Q})=\mathcal U$, so it is zero. Surjectivity also follows directly by
restricting a character of $G$ to $H_{\mathbb Q}$, descending it via the marked
isomorphism $H_{\mathbb Q}^{\rm ab}\simeq \mathcal U$, and subtracting that pullback.
The remainder kills $H_{\mathbb Q}$ and hence factors through $B_{\mathrm{rel}}$.
Consequently $\ker r_p=0$ is equivalent to every continuous
$\mathbb F_p$-character of $G$ factoring through the specified
multiplier.

Finally, \eqref{eq:aq-struct-splitting} shows that the specified map
$G^{\rm ab}\xrightarrow{\lambda}\mathcal U$ is a topological isomorphism
if and only if $B_{\mathrm{rel}}=0$. Equation \eqref{eq:aq-struct-Cintersection} shows
that $B_{\mathrm{rel}}=0$ is equivalent to $N_{\mathrm{ar}}\subset G'$. A nontrivial profinite
abelian group has a nontrivial finite abelian quotient: separate a
nonidentity element by an open normal subgroup. Any nontrivial finite
abelian group has a quotient of prime order, so it admits a nonzero
continuous character to some $\mathbb F_p$. Conversely the trivial
group has no such character. By \eqref{eq:aq-struct-rp-kernel},
$B_{\mathrm{rel}}=0$ is therefore equivalent to $\ker r_p=0$ for every prime $p$.
This proves all three asserted equivalences, with their marked maps.
The vanishing of $B_{\mathrm{rel}}$ is a further assertion.
\end{proof}
\space
\section{Relative abelian quotients in nilpotency classes four and five}
\label{sec:aq-low-central-relative-quotients}

The arithmetic affine image of
Theorem~\ref{thm:aq-arithmetic-affine-quotient} also controls the first
nontrivial nilpotent actions of the full group.  The two-cycle and
hexagon leave one cubic coefficient on the kernel of the multiplier.
Conjugation determines its weight, and the arithmetic coordinate
$\rho_2$ detects its component at two.  The pentagon then eliminates
the additional freedom that could appear in class five.
We use the classical lower-central Lie-ring construction of Lazard
and Artin's braid substitutions, with their conventions specified below.

Retain $F=\widehat F(x,y)$, $G=\widehat{\mathrm{GT}}$,
$H_{\mathbb Q}$ and $\rho_2=\ell_2(f)$ from the preceding sections.
Commutators have the convention $[a,b]=aba^{-1}b^{-1}$.
Define the closed lower central series by
\begin{equation}\label{eq:aq-lc-series}
 \Gamma_1F=F,\qquad
 \Gamma_{n+1}F=\overline{\langle[a,b]:a\in F,\ b\in\Gamma_nF\rangle}.
\end{equation}
For $c\geq1$ let
\begin{equation}\label{eq:aq-lc-actual-images}
 q_c:G\longrightarrow\operatorname{Aut}(F/\Gamma_{c+1}F),
 \qquad G_c=q_c(G),\qquad H_c=q_c(H_{\mathbb Q}),
\end{equation}
with their compact quotient topologies, and put
\begin{equation}\label{eq:aq-lc-relative-factor}
 B_{\mathrm{rel},c}=
 \bigl(G_c/\overline{\langle\!\langle H_c\rangle\!\rangle}\bigr)^{\mathrm{ab}}.
\end{equation}
The double brackets denote normal closure and the bar its topological
closure; abelianization also uses the closed commutator subgroup.
These are the actual images of $G$.  We do not replace them by groups
of formal solutions to truncated defining equations.

Write
\begin{equation}\label{eq:aq-lc-multiplier-kernel}
 G_\lambda=\ker(\lambda:G\to\widehat{\mathbb Z}^{\times}).
\end{equation}
Theorem~\ref{thm:aq-arithmetic-affine-quotient} gives
$G=G_\lambda H_{\mathbb Q}$.  Its exact image statement also supplies
elements $h_-\in H_{\mathbb Q}$ and $h_2\in H_{\mathbb Q}\cap G_\lambda$
such that
\begin{equation}\label{eq:aq-lc-arithmetic-elements}
 \lambda_{h_-}=-1,\qquad \rho_2(h_2)=2.
\end{equation}
Indeed $(-1,0)$ and $(1,2)$ belong to $A_{\mathrm{ar}}$.
The second value is the full profinite integer $2$.

\subsection{Integral commutator coordinates}
\label{subsec:aq-lc-integral-coordinates}

\begin{lemma}[The lower-central Lie ring; Lazard]
\label{lem:aq-lower-central-lie-ring}
Let $P$ be a group and let $P=P_1\supseteq P_2\supseteq\cdots$
be a sequence of subgroups satisfying $[P_i,P_j]\subseteq P_{i+j}$.
Then $\bigoplus_{i\geq1}P_i/P_{i+1}$ is a graded Lie ring, with
addition induced by group multiplication and bracket
\begin{equation}\label{eq:aq-lc-graded-bracket}
 [aP_{i+1},bP_{j+1}]=[a,b]P_{i+j+1}.
\end{equation}
In particular this applies to the lower central series.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Chapter~I, Theorem~(2.1), pp.~109--110]{C5ALazard1954};
\citet[section~2, equations~(8)--(9) and Theorem~III, p.~111]{C5AMagnus1937};
\citet[Proposition~6.3 and the following remarks, p.~859]{C5ADrinfeld1991}.}

\paragraph{Proof idea.}
Commutator multiplication identities become bilinearity after passage
to the next quotient, and the Hall commutator identity becomes Jacobi.

\begin{proof}\proofanchor{lem:aq-lower-central-lie-ring:proof}
This is the classical construction in
\cite[Chapter~I, Theorem~(2.1), pp.~109--110]{C5ALazard1954}.
The relevant commutator convention is fixed on p.~105, and the
multiplication and Hall identities are (1.1)--(1.2) on p.~107.
The containment hypothesis makes every $P_i/P_{i+1}$ abelian.
The multiplication identities show that the displayed bracket is
independent of representatives and additive in each variable.
The identities $[a,a]=1$ and the Hall identity give alternation
and Jacobi.  The lower central series satisfies the required
commutator containments, as recalled on p.~110 of that reference.
\end{proof}

For the closed lower central series of $F$, the same identities hold
by continuity.  More explicitly, let $F_0$ be the image in $F$ of the
discrete free group on $x,y$.  If $\gamma_nF_0$ is its lower central
series, induction using density and continuity of commutators gives
\begin{equation}\label{eq:aq-lc-discrete-density}
 \overline{\gamma_nF_0}=\Gamma_nF.
\end{equation}
The containments and identities in
Lemma~\ref{lem:aq-lower-central-lie-ring} therefore pass to the closed
series.  Its graded pieces are compact $\widehat{\mathbb Z}$-modules,
and each graded bracket is continuous.

Use the following group commutators:
\begin{equation}\label{eq:aq-lc-commutator-words}
 \begin{aligned}
 c_2&=[x,y],&d_3&=[x,c_2],&e_3&=[y,c_2],\\
 u_4&=[x,d_3],&v_4&=[y,d_3],&w_4&=[y,e_3].
 \end{aligned}
\end{equation}
With $X,Y$ denoting the degree-one classes, their leading Lie
polynomials are
\begin{equation}\label{eq:aq-lc-lie-basis}
 \begin{aligned}
 \mathsf C_2&=[X,Y],&
 \mathsf D_3&=[X,\mathsf C_2],&
 \mathsf E_3&=[Y,\mathsf C_2],\\
 \mathsf U_4&=[X,\mathsf D_3],&
 \mathsf V_4&=[Y,\mathsf D_3]=[X,\mathsf E_3],&
 \mathsf W_4&=[Y,\mathsf E_3].
 \end{aligned}
\end{equation}
Jacobi gives the middle equality because
$[[X,Y],\mathsf C_2]=[\mathsf C_2,\mathsf C_2]=0$.
Bilinearity shows successively that
$\Gamma_2F/\Gamma_3F$, $\Gamma_3F/\Gamma_4F$ and
$\Gamma_4F/\Gamma_5F$ are topologically generated by the respective
lists $(c_2)$, $(d_3,e_3)$ and $(u_4,v_4,w_4)$.
For the last list the only initial four candidates are
$[X,\mathsf D_3]$, $[Y,\mathsf D_3]$, $[X,\mathsf E_3]$ and
$[Y,\mathsf E_3]$, and the middle two coincide.

Their integral independence has a direct check.

The commutator calculation in noncommutative power series is the
classical method of Magnus; see
\cite[section~2, equations~(8)--(9) and Theorem~III, p.~111]{C5AMagnus1937}.
  In
\begin{equation}\label{eq:aq-lc-magnus-ring}
 R_d=\widehat{\mathbb Z}\langle X,Y\rangle/
                      (\text{words of degree greater than }d),
\end{equation}
the units $1+I$ of the positive-degree ideal form a profinite group.
Freeness gives a continuous substitution $x\mapsto1+X$, $y\mapsto1+Y$.
Multiplying finite geometric-series inverses shows that the degree-$n$
term of a commutator of weight $n$ is its associative Lie polynomial.
The following coefficients are units:
\begin{equation}\label{eq:aq-lc-unit-coefficients}
 \begin{array}{c|c|r}
 \text{polynomial}&\text{word}&\text{coefficient}\\\hline
 \mathsf C_2&XY&1\\
 \mathsf D_3&X^2Y&1\\
 \mathsf E_3&XY^2&-1\\
 \mathsf U_4&X^3Y&1\\
 \mathsf V_4&X^2Y^2&-1\\
 \mathsf W_4&XY^3&1
 \end{array}
\end{equation}
Within each degree the polynomials have distinct $(X,Y)$-multidegrees.
Thus these coefficients prove independence over
$\widehat{\mathbb Z}$.  The leading term of a profinite power is
multiplied by its exponent: first check this for integers and then
use continuity.  We obtain topological isomorphisms
\begin{equation}\label{eq:aq-lc-integral-bases}
 \begin{aligned}
 \Gamma_2F/\Gamma_3F&\simeq\widehat{\mathbb Z}\mathsf C_2,\\
 \Gamma_3F/\Gamma_4F&\simeq
    \widehat{\mathbb Z}\mathsf D_3\oplus\widehat{\mathbb Z}\mathsf E_3,\\
 \Gamma_4F/\Gamma_5F&\simeq
    \widehat{\mathbb Z}\mathsf U_4\oplus
    \widehat{\mathbb Z}\mathsf V_4\oplus
    \widehat{\mathbb Z}\mathsf W_4.
 \end{aligned}
\end{equation}
Only these graded pieces have been embedded in the truncated algebra;
no faithful Magnus representation of the whole profinite group is
being assumed.  Multiplication by every nonzero integer is injective
on $\widehat{\mathbb Z}=\prod_p\mathbb Z_p$.

\subsection{The cubic coordinate and its arithmetic value}
\label{subsec:aq-lc-cubic-coordinate}

Let $g\in G_\lambda$.  The exponent $m_g$ in the hexagon is zero.
Write $f_g\bmod\Gamma_3F=a\mathsf C_2$.
Since $z=(xy)^{-1}$ has degree-one class $-X-Y$,
\[
 [-X-Y,X]=[Y,-X-Y]=[X,Y]=\mathsf C_2.
\]
The degree-two part of the hexagon is $3a\mathsf C_2$.
Hence $3a=0$, so $a=0$ and $f_g\in\Gamma_3F$.
Write its degree-three part as $b\mathsf D_3+b'\mathsf E_3$.
Interchanging $X,Y$ sends $\mathsf D_3$ to $-\mathsf E_3$ and
$\mathsf E_3$ to $-\mathsf D_3$.  The two-cycle gives $b=b'$.
There is therefore a uniquely determined continuous coordinate
\begin{equation}\label{eq:aq-lc-beta-definition}
 \beta_3:G_\lambda\longrightarrow\widehat{\mathbb Z},\qquad
 f_g\equiv d_3^{\beta_3(g)}e_3^{\beta_3(g)}\pmod{\Gamma_4F}.
\end{equation}
The subscript distinguishes this coordinate from the Bockstein
operator used earlier.

The cubic Lie direction is classical.  Drinfel'd states Ihara's
odd-degree construction and gives another proof in
\cite[Proposition~6.3 and the following remarks, p.~859]{C5ADrinfeld1991}.
Its degree-three term is
$3([X,[X,Y]]+[Y,[X,Y]])$; the same page records vanishing in degree
four for the characteristic-zero graded Lie algebra.  The integral
coordinates and the actual profinite images used here are established
by the arguments below.

In $F/\Gamma_5F$ put $v_g=y^{-1}f_g^{-1}yf_g$.
It is central, and the action is
\begin{equation}\label{eq:aq-lc-central-action}
 q_4(g)(x)=x,\qquad q_4(g)(y)=yv_g,
 \qquad
 v_g=\beta_3(g)(\mathsf V_4+\mathsf W_4)
              \quad\text{in }\Gamma_4F/\Gamma_5F.
\end{equation}
The coefficient of $X^2Y^2$ in $[Y,\mathsf D_3+\mathsf E_3]$ is $-1$.
It detects $\beta_3(g)$ from the action and proves
\begin{equation}\label{eq:aq-lc-class-four-kernel}
 \ker(q_4|_{G_\lambda})=\ker\beta_3.
\end{equation}
Composition of the central substitutions adds this coordinate.
Thus $\beta_3$ is a homomorphism, and compactness identifies
\begin{equation}\label{eq:aq-lc-coefficient-image}
 q_4(G_\lambda)\simeq J_3:=\beta_3(G_\lambda)
                         \subseteq\widehat{\mathbb Z},
\end{equation}
where $J_3$ is a closed additive subgroup.

The conjugation weight can be checked directly on this action.
Let $h\in G$, put $u=\lambda_h$, and write $q_4(g)(y)=yv$.
Since $v$ is central, substitution $y\mapsto yv$ fixes every
commutator word: the additional exponent of $v$ is its total
$y$-exponent, which is zero.  By continuity it fixes all of
$F'\bmod\Gamma_5F$.  The inverse of $h$ has conjugating word in
$F'$ and exponent $u^{-1}$, so
\[
 q_4(g)\bigl(q_4(h^{-1})(y)\bigr)
       =q_4(h^{-1})(y)v^{u^{-1}}.
\]
The graded action of $h$ on degree four multiplies by $u^4$, since
its degree-one action multiplies by $u$ and the graded ring is
generated in degree one.  Applying $q_4(h)$ gives
\begin{equation}\label{eq:aq-lc-cubic-weight}
 \beta_3(hgh^{-1})=\lambda_h^3\beta_3(g)
                  \qquad(g\in G_\lambda).
\end{equation}
The conjugated action also fixes $x$, so this computes it completely.

\paragraph{The cubic weight from the law of pairs.}
There is also a direct calculation using
\(f_{gg'}=f_g\Phi_g(f_{g'})\).
For \(g\in G_\lambda\), the conjugating word lies in \(\Gamma_3F\),
so \(\Phi_g\) is the identity modulo \(\Gamma_4F\).
The pair law consequently gives additivity of \(\beta_3\) on
\(G_\lambda\).  For \(h\in G\), it gives
\[
 f_{hgh^{-1}}=f_h\Phi_h(f_g)\Phi_h\Phi_g(f_{h^{-1}}).
\]
Modulo \(\Gamma_4F\), replace \(\Phi_g\) by the identity.  The
factor \(\Phi_h(f_g)\) is central in this quotient, and
\(f_h\Phi_h(f_{h^{-1}})=1\), so
\[
 f_{hgh^{-1}}\equiv\Phi_h(f_g)\pmod{\Gamma_4F}.
\]
The action of \(\Phi_h\) on degree one is multiplication by
\(\lambda_h\); repeated bilinearity of the graded bracket makes
its action on degree three multiplication by \(\lambda_h^3\).
This gives \(\beta_3(hgh^{-1})=\lambda_h^3\beta_3(g)\) once more.

We next relate the coordinate to $\rho_2$ integrally.
In the basis $x^2,y_{2,0}=y,y_{2,1}=xyx^{-1}$ of $\mathcal W_2$,
the last two coordinates of any $w\in F'$ sum to zero.
Conjugation by $x$ interchanges these two coordinates, because
$xy_{2,1}x^{-1}=x^2y_{2,0}x^{-2}$; conjugation by
$\mathcal W_2$ acts trivially on its abelianization.
If $e_x:F\to\widehat{\mathbb Z}$ is the total $x$-exponent, then
\begin{equation}\label{eq:aq-lc-schreier-conjugation}
 \ell_2(awa^{-1})=(-1)^{e_x(a)\bmod2}\ell_2(w),\qquad
 \ell_2([a,w])=
   \bigl((-1)^{e_x(a)\bmod2}-1\bigr)\ell_2(w).
\end{equation}
These identities hold for $a\in F$ and $w\in F'$.
Induction and closedness give
\begin{equation}\label{eq:aq-lc-schreier-depth}
 \ell_2(\Gamma_nF)\subseteq2^{n-2}\widehat{\mathbb Z}
                    \qquad(n\geq2).
\end{equation}
In fact equality holds: the successive commutators with $x$, starting
from $c_2$, have values $-(-2)^{n-2}$, and their profinite powers
give the whole indicated ideal.
Directly,
\begin{equation}\label{eq:aq-lc-schreier-values}
 \ell_2(c_2)=-1,\qquad \ell_2(d_3)=2,\qquad \ell_2(e_3)=0.
\end{equation}
For the first equality, $c_2=y_{2,1}y_{2,0}^{-1}$; the other two
follow from~\eqref{eq:aq-lc-schreier-conjugation}.
Together with~\eqref{eq:aq-lc-beta-definition} these give
\begin{equation}\label{eq:aq-lc-arithmetic-detector}
 \rho_2(g)\equiv2\beta_3(g)\pmod{4\widehat{\mathbb Z}}
                   \qquad(g\in G_\lambda).
\end{equation}
In particular $\beta_3(h_2)$ has an odd $2$-adic component.
The sign in this calculation is the fixed normalization
$\ell_2(y_{2,0})=1$ from~\eqref{eq:aq-struct-ell-definition}.

\subsection{Artin substitutions and degree-four rigidity}
\label{subsec:aq-lc-pentagon-rigidity}

\begin{lemma}[Artin's braid action in the inverse-generator convention]
\label{lem:aq-artin-braid-action}
Let $F_n^{\mathrm{disc}}$ be free on $a_1,\ldots,a_n$.
For $1\leq i<n$, define an automorphism $\mathcal A_i$ by
\begin{equation}\label{eq:aq-lc-artin-action}
 \mathcal A_i(a_i)=a_i a_{i+1}a_i^{-1},\qquad
 \mathcal A_i(a_{i+1})=a_i,
\end{equation}
fixing the other generators.  These automorphisms satisfy
the braid relations, with composition having its left factor outermost.
Thus the assignment $\sigma_i\mapsto\mathcal A_i$ defines an action
of the braid group on $F_n^{\mathrm{disc}}$.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[p.~113, equation~(15)]{C5AArtin1947}.}

\paragraph{Proof idea.}
The inverse substitution is explicit.  The adjacent braid relation
reduces to checking the images of three generators, and disjoint
substitutions commute.

\begin{proof}\proofanchor{lem:aq-artin-braid-action:proof}
The classical formulas are Artin's inverse-generator convention
\cite[p.~113, equation~(15)]{C5AArtin1947}.
To specify the transport precisely, Artin's equation~(14) sends
$a_i\mapsto a_{i+1}$ and
$a_{i+1}\mapsto a_{i+1}^{-1}a_i a_{i+1}$.
Our $\mathcal A_i$ is its inverse, the substitution denoted
$\sigma_i^{-1}$ in his equation~(15).
The symbols $\sigma_i$ in the defining presentation of
Section~\ref{subsec:aq-GT-class} are sent to these inverse substitutions.
Their relations can also be verified directly, without a faithfulness
theorem.  The two displayed substitutions are mutually inverse.
On three adjacent generators $a,b,c$, both
$\mathcal A_1\mathcal A_2\mathcal A_1$ and
$\mathcal A_2\mathcal A_1\mathcal A_2$ have images
\[
 a\longmapsto abc b^{-1}a^{-1},\qquad
 b\longmapsto aba^{-1},\qquad c\longmapsto a.
\]
Generators outside these three are fixed.  Distant substitutions have
disjoint supports and commute, proving all the required relations.
\end{proof}

\begin{lemma}[Integral degree-four rigidity of the pentagon]
\label{lem:aq-degree-four-pentagon-rigidity}
If $f\in\Gamma_4F$ satisfies the pentagon
\eqref{eq:aq-pentagon}, with $f$ in place of $f_g$, then
$f\in\Gamma_5F$.
\end{lemma}

\paragraph{Proof idea.}
Apply Artin's action to the pentagon and retain the leading derivations.
The three integral degree-four coordinates are detected by three word
coefficients.  Their matrix has determinant $-15$, which is nonzero
on every torsion-free $p$-adic component.

\begin{proof}\proofanchor{lem:aq-degree-four-pentagon-rigidity:proof}
Work in the truncated associative ring
\begin{equation}\label{eq:aq-lc-four-variable-ring}
 \mathcal T_5=\widehat{\mathbb Z}\langle X_1,X_2,X_3,X_4\rangle/
                     (\text{words of degree greater than }5).
\end{equation}
Substitute $a_i=1+X_i$ in~\eqref{eq:aq-lc-artin-action}, using
$(1+X_i)^{-1}=\sum_{k=0}^5(-X_i)^k$.
The substitutions with invertible linear part form a profinite group:
their finitely many coefficients lie in $\widehat{\mathbb Z}$,
and composition and inversion are continuous.  Equivalently they
are the inverse limit of the corresponding finite substitution groups
modulo positive integers.  The discrete braid action therefore extends
to its profinite completion.

For the specified pure generators
\begin{equation}\label{eq:aq-lc-pure-generators}
 x_{ij}=\sigma_{j-1}\cdots\sigma_{i+1}\sigma_i^2
                \sigma_{i+1}^{-1}\cdots\sigma_{j-1}^{-1},
\end{equation}
the leading derivation, of degree-raising order one, is
\begin{equation}\label{eq:aq-lc-pure-derivations}
 D_{ij}(X_i)=[X_j,X_i],\qquad
 D_{ij}(X_j)=[X_i,X_j],\qquad
 D_{ij}(X_k)=0\quad(k\ne i,j).
\end{equation}
Indeed
$\mathcal A_i^2(a_i)=a_i a_{i+1}a_i a_{i+1}^{-1}a_i^{-1}$
and $\mathcal A_i^2(a_{i+1})=a_i a_{i+1}a_i^{-1}$.
Their degree-two corrections are $[X_{i+1},X_i]$ and $[X_i,X_{i+1}]$.
Conjugation by the braid word in~\eqref{eq:aq-lc-pure-generators}
permutes the degree-one variables and gives the displayed formula.

Here the passage to leading derivations is integral.  If
$\alpha-1$ raises degree by $r$ and $\beta-1$ by $s$, expansion of
the finite geometric-series inverses shows that the leading part of
$\alpha\beta\alpha^{-1}\beta^{-1}-1$ in degree-raising order $r+s$
is the commutator of their leading operators.  Operators in the same
leading degree add under multiplication.  Preservation of products
gives the Leibniz rule for a leading operator, so it is a derivation.
Powers multiply the leading operator by their exponents, first for
integers and then for profinite integers by continuity.
Consequently terms in $\Gamma_5F$, evaluated on pure braids, act
trivially in $\mathcal T_5$.

By~\eqref{eq:aq-lc-integral-bases}, write
$f\bmod\Gamma_5F=a\mathsf U_4+b\mathsf V_4+c\mathsf W_4$.
For derivations $D,E$ put
\begin{equation}\label{eq:aq-lc-derivation-basis}
 \begin{aligned}
 L_1(D,E)&=[D,[D,[D,E]]],\\
 L_2(D,E)&=[E,[D,[D,E]]],\\
 L_3(D,E)&=[E,[E,[D,E]]].
 \end{aligned}
\end{equation}
The leading evaluation of $f$ is $L=aL_1+bL_2+cL_3$.
The pentagon implies
\begin{equation}\label{eq:aq-lc-linear-pentagon}
 \begin{aligned}
 0=P(L)={}&L(D_{12},D_{23}+D_{24})
           +L(D_{13}+D_{23},D_{34})\\
          &-L(D_{23},D_{34})
           -L(D_{12}+D_{13},D_{24}+D_{34})\\
          &-L(D_{12},D_{23}).
 \end{aligned}
\end{equation}
Products in the arguments contribute sums of leading derivations;
the five evaluated factors add in degree-raising order four.

Apply these derivations to $X_1$ and take the coefficients of
\begin{equation}\label{eq:aq-lc-three-words}
 w_1=X_1^2X_2X_3X_4,\qquad
 w_2=X_1^2X_2X_4X_3,\qquad
 w_3=X_1X_2^2X_3X_4.
\end{equation}
For the five signed summands of~\eqref{eq:aq-lc-linear-pentagon},
the coefficient matrices, with these three rows and columns
$L_1,L_2,L_3$, are
\begin{equation}\label{eq:aq-lc-five-matrices}
 \begin{gathered}
 Q_1=\begin{pmatrix}0&1&0\\0&1&0\\0&-1&2\end{pmatrix},\qquad
 Q_2=\begin{pmatrix}-1&0&0\\1&0&0\\-1&0&0\end{pmatrix},\\
 Q_3=0,\qquad
 Q_4=\begin{pmatrix}-2&1&0\\0&0&0\\1&-1&1\end{pmatrix},\qquad Q_5=0.
 \end{gathered}
\end{equation}
Every entry is obtained from~\eqref{eq:aq-lc-pure-derivations} by
$[D,E]=DE-ED$ and the explicit rule
\begin{equation}\label{eq:aq-lc-leibniz}
 D(X_{i_1}\cdots X_{i_r})
 =\sum_{k=1}^r X_{i_1}\cdots X_{i_{k-1}}
       D(X_{i_k})X_{i_{k+1}}\cdots X_{i_r}.
\end{equation}
Thus these are finite integer coefficient identities.
Their sum gives
\begin{equation}\label{eq:aq-lc-rigidity-matrix}
 Q_{\mathrm{pen}}=
 \begin{pmatrix}-3&2&0\\1&1&0\\0&-2&3\end{pmatrix},
 \qquad Q_{\mathrm{pen}}\begin{pmatrix}a\\b\\c\end{pmatrix}=0,
 \qquad\det Q_{\mathrm{pen}}=-15.
\end{equation}
The second equation gives $b=-a$; the first then gives $5a=0$.
Hence $a=b=0$, and the third gives $3c=0$, so $c=0$.
Multiplication by $3$ and $5$ is injective on
$\widehat{\mathbb Z}$, including its $3$-adic and $5$-adic factors.
No inversion of these integers has been used.
The integral basis~\eqref{eq:aq-lc-integral-bases} now implies
$f\in\Gamma_5F$.
\end{proof}

\subsection{The relative vanishing theorem}
\label{subsec:aq-lc-relative-vanishing}

\begin{theorem}[Relative abelian vanishing in classes four and five]
\label{thm:aq-low-central-relative-vanishing}
For the actual actions~\eqref{eq:aq-lc-actual-images},
\begin{equation}\label{eq:aq-lc-vanishing}
 B_{\mathrm{rel},4}=B_{\mathrm{rel},5}=0.
\end{equation}
Moreover $\ker q_4=\ker q_5$, and reduction induces a topological
isomorphism $G_5\simeq G_4$ carrying $H_5$ onto $H_4$.
The two vanishing assertions are equivalent to the following character
statement: for every prime $p$, a continuous character
$\chi:G\to\mathbb F_p$ that vanishes on $H_{\mathbb Q}$ and
factors through $q_4$ or $q_5$ is zero.
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-degree-four-pentagon-rigidity}, with their source credits.}

\paragraph{Proof idea.}
Conjugation with multiplier $-1$ negates the cubic coordinate and
eliminates every relative character of odd characteristic.
At two, the arithmetic element with $\rho_2=2$ detects the only
possible residual character.  Degree-four pentagon rigidity then
shows that passing from class four to class five adds no kernel.

\begin{proof}\proofanchor{thm:aq-low-central-relative-vanishing:proof}
First suppose $\chi$ factors through $q_4$.
By~\eqref{eq:aq-lc-coefficient-image}, its restriction to $G_\lambda$
factors through a continuous additive map $\varphi:J_3\to\mathbb F_p$.
A character is invariant under inner conjugation, while
\eqref{eq:aq-lc-cubic-weight} and the element $h_-$ give
$\varphi(-t)=\varphi(t)$ for every $t\in J_3$.
Thus $2\varphi=0$.  If $p$ is odd, $\varphi=0$.

For $p=2$, a closed additive subgroup of $\widehat{\mathbb Z}$ is
stable under multiplication by $\widehat{\mathbb Z}$, by density
of the integers and continuity.  Let $e_2$ be the idempotent with
component $1$ in $\mathbb Z_2$ and $0$ at every other prime.  Then
\[
 J_3=e_2J_3\oplus(1-e_2)J_3.
\]
The odd $2$-adic component of $\beta_3(h_2)$, obtained from
\eqref{eq:aq-lc-arithmetic-detector}, implies $e_2J_3=\mathbb Z_2$.
Multiplication by $2$ is invertible on $(1-e_2)J_3$: its inverse
is multiplication by the profinite integer with odd-prime components
$1/2$ and $2$-component $0$.
Consequently $J_3/2J_3\simeq\mathbb F_2$, generated by
$\beta_3(h_2)\bmod2J_3$.
Every additive map to $\mathbb F_2$ kills $2J_3$, and
$\varphi(\beta_3(h_2))=\chi(h_2)=0$ because $h_2\in H_{\mathbb Q}$.
Thus $\varphi=0$ also at two.
We have proved $\chi(G_\lambda)=0$ for every prime, and
$G=G_\lambda H_{\mathbb Q}$ now gives $\chi=0$.

A nonzero profinite abelian group has a nonzero finite abelian
quotient and then a quotient of prime order.  Characters of such
a quotient of $B_{\mathrm{rel},4}$ would pull back to the characters
just excluded.  Hence $B_{\mathrm{rel},4}=0$.

Now take $g\in\ker q_4$.  Its action on
$F^{\mathrm{ab}}=\widehat{\mathbb Z}^2$ gives $\lambda_g=1$,
so $g\in G_\lambda$.  By~\eqref{eq:aq-lc-class-four-kernel},
$\beta_3(g)=0$ and $f_g\in\Gamma_4F$.
Lemma~\ref{lem:aq-degree-four-pentagon-rigidity} implies
$f_g\in\Gamma_5F$.  Conjugating $y$ by $f_g$ changes it only
by an element of $\Gamma_6F$, so $q_5(g)=1$.
The reverse kernel inclusion follows by reduction, proving
\begin{equation}\label{eq:aq-lc-equal-kernels}
 \ker q_4=\ker q_5.
\end{equation}
Reduction $G_5\to G_4$ is therefore a continuous bijection between
compact Hausdorff groups and hence a topological isomorphism.
It sends $H_5$ to $H_4$, and accordingly identifies their closed
normal closures and the abelianizations of the quotients.
This proves $B_{\mathrm{rel},5}=B_{\mathrm{rel},4}=0$ and the
equivalent character statement.
\end{proof}

\subsection{A collected calculation through degree four}
\label{subsec:aq-lc-collected-calculation}

The preceding rigidity argument detects a word whose cubic term has
already vanished.  A calculation retaining that term gives a full
normal form modulo $\Gamma_5F$ and provides a second proof of the
class-five reduction in Theorem~\ref{thm:aq-low-central-relative-vanishing}.

\paragraph{Proof idea.}
Collect the conjugating word with four coefficients
$(\beta_3,r,s,t)$.  The two-cycle and hexagon give two integer
relations.  A single coefficient of the complete Artin substitution
in the pentagon gives a third relation, which determines the three
quartic coefficients from the cubic one.

\begin{proof}[A collected proof of the class-five reduction]
\proofanchor{thm:aq-low-central-relative-vanishing:alternative}
For $g\in G_\lambda$, write $\beta=\beta_3(g)$ temporarily.
The integral bases give unique $r,s,t\in\widehat{\mathbb Z}$ with
\begin{equation}\label{eq:aq-lc-collected-form}
 f_g\equiv d_3^{\beta}e_3^{\beta}u_4^r v_4^s w_4^t
                                             \pmod{\Gamma_5F}.
\end{equation}
All these factors commute modulo $\Gamma_5F$.
Substitute $x=1+X$, $y=1+Y$ and the finite geometric-series inverses
in $R_4$.  Each factor begins in degree three or higher, so through
degree four the resulting deviations from $1$ are linear in
$(\beta,r,s,t)$, including for profinite exponents by continuity.
The coefficient of $X^3Y$ gives
\begin{equation}\label{eq:aq-lc-cycle-collection-table}
 \begin{array}{c|rrrr}
 &\beta&r&s&t\\\hline
 f(x,y)f(y,x)-1&0&1&0&-1\\
 f(z,x)f(y,z)f(x,y)-1&3&2&-1&2
 \end{array}
\end{equation}
where $z=(xy)^{-1}$.
For explicit evaluation, form $c=[x,y]$, $d=[x,c]$, $e=[y,c]$
in the associative algebra.  The four columns are respectively
the products $de$, $[x,d]$, $[y,d]$ and $[y,e]$.
Evaluate each column at $(x,y)$ and $(y,x)$ for the first row,
and at $(z,x),(y,z),(x,y)$ for the second row, multiply, and
subtract $1$.  This finite integer prescription produces exactly
the two displayed rows.  The defining relations imply
\begin{equation}\label{eq:aq-lc-cycle-constraints}
 r=t,\qquad s=3\beta+4r.
\end{equation}

For the pentagon retain the full substitutions
\eqref{eq:aq-lc-artin-action} in $\mathcal T_5$.
For an argument pair $(P,Q)$ of pure braids, put
\[
 C_{P,Q}=[P,Q],\qquad
 D_{P,Q}=[P,C_{P,Q}],\qquad E_{P,Q}=[Q,C_{P,Q}].
\]
Evaluate the four component words
\begin{equation}\label{eq:aq-lc-four-components}
 D_{P,Q}E_{P,Q},\qquad [P,D_{P,Q}],\qquad
 [Q,D_{P,Q}],\qquad [Q,E_{P,Q}].
\end{equation}
Their deviations raise degree by at least three, so products of
two such deviations cannot affect a generator through degree five.
The substitution of~\eqref{eq:aq-lc-collected-form} is therefore
linear in its four coefficients at this depth.  Terms of
$\Gamma_5F$ act trivially by the filtration argument in the proof
of Lemma~\ref{lem:aq-degree-four-pentagon-rigidity}.

The coefficient of $X_1^2X_2X_3X_4$ in the image of $X_1$ minus
$X_1$ has the following table:
\begin{equation}\label{eq:aq-lc-collected-pentagon-table}
 \begin{array}{c|rrrr|r}
 (P,Q)&\beta&r&s&t&\text{sign}\\\hline
 (x_{12},x_{23}x_{24})&1&0&1&0&+1\\
 (x_{13}x_{23},x_{34})&-2&-1&0&0&+1\\
 (x_{23},x_{34})&0&0&0&0&-1\\
 (x_{12}x_{13},x_{24}x_{34})&0&2&-1&0&-1\\
 (x_{12},x_{23})&0&0&0&0&-1
 \end{array}
\end{equation}
The table is obtained by the pure braid words
\eqref{eq:aq-lc-pure-generators}, the substitutions and inverses
in Lemma~\ref{lem:aq-artin-braid-action}, and ordinary multiplication
truncated above degree five.  It can also be verified by integer
unitriangular matrices: for a target Magnus word $v_1\cdots v_d$,
send the group generator whose Magnus variable is $Z$ to
\[
 I+\sum_{v_i=Z}E_{i-1,i}.
\]
The matrix entry $(0,d)$ of an evaluated group word is exactly its
Magnus coefficient at $v_1\cdots v_d$, since a nonzero product of matrix
units must trace the successive positions of that word.
Applying this rule to the two target words $X^3Y$ and
$X_1^2X_2X_3X_4$ verifies
\eqref{eq:aq-lc-cycle-collection-table} and
\eqref{eq:aq-lc-collected-pentagon-table} by finite integer arithmetic.

Summing the latter table with its signs gives
\begin{equation}\label{eq:aq-lc-collected-pentagon-relation}
 -\beta-3r+2s=0.
\end{equation}
With~\eqref{eq:aq-lc-cycle-constraints} this becomes
$5(\beta+r)=0$.  The injectivity of multiplication by $5$ on
$\widehat{\mathbb Z}$, also on its $5$-adic factor, yields
\begin{equation}\label{eq:aq-lc-collected-unique-values}
 r=s=t=-\beta,
 \qquad
 f_g\equiv d_3^{\beta}e_3^{\beta}
             u_4^{-\beta}v_4^{-\beta}w_4^{-\beta}
                                      \pmod{\Gamma_5F}.
\end{equation}
Thus $\beta_3(g)=0$ implies $f_g\in\Gamma_5F$; the converse
for a trivial class-five action follows already from its class-four
reduction.  Hence
$\ker(q_5|_{G_\lambda})=\ker\beta_3$.
Any element of $\ker q_4$ has multiplier one, so this again proves
\eqref{eq:aq-lc-equal-kernels}.  The class-four character argument
then gives the class-five conclusion.
\end{proof}

Both proofs concern the specified nilpotent actions of the full
profinite group.  They establish no assertion that every continuous
character factors through one of these actions.  In particular,
the vanishing of the full relative factor $B_{\mathrm{rel}}$ remains
a separate question.
\space
\section{Odd arithmetic targets from global duality}
\label{sec:aq-odd-arithmetic-target}

The full odd-coefficient arithmetic target and its two-place correction
occur in \cite[\S14]{C5AArithmeticQuotient2026}.  We give complete arguments with fixed
cyclic-extension and positive-Frobenius conventions. Poitou--Tate and
local Tate duality, in Milne's formulation, supply the global and local
cohomological interfaces. The tame-inertia description supplies the
local relator. An alternative argument uses the classical Brauer
local-global sequence and the Kummer connecting homomorphism.

Set \(U=\mathcal U=\widehat{\mathbb Z}^{\times}\), retaining
\(H_{\mathbb Q}\), \(K_{\mathrm{ar}}\) and \(A_{\mathrm{ar}}\)
from Theorem~\ref{thm:aq-arithmetic-affine-quotient}. Thus
\(H_{\mathbb Q}\simeq G_{\mathbb Q}\),
\(K_{\mathrm{ar}}\simeq G_{K_2}\), where
\(K_2=\mathbb Q(\mu_\infty,2^{1/\infty})\), and
\[
 H_{\mathbb Q}/K_{\mathrm{ar}}=A_{\mathrm{ar}},\qquad
 1\longrightarrow2\widehat{\mathbb Z}(1)
 \longrightarrow A_{\mathrm{ar}}\longrightarrow U\longrightarrow1.
\]
The unit acts on the translation kernel by multiplication.
Fix an odd prime \(p\) and put
\[
 Y_p=H^1(K_{\mathrm{ar}},\mathbb F_p)^{H_{\mathbb Q}}.
\]
All cohomology and homomorphisms are continuous; coefficients are
trivial discrete \(\mathbb F_p\)-modules unless a twist is stated.

Let \(\mathcal S_p\) be the rational primes \(\ell\equiv1\pmod p\).
For each such \(\ell\), set \(v_\ell=v_p(\ell-1)\) and fix an
isomorphism from the maximal \(p\)-quotient of
\(\mathbb Z_\ell^\times\) to \(\mathbb Z/p^{v_\ell}\mathbb Z\).
Let \(\gamma_\ell\) be its reduction modulo \(p\). Choose a generator
\(\gamma_0\) of \(\operatorname{Hom}(1+p\mathbb Z_p,\mathbb F_p)\)
and extend it by zero on the prime-to-\(p\) torsion in
\(\mathbb Z_p^\times\). All these are characters of \(U\).
The index \(0\) denotes this \(p\)-adic coordinate, not a prime.
The class \(\delta_\ell\) is the pullback of
\begin{equation}\label{eq:aq-odd-long-cyclic-extension}
 0\longrightarrow\mathbb F_p
 \xrightarrow{\ a\mapsto p^{v_\ell}a\ }
 \mathbb Z/p^{v_\ell+1}\mathbb Z
 \longrightarrow\mathbb Z/p^{v_\ell}\mathbb Z\longrightarrow0.
\end{equation}
When \(v_\ell>1\), this is not the ordinary length-two Bockstein of
\(\gamma_\ell\). Set \(a_\ell=(\ell-1)/p^{v_\ell}\bmod p\).
Arithmetic Frobenius acts on residue fields by the positive power map.

We use the positive transgression: an invariant character
\(\alpha:K_{\mathrm{ar}}\to\mathbb F_p\) is sent to the class of
\((\mathbb F_p\times H_{\mathbb Q})/
\{(-\alpha(k),k):k\in K_{\mathrm{ar}}\}\).
This fixes the sign independently of a convention for the differential
in a spectral sequence. Cups are represented by
\((\alpha\smile\beta)(g,h)=\alpha(g)\beta(h)\).

\begin{theorem}[The full odd arithmetic target]
For\label{thm:aq-odd-arithmetic-target}
\label{thm-aq-odd-full-galois-target}
\label{thm-aq-main-odd-target}
every odd prime \(p\), inflation is an isomorphism
\[
 H^n(U,\mathbb F_p)\xrightarrow{\sim}
 H^n(A_{\mathrm{ar}},\mathbb F_p)\qquad(n\ge0).
\]
The arithmetic images of \(\delta_\ell\), for
\(\ell\in\mathcal S_p\), form a basis of
\(H^2(H_{\mathbb Q},\mathbb F_p)\).
For each \(i<j\) in \(I_p=\{0\}\cup\mathcal S_p\), ordered with
zero first, there is a unique finite linear combination \(D_{ij}\)
of the \(\delta_\ell\) with the same arithmetic image as
\(\gamma_i\smile\gamma_j\). It is
\begin{align}
 D_{\ell m}&=a_\ell^{-1}\gamma_m(\ell)\delta_\ell
             -a_m^{-1}\gamma_\ell(m)\delta_m
             &&(\ell<m),\label{eq:aq-odd-correction-lm}\\
 D_{0\ell}&=-a_\ell^{-1}\gamma_0(\ell)\delta_\ell.
             \label{eq:aq-odd-correction-zero}
\end{align}
The evaluations use the indicated units in
\(\mathbb Z_m^\times\), \(\mathbb Z_\ell^\times\) or
\(\mathbb Z_p^\times\).
Positive transgression identifies \(Y_p\) with
\[
 \ker\bigl(H^2(A_{\mathrm{ar}},\mathbb F_p)
        \longrightarrow H^2(H_{\mathbb Q},\mathbb F_p)\bigr).
\]
Under the inflation identification, the inverse images of
\(\gamma_i\smile\gamma_j-D_{ij}\), for \(i<j\), form a basis
of \(Y_p\). All combinations have finite support, and
\(\dim_{\mathbb F_p}Y_p=\aleph_0\).
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[I, Theorem 2.1, Corollary 2.3 and Theorem 4.10,
pp. 26--28 and 56--57]{C5AMilneADT2006};
\citet[II, Remark 1.35, Propositions 1.38--1.39, 3.4 and 4.2,
pp. 72--74, 81 and 87--88]{MilneCFT};
\citet[Tags 09EE and 0BU5]{C5AStacksTame2026};
\citet[Proposition 7.50, Corollaries 7.51--7.52, Example 7.54,
Proposition 7.55 and Theorem 7.58, pp. 127--131]{C5AMilneANT2020};
\citet[I, Theorem 4.16, pp. 49--50]{MilneCFT};
\citet[IV, Theorem 3.14 and Corollary 3.16, pp. 137--138]{MilneCFT};
\citet[VIII, Theorem 4.2, p. 241; III, Theorem 1.7 and the
invariant-map construction, pp. 100--106]{MilneCFT};
\citet[I, Theorem 1.1, p. 20; III, Theorem 3.1, p. 107]{MilneCFT};
\citet[II, Proposition 1.22, pp. 66--67]{MilneCFT}.}

\paragraph{Proof idea.}
There are six steps. First compute finite cyclic cohomology and classify
central extensions of finite abelian \(p\)-groups by powers and
commutators. Passing to finite quotients gives the finite-support basis
for \(H^2(U,\mathbb F_p)\). Second, the central unit \(-1\) kills
the translation row in Hochschild--Serre, so inflation to
\(A_{\mathrm{ar}}\) is an isomorphism in every degree. Third,
Poitou--Tate duality and elementary Kummer theory make global
localization an isomorphism, with one line at each
\(\ell\equiv1\pmod p\). Fourth, the tame Frobenius relator detects
\(\delta_\ell\) on precisely that line and gives both signs in the
correction formula. Fifth, positive central pushout identifies invariant
characters with the arithmetic inflation kernel. Finally that kernel
is the graph over the cup-product summand; an elementary prime-divisor
argument supplies infinitely many indices.

\begin{proof}\proofanchor{thm:aq-odd-arithmetic-target:proof}
The general inputs used here are local Tate duality and global
Poitou--Tate duality as stated in
\cite[I, Theorem 2.1, Corollary 2.3 and Theorem 4.10,
pp. 26--28 and 56--57]{C5AMilneADT2006}. These known theorems are
imported. Continuous Hochschild--Serre, cyclic resolutions, cup products
and finite-quotient passage are used in the form of
\cite[II, Remark 1.35, Propositions 1.38--1.39, 3.4 and 4.2,
pp. 72--74, 81 and 87--88]{MilneCFT}.

\paragraph{Procyclic and finite abelian calculations.}

\paragraph{Procyclic cohomology.}
For a finite cyclic group \(C_n=\langle t\rangle\), the standard free
resolution alternates \(t-1\) and \(N_n=1+t+\cdots+t^{n-1}\).
Its exactness follows directly: the kernel of \(t-1\) consists of the
constant coefficient vectors, and the kernel of \(N_n\) consists of
vectors whose coefficient sum is zero.
For \(C_{pn}\to C_n\), a comparison map between these resolutions,
after the natural map of group rings, is multiplication in degree \(d\)
by \(p^{\lfloor d/2\rfloor}\). Indeed, the larger norm maps to
\(pN_n\), and the odd differential maps to \(t-1\), which proves the
chain identities in every degree. Thus inflation on
\(\mathbb F_p\)-cohomology is zero in degrees at least two and is the
identity in degree one when \(p\mid n\).
By continuity of cochains and exactness of filtered direct limits,
\[
 H^0(\mathbb Z_p,\mathbb F_p)=\mathbb F_p,\qquad
 H^1(\mathbb Z_p,\mathbb F_p)=\mathbb F_p,\qquad
 H^q(\mathbb Z_p,\mathbb F_p)=0\quad(q\ge2).
\]
The same conclusion holds for \(\widehat{\mathbb Z}\): its
prime-to-\(p\) factor has no positive-degree \(p\)-cohomology, by averaging
on its finite quotients. The comparison map, rather than a claim that
cohomology commutes with arbitrary inverse limits, is the argument here.

\paragraph{A degree-two basis for a finite product.}
Let \(C=\prod_{i=1}^{r}C_{p^{e_i}}\), with all \(e_i\ge1\), and choose
one generator \(t_i\) of each factor. Let \(x_i\) be the degree-one
coordinate modulo \(p\), and let \(d_i\) be the pullback of
\[
 0\longrightarrow\mathbb F_p\xrightarrow{a\mapsto p^{e_i}a}
 C_{p^{e_i+1}}\longrightarrow C_{p^{e_i}}\longrightarrow0.
\]
Then the \(d_i\) and the ordered cups \(x_i\smile x_j\), \(i<j\), form
a basis of \(H^2(C,\mathbb F_p)\). Here is a direct proof that also fixes
the signs. A class is a central extension by \(\mathbb F_p\).
For chosen lifts \(T_i\), its invariants are
\[
 T_i^{p^{e_i}}\in\mathbb F_p,\qquad
 [T_i,T_j]\in\mathbb F_p\quad(i<j).
\]
They do not change if a lift is multiplied by a kernel element.
If all these invariants vanish, the commuting lifts define a homomorphic
section, so the extension class is zero. The class \(d_i\) has only its
\(i\)-th power invariant equal to one. For the standard cocycle
\((g,h)\mapsto x_i(g)x_j(h)\), its \((i,j)\)-commutator invariant is
one, and every power invariant and other ordered commutator invariant
is zero. These classes consequently realize all possible invariant vectors
and are linearly independent. This proves the claimed basis without
appealing to an unspecified product decomposition.
The square \(x_i\smile x_i\) vanishes because \(p\) is odd; explicitly it
is the coboundary of \(-x_i(g)^2/2\).

\paragraph{The distinction between two cyclic extensions.}
If \(e_i>1\), the ordinary Bockstein of \(x_i\), obtained from
\(0\to\mathbb F_p\to C_{p^2}\to\mathbb F_p\to0\), is zero:
\(x_i\) lifts to a homomorphism \(C_{p^{e_i}}\to C_{p^2}\).
By contrast \(d_i\ne0\), as its power invariant is one.
We therefore keep the longer extension in the statement, and do not
replace it by the ordinary Bockstein of a mod-\(p\) character.

\paragraph{The cohomology of the multiplier group.}

The maximal pro-\(p\) quotient of \(U\) is
\[
 P=\mathbb Z_p\times\prod_{\ell\in\mathcal S_p}C_{p^{v_\ell}}.
\]
Indeed, for \(\ell\ne p\), reduction of \(\mathbb Z_\ell^\times\)
has pro-\(\ell\) kernel and cyclic residue group of order \(\ell-1\).
For \(\ell=p\), the torsion subgroup has order \(p-1\), and
\(1+p\mathbb Z_p\simeq\mathbb Z_p\). One elementary verification of
the latter assertion is that \(1+p\) has order \(p^{n-1}\) modulo
\(p^n\), by the binomial valuation calculation, and then one passes to
the inverse limit. Every complementary finite quotient has order prime
to \(p\); averaging and Hochschild--Serre therefore identify the
\(\mathbb F_p\)-cohomology of \(U\) with that of \(P\).

Every continuous cochain of a profinite group with finite discrete
coefficients factors through a finite quotient. For this product, such
a quotient is dominated by one involving only finitely many of the
cyclic factors and a finite cyclic quotient of the \(\mathbb Z_p\) factor.
The preceding calculation applies. Under enlargement of that last
cyclic quotient, its degree-two power class dies, while its degree-one
class and the mixed cups persist. The other cyclic factors do not change.
It follows that, with \(I=\{0\}\cup\mathcal S_p\),
\[
 H^1(U,\mathbb F_p)=\bigoplus_{i\in I}\mathbb F_p\gamma_i,
\]
\begin{equation}
 H^2(U,\mathbb F_p)=
 \left(\bigoplus_{\ell\in\mathcal S_p}\mathbb F_p\delta_\ell\right)
 \oplus
 \left(\bigoplus_{\substack{i,j\in I\\i<j}}
          \mathbb F_p(\gamma_i\smile\gamma_j)\right).
 \label{eq:aq-odd-proof-1}
\end{equation}
All sums are finite-support sums. The argument proves both generation
and independence in the continuous colimit, not a completed product
of degree-two classes.

\paragraph{Removing the affine translation factor in every degree.}

The exact sequence
\[
 1\longrightarrow T\longrightarrow A_{\mathrm{ar}}\longrightarrow U\longrightarrow1,
 \qquad T=2\widehat{\mathbb Z},
\]
has a procyclic kernel isomorphic to \(\widehat{\mathbb Z}\).
Conjugation by a lift of \(u\) multiplies \(T\) by \(u\).
Consequently \(H^1(T,\mathbb F_p)\) is the one-dimensional module on
which \(u\) acts through \(u_p^{-1}\), and its higher cohomology vanishes.
Inside \(U\), take the element which is \(-1\) in the \(p\)-coordinate
and \(1\) in every other coordinate. It generates a central subgroup
\(\Delta\) of order two and acts by \(-1\) on this degree-one module.
Averaging gives \(H^b(\Delta,H^1(T,\mathbb F_p))=0\) for every
\(b\ge0\), including degree zero. Hochschild--Serre for
\(\Delta\subset U\) therefore gives
\[
 H^a(U,H^1(T,\mathbb F_p))=0\quad(a\ge0).
\]
In the Hochschild--Serre spectral sequence for \(T\subset A_{\mathrm{ar}}\), only
the degree-zero row remains. Its edge map is the given inflation, hence
\begin{equation}
 H^n(U,\mathbb F_p)\xrightarrow{\sim}H^n(A_{\mathrm{ar}},\mathbb F_p)
 \quad\text{for every }n\ge0.                         \label{eq:aq-odd-proof-2}
\end{equation}
No splitting of the affine extension has been assumed or required.

\paragraph{Global localization with the trivial coefficient module.}

Apply Milne's Theorem I.4.10 with all places of \(\mathbb Q\) in \(S\)
and with the trivial module \(M=\mathbb F_p\).
The order of \(M\) is a unit in the ring \(\mathbb Q\), as required.
Its dual is \(M^D=\mu_p\), not another trivially acted-on copy of
\(\mathbb F_p\). The degree-two local group is a direct sum over places.
Applying the pairing part also to the dual module, the theorem gives a perfect pairing between
\(\operatorname{Sha}^2(\mathbb Q,\mathbb F_p)\) and
\(\operatorname{Sha}^1(\mathbb Q,\mu_p)\), and the exact terminal sequence
\[
 H^2(\mathbb Q,\mathbb F_p)\longrightarrow
 \bigoplus_v H^2(\mathbb Q_v,\mathbb F_p)
 \longrightarrow H^0(\mathbb Q,\mu_p)^*\longrightarrow0.
\]
Here \(\operatorname{Sha}\) denotes the kernel of localization at every place.

The two possible obstructions vanish in this case.
First \(\mu_p(\mathbb Q)=\{1\}\) because \(p\) is odd.
Second, Kummer theory identifies \(H^1(\mathbb Q,\mu_p)\) with
\(\mathbb Q^\times/\mathbb Q^{\times p}\); this is the immediate
consequence of the Kummer sequence and Hilbert 90.
If a rational number is a \(p\)-th power in every completion, its
valuation at each rational prime is divisible by \(p\).
It is consequently \(\pm b^p\) for a rational \(b\), and either sign
is a rational \(p\)-th power because \(p\) is odd.
Thus \(\operatorname{Sha}^1(\mathbb Q,\mu_p)=0\), and duality proves
\begin{equation}
 H^2(H_{\mathbb Q},\mathbb F_p)\xrightarrow{\sim}
 \bigoplus_v H^2(\mathbb Q_v,\mathbb F_p).              \label{eq:aq-odd-proof-3}
\end{equation}

Local Tate duality identifies the dual of the summand at a finite place
with \(\mu_p(\mathbb Q_v)\).
For \(v=\ell\ne p\), Hensel's lemma identifies this root group with
the \(p\)-th roots in \(\mathbb F_\ell^\times\), so its dimension is
one precisely when \(\ell\equiv1\pmod p\).
For \(v=p\), the polynomial \(\Phi_p(1+X)\) is Eisenstein at \(p\),
so \(\mathbb Q_p\) contains no primitive \(p\)-th root of unity.
The archimedean summands vanish by averaging over the group of order
at most two. Therefore
\begin{equation}
 H^2(H_{\mathbb Q},\mathbb F_p)\simeq
 \bigoplus_{\ell\in\mathcal S_p}H^2(\mathbb Q_\ell,\mathbb F_p),
 \qquad \dim_{\mathbb F_p}H^2(\mathbb Q_\ell,\mathbb F_p)=1.
 \label{eq:aq-odd-proof-4}
\end{equation}

\paragraph{The cyclic classes give the arithmetic degree-two basis.}

The character defining \(\delta_\ell\) is unramified at every finite
place other than \(\ell\): it factors through the \(p\)-part of the
cyclotomic extension of conductor \(\ell\).
At an unramified place the class factors through
\(\widehat{\mathbb Z}\), whose degree-two cohomology is zero.
Thus its arithmetic localization is supported only at \(\ell\).
We prove that its localization there is nonzero and determine a useful
normalization simultaneously.

Put \(v=v_\ell\) and \(a=(\ell-1)/p^v\bmod p\).
The standard tame inertia description identifies its \(p\)-part with
\(\mathbb Z_p(1)\). Arithmetic Frobenius acts by the positive power
\(\ell\). The wild and tame inertia statements and conjugation rule are
\cite[Tags 09EE and 0BU5]{C5AStacksTame2026}. The unramified
root-of-unity and Eisenstein interfaces are
\cite[Proposition 7.50, Corollaries 7.51--7.52, Example 7.54,
Proposition 7.55 and Theorem 7.58, pp. 127--131]{C5AMilneANT2020}.
These human results supply the ramification interfaces; the normalized
extension calculation below is given explicitly.
Wild inertia is pro-\(\ell\) and contributes no \(p\)-cohomology.
After killing the other prime-to-\(p\) tame and unramified factors, the
relevant quotient is
\begin{equation}
 T_\ell=\mathbb Z_p\rtimes\mathbb Z_p
 =\langle\tau,\sigma:\sigma\tau\sigma^{-1}=\tau^\ell\rangle,
 \label{eq:aq-odd-proof-5}
\end{equation}
with \(\sigma\) positive Frobenius. The action is continuous because
\(\ell\in1+p\mathbb Z_p\).
The factors discarded here have order prime to \(p\) in every finite
quotient, so inflation preserves \(\mathbb F_p\)-cohomology.
The displayed presentation also follows directly by writing every
element as \(\tau^b\sigma^c\), with \(b,c\in\mathbb Z_p\).

Choose \(\tau\) so that its fixed cyclic coordinate is one modulo
\(p^v\). Such a generator exists: the cyclotomic extension
\(\mathbb Q_\ell(\zeta_\ell)/\mathbb Q_\ell\) is totally ramified of
degree \(\ell-1\), by the Eisenstein polynomial
\(\Phi_\ell(1+X)\). After multiplying \(\sigma\) by an inertia power,
its coordinate can be made zero. This change does not alter \eqref{eq:aq-odd-proof-5} or
its positive residue Frobenius.

For any central extension of \(T_\ell\) by \(\mathbb F_p\), choose
lifts \(S,T\) of \(\sigma,\tau\). Write
\begin{equation}
 S T S^{-1}T^{-\ell}=c^e,                                \label{eq:aq-odd-proof-6}
\end{equation}
where \(c\) is the positive kernel generator. The value \(e\in\mathbb F_p\)
is independent of both lifts: changing \(T\) multiplies the right-hand
side by \(c^{(1-\ell)b}=1\), and changing \(S\) has no effect.
It depends linearly on the extension class.
For the long cyclic extension defining \(\delta_\ell\), the second
coordinates of \(S,T\) can be taken as \(0,1\) in \(C_{p^{v+1}}\).
The second coordinate of the left-hand side is \(1-\ell=-p^v a\).
Consequently
\begin{equation}
 e(\delta_\ell)=-a\ne0.                                \label{eq:aq-odd-proof-7}
\end{equation}
Thus this class is nonzero. Since the local group is one-dimensional,
\(e\) detects every local class. Together with \eqref{eq:aq-odd-proof-3}, its single-place
support proves that the arithmetic inflations of all
\(\delta_\ell\), \(\ell\in\mathcal S_p\), form a finite-support basis
of \(H^2(H_{\mathbb Q},\mathbb F_p)\).

\paragraph{Exact cup coordinates and both signs.}

With trivial coefficients, the cup of characters \(\alpha,\beta\)
is represented by
\[
 c_{\alpha,\beta}(g,h)=\alpha(g)\beta(h).
\]
The corresponding central extension has multiplication
\[
 (b,g)(d,h)=(b+d+\alpha(g)\beta(h),gh).
\]
At \(\ell\), suppose first that \(\alpha(\tau)=1\),
\(\alpha(\sigma)=0\), \(\beta(\tau)=0\), and
\(\beta(\sigma)=b\). Direct multiplication in this extension gives
\[
 e(\alpha\smile\beta)=-b.
\]
There is no power correction from \(T^{-\ell}\), since
\(\alpha(\tau)\beta(\tau)=0\).
If instead \(\alpha(\tau)=0\), \(\alpha(\sigma)=b\),
\(\beta(\tau)=1\), \(\beta(\sigma)=0\), the same multiplication
gives \(e(\alpha\smile\beta)=b\).
These computations use exactly the commutator and positive-Frobenius
conventions in \eqref{eq:aq-odd-proof-5}--\eqref{eq:aq-odd-proof-6}, not a tacit reciprocity sign choice.

For distinct positive indices \(\ell<m\), at \(\ell\) the character
\(\gamma_\ell\) is the normalized ramified character and
\(\gamma_m\) is unramified, taking value \(\gamma_m(\ell)\) on
positive Frobenius. Equation \eqref{eq:aq-odd-proof-7} therefore gives the coefficient
\(a_\ell^{-1}\gamma_m(\ell)\) of \(\delta_\ell\).
At \(m\) the two roles are reversed and the coefficient is
\(-a_m^{-1}\gamma_\ell(m)\).
At every other place where degree-two cohomology can be nonzero,
both characters are unramified, so the local cup is zero.
The arithmetic image of the cup is consequently that of
\begin{equation}
 D_{\ell m}=a_\ell^{-1}\gamma_m(\ell)\delta_\ell
            -a_m^{-1}\gamma_\ell(m)\delta_m.             \label{eq:aq-odd-proof-8}
\end{equation}
For \(\gamma_0\smile\gamma_\ell\), the local roles at \(\ell\)
are unramified first and ramified second. The place \(p\) has zero
degree-two group, and all other contributions vanish. Thus
\begin{equation}
 D_{0\ell}=-a_\ell^{-1}\gamma_0(\ell)\delta_\ell.         \label{eq:aq-odd-proof-9}
\end{equation}
The evaluations on positive Frobenius are the evaluations on the indicated
unit \(\ell\) or \(m\), because Frobenius raises prime-to-residue-characteristic
roots of unity to that positive power. Arbitrary choices of the fixed
cyclic coordinates are allowed: multiplying one coordinate by a unit
multiplies both its character and its long extension class by that unit,
so \eqref{eq:aq-odd-proof-8}--\eqref{eq:aq-odd-proof-9} respect the fixed cyclic coordinates.

\paragraph{The transgression and the whole target basis.}

By \eqref{eq:aq-odd-proof-2} and Kronecker--Weber \cite[I, Theorem 4.16, pp. 49--50]{MilneCFT},
\[
 H^1(A_{\mathrm{ar}},\mathbb F_p)\xrightarrow{\sim}H^1(H_{\mathbb Q},\mathbb F_p).
\]
The five-term sequence for \(1\to K_{\mathrm{ar}}\to H_{\mathbb Q}\to A_{\mathrm{ar}}\to1\) then identifies
\(Y_p=H^1(K_{\mathrm{ar}},\mathbb F_p)^{H_{\mathbb Q}}\) with the kernel of
\(H^2(A_{\mathrm{ar}},\mathbb F_p)\to H^2(H_{\mathbb Q},\mathbb F_p)\).
We explain why this is the positive pushout convention fixed above, independently of any sign convention for a spectral-sequence
differential. Given an invariant character \(\alpha:K_{\mathrm{ar}}\to\mathbb F_p\),
form
\[
 E_\alpha=(\mathbb F_p\times H_{\mathbb Q})/
       \{(-\alpha(k),k):k\in K_{\mathrm{ar}}\}.
\]
The graph being divided out is a closed normal subgroup, by invariance.
The map \(h\mapsto[(0,h)]\) identifies the kernel element
\(k\) with \(+\alpha(k)\), so it splits the pullback of this
central extension to \(H_{\mathbb Q}\). Its class therefore lies in
that kernel.
Conversely, if a central extension of \(A_{\mathrm{ar}}\) becomes trivial over \(H_{\mathbb Q}\),
choose a splitting of its pullback. Its restriction to \(K_{\mathrm{ar}}\) is an
invariant character \(\alpha\), and the map from
\(\mathbb F_p\times H_{\mathbb Q}\) into the extension factors through the
quotient by \(( -\alpha(k),k)\), identifying the original extension
with this positive pushout. If such a pushout is split over \(A_{\mathrm{ar}}\),
\(\alpha\) is the restriction of a character on \(H_{\mathbb Q}\).
Every such character factors through \(U\) and vanishes on \(K_{\mathrm{ar}}\),
so \(\alpha=0\). This proves the precise injectivity and image claim,
as well as its compatibility with the stated convention.

By the arithmetic basis proved above, each cup has a unique finite
combination \(D_{ij}\) of cyclic classes with the same arithmetic image.
The displayed formulas give the explicit combinations in the statement.
In the decomposition \eqref{eq:aq-odd-proof-1}, the arithmetic map is an isomorphism on the
span of the \(\delta_\ell\). Therefore the corrected cups
\[
 \gamma_i\smile\gamma_j-D_{ij}\qquad(i<j)
\]
form a basis of its kernel: their projections to the cup summand are
the distinct basis vectors, and any vector in the kernel has its
cyclic part uniquely determined by its cup part.
Transporting by \eqref{eq:aq-odd-proof-2} and taking inverse positive transgressions yields
the asserted finite-support basis of \(Y_p\).
This proves the claimed classification and the two correction formulas.

\paragraph{The dimension.}
The set \(\mathcal S_p\) is infinite. Given finitely many of its
members, choose a positive integer \(n\) divisible by all of them
and by \(p\). Any prime divisor \(q\) of
\(1+n+\cdots+n^{p-1}>1\) is outside the chosen set and is not \(p\),
since that integer is one modulo each divisor of \(n\).
The residue of \(n\) is nonzero modulo \(q\), and its order divides
\(p\). Order one would make the displayed sum congruent to \(p\),
forcing \(q=p\), a contradiction. Hence its order is \(p\), and
\(q\equiv1\pmod p\). The pairs \((0,\ell)\) give infinitely many
independent classes. There are only countably many pairs in total,
so the dimension is \(\aleph_0\).
\end{proof}

\paragraph{An alternative through Brauer groups.}
The earlier arithmetic-quotient argument uses two different arithmetic
steps: a cyclotomic eigenspace of the Brauer group for global
localization, and a Kummer connecting homomorphism for the local sign.
We give that argument in full, using the elementary unit-group and
positive-pushout computations above as common algebraic steps.

\paragraph{Proof idea.}
Pass to \(L=\mathbb Q(\mu_p)\) and identify trivial coefficients
with \(\mu_p\), keeping the cyclotomic twist in the descent action.
The corresponding nontrivial eigenspace kills the sum target in the
Brauer exact sequence and leaves one local line precisely at the split
primes. Local reciprocity shows that each long cyclic class generates
its line. Comparing the trivial and cyclotomic connecting maps then
computes the cup sign. The same positive pushout and finite-support
kernel decomposition finish all clauses.

\begin{proof}[Alternative proof]\proofanchor{thm:aq-odd-arithmetic-target:proof:brauer-kummer}
The cyclic-resolution and finite-abelian-extension calculations in the
first proof are purely group theoretic. They give
\eqref{eq:aq-odd-proof-1} and the all-degree inflation
\eqref{eq:aq-odd-proof-2} independently of either duality argument.
We now establish the arithmetic input by the Brauer route.

Put \(L=\mathbb Q(\mu_p)\),
\(\Delta=\operatorname{Gal}(L/\mathbb Q)\), and let
\(\chi:\Delta\to\mathbb F_p^\times\) be cyclotomic.
Since \(|\Delta|=p-1\), averaging and Hochschild--Serre give
\(H^2(H_{\mathbb Q},\mathbb F_p)
 =H^2(G_L,\mathbb F_p)^\Delta\).
Choose \(\zeta_p\). The coefficient identification
\(a\mapsto\zeta_p^a\), Kummer theory and Hilbert 90 identify
\(H^2(G_L,\mathbb F_p)\) with \(\operatorname{Br}(L)[p]\).
The cohomological Brauer identification is
\cite[IV, Theorem 3.14 and Corollary 3.16, pp. 137--138]{MilneCFT}.
Under coefficient change, a \(\Delta\)-invariant class becomes a
class \(b\) satisfying \(\delta b=\chi(\delta)b\): applying
\(\delta\) to \(\zeta_p^a\) multiplies the exponent by
\(\chi(\delta)\). Consequently
\[
 H^2(H_{\mathbb Q},\mathbb F_p)
 =\operatorname{Br}(L)[p]^\chi.
\]
The field \(L\) is totally imaginary. The Brauer fundamental exact
sequence and the canonical local invariants give
\[
 0\longrightarrow\operatorname{Br}(L)[p]
 \longrightarrow\bigoplus_{w\text{ finite}}\mathbb F_p
 \xrightarrow{\ \sum\ }\mathbb F_p\longrightarrow0;
\]
see \cite[VIII, Theorem 4.2, p. 241; III, Theorem 1.7 and the
invariant-map construction, pp. 100--106]{MilneCFT}.
Here exactness on \(p\)-torsion follows directly from injectivity of
localization: every finite-support vector of \(p\)-torsion invariants
with zero sum represents a Brauer class killed by \(p\).
Local field automorphisms preserve the normalized valuation and the
positive Frobenius used to define the invariant map. Thus \(\Delta\)
permutes the summands and acts trivially on the sum target.
Taking \(\chi\)-eigenspaces is exact because \(|\Delta|\) is prime
to \(p\). Since \(\chi\ne1\), the final eigenspace is zero.

For a rational prime \(r\) and \(w\mid r\), the permutation module
is \(\mathbb F_p[\Delta/\Delta_w]\). Its \(\chi\)-eigenspace is
a line if \(\chi|_{\Delta_w}=1\), and zero otherwise. The character
\(\chi\) is faithful, so this is precisely complete splitting of
\(r\) in \(L\), equivalently \(r\equiv1\pmod p\).
The prime \(p\) has full decomposition group; real places have no
positive-degree \(\mathbb F_p\)-cohomology. The same restriction and coefficient-change argument
over each completion identifies these eigenspaces with
\(H^2(\mathbb Q_r,\mathbb F_p)\). Hence localization itself is
\[
 H^2(H_{\mathbb Q},\mathbb F_p)
 \xrightarrow{\sim}
 \bigoplus_{\ell\in\mathcal S_p}H^2(\mathbb Q_\ell,\mathbb F_p),
\]
with one-dimensional local summands and finite support. There is no
remaining sum relation: its target has trivial character.

The character defining \(\delta_\ell\) is unramified away from
\(\ell\); its class is zero there because
\(H^2(\widehat{\mathbb Z},\mathbb F_p)=0\).
At \(\ell\), local reciprocity identifies the maximal abelian
pro-\(p\) quotient with \(\mathbb Z_p\times C_{p^{v_\ell}}\):
its factors are the valuation and the \(p\)-torsion in
\(\mathbb Z_\ell^\times\); see
\cite[I, Theorem 1.1, p. 20; III, Theorem 3.1, p. 107]{MilneCFT}.
The cyclotomic coordinate is an isomorphism on this torsion factor,
as also follows from total ramification of
\(\mathbb Q_\ell(\zeta_\ell)/\mathbb Q_\ell\).
If \(\delta_\ell\) vanished locally, the character to
\(C_{p^{v_\ell}}\) would lift to \(C_{p^{v_\ell+1}}\).
Every homomorphism from the torsion factor into the latter cyclic
group has image in its subgroup of multiples of \(p\); its reduction
cannot generate \(C_{p^{v_\ell}}\). This contradiction proves that
\(\delta_\ell\) generates its local line. Its arithmetic images
therefore give the global basis.

Write \(v=v_\ell\), and let \(\eta_\ell\) be the unramified
character with value one on positive Frobenius. Because
\(\mu_{p^v}\subset\mathbb Q_\ell\), its cyclotomic action modulo
\(p^{v+1}\) has the form
\[
 \chi_p(g)=1+p^v\tau(g),\qquad
 \tau=a_\ell\eta_\ell\pmod p.
\]
Lift the chosen cyclic character as a cochain into
\(\mathbb Z/p^{v+1}\mathbb Z\). Its differential for trivial
coefficients, divided by \(p^v\), represents \(\delta_\ell\).
For cyclotomic coefficients the differential acquires the term
\(\tau(g)\gamma_\ell(h)\). This latter connecting class is zero:
it is the connecting map for
\[
 1\longrightarrow\mu_p\longrightarrow\mu_{p^{v+1}}
 \xrightarrow{z\mapsto z^p}\mu_{p^v}\longrightarrow1,
\]
and the induced map on first cohomology is the surjection
\(\mathbb Q_\ell^\times/(\mathbb Q_\ell^\times)^{p^{v+1}}
\to\mathbb Q_\ell^\times/(\mathbb Q_\ell^\times)^{p^v}\)
by Kummer theory and Hilbert 90
\cite[II, Proposition 1.22, pp. 66--67]{MilneCFT}.
Thus, using odd-degree graded commutativity,
\[
 \operatorname{loc}_\ell(\delta_\ell)
 =-\tau\smile\gamma_\ell
 =a_\ell\gamma_\ell\smile\eta_\ell.
\]
For \(\ell<m\), the other character at \(\ell\) is
\(\gamma_m(\ell)\eta_\ell\), giving the first term of
\eqref{eq:aq-odd-correction-lm}. At \(m\), the order of the ramified
and unramified factors reverses, giving the negative second term.
For \(\gamma_0\smile\gamma_\ell\), it gives
\(-a_\ell^{-1}\gamma_0(\ell)\delta_\ell\). Every other local
contribution is zero by unramifiedness or vanishing of the local
second cohomology. This proves both formulas and uniqueness.

Finally Kronecker--Weber gives
\(H^1(H_{\mathbb Q},\mathbb F_p)=H^1(U,\mathbb F_p)\)
\cite[I, Theorem 4.16, pp. 49--50]{MilneCFT}.
The positive-pushout argument in the first proof therefore identifies
\(Y_p\) with the arithmetic inflation kernel. In the direct-sum
basis \eqref{eq:aq-odd-proof-1}, the cyclic summand maps isomorphically
onto the arithmetic group; the kernel is exactly the graph on the
corrected cups. This proves all finite-support assertions. The
prime-divisor argument at the end of the first proof, which uses no
localization theorem, proves the dimension assertion as well.
\end{proof}

The target computed here belongs to the arithmetic subgroup
\(H_{\mathbb Q}\). Its computation does not determine the image of
restriction from the full Grothendieck--Teichm\"uller group and does not
decide whether \(B_{\mathrm{rel}}=0\).
\space
\section{The cubic character on the arithmetic kernel}
\label{sec:aq-cubic-arithmetic-kernel}

The cubic coefficient gives a finer comparison between the kernel of
the multiplier and the simultaneous kernel of the multiplier and the
radical coordinate.  On the latter kernel its exact image is the
eightfold two-adic lattice, and the arithmetic subgroup already reaches
that entire image.  The proof uses a parity consequence of the pentagon
in a finite Artin action, followed by an arithmetic conjugation.
Two coefficient arguments are given: one uses two pentagon
coefficients, and the other combines the cycle relations with one
pentagon coefficient.  Their common arithmetic conclusion is proved once.

The collection uses Lazard's graded Lie ring
(Lemma~\ref{lem:aq-lower-central-lie-ring}) and Magnus's
noncommutative-series method
\cite[Chapter I, Theorem (2.1), pp.~109--110]{C5ALazard1954}
\cite[\S2, equations (8)--(9), Theorem III, p.~111]{C5AMagnus1937}.
The braid substitutions are Artin's inverse-generator action in
Lemma~\ref{lem:aq-artin-braid-action}
\cite[equation (15), p.~113]{C5AArtin1947}.

Retain \(G_\lambda\), \(\beta_3\), \(H_{\mathbb Q}\),
\(N_{\mathrm{ar}}\) and \(K_{\mathrm{ar}}=H_{\mathbb Q}\cap
N_{\mathrm{ar}}\) from the preceding sections.  For \(g\in G_\lambda\)
put
\begin{equation}\label{eq:aq-cubic-magnus-coordinate}
 m_3(g)=[S^2T]f_g=\operatorname{pr}_2\beta_3(g)\in\mathbb Z_2,
 \qquad x=1+S,\quad y=1+T.
\end{equation}
The equality follows from \eqref{eq:aq-lc-beta-definition}: the
coefficient of \(S^2T\) in \([S,[S,T]]\) is one, and that in
\([T,[S,T]]\) is zero.  Thus \(m_3\) is continuous and additive on
\(G_\lambda\), with the weight given by
\eqref{eq:aq-lc-cubic-weight}.

\begin{proposition}[Divisibility and the cubic character]
\label{prop:aq-cubic-magnus-eight}
\label{prop-aq-cubic-magnus-eight}
For every actual element of the simultaneous kernel,
\begin{equation}\label{eq:aq-cubic-divisibility-eight}
 m_3(N_{\mathrm{ar}})\subseteq8\mathbb Z_2.
\end{equation}
Consequently
\begin{equation}\label{eq:aq-cubic-character}
 \eta_3:N_{\mathrm{ar}}\longrightarrow\mathbb F_2,
 \qquad \eta_3(n)=\frac{m_3(n)}8\pmod2
\end{equation}
is a continuous \(G\)-invariant homomorphism.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[p.~113, equation~(15)]{C5AArtin1947}.
The component results used here are Lemma~\ref{lem:aq-artin-braid-action}, Lemma~\ref{lem:aq-degree-four-pentagon-rigidity}, with their source credits.}

\paragraph{Proof idea.}
The collected expression through degree four first makes the cubic
coefficient divisible by four.  In Artin's finite characteristic-two
action through degree six, the lower collected factors are involutions;
their even exponents therefore remove them completely.  Two coefficients
of the residual weight-five pentagon force the only commutator detected
by the Schreier coordinate to have even exponent.  The resulting
congruence modulo sixteen gives the claimed extra factor of two.

\begin{proof}\proofanchor{prop:aq-cubic-magnus-eight:proof}
Write \(b=\beta_3(n)\) and use the exact collection
\eqref{eq:aq-lc-collected-unique-values}:
\begin{equation}\label{eq:aq-cubic-lower-factor}
 f_n=L_b h,\qquad
 L_b=d_3^b e_3^b u_4^{-b}v_4^{-b}w_4^{-b},
 \qquad h\in\Gamma_5F.
\end{equation}
The Schreier recurrence \eqref{eq:aq-lc-schreier-conjugation} gives
\[
 \ell_2(d_3)=2,\quad \ell_2(e_3)=0,\quad
 \ell_2(u_4)=-4,\quad \ell_2(v_4)=\ell_2(w_4)=0.
\]
Since \(\ell_2\) is additive on \(\mathcal W_2\),
\(\ell_2(L_b)=6b\).  The depth formula
\eqref{eq:aq-lc-schreier-depth} therefore gives
\begin{equation}\label{eq:aq-cubic-initial-congruence}
 \rho_2(g)\equiv6\beta_3(g)\pmod{8\widehat{\mathbb Z}}
 \quad(g\in G_\lambda),\qquad m_3(n)\in4\mathbb Z_2.
\end{equation}
The last assertion uses \(\rho_2(n)=0\), injectivity of multiplication
by two, and the fact that three is a two-adic unit.

The following six words generate the next graded piece:
\begin{equation}\label{eq:aq-cubic-weight-five-words}
 \begin{aligned}
 E_1&=[x,u_4],&E_2&=[y,u_4],&E_3&=[y,v_4],\\
 E_4&=[y,w_4],&E_5&=[c_2,d_3],&E_6&=[c_2,e_3].
 \end{aligned}
\end{equation}
Indeed \(\Gamma_5F/\Gamma_6F\) is generated by brackets of
\(x,y\) with the three generators of \(\Gamma_4F/\Gamma_5F\).
The two brackets not already in the list satisfy
\[
 [x,v_4]=[y,u_4]+[c_2,d_3],\qquad
 [x,w_4]=[y,v_4]+[c_2,e_3]
\]
in the graded Lie ring.  Compactness extends integral generation to
profinite coefficients.  Thus, without needing independence of this
list, choose \(\alpha_1,\ldots,\alpha_6\in\widehat{\mathbb Z}\) with
\begin{equation}\label{eq:aq-cubic-residual-collection}
 h\equiv E_1^{\alpha_1}\cdots E_6^{\alpha_6}
                \pmod{\Gamma_6F}.
\end{equation}
The two-adic coordinates in this expression are uniquely determined.
To see this directly, expand the leading Lie words in two letters
\(S,T\).  The following coefficient blocks are separated by multidegree:
\begin{equation}\label{eq:aq-cubic-unit-blocks}
\begin{array}{c|c|c}
 \text{columns}&\text{coefficient words}&\text{matrix}\\\hline
 E_1&S^4T&(1)\\
 E_2,E_5&S^3T^2,\ S^2TST&
       \begin{pmatrix}-1&0\\3&-1\end{pmatrix}\\
 E_3,E_6&S^2T^3,\ STST^2&
       \begin{pmatrix}1&0\\-2&-1\end{pmatrix}\\
 E_4&ST^4&(-1)
\end{array}
\end{equation}
All four determinants are units.  Together with the preceding Jacobi
spanning argument, these blocks prove that the images of the six words
form a basis in the degree-five quotient of the free pro-\(2\) group.
Indeed, continuous Magnus coefficients detect any proposed relation,
and the unit blocks force every coefficient to vanish.  This verifies
integrality at two without a rational change of basis or a saturation
assumption.  The first argument below needs only generation; this basis
calculation also fixes the coordinates in the alternative argument.

The Schreier recurrence gives
\begin{equation}\label{eq:aq-cubic-residual-schreier}
 \ell_2(E_1)=8,\qquad \ell_2(E_i)=0\quad(2\le i\le6).
\end{equation}
For \(E_2,E_3,E_4\) the outer generator is \(y\), and for
\(E_5,E_6\) it has even total \(x\)-exponent.

Apply Artin's action from Lemma~\ref{lem:aq-artin-braid-action}, in
the convention of \cite[p.~113, equation~(15)]{C5AArtin1947}, to
\begin{equation}\label{eq:aq-cubic-finite-artin-algebra}
 \mathcal T_6^{(2)}=
 \mathbb F_2\langle X_1,X_2,X_3,X_4\rangle/I^7,
 \qquad I=(X_1,X_2,X_3,X_4).
\end{equation}
This algebra is finite.  Its finite braid image is a continuous image
of the profinite pure braid group, so the actual pentagon can be
evaluated there.

For a filtered automorphism \(A\), write \(A\in U_r\) when
\((A-1)(I^j)\subseteq I^{j+r}\) for all \(j\ge1\).
The filtered-operator calculation in the proof of
Lemma~\ref{lem:aq-degree-four-pentagon-rigidity} gives
\([U_r,U_s]\subseteq U_{r+s}\).
The pure braid arguments lie in \(U_1\), so evaluations of
\(d_3,e_3\) lie in \(U_3\) and those of \(u_4,v_4,w_4\)
lie in \(U_4\).  Every \(A=1+D\in U_3\) has square one:
\[
 A^2=1+2D+D^2=1,
 \qquad D^2(I)\subseteq I^7=0.
\]
Constants are fixed.  Since \(b\) is even modulo two by
\eqref{eq:aq-cubic-initial-congruence}, every evaluation of \(L_b\)
is the identity.  This removes the lower terms as actual automorphisms
of the finite algebra, not merely as selected coefficients.

Use the integral leading derivations \(D_{ij}\) of
\eqref{eq:aq-lc-pure-derivations}.  For a pair \((P,Q)\), let
\(E_i(P,Q)\) mean the corresponding Lie word from
\eqref{eq:aq-cubic-weight-five-words}, with operator commutators.
These derivations raise degree by five.  The signed pentagon pairs are
\[
\begin{array}{c|c|c}
 j&(P_j,Q_j)&\sigma_j\\\hline
 1&(D_{12},D_{23}+D_{24})&+1\\
 2&(D_{13}+D_{23},D_{34})&+1\\
 3&(D_{23},D_{34})&-1\\
 4&(D_{12}+D_{13},D_{24}+D_{34})&-1\\
 5&(D_{12},D_{23})&-1
\end{array}
\]
Consider the two coefficient functionals in the image of \(X_1\),
at the words
\[
 W_1=X_1^3X_2X_4X_3,\qquad W_2=X_1^2X_2X_1X_3X_4.
\]
The next table lists the integer coefficients of
\(\sigma_jE_i(P_j,Q_j)(X_1)\).  Thus its rows already include the
pentagon signs:
\begin{equation}\label{eq:aq-cubic-parity-table}
\begin{array}{c|c|rrrrrr}
 \text{word}&j&E_1&E_2&E_3&E_4&E_5&E_6\\\hline
 W_1&1&0&1&0&0&0&0\\
 W_1&2&-1&0&0&0&0&0\\
 W_1&3&0&0&0&0&0&0\\
 W_1&4&2&-2&0&0&2&0\\
 W_1&5&0&0&0&0&0&0\\\hline
 W_1&\text{sum}&1&-1&0&0&2&0\\\hline
 W_2&1&0&0&0&0&-1&0\\
 W_2&2&-1&0&0&0&0&0\\
 W_2&3&0&0&0&0&0&0\\
 W_2&4&7&-3&0&0&1&0\\
 W_2&5&0&0&0&0&0&0\\\hline
 W_2&\text{sum}&6&-3&0&0&0&0
\end{array}
\end{equation}
For each entry, use \(D_{ij}(X_i)=[X_j,X_i]\),
\(D_{ij}(X_j)=[X_i,X_j]\), and zero on the remaining generators;
then apply the Leibniz rule and \([D,E]=DE-ED\) recursively.
This is a finite integer coefficient identity, before reduction
modulo two.  It also has a direct verification using integral matrices.
For a target word \(X_{j_1}\cdots X_{j_6}\), assign
\[
 M_i=\sum_{\{r:j_r=i\}}E_{r-1,r}\in\operatorname{Mat}_7(\mathbb Z)
 \quad(1\le i\le4).
\]
A product of six such matrices has a nonzero \((0,6)\)-entry precisely
when its letters are that target word, and then the entry is one.
Words of other degrees cannot contribute.  Evaluating the actual Artin
substitutions on the unipotent matrices \(1+M_i\), with inverses given
by their finite geometric series, therefore extracts the same Magnus
coefficient from the \((0,6)\)-entry of the image of \(X_1\).
The signed commutator evaluations reproduce the two rows of
\eqref{eq:aq-cubic-parity-table}.  This verifies the displayed finite
identities; the application to every element of \(N_{\mathrm{ar}}\)
is supplied by the preceding continuous finite action.

The actual pentagon for \(f_n\) now reduces to that of \(h\) in
\(\mathcal T_6^{(2)}\).  Terms of \(\Gamma_6F\) raise degree by
six and act trivially.  The remaining \(U_5\) actions add in their
leading degree, with exponents reduced modulo two.  The two sum rows
therefore give
\[
 \alpha_1-\alpha_2+2\alpha_5\equiv0\pmod2,
 \qquad 6\alpha_1-3\alpha_2\equiv0\pmod2.
\]
Their sum is congruent to \(\alpha_1\), so \(\alpha_1\) is even.
Together with \eqref{eq:aq-cubic-lower-factor},
\eqref{eq:aq-cubic-residual-collection} and the Schreier depth formula,
this gives
\[
 0=\rho_2(n)\equiv6b+8\alpha_1\pmod{16\widehat{\mathbb Z}}.
\]
Thus \(6m_3(n)\in16\mathbb Z_2\), and hence
\(m_3(n)\in8\mathbb Z_2\).  Every step is a necessary consequence
of the defining relations for the given actual element.

Division by eight is a continuous homomorphism
\(8\mathbb Z_2\to\mathbb Z_2\), so \(\eta_3\) is continuous
and additive.  Finally \eqref{eq:aq-lc-cubic-weight} yields
\[
 \eta_3(hnh^{-1})=\lambda_h^3\eta_3(n)=\eta_3(n)
 \quad\text{in }\mathbb F_2,
\]
because the two-adic component of \(\lambda_h\) is odd.
\end{proof}

\paragraph{Alternative argument using the cycle relations.}
The degree-five coordinate detected by the Schreier functional can also
be eliminated by combining the two cycle relations with a single
pentagon coefficient.  The integral basis blocks above make the
reduction at two explicit; the residue calculation and the character
construction remain those already proved.

\begin{proof}[Alternative proof of the parity step]
\proofanchor{prop:aq-cubic-magnus-eight:proof-cycles}
Work in the free pro-\(2\) quotient and write \(b=m_3(n)\).
By \eqref{eq:aq-cubic-initial-congruence}, \(b\) is even.
In the Magnus algebra \(\mathbb F_2\langle\!\langle S,T\rangle\!\rangle\),
the factors \(d_3,e_3\) start in degree three and
\(u_4,v_4,w_4\) in degree four.  An even power of any of them is one
modulo the sixth augmentation power: its linear deviation has even
coefficient, while every square deviation has degree at least six.
This holds for all two-adic exponents by continuity.  Consequently
\[
 f_n=1+L+O(I^6),\qquad
 L=\alpha_1E_1(S,T)+\cdots+\alpha_6E_6(S,T),
\]
with the coordinates reduced modulo two.  The genuine two-cycle and
three-cycle relations imply
\[
 L(S,T)+L(T,S)=0,\qquad
 L(S,T)+L(-S-T,S)+L(T,-S-T)=0.
\]
Only the linear term of \((xy)^{-1}\) enters, since \(L\) is homogeneous
of degree five.  Higher terms and the order of the three factors cannot
change this degree.

The two indicated cycle coefficients and the first pentagon coefficient
from \eqref{eq:aq-cubic-parity-table} are the following integer rows,
subsequently reduced modulo two:
\begin{equation}\label{eq:aq-cubic-cycle-certificate}
\begin{array}{c|c|rrrrrr}
 \text{relation}&\text{coefficient}&\alpha_1&\alpha_2&\alpha_3&
 \alpha_4&\alpha_5&\alpha_6\\\hline
 \text{two-cycle}&S^4T&1&0&0&-1&0&0\\
 \text{three-cycle}&S^3T^2&3&-3&0&3&0&0\\
 \text{pentagon on }X_1&W_1&1&-1&0&0&2&0
\end{array}
\end{equation}
The first two rows are obtained by substituting the six brackets in
\eqref{eq:aq-cubic-weight-five-words}; the last has the complete signed
five-term expansion in \eqref{eq:aq-cubic-parity-table}.
For the pentagon, substitution into the first deviations of the pure
braids gives exactly \(L(P_j,Q_j)\): all other operator terms raise
degree further.  In \(\mathcal T_6^{(2)}\), strictly positive-degree
endomorphisms form a nilpotent ideal, whose group \(1+A\) is a finite
\(2\)-group.  Thus these substitutions are continuous evaluations of
the actual profinite pentagon through the free pro-\(2\) quotient;
they do not posit that an arbitrary homogeneous solution is a group
element.

The sum of the three rows is \((5,-4,0,2,2,0)\), which is the first
coordinate vector modulo two.  Therefore \(\alpha_1\) is even.
The already established congruence
\(0\equiv6b+8\alpha_1\pmod{16\mathbb Z_2}\) now gives
\(b\in8\mathbb Z_2\).  Division by eight, additivity and the odd
conjugation multiplier give the same continuous invariant character
as in the first proof.
\end{proof}

The arithmetic image calculation is strengthened to the simultaneous
kernel of every rational Kummer coordinate in
Proposition~\ref{prop:aq-cubic-arithmetic-witness}. That proposition
proves \(m_3(K_{\mathrm{ar}})=m_3(N_{\mathrm{ar}})=8\mathbb Z_2\)
as well as the stronger radical-kernel assertion, with one common
proof. Its nonzero arithmetic character does not descend to the
relative quotient that kills the arithmetic subgroup.

\subsection{The distribution and measure proof}

An integral measure of total mass zero on \(1+4\mathbb Z_2\)
has its second moment in \(8\mathbb Z_2\). This gives a third proof
of the cubic divisibility, through the distribution argument of
\cite[Proposition~8.3]{C5AArithmeticQuotient2026} and the published results stated below.
For \(n\in N_{\mathrm{ar}}\), write \(f=f_n\). Since
\(\rho_2(n)=0\), Corollary~\ref{cor:iv-zero-coordinate-modular} gives
\begin{equation}\label{eq:aq-cubic-conditional-modular}
 f(x,y^2)f(y,x^2)=1
 \quad\text{in }\widehat F_2/
 \overline{\langle\!\langle(xy)^2\rangle\!\rangle}.
\end{equation}
The distribution identities and a corrected Fox-derivative calculation
construct the measure; its support and vanishing mass force the
second-moment divisibility. The modular identity is used only on the
zero-coordinate subgroup.

\begin{proof}[A distribution proof of the cubic divisibility]
\proofanchor{prop:aq-cubic-magnus-eight:proof-distribution-conditional}
\par\medskip\noindent\textit{Distribution and the word identities.}\quad
In the index-two subgroup of \(\widehat F_2\), use the free profinite
basis
\[
 W=xyx^{-1},\qquad X=x^2,\qquad Y=y,
 \qquad f=F(W,X,Y).
\]
The vanishing Schreier coordinate and \(f\in\widehat F_2'\)
place \(F\) in the commutator subgroup of the free group on these
three generators.  The zero-coordinate instance of Enriquez's
full profinite distribution theorem gives
\begin{equation}\label{eq:aq-cubic-conditional-distribution}
 f(x,y)=F(xyx^{-1},x^2,y)=F(1,x,y).
\end{equation}
The precise imported interface is Theorem~8.1, equation~(50), with
its proof and Lemmas~8.2--8.5 on author pages~30--32
\cite{C5AEnriquez2007}.  Inversion of the two generators commutes
with the cyclic-cover substitution, so that the zero-coordinate
specialization has the displayed form in the present convention.

Furusho's Lemmas~4.1--4.2, under the zero-coordinate hypothesis and
\eqref{eq:aq-cubic-conditional-modular}, give
\begin{equation}\label{eq:aq-cubic-conditional-dihedral}
 F(W,X,Y)F(X^{-1}W^{-1}Y^{-1},Y,X)=1
\end{equation}
and, writing \(Z=(WXY)^{-1}\),
\begin{equation}\label{eq:aq-cubic-conditional-four}
 F(W,X,Y)F(Z,W,X)F(Y,Z,W)F(X,Y,Z)=1.
\end{equation}
These are the word identities on printed pages~105--106 of \cite{C5AFurusho2003}; their modular hypothesis is retained.

\par\medskip\noindent\textit{The Fox calculation and a sign correction.}\quad
Let \(a,b,c\) be the abelianized continuous Fox derivatives of
\(F\) in \(W,X,Y\), respectively.  Calculations may be made in
the completed two-adic group ring of the abelianized free pro-two
group.  Since \(F\) abelianizes to one, the fundamental Fox identity is
\begin{equation}\label{eq:aq-cubic-conditional-fox-fundamental}
 (W-1)a(W,X,Y)+(X-1)b(W,X,Y)+(Y-1)c(W,X,Y)=0.
\end{equation}
This is the identity used in Furusho's equation~(7), printed page~106.
It follows directly by abelianizing
\(F-1=F_W(W-1)+F_X(X-1)+F_Y(Y-1)\).

In the following abelianized formulas, \(Z=(WXY)^{-1}\).
Differentiating \eqref{eq:aq-cubic-conditional-dihedral} gives
\begin{align}
 a(W,X,Y)&=X^{-1}W^{-1}a(Z,Y,X),
 \label{eq:aq-cubic-conditional-fox-a}\\
 b(W,X,Y)&=X^{-1}a(Z,Y,X)-c(Z,Y,X),
 \label{eq:aq-cubic-conditional-fox-b}\\
 c(W,X,Y)&=Za(Z,Y,X)-b(Z,Y,X).
 \label{eq:aq-cubic-fox-correction}
\end{align}
\proofanchor{eq:aq-cubic-fox-correction:proof}
Indeed, the Fox derivatives in \(W,X,Y\) of the first substituted
word \(X^{-1}W^{-1}Y^{-1}\) are
\(-X^{-1}W^{-1},-X^{-1},-X^{-1}W^{-1}Y^{-1}\).
The other substituted words are \(Y,X\).  Thus the derivative in
\(Y\) of the second factor of
\eqref{eq:aq-cubic-conditional-dihedral}, after abelianization,
is \(-Za(Z,Y,X)+b(Z,Y,X)\).  The product has derivative zero,
which proves \eqref{eq:aq-cubic-fox-correction} with the minus sign.
Furusho's printed equation~(14), page~107, has a plus sign before
this last derivative.  The correction here is confined to this Fox
identity under the displayed two-factor relation; it makes no claim
against the broader conclusions of that article.

For example, the formal word \(F=[X,Y]^2\) satisfies
\eqref{eq:aq-cubic-conditional-dihedral}.  Its derivatives are
\(a=0\), \(b=2(1-Y)\), \(c=2(X-1)\).
The minus sign in \eqref{eq:aq-cubic-fox-correction} gives the stated
\(c\); the printed plus sign gives its negative.  This word is a
formal sign test, not an asserted Grothendieck--Teichm\"uller element.

Abbreviate the four abelianized triples by
\[
 P=(1,t,t^{-2}),\quad Q=(t,1,t),\quad
 R=(t^{-2},t,1),\quad S=(t,t^{-2},t).
\]
The three Fox formulas imply
\[
 a_R=ta_Q,\qquad b_R=t^{-1}a_Q-c_Q,
 \qquad c_P=ta_S-b_S.
\]
The derivative in \(W\) of
\eqref{eq:aq-cubic-conditional-four}, evaluated at \(Q\), is
\[
 a_Q+b_R+c_S-t^{-2}(a_R+b_S+c_P)=0.
\]
Here the abelianized Fox derivative of \((WXY)^{-1}\) in \(W\)
is \(-Z\).  Substitution of the preceding three identities yields
\(c_S-t^{-1}a_S=c_Q-a_Q\).  Applying
\eqref{eq:aq-cubic-conditional-fox-fundamental} at \(S\), and
using \(c_P=ta_S-b_S\), therefore gives
\begin{equation}\label{eq:aq-cubic-conditional-specialized-fox}
 (t^{-2}-1)c_P=(t-1)(c_Q-a_Q).
\end{equation}

Let \(\overline{f_y}(U,V)\) denote the abelianized Fox derivative
of \(f\) in its second generator.  The first expression in
\eqref{eq:aq-cubic-conditional-distribution} gives
\[
 \overline{f_y}(U,V)=U a(V,U^2,V)+c(V,U^2,V),
\]
whereas the second expression gives
\(\overline{f_y}(U,V)=c(1,U,V)\).  Consequently
\[
 \overline{f_y}(-1,t)=c_Q-a_Q,
 \qquad \overline{f_y}(t,t^{-2})=c_P.
\]
Define the integral beta series by
\[
 B_f(U,V)=1+(V-1)\overline{f_y}(U,V).
\]
Equation~\eqref{eq:aq-cubic-conditional-specialized-fox} now reads
\begin{equation}\label{eq:aq-cubic-conditional-beta-specialization}
 B_f(t,t^{-2})=B_f(-1,t).
\end{equation}

\par\medskip\noindent\textit{The full-group beta interface and duplication.}\quad
The beta--gamma factorization attributed to Ihara's Proposition~1.6.1
in Furusho's section~2.3, printed page~101, concerns the full profinite
group.  Cancellation of the gamma factors supplies the symmetric
cocycle identities
\begin{equation}\label{eq:aq-cubic-conditional-beta-cocycle}
 B_f(U,V)=B_f(V,U),\qquad
 B_f(U,V)B_f(UV,W)=B_f(V,W)B_f(U,VW).
\end{equation}
The source scope here is the factorization as reported in
\cite{C5AFurusho2003,C5AIhara1999}; the original Ihara proof was
not personally read.  The further multiplication identities attributed
to Anderson on that page have arithmetic scope and are not imported
as identities for the full group.

The identities can be used integrally in the completed two-adic group
ring.  Furusho's printed page~101 explicitly realizes Anderson's
completed group ring \(A_2\) as functions on
\((\mathbb Q/\mathbb Z)^2\) with values in
\(\widehat{\mathbb Z}\otimes\mathbb Q^{\mathrm{ab}}\), and
states Ihara's factorization for every full profinite group element
and every pair of torsion arguments.  Choose a place above two.
The resulting identities hold at all characters of order dividing
\(2^r\), in every variable.  The Fourier character matrix separates
the finite group algebra over an algebraic closure of
\(\mathbb Q_2\), after inversion of two.  The corresponding
integral group algebra is a finite free \(\mathbb Z_2\)-module,
so it has no two-torsion: each such identity already holds integrally.
Passage to the inverse limit yields
\eqref{eq:aq-cubic-conditional-beta-cocycle} in
\(\mathbb Z_2[[U-1,V-1,W-1]]\).
Only after this integral descent do we use continuous specializations
such as \(U=-1\) of the beta identity; no formal or analytic
convergence assertion about a gamma series at that point is needed.

The fundamental Fox identity for \(f\), and the regular sequence
\(U-1,V-1\), give an integral series \(R\) such that
\[
 B_f(U,V)=1+(U-1)(V-1)R(U,V).
\]
The two- and three-cycle relations give
\[
 R(U,V)=R(V,U),
\]
\[
 R(U,V)+(UV)^{-1}R(V,(UV)^{-1})
       +V^{-1}R((UV)^{-1},U)=0.
\]
Putting \(V=U^{-1}\) and then \(V=1\), and using symmetry,
gives two identities whose difference is
\((U-1)R(U,U^{-1})=0\).  The coefficient ring is an integral
domain, hence
\[
 R(U,U^{-1})=0,\qquad R(U^{-1},1)=-UR(U,1).
\]
For \(q(U)=(U-1)R(U,1)\), it follows that
\[
 q(U^{-1})=q(U),\qquad B_f(U,U^{-1})=1.
\]
Applying the cocycle to \((t,t,t^{-2})\), then using
\eqref{eq:aq-cubic-conditional-beta-specialization}, gives
\(B_f(t,t)=B_f(-1,t)\).
Differentiating the cocycle in its third variable at one yields
\[
 B_f(U,V)^{-1}V\frac{\partial B_f}{\partial V}(U,V)
       =q(UV)-q(V).
\]
The total logarithmic derivative on the diagonal has two equal
summands by symmetry.  Differentiating \(B_f(t,t)=B_f(-1,t)\)
therefore proves the normalized duplication identity
\begin{equation}\label{eq:aq-cubic-conditional-duplication}
 q(U)+q(-U)=2q(U^2).
\end{equation}
All substitutions are continuous in the two-adic formal ring;
in particular \(-1-1=-2\) lies in its maximal ideal.

\par\medskip\noindent\textit{The integral measure and the cubic moment.}\quad
The ring \(\mathbb Z_2[[U-1]]\) is the completed group ring
\(\mathbb Z_2[[\mathbb Z_2]]\).  Concretely, the ideals
\((2^a,U^{2^r}-1)\) are cofinal with the powers of
\((2,U-1)\): in each finite quotient the augmentation variable
is nilpotent modulo two, and the binomial coefficients show that
\(U^{2^r}-1\) tends to zero in the latter topology.  Thus an
integral series determines, and is determined by, the compatible
coefficients on all finite cyclic quotients, equivalently a bounded
\(\mathbb Z_2\)-valued measure on \(\mathbb Z_2\).

Write \(q(U)=\int U^t\,d\mu(t)\).  Its total mass is
\(q(1)=0\), and \(q(U^{-1})=q(U)\) says that \(\mu\)
is invariant under \(t\mapsto-t\).  Equation~
\eqref{eq:aq-cubic-conditional-duplication} says
\[
 2\mu|_{2\mathbb Z_2}=2[2]_*\mu.
\]
The module of these measures is torsion-free, so the factors of two
cancel.  In particular, both the even and the odd subsets have mass
zero.  Reflection interchanges \(1+4\mathbb Z_2\) and
\(3+4\mathbb Z_2\); their equal masses sum to zero.  Hence
\(\nu_+=\mu|_{1+4\mathbb Z_2}\) has mass zero.

Put \(a_j=[S^jT]f(1+S,1+T)\).  The Fox identity identifies
\[
 q(1+S)=\sum_{j\geq0}a_jS^j.
\]
Here \(a_0=a_1=0\), since \(f\) has no terms below degree
three.  Therefore
\[
 \int t\,d\mu=0,\qquad \int t^2\,d\mu=2a_2.
\]
The even-part second moment is four times the whole second moment;
thus the odd-part second moment is \(-6a_2\).  Reflection equates
the second moments on the two odd residue classes, so
\[
 \int t^2\,d\nu_+(t)=-3a_2.
\]
Since \(\nu_+\) has mass zero and
\(t^2-1\in8\mathbb Z_2\) on its support, this yields
\[
 -3a_2=\int(t^2-1)\,d\nu_+(t)\in8\mathbb Z_2.
\]
The factor three is a two-adic unit.  Consequently
\(a_2=m_3(n)\in8\mathbb Z_2\), as claimed. This moment calculation
gives no uniform higher-weight bound.
\end{proof}
\space
\section{Dihedral actions and a residual reduction}
\label{sec:aq-dihedral-joint}

The arithmetic affine quotient is realized by the action on all finite
dihedral quotients of the free profinite group.  This family includes
nonnilpotent groups, but it does not exhaust the finite quotients.
Combining it with the class-five action gives a zero relative abelian
quotient and a precise reduction of the full relative obstruction to a
proper subgroup of its affine kernel.

Retain $G=\widehat{\mathrm{GT}}$, $F=\widehat F(x,y)$, and the convention
$[a,b]=aba^{-1}b^{-1}$.  The action is
\[
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g.
\]
Write $G_\lambda=\ker\lambda$ and retain
$H_{\mathbb Q},N_{\mathrm{ar}},K_{\mathrm{ar}},A_{\mathrm{ar}}$ from
Theorem~\ref{thm:aq-arithmetic-affine-quotient}.  In particular,
$N_{\mathrm{ar}}=\ker(\lambda,\rho_2)$,
$K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H_{\mathbb Q}$, and
$G=N_{\mathrm{ar}}H_{\mathbb Q}$.  The relative factor of
Theorem~\ref{thm:aq-marked-abelian-quotient} is denoted by
$B_{\mathrm{rel}}$.

Let $q_5$ be the action on $F/\Gamma_6F$, and let
$\beta_3:G_\lambda\to\widehat{\mathbb Z}$ be the cubic coordinate.
The calculation in Theorem~\ref{thm:aq-low-central-relative-vanishing} gives
\begin{equation}\label{eq:aq-joint-cubic-interface}
 \ker(q_5|_{G_\lambda})=\ker\beta_3,\qquad
 \beta_3(gng^{-1})=\lambda_g^3\beta_3(n)
 \quad(g\in G,\ n\in G_\lambda).
\end{equation}
Its two-adic component is $m_3$.  Proposition~\ref{prop:aq-cubic-arithmetic-witness}
gives
\begin{equation}\label{eq:aq-joint-cubic-image}
 m_3(N_{\mathrm{ar}})=m_3(K_{\mathrm{ar}})=8\mathbb Z_2.
\end{equation}

For every positive integer $m$ let
\[
 D_{2m}=\langle r,s:r^m=s^2=1,\ srs=r^{-1}\rangle,
 \qquad
 R_m=\bigcap_{\varphi\in\operatorname{Hom}_{\mathrm{cts}}(F,D_{2m})}\ker\varphi.
\]
Set $R_D=\bigcap_mR_m$ and $Q_D=F/R_D$.  The values $m=1,2$ are
included, so that $D_2\cong C_2$ and $D_4\cong C_2\times C_2$.

\subsection{Finite characteristic quotients and the actual action}

\begin{lemma}\label{lem:aq-dihedral-characteristic-system}
Each $R_m$ is open and fully characteristic.  If $m$ divides $l$,
then $R_l\subseteq R_m$.  Consequently
\[
 Q_D\cong\varprojlim_m F/R_m
\]
as a compact topological group.  The action of $G$ on $F$ descends to
an actual continuous homomorphism
$q_D:G\to\operatorname{Aut}(Q_D)$, for the topology of agreement on the quotients
$F/R_m$.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~3.3.1]{C5ARibesSteinberg2010}.}

\noindent\textbf{Proof idea.}
Intersecting the finitely many kernels gives characteristic finite quotients.  Divisibility orders them into a directed system, and compactness identifies its inverse limit.

\begin{proof}
\proofanchor{lem:aq-dihedral-characteristic-system:proof}
A continuous homomorphism from $F$ to a finite group is determined by
the images of $x,y$.  There are at most $(2m)^2$ such maps to $D_{2m}$,
so $R_m$ is a finite intersection of open normal subgroups.
For a continuous endomorphism $\alpha$ of $F$, every composite
$\varphi\alpha$ is again in the defining family.  Thus
$\alpha(R_m)\subseteq R_m$, proving full characteristicity.

If $m\mid l$, the map
$D_{2m}\hookrightarrow D_{2l}$ given by
$r\mapsto r^{l/m}$ and $s\mapsto s$ is injective, including the
degenerate cases.  Composing each map $F\to D_{2m}$ with this injection
shows $R_l\subseteq R_m$.  The family is therefore directed by least
common multiples.

There is a second proof of this inclusion.  Reduction gives a
surjection $D_{2l}\to D_{2m}$.  Each map $F\to D_{2m}$ lifts to
$D_{2l}$ by choosing lifts of its two generator images and using
freeness of $F$.  An element of $R_l$ is killed by that lift and
therefore by the original map.  Intersecting over the original maps
again gives $R_l\subseteq R_m$.

The natural map from $F/R_D$ to the displayed
inverse limit is injective.  A compatible finite collection of cosets
has a representative in the quotient indexed by their least common
multiple, hence a representative in $F$.  Compactness of $F$ supplies
a representative for the entire compatible family.  This proves
surjectivity and the topological isomorphism.

Every homomorphism $F\to D_{2m}$ kills $R_D$, so it factors uniquely
through $Q_D$.  Thus $R_m/R_D$ is itself the intersection of kernels
of all continuous maps $Q_D\to D_{2m}$.  These subgroups are
characteristic in $Q_D$, and their intersection is trivial.
Consequently the automorphism group embeds faithfully in the product
of the finite automorphism groups of $F/R_m$.  This gives the stated
Hausdorff topology.  The automorphisms $\Phi_g$ preserve every $R_m$,
so they induce the asserted actual action.  Each finite coordinate is
continuous: the action is determined by the two generator images,
and those images depend continuously on $(\lambda_g,f_g)$ in a
finite quotient.  Hence $q_D$ is continuous.
\end{proof}

\subsection{Exact evaluation in every dihedral group}

Use the Schreier subgroup
\[
 W_2=\ker(F\to\mathbb Z/2),\qquad x\mapsto1,\ y\mapsto0,
\]
with the profinite Schreier basis $x^2,y_0=y,y_1=xyx^{-1}$; see
\eqref{eq:aq-struct-W-basis} and
\citep[Theorem~3.3.1]{C5ARibesSteinberg2010}.  The coordinate defined
in~\eqref{eq:aq-struct-ell-definition}
is $\rho_2(g)=\ell_2(f_g)$, where
$\ell_2(x^2)=0$, $\ell_2(y_0)=1$, and $\ell_2(y_1)=0$.
Every $f_g$ lies in $F'$.  Its three Schreier exponent sums therefore
satisfy
\begin{equation}\label{eq:aq-dihedral-schreier-sums}
 e_{x^2}(f_g)=0,\qquad
 e_{y_0}(f_g)=\rho_2(g),\qquad
 e_{y_1}(f_g)=-\rho_2(g).
\end{equation}
Indeed its total $x$ exponent is $2e_{x^2}$ and its total $y$ exponent
is $e_{y_0}+e_{y_1}$; multiplication by two is injective on
$\widehat{\mathbb Z}$.

\begin{lemma}\label{lem:aq-dihedral-evaluation}
Let $g\in G$ and put $t=\rho_2(g)$.  For every positive integer $m$
and all residues $i,j$ modulo $m$,
\begin{align}
 f_g(r^i,r^j)&=1,\label{eq:aq-dihedral-rr}\\
 f_g(r^i s,r^j)&=r^{2jt},\label{eq:aq-dihedral-reflection-rotation}\\
 f_g(r^i,r^j s)&=r^{-2it}.\label{eq:aq-dihedral-rotation-reflection}
\end{align}
If $g\in G_\lambda$, then in addition
\begin{equation}\label{eq:aq-dihedral-two-reflections}
 f_g(r^i s,r^j s)=1.
\end{equation}
All profinite exponents are reduced modulo $m$.
\end{lemma}

\noindent\textbf{Proof idea.}
For a reflection followed by a rotation, the entire Schreier subgroup
maps into the cyclic rotation subgroup, so its exponent sums give the
answer.  The two-cycle and the multiplier-one hexagon then determine
the remaining mixed and reflection cases.

\begin{proof}
\proofanchor{lem:aq-dihedral-evaluation:proof}
Equation~\eqref{eq:aq-dihedral-rr} follows from $f_g\in F'$, since two rotations
commute.  Under $x\mapsto r^i s$, $y\mapsto r^j$, the Schreier basis
maps to $1,r^j,r^{-j}$.  All these images commute, so
\eqref{eq:aq-dihedral-schreier-sums} gives $r^{jt}r^{jt}=r^{2jt}$.
This calculation applies to every profinite word by the continuous
abelianization of $W_2$, and proves~\eqref{eq:aq-dihedral-reflection-rotation}.
The genuine two-cycle $f_g(a,b)f_g(b,a)=1$ now proves
\eqref{eq:aq-dihedral-rotation-reflection}.

Assume now $g\in G_\lambda$.  For two reflections put $a=r^i s$, $b=r^j s$, and
$c=(ab)^{-1}=r^{j-i}$.  The multiplier-one hexagon is
$f_g(a,b)f_g(c,a)f_g(b,c)=1$ (cyclically reordering these factors
has no effect here).  The two mixed formulas give
\[
 f_g(c,a)=r^{-2(j-i)t},\qquad
 f_g(b,c)=r^{2(j-i)t}.
\]
They cancel.  Hence $f_g(a,b)=1$, proving~\eqref{eq:aq-dihedral-two-reflections}.
No division modulo $m$ has been used, so $m=1,2$ are covered.
\end{proof}

\begin{theorem}\label{thm:aq-dihedral-arithmetic-image}
The actual dihedral action has
\[
 \ker q_D=N_{\mathrm{ar}},\qquad q_D(G)=q_D(H_{\mathbb Q}),\qquad
 q_D(G)\cong A_{\mathrm{ar}}
\]
as topological groups.  Every continuous character $G\to\mathbb F_p$ that
kills $H_{\mathbb Q}$ and factors through $q_D$ vanishes, for every prime $p$.
\end{theorem}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-arithmetic-affine-quotient}, Lemma~\ref{lem:aq-dihedral-evaluation}, with their source credits.}

\noindent\textbf{Proof idea.}
The rotation detects the multiplier and the reflection displacement detects four times the Schreier coordinate.  All rotation orders recover the exact profinite coordinate; the structural arithmetic image then identifies the whole action image.

\begin{proof}
\proofanchor{thm:aq-dihedral-arithmetic-image:proof}
Suppose first that $q_D(g)=1$.  For every $m$, the evaluation
$x\mapsto r$, $y\mapsto1$ factors through $F/R_m$.  Equality of the
induced action with the identity therefore gives
$r^{\lambda_g}=r$, so $\lambda_g\equiv1\pmod m$ for every $m$.
Thus $\lambda_g=1$ in $\widehat{\mathbb Z}$ and $g\in G_\lambda$.

Now use $x\mapsto r$, $y\mapsto s$.  Formula~\eqref{eq:aq-dihedral-rotation-reflection} gives
$f_g(r,s)=r^{-2t}$, where $t=\rho_2(g)$.  Therefore
\begin{equation}\label{eq:aq-dihedral-detection}
 \Phi_g(y)\longmapsto r^{2t}s r^{-2t}=r^{4t}s.
\end{equation}
Identity of the action forces $4t\equiv0\pmod m$ for every $m$.
It follows that $4t=0$ in $\widehat{\mathbb Z}=\prod_p\mathbb Z_p$, whence $t=0$.
This proves $\ker q_D\subseteq N_{\mathrm{ar}}$; one must use all $m$ here, since
a single even modulus can hide a nonzero value of $t$.
For example, the arithmetic element supplied by Theorem~\ref{thm:aq-arithmetic-affine-quotient} with multiplier one and
$\rho_2=2$ acts trivially on $F/R_8$, because $4\rho_2=8$, although
it does not belong to $N_{\mathrm{ar}}$.

Conversely let $g\in N_{\mathrm{ar}}$.  Its multiplier is one and its $t$ is zero.
The four formulas of Lemma~\ref{lem:aq-dihedral-evaluation} show that $f_g$
evaluates to $1$ under every map to every $D_{2m}$.  Therefore
$f_g\in R_D$, and the displayed formulas for $\Phi_g(x),\Phi_g(y)$
show that the actual action on $Q_D$ is the identity.
This proves the kernel equality.

Since $G=N_{\mathrm{ar}}H_{\mathbb Q}$, its image is the image of $H_{\mathbb Q}$.  The compact-to-Hausdorff
first isomorphism theorem identifies $q_D(G)$ with $G/N_{\mathrm{ar}}$, and the
affine map of Theorem~\ref{thm:aq-arithmetic-affine-quotient} identifies
the latter topologically with
$A_{\mathrm{ar}}$.  Finally, a character factoring through $q_D$ and
vanishing on $H_{\mathbb Q}$ vanishes on the whole image $q_D(G)=q_D(H_{\mathbb Q})$.
The inverse coordinate map can also be read continuously from finite
actions.  In $D_{8n}$, whose rotation order is $4n$, the image of $x$
recovers $\lambda_g\bmod n$, while the image of $y$ has displacement
in $4(\mathbb Z/(4n))$.  The well-defined map
\[
 4(\mathbb Z/(4n))\longrightarrow\mathbb Z/n,
 \qquad4t\longmapsto t
\]
recovers $\rho_2(g)\bmod n$.  These readings depend only on the finite
action on $F/R_{4n}$, which gives an explicit continuous inverse to
the affine coordinate description.
\end{proof}

\paragraph{The affine action and a finite arithmetic realization.}
Let $\mathcal D=\widehat{\mathbb Z}\rtimes\{\pm1\}$, with topological
generators $r,s$ satisfying $srs=r^{-1}$.  The standard maps
$x\mapsto r$, $y\mapsto s$ induce a quotient $Q_D\to\mathcal D$.
For every $g\in G$, the mixed evaluation formula and the oddness of
$\lambda_g$ give
\begin{equation}\label{eq:aq-dihedral-affine-action}
 r\longmapsto r^{\lambda_g},\qquad
 s\longmapsto r^{4\rho_2(g)}s.
\end{equation}
Thus this quotient is preserved by the action.  In coordinates
$(u,t)\in A_{\mathrm{ar}}$, write the automorphism as
$\alpha_{u,4t}$.  Direct composition yields
\begin{equation}\label{eq:aq-dihedral-affine-composition}
 \alpha_{u,4t}\alpha_{v,4w}
 =\alpha_{uv,\,4(t+uw)}.
\end{equation}
The inverse is $\alpha_{u^{-1},-4u^{-1}t}$.
This describes the action image; it does not identify $Q_D$ itself
with the smaller standard quotient $\mathcal D$.

For a concrete finite realization, choose the profinite unit $u$ with
$u_2=5$, $u_3=5$, and $u_p=1$ at every other prime.  Then
$u\equiv5\pmod{24}$ and $\epsilon_8(u)=1$, so $(u,1)\in A_{\mathrm{ar}}$.
The arithmetic surjection supplies an actual $h\in H_{\mathbb Q}$
with these coordinates.  On $D_{48}$ its action is
\[
 r\longmapsto r^5,\qquad s\longmapsto r^4s.
\]
The arithmetic pair $(1,2)$ similarly acts by $r\mapsto r$ and
$s\mapsto r^8s$.  Here $5$ denotes the residue modulo $24$ of the
specified global unit, whose component is a unit at every prime.

\begin{proposition}\label{prop:aq-dihedral-scope-boundary}
The group $Q_D$ has the nonnilpotent finite quotient $D_6\cong S_3$.
It has no continuous quotient isomorphic to $A_4$.
\end{proposition}

\noindent\textbf{Proof idea.}
The standard quotient of rotation order three is nonnilpotent.  Word identities shared by every dihedral group exclude the alternating group of degree four.

\begin{proof}
\proofanchor{prop:aq-dihedral-scope-boundary:proof}
The surjection $F\to D_6$ given by $x\mapsto r$, $y\mapsto s$
kills $R_D$, so it induces an actual continuous quotient of $Q_D$.
The commutator $[r,s]=r^2$ generates its subgroup of order three,
and commutation of that subgroup with $s$ regenerates the same
subgroup.  Its lower central series therefore never becomes trivial,
so this quotient is nonnilpotent.

Every element of a dihedral group has square in its cyclic rotation
subgroup.  Hence every dihedral group satisfies the word identity
\begin{equation}\label{eq:aq-dihedral-square-law}
 [a^2,b^2]=1.
\end{equation}
It follows directly from the definition of $R_D$ that $Q_D$ satisfies
this identity: every evaluation of the left side in every defining
dihedral group is trivial.  Every quotient must satisfy it as well.
In $A_4$, choose $a=(123)$ and $b=(124)$, with right-to-left permutation
composition.  Then $a^2b^2$ sends $1$ to $4$, whereas $b^2a^2$ sends
$1$ to $3$.  Their squares do not commute, contradicting the identity.
No assertion of cofinality in all finite quotients of $F$ is involved.

\smallskip\noindent\textit{A second word obstruction.}
\proofanchor{prop:aq-dihedral-scope-boundary:alternative}
There is a different useful identity shared by every dihedral group:
\begin{equation}\label{eq:aq-dihedral-commutator-law}
 [a^2,[b,c]]=1,
\end{equation}
because squares and commutators lie in the abelian rotation subgroup.
It therefore also holds in $Q_D$ and in each of its quotients.
In $A_4$ take instead $a=(123)$ and $b=(12)(34)$, with the same
composition convention.  Direct multiplication gives
\[
 [a,b]=(13)(24),\qquad [a^2,[a,b]]=b\ne1.
\]
The conjugates of $b$ by $a$ are the three nonidentity elements of the
normal Klein four group, so $a,b$ generate $A_4$.  Thus this example
also exhibits an actual finite quotient of $F$ which cannot factor
through $Q_D$.  Both word arguments concern the quotient family;
neither constructs a relative character of $G$.
\end{proof}

\subsection{The joint action and its precise relative quotient}

Put $q=(q_5,q_D)$, $J_{\mathrm{joint}}=q(G)$, and
$H_{\mathrm{joint}}=q(H_{\mathbb Q})$.  Define
\begin{align*}
 B_{\mathrm{joint}}&=J_{\mathrm{joint}}/
 \overline{\langle[J_{\mathrm{joint}},J_{\mathrm{joint}}],H_{\mathrm{joint}}\rangle},\\
 T&=\beta_3(N_{\mathrm{ar}}),\qquad S=\beta_3(K_{\mathrm{ar}}).
\end{align*}
These images carry their actual compact topologies.  In particular,
$T,S$ are closed additive subgroups of $\widehat{\mathbb Z}$ and $S\subseteq T$.
For every prime $p$, let $T_p,S_p$ denote their projections to
$\mathbb Z_p$.

\begin{theorem}\label{thm:aq-joint-relative-vanishing}
There are canonical topological isomorphisms
\[
 B_{\mathrm{joint}}\cong T/(2T+S)\cong T_2/(2T_2+S_2).
\]
In particular, $B_{\mathrm{joint}}=0$.
\end{theorem}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-dihedral-arithmetic-image}, with their source credits.}

\noindent\textbf{Proof idea.}
The normal subgroup $q(N_{\mathrm{ar}})$ is exactly the cubic image $T$.
Its intersection with the arithmetic image is exactly $S$.
Conjugation supplies the relations $(u^3-1)T$, whose closed span is
$2T$.  Projection to the two-adic component loses only elements already
in $2T$; the exact arithmetic cubic image then kills the remaining
quotient.

\begin{proof}
\proofanchor{thm:aq-joint-relative-vanishing:proof}
Theorem~\ref{thm:aq-dihedral-arithmetic-image} and
\eqref{eq:aq-joint-cubic-interface} give
\begin{equation}\label{eq:aq-joint-kernel}
 \ker q=N_{\mathrm{ar}}\cap\ker\beta_3.
\end{equation}
Thus $\mathcal U_{\mathrm{joint}}=q(N_{\mathrm{ar}})$ is a compact abelian normal subgroup of $J_{\mathrm{joint}}$, and
$q(n)\mapsto\beta_3(n)$ is a well-defined topological isomorphism
$\mathcal U_{\mathrm{joint}}\cong T$.  This uses compactness and the Hausdorff topology of the
actual image, not a chosen formal semidirect-product model.
Moreover,
\begin{equation}\label{eq:aq-joint-arithmetic-intersection}
 \mathcal U_{\mathrm{joint}}\cap H_{\mathrm{joint}}=q(K_{\mathrm{ar}})\cong S.
\end{equation}
Indeed if $q(n)=q(h)$ with $n\in N_{\mathrm{ar}}$ and $h\in H_{\mathbb Q}$, then
$nh^{-1}\in\ker q\subseteq N_{\mathrm{ar}}$, so $h\in N_{\mathrm{ar}}\cap H_{\mathbb Q}=K_{\mathrm{ar}}$.
The reverse inclusion is immediate.

We have $J_{\mathrm{joint}}=\mathcal U_{\mathrm{joint}} H_{\mathrm{joint}}$ from $G=N_{\mathrm{ar}}H_{\mathbb Q}$.  Under $\mathcal U_{\mathrm{joint}}\cong T$, conjugation by
$q(g)$ is multiplication by $\lambda_g^3$.  Let $C_T$ be the closed
additive subgroup of $T$ generated by all $(u^3-1)t$, where
$u\in\widehat{\mathbb Z}^{\times}$ and $t\in T$.  Every such multiplier
occurs in $H_{\mathbb Q}$.  We claim
\begin{equation}\label{eq:aq-joint-relative-presentation}
 B_{\mathrm{joint}}\cong T/(C_T+S).
\end{equation}
To see this without an intersection assumption about commutator
closures, define a map on $J_{\mathrm{joint}}=\mathcal U_{\mathrm{joint}} H_{\mathrm{joint}}$ by sending $q(n)h_{\mathrm{joint}}$ to
$\beta_3(n)$ modulo $C_T+S$.  Equation~\eqref{eq:aq-joint-arithmetic-intersection} makes
it independent of the decomposition.  The definition of $C_T$ makes
it a homomorphism, and it kills $H_{\mathrm{joint}}$.  It is continuous because the
surjection $\mathcal U_{\mathrm{joint}}\times H_{\mathrm{joint}}\to J_{\mathrm{joint}}$ is a quotient map from a compact space
to a Hausdorff space, and the corresponding map on $\mathcal U_{\mathrm{joint}}\times H_{\mathrm{joint}}$ is
continuous.  Conversely the abelian quotient killing $H_{\mathrm{joint}}$ must kill
both $S$ and every conjugation difference in $C_T$.  These two maps
are inverse, proving the claim.

Every closed additive subgroup of $\widehat{\mathbb Z}$ is a
$\widehat{\mathbb Z}$-submodule: integer multiplication preserves it, and
continuity extends this to profinite integer scalars.  For a unit
$u$, the two-adic component of $u^3-1$ is even, so
$u^3-1\in2\widehat{\mathbb Z}$.  It follows that $C_T\subseteq2T$.
On the other hand $u=-1$ gives $u^3-1=-2$, so $2T\subseteq C_T$.
Hence $C_T=2T$.  The group $2T$ is compact, and $S$ is compact, so
$2T+S$ is closed.  This proves the first topological identification.

For the second, let $\pi_2:T\to T_2$ be projection.  If $t\in T$
has $t_2=0$, choose $a\in\widehat{\mathbb Z}$ with $a_2=0$ and
$a_p=1/2$ for every odd prime $p$.  Then $at\in T$ and $2at=t$.
Thus
\begin{equation}\label{eq:aq-joint-projection-kernel}
 \ker\pi_2\subseteq2T.
\end{equation}
The projection of $2T+S$ is exactly $2T_2+S_2$.  Conversely, if
$\pi_2(t)=2\pi_2(t_0)+\pi_2(s)$ with $t_0\in T$ and $s\in S$,
then $t-2t_0-s\in\ker\pi_2\subseteq2T$.  This proves that the
full preimage of $2T_2+S_2$ is $2T+S$.  The induced bijection of
compact Hausdorff quotients is the asserted topological isomorphism.

\smallskip\noindent\textit{Primewise description.}
\proofanchor{thm:aq-joint-relative-vanishing:alternative}
The same identification has an explicit description by idempotents.
Let $e_p\in\widehat{\mathbb Z}$ have component one at $p$ and zero
at every other prime.  Since $T,S$ are closed
$\widehat{\mathbb Z}$-submodules, $e_pT\subseteq T$ and
$e_pS\subseteq S$.  For a family $(t_p)_p\in\prod_pT_p$, choose
elements of $T$ with the respective components $t_p$.  Multiplication
by $e_p$ and finite sums give elements of $T$ converging to $(t_p)_p$.
Closedness therefore proves $T=\prod_pT_p$; the identical argument gives
$S=\prod_pS_p$.  Componentwise choices now give
\[
 2T+S=\prod_p(2T_p+S_p),\qquad
 T/(2T+S)\cong\prod_p\bigl(T_p/(2T_p+S_p)\bigr).
\]
For odd $p$, multiplication by two is an automorphism of the closed
$\mathbb Z_p$-submodule $T_p$, so its quotient factor is zero.
Exactly the two-adic factor remains, giving the same topological
identification as the direct scalar argument.

Finally~\eqref{eq:aq-joint-cubic-image} says $T_2=S_2=8\mathbb Z_2$.
Therefore $T_2/(2T_2+S_2)=0$, and $B_{\mathrm{joint}}=0$.
\end{proof}

\subsection{Exact reduction of the full obstruction}

Put
\begin{align*}
 L_{\mathrm{joint}}&=\ker(q_5,q_D)=N_{\mathrm{ar}}\cap\ker\beta_3,\\
 C_{\mathrm{rel}}&=\overline{\langle[G,N_{\mathrm{ar}}],K_{\mathrm{ar}}\rangle}
 \subseteq N_{\mathrm{ar}},\\
 B_{\mathrm{rel}}&=N_{\mathrm{ar}}/C_{\mathrm{rel}}.
\end{align*}
Here $C_{\mathrm{rel}}=C_{\mathrm{ar}}$ in the notation of the structural section.
The subgroup $C_{\mathrm{rel}}$ is normal in $G$.  For example, $[G,N_{\mathrm{ar}}]$ is normal
in $G$, and conjugating $k\in K_{\mathrm{ar}}$ by an arbitrary $g\in G$ changes
$k$ by the factor $[g,k]\in[G,N_{\mathrm{ar}}]$.  This also proves normality after
closure.  The subgroups $L_{\mathrm{joint}},C_{\mathrm{rel}}$ are compact, and their product is closed.

\begin{theorem}\label{thm:aq-residual-relative-reduction}
For the profinite groups defined above,
\[
 N_{\mathrm{ar}}=L_{\mathrm{joint}}C_{\mathrm{rel}},\qquad
 B_{\mathrm{rel}}\cong L_{\mathrm{joint}}/(L_{\mathrm{joint}}\cap C_{\mathrm{rel}})
\]
as topological groups.  Moreover $L_{\mathrm{joint}}$ is a proper closed normal
subgroup of $N_{\mathrm{ar}}$.  These conclusions do not assert $B_{\mathrm{rel}}=0$.
\end{theorem}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-joint-relative-vanishing}, Proposition~\ref{prop:aq-cubic-arithmetic-witness}, with their source credits.}

\noindent\textbf{Proof idea.}
The image of the full relative subgroup is exactly the subgroup killed in the joint quotient.  Its vanishing makes every relative class representable in the joint-action kernel, while the cubic witness proves that this kernel is proper.

\begin{proof}
\proofanchor{thm:aq-residual-relative-reduction:proof}
Under $q(N_{\mathrm{ar}})\cong T$, the image of $[G,N_{\mathrm{ar}}]$ generates the closed span
of $(u^3-1)T$, namely $2T$, and the image of $K_{\mathrm{ar}}$ is $S$.
Consequently
\begin{equation}\label{eq:aq-joint-relative-image}
 q(C_{\mathrm{rel}})\cong2T+S.
\end{equation}
To justify the closure here, the continuous image of the compact
group $C_{\mathrm{rel}}$ is closed.  It contains the images of all the generators.
Conversely the image of the closure of the generated subgroup is
contained in the closed subgroup generated by those images.
Thus the indicated closed generated subgroups agree exactly.

The full preimage in $N_{\mathrm{ar}}$ of $q(C_{\mathrm{rel}})$ is $L_{\mathrm{joint}}C_{\mathrm{rel}}$, because
$\ker(q|_{N_{\mathrm{ar}}})=L_{\mathrm{joint}}$.  The proof of
Theorem~\ref{thm:aq-joint-relative-vanishing} therefore also gives the exact
identification
\begin{equation}\label{eq:aq-joint-full-relative-map}
 B_{\mathrm{joint}}\cong N_{\mathrm{ar}}/(L_{\mathrm{joint}}C_{\mathrm{rel}}).
\end{equation}
The established vanishing $B_{\mathrm{joint}}=0$ now implies $N_{\mathrm{ar}}=L_{\mathrm{joint}}C_{\mathrm{rel}}$.
The homomorphism $L_{\mathrm{joint}}\to N_{\mathrm{ar}}/C_{\mathrm{rel}}$,
$l\mapsto lC_{\mathrm{rel}}$, is consequently
surjective and has kernel $L_{\mathrm{joint}}\cap C_{\mathrm{rel}}$.  Its induced bijection
$L_{\mathrm{joint}}/(L_{\mathrm{joint}}\cap C_{\mathrm{rel}})\to N_{\mathrm{ar}}/C_{\mathrm{rel}}$ is a homeomorphism, since the source is compact
and the target Hausdorff.  This proves the claimed topological
isomorphism with $B_{\mathrm{rel}}$.

Finally, the exact cubic image in Proposition~\ref{prop:aq-cubic-arithmetic-witness}
$m_3(N_{\mathrm{ar}})=8\mathbb Z_2$ is nonzero.  Choose an actual $n_0\in K_{\mathrm{ar}}\subseteq N_{\mathrm{ar}}$
with $m_3(n_0)$ of valuation three, as supplied by Proposition~\ref{prop:aq-cubic-arithmetic-witness}.
Then $\beta_3(n_0)\ne0$, so $n_0\notin L_{\mathrm{joint}}=N_{\mathrm{ar}}\cap\ker\beta_3$.
Thus $L_{\mathrm{joint}}$ is proper in $N_{\mathrm{ar}}$.  Its closedness and normality follow from
its definition as the kernel of an actual continuous action.
\end{proof}

\begin{proof}[A direct proof of Theorem~\ref{thm:aq-residual-relative-reduction}]
\proofanchor{thm:aq-residual-relative-reduction:alternative}
Put $D_{\mathrm{rel}}=\overline{[G,N_{\mathrm{ar}}]}$.
Conjugation preserves its generating commutators, so
$D_{\mathrm{rel}}$ is closed and normal in $G$.
The product $D_{\mathrm{rel}}K_{\mathrm{ar}}$ is a subgroup because
$D_{\mathrm{rel}}$ is normal; it is compact and therefore closed.
Comparing its generators with the definition of $C_{\mathrm{rel}}$ gives
\[
 C_{\mathrm{rel}}=D_{\mathrm{rel}}K_{\mathrm{ar}}.
\]
For $g\in G$ and $k\in K_{\mathrm{ar}}$,
$gkg^{-1}=[g,k]k$ belongs to this product.  Thus
$C_{\mathrm{rel}}$ is normal in $G$, without any assumption that
$K_{\mathrm{ar}}$ is normal in $G$.
It contains $[N_{\mathrm{ar}},N_{\mathrm{ar}}]$, so its quotient in
$N_{\mathrm{ar}}$ is abelian.

Choose an actual $h_-\in H_{\mathbb Q}$ with $\lambda_{h_-}=-1$.
For every $a\in N_{\mathrm{ar}}$, the cubic weight law gives
\[
 \beta_3([h_-,a])=-2\beta_3(a).
\]
Hence $2T\subseteq\beta_3(C_{\mathrm{rel}})$, while
$S\subseteq\beta_3(C_{\mathrm{rel}})\subseteq T$.
The images here are closed, since they are continuous images of
compact groups.  In particular, $T$ is stable under every scalar in
$\widehat{\mathbb Z}$: approximate that scalar by integers and use
closedness of $T$.

Let $v\in\widehat{\mathbb Z}$ have component zero at two and
component $2^{-1}$ at every odd prime.  If $e_2$ is the idempotent
supported at two, then $2v=1-e_2$.
Given an actual $n\in N_{\mathrm{ar}}$, equality
\eqref{eq:aq-joint-cubic-image} supplies an actual $k\in K_{\mathrm{ar}}$
with $m_3(k)=m_3(n)$.  The element
\[
 w=v\bigl(\beta_3(n)-\beta_3(k)\bigr)
\]
belongs to the actual image $T$, and
$2w=\beta_3(n)-\beta_3(k)$.
Choose an actual $a\in N_{\mathrm{ar}}$ with $\beta_3(a)=w$.
Then the element
\[
 c=k[h_-,a]^{-1}\in C_{\mathrm{rel}}
\]
satisfies $\beta_3(c)=\beta_3(k)+2w=\beta_3(n)$.
This proves directly that
$\beta_3(C_{\mathrm{rel}})=\beta_3(N_{\mathrm{ar}})$.
It also gives $nc^{-1}\in L_{\mathrm{joint}}$, hence
$N_{\mathrm{ar}}=L_{\mathrm{joint}}C_{\mathrm{rel}}$, without passing
through the vanishing of $B_{\mathrm{joint}}$.

Inclusion induces a continuous surjection
$L_{\mathrm{joint}}\to N_{\mathrm{ar}}/C_{\mathrm{rel}}$ with kernel
$L_{\mathrm{joint}}\cap C_{\mathrm{rel}}$.
The induced bijection of compact Hausdorff quotient groups is a
topological isomorphism.  Finally an element of $K_{\mathrm{ar}}$ with
$m_3=8$, supplied by~\eqref{eq:aq-joint-cubic-image}, lies outside
$L_{\mathrm{joint}}$.  This proves properness.
That witness belongs to $C_{\mathrm{rel}}$, so its nonzero cubic
coordinate does not give a nonzero class in $B_{\mathrm{rel}}$.
\end{proof}

In general the map $N_{\mathrm{ar}}\to J_{\mathrm{joint}}$ induces a continuous surjection
$B_{\mathrm{rel}}\to B_{\mathrm{joint}}$.  The theorem identifies the part not detected
by the joint action precisely as $L_{\mathrm{joint}}/(L_{\mathrm{joint}}\cap C_{\mathrm{rel}})$.  It does not show
$L_{\mathrm{joint}}\subseteq C_{\mathrm{rel}}$, and hence does not prove that the full relative
quotient vanishes.  It does show that every continuous finite-prime
character of $G$ which kills $H_{\mathbb Q}$ and factors through
$q=(q_5,q_D)$ is zero.

\space
\section{Coprime restriction of relative characters}
\label{sec:aq-coprime-relative}

A quotient of order prime to a coefficient prime contributes no obstruction
to extending an invariant character.  For relative characters one must also
control the intersection with the subgroup on which the extension is to
vanish.  The following formulation includes the general coprime, pro-odd and pro-three relative cases; compare \cite[Lemma~28.1]{C5AArithmeticQuotient2026}.
Its finite extension formula is classical transfer
\cite[Chapter~V, Proposition~3.18, p.~162]{MilneCFT}.
The corresponding cohomological framework is the restriction--corestriction
identity, the low-degree Hochschild--Serre sequence, and passage from
continuous cochains to finite quotients
\cite[Chapter~II, Proposition~1.30 and Corollary~1.31, p.~70;
Remark~1.35(a)--(b), p.~72; Proposition~4.2, p.~87]{MilneCFT}.
The proof supplies the relative and topological steps explicitly.

Throughout this section, $G,R,E,H$ denote the groups in the next lemma,
and $A$ denotes a coefficient group with trivial $G$-action.
They are local notation, independent of the earlier marked arithmetic
groups $H_{\mathbb Q}$, $N_{\mathrm{ar}}$, $K_{\mathrm{ar}}$ and
$A_{\mathrm{ar}}$.  All subgroup hypotheses below include closedness.
A pro-$r'$ group is a profinite group all of whose finite continuous
quotients have order prime to $r$.  For a profinite abelian group $B$,
write $B^{(r)}$ for its maximal pro-$r$ quotient.
Commutators have the convention $[g,x]=gxg^{-1}x^{-1}$.

\begin{lemma}[Coprime restriction of relative characters]
\label{lem:aq-coprime-relative}
\label{lem-aq-coprime-relative}
\label{lem:coprime-relative-general}
\label{lem:odd-relative-kernel}
\label{lem:relative-proodd-restriction}
Let $G$ be a profinite group, let $R\triangleleft G$ and $H\leq G$
be closed, and suppose $G=RH$.  Let $E\triangleleft G$ be closed
and contained in $R$.  Fix a prime $r$ and suppose $R/E$ is pro-$r'$.
For every finite abelian $r$-group $A$, restriction is a natural
isomorphism of abelian groups
\begin{equation}\label{eq:aq-coprime-relative-characters}
 \begin{gathered}
 \{\chi\in\operatorname{Hom}_{\mathrm{cts}}(G,A):\chi(H)=0\}
 \\
 \xrightarrow{\ \sim\ }\quad
 \{\psi\in\operatorname{Hom}_{\mathrm{cts}}(E,A)^G:
                          \psi(E\cap H)=0\}.
 \end{gathered}
\end{equation}
Here the superscript $G$ means invariance under conjugation by every
element of $G$.  No containment $R\cap H\subseteq E$ is required.
The same isomorphism holds for every profinite abelian pro-$r$ group
$A$, naturally and compatibly with its finite quotients.

Put
\begin{equation}\label{eq:aq-coprime-relative-kernels}
 \begin{aligned}
 C_E&=\overline{\langle [g,e],\ E\cap H:
                                  g\in G,\ e\in E\rangle},\\
 C_R&=\overline{\langle [g,x],\ R\cap H:
                                  g\in G,\ x\in R\rangle}.
 \end{aligned}
\end{equation}
These are closed normal subgroups of $G$, and inclusion $E\hookrightarrow R$
induces a canonical isomorphism of topological groups
\begin{equation}\label{eq:aq-coprime-relative-quotients}
                 (E/C_E)^{(r)}\xrightarrow{\ \sim\ }(R/C_R)^{(r)}.
\end{equation}
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Chapter~II, Corollary~1.31 and Remark~1.35(a)--(b),
pp.~70, 72]{MilneCFT};
\citet[Theorem~5.2, p.~78]{MilneGT2025}.}

\noindent\textbf{Proof idea.}
At a finite level, sum an invariant character over a transversal and
divide by the index, which is invertible on the coefficients.
Uniqueness gives invariance under the ambient group.  The restriction
to $R\cap H$ then factors through a closed pro-$r'$ subgroup of $R/E$,
so it vanishes.  The compact product map $R\times H\to G$ descends
the extension continuously.  Finite characters determine the asserted
maximal pro-$r$ quotients.

\begin{proof}
\proofanchor{lem:aq-coprime-relative:proof}
\textbf{The coprime separation property.}
A continuous homomorphism from a pro-$r'$ group to a finite $r$-group
is zero, since its image has order both prime to $r$ and a power of $r$.
A closed subgroup $D$ of a pro-$r'$ group $Q$ is again pro-$r'$.
Indeed, for each open normal subgroup $V$ of $D$, the subspace topology
provides an open normal $U\triangleleft Q$ with $D\cap U\subseteq V$.
Then $D/V$ is a quotient of the subgroup $D/(D\cap U)$ of $Q/U$,
and its order is prime to $r$.

\par\smallskip\noindent\textbf{The finite transfer formula.}
Let $F$ be finite, let $C\triangleleft F$, and set $Q=F/C$ and
$n=|Q|$, with $r\nmid n$.  Let $\psi:C\to A$ be an $F$-invariant
homomorphism.  Choose representatives $s(t)\in F$ for $t\in Q$,
with $s(1)=1$, and denote the image of $f\in F$ in $Q$ by $\bar f$.
Define
\begin{equation}\label{eq:aq-coprime-transfer-formula}
 \begin{aligned}
 k(t,f)&=s(t)f s(t\bar f)^{-1}\in C,\\
 V_\psi(f)&=\sum_{t\in Q}\psi(k(t,f)),
 &\qquad \phi(f)&=n^{-1}V_\psi(f).
 \end{aligned}
\end{equation}
The inverse $n^{-1}$ denotes the inverse of multiplication by $n$ on
the finite abelian $r$-group $A$.  It exists because the exponent of
$A$ is a power of $r$.
Cancellation gives $k(t,fg)=k(t,f)k(t\bar f,g)$.
Applying $\psi$ and reindexing $t\mapsto t\bar f$ proves that
$V_\psi$, and hence $\phi$, is a homomorphism.
For $c\in C$, invariance gives $\psi(k(t,c))=\psi(c)$, so
$V_\psi(c)=n\psi(c)$ and $\phi|_C=\psi$.
This is the additive character form of the transfer formula cited above.
Two extensions differ by a homomorphism $Q\to A$, which is zero by
coprime separation.  The extension is therefore unique and independent
of the transversal.

\par\smallskip\noindent\textbf{Passage to a profinite normal subgroup.}
Now take an invariant $\psi:E\to A$ as on the right of
\eqref{eq:aq-coprime-relative-characters}.
Because $\ker\psi$ is open in $E$, there is an open normal subgroup
$U\triangleleft R$ with $U\cap E\subseteq\ker\psi$.
In $F=R/U$, put $C=EU/U$.  The map $E\to C$ identifies
$C$ with $E/(E\cap U)$, so $\psi$ induces an $F$-invariant
character of $C$.  The finite group $F/C=R/EU$ is a quotient of
$R/E$ and has order prime to $r$.
Formula~\eqref{eq:aq-coprime-transfer-formula}, followed by $R\to R/U$,
therefore gives a continuous extension $\phi:R\to A$ of $\psi$.
It is unique: the difference of two extensions factors continuously
through $R/E$ and is zero by coprime separation.
No section of the infinite quotient $R/E$ is needed.

For $g\in G$, the map $x\mapsto\phi(gxg^{-1})$ is another
extension of $\psi$, using normality of $R,E$ and $G$-invariance of
$\psi$.  Uniqueness consequently gives
\begin{equation}\label{eq:aq-coprime-extension-invariance}
              \phi(gxg^{-1})=\phi(x)\qquad(g\in G,\ x\in R).
\end{equation}

\par\smallskip\noindent\textbf{The relative intersection and descent.}
Set $D=R\cap H$.  Since $D\cap E=E\cap H$, the restriction
$\phi|_D$ factors through $D/(D\cap E)$.
The inclusion into $R/E$ identifies this quotient with a closed subgroup:
it is a continuous injection from a compact group into a Hausdorff group.
Thus $D/(D\cap E)$ is pro-$r'$ and $\phi(D)=0$.
Define
\begin{equation}\label{eq:aq-coprime-product-descent}
                         \chi(xh)=\phi(x)\qquad(x\in R,\ h\in H).
\end{equation}
If $xh=x'h'$, then $x'^{-1}x=h'h^{-1}\in D$, proving that
the definition is independent of the factorization.
The identity
$(xh)(x'h')=x(hx'h^{-1})(hh')$, together with
\eqref{eq:aq-coprime-extension-invariance}, proves multiplicativity.
The multiplication map $R\times H\to G$ is a continuous surjection
from a compact space to a Hausdorff space, hence is a quotient map.
The continuous function $(x,h)\mapsto\phi(x)$ is constant on its
fibers, so its descended map $\chi$ is continuous.
It restricts to $\psi$ and vanishes on $H$.

Conversely, an abelian character of $G$ is conjugation invariant; if
it vanishes on $H$, its restriction to $E$ has the required properties.
Two relative characters with the same restriction to $E$ agree on $R$
by uniqueness of extension and agree on $H$ by definition.
Since $G=RH$, they agree on $G$.  This proves
\eqref{eq:aq-coprime-relative-characters} for finite coefficients.

\par\smallskip\noindent\textbf{Profinite coefficients.}
For a profinite abelian pro-$r$ group $A$, compose $\psi$ with each
finite quotient $A/V$, where $V$ ranges over the open subgroups of $A$.
The unique finite extensions $\chi_V:G\to A/V$ are compatible:
for $V'\subseteq V$, the composite of $\chi_{V'}$ with
$A/V'\to A/V$ extends the same character as $\chi_V$ and vanishes on
$H$, so uniqueness identifies them.
They define a homomorphism $\chi:G\to\varprojlim_V A/V=A$,
continuous because all its coordinates are continuous.
Its restriction and vanishing are tested in the finite quotients.
The same argument proves uniqueness.  Composition with any continuous
homomorphism between coefficient groups preserves the unique extension,
which proves naturality.

\par\smallskip\noindent\textbf{The maximal pro-$r$ quotients.}
The closed subgroup generated by $[G,E]$ is normal in $G$, and the
image of $E$ modulo this subgroup is central.  Hence adjoining the
image of $E\cap H$ and taking closure again gives a normal subgroup.
This proves normality of $C_E$; the argument for $C_R$ is identical.
Their quotients are abelian because $[E,E]\subseteq[G,E]$ and
$[R,R]\subseteq[G,R]$.
The maximal pro-$r$ quotient of a profinite abelian group is obtained
by dividing by the intersection of kernels of all its maps to finite
abelian $r$-groups.  These maps separate points of that quotient.

Inclusion carries $C_E$ into $C_R$ and induces a continuous map
$i:(E/C_E)^{(r)}\to(R/C_R)^{(r)}$.
Characters of $E/C_E$ are exactly the invariant relative characters
on $E$.  Characters of $R/C_R$ are exactly the $G$-invariant
characters of $R$ vanishing on $R\cap H$, and the product-descent
argument identifies these with characters of $G$ vanishing on $H$.
Consequently precomposition with $i$ is bijective for every finite
abelian $r$-group of coefficients.
Its image is compact, hence closed.  If that image were proper,
the nonzero profinite abelian pro-$r$ quotient by it would have a
nonzero finite quotient.  This would give a nonzero character that
restricts to zero, contradicting injectivity of precomposition.
If $1\ne z\in\ker i$, some finite quotient of $(E/C_E)^{(r)}$
detects $z$; surjectivity of precomposition would factor this quotient
through $i$, another contradiction.
Thus $i$ is bijective, and compactness and the Hausdorff property
make its inverse continuous.  This proves
\eqref{eq:aq-coprime-relative-quotients}.
\end{proof}

\noindent\textbf{Cocycle construction.}
The same finite extension has an explicit averaged-cocycle construction.
It is the low-degree form of coprime cohomological vanishing
\cite[Chapter~II, Corollary~1.31 and Remark~1.35(a)--(b),
pp.~70, 72]{MilneCFT}.

\begin{proof}[Alternative construction of the extension]
\proofanchor{lem:aq-coprime-relative:cocycle:alternative}
Retain $F,C,Q,n,s$ from the finite transfer step and define
\[
                  c(t,u)=\psi(s(t)s(u)s(tu)^{-1}).
\]
Associativity and conjugation invariance of $\psi$ give
$c(t,u)+c(tu,v)=c(u,v)+c(t,uv)$.
Set $b(t)=n^{-1}\sum_{v\in Q}c(t,v)$.
Summing the identity over $v$ and reindexing $uv$ gives
\begin{equation}\label{eq:aq-coprime-cocycle-average}
                         c(t,u)=b(t)+b(u)-b(tu).
\end{equation}
Every $f\in F$ has a unique expression $a s(t)$ with $a\in C$.
Put $\phi'(a s(t))=\psi(a)+b(t)$.
In the product of $a s(t)$ and $a's(u)$, invariance replaces
$\psi(s(t)a's(t)^{-1})$ by $\psi(a')$, and
\eqref{eq:aq-coprime-cocycle-average} proves the homomorphism identity.
Normalization gives $b(1)=0$, so $\phi'|_C=\psi$.
It equals the transfer extension by uniqueness.

Invariance makes $\ker\psi$ normal in $F$.
Equivalently, modulo $\ker\psi$, the finite kernel $C/\ker\psi$
is central.  Each $b(t)$ lies in its image $\psi(C)$, since multiplication
by $n$ restricts to an automorphism of that subgroup of $A$.
In additive notation for this kernel, replacing the
section by $s(t)-b(t)$ makes it a homomorphism, with the minus sign
specified by~\eqref{eq:aq-coprime-cocycle-average}.
Two sections differ by a homomorphism from the coprime quotient to
the kernel and are equal.  This gives the unique central complement.
For an infinite profinite central extension with finite kernel $Z$,
use the cofinal open normal subgroups $U$ with $U\cap Z=1$.
The finite complements map onto one another: their images are
coprime subgroups, and together with $Z$ surject onto the lower
quotient.  The finite retractions to $Z$ are therefore compatible.
Their inverse limit gives the continuous central splitting.

Either finite construction extends $\psi$ to $R$ by the same finite
quotient $R/U$ used in the main proof.  The uniqueness, ambient
invariance, vanishing on $R\cap H$, compact product descent,
profinite coefficients and quotient arguments then apply exactly
as proved there.  This completes the alternative route for every
clause of the lemma.
\end{proof}

\noindent\textbf{Pro-odd and pro-three specializations.}
For $r=2$, the hypothesis is precisely that $R/E$ is pro-odd;
neither this quotient nor $H$ needs to be abelian or normal, respectively.
The lemma applies to finite abelian $2$-groups, to $\mathbb Z_2$,
and to every profinite abelian pro-$2$ coefficient group.
If $R/E$ is pro-$3$ and $K=R\cap H\subseteq E$, then
$E\cap H=K$, so the relative source quotient becomes
$(E/\overline{\langle[G,E],K\rangle})^{(2)}$.
This identifies the maximal pro-$2$ relative quotient without asserting
$G=EH$ or identifying the full relative quotients before taking
their pro-$2$ parts.
The pro-three case also has a short Sylow proof.

\begin{proof}[Sylow construction in the pro-three case]
\proofanchor{lem:aq-coprime-relative:sylow:alternative}
For a finite abelian $2$-group $A$ and an invariant relative
$\psi:E\to A$, let $J=R/\ker\psi$ and $Z=E/\ker\psi$.
Then $Z$ is a finite central $2$-group in $J$, and $J/Z$ is pro-$3$.
First suppose $J$ is finite.
Sylow's existence theorem supplies a subgroup $P$ of order $[J:Z]$
\cite[Theorem~5.2, p.~78]{MilneGT2025}.
Its intersection with $Z$ is trivial, and $ZP$ is a subgroup because
$Z$ is central; counting gives $J=ZP=Z\times P$.
Every $3$-subgroup of this direct product projects trivially to $Z$,
so $P$ is the unique Sylow $3$-subgroup and the unique pro-$3$ complement.

For profinite $J$, take the cofinal open normal $U$ with $U\cap Z=1$.
Each $J/U$ has the preceding direct product decomposition.
If $U'\subseteq U$, its Sylow $3$-subgroup maps into the unique
Sylow $3$-subgroup of $J/U$, and maps onto it because the full map
$J/U'\to J/U$ is surjective and is the identity on the common copy
of $Z$.  The inverse limit $P$ is pro-$3$, and the compatible
finite retractions give $J=Z\times P$ topologically.
Any other pro-$3$ complement projects trivially to $Z$ and must
coincide with $P$.
The $G$-action fixes $Z$ pointwise and preserves $P$ by uniqueness.
Projection onto $Z$, followed by its identification with $\psi(E)$,
therefore extends $\psi$ to a continuous $G$-invariant character
of $R$.  It vanishes on $K$, since $K\subseteq E$ and $\psi(K)=0$.
Formula~\eqref{eq:aq-coprime-product-descent} gives the required
relative character of $G$.
Uniqueness follows from the absence of nonzero maps from a pro-$3$
group to a finite $2$-group.  Passing to coefficient inverse limits
and applying the character-separation argument of the main proof
gives the profinite-coefficient and maximal pro-$2$ conclusions.
\end{proof}

\noindent\textbf{Scope of the topological hypotheses.}
The closedness of $H$ ensures that the multiplication map used in
the descent is a compact quotient map.  In the arithmetic application
$H_{\mathbb Q}$ is a continuous image of an absolute Galois group,
so compactness makes its image closed in the ambient profinite group.
This also makes explicit the profinite-subgroup convention of the
source formulation.  The lemma imposes no finite-generation hypothesis.
If $E=R$, it reduces to product descent; if $E=1$ or $H=G$, both
relative character groups are zero.  The zero coefficient group is
included.  If $H=1$, then $G=R$ and the statement is the invariant-character
extension theorem.  None of these cases requires a separate splitting argument.
\space
\section{Surjectivity of quadratic arithmetic restriction}
\label{sec:aq-quadratic-arithmetic-lifting}

Every invariant quadratic character of the arithmetic kernel extends to an
invariant quadratic character of the full Grothendieck--Teichm\"uller kernel.
The relative quadratic character group therefore occurs as the kernel of a
surjective restriction map. This conclusion determines the image of
restriction; the relative kernel itself remains undetermined.

The proof has two parts. Cyclic covers supply invariant characters through
symplectic normalizers, including the characters needed at coefficient two.
A direct calculation with central extensions of the affine quotient then
shows that these characters, together with the cubic Magnus character,
exhaust the arithmetic target. The cyclic-cover normalizer construction and the four-family organization are those of \cite[\S11]{C5AArithmeticQuotient2026}, with the odd-pair construction and the arithmetic target of \cite[\S\S9--10]{C5AArithmeticQuotient2026}.
The direct affine extension calculation below gives a separate derivation
of the cohomological reduction.

\subsection{The marked groups and the restriction problem}

Write \(G=\widehat{\mathrm{GT}}\), let \(H=H_{\mathbb Q}\) be its
actual embedded Galois subgroup, and put
\[
 M=\ker\lambda,\qquad N=N_{\mathrm{ar}}=\ker(\lambda,\rho_2),
 \qquad K=K_{\mathrm{ar}}=N\cap H,\qquad U=\widehat{\mathbb Z}^{\times}.
\]
The action is the fixed marked action
\[
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g,
 \qquad f_{gg'}=f_g\Phi_g(f_{g'}).
\]
Here \(\rho_2(g)=\ell_2(f_g)\), where \(\ell_2\) is the continuous
coordinate on
\(W_2=\ker(\widehat F(x,y)\to\mathbb Z/2)\), with
\(x\mapsto1\) and \(y\mapsto0\), taking the values
\((0,1,0)\) on the ordered Schreier basis
\((x^2,y,xyx^{-1})\).

Theorem~\ref{thm:aq-arithmetic-affine-quotient} identifies
\[
 G=NH,\qquad
 A=G/N=H/K=\operatorname{Gal}
       \bigl(\mathbb Q(\mu_\infty,2^{1/\infty})/\mathbb Q\bigr)
\]
with
\[
 \begin{gathered}
 A=\{(u,t)\in U\ltimes\widehat{\mathbb Z}(1):t\bmod2=a(u)\},\\
 (u,t)(v,s)=(uv,t+us),\qquad a(u)=\frac{u_2^2-1}{8}\bmod2.
 \end{gathered}
\]
Thus \(a(u)=0\) for \(u_2\equiv1,7\pmod8\) and \(a(u)=1\)
for \(u_2\equiv3,5\pmod8\). All cohomology below is continuous,
and the coefficient module \(\mathbb F_2\) is trivial. Define
\[
 X_2=H^1(N,\mathbb F_2)^G,\qquad
 Y_2=H^1(K,\mathbb F_2)^H,\qquad
 B_{\mathrm{rel}}=N/\overline{\langle[G,N],K\rangle}.
\]

\begin{lemma}[The boundary parity congruence]
\label{lem:c6occ-boundary-parity}
For every \(g\in M\), with \(m_3(g)=[S^2T]f_g\) in the
fixed positive marking, the two-adic coordinates satisfy
\[
                    \rho_2(g)\equiv2m_3(g)\pmod4.
\]
\end{lemma}
\sourcecredit{The congruence is \citet[Lemma~8.4]{C5AArithmeticQuotient2026}, and this section follows \citet[\S11]{C5AArithmeticQuotient2026}. The local argument gives the stated consequence.}

\begin{proof}
\proofanchor{lem:c6occ-boundary-parity:proof}
Let \(A_f(s)\) be the abelianized Fox derivative with respect to \(y\),
evaluated at \(x=1+s,y=1\). For \(g\in M\), the degree-two
commutator coefficient of \(f_g\) vanishes: the three-cycle identity
makes three times that coefficient zero, and \(3\) is a unit in
\(\mathbb Z_2\). Therefore the constant and linear terms of
\(A_{f_g}(s)\) vanish, and its quadratic coefficient is \(m_3(g)\).
At \(x=-1\), the Schreier basis gives peripheral coefficients
\(\rho_2(g),-\rho_2(g)\) and zero coefficient on \(x^2\).
Weighting these two coefficients by \(1,-1\) proves
\[
 A_{f_g}(-2)=2\rho_2(g),\qquad
 \rho_2(g)\equiv2m_3(g)\pmod4.
\]
The series converges at \(s=-2\), and the congruence follows by reducing
modulo eight before dividing by two.
\end{proof}

\begin{theorem}[Every quadratic arithmetic target lifts]
\leavevmode\label{thm:aq-quadratic-restriction-surjective}
Restriction \(X_2\to Y_2\) is surjective. Consequently there is an
exact sequence of \(\mathbb F_2\)-vector spaces
\[
 0\longrightarrow\operatorname{Hom}_{\mathrm{cts}}
                  (B_{\mathrm{rel}},\mathbb F_2)
 \longrightarrow X_2\longrightarrow Y_2\longrightarrow0.
\]
The assertion imposes no vanishing condition on the left-hand term.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Theorem I.4.16, pp.~49--50]{MilneCFT};
\citet[Proposition II.4.2 and footnote 6, pp.~87--88]{MilneCFT}.}

We first record the exact cohomological interpretation used throughout the
proof. Every quadratic character of \(H\) factors through \(U\), by
Kronecker--Weber \cite[Theorem I.4.16, pp.~49--50]{MilneCFT}. Hence the
arithmetic transgression is injective, and naturality gives
\[
 \begin{gathered}
 \operatorname{tr}_H:Y_2\lhook\joinrel\longrightarrow H^2(A,\mathbb F_2),
 \qquad \operatorname{tr}_H\circ\operatorname{res}=\operatorname{tr}_G,\\
 \operatorname{im}\operatorname{tr}_H
     =\ker\bigl(H^2(A,\mathbb F_2)\to H^2(H,\mathbb F_2)\bigr).
 \end{gathered}
\]
These facts can be seen directly from central extensions. An invariant
character of a normal subgroup gives the pushout of the ambient extension;
its pullback to the ambient group splits. Conversely, a splitting of such
a pullback restricts on the normal subgroup to an invariant character.
Two splittings differ by an ambient character. In the arithmetic case all
ambient quadratic characters vanish on \(K\), proving injectivity.
This also proves exactness and naturality without a choice of abstract
identifications. The same description applies to \(M\trianglelefteq G\)
and \(M\cap H\trianglelefteq H\).
Finite-kernel profinite extensions admit continuous sections locally:
an open subgroup avoiding the kernel maps homeomorphically to its image,
and finitely many clopen cosets cover the quotient. Thus these central
extensions are represented by continuous cocycles. Continuous cochains
with finite coefficients factor through finite quotients
\cite[Proposition II.4.2 and footnote 6, pp.~87--88]{MilneCFT}.

For an odd prime \(p\), let \(c_p\) be the quadratic character of
\(\mathbb F_p^\times\), pulled back to \(U\), and let \(\delta_p\)
be the degree-two class of its cyclic two-primary factor. More explicitly,
\(\delta_p\) is the pullback of the nonsplit central extension of that
cyclic factor by \(\mathbb F_2\). Put
\[
 \begin{gathered}
 b(u)=\frac{u_2-1}{2}\bmod2,\qquad\delta_2=b^2,\qquad
 p^*=(-1)^{(p-1)/2}p,\\
 A_p=\frac{p^2-1}{8}\bmod2,\qquad B_p=\frac{p-1}{2}\bmod2.
 \end{gathered}
\]
For an integer \(r\) prime to an odd prime \(p\), write
\((-1)^{L_p(r)}=(r/p)\). Products of degree-one cohomology classes mean
cup products. Inflation of these classes to a larger group will be indicated
when needed; in formulas internal to a quotient it is understood.

\subsection{Cyclic covers and the exact similitude multiplier}

\begin{lemma}[The compact cyclic-cover representation]
\leavevmode\label{lem:aq-cyclic-cover-similitudes}
Let \(p\) be an odd prime and \(\ell\ne p\) a prime. The standard
positive peripheral action of \(G\) induces a continuous representation on
the compact homology of the degree-\(p\) cyclic cover with monodromies
\((1,1,-2)\). Over \(\mathbb Z_\ell\), this homology is free of rank
one over
\[
 R_{p,\ell}=\mathbb Z_\ell[T]/(1+T+\cdots+T^{p-1}),
\]
and it carries a unimodular alternating pairing. If \(D\) is the deck
generator and \(\varrho_{p,\ell}\) the representation, then
\[
 \varrho_{p,\ell}(g)D\varrho_{p,\ell}(g)^{-1}
       =D^{\lambda_g\bmod p},\qquad
 \operatorname{sim}(\varrho_{p,\ell}(g))=\lambda_{g,\ell}.
\]
Reduction modulo \(\ell\) gives the same assertions over
\(\mathbb F_\ell\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem 2.6.1, p.~10]{C5ARibesSchreier2012};
\citet[\S\S11.1--11.2]{C5AArithmeticQuotient2026};
\citet[Proposition II.1.22 and Corollary II.1.23, p.~67;
Proposition III.1.2, p.~98]{MilneCFT}.}

\begin{proof}
\leavevmode\par
\proofanchor{lem:aq-cyclic-cover-similitudes:proof}
The free profinite Schreier basis uses the classical interface
\cite[Theorem 2.6.1, p.~10]{C5ARibesSchreier2012}; the explicit peripheral
fillings and the integral similitude calculation below are supplied here.
Let \(F=\langle x,y\rangle\) be the discrete fundamental group of the
three-punctured oriented sphere, and let \(U_p\) be the kernel of
\(\widehat F\to C_p\) sending both generators to \(1\). Its discrete
counterpart is the fundamental group of the corresponding connected cover.
The finite-index subgroup inherits the full profinite topology: if a
subgroup has finite index in it, that subgroup also has finite index in
\(F\), and its core in \(F\) is a finite-index normal subgroup contained
in it. Its completion therefore embeds in \(\widehat F\). The ambient
finite quotient \(C_p\) detects its cosets, so its closure is exactly
\(U_p\).
The three local monodromies \(1,1,-2\) are nonzero modulo \(p\), so
there is exactly one puncture above each original puncture. The covering has
Euler characteristic \(-p\), and hence its compactification has genus
\((p-1)/2\).

\paragraph{The integral module and the fillings.}
The Schreier transversal \(1,x,\ldots,x^{p-1}\) gives the free generators
\[
 X=x^p,\qquad
 u_j=x^jyx^{-(j+1\bmod p)}\quad(0\leq j<p).
\]
In abelianization the first two peripheral fillings kill \(X\) and
\(\sum_j u_j\). The third has the negative of their sum, since the
product of the three peripheral loops is a product of commutators.
One can also compute it directly: successive monodromy cosets for the
third puncture run through all residues because \(2\) is invertible
modulo \(p\). Conjugation by \(x\), after \(X\) is killed,
cyclically permutes the \(u_j\). Therefore the compact integral homology
is \(\mathbb Z[C_p]/(1+T+\cdots+T^{p-1})\), with the indicated deck
action. The oriented compact surface supplies its unimodular intersection
pairing.

The same calculation holds after completion. Quotienting \(U_p\) by
the closed normal closure of the three peripheral powers is the completion
of the filled discrete group: the finite quotients on the two sides are
exactly the finite quotients killing those powers. Abelianization and its
\(\ell\)-primary component consequently give the displayed module over
\(\mathbb Z_\ell\). No passage from a marked action to an unmarked
outer action occurs here.

\paragraph{Preservation by the marked action.}
A positive peripheral automorphism with common multiplier \(\lambda\)
scales the monodromy map by \(\lambda\bmod p\), and so preserves
\(U_p\). It also preserves the closed subgroup of peripheral fillings.
Each peripheral power is taken to a conjugate of its \(\lambda\)-th
power. Its conjugator can be chosen in \(U_p\): the corresponding
original peripheral generator has nonzero monodromy and centralizes that
power, so multiplying the conjugator by a suitable power of this generator
moves its monodromy to zero. This applies to all three punctures. The
induced homology action conjugates \(D\) to \(D^{\lambda\bmod p}\).
The action on every finite homology quotient is continuous, which proves
continuity of the integral representation.

\paragraph{The multiplier, including at two.}
Choose an oriented surface presentation
\[
 \prod_{j=1}^{(p-1)/2}[a_j,b_j]c_1c_2c_3=1.
\]
The open surface group is free on the \(a_j,b_j,c_1,c_2\). Its
torsion-free class-two pro-\(\ell\) quotient has free collected
commutator coordinates over \(\mathbb Z_\ell\). After tensoring with
\(\mathbb Q_\ell\), the class-two logarithm is defined, also when
\(\ell=2\). Project the central logarithmic coordinate to
\(\bigwedge^2V\), where \(V\) is compact homology. The logarithms
of \(c_1,c_2\), and of their images, have zero such coordinate:
their linear parts are peripheral, and conjugation adds a wedge containing
a peripheral class. The relation gives the projected central coordinate
\(-\omega\) for \(\log c_3\), where
\(\omega=\sum_j a_j\wedge b_j\). Applying the automorphism in the
two ways gives
\[
 (\bigwedge^2\varrho_{p,\ell}(g))\omega
      =\lambda_{g,\ell}\omega.
\]
Both sides are integral. Since \(\omega\) is the inverse bivector of
the unimodular alternating form, this identity is equivalent to the claimed
similitude identity. Reducing the integral representation modulo \(\ell\)
proves the final assertion. This peripheral-presentation argument is the multiplier verification of \cite[\S11.1]{C5AArithmeticQuotient2026}.
\end{proof}

\subsection{Norm-one coinvariants at two}

The following local calculation supplies both characters needed in the
two-adic normalizer. Its use in that normalizer is that of \cite[\S11.2]{C5AArithmeticQuotient2026}.
The unit norm and cyclic Hilbert 90 interfaces are classical
\cite[Proposition II.1.22 and Corollary II.1.23, p.~67;
Proposition III.1.2, p.~98]{MilneCFT}; they are proved in the form needed here.

\begin{lemma}[Two characters of the norm-one torus]
\leavevmode\label{lem:aq-two-norm-one-coinvariants}
Let \(L/\mathbb Q_2\) be unramified of degree \(2s\), with integer
ring \(O\), arithmetic Frobenius \(\sigma\), and
\(\bar v=\sigma^s(v)\). Put
\[
 T_s=\{z\in O^\times:z\bar z=1\}.
\]
For a rational unit \(t\), choose \(v\in O^\times\) with
\(v\bar v=t\). The map
\[
 \mathcal D_s:\mathbb Z_2^\times/(\mathbb Z_2^\times)^2
 \xrightarrow{\ \sim\ }T_s/(\sigma-1)T_s,
 \qquad[t]\longmapsto[\sigma(v)/v]
\]
is a well-defined topological isomorphism. The continuous characters
\(\alpha_s=a\circ\mathcal D_s^{-1}\) and
\(\beta_s=b\circ\mathcal D_s^{-1}\), regarded on \(T_s\), are
Frobenius invariant and factor through reduction modulo eight. They satisfy
\[
 \alpha_s(-1)=1,\qquad\beta_s(-1)=s\bmod2,
 \qquad
 v\bar v=-1\ \Longrightarrow\
 \alpha_s(v^2)=1,\quad\beta_s(v^2)=0.
\]
For \(z\in T_s\cap(1+4O)\), one has
\[
 \alpha_s(z)=\operatorname{Tr}_{\mathbb F_{2^s}/\mathbb F_2}
        \left(\frac{\log z}{4}\bmod2\right),\qquad\beta_s(z)=0.
\]
\end{lemma}
\sourcecredit{The source cited with this argument is \citet[Lemma~11.2]{C5AArithmeticQuotient2026}.}

\begin{proof}
\leavevmode\par
\proofanchor{lem:aq-two-norm-one-coinvariants:proof}
Write \(O_0=O^{\langle\bar{\ }\rangle}\). All groups have their
compact topology. In particular \((\sigma-1)T_s\) is closed, as the
continuous image of a compact group.
\paragraph{Two elementary unramified facts.}
The norm \(O^\times\to O_0^\times\) is onto. On residue units this
is the surjective norm of a quadratic extension of finite fields. On
successive principal-unit quotients, for every \(n\geq1\),
\[
 N(1+2^n w)\equiv1+2^n\operatorname{Tr}(w)
                   \pmod {2^{n+1}}.
\]
The residue trace from the quadratic residue extension is onto, including
in characteristic two. Starting with a lift of the desired residue norm,
these congruences successively correct its norm modulo every power of two.
The convergent product of corrections gives the required unit.

For the cyclic extension \(L/\mathbb Q_2\), every unit of total norm
one has the form \(\sigma(v)/v\) for a unit \(v\). Here is an
algebraic proof of the only field-theoretic step. If \(z\) has norm
one, set \(d=2s\), \(p_0=1\), and
\(p_j=z\sigma(z)\cdots\sigma^{j-1}(z)\). The operator
\[
 A(u)=\sum_{j=0}^{d-1}p_j\sigma^j(u)
\]
is not identically zero by linear independence of distinct field
automorphisms. That independence follows from the usual minimal-relation
argument: subtract a relation evaluated at a product from a scalar multiple
of the original relation to remove one summand and contradict minimality.
A direct index shift gives \(\sigma(A(u))=A(u)/z\).
Choose \(u\) for which \(A(u)\ne0\), and invert \(A(u)\) to
obtain \(v\) with \(\sigma(v)/v=z\). Dividing \(v\) by a power
of the fixed uniformizer \(2\) makes it a unit without changing the ratio.
This proves the needed unit form of cyclic Hilbert 90 directly.

\paragraph{The canonical quotient.}
For \(t\in\mathbb Z_2^\times\), choose \(v\in O^\times\)
with \(v\bar v=t\). Then \(\sigma(v)/v\in T_s\). Changing
\(v\) multiplies the ratio by an element of \((\sigma-1)T_s\),
and replacing \(t\) by a rational unit square does not change its
class. Thus
\[
 \mathcal D_s:\mathbb Z_2^\times/(\mathbb Z_2^\times)^2
 \longrightarrow T_s/(\sigma-1)T_s,
 \qquad [t]\longmapsto[\sigma(v)/v]
\]
is well-defined and is a homomorphism.

If \(z\in T_s\), its total norm to \(\mathbb Q_2\) is one.
Choose \(v\in O^\times\) with \(\sigma(v)/v=z\). The element
\(v\bar v\) is fixed by \(\sigma\), hence is a rational unit.
This proves surjectivity. If \(\sigma(v)/v=\sigma(w)/w\) with
\(w\in T_s\), then \(v/w=r\in\mathbb Z_2^\times\), so
\(v\bar v=r^2\). This proves injectivity.
The unit square subgroup is \(1+8\mathbb Z_2\): one inclusion is
immediate modulo eight, and the converse follows by successively solving
\(u+2u^2=c\) for a prescribed \(c\in\mathbb Z_2\), which gives
\((1+4u)^2=1+8c\). Thus the quotient has four elements, and the
isomorphism is an isomorphism of finite topological groups.

Put
\[
 a(t)=\frac{t^2-1}{8}\bmod2,\qquad
 b(t)=\frac{t-1}{2}\bmod2,\qquad
 \alpha_s=a\circ\mathcal D_s^{-1},\quad
 \beta_s=b\circ\mathcal D_s^{-1}.
\]
The two functions \(a,b\) are the independent characters of the four
unit square classes, as is checked on residues \(1,3,5,7\) modulo eight.

\paragraph{Principal units.}
Let \(z\in T_s\cap(1+4O)\), and choose \(v\) with
\(\sigma(v)/v=z\). Then \(v\bmod4\) is Frobenius fixed.
A fixed residue unit modulo four is rational: its residue modulo two is
one, and after writing it as \(1+2r\), Frobenius invariance forces
\(r\bmod2\in\mathbb F_2\). Multiplying \(v\) by a rational
unit therefore arranges \(v\in1+4O\).
Write
\[
 q=\frac{\log v}{4},\qquad
 w=\frac{\log z}{4}=\sigma(q)-q.
\]
The norm \(t=v\bar v\) satisfies
\(\log t=4(q+\bar q)\), with \(q+\bar q\in\mathbb Z_2\).
Consequently \(b(t)=0\) and \(a(t)=q+\bar q\bmod2\).
Since \(\bar w=-w\), the residue of \(w\) belongs to
\(\mathbb F_{2^s}\). Moreover
\[
 \sum_{j=0}^{s-1}\sigma^j(w)=\bar q-q.
\]
Reducing modulo two proves
\[
 \alpha_s(z)=\operatorname{Tr}_{\mathbb F_{2^s}/\mathbb F_2}
                       \left(\frac{\log z}{4}\bmod2\right),
 \qquad \beta_s(z)=0.
\]
In particular both characters factor through reduction modulo eight.

\paragraph{The two special evaluations.}
The unique unramified quadratic subfield of \(L\) is
\(\mathbb Q_2(\sqrt5)\). Indeed, \((1+\sqrt5)/2\) satisfies a
monic polynomial with irreducible separable reduction modulo two. Frobenius
sends \(\sqrt5\) to \(-\sqrt5\). Choosing \(v=\sqrt5\) in
\(\mathcal D_s\) gives
\[
 \mathcal D_s\bigl([(-1)^s5]\bigr)=[-1].
\]
Therefore \(\alpha_s(-1)=1\) and \(\beta_s(-1)=s\bmod2\).

Finally let \(v\bar v=-1\). Then \(v^2\in T_s\). Choose a unit
\(w\) with \(\sigma(w)/w=v^2\), and put
\[
 R=\prod_{j=0}^{s-1}\sigma^j(v),\qquad t=w\bar w.
\]
One has \(\bar w/w=R^2\), hence \(t=(wR)^2\). Also
\[
 \frac{\sigma(wR)}{wR}
 =v^2\frac{\bar v}{v}=v\bar v=-1.
\]
Thus \(wR=c\sqrt5\) for a rational unit \(c\), and
\(t=5c^2\). Since \(\mathcal D_s([t])=[v^2]\), this proves
\[
 \alpha_s(v^2)=1,\qquad\beta_s(v^2)=0.
\]
All choices have disappeared in the quotient. This completes the exact
coinvariant statement, including its topology and the special values.

\paragraph{An alternative computation of the norm-minus-one square.}
\proofanchor{lem:aq-two-norm-one-coinvariants:teichmuller:alternative}
The proof of \cite[Lemma~11.2]{C5AArithmeticQuotient2026} gives a different evaluation by Teichm\"uller units and principal-unit trace. If \(v\bar v=-1\), its
odd-order Teichm\"uller factor has relative norm one: its residue norm is
one, and the Teichm\"uller lift preserves that relation. Removing this
factor preserves the relative norm and changes \(v^2\) by an odd-order
norm-one element, which both quadratic characters kill. We may therefore
write \(v=1+2x\). Its norm equation gives
\[
 x+\bar x\equiv1\pmod2,\qquad
 v^2=1+4(x+x^2)\in T_s\cap(1+4O).
\]
The residue of \(x+x^2\) lies in \(\mathbb F_{2^s}\), because
\(\bar x=x+1\) in the residue field. Its trace telescopes:
\[
 \operatorname{Tr}_{\mathbb F_{2^s}/\mathbb F_2}(x+x^2)
   =x+x^{2^s}=1.
\]
The principal-unit formula already proved now gives
\(\alpha_s(v^2)=1\) and \(\beta_s(v^2)=0\). This preserves the
alternative Teichm\"uller calculation without introducing another lemma.
\end{proof}

\subsection{The two-adic normalizer characters}

\begin{proposition}[The two coefficient-two extension classes]
\leavevmode\label{prop:aq-two-adic-normalizer-classes}
For an odd prime \(p\), let \(V\) be the compact cover homology over
\(\mathbb Z_2\), let \(D\) be its deck generator, and put
\[
 E=N_{\operatorname{GSp}(V)}(\langle D\rangle),\qquad
 Q_p=\mathbb F_p^\times\times\mathbb Z_2^\times.
\]
Deck exponent and similitude give a continuous surjection
\(E\to Q_p\), with kernel \(T_0\). There are continuous
\(E\)-invariant characters \(\chi_a,\chi_b:T_0\to\mathbb F_2\)
whose pushout extension classes are respectively
\[
 e_a=ac_p+A_p(\delta_p+b^2),\qquad
 e_b=bc_p+B_p\delta_p.
\]
Consequently there are continuous \(G\)-invariant characters
\(\nu_p,\widetilde\psi_p:M\to\mathbb F_2\) with these
transgressions over \(U\). Their restrictions to \(N\) belong to
\(X_2\).
\end{proposition}
\sourcecredit{The source cited with this argument is \citet[\S11]{C5AArithmeticQuotient2026}.
The component results used here are Lemma~\ref{lem:aq-cyclic-cover-similitudes}, Lemma~\ref{lem:aq-two-norm-one-coinvariants}, with their source credits.}

\begin{proof}
\leavevmode\par
\proofanchor{prop:aq-two-adic-normalizer-classes:proof}
\paragraph{The integral input.}
For an odd prime \(p\), let \(m=p-1\),
\(d=\operatorname{ord}_p(2)\), and let \(V\) be the compact
homology over \(\mathbb Z_2\) of the cyclic cover with monodromies
\((1,1,-2)\). Lemma~\ref{lem:aq-cyclic-cover-similitudes} identifies \(V\) as a
free rank-one module over
\[
 R=\mathbb Z_2[T]/(1+T+\cdots+T^{p-1}).
\]
Its alternating unimodular pairing makes the deck generator \(D=T\)
an isometry. The same lemma gives a continuous
homomorphism from the standard positive peripheral action into the normalizer
\[
 E=N_{\operatorname{GSp}(V)}(\langle D\rangle),
\]
whose quotient records \((\lambda\bmod p,\lambda_2)\). Let
\(T_0\) denote the kernel of this quotient. We will verify its surjectivity
and construct two invariant characters of \(T_0\).

The algebra \(R\) is finite étale over \(\mathbb Z_2\). Its unramified ring
factors have degree \(d\), indexed by the orbits of multiplication by
\(2\) on \(\mathbb F_p^\times\). The pairing pairs an orbit only
with its negative. This follows directly by applying deck invariance after
an unramified splitting extension: two eigenlines pair only when their
eigencharacters multiply to one. The trace pairing of each unramified factor
is perfect, so a self-paired factor has the form
\[
 B_c(x,y)=\operatorname{Tr}_{O/\mathbb Z_2}(c x\bar y),
 \qquad \bar c=-c,\quad c\in O^\times.
\]
A paired pair of factors has, after a unit change of coordinate, the form
\[
 B((x,y),(x',y'))=
       \operatorname{Tr}_{O/\mathbb Z_2}(xy'-x'y).
\]
Indeed, the deck invariance identifies the adjoint of multiplication by a
unit with multiplication by its inverse; the trace pairing then gives the
displayed expressions, and unimodularity makes the coefficient a unit.
Norm surjectivity permits the same choice of \(c\) in all self-paired
blocks after independent unit changes of basis.

Write \(c_p\) for the nonzero quadratic character of
\(\mathbb F_p^\times\), \(\delta_p\) for its cyclic degree-two
generator, and
\[
 \begin{gathered}
 a(u)=\frac{u^2-1}{8}\bmod2,\qquad b(u)=\frac{u-1}{2}\bmod2,\\
 A_p=\frac{p^2-1}{8}\bmod2,\qquad B_p=\frac{p-1}{2}\bmod2.
 \end{gathered}
\]
The goal of this calculation is the two extension classes
\[
 e_a=a c_p+A_p(\delta_p+b^2),\qquad
 e_b=b c_p+B_p\delta_p.
\]
All displayed degree-two products are cup products with trivial
\(\mathbb F_2\) coefficients.

\paragraph{Even Frobenius order.}
Suppose \(d=2s\), and put \(r=m/d\). There are \(r\)
self-paired blocks, each the unramified degree-\(2s\) ring \(O\)
with involution \(\bar z=\sigma^s z\). Then
\[
 T_0=T_s^r,\qquad T_s=\{z\in O^\times:z\bar z=1\}.
\]
Define
\[
 \chi_a((z_i))=\sum_i\alpha_s(z_i),\qquad
 \chi_b((z_i))=\sum_i\beta_s(z_i),
\]
using Lemma~\ref{lem:aq-two-norm-one-coinvariants}.

Choose a primitive root \(g\in\mathbb F_p^\times\). Then
\(g^r=2^k\), where \(k\) is prime to \(d\), hence odd. A
unitary semilinear lift \(W_0=w\sigma\) of Frobenius is obtained by
choosing
\[
 w\bar w=\frac{\sigma(c)}c.
\]
The right side is a unit of the fixed field, so the required \(w\)
exists. Its total norm is
\[
 N_{O/\mathbb Z_2}(w)
 =\prod_{j=0}^{s-1}\sigma^j\left(\frac{\sigma(c)}c\right)
 =\frac{\bar c}c=-1.
\]
Consequently \(W_0^d=-1\). Set \(W=W_0^k\), so
\(W^d=-1\) as well. Label the blocks by \(g^j\), and define
\[
 S(x_0,\ldots,x_{r-1})=(x_1,\ldots,x_{r-1},W x_0).
\]
Then \(SDS^{-1}=D^g\), \(S\) has similitude one, and
\[
 S^m=(-1,\ldots,-1)\in T_0.
\]
For every \(u\in\mathbb Z_2^\times\), choose a unit \(v_u\)
with \(v_u\bar v_u=u\), and let \(U(u)\) multiply every block by
\(v_u\). It centralizes \(D\) and has similitude \(u\).
These elements prove that
\[
 E/T_0\cong\mathbb F_p^\times\times\mathbb Z_2^\times.
\]

Conjugation by \(S\) permutes the factors and applies \(\sigma^k\)
on one passage. The functions \(\alpha_s,\beta_s\) are invariant
under \(\sigma\). The elements \(U(u)\) commute with \(T_0\).
Since \(S\) and the multiplier lifts generate the quotient, both
\(\chi_a,\chi_b\) are invariant under all of \(E\).

For the extension coefficients, evaluate a commutator with \(S\).
Only the passage through \(W\) contributes, and its norm-one coordinate
is \(\sigma^k(v_u)/v_u\), up to inversion. In the coinvariant quotient
this is \(k\) times the class of \(\sigma(v_u)/v_u\). Hence
\[
 \chi_a([S,U(u)])=a(u),\qquad
 \chi_b([S,U(u)])=b(u).
\]
Inversion has no effect on these quadratic characters. The cyclic relation
and the multiplier-minus-one square give
\[
\begin{array}{c|cc}
 &\chi_a&\chi_b\\ \hline
 S^m&r&rs\\
 U(-1)^2&r&0.
\end{array}
\]
Here the first row uses the values on \(-1\), and the second uses the
proved values on a square of norm \(-1\). Multiplier lifts commute
because they are multiplication operators. In particular no \(ab\)
cross term occurs.

Euler's criterion gives \((2/p)=(-1)^r\), because
\(2^{d/2}=-1\pmod p\). Thus \(r\bmod2=A_p\) and
\(rs\bmod2=B_p\). These values give exactly \(e_a,e_b\).

\paragraph{Odd Frobenius order.}
Suppose \(d\) is odd, and put \(r=m/(2d)\). The factors form
\(r\) hyperbolic pairs. On each pair \(O\oplus O\), an element of
\(T_0\) acts by \((x,y)\mapsto(zx,z^{-1}y)\), so
\(T_0\cong(O^\times)^r\). Define
\[
 \chi_a((z_i))=\sum_i a(N_{O/\mathbb Z_2}z_i),\qquad
 \chi_b((z_i))=\sum_i b(N_{O/\mathbb Z_2}z_i).
\]
They are continuous characters, invariant under Frobenius, permutation,
and inversion.

Choose \(k\) with \(g^r=-2^k\pmod p\). Set
\[
 W(x,y)=(\sigma^k y,-\sigma^k x).
\]
This is symplectic, sends the deck character to its \(-2^k\)-th
power, and satisfies \(W^{2d}=-1\), since \(d\) is odd. Using
\(W\) as the last passage in the same cyclic block permutation gives
\(SDS^{-1}=D^g\) and \(S^m=(-1,\ldots,-1)\).
The multiplier lift is now the actual homomorphism
\[
 U(u):(x_i,y_i)_i\longmapsto(u x_i,y_i)_i.
\]
It follows again that \(E/T_0\) is the stated full product, and the
two characters are invariant under \(E\).

The last passage swaps the two legs, so the commutator contributes the
coordinate \(u^{-1}\) on one pair. Its norm is \(u^{-d}\), and
\(d\) is odd. Therefore the commutator values remain \(a(u),b(u)\).
The two relation values are now
\[
\begin{array}{c|cc}
 &\chi_a&\chi_b\\ \hline
 S^m&0&r\\
 U(-1)^2&0&0.
\end{array}
\]
Since \(d\) is odd, \(2\) is a square modulo \(p\), so
\(A_p=0\), while \(r\bmod2=B_p\). Thus this case gives the same
formulas \(e_a,e_b\).

\paragraph{Why the relation data determine the continuous classes.}
For a central extension with kernel \(\mathbb F_2\) of
\(C_m\times\mathbb Z_2^\times\), discard the odd part of the cyclic
factor by its unique coprime splitting. The remaining quotient is
\(C_{2^{v_2(m)}}\times C_2\times\mathbb Z_2\).
Choose lifts of its three generators. A lift of the last generator has
procyclic closure isomorphic to \(\mathbb Z_2\), hence gives a continuous
splitting on that factor. The extension is determined by the two torsion
power relations and the three pairwise commutators. If all five are zero,
the product of the three commuting lifts gives a continuous splitting of
the entire extension. Comparing with the standard cyclic extensions and
cup-product extensions identifies those five entries with
\(\delta_p,b^2,c_pb,c_pa,ba\), respectively. Thus the preceding
computations establish equality of the full continuous cohomology classes,
not only equality of a few restrictions to finite subgroups.

\paragraph{Consequences for the actual GT action.}
Push out \(E\) by either invariant character of \(T_0\). This is a
continuous central extension of the displayed quotient with kernel
\(\mathbb F_2\). The homology action of \(G\) lifts its pullback,
so the pullback class vanishes in \(H^2(G,\mathbb F_2)\).
On \(M=\ker\lambda\), the characters
\[
 \nu_p=\chi_a\circ\varrho_{p,2}|_M,\qquad
 \widetilde\psi_p=\chi_b\circ\varrho_{p,2}|_M
\]
are continuous and \(G\)-invariant. Their transgressions are
\(e_a,e_b\), inflated to the applicable quotient. Restricting to
\(N\) gives elements of \(X_2\). Restricting further to the Galois
subgroup gives the unique arithmetic characters with those transgressions,
because the arithmetic transgression is injective.

The supplementary identity \((2/p)=(-1)^{(p^2-1)/8}\) used
above follows directly from Gauss's sign count: among the least positive
residues of \(2,4,\ldots,p-1\), exactly
\((p-1)/2-\lfloor p/4\rfloor\) exceed \(p/2\), and its parity is
\((p^2-1)/8\). Thus every parity used in the two cases has its stated
normalization. This proves the coefficient-two and companion classes of the normalizer method of \cite[\S11]{C5AArithmeticQuotient2026}.
\end{proof}

\subsection{The odd-prime-pair characters}

\begin{proposition}[The odd-pair extension class]
\leavevmode\label{prop:aq-odd-pair-normalizer-classes}
Let \(\ell,q\) be distinct odd primes. The normalizer of the deck
group on the degree-\(\ell\) compact cover homology over
\(\mathbb F_q\) maps onto
\(\mathbb F_\ell^\times\times\mathbb F_q^\times\). Its kernel
has a continuous invariant quadratic character with pushout class
\[
 e_{\ell,q}=c_\ell c_q+
          L_\ell(q^*)\delta_\ell+L_q(\ell^*)\delta_q.
\]
The actual cover representation gives a continuous \(G\)-invariant
character \(\xi_{\ell,q}:M\to\mathbb F_2\) with that transgression
over \(U\). Its restriction to \(N\) belongs to \(X_2\).
\end{proposition}
\sourcecredit{The source cited with this argument is \citet[\S10]{C5AArithmeticQuotient2026}.
The component results used here are Lemma~\ref{lem:aq-cyclic-cover-similitudes}, Proposition~\ref{prop:aq-two-adic-normalizer-classes}, with their source credits.}

\begin{proof}
\leavevmode\par
\proofanchor{prop:aq-odd-pair-normalizer-classes:proof}
Use the degree-\(\ell\) cyclic cover with monodromies \((1,1,-2)\).
Its compact homology modulo \(q\) is the symplectic space
\[
 V=\mathbb F_q[T]/(1+T+\cdots+T^{\ell-1})
\]
of dimension \(m=\ell-1\), with deck generator \(D=T\).
Lemma~\ref{lem:aq-cyclic-cover-similitudes} gives
the actual continuous representation of the standard positive peripheral
action into
\[
 E=N_{\operatorname{GSp}(V)}(\langle D\rangle).
\]
The quotient records deck exponent and similitude multiplier. Put
\(d=\operatorname{ord}_{\ell}(q)\). We will construct an invariant
quadratic character \(\chi\) of its kernel and compute the resulting
extension of
\(Q=\mathbb F_{\ell}^{\times}\times\mathbb F_q^{\times}\).

\paragraph{Even Frobenius order.}
Suppose \(d=2s\) and \(r=m/d\). There are \(r\) self-paired
blocks \(L=\mathbb F_{q^{2s}}\), with involution
\(\bar z=z^{q^s}\) and a trace pairing with an anti-invariant nonzero
coefficient. The kernel torus is \(T_0=T_s^r\), where
\[
 T_s=\{z\in L^\times:z\bar z=1\}.
\]
It is cyclic of order \(q^s+1\). Let \(\chi_s\) be its unique
nonzero quadratic character, and put
\(\chi((z_i))=\sum_i\chi_s(z_i)\).
Frobenius preserves \(\chi_s\).

Choose a primitive residue \(g\bmod\ell\), so
\(g^r=q^k\) with \(k\) prime to \(d\), hence odd. A symplectic
lift of Frobenius on one block has \(d\)-th power \(-1\): if the
form coefficient is \(c\), choose \(w\) with
\(w\bar w=\sigma(c)/c\), and use \(w\sigma\). Its total norm
is \(\bar c/c=-1\). Its \(k\)-th power and the cyclic block
permutation therefore give a lift \(S\) of deck exponent \(g\)
with \(S^m=-I\).
For \(u\in\mathbb F_q^\times\), choose \(v\) with
\(v\bar v=u\). Uniform multiplication by \(v\) gives a lift
\(U(u)\) with similitude \(u\). This proves surjectivity onto
\(Q\), and the permutation/Frobenius action proves invariance of
\(\chi\) under all of \(E\).

The commutator has one torus component \(\sigma^k(v)/v\), up to
inversion. For one Frobenius step,
\[
 \left(v^{q-1}\right)^{(q^s+1)/2}
      =u^{(q-1)/2}.
\]
Since \(k\) is odd, this gives the quadratic character \(c_q(u)\)
for the commutator with \(S\). If \(u\) generates
\(\mathbb F_q^\times\), the same equation shows
\(\chi_s(v^{q-1})=1\). Therefore the two torsion relations have values
\[
 \chi(S^m)=r\frac{q^s+1}{2}\bmod2,
 \qquad \chi(U(u)^{q-1})=r\bmod2.
\]
The extension class is consequently
\[
 c_{\ell}c_q+
 r\frac{q^s+1}{2}\,\delta_{\ell}+r\,\delta_q.
\]

\paragraph{Odd Frobenius order.}
Suppose \(d\) is odd, and put \(r=m/(2d)\). The space has
\(r\) hyperbolic pairs over \(L=\mathbb F_{q^d}\). Then
\(T_0=(L^\times)^r\), acting by \((x,y)\mapsto(zx,z^{-1}y)\).
Define
\[
 \chi((z_i))=\sum_i c_q(N_{L/\mathbb F_q}z_i).
\]
It is invariant under Frobenius, inversion, and permutations. With
\(g^r=-q^k\), the last passage in a symplectic lift of the block cycle
is \((x,y)\mapsto(\sigma^k y,-\sigma^k x)\). This again gives
\(S^m=-I\). The multiplier lift
\(U(u)(x_i,y_i)=(u x_i,y_i)\) is an actual homomorphism in \(u\).
It proves the same quotient surjectivity and invariance.

The commutator contributes \(u^{-1}\) on one pair; its norm is
\(u^{-d}\). Since \(d\) is odd, the mixed coefficient remains
\(c_{\ell}c_q\). The two torsion coefficients are now
\[
 \chi(S^m)=r\frac{q-1}{2}\bmod2,
 \qquad \chi(U(u)^{q-1})=0.
\]
Thus the class is
\[
 c_{\ell}c_q+r\frac{q-1}{2}\,\delta_{\ell}.
\]

\paragraph{Exact identification of the corrections.}
The classical quadratic reciprocity identity in the needed signed form is
\[
 \left(\frac{\ell^*}{q}\right)=\left(\frac q\ell\right),
 \qquad \ell^*=(-1)^{(\ell-1)/2}\ell.
\]
For completeness its parity calculation can be recalled directly from
Gauss's sign count. For odd positive \(q\) prime to \(\ell\),
\[
 \left(\frac q\ell\right)
 =(-1)^{\sum_{i=1}^{(\ell-1)/2}\lfloor qi/\ell\rfloor}.
\]
Indeed, writing \(qi=\ell a_i+r_i\), the parity of \(\sum a_i\)
is the number of residues \(r_i\) whose least absolute representative
is negative, since \(q\) and \(\ell\) are odd and those absolute
representatives permute \(1,\ldots,(\ell-1)/2\). The two floor sums
for \((q,\ell)\) and \((\ell,q)\) add to
\((\ell-1)(q-1)/4\): each point of the rectangle
\[
 1\leq i\leq(\ell-1)/2,\qquad
 1\leq j\leq(q-1)/2
\]
lies strictly on one side of \(qi=\ell j\). This proves reciprocity,
and the sign \(\ell^*\) cancels the supplementary sign.

In even degree, Euler's criterion gives
\((q/\ell)=(-1)^r\). Hence
\[
 L_q(\ell^*)=r\bmod2,
\qquad
 L_{\ell}(q^*)=
 r+\frac{q-1}{2}\frac{\ell-1}{2}
 =r\frac{q^s+1}{2}\bmod2.
\]
The last equality follows by considering \(q\) modulo four and using
\((\ell-1)/2=rs\). In odd degree \((q/\ell)=1\), so
\[
 L_q(\ell^*)=0,\qquad
 L_{\ell}(q^*)=r\frac{q-1}{2}\bmod2.
\]
Thus both cases give precisely
\[
 e_{\ell,q}=c_{\ell}c_q+
             L_{\ell}(q^*)\delta_{\ell}+
             L_q(\ell^*)\delta_q.
\]
The two torsion-power relations and the single mixed commutator determine
the central extension of the two finite cyclic factors; this follows by
choosing two lifts and using their power and commutator relations. Thus no
other degree-two coefficient has been omitted.

\paragraph{Actual invariant lifts.}
Push out the normalizer extension by \(\chi\). The compact homology
representation lifts the pullback of that central extension to the actual
ambient group. On the multiplier-one subgroup \(M\), the composite
\(\xi_{\ell,q}=\chi\circ\varrho|_M\) is therefore a
continuous invariant homomorphism. Its transgression is the pullback of
\(e_{\ell,q}\) to \(U\). For the actual full GT group,
restriction to \(N\) lies in \(X_2\), and arithmetic transgression
injectivity identifies its further restriction with the unique arithmetic
character having that specified class.

This is the odd-pair normalizer method of \cite[\S10]{C5AArithmeticQuotient2026}.
The two primes are distinct and odd throughout; the case of coefficient two
is provided by Proposition~\ref{prop:aq-two-adic-normalizer-classes}.
\end{proof}

\subsection{Degree-two cohomology of the affine quotient}

\begin{lemma}[The cyclotomic part and one affine direction]
\leavevmode\label{lem:aq-affine-quadratic-cohomology}
The continuous cohomology \(H^2(U,\mathbb F_2)\) has the following
finite-support basis:
\[
 \delta_2,\quad\delta_p,\quad ba,\quad bc_p,\quad ac_p,
 \quad c_pc_q\quad(p<q,\ p,q\text{ odd}).
\]
For inflation along \(A\to U\), one has
\[
 \ker\bigl(H^2(U,\mathbb F_2)\to H^2(A,\mathbb F_2)\bigr)
       =\mathbb F_2\,ba,
\]
and
\[
 \dim_{\mathbb F_2}
 \left(H^2(A,\mathbb F_2)/
       \operatorname{Inf}_U^A H^2(U,\mathbb F_2)\right)\leq1.
\]
\end{lemma}

\begin{proof}
\leavevmode\par
\proofanchor{lem:aq-affine-quadratic-cohomology:proof}
\paragraph{Removing odd-order factors.}
The natural quotient of \(U\) with pro-odd kernel is
\[
 U_2\times P,\qquad U_2=\mathbb Z_2^\times,
 \qquad P=\prod_{p\text{ odd}}C_{2^{v_2(p-1)}}.
\]
The corresponding quotient of \(A\) is
\[
 A_2\times P,\qquad
 A_2=\{(u,t)\in\mathbb Z_2^\times\ltimes\mathbb Z_2:
                     t\bmod2=a(u)\}.
\]
Indeed, forget the odd-primary additive coordinates and the pro-odd
multiplicative coordinates. The kernel is an extension of pro-odd groups,
hence pro-odd. Inflation across a pro-odd kernel preserves cohomology with
\(\mathbb F_2\) coefficients: continuous cochains factor through finite
quotients, and averaging over an odd finite group contracts its positive
cohomology. In degree two this can also be expressed directly: a central
extension of a pro-odd group by \(\mathbb F_2\) has a unique splitting,
and that splitting is normal in any ambient central extension. Quotienting
by it gives the inverse to inflation. We may therefore perform the following
calculation on \(A_2\times P\).

The kernel \(C=\ker(A_2\times P\to U_2\times P)\) is generated
topologically by \(T=(1,2)\) and is isomorphic to \(\mathbb Z_2\).
Put
\[
 C_0=(-1,0),\qquad B_0=(5,1).
\]
The exact relations needed below are
\[
 C_0^2=1,\qquad [C_0,B_0]=T^{-1},\qquad
 C_0TC_0^{-1}=T^{-1}.
\]
Every element of \(P\) commutes with \(C_0,B_0,T\).
The images of \(C_0,B_0\) topologically generate \(U_2\).

\paragraph{The defect of descent to the cyclotomic quotient.}
Let \(\mathcal E\) be a continuous central extension of
\(A_2\times P\) by \(\mathbb F_2=\langle z\rangle\).
Its restriction to \(C\) splits: a lift of the topological generator
has procyclic closure, and profinite powering gives a section of
\(\mathbb Z_2\). Fix such a section and denote its generator by
\(\widetilde T\).
For a lift \(\widetilde g\) of an element whose multiplier is \(u\),
write
\[
 \widetilde g\widetilde T\widetilde g^{-1}
        =\widetilde T^{u}z^{d(\bar g)}.
\]
The exponent \(d\) is a continuous character of \(U_2\times P\).
It is independent of every lift and of the chosen section of \(C\):
changing that section multiplies the generator by \(z\), and \(u\)
is odd. It is also additive under Baer sums of extensions.
If \(d=0\), the split copy of \(C\) is normal in \(\mathcal E\),
and quotienting by it gives a central extension of \(U_2\times P\).
Pullback recovers \(\mathcal E\). Conversely an inflated extension
has defect zero. Thus defect injects the quotient of degree-two cohomology
by cyclotomic inflation into \(H^1(U_2\times P,\mathbb F_2)\).

Choose lifts \(\widetilde C,\widetilde B\). For some \(e\in\mathbb F_2\),
\[
 [\widetilde C,\widetilde B]=\widetilde T^{-1}z^e.
\]
Since \(\widetilde C^2\) is central, the identity
\[
 [\widetilde C^2,\widetilde B]
 =\widetilde C[\widetilde C,\widetilde B]\widetilde C^{-1}
                   [\widetilde C,\widetilde B]
\]
forces \(d(C_0)=0\). For an element of a finite cyclic factor of
\(P\), its lift commutes with \(\widetilde C\) and
\(\widetilde B\) up to central elements. It therefore commutes with
their commutator and with \(\widetilde T\). Hence its defect is zero.
Continuity and density of the finite-support subgroup give \(d|_P=0\).
Consequently every defect is a multiple of \(a\), and
\[
 \dim_{\mathbb F_2}
 \left(H^2(A,\mathbb F_2)/\operatorname{Inf}_U^A H^2(U,\mathbb F_2)\right)
 \leq1.
\]
This is the only bound on the noncyclotomic part needed later.

\paragraph{Kernel of cyclotomic inflation.}
A central extension of \(U\) splits after pullback to \(A\) exactly
when a lift \(A\to\mathcal E\) exists. Its restriction to the
procyclic kernel of \(A\to U\) is either zero or its unique nonzero
quadratic character. In the first case the extension already splits over
\(U\); in the second its class is the pushout of \(A\to U\) by
that character. Thus the inflation kernel is spanned by that one class.

Choose the section \(u\mapsto(u,\epsilon(u))\), where
\(\epsilon(u)\in\{0,1\}\) represents \(a(u)\). Its mod-two
factor set, after identifying the additive kernel with twice the coefficient
ring, is
\[
 E(u,v)=\frac{\epsilon(u)+u\epsilon(v)-\epsilon(uv)}2\bmod2
        =a(u)a(v)+b(u)a(v).
\]
The character \(a\) lifts to a homomorphism to \(\mathbb Z/4\):
write \(u_2=(-1)^e5^n\) and take \(n\bmod4\). Thus \(a^2\)
is a coboundary and \([E]=ba\). The class \(ba\) is nonzero on \(U_2=C_2\times\mathbb Z_2\),
as is seen from the nontrivial commutator in its elementary central
cup-product extension. Therefore
\[
 \ker\operatorname{Inf}_U^A=\mathbb F_2\,ba.
\]

\paragraph{The cyclotomic degree-two basis.}
Let \(c_p\) be the quadratic character of the cyclic factor at an odd
prime \(p\), let \(\delta_p\) be its cyclic degree-two class, and
put \(\delta_2=b^2\). Then \(H^2(U,\mathbb F_2)\) has the
finite-support basis
\[
 \delta_2,\quad \delta_p,\quad ba,\quad bc_p,\quad ac_p,
       \quad c_pc_q\quad(p<q,\ p,q\text{ odd}).
\]
One can verify this without a spectral sequence. For a finite product of
cyclic two-groups, a central extension is determined by the power relation
of each generator and the commutator of each pair. The infinite procyclic
factor generated by \(5\) has a continuous splitting in every central
extension, so it contributes commutators but no power-relation class.
Every continuous finite-coefficient cocycle depends on finitely many factors
and a finite quotient of each; inflation to \(\mathbb Z_2\) kills its
finite cyclic power class. The listed classes realize independently all
remaining power and commutator data. This proves both spanning and
independence, and explains why all sums are finite.
\end{proof}

\subsection{The arithmetic inflation kernel}

\begin{lemma}[The complete cyclotomic arithmetic kernel]
\leavevmode\label{lem:aq-cyclotomic-quadratic-kernel}
Define the following classes in \(H^2(U,\mathbb F_2)\):
\[
\begin{aligned}
 z_p&=bc_p+B_p\delta_p,\\
 z_{2,p}&=ac_p+A_p(\delta_2+\delta_p),\\
 z_{p,q}&=c_pc_q+L_p(q^*)\delta_p+L_q(p^*)\delta_q
                         \quad(p<q,\ p,q\text{ odd}).
\end{aligned}
\]
Then
\[
 \begin{aligned}
 &\ker\bigl(H^2(U,\mathbb F_2)\to H^2(H,\mathbb F_2)\bigr)\\
 &\quad=\mathbb F_2\,ba\ \oplus\!
   \bigoplus_{p\text{ odd}}\mathbb F_2 z_p\ \oplus\!
   \bigoplus_{p\text{ odd}}\mathbb F_2 z_{2,p}\ \oplus\!
   \bigoplus_{\substack{p<q\\p,q\text{ odd}}}\mathbb F_2 z_{p,q}.
 \end{aligned}
\]
Every element of the right-hand side has finite support.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Chapter III, pp.~112--115; Theorem IV.3.14, p.~137;
Theorem VIII.4.2, p.~241]{MilneCFT};
\citet[Chapter III, Theorem 4.4 and Remarks 4.5--4.8, pp.~113--115;
Chapter VIII, \S5, p.~248]{MilneCFT}.}

\begin{proof}
\leavevmode\par
\proofanchor{lem:aq-cyclotomic-quadratic-kernel:proof}
The arithmetic interfaces used here are the Kummer identification
\(H^2(G_F,\mu_2)=\operatorname{Br}(F)[2]\) for the characteristic-zero
fields in question, the local invariant maps, and the global Brauer
injection and reciprocity sequence. See
\cite[Chapter III, pp.~112--115; Theorem IV.3.14, p.~137;
Theorem VIII.4.2, p.~241]{MilneCFT}. The finite-relative statement of
Theorem IV.3.14 passes to the absolute group through continuous finite
quotients; the Kummer sequence identifies its two-torsion part. No
hypothesis on the finite-relative theorem is discarded.

For clarity, the local sign formulas are recorded explicitly. If \(r\)
is odd and \(u,v\) are \(r\)-adic units, then
\[
 (r^\alpha u,r^\beta v)_r
 =(-1)^{\alpha\beta(r-1)/2}
       \left(\frac ur\right)^\beta
       \left(\frac vr\right)^\alpha.
\]
For odd two-adic units \(u,v\), the formula is
\[
 (2^\alpha u,2^\beta v)_2
   =(-1)^{b(u)b(v)+\alpha a(v)+\beta a(u)}.
\]
The odd-prime formula follows from bilinearity and the norm criterion.
A nonsquare unit defines the unramified quadratic extension, whose norm
contains all units and has even valuation. Hence two units pair trivially,
and \((u,r)_r=(u/r)\). Also \((r,r)_r=(r,-1)_r=(-1/r)\), since
\(-r\) is the norm of \(\sqrt r\). These values give the displayed
formula. At the real place the sign is negative exactly when both entries
are negative, because norms from \(\mathbb C\) are positive. The dyadic
formula is used at its printed scope. These are the Hilbert-symbol formulas
with the same conventions
as the cup-product quaternion class
\cite[Chapter III, Theorem 4.4 and Remarks 4.5--4.8, pp.~113--115;
Chapter VIII, \S5, p.~248]{MilneCFT}.
\paragraph{Cyclotomic characters and diagonal classes.}
Retain \(a,b,c_p,\delta_p\) from the direct cohomological calculation,
and put \(\delta_2=b^2\). Their arithmetic quadratic characters are
those of \(2,-1,p^*\), respectively. The first two identifications are
explicit in the fourth and eighth roots of unity. For the third, let
\(\zeta\) be a primitive \(p\)-th root and
\[
 \tau=\sum_{u\in\mathbb F_p^\times}
             \left(\frac up\right)\zeta^u.
\]
Changing variables gives \(\sigma_v\tau=(v/p)\tau\).
Also \(\overline\tau=(-1/p)\tau\), and finite-character
orthogonality gives \(\tau\overline\tau=p\): the term indexed by
ratio one contributes \(p-1\), and all other ratios together contribute
one. Hence \(\tau^2=p^*\), which proves the exact identification.

The arithmetic inflation of \(\delta_p\), for an odd prime \(p\),
is locally zero at every finite prime other than \(p\): its cyclic
character is unramified there, and an unramified character lifts to the
cyclic group of twice the order through the procyclic unramified quotient.
At the real place, complex conjugation is the unique involution in the
cyclic two-primary quotient. Its lifts in the doubled cyclic group have
order four, so the local degree-two class is nonzero. The global reciprocity
sequence then forces the local class at \(p\) to be nonzero. Thus its
ramification set is exactly \(\{p,\infty\}\). The same argument for
\(\delta_2=b^2\) gives \(\{2,\infty\}\).
In particular the arithmetic images of all the \(\delta_p\), including
\(p=2\), are linearly independent: the coefficient of each is detected
at its own finite prime.

\paragraph{The complete cyclotomic inflation kernel.}
Put
\[
 B_p=\frac{p-1}{2}\bmod2,\qquad
 A_p=\frac{p^2-1}{8}\bmod2,
\]
and define
\[
\begin{aligned}
 z_p&=bc_p+B_p\delta_p,\\
 z_{2,p}&=ac_p+A_p(\delta_2+\delta_p),\\
 z_{p,q}&=c_pc_q+L_p(q^*)\delta_p+L_q(p^*)\delta_q
                  \quad(p<q,\ p,q\text{ odd}).
\end{aligned}
\]
Each class inflates to zero arithmetically. Here are all its local
calculations, so the conclusion does not depend on an unspecified Hilbert
correction.

The cup \(bc_p\) corresponds to \((-1,p^*)\). Its only possible
nonzero finite local invariant is at \(p\), with sign exponent \(B_p\).
Its invariant at two is zero because \(p^*\equiv1\pmod4\), and its
real invariant is \(B_p\). This is exactly the image of
\(B_p\delta_p\).
The cup \(ac_p\) corresponds to \((2,p^*)\). Its signs at both
\(2\) and \(p\) have exponent \(A_p\), and all other invariants,
including the real one, vanish. This is the image of
\(A_p(\delta_2+\delta_p)\).
Finally \((p^*,q^*)\) has signs \(L_p(q^*)\) and \(L_q(p^*)\)
at \(p\) and \(q\), zero at two and all other finite primes, and
the sum of those two sign exponents at the real place. The latter equality
is quadratic reciprocity in the signed form proved in the odd-pair
calculation. This is exactly the indicated sum of diagonal classes.
Global Brauer injectivity proves all three assertions.

The class \(ba\) is also arithmetically zero: \(-1\) is the norm
of \(1+\sqrt2\), so the quaternion class \((-1,2)\) splits.
Since the cyclotomic degree-two basis consists of the diagonal classes,
\(ba\), and the three types of cups just treated, and since the images
of the diagonal classes are independent, it follows that
\[
 \begin{aligned}
 &\ker\bigl(H^2(U,\mathbb F_2)\longrightarrow H^2(H_{\mathbb Q},\mathbb F_2)\bigr)\\
 &\quad=\mathbb F_2\,ba\ \oplus\!
   \bigoplus_p\mathbb F_2 z_p\ \oplus\!
   \bigoplus_p\mathbb F_2 z_{2,p}\ \oplus\!
   \bigoplus_{p<q}\mathbb F_2 z_{p,q}.
 \end{aligned}
\]
All sums are finite. Independence follows from the different leading cup
coordinates in the cyclotomic basis.

\end{proof}

\subsection{The cubic direction and surjectivity}

\paragraph{Proof overview.}
\begin{enumerate}
\item The compact cyclic-cover module and its pairing provide the actual
representations; the norm-one torus calculation supplies the two invariant
characters at coefficient two.
\item The two normalizer propositions compute their complete extension
classes, including the classes for distinct odd-prime pairs.
\item The affine and arithmetic cohomology lemmas identify the cyclotomic
part of the target and bound the remaining affine direction by one.
\item The already proved arithmetic cubic witness supplies that direction.
Injective arithmetic transgression then gives surjectivity and the exact
sequence, without determining its left-hand term.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:aq-quadratic-restriction-surjective}]
\leavevmode\par
\proofanchor{thm:aq-quadratic-restriction-surjective:proof}
\paragraph{The cubic character and its boundary normalization.}
With \(x=1+S\) and \(y=1+T\), set
\[
 m_3(g)=[S^2T]f_g=\operatorname{pr}_2\beta_3(g)\quad(g\in M).
\]
Proposition~\ref{prop:aq-cubic-magnus-eight} gives
\(m_3(N)\subseteq8\mathbb Z_2\), so
\(\eta_3=m_3/8\bmod2\) belongs to \(X_2\).
The weight-three law is the existing cubic interface
\eqref{eq:aq-joint-cubic-interface}. Additivity also follows directly from
the marked composition law: on \(M\), the series \(f_n\) starts in
degree three, as recalled below, and \(\Phi_n\) is the identity in degree
one. Thus
\[
 m_3(nn')=m_3(n)+m_3(n'),\qquad
 m_3(gng^{-1})=\lambda_{g,2}^3m_3(n)\quad(n,n'\in M).
\]
Proposition~\ref{prop:aq-cubic-arithmetic-witness} gives its arithmetic
nonvanishing. We need the following more explicit comparison with invariant
characters of \(M\cap H\).

Lemma~\ref{lem:c6occ-boundary-parity} gives the required comparison
\(\rho_2(g)\equiv2m_3(g)\pmod4\) on all \(M\).

\paragraph{A direction outside cyclotomic inflation.}
Put \(M_H=M\cap H\). The affine quotient supplies
\(\sigma\in M_H\) with \(\rho_2(\sigma)=2\). The congruence
just proved makes \(m_3(\sigma)\) odd. Choose \(h\in H\) with
\(\lambda_2(h)=3\), and put \(t=\lambda(h)\). Profinite powering
on the procyclic closure of \(\sigma\) is defined for \(t\), and
the crossed law for \(\rho_2\) gives
\[
 k=(h\sigma h^{-1})\sigma^{-t}\in K,
 \qquad m_3(k)=(27-3)m_3(\sigma)=24m_3(\sigma).
\]
Thus \(\eta_3(k)=1\). Every \(H\)-invariant quadratic character
\(\chi:M_H\to\mathbb F_2\) vanishes on \(k\), since it takes
the same value on the two factors and \(t\) is odd.

Write \(\alpha_3=\operatorname{tr}_H(\eta_3|_K)\). This class
does not lie in the image of \(H^2(U,\mathbb F_2)\). If
\(\alpha_3=\operatorname{Inf}_U^A\beta\), the class \(\beta\)
inflates to zero on \(H\). Exactness for \(M_H\trianglelefteq H\)
then supplies an invariant \(\chi\) with transgression \(\beta\).
Naturality, followed by injectivity of transgression for
\(K\trianglelefteq H\), gives \(\chi|_K=\eta_3|_K\), contrary
to their values on \(k\). Lemma~\ref{lem:aq-affine-quadratic-cohomology}
therefore shows that \(\alpha_3\) spans the one-dimensional quotient
of \(H^2(A,\mathbb F_2)\) by cyclotomic inflation.

\paragraph{Lifting an arbitrary arithmetic character.}
For \(y\in Y_2\), let \(\alpha=\operatorname{tr}_H(y)\).
Subtracting either zero or \(\alpha_3\) makes \(\alpha\) an
inflation from \(H^2(U,\mathbb F_2)\). Its cyclotomic antecedent
still has zero inflation to \(H\). By
Lemma~\ref{lem:aq-cyclotomic-quadratic-kernel}, that antecedent is a finite
sum of \(ba,z_p,z_{2,p},z_{p,q}\). The class \(ba\) vanishes
on \(A\) by Lemma~\ref{lem:aq-affine-quadratic-cohomology}.

Proposition~\ref{prop:aq-two-adic-normalizer-classes} supplies
\(\widetilde\psi_p|_N\) and \(\nu_p|_N\) with transgressions
the inflations of \(z_p\) and \(z_{2,p}\), respectively.
Proposition~\ref{prop:aq-odd-pair-normalizer-classes} supplies
\(\xi_{p,q}|_N\) with transgression the inflation of \(z_{p,q}\).
Together with \(\eta_3\), the corresponding finite sum belongs to
\(X_2\), and its arithmetic restriction has transgression \(\alpha\).
Arithmetic transgression is injective, so that restriction equals \(y\).
This proves surjectivity.

Finally, an invariant continuous character of \(N\) kills \([G,N]\).
It restricts trivially to \(K\) exactly when it kills
\(\langle[G,N],K\rangle\), and continuity then makes it kill the
closure of this subgroup. Conversely any continuous character of
\(B_{\mathrm{rel}}\) gives such an invariant character of \(N\).
This identifies the kernel and proves the displayed exact sequence.
\end{proof}
\space
\section{Cyclic symmetry and the joint rational Kummer image}
\label{sec:aq-general-kummer}

The cyclic-cover argument, the gentle-group parity assertion and the finite-annihilator method for the joint image are those of \cite[Lemma~6.2, Theorem~6.3 and Lemma~15.1]{C5AArithmeticQuotient2026}.
The classical inputs and their conventions are specified below.
Its parity argument and the one given here use the same method, printed once.

Write $F=\widehat F(x,y)$ and $U=\widehat{\mathbb Z}^{\times}$.
Put $G_0=\widehat{\mathrm{GT}}_0$ and retain
$G=\widehat{\mathrm{GT}}\subset G_0$.
Here $G_0$ consists of invertible standard pairs satisfying the
two- and three-cycle relations, without a pentagon assumption.
The standard action below is defined for every $g\in G_0$;
write $M_0=\ker(\lambda:G_0\to U)$:
\[
 \Phi_g(x)=x^{\lambda(g)},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda(g)}f_g,
 \qquad f_g\in\overline{[F,F]}.
\]
Write $\iota:G_{\mathbb Q}\to G$ for the tangential arithmetic map,
in the normalization of Nakamura and Schneps, and put
$H_{\mathbb Q}=\iota(G_{\mathbb Q})$.
Statements about arithmetic subgroups below use their images under
$\iota$, so no additional faithfulness assertion is needed.
For $n\geq1$ let
\[
 W_n=\ker\bigl(F\longrightarrow\mathbb Z/n\mathbb Z,
                \ x\longmapsto1,\ y\longmapsto0\bigr).
\]
The profinite Schreier theorem gives the free basis
\begin{equation}\label{eq:aq-kummer-schreier-basis}
 X=x^n,\qquad Y_j=x^jyx^{-j}\quad(0\leq j<n).
\end{equation}
Here and below abelianization is the quotient by the closed commutator
subgroup.  Thus $W_n^{\mathrm{ab}}$ is free of rank $n+1$ over
$\widehat{\mathbb Z}$.  The explicit Schreier basis is the classical
input \cite[Theorem 2.6.1, p.~10]{C5ARibesSchreier2012}; its profinite
passage is also explained in \cite[Sections 3.2--3.3]{C5ARibesSteinberg2010}.
Let $\ell_n:W_n\to\widehat{\mathbb Z}$ be the coefficient of $Y_0$ in
this abelianization, and put $\rho_n(g)=\ell_n(f_g)$ for $g\in G_0$.
For the opposite signed word convention in the historical parity
statement, write $\rho_n^I(g)=-\ell_n(f_g)$.
Negation preserves $2\widehat{\mathbb Z}$ and is invisible modulo two.
The positive NS arithmetic normalization of $\rho_n$ is retained
exactly below; no integral frame-coordinate identification is made.

These are continuous crossed homomorphisms on the whole gentle group:
\begin{equation}\label{eq:aq-kummer-general-cocycle}
 \rho_n(gh)=\rho_n(g)+\lambda(g)\rho_n(h)
                   \qquad(g,h\in G_0).
\end{equation}
Here is the complete abelian-action calculation.  The induced action
on $F/W_n$ is multiplication by the unit $\lambda(g)\bmod n$, so
$\Phi_g(W_n)=W_n$.  It sends $X=x^n$ to $X^{\lambda(g)}$.
For $0\le j<n$, choose $r_j\in\{0,\ldots,n-1\}$ with
\[
 r_j\equiv\lambda(g)j\pmod n,\qquad
 q_j=(\lambda(g)j-r_j)/n\in\widehat{\mathbb Z}.
\]
The quotient is well defined because the numerator is in
$n\widehat{\mathbb Z}$ and multiplication by $n$ is injective.
Set $s_j=x^{\lambda(g)j}f_gx^{-\lambda(g)j}\in W_n$; this
membership uses $f_g\in F'\subset W_n$ and normality of $W_n$.
Then the exact group formula is
\[
 \Phi_g(Y_j)
 =s_j^{-1}\bigl(x^{\lambda(g)j}y^{\lambda(g)}
                            x^{-\lambda(g)j}\bigr)s_j
 =s_j^{-1}X^{q_j}Y_{r_j}^{\lambda(g)}X^{-q_j}s_j.
\]
Every displayed conjugating factor belongs to $W_n$.  Thus
\begin{equation}\label{eq:aq-kummer-gentle-abelian-action}
 [X]\longmapsto\lambda(g)[X],\qquad
 [Y_j]\longmapsto\lambda(g)[Y_{\lambda(g)j\bmod n}].
\end{equation}
This determines the action on the complete free profinite
abelianization by continuity.  Since the index permutation has
zero as the unique preimage of zero, for every $w\in W_n$
\[
                  \ell_n(\Phi_g(w))=\lambda(g)\ell_n(w).
\]
Applying $\ell_n$ to $f_{gh}=f_g\Phi_g(f_h)$ proves
\eqref{eq:aq-kummer-general-cocycle}.
Negating gives the same crossed law for $\rho_n^I$.
These coordinates are continuous because the standard pair
coordinate, Schreier abelianization, and coefficient projection are
continuous.  Setting $h=g^{-1}$ and then applying the crossed law
twice also gives, in either signed convention,
\[
 \rho_n(g^{-1})=-\lambda(g)^{-1}\rho_n(g),\qquad
 \rho_n(ghg^{-1})
   =\lambda(g)\rho_n(h)+(1-\lambda(h))\rho_n(g).
\]
This derivation uses the standard gentle action and its product;
it requires no pentagon.

\begin{lemma}[Symmetry in a cyclic cover]
\leavevmode\label{lem:aq-cyclic-cover-symmetry}
Let $\phi$ be a continuous automorphism of $F$ such that
\[
 \phi(x)=x,\qquad \phi(y)=f^{-1}yf,\qquad
 f\in\overline{[F,F]},
\]
and suppose that $\phi(xy)$ is conjugate to $xy$.
For every positive integer $n$, write
\[
 [f]=a[X]+\sum_{j=0}^{n-1}c_j[Y_j]
       \quad\hbox{in }W_n^{\mathrm{ab}}
\]
using \eqref{eq:aq-kummer-schreier-basis}.  Then
\begin{equation}\label{eq:aq-kummer-cyclic-symmetry}
 a=0,\qquad \sum_{j=0}^{n-1}c_j=0,\qquad
 c_j=c_{-j\bmod n}\quad(0\leq j<n).
\end{equation}
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Lemma 1.5, (1.5.1)--(1.5.2), author
p.~6]{NS2000};
\citet[Section 2.2, p.~100]{C5AFurusho2003};
\citet[author p.~7, immediately after (2.1)]{NS2000};
\citet[Theorem I.4.16, pp.~49--50]{MilneCFT}.}

\noindent\textit{Proof idea.}
The boundary word of the cover is a power of $yx$.
Its preservation up to conjugacy gives an equality in the class-two
quotient.  The coefficients involving $X$ force the conjugating
element to have the same coefficient at every basis vector.
The remaining commutator coefficients then give reversal symmetry.

\begin{proof}
\proofanchor{lem:aq-cyclic-cover-symmetry:proof}
The map $W_n^{\mathrm{ab}}\to F^{\mathrm{ab}}$ sends $X$ to $nx$
and every $Y_j$ to $y$.  Since $f\in\overline{[F,F]}$,
\[
 na=0,\qquad \sum_jc_j=0.
\]
Multiplication by a nonzero integer is injective on
$\widehat{\mathbb Z}=\prod_p\mathbb Z_p$, so $a=0$.

Set $f_i=x^ifx^{-i}$.  Conjugation by $x$ cyclically permutes the
$Y_j$ in $W_n^{\mathrm{ab}}$; the wrap from $Y_{n-1}$ to $Y_0$ adds
only an inner conjugation by $X$.  Consequently
\[
 [f_i]=\sum_{j=0}^{n-1}c_{j-i\bmod n}[Y_j],\qquad
 \phi(Y_i)=f_i^{-1}Y_if_i.
\]
The boundary element is
\[
 P=Y_0Y_1\cdots Y_{n-1}X=(yx)^n.
\]
Since $yx$ is conjugate to $xy$, the hypothesis gives
$\phi(P)=tPt^{-1}$ for some $t\in F$.
Multiplying $t$ on the right by a suitable integral power of $yx$
does not change this equality and makes $t\in W_n$: the image of
$yx$ generates $F/W_n$.

Use the positive convention $[u,v]=uvu^{-1}v^{-1}$.
Work modulo $\overline{[[W_n,W_n],W_n]}$.
The commutator subgroup of this quotient is central, and
$f_i^{-1}Y_if_i=Y_i[Y_i,f_i]$ there.
Writing additive degree-one classes with a bar, comparison of
$\phi(P)P^{-1}$ with $[t,P]$ therefore gives
\begin{equation}\label{eq:aq-kummer-boundary-degree-two}
 \sum_i[\overline{Y_i},\overline{f_i}]
   =[\overline t,\overline X+\sum_i\overline{Y_i}].
\end{equation}
The brackets in this formula are the induced bilinear alternating
commutator pairing, and their coefficients lie in
$\widehat{\mathbb Z}$.

For completeness, the coefficient comparisons in this quotient are
valid integrally.  If two selected free basis vectors are sent to
$I+E_{12}$ and $I+E_{23}$ in
$\mathrm{UT}_3(\mathbb Z/m\mathbb Z)$ and all other basis vectors
are sent to the identity, their positive commutator maps to
$I+E_{13}$, and every other basic commutator maps to the identity.
The free profinite property makes this a continuous homomorphism.
Doing this for every $m\geq1$ detects each coefficient in
$\widehat{\mathbb Z}$.  Collection of finite words, followed by
continuity, supplies the bilinear expansions used in
\eqref{eq:aq-kummer-boundary-degree-two}.

Write $\overline t=t_X\overline X+\sum_i t_i\overline{Y_i}$.
There is no $[\overline X,\overline{Y_i}]$ term on the left of
\eqref{eq:aq-kummer-boundary-degree-two}; on the right its coefficient
is $t_X-t_i$.  Thus every $t_i=t_X$, and the right side is zero.
For $i<j$, the coefficient of
$[\overline{Y_i},\overline{Y_j}]$ on the left is
$c_{j-i}-c_{i-j}$.  It vanishes.  Taking $i=0$ proves the final
assertion of \eqref{eq:aq-kummer-cyclic-symmetry}.
For $n=1$ the first two equations already give $a=c_0=0$.
\end{proof}

\noindent\textbf{The positive peripheral condition.}
We check explicitly that the lemma applies to $g=(1,f_g)\in G$;
this uses only the full group's classical hexagon identities.
Put $z=(xy)^{-1}$ and
\[
 A=f_g(x,y),\qquad B=f_g(z,x),\qquad C=f_g(y,z).
\]
The two forms of the hexagon, for multiplier $1$ and after right
multiplication by $(-1,1)$, are
\[
 ABC=1,\qquad Ax^{-1}Bz^{-1}Cy^{-1}=1.
\]
They are precisely the specialization $\omega=xyz=1$, $\mu=0$
of Nakamura--Schneps \cite[Lemma 1.5, (1.5.1)--(1.5.2), author
p.~6]{NS2000}.  Substitution of $C=B^{-1}A^{-1}$ yields
\[
 x^{-1}Bz^{-1}B^{-1}=A^{-1}yA,
 \qquad
 \Phi_g(xy)=xA^{-1}yA=B(xy)B^{-1}.
\]
Thus the required conjugacy, with its positive sign, is explicit.

\noindent\textbf{The peripheral condition on the whole gentle group.}
For $g\in M_0$, Lemma~\ref{lem:c6and-peripheral} supplies the
same hypothesis directly on $G_0$: it states that $\Phi_g(z)$
is conjugate to $z^{\lambda(g)}$, where $z=(xy)^{-1}$.
Since $\lambda(g)=1$, taking inverses shows that $\Phi_g(xy)$
is conjugate to $xy$.  Thus the universal cyclic-cover lemma
applies to every $g\in M_0$.
The preceding Nakamura--Schneps hexagon calculation remains
the explicit verification on the subgroup $G$.
The gentle peripheral lemma has its own two- and three-cycle
proof and does not assume a pentagon or a harmonic frame-coordinate
identification.

\noindent\textbf{Arithmetic normalization for every positive integer.}
Fix compatible positive real roots $d^{1/m}$ and
$\zeta_m=\exp(2\pi i/m)$.  Define $\kappa_d$ by
\[
 \sigma(d^{1/m})=\zeta_m^{\kappa_d(\sigma)}d^{1/m}.
\]
The classical arithmetic input used here is the all-$d$ formula
reported by Furusho \cite[Section 2.2, p.~100]{C5AFurusho2003}:
in Ihara's word convention the coefficient $\Psi_d^{(0)}$ satisfies
$\kappa_d=-\Psi_d^{(0)}$.  We spell out the change of convention;
the formula for $d=2$ alone would not justify an assertion for all $d$.

The inverse-conjugate Schreier basis in that formula is
$Z_j=x^{-j}yx^j$, together with $X=x^d$.
It satisfies $Z_0=Y_0$ and
\[
 Z_j=X^{-1}Y_{d-j}X\quad(1\leq j<d).
\]
Changing from the $Z_j$ to the $Y_j$ therefore leaves the coefficient
at index zero unchanged.  Let $J$ be the automorphism of $F$ defined
by $J(x)=x^{-1}$ and $J(y)=y^{-1}$.  In contrast to this mere basis
change, it gives
\[
 J(X)=X^{-1},\quad J(Y_0)=Y_0^{-1},\quad
 J(Y_j)=X^{-1}Y_{d-j}^{-1}X\quad(1\leq j<d),
\]
and hence $\ell_dJ=-\ell_d$.
Nakamura--Schneps explicitly identify their word for the same
$\sigma$ as $f^{\mathrm{NS}}_\sigma(x,y)
=f^{\mathrm{Ih}}_\sigma(x^{-1},y^{-1})$
\cite[author p.~7, immediately after (2.1)]{NS2000}.
Consequently our normalized coordinate satisfies
\begin{equation}\label{eq:aq-kummer-positive-root-normalization}
 \rho_d(\iota(\sigma))=\ell_d(f^{\mathrm{NS}}_\sigma)
    =-\Psi_d^{(0)}(\sigma)=\kappa_d(\sigma)
    \qquad(\sigma\in G_{\mathbb Q},\ d\geq1).
\end{equation}
This calculation keeps both the word inversion and the basis
reversal visible; only the former supplies the minus sign.

Let $\epsilon_d:U\to\mathbb F_2$ be the additive quadratic character
of $\mathbb Q(\sqrt d)$ under the cyclotomic identification
$\operatorname{Gal}(\mathbb Q^{\mathrm{ab}}/\mathbb Q)\simeq U$.
This identification is the Kronecker--Weber theorem
\cite[Theorem I.4.16, pp.~49--50]{MilneCFT}.
For a square $d$ the character is zero.  In particular $\epsilon_2$
is the character denoted $\epsilon_8$ in the affine quotient for
the roots of $2$.

\begin{theorem}[Integral Kummer parity on the gentle group]
\leavevmode\label{thm:aq-all-kummer-parity}
\label{thm:all-kummer-parity}
For every positive integer $d$, put
$M_0=\ker(\lambda:G_0\to U)$.  Both signed integral conventions satisfy
\begin{equation}\label{eq:aq-kummer-all-parity}
 \begin{gathered}
 \rho_d(M_0)\subset2\widehat{\mathbb Z},\qquad
 \rho_d^I(M_0)\subset2\widehat{\mathbb Z},\\
 \rho_d\bmod2=\rho_d^I\bmod2=\epsilon_d\circ\lambda
                 \qquad\hbox{on }G_0.
 \end{gathered}
\end{equation}
In particular the canonical assertions hold on the original subgroup
$G=\widehat{\mathrm{GT}}$.
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-cyclic-cover-symmetry}, with their source credits.}

\noindent\textit{Proof idea.}
Apply cyclic symmetry to the cover of degree $2d$.
Every nonfixed index comes in a pair, so the sum of the two fixed
coefficients is even.  These are exactly the two coefficients that
merge into $\rho_d$ in the cover of degree $d$.
Arithmetic elements then identify the resulting character of $U$.

\begin{proof}
\proofanchor{thm:aq-all-kummer-parity:proof}
\proofanchor{thm:all-kummer-parity:proof}
For $g\in M_0$, the gentle peripheral condition just verified permits
application of Lemma~\ref{lem:aq-cyclic-cover-symmetry} to $\Phi_g$
and $W_{2d}$.  Its coefficients satisfy
\[
 a=0,\qquad
 0=\sum_{j=0}^{2d-1}c_j
   =c_0+c_d+2\sum_{j=1}^{d-1}c_j.
\]
The last equality pairs $j$ with $2d-j$, leaving exactly the two
fixed indices $0,d$.

The cover transition follows from the actual positive Schreier bases.
More generally, if $n=rd$, the inclusion $W_n\hookrightarrow W_d$
sends
\[
 X_n=x^{rd}\longmapsto X_d^r,\qquad
 Y_{qd+s}^{(n)}=X_d^qY_s^{(d)}X_d^{-q}
                 \quad(0\le q<r,\ 0\le s<d).
\]
Consequently $[X_n]$ maps to $r[X_d]$, while
$[Y_{qd+s}^{(n)}]$ maps to $[Y_s^{(d)}]$.
For $[w]=a[X_n]+\sum_jc_j[Y_j^{(n)}]$, this gives
\[
                        \ell_d(w)=\sum_{q=0}^{r-1}c_{qd}.
\]
In particular, under $W_{2d}\hookrightarrow W_d$, precisely
$Y_0$ and $Y_d$ contribute to the new $Y_0$ coefficient,
each with coefficient one; $X_{2d}$ contributes zero.
Therefore the exact integral signed identities are
\[
 \rho_d(g)=c_0+c_d=-2\sum_{j=1}^{d-1}c_j,\qquad
 \rho_d^I(g)=2\sum_{j=1}^{d-1}c_j.
\]
This proves evenness in $\widehat{\mathbb Z}$ without division by two,
for every positive $d$.  For $d=1$ the sums are empty and both
coordinates are zero.

Every unit is odd modulo $2$, so
\eqref{eq:aq-kummer-general-cocycle} makes $\rho_d\bmod2$ a continuous
ordinary homomorphism on $G_0$.  The preceding paragraph shows that
it vanishes on $M_0$ and hence factors through $\lambda$.
To identify that factor on every multiplier value, choose, for any
$g\in G_0$, one actual $h\in H_{\mathbb Q}$ with
$\lambda(h)=\lambda(g)$.  Cyclotomic surjectivity supplies this choice.
Then $k_g=gh^{-1}\in M_0$ and $g=k_gh$, so the crossed law gives
\[
 \rho_d(g)=\rho_d(k_g)+\rho_d(h)
                       \equiv\rho_d(h)\pmod2.
\]
Equation~\eqref{eq:aq-kummer-positive-root-normalization}, with
$m=2$ for the root degree, identifies the last parity with the
action on $\sqrt d$, namely $\epsilon_d(\lambda(h))$.
Since $\lambda(h)=\lambda(g)$ and negation is invisible modulo two,
this gives both parity formulas in \eqref{eq:aq-kummer-all-parity}.
No density assumption about the arithmetic image is used.
\end{proof}

For the joint rational-image discussion that follows, we retain the
subgroup $G=\widehat{\mathrm{GT}}$ and take all displayed kernels
inside that subgroup.  The gentle parity strengthening does not change
the domain of those subsequent quotient statements.

Let $\mathcal P$ be the set of rational primes, and set
\begin{align*}
 L_{\mathrm{rad}}
   &=\mathbb Q\bigl(\mu_\infty,q^{1/n}:q\in\mathcal P,\ n\geq1\bigr),\\
 D_{\mathrm{rad}}
   &=\ker\lambda\cap\bigcap_{q\in\mathcal P}\ker\rho_q,\\
 A_{\mathrm{rad}}
   &=\bigl\{(u,(t_q)_q)\in U\times
               \prod_{q\in\mathcal P}\widehat{\mathbb Z}:
                t_q\bmod2=\epsilon_q(u)\text{ for every }q\bigr\}.
\end{align*}
Use the subspace topology from this product and the affine law
$(u,t)(v,s)=(uv,t+us)$ on $A_{\mathrm{rad}}$.
The parity characters and the oddness of $u$ show that this is a
closed profinite subgroup.  The letter $D_{\mathrm{rad}}$ denotes
the kernel of all these coordinates; it is not a replacement for
a kernel defined using only a selected dihedral family.

\begin{lemma}[Joint rational Kummer image]
\leavevmode\label{lem:aq-joint-rational-kummer}
\label{lem:simultaneous-kummer-image}
The joint image of $G_{\mathbb Q^{\mathrm{ab}}}$ on the compatible
positive roots of all rational primes is
$\prod_{q\in\mathcal P}2\widehat{\mathbb Z}$.
The continuous homomorphism
\[
 (\lambda,(\rho_q)_q):G\longrightarrow A_{\mathrm{rad}}
\]
is surjective already on $H_{\mathbb Q}$.  Its kernel is
$D_{\mathrm{rad}}$, and it induces topological isomorphisms
\begin{equation}\label{eq:aq-joint-kummer-quotient}
 G/D_{\mathrm{rad}}\simeq A_{\mathrm{rad}}
   \simeq\operatorname{Gal}(L_{\mathrm{rad}}/\mathbb Q).
\end{equation}
In particular $G=D_{\mathrm{rad}}H_{\mathbb Q}$.
For \(K_2=\mathbb Q(\mu_\infty,2^{1/n}:n\ge1)\) and distinct
odd rational primes \(q_1,\ldots,q_m\), the restricted map
\[
 G_{K_2}\longrightarrow\widehat{\mathbb Z}^{\,m},\qquad
 \sigma\longmapsto
       (\kappa_{q_1}(\sigma),\ldots,\kappa_{q_m}(\sigma))
\]
has image exactly \(2\widehat{\mathbb Z}^{\,m}\), where
\(\kappa_q\) denotes the same positive-root Kummer coordinate.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem 3.1 and Example 3.4, pp.~47--48]{C5APalenstijn2014}.
The component results used here are Theorem~\ref{thm:aq-all-kummer-parity}, with their source credits.}

The arithmetic quadratic entanglement in this statement is classical;
Palenstijn gives its explicit description for rational radicals
\cite[Theorem 3.1 and Example 3.4, pp.~47--48]{C5APalenstijn2014}.
We give the finite-character argument in positive-root coordinates
and then pass to the full group by the parity theorem.

\noindent\textit{Proof idea.}
Test the image on finitely many prime coordinates by all finite
characters.  A character is trivial precisely when the associated
positive rational radical belongs to $\mathbb Q^{\mathrm{ab}}$.
A real subfield of an abelian extension is Galois; such a radical
can therefore have at most its two real conjugates.  This computes
the annihilator exactly.  Compactness then handles all primes at once.

\begin{proof}
\proofanchor{lem:aq-joint-rational-kummer:proof}
Fix distinct rational primes $q_1,\ldots,q_m$ and let $C_m$ be the
image of $G_{\mathbb Q^{\mathrm{ab}}}$ in
$\widehat{\mathbb Z}^{m}$ under their Kummer coordinates.
This is a compact, hence closed, subgroup.
Every continuous character from $\widehat{\mathbb Z}^{m}$ to the
discrete group $\mathbb Q/\mathbb Z$ has finite image and can be written
\[
 (t_1,\ldots,t_m)\longmapsto
       \frac{a_1t_1+\cdots+a_mt_m}{n}\pmod{\mathbb Z}
\]
for integers $a_i$ and $n\geq1$.
Put $\alpha=\prod_iq_i^{a_i/n}>0$, using the specified positive roots.
By the Kummer formula, this character vanishes on $C_m$ exactly when
$\alpha$ is fixed by $G_{\mathbb Q^{\mathrm{ab}}}$, or equivalently
$\alpha\in\mathbb Q^{\mathrm{ab}}$.

Suppose first that this holds.  A finite abelian Galois extension
contains $\alpha$, so its subfield $\mathbb Q(\alpha)$ is Galois over
$\mathbb Q$.  It is contained in $\mathbb R$.  All the conjugates of
$\alpha$ are therefore real roots of
$X^n-\alpha^n\in\mathbb Q[X]$ and lie in $\{\alpha,-\alpha\}$.
It follows that $\alpha^2\in\mathbb Q$.
Taking the rational prime valuations gives
\[
 n\mid2a_i\quad\hbox{for every }i.
\]
Conversely, these divisibilities make $\alpha^2$ rational; then
$\mathbb Q(\alpha)$ has degree at most two and is abelian, so
$\alpha\in\mathbb Q^{\mathrm{ab}}$.
This also treats negative $a_i$, odd $n$, and $n=1$.
Thus the annihilator of $C_m$ is exactly the annihilator of
$2\widehat{\mathbb Z}^{m}$.

Finite characters separate closed subgroups of a profinite abelian
group.  Indeed, a point outside a closed subgroup is separated in
some finite quotient, and a character of the resulting finite
abelian quotient detects its nonzero image.
Applying this observation in both directions proves
$C_m=2\widehat{\mathbb Z}^{m}$.
For the restricted assertion, apply this finite-coordinate result
to the distinct list \(2,q_1,\ldots,q_m\). Any prescribed tuple
\((0,t_1,\ldots,t_m)\), with \(t_i\in2\widehat{\mathbb Z}\),
has a preimage \(\sigma\in G_{\mathbb Q^{\mathrm{ab}}}\).
The first coordinate is zero in the entire
\(\widehat{\mathbb Z}\), so \(\sigma\) fixes every \(2^{1/n}\),
as well as all roots of unity. Hence \(\sigma\in G_{K_2}\).
Conversely \(G_{K_2}\subseteq G_{\mathbb Q^{\mathrm{ab}}}\)
by Kronecker--Weber, so its image is contained in the same product.
This proves the exact restricted image, with no remaining
finite-level compatibility condition.

The joint image on all primes is compact and has these full finite
coordinate projections.  It equals
$\prod_{q\in\mathcal P}2\widehat{\mathbb Z}$: any prescribed tuple
has a preimage on every finite set of coordinates, and the resulting
closed subsets of the compact Galois group have the finite
intersection property.

By Kronecker--Weber,
$\ker(\lambda|_{H_{\mathbb Q}})=\iota(G_{\mathbb Q^{\mathrm{ab}}})$.
Fix $u\in U$ and choose $h_0\in H_{\mathbb Q}$ with $\lambda(h_0)=u$.
Its Kummer tuple $t^0$ satisfies the parity conditions by
Theorem~\ref{thm:aq-all-kummer-parity}.
For any other tuple $t$ in the same parity fiber,
$u^{-1}(t-t^0)$ belongs to $\prod_q2\widehat{\mathbb Z}$.
Choose $k\in G_{\mathbb Q^{\mathrm{ab}}}$ with that tuple.
The cocycle law sends $h_0k$ to $(u,t)$.
This proves surjectivity on $H_{\mathbb Q}$ and hence on $G$.

The kernel on $G$ is $D_{\mathrm{rad}}$ by definition.
For each $g\in G$, choose $h\in H_{\mathbb Q}$ with the same image;
then $gh^{-1}\in D_{\mathrm{rad}}$, proving
$G=D_{\mathrm{rad}}H_{\mathbb Q}$.
After pullback to $G_{\mathbb Q}$, the kernel consists exactly of
the elements fixing every root of unity and every chosen rational
prime radical; it is $G_{L_{\mathrm{rad}}}$.
The kernel within $H_{\mathbb Q}$ is therefore
$\iota(G_{L_{\mathrm{rad}}})$.
The field $L_{\mathrm{rad}}$ is Galois: it contains every conjugate
of each of its displayed generators.
The continuous quotient maps between compact groups and Hausdorff
groups give the topological isomorphisms in
\eqref{eq:aq-joint-kummer-quotient}.
\end{proof}
\space
\section{Invariant quadratic characters and their integral Kummer lattices}
\label{sec-aq-quadratic-dimension}
\label{sec:quadratic-dimension}

Let \(G=\widehat{\mathrm{GT}}\), with its standard profinite pair
topology, and let \(H=\iota(G_{\mathbb Q})\) be its actual marked
arithmetic subgroup.  Retain
\[
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad
 K=N\cap H,
 \qquad K_2=\mathbb Q(\mu_\infty,2^{1/n}:n\ge1).
\]
Theorem~\ref{thm:aq-arithmetic-affine-quotient} identifies \(K\)
with the arithmetic subgroup fixing \(K_2\).  All arithmetic actions
below are taken in this actual image.  Put
\[
 X_2=H^1_{\rm cts}(N,\mathbb F_2)^G,
 \qquad Y_2=H^1_{\rm cts}(K,\mathbb F_2)^H,
 \qquad r_2:X_2\longrightarrow Y_2
\]
for arithmetic restriction.  The coefficient module is trivial, so
continuous degree-one cohomology is the space of continuous characters.

For every positive integer \(d\), the marked Kummer coordinate is
\(\rho_d(g)=\ell_d(f_g)\).  Here \(F=\widehat F(x,y)\),
\(W_d=\ker(F\to\mathbb Z/d)\), with \(x\mapsto1,y\mapsto0\),
and \(\ell_d\) is the coefficient of \(y\) in the abelianization
of the Schreier basis
\[
 x^d,\quad y,\quad xyx^{-1},\quad\ldots,\quad
                  x^{d-1}yx^{-(d-1)}.
\]
We use the following already established interfaces, with their full
integral normalizations:
\begin{equation}
 \rho_d(gh)=\rho_d(g)+\lambda(g)\rho_d(h),\qquad
 \rho_d(M)\subset2\widehat{\mathbb Z},
 \label{eq:quadratic-dimension-kummer-input}
\end{equation}
by \eqref{eq:aq-kummer-general-cocycle} and
Theorem~\ref{thm:aq-all-kummer-parity}.  Under the positive-root
normalization \eqref{eq:aq-kummer-positive-root-normalization},
\begin{equation}
 \rho_d(\iota(\sigma))=\kappa_d(\sigma),\qquad
 \sigma(d^{1/n})=\zeta_n^{\kappa_d(\sigma)}d^{1/n}.
 \label{eq:quadratic-dimension-arithmetic-input}
\end{equation}
The roots \(d^{1/n}\) are the compatible positive roots and
\(\zeta_n=\exp(2\pi i/n)\).  Finally
Lemma~\ref{lem:aq-joint-rational-kummer} gives, for distinct odd
rational primes \(q_1,\ldots,q_m\), the exact image
\begin{equation}
 (\kappa_{q_1},\ldots,\kappa_{q_m})(G_{K_2})
                         =2\widehat{\mathbb Z}^{\,m}.
 \label{eq:quadratic-dimension-joint-input}
\end{equation}

\begin{theorem}[The complete quadratic-dimension theorem]
\label{thm-aq-quadratic-dimension}
\label{thm:quadratic-dimension}
For every positive integer \(d\), the formula
\[
 \psi_d^N=\frac{\rho_d|_N}{2}\bmod2
\]
defines a continuous \(G\)-invariant character on \(N\).  For odd
rational primes \(q\), these characters are linearly independent,
and their arithmetic restrictions are precisely the characters of
\(K_2(q^{1/4})/K_2\).  Moreover
\[
 \dim_{\mathbb F_2}X_2=\aleph_0,
 \qquad\dim_{\mathbb F_2}\operatorname{im}r_2=\aleph_0.
\]
More precisely, for any distinct odd primes \(q_1,\ldots,q_m\),
let \(R:N\to\mathbb Z_2^m\) consist of the coefficient-two
components of \(\rho_{q_1},\ldots,\rho_{q_m}\).  Then
\[
 R(K)=R(N)=2\mathbb Z_2^m.
\]
The pullback of
\(\operatorname{Hom}_{\rm cts}(2\mathbb Z_2^m,\mathbb F_2)\)
is an \(m\)-dimensional subspace of \(X_2\), and arithmetic
restriction is injective on that whole subspace.
\end{theorem}
\sourcecredit{The dimension theorem, quartic-root character
interpretation, and closed-lattice lifting argument occur in
\cite[Theorem~6.4 and \S6]{C5AArithmeticQuotient2026}. The full Kummer parity and exact joint
arithmetic image are Theorem~\ref{thm:aq-all-kummer-parity} and
Lemma~\ref{lem:aq-joint-rational-kummer}, with their stated source
credits. The argument below proves the character and topological
claims and also gives the integral lifting method.}

\begin{proof}
\proofanchor{thm-aq-quadratic-dimension:proof}
\textbf{1. Division by two and invariance on the normalized subgroup.}
The affine cocycle makes \((\lambda,\rho_2)\) a continuous
homomorphism into the affine semidirect product.  Consequently its
kernel \(N\) is closed and normal in \(G\); in particular
\(N\subset M\).  Multiplication by two is injective on
\(\widehat{\mathbb Z}=\prod_r\mathbb Z_r\), since it is
injective in every \(\mathbb Z_r\).  Its image is
\(2\widehat{\mathbb Z}\).  The map
\[
 \widehat{\mathbb Z}\longrightarrow2\widehat{\mathbb Z},
                       \qquad t\longmapsto2t
\]
is therefore a continuous bijection between compact Hausdorff groups,
hence a homeomorphism.  Division by two on its image is continuous
and unambiguous.  Reduction modulo two means the projection to
\(\mathbb Z_2/2\mathbb Z_2=\mathbb F_2\).

Since \(\lambda|_N=1\), the first identity in
\eqref{eq:quadratic-dimension-kummer-input} makes
\(\rho_d|_N\) additive.  Its values lie in
\(2\widehat{\mathbb Z}\) by the second identity.  Division by
two followed by reduction thus gives a continuous character
\(\psi_d^N:N\to\mathbb F_2\), for every positive integer
\(d\).  The character is allowed to be zero, as it is when \(d=1\).

For \(g\in G\), applying the crossed law to \(gg^{-1}\) gives
\(\rho_d(g^{-1})=-\lambda(g)^{-1}\rho_d(g)\).
For \(n\in N\), applying it twice more gives
\[
 \begin{aligned}
 \rho_d(gng^{-1})
  &=\rho_d(g)+\lambda(g)\rho_d(n)
       +\lambda(g)\lambda(n)\rho_d(g^{-1})\\
  &=\lambda(g)\rho_d(n).
 \end{aligned}
\]
Both sides are divisible by two.  Every profinite unit has odd
coefficient-two component, so reduction after division yields
\[
 \psi_d^N(gng^{-1})
      =\bigl(\lambda(g)\bmod2\bigr)\psi_d^N(n)
      =\psi_d^N(n).
\]
This proves full \(G\)-invariance, not only arithmetic invariance.

\textbf{2. The exact image of every finite collection of coordinates.}
Let the distinct odd primes \(q_1,\ldots,q_m\) be fixed and put
\(L=2\mathbb Z_2^m\).  The parity just proved gives
\(R(N)\subset L\).  On the actual arithmetic subgroup, the
normalization \eqref{eq:quadratic-dimension-arithmetic-input}
and the exact joint image
\eqref{eq:quadratic-dimension-joint-input} give
\[
 R(K)=\operatorname{pr}_2
               \bigl(2\widehat{\mathbb Z}^{\,m}\bigr)
             =2\mathbb Z_2^m=L.
\]
Here the coefficient-two projection is onto: any \(m\)-tuple
in \(2\mathbb Z_2\) can be completed by zero components at the
other primes to an element of
\(2\widehat{\mathbb Z}^{\,m}\).  Because \(K\subset N\),
we obtain the exact inclusions and equalities
\begin{equation}
 L=R(K)\subset R(N)\subset L,
 \qquad R(K)=R(N)=L.
 \label{eq:quadratic-dimension-exact-lattice}
\end{equation}
This is the image of the one simultaneous coordinate map; it is
stronger than the separate surjectivity of its coordinates.

Every homomorphism from the additive group \(L\) to
\(\mathbb F_2\) kills \(2L\), since twice an element of
\(\mathbb F_2\) is zero.  Thus all such homomorphisms factor
through the finite quotient
\[
 L/2L=2\mathbb Z_2^m/4\mathbb Z_2^m\simeq\mathbb F_2^m.
\]
Conversely every linear functional on this quotient is continuous.
Consequently
\(\operatorname{Hom}_{\rm cts}(L,\mathbb F_2)\) has dimension
\(m\), with basis
\[
 \ell_i(t_1,\ldots,t_m)=t_i/2\bmod2\qquad(1\le i\le m).
\]
Surjectivity of \(R:N\to L\) makes pullback injective, and
\(\ell_i\circ R=\psi_{q_i}^N\).  The image is therefore the
\(m\)-dimensional subspace spanned by these characters.  Invariance
also follows directly for the entire image: conjugation on the
coordinate lattice is multiplication by the odd scalar
\(\lambda_2(g)\), which acts trivially on \(L/2L\).

If a pulled-back character is zero on \(K\), its corresponding
functional on \(L\) is zero on \(R(K)=L\).  It is therefore
zero on all of \(L\), and its pullback is zero.  This proves
injectivity of arithmetic restriction on the full displayed
\(m\)-dimensional space.  Since every finite set of distinct odd
primes may be chosen, it also proves linear independence of the
infinite family \((\psi_q^N)_q\) and of its arithmetic restrictions.

\textbf{3. Identification with the quartic-root extensions.}
Let \(q\) be an odd rational prime.  The quadratic field
\(\mathbb Q(\sqrt q)\) is abelian over \(\mathbb Q\), so
the cyclotomic identification used in
\eqref{eq:aq-struct-marked-arithmetic} gives
\(\sqrt q\in\mathbb Q(\mu_\infty)\subset K_2\).
Hence the positive fourth root \(q^{1/4}\) satisfies
\[
 T^2-\sqrt q=0
\]
over \(K_2\), and its extension has degree at most two.
For \(\sigma\in G_{K_2}\), the positive normalization gives
\[
 \frac{\sigma(q^{1/4})}{q^{1/4}}
   =\zeta_4^{\kappa_q(\sigma)}
   =(-1)^{\kappa_{q,2}(\sigma)/2\bmod2}
   =(-1)^{\psi_q^N(\iota(\sigma))}.
\]
The middle equality uses that the Kummer coordinate on \(G_{K_2}\)
is even, and its exponent at this level is its coefficient-two
component modulo four.  By \eqref{eq:quadratic-dimension-exact-lattice}
with \(m=1\), this sign character is nonzero.  The extension
therefore has degree exactly two, and its associated character is
precisely \(\psi_q^N|_K\) with the stated positive-root convention.
For several primes the same lattice surjectivity makes the map to
their sign characters onto \(\mathbb F_2^m\).  Thus the corresponding
quartic-root extensions have compositum of degree \(2^m\), in
agreement with the already proved independence.

\textbf{4. Countability supplies the sharp upper bounds.}
We give the topological argument rather than assume that a closed
subgroup of a finitely generated profinite group is finitely generated.
The abstract free group on two generators has finitely many
homomorphisms to each fixed finite group, because the two generator
images determine the homomorphism.  There are countably many finite
groups up to isomorphism: for each finite cardinality there are only
finitely many multiplication tables.  Hence there are countably many
finite quotients of the rank-two free group.  The kernels of their
maps form a countable identity-neighborhood basis for its profinite
completion \(F=\widehat F(x,y)\).  Every such kernel has finitely
many cosets, so \(F\) has a countable basis of open sets.

The ring \(\widehat{\mathbb Z}=\varprojlim_n\mathbb Z/n\)
also has a countable basis, and so does its subspace
\(U=\widehat{\mathbb Z}^{\times}\).  The topology on standard
GT pairs is the subspace topology from \(U\times F\).  A finite
product of second-countable spaces is second-countable, and its
subspaces are second-countable.  Thus \(N\) has a countable basis.
It is compact because it is a closed subgroup of the profinite group
\(G\).

Fix a countable basis \((V_j)_{j\ge1}\) for \(N\).  Every clopen
subset \(C\) of \(N\) is compact.  Since it is open, it is covered
by the basis sets contained in it; compactness reduces this to a
finite union of basis sets.  There are countably many finite subsets
of a countable set, so there are at most countably many clopen subsets
of \(N\).  A continuous map \(N\to\mathbb F_2\) is determined
by its clopen zero fiber.  In particular the set of continuous
characters is countable.  The invariant subspace \(X_2\) is a
subset of this countable set, whence
\[
 \dim_{\mathbb F_2}X_2\le\aleph_0.
\]
Step 2 supplies a linearly independent character for every odd prime;
there are countably infinitely many odd primes.  Therefore
\(\dim_{\mathbb F_2}X_2=\aleph_0\).  Arithmetic restriction is
linear, so its image has dimension at most that of \(X_2\), while
the independent restricted family from step 2 gives the opposite
inequality.  It follows that
\[
 \dim_{\mathbb F_2}\operatorname{im}r_2=\aleph_0.
\]
All claimed dimensions, invariant characters, arithmetic
identifications, simultaneous images, and restriction assertions have
now been proved.
\end{proof}

\subsection{Integral lifting from quartic independence}
\label{subsec:quadratic-dimension-integral-lifting}

There is a second way to deduce the entire lattice equality from its
quadratic arithmetic information.  It needs only the independence of
the quartic characters on \(K\), already proved above.  We give the
closed-subgroup argument explicitly, so the passage from a finite
quotient to the full \(2\)-adic image is justified.

\begin{proof}[Alternative deduction of the integral lattice equality]
Let \(q_1,\ldots,q_m\) be distinct odd primes and again write
\(L=2\mathbb Z_2^m\).  On \(K\), every \(\rho_{q_i}\) is the
ordinary positive-root Kummer coordinate and takes even values,
because \(K\) fixes \(\sqrt{q_i}\).  Reduction of half its
coefficient-two component is the character of
\(K_2(q_i^{1/4})/K_2\).  Consider the combined character map
\[
 \Psi:K\longrightarrow\mathbb F_2^m,\qquad
 \Psi(k)=(\psi_{q_1}^N(k),\ldots,\psi_{q_m}^N(k)).
\]
Its image is an \(\mathbb F_2\)-subspace.  If that subspace were
proper, a nonzero linear functional on \(\mathbb F_2^m\) would
annihilate it, giving a nonzero linear combination of the independent
restricted characters that vanishes on \(K\).  This is impossible.
Hence \(\Psi\) is onto.  Equivalently, writing \(C=R(K)\),
\begin{equation}
 C+2L=L,
 \qquad C\bmod4\mathbb Z_2^m
                  =2\mathbb Z_2^m/4\mathbb Z_2^m.
 \label{eq:quadratic-dimension-lattice-first-layer}
\end{equation}
This is simultaneous surjectivity of the vector-valued map modulo
four; individual surjectivity of its coordinates would not suffice.

The group \(K\) is compact and \(R\) is continuous, so \(C\)
is a compact, hence closed, additive subgroup of \(L\).  Every
closed additive subgroup of \(\mathbb Z_2^m\) is a
\(\mathbb Z_2\)-submodule.  Indeed, for \(a\in\mathbb Z_2\)
and \(c\in C\), choose integers \(a_n\to a\).  Each
\(a_n c\) belongs to the additive subgroup, and continuity and
closedness give \(ac=\lim_n a_n c\in C\).

We now prove directly that a closed subgroup \(C\subset L\)
satisfying \eqref{eq:quadratic-dimension-lattice-first-layer}
contains every \(v\in L\).  Start with \(v_0=v\).  Since
\(C+2L=L\), choose recursively \(c_n\in C\) such that
\(v_n-c_n\in2L\), and define
\[
 v_{n+1}=\frac{v_n-c_n}{2}\in L.
\]
The division here is legitimate in the torsion-free \(\mathbb Z_2\)
module \(L\).  Repeated substitution gives
\begin{equation}
 v=\sum_{j=0}^{n}2^j c_j+2^{n+1}v_{n+1},
 \qquad 2^{n+1}v_{n+1}\in2^{n+1}L.
 \label{eq:quadratic-dimension-lattice-approximation}
\end{equation}
The error tends to zero as \(n\to\infty\), because the subgroups
\(2^{n+1}L\) form a neighborhood basis of zero.  Every partial
sum belongs to \(C\), and closedness gives
\[
 v=\lim_{n\to\infty}\sum_{j=0}^{n}2^j c_j\in C.
\]
Thus \(C=L\), proving \(R(K)=2\mathbb Z_2^m\) from the
quartic independence and compactness alone at this step.

The full parity theorem gives \(R(N)\subset L\), while
\(K\subset N\) gives \(L=R(K)\subset R(N)\).  Hence
\(R(N)=R(K)=L\).  Conjugation on this lattice is multiplication
by the odd scalar \(\lambda_2(g)\).  It fixes \(L/2L\), so
all \(m\) dimensions of its continuous quadratic character space
pull back to invariant characters on \(N\).  If such a character
vanishes after restriction to \(K\), it vanishes on \(R(K)=L\),
and is zero.  This recovers the complete integral-image and
restriction-injectivity clauses by the lifting argument.
\end{proof}
\space
\chapter{Pro-two images and integral Lie coefficients}
\label{ch:pro-two-integral}
\providecommand{\cl}{\overline}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\grt}{\mathfrak{grt}}
\providecommand{\ad}{\operatorname{ad}}

\section{The exact pro-two image and its arithmetic realization}
\label{sec:aq-protwo-image}

We determine the actual based pro-$2$ image of the profinite
Grothendieck--Teichm\"uller group and identify its arithmetic subgroup.
The structural strategy follows the AI-produced pro-$2$ paper
\cite{C5AProTwoGT2026}; the integral lifting and comparison maps are
given explicitly below. The characteristic-two Lie theorem used in
the argument is the theorem of Willwacher
\cite[Theorem 1.3]{C5AWillwacher2026}.

\subsection{Based conventions and the theorem}
\label{subsec:aq-protwo-conventions}

Let $P$ be free pro-$2$ on the ordered generators $x,y$, and put
$z=(xy)^{-1}$. A normalized pair is
\begin{equation}\label{eq:aq-protwo-normalized-action}
 (u,f)\in\Z_2^\times\times\cl{[P,P]},\qquad
 A_{u,f}(x)=x^u,\quad A_{u,f}(y)=f^{-1}y^u f.
\end{equation}
Every such endomorphism is an automorphism: it induces the identity on
$P/\Phi(P)$, so the pro-$2$ Frattini criterion makes it surjective, and
the Hopfian property of a finitely generated profinite group makes it
injective. Its group law is
\begin{equation}\label{eq:aq-protwo-pair-law}
 (u,f)(v,g)=(uv,fA_{u,f}(g)).
\end{equation}

Let $J_2$ be the pro-$2$ Grothendieck--Teichm\"uller group in this based
convention. Its elements satisfy the two-cycle and three-cycle
relations
\begin{equation}\label{eq:aq-protwo-cycles}
 f(x,y)f(y,x)=1,
 \qquad f(z,x)z^m f(y,z)y^m f(x,y)x^m=1,
 \quad m=(u-1)/2,
\end{equation}
and the pentagon. We may use its equivalent four-strand form
\begin{equation}\label{eq:aq-protwo-pentagon}
 f(x_{12},x_{23}x_{24})f(x_{13}x_{23},x_{34})
 =f(x_{23},x_{34})f(x_{12}x_{13},x_{24}x_{34})f(x_{12},x_{23})
\end{equation}
\phantomsection\label{src:aq-protwo-pentagon-input}
\proofanchor{src:aq-protwo-pentagon-input:proof}
in the pro-$2$ pure braid group. The equivalent cyclic sphere form is the one printed in the pro-$2$ paper \cite{C5AProTwoGT2026}. Furusho
\cite[Remark 1.2, p.~98]{C5AFurusho2003} prints both forms and states
their equivalence in the presence of the two-cycle identity;
Propositions 1.3--1.4 show that either pentagon already implies
that identity. The conversion uses the standard pure-braid
projections and word identities, so it remains valid after
pro-$2$ completion. This comparison concerns presentations of
the pentagon; both groups still act by based automorphisms.

Let $G=\widehat{\mathrm{GT}}$ in the fixed canonical convention, and
let $\mathcal E_2=\Phi_2(G)\subseteq\operatorname{Aut}(P)$. Projection of its
defining relations gives a natural inclusion
\begin{equation}\label{eq:aq-protwo-actual-inclusion}
 \mathcal E_2\subseteq J_2.
\end{equation}
Let $H$ be the image of the canonical arithmetic homomorphism in $G$.
That homomorphism factors as
$G_{\Q}\to G\to \mathcal E_2\subseteq J_2$. Its multiplier is cyclotomic. In the
real tangential convention, complex conjugation is
\begin{equation}\label{eq:aq-protwo-complex-conjugation}
 c=(-1,1),
\end{equation}
where the second entry is the identity word. Indeed, conjugation fixes
the real connecting path and reverses the two oriented peripheral
loops. The inversion transport between the cited Ihara and
Nakamura--Schneps word conventions also fixes this identity word.
Write $\Q(2)$ for the maximal pro-$2$ extension of $\Q$
unramified outside $2$ and the real place.

The following argument applies to any compact normalized subgroup
satisfying the same relations and containing this arithmetic image;
in particular it applies directly to $\mathcal E_2$ as well as to $J_2$.

\begin{theorem}
\label{thm:aq-protwo-exact-native-image}
For every $h\in J_2$ with multiplier $t\equiv5\pmod8$, the map
\begin{equation}\label{eq:aq-protwo-free-product-map}
 C_2*_{\mathrm{pro}\text{-}2}\Z_2\longrightarrow J_2,
 \qquad c_0\longmapsto c,\quad h_0\longmapsto h,
\end{equation}
is an isomorphism. The multiplier induces
$J_2^{\mathrm{ab}}\simeq\Z_2^\times$, and its kernel
$M_2$ is free pro-$2$ on the sequence
$z_3,z_5,z_7,\ldots$ constructed in
Proposition~\ref{prop:aq-protwo-integral-generation}; this sequence
converges to the identity. The arithmetic image is all of
$J_2$, and its based action induces an isomorphism
\begin{equation}\label{eq:aq-protwo-arithmetic-map}
 \operatorname{Gal}(\Q(2)/\Q)\xrightarrow{\sim}J_2.
\end{equation}
Consequently $\mathcal E_2=J_2$ and $\Phi_2(H)=\mathcal E_2$. In the stipulated Schreier
convention, the map to the affine quotient is exactly
$A\mapsto(\lambda_2(A),\rho_{2,2}(A))$, with image $D_2$.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Section~2, equations~(8)--(9), Theorem~III, p.~111]{C5AMagnus1937}.
The component results used here are Proposition~\ref{prop:aq-protwo-integral-generation}, Proposition~\ref{prop:aq-protwo-free-product-isomorphism}, Proposition~\ref{prop:aq-protwo-multiplier-kernel-free}, Proposition~\ref{prop:aq-protwo-arithmetic-identification}, Proposition~\ref{prop:aq-protwo-exact-affine-image}, with their source credits.}

\begin{proof}\proofanchor{thm:aq-protwo-exact-native-image:proof}
Proposition~\ref{prop:aq-protwo-free-product-isomorphism} proves the
specified free-product isomorphism and identifies its abelianization.
Proposition~\ref{prop:aq-protwo-multiplier-kernel-free} proves the
assertion about the convergent free basis of $M_2$.
Proposition~\ref{prop:aq-protwo-arithmetic-identification} proves
the arithmetic identification and the equality of the actual images.
Proposition~\ref{prop:aq-protwo-exact-affine-image} gives the stated
affine coordinate and its image. The intervening lemmas establish
these propositions without using the theorem being proved.
\end{proof}

\subsection{Topology, Magnus faithfulness, and the based-to-outer map}
\label{subsec:aq-protwo-topology}

The kernel of the action of $\operatorname{Aut}(P)$ on
$P/\Phi(P)$ is pro-$2$. Here is a finite proof of the necessary
ingredient. For a finite $2$-group $Q$, choose an ordered basis of
$Q/\Phi(Q)$. All its ordered lifts generate $Q$, and their number is
$|\Phi(Q)|^d$. The automorphism kernel acts freely on these lifts,
because an automorphism fixing a generating tuple is trivial. Its
order therefore divides a power of $2$. Applying this to a cofinal
system of characteristic finite quotients proves the assertion.
All normalized pairs in \eqref{eq:aq-protwo-normalized-action} act trivially on the Frattini quotient,
so $J_2$ and $\mathcal E_2$ are pro-$2$.

The noncommutative expansion method has its classical precedent in
Magnus \cite[Section~2, equations~(8)--(9), Theorem~III, p.~111]{C5AMagnus1937}.
The finite-quotient faithfulness and the coefficient comparisons needed here
are supplied explicitly.

Use the Magnus maps
\[
 x\longmapsto1+S,\qquad y\longmapsto1+T
\]
into the units of $\Z_2\langle\!\langle S,T\rangle\!\rangle$,
and also their reductions modulo $2$. The latter map is faithful.
Indeed, a nontrivial element of $P$ survives in a finite $2$-group
$Q$. Its group algebra $\F_2[Q]$ has nilpotent augmentation ideal,
so substitution of the two augmentation generators into the formal
series is legitimate and detects that element. Nilpotence follows
by induction on $|Q|$: use a central element $a$ of order $2$, the
identity $(a-1)^2=0$, and the quotient by its central subgroup.

\begin{lemma}
\label{lem:aq-protwo-normalized-outer-injection}
The centralizer of $x$ in $P$ is the closed cyclic group
$\langle x\rangle\simeq\Z_2$. The same assertion holds for $y$.
The map $J_2\to\operatorname{Out}(P)$ is injective.
\end{lemma}

\begin{proof}\proofanchor{lem:aq-protwo-normalized-outer-injection:proof}
If the Magnus series $B$ of an element commutes with $1+S$, then
$SB=BS$. Comparing coefficients shifts a terminal occurrence of
$S$ to the beginning of a word without changing its coefficient.
Any word containing $T$ can therefore be shifted until it ends in
$T$; its coefficient must then be zero by the same equation.
Thus $B\in\F_2[[S]]$. Retraction by $T=0$ identifies $B$ with
$(1+S)^a$, where $a\in\Z_2$ is the exponent of $x$ in the
abelianization of the original group element. Faithfulness of the
Magnus map proves that the element is $x^a$.

Suppose a normalized automorphism is conjugation by $g\in P$.
Its action on the abelianization first gives $u=1$. Then $g$
centralizes $x$, so $g=x^a$. The formula for the image of $y$
says that $fg$ centralizes $y$, whence $fg=y^b$. Since
$f\in\cl{[P,P]}$, abelianization gives $a=b=0$. Thus $g=f=1$.
\end{proof}

The same centralizer argument proves uniqueness of the normalized
conjugator $f$: two such conjugators differ by a power of $y$, and
their trivial abelianizations force that power to vanish. The
normalized-pair coordinates are continuous, since their graph is
compact and the automorphism space is Hausdorff.

\subsection{The characteristic-two input and integral symbols}
\label{subsec:aq-protwo-symbols}

For a field $k$, define $\grt(k)_n$ inside
$\Lie_k(S,T)_n$ by antisymmetry, the three-cycle identity, cabling,
and the infinitesimal pentagon. Explicitly, the first three are
\begin{align*}
 A(S,T)+A(T,S)&=0,\\
 A(S,T)+A(T,-S-T)+A(-S-T,S)&=0,\\
 [S,A(S,T)]&=[S+T,A(-S-T,T)].
\end{align*}
The pentagon is
\begin{equation}\label{eq:aq-protwo-lie-pentagon}
 A(t_{12},t_{23}+t_{24})+A(t_{13}+t_{23},t_{34})
 =A(t_{23},t_{34})+A(t_{12}+t_{13},t_{24}+t_{34})+A(t_{12},t_{23})
\end{equation}
in the infinitesimal pure braid Lie algebra $\mathfrak t_4(k)$.
The bracket is
\begin{equation}\label{eq:aq-protwo-ihara-bracket}
 \{A,B\}=[A,B]+D_A(B)-D_B(A),\qquad
 D_A(S)=0,\quad D_A(T)=[T,A].
\end{equation}
These are the conventions of Willwacher's version-four text,
equations (1)--(6) \cite{C5AWillwacher2026}.

\begin{theorem}[Willwacher's characteristic-two theorem]
\label{thm:aq-protwo-willwacher-input}
Over $\F_2$, put
\begin{equation}\label{eq:aq-protwo-lie-generators}
 s_3=[S+T,[S,T]],\qquad
 s_{2r+3}=\{[S,T],s_{2r+1}\}\quad(r\geq1).
\end{equation}
These elements belong to $\grt(\F_2)$ and freely generate it under
the Ihara bracket. Thus the Hall words of any fixed weight in the
$s_{2r+1}$ form a basis of that homogeneous component.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Theorem 1.3]{C5AWillwacher2026}.}

\begin{proof}[Source]\proofanchor{thm:aq-protwo-willwacher-input:proof}
This is the theorem of Willwacher
\cite[Theorem 1.3]{C5AWillwacher2026}, used here as an external
human theorem in its official version-four form.
The assertion includes both generation and absence of Lie relations;
a dimension bound alone would not suffice for the later freeness
argument.
\end{proof}

Put
\[
 M_2=\ker(\lambda:J_2\to\Z_2^\times),\qquad
 L_n=\grt(\Q_2)_n\cap\Lie_{\Z_2}(S,T)_n.
\]
For $g=(1,f)\in M_2$, define $\mathcal F^nM_2$ by the condition
$f-1\in(S,T)^n$. These are closed subgroups.

\begin{lemma}[Integral symbol lemma]
\label{lem:aq-protwo-integral-symbol}
One has $M_2=\mathcal F^3M_2$ and
$\bigcap_n\mathcal F^nM_2=1$. The degree-$n$ coefficient gives an
injective additive map
\begin{equation}\label{eq:aq-protwo-integral-symbol}
 \mathcal F^nM_2/\mathcal F^{n+1}M_2\longrightarrow L_n.
\end{equation}
The symbol of the commutator of elements with symbols $A,B$ is
$\{A,B\}$. Finally, reduction gives an injection
\begin{equation}\label{eq:aq-protwo-symbol-reduction}
 L_n/2L_n\hookrightarrow\grt(\F_2)_n.
\end{equation}
If elements of $L_n$ reduce to a basis of the right-hand side,
they form a $\Z_2$-basis of $L_n$.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem 3.1]{C5AFalkRandell1985}.}

\begin{proof}\proofanchor{lem:aq-protwo-integral-symbol:proof}
The lowest homogeneous term $A$ of a group-like Magnus series is
primitive for the coproduct making $S,T$ primitive. Over $\Q_2$
it is a free Lie polynomial. The integral free Lie algebra is
saturated in the free associative algebra: a Hall--Lyndon basis
has distinct leading words with coefficient one, and successive
elimination of these words proves integrality of its coefficients.
Thus $A\in\Lie_{\Z_2}(S,T)$.

Taking lowest degree in \eqref{eq:aq-protwo-cycles} gives antisymmetry and the three-cycle
equation. There is no degree-one term because $f\in\cl{[P,P]}$.
In degree two the three-cycle identity is $3a=0$ for the coefficient
of $[S,T]$, so that coefficient vanishes.

For clarity, the pentagon linearization uses the actual integral
pure-braid filtration. The initial geometric presentation can
be seen explicitly. If $\operatorname{Conf}_4(\mathbb C)$ is
the space of four ordered distinct points, the coordinates
\[
 (a_1,a_2,a_3,a_4)\longmapsto
 \left(a_1,a_2-a_1,
       \frac{a_3-a_1}{a_2-a_1},
       \frac{a_4-a_1}{a_2-a_1}\right)
\]
identify it with $\mathbb C\times\mathbb C^\times\times M_{0,5}$.
Here $M_{0,5}$ is the configuration of two ordered points
$u,v$ in $\mathbb C\setminus\{0,1\}$ with $u\ne v$, the
other three marked points being $0,1,\infty$. Thus the pure
braid group is $\Z\times\Gamma_{0,5}$, with the central factor
given by the scaling loop.

Forgetting $v$ gives a fibration over
$\mathbb C\setminus\{0,1\}$ with fiber
$\mathbb C\setminus\{0,1,u\}$. It has the continuous section
$v=2+|u|$. The base and fiber have free fundamental groups of
ranks two and three, and the base is aspherical. The resulting
fundamental-group sequence is therefore split exact. Its
monodromy fixes the labeled peripheral homology classes, so
the action on the abelianization of the free kernel is trivial.
Consequently $\Gamma_{0,5}$ is an almost-direct product of free
groups of ranks three and two. This explains the initial
group presentation, rather than assuming it from a comparison
of dimensions.

\phantomsection\label{src:aq-protwo-falk-input}
\proofanchor{src:aq-protwo-falk-input:proof}
Falk and Randell's theorem
\cite[Theorem 3.1]{C5AFalkRandell1985} states that every
lower-central graded piece of such a split extension is the
corresponding split extension of graded pieces. The construction
persists in the pro-$2$ completion: the actions extend through
their pro-$2$ automorphism kernels, and universal properties
give inverse maps between the completed semidirect products
and the completed pure braid group.

Ordered group normal forms identify the completed group algebra
as a filtered module with the completed tensor product of the
free Magnus algebras. If $v$ is an element of the free kernel's
Magnus algebra of augmentation degree at least $i$ and $a$
lies in its acting factor, then
\begin{equation}\label{eq:aq-protwo-augmentation-product}
 (a-1)v=\alpha_a(v)(a-1)+(\alpha_a(v)-v),
 \qquad \alpha_a(v)-v\in I^{i+1}.
\end{equation}
Hence total degree agrees with augmentation degree. The initial
pure-braid relations are
\[
 [t_{ij},t_{kl}]=0\quad(i,j,k,l\text{ distinct}),\qquad
 [t_{ij},t_{ik}+t_{jk}]=0\quad(i,j,k\text{ distinct}).
\]
They give $\mathfrak t_4$. Its free-Lie decomposition is explicit:
put $a_i=t_{i4}$ for $1\leq i\leq3$. On the free Lie algebra
on the $a_i$, the generator $t_{ij}$ with $i,j\leq3$ acts by
\[
 a_i\longmapsto[a_i,a_j],\qquad
 a_j\longmapsto[a_j,a_i],\qquad
 a_k\longmapsto0\quad(k\notin\{i,j\}).
\]
The infinitesimal braid relations for these derivations are
checked on the three generators by Jacobi. This gives
$\mathfrak t_4=\Lie(a_1,a_2,a_3)\rtimes\mathfrak t_3$,
while $\mathfrak t_3$ is the sum of a free Lie algebra of rank
two and its rank-one center in degree one. The initial
pure-braid relations therefore give a surjection onto the
lower-central graded Lie algebra whose source and target have
the same finite free integral ranks in every degree, by the
preceding almost-direct decomposition. It is an isomorphism.
Ordered monomials now give the integral PBW identification of
the augmentation graded algebra with
$U(\mathfrak t_4(\Z_2))$.
In particular no integral relation is lost on taking the degree
of \eqref{eq:aq-protwo-pentagon}, which gives precisely \eqref{eq:aq-protwo-lie-pentagon}.

The cabling equation follows directly from two hexagons in the
fixed based convention. Let $g=(1,f)\in M_2$ and abbreviate
$A_0=f(x,y)$, $B_0=f(z,x)$, $C_0=f(y,z)$. The hexagon for $g$,
cyclically rotated, says $A_0B_0C_0=1$. The product $gc=(-1,f)$
belongs to $J_2$; its hexagon has exponent $-1$ and gives
\[
 A_0x^{-1}B_0z^{-1}C_0y^{-1}=1.
\]
Substituting $C_0=B_0^{-1}A_0^{-1}$ and $z^{-1}=xy$ yields
$B_0(xy)B_0^{-1}=xA_0^{-1}yA_0=A_{1,f}(xy)$. Inverting gives
the exact based peripheral formula
\begin{equation}\label{eq:aq-protwo-peripheral-formula}
 A_{1,f}(z)=f(z,x)z f(z,x)^{-1}.
\end{equation}
Its first nontrivial degree gives
\[
 -[T,A(S,T)]=[S+T,A(-S-T,S)].
\]
Using antisymmetry and the three-cycle equation in this identity
gives the displayed cabling equation. Thus this step uses
neither an unproved peripheral-conjugacy convention nor a
characteristic-two redundancy statement about cabling.

The multiplication law \eqref{eq:aq-protwo-pair-law} adds first nonzero terms. Writing
$f=1+A+\cdots$, the first term of $A_{1,f}-1$ is the derivation
$D_A$. Expanding the difference of the two products in \eqref{eq:aq-protwo-pair-law} gives
the bracket \eqref{eq:aq-protwo-ihara-bracket}, and directly
$[D_A,D_B]=D_{\{A,B\}}$. Magnus faithfulness gives the trivial
intersection of the filtration.

The lattice $L_n$ is saturated because it is the intersection of
an integral free module with a rational linear subspace. Its
defining equations have integral coefficients, so reduction gives
\eqref{eq:aq-protwo-symbol-reduction}. It is finite free over $\Z_2$. If proposed elements reduce
to a basis of $\grt(\F_2)_n$, \eqref{eq:aq-protwo-symbol-reduction} shows that they already give
a basis of $L_n/2L_n$, and Nakayama's lemma gives the asserted
integral basis.
\end{proof}

\subsection{An actual cubic element and the controlled degree increase}
\label{subsec:aq-protwo-degree-increase}

Fix $h=(t,f_h)\in J_2$ with $t\equiv5\pmod8$.

\begin{lemma}[Cubic seed]
\label{lem:aq-protwo-cubic-seed}
The commutator $z_3=[c,h]$ lies in $\mathcal F^3M_2$ and its
degree-three symbol reduces to $s_3$ modulo $2$.
\end{lemma}

\begin{proof}\proofanchor{lem:aq-protwo-cubic-seed:proof}
In the class-two quotient write $f_h=k^a$, with
$k=[x,y]=xyx^{-1}y^{-1}$. The three substituted values of $f_h$
in \eqref{eq:aq-protwo-cycles} each have coefficient $a$, while
\[
 z^m y^m x^m=k^{-m(m+1)/2}.
\]
Thus
\begin{equation}\label{eq:aq-protwo-quadratic-coefficient}
 3a=\frac{m(m+1)}2=\frac{t^2-1}{8},\qquad
 a=\frac{t^2-1}{24}\in\Z_2^\times.
\end{equation}
The last integrality assertion uses that $3$ is a unit and
$t\equiv5\pmod8$.

In exponential coordinates $X=\log x$, $Y=\log y$, write through
degree three
\[
 \log f_h=a[X,Y]+\alpha[X,[X,Y]]+\beta[Y,[X,Y]].
\]
Antisymmetry gives $\alpha=\beta$. The coefficient of $S^2T$ in
the integral Magnus series of $f_h$ is $\alpha-a/2$. Consequently
$2\alpha\equiv a\pmod2$ is odd.

Conjugation by $c$ replaces $x,y$ by their inverses. If
$[c,h]=(1,F)$, the multiplication law gives
\begin{equation}\label{eq:aq-protwo-cubic-comparison}
 F A_{1,F}(f_h)=f_h(x^{-1},y^{-1}).
\end{equation}
The integral symbol lemma already places $F-1$ in degree at least
three. Its action on the degree-two part of $f_h$ changes nothing
through degree three. Comparing that degree in \eqref{eq:aq-protwo-cubic-comparison} therefore
gives the symbol
\[
 -2\alpha\bigl([S,[S,T]]+[T,[S,T]]\bigr).
\]
It reduces to $s_3$ and is nonzero.
\end{proof}

\begin{lemma}[Degree-increase formula]
\label{lem:aq-protwo-degree-increase}
Let $u\in\mathcal F^nM_2$, $n\geq3$, and let $q$ denote its
degree-$n$ term, allowing $q=0$. Define
\[
 \Delta_n(u)=huh^{-1}u^{-t^n}.
\]
Then $\Delta_n(u)\in\mathcal F^{n+1}M_2$, and its series is
\begin{equation}\label{eq:aq-protwo-degree-increase}
 1+\{[S,T],q\}\pmod{2,\ (S,T)^{n+3}}.
\end{equation}
In particular, its degree-$n+1$ coefficient is even.
\end{lemma}

\begin{proof}\proofanchor{lem:aq-protwo-degree-increase:proof}
Work temporarily in the group of all normalized pairs, where
$h=(1,f_h)(t,1)$. Conjugation by $(t,1)$ substitutes
$S\mapsto(1+S)^t-1$ and similarly for $T$. Since
\[
 \binom t2\equiv\binom t3\equiv0\pmod2,
\]
this substitution is the identity modulo $2$ through degree
three. It changes no term of a series beginning in degree $n$
through degree $n+2$, modulo $2$.

Conjugation by $(1,f_h)$ first changes a series beginning in
degree $n$ in degree $n+2$. Equation \eqref{eq:aq-protwo-quadratic-coefficient} and the multiplication
law give that change as $\{[S,T],q\}$ modulo $2$. Terms of
degree at least three in $f_h-1$ and terms of degree greater than
$n$ in $u-1$ can contribute only from degree $n+3$ onward.

For $r\in\Z_2$, the series of the group power $u^r$ is
\begin{equation}\label{eq:aq-protwo-power-series}
 1+r(f_u-1)\pmod{(S,T)^{2n}}.
\end{equation}
The same formula holds for the normalized-pair product, because
the first additional action term has degree at least $2n$.
It follows first for integer powers and then by continuity.
Since $2n\geq n+3$ and $-t^n$ is odd, the factor $u^{-t^n}$
cancels the unchanged part modulo $2$ through degree $n+2$.
Integrally, conjugation by $h$ multiplies the degree-$n$ term
by exactly $t^n$, so that degree cancels exactly, not merely
modulo $2$. This proves both assertions.
\end{proof}

\subsection{Integral lifting and two generators}
\label{subsec:aq-protwo-generation}

Let $U$ be the closed subgroup of $J_2$ generated by $c,h$.

\begin{proposition}
\label{prop:aq-protwo-integral-generation}
For every odd $n\geq3$ there is
$z_n\in U\cap\mathcal F^nM_2$ whose degree-$n$ symbol reduces to
$s_n$. The symbols of Hall commutators of each weight in these
elements form a $\Z_2$-basis of the corresponding $L_n$.
Moreover $U=J_2$.
\end{proposition}

\begin{proof}\proofanchor{prop:aq-protwo-integral-generation:proof}
Start with the cubic seed. Suppose the elements through the odd
weight $n$ have been constructed. In the even weight $n+1$, every
Hall word in the characteristic-two Lie algebra is a proper
bracket in generators already constructed. Its group commutator
has that word as its reduced symbol, by \eqref{eq:aq-protwo-ihara-bracket} and \eqref{eq:aq-protwo-integral-symbol}. The
characteristic-two theorem and the saturated-lattice conclusion
of the symbol lemma therefore give an integral basis of $L_{n+1}$
consisting of these symbols. This is a genuine integral basis,
not an inference from rational dimensions alone.

The degree-$n+1$ symbol of $\Delta_n(z_n)$ belongs both to
$L_{n+1}$ and to $2\Lie_{\Z_2}$ by \eqref{eq:aq-protwo-degree-increase}, hence to $2L_{n+1}$.
Express it in the just-constructed basis and cancel it by a
finite product of even $2$-adic powers of the corresponding
group commutators $w_i$. Thus
\begin{equation}\label{eq:aq-protwo-integral-correction}
 z_{n+2}=\Delta_n(z_n)\prod_i w_i^{2a_i}
                 \in\mathcal F^{n+2}M_2.
\end{equation}
There is no lower-degree remainder: each $w_i$ starts in degree
$n+1$, and the additive graded law cancels that degree exactly.
There is also no unwanted change to the next reduced symbol.
Equation \eqref{eq:aq-protwo-power-series} shows
\[
 w_i^{2a_i}\equiv1\pmod{2,\ (S,T)^{2(n+1)}},
 \qquad 2(n+1)>n+2.
\]
Hence the degree-$n+2$ symbol of \eqref{eq:aq-protwo-integral-correction} reduces to
$\{[S,T],s_n\}=s_{n+2}$. The Hall-basis and lattice argument
then applies in this new odd weight. Induction proves all the
symbol and basis assertions, including the zero-dimensional
even weights where no correction is needed.

For any $g\in M_2$, successive cancellation of its homogeneous
symbols by $2$-adic powers of these Hall commutators gives, for
each $r$, a nonempty closed set
\[
 C_r=\{u\in U\cap M_2:gu^{-1}\in\mathcal F^rM_2\}.
\]
The sets are nested, and $U$ is compact. Their intersection is
nonempty; since the filtration has trivial intersection, any
element of that intersection is $g$. Therefore $M_2\subseteq U$.
Finally $\lambda(U)$ contains $-1$ and $t$, which generate
$\Z_2^\times$, so $U=J_2$.
\end{proof}

The elements $z_n$ converge to the identity. Indeed, in a compact
group a decreasing family of closed sets with intersection the
identity is eventually contained in every open neighborhood of
the identity. Apply this to $\mathcal F^nM_2$.

\subsection{No relations in the multiplier kernel}
\label{subsec:aq-protwo-kernel-free}

\begin{proposition}
\label{prop:aq-protwo-multiplier-kernel-free}
The group $M_2$ is free pro-$2$ on the sequence
$z_3,z_5,z_7,\ldots$ converging to the identity.
\end{proposition}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-protwo-normalized-outer-injection}, with their source credits.}

\begin{proof}\proofanchor{prop:aq-protwo-multiplier-kernel-free:proof}
Let $R$ be free pro-$2$ on a convergent sequence
$Z_3,Z_5,\ldots$. The assignment $Z_j\mapsto z_j$ defines a
continuous surjection $R\to M_2$ by the preceding approximation
argument.

Give $Z_j-1$ weight $j$ in the Magnus algebra of $R$. For a
nontrivial $w\in R$, choose the nonzero term $W_2$ of least weight
in $w-1$. There are finitely many variables of bounded weight.
The same primitive and saturation argument as before makes
$W_2$ a Lie polynomial over $\Z_2$. Write $P_j$ for the symbol of
$z_j$. The part of the operator $A_w-1$ raising degree by the
weight of $W_2$ is
\begin{equation}\label{eq:aq-protwo-leading-derivation}
 W_2(D_{P_3},D_{P_5},\ldots)=D_A,
 \qquad A=W_2(P_3,P_5,\ldots),
\end{equation}
where the right-hand evaluation uses the Ihara bracket.
This identity follows by substituting the leading operators in
the Magnus series; all omitted terms raise degree strictly more.

Divide $W_2$ by the largest common power of $2$ in its Hall
coefficients. The resulting reduction is a nonzero Lie
polynomial. By the freedom part of the characteristic-two
theorem, its value on $s_3,s_5,\ldots$ is nonzero. Since
$P_j\bmod2=s_j$, this proves $A\ne0$ integrally.

The centralizer of $T$ in the free associative series algebra
over $\Q_2$ consists of series in $T$ alone, by the same word
argument as in Lemma~\ref{lem:aq-protwo-normalized-outer-injection}. A homogeneous free Lie polynomial of
degree at least two lying in that centralizer is zero. Therefore
$D_A(T)=[T,A]\ne0$. Equation \eqref{eq:aq-protwo-leading-derivation} detects a nontrivial action
of $w$, so the surjection $R\to M_2$ is injective.
\end{proof}

This is the no-relations step. Generation of the graded spaces
alone was not used as a substitute for it.

\subsection{The free product and its specified generators}
\label{subsec:aq-protwo-free-product}

Put $\Gamma=C_2*_{\mathrm{pro}\text{-}2}\Z_2$, with generators
$s,\tau$, and let $K$ be the kernel of its abelianization
$\Gamma\to C_2\times\Z_2$.

\begin{lemma}
\label{lem:aq-protwo-free-product-kernel}
The kernel of $\Gamma\to C_2$ is free pro-$2$ on
$\tau,s\tau s$. Moreover $K$ is free pro-$2$ on the convergent
sequence
\begin{equation}\label{eq:aq-protwo-comparison-kernel-basis}
 b_0=[s,\tau],\qquad b_{j+1}=[\tau,b_j].
\end{equation}
\end{lemma}

\begin{proof}\proofanchor{lem:aq-protwo-free-product-kernel:proof}
The semidirect product of the free pro-$2$ group on
$\tau,\kappa$ by the involution exchanging its two generators
is isomorphic to $\Gamma$, by the mutually inverse assignments
$\kappa\leftrightarrow s\tau s$. Thus the first assertion
holds, and its free generators may also be taken to be
$\tau,b_0$.

Let $R'$ be free pro-$2$ on a convergent sequence
$\beta_0,\beta_1,\ldots$. On every finite initial segment the
assignment $\beta_j\mapsto\beta_{j+1}\beta_j$, with the next
generator set to the identity, is an automorphism with
unipotent Frattini action. The compatible automorphisms define
an automorphism of $R'$ whose powers extend to a continuous
$\Z_2$-action. The extension follows because on each finite
stage its closure lies above a finite $2$-subgroup of the
Frattini automorphism group, with pro-$2$ kernel.

In $R'\rtimes\Z_2$, write $\tau$ for the generator of the
second factor. Then $[\tau,\beta_j]=\beta_{j+1}$. Conversely,
the iterated commutators $b_j$ in the free pro-$2$ group on
$\tau,b_0$ tend to the identity, since they vanish eventually
in every finite $2$-group quotient. The assignments
$\beta_j\leftrightarrow b_j$ and $\tau\leftrightarrow\tau$
give inverse continuous homomorphisms. Their kernels over the
$\Z_2$ factor identify $R'$ with $K$.
\end{proof}

\begin{proposition}[The specified free product]
\label{prop:aq-protwo-free-product-isomorphism}
For every $h\in J_2$ with multiplier $t\equiv5\pmod8$, the map
\eqref{eq:aq-protwo-free-product-map} is an isomorphism.
Under it, the multiplier is the abelianization map and corresponds to
$(e,a)\mapsto(-1)^e t^a$ on $C_2\times\Z_2$.
\end{proposition}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-protwo-integral-generation}, with their source credits.}

\begin{proof}\proofanchor{prop:aq-protwo-free-product-isomorphism:proof}
Map \eqref{eq:aq-protwo-free-product-map} is surjective by Proposition~\ref{prop:aq-protwo-integral-generation}. It is compatible with the
abelian quotient through
\begin{equation}\label{eq:aq-protwo-multiplier-abelianization}
 C_2\times\Z_2\xrightarrow{\sim}\Z_2^\times,
 \qquad(e,a)\longmapsto(-1)^e t^a.
\end{equation}
It therefore gives a surjection $K\to M_2$. From \eqref{eq:aq-protwo-integral-correction}, modulo
$\Phi(M_2)$ one has
\[
 z_{n+2}\equiv[h,z_n],
\]
because $1-t^n$ is even and the remaining factors in \eqref{eq:aq-protwo-integral-correction}
are even powers of commutators. Consequently \eqref{eq:aq-protwo-comparison-kernel-basis} maps to
$z_{2j+3}$ modulo $\Phi(M_2)$, and the map $K\to M_2$ induces an
isomorphism on Frattini quotients.

Here is the remaining injectivity argument, including the
infinite-rank point. Since $M_2$ is free pro-$2$, the epimorphism
$K\to M_2$ has a continuous section. Here the convergence
detail can be made explicit. The group $K$ is metrizable,
being a closed subgroup of the finitely generated pro-$2$
group $\Gamma$. Choose a decreasing countable basis of open
normal subgroups of $K$. Their images under the open quotient
map are neighborhoods of the identity in $M_2$. The convergent
free basis of $M_2$ is eventually in each image, so its elements
can be lifted to a sequence tending to the identity in $K$.
The universal property of the convergent free basis then gives
the required continuous section.
Write $K=N\rtimes M_2$. If $N\ne1$, it has a nonzero continuous
character $\chi:N\to\F_2$. Its orbit under $M_2$ is finite:
continuity of the action and compactness of $N$ give an open
stabilizer of the character. The orbit spans a finite module
for a finite $2$-group and therefore contains a nonzero invariant
vector. For completeness, a nonzero module for a finite
$2$-group has nonzero invariants by induction on the group,
using a central subgroup of order $2$ and the nilpotence of
its augmentation operator.

Thus $N$ has a nonzero $M_2$-invariant character. On the split
product it extends by zero on $M_2$ to a character of $K$. This
contradicts the isomorphism on Frattini quotients. Hence
$N=1$, and \eqref{eq:aq-protwo-free-product-map} is an isomorphism.

Its abelianization is exactly \eqref{eq:aq-protwo-multiplier-abelianization}. The construction began with
an arbitrary $h$ of multiplier $5$ modulo $8$, so the specified
complementary-factor assertion holds for every such element.

\end{proof}

\subsection{Arithmetic surjectivity and faithfulness}
\label{subsec:aq-protwo-arithmetic}

\begin{proposition}[The arithmetic identification]
\label{prop:aq-protwo-arithmetic-identification}
The arithmetic map $G_{\Q}\to J_2$ induces an isomorphism
$\operatorname{Gal}(\Q(2)/\Q)\xrightarrow{\sim}J_2$.
In particular $\mathcal E_2=J_2$ and $\Phi_2(H)=\mathcal E_2$.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Expos\'e XIII, Corollary 2.9 and Section 2.10]{C5ASGA1};
\citet[Theorem 3.7, p.~244]{C5ANeumann1977}.
The component results used here are Lemma~\ref{lem:aq-protwo-normalized-outer-injection}, with their source credits.}

\begin{proof}\proofanchor{prop:aq-protwo-arithmetic-identification:proof}

Choose $h$ as the image of a Galois element whose cyclotomic
multiplier is $5$ modulo $8$. Such elements exist because the
cyclotomic character surjects onto $\Z_2^\times$. The arithmetic
image contains $c,h$, hence is all of $J_2$. Equation \eqref{eq:aq-protwo-actual-inclusion} now
gives $\mathcal E_2=J_2$ and $\Phi_2(H)=\mathcal E_2$. This is where the compact
image of full profinite GT is identified with the abstract
pro-$2$ group; it was not identified beforehand.

\phantomsection\label{src:aq-protwo-sga-input}
\proofanchor{src:aq-protwo-sga-input:proof}
The pair
\[
 \bigl(\mathbf P^1_{\Z_p},\{0,1,\infty\}\bigr)
\]
is smooth proper with disjoint normal-crossing boundary at
every odd prime $p$. SGA~1 \cite[Expos\'e XIII, Corollary 2.9 and Section 2.10]{C5ASGA1}
applies to prime-to-$p$ finite covers. The comparison gives
trivial inertia action on the pro-$2$ geometric fundamental
group up to inner automorphism. More explicitly, over a strict
henselian trait the specialization comparison identifies the
finite prime-to-$p$ cover categories; changing the comparison
path changes the fundamental-group identification only by an
inner automorphism. The inertia action is therefore outer
trivial. The injectivity of Lemma~\ref{lem:aq-protwo-normalized-outer-injection} makes it trivial
also in the present based normalized image.

Since $J_2$ is pro-$2$, the arithmetic map thus factors through
\[
 Q_2^{\mathrm{arith}}=\operatorname{Gal}(\Q(2)/\Q).
\]
There are exactly three nontrivial quadratic extensions of
$\Q$ unramified outside $2$ and the real place:
\[
 \Q(\sqrt{-1}),\qquad\Q(\sqrt2),\qquad\Q(\sqrt{-2}).
\]
Indeed, the discriminant of a quadratic field has no odd
prime divisor precisely when its squarefree defining integer
is one of $-1,2,-2$. Hence the Frattini quotient of
$Q_2^{\mathrm{arith}}$ has dimension two over $\F_2$.

Let $c'$ be complex conjugation and let $h'$ lift the chosen
element with cyclotomic multiplier $5$ modulo $8$. The first
negates $\sqrt{-1}$ and fixes $\sqrt2$. The second fixes
$\sqrt{-1}$ and negates
$\sqrt2=\zeta_8+\zeta_8^{-1}$. Their images therefore form a
basis of the Frattini quotient. They topologically generate
$Q_2^{\mathrm{arith}}$, and $c'^2=1$. Thus there are epimorphisms
\begin{equation}\label{eq:aq-protwo-arithmetic-epimorphisms}
 \Gamma\longrightarrow Q_2^{\mathrm{arith}}
               \longrightarrow J_2.
\end{equation}
Their composite is the isomorphism \eqref{eq:aq-protwo-free-product-map} for the chosen images
of $c',h'$. Both maps in \eqref{eq:aq-protwo-arithmetic-epimorphisms} are therefore isomorphisms.
This establishes arithmetic faithfulness, not just equality
of two abelian or affine images.

\end{proof}

\phantomsection\label{src:aq-protwo-neumann-comparison}
\proofanchor{src:aq-protwo-neumann-comparison:proof}
For comparison, Neumann's theorem
\cite[Theorem 3.7, p.~244]{C5ANeumann1977} gives the corresponding
global Galois presentation. The proof above obtains faithfulness
directly from the two epimorphisms in
\eqref{eq:aq-protwo-arithmetic-epimorphisms}.

\subsection{The exact affine coordinate}
\label{subsec:aq-protwo-affine}

\begin{proposition}[The exact affine image]
\label{prop:aq-protwo-exact-affine-image}
The coordinate $\rho_{2,2}$ is continuously determined by the actual
normalized based automorphism. The map
$A\mapsto(\lambda_2(A),\rho_{2,2}(A))$ is a surjective homomorphism
onto
\[
D_2=\{(u,r)\in\Z_2^\times\times\Z_2:
 r\equiv(u^2-1)/8\pmod2\},
\qquad
(u,r)(v,s)=(uv,r+us).
\]
\end{proposition}

\begin{proof}\proofanchor{prop:aq-protwo-exact-affine-image:proof}

Let
\[
 K_2=\ker(P\to\Z/2),\qquad
 a=x^2,\quad b=y,\quad d=xyx^{-1}.
\]
These form a free pro-$2$ Schreier basis. Define
$\ell(a)=0$, $\ell(b)=1$, $\ell(d)=0$. This is the
$2$-adic component of the fixed profinite Schreier map defining
$\rho_{2,2}$.
For $f\in\cl{[P,P]}$ its image in $K_2^{\mathrm{ab}}$ is
\[
 r(b-d),\qquad r=\ell(f),
\]
since the ambient exponent vector is zero. A normalized
automorphism of multiplier $u$ acts as the scalar $u$ on
$K_2^{\mathrm{ab}}$: conjugation by the odd power $x^u$
exchanges the two peripheral classes exactly as conjugation
by $x$ does. Therefore
\[
 \ell(A(h))=u\ell(h)\qquad(h\in K_2).
\]
The group law gives
\begin{equation}\label{eq:aq-protwo-affine-cocycle}
 \rho(AB)=\rho(A)+\lambda(A)\rho(B),\qquad
 \rho(A)=\ell(f_A)=\rho_{2,2}(A).
\end{equation}

Descent to the based image can be seen directly. Map $K_2$
to the Heisenberg group with multiplication
\[
 (s,t,z)(s',t',z')=(s+s',t+t',z+z'+st')
\]
by $a\mapsto1$, $b\mapsto(1,0,0)$,
$d\mapsto(0,1,0)$. The image of $f$ is $(r,-r,z_f)$,
so the image of $A(y)$ is $(u,0,-ur)$. Hence $r$ is
continuously recovered from the actual automorphism as
$-u^{-1}$ times that final coordinate. No abstract isomorphism
of groups is used to choose this affine coordinate.

The parity is also exact. The homomorphism $\ell\bmod2$ on
$\cl{[P,P]}$ is invariant under conjugation by $x,y$: the
first negates $r$, and the second is inner in $K_2$.
It therefore factors through the class-two commutator
coefficient. On $[x,y]=db^{-1}$ it takes the value $1$
modulo $2$. Equation \eqref{eq:aq-protwo-quadratic-coefficient}, now applied to any multiplier,
gives
\begin{equation}\label{eq:aq-protwo-affine-parity}
 \rho(A)\equiv\frac{u^2-1}{8}\pmod2.
\end{equation}
Thus \eqref{eq:aq-protwo-affine-cocycle} lands in precisely
\[
 D_2=\{(u,r)\in\Z_2^\times\times\Z_2:
                  r\equiv(u^2-1)/8\pmod2\}.
\]
Its kernel over the multiplier consists of translations
$2\Z_2$. The images of $c,h$ are $(-1,0)$ and $(t,r)$,
where $r$ is odd. Their commutator is translation by $-2r$,
which topologically generates that kernel. Their multipliers
generate $\Z_2^\times$, so their affine images generate all
of $D_2$. This proves the claimed exact compatibility and
surjectivity in the original coordinate convention.
\end{proof}
\space

\section{An alternative mixed-valuation proof of the original pro-two statements}
\label{nabmix:section}

\subsection{Scope, conventions, and the imported interfaces}
\label{nabmix:scope}

This section gives a complete alternative proof of the group and arithmetic
assertions of Theorem~\ref{thm:aq-protwo-exact-native-image}.
It uses a filtration that adds coefficient valuation
to word weight. Its group generators \(\zeta_3,\zeta_5,\ldots\) are the
generators constructed by this method; they are not identified term by term
with the ordinary-degree generators in the other proof. The elementary collection, completion, filtered Lie, free-group and
Hopfian arguments needed below are proved in this section. Its
non-elementary inputs are precisely the five interfaces identified below.

Let \(\mathcal F\) be free pro-two on \(x,y\), put
\(z=(xy)^{-1}\), and write \([\mathcal F,\mathcal F]\) for the closed
commutator subgroup. The full original group \(J_2=\mathrm{GT}_2\) consists
of pairs
\[
 (\lambda,f)\in\mathbf Z_2^\times\times[\mathcal F,\mathcal F]
\]
satisfying the two-cycle, three-cycle and cyclic sphere pentagon:
\begin{align}
 f(x,y)f(y,x)&=1,\label{nabmix:native-two-cycle}\\
 f(z,x)z^m f(y,z)y^m f(x,y)x^m&=1,
 \qquad m=(\lambda-1)/2,\label{nabmix:native-three-cycle}\\
 f(x_{12},x_{23})f(x_{34},x_{45})f(x_{51},x_{12})
 f(x_{23},x_{34})f(x_{45},x_{51})&=1.
 \label{nabmix:native-pentagon}
\end{align}
The last equation is in the pro-two completion of \(\Gamma_{0,5}\), with
the designated sphere generators specified below. The original action and
product are
\begin{align}
 \Phi_{\lambda,f}(x)&=x^\lambda,&
 \Phi_{\lambda,f}(y)&=f^{-1}y^\lambda f,\label{nabmix:action}\\
 (\lambda,f)(\mu,g)&=(\lambda\mu,f\Phi_{\lambda,f}(g)),&
 \Phi_{ab}&=\Phi_a\Phi_b.\label{nabmix:product}
\end{align}
Put \(M_2=\ker\lambda\) and \(c=(-1,1)\). The specified original
arithmetic map
\[
 \iota_2:G_{\mathbf Q}\longrightarrow J_2
\]
comes from the pro-two tangential fundamental group of
\(\mathbf P^1\setminus\{0,1,\infty\}\) at the tangent from \(0\) to
\(1\). It lies over the two-adic cyclotomic character and sends complex
conjugation to \(c\).

The group assertion to be proved is that, for every \(h\in J_2\) with
\(\lambda(h)\equiv5\pmod8\), the marked homomorphism
\[
 C_2*_{\mathrm{pro}\text{-}2}\mathbf Z_2\longrightarrow J_2,
 \qquad (C,H_0)\longmapsto(c,h),
\]
is an isomorphism. The multiplier is its abelianization, and \(M_2\) is
free pro-two on a sequence \(\zeta_3,\zeta_5,\ldots\) converging to one.
The arithmetic assertion is that this specified map induces an isomorphism
\[
 \overline\iota_2:
 \operatorname{Gal}(\mathbf Q(2)/\mathbf Q)\longrightarrow J_2,
\]
where \(\mathbf Q(2)\) is the maximal pro-two extension unramified
outside \(2\) and infinity.

\paragraph{Willwacher's theorem in characteristic two.}
\label{nabmix:src-willwacher}
Thomas Willwacher's definitions and Theorem~1.3
\cite[definitions (1)--(6), Theorem~1.3]{C5AWillwacher2026} concern the
ordinary free Lie algebra over \(\mathbf F_2\), with \(X,Y\) of weight
one. Put
\[
 t=[X,Y],\qquad D_\psi(X)=0,\qquad D_\psi(Y)=[Y,\psi],
 \qquad
 \{\psi,\varphi\}=[\psi,\varphi]+D_\psi\varphi-D_\varphi\psi.
\]
The ordinary Lie polynomials
\begin{equation}
 \sigma_3=[X+Y,t],\qquad
 \sigma_{n+2}=\{t,\sigma_n\}\quad(n\ge3\text{ odd})
 \label{nabmix:sigma-definition}
\end{equation}
freely generate \(\mathfrak{grt}(\mathbf F_2)\) under this bracket.
Its defining equations are antisymmetry, the three-cycle displayed in
\S\ref{nabmix:first-forms}, cabling
\[
 [X,\psi(X,Y)]-[X+Y,\psi(-X-Y,Y)]=0,
\]
and the infinitesimal pentagon \eqref{nabmix:infinitesimal-pentagon}.
That pentagon takes values in \(\mathfrak t_4\), generated by
\(t_{ij}=t_{ji}\) for \(1\le i\ne j\le4\), with
\[
 [t_{ij},t_{k\ell}]=0
 \quad\text{for four distinct indices},\qquad
 [t_{ij},t_{ik}+t_{jk}]=0
 \quad\text{for three distinct indices}.
\]
The input is exactly this statement-and-definition interface.

\paragraph{Neumann's abstract arithmetic source.}
\label{nabmix:src-neumann}
Olaf Neumann's rational specialization says
\[
 \operatorname{Gal}(\mathbf Q(2)/\mathbf Q)
 \simeq\mathbf Z_2*_{\mathrm{pro}\text{-}2}C_2
\]
as abstract pro-two groups, with no prescribed marking
\cite[Theorem~3.7, p.~244]{C5ANeumann1977}. Its use in \S\ref{nabmix:arithmetic-surjectivity} occurs
after surjectivity of the specified arithmetic map has been proved.

\paragraph{Grothendieck--Raynaud's good-reduction and torsor interfaces.}
\label{nabmix:src-sga-good-reduction}
The first SGA~1 input, due to Alexandre Grothendieck and Mich\`ele Raynaud,
is Corollary~XIII.2.9 with the definitions of XIII.2.10
\cite[Expos\'e XIII, 2.9--2.10]{C5ASGA1}: for the stated tame coefficient
groups of order prime to the residual characteristics on a smooth proper
normal-crossings pair, the degree-one direct-image sheaf is locally
constant constructible and the pair is cohomologically proper through
dimension one. The XIII.2.10 definitions specify the prime-set
completion and specialization setup. 

\paragraph{The additional SGA~1 definitions.}
\label{nabmix:src-sga-torsors}
The second input from Grothendieck and
Mich\`ele Raynaud is definition-level: XIII.1.1--1.3, statement~1.3.1 and
remark~1.5(d), printed pp.~347--349 and 354
\cite[Expos\'e XIII, 1.1--1.3, 1.3.1, 1.5(d)]{C5ASGA1}.
For a sheaf of groups, these definitions express cohomological
properness as equivalence of the torsor-stack base-change functor and
identify the geometric stalk with the \(H^1\) torsor classes on the
fiber. No additional arithmetic theorem is imported. The
source's \(f/g\) typing mismatch is resolved as follows:
for a coefficient sheaf on \(U\), the direct image is along
\(g:U\to S\), as used in XIII.2.10.

\paragraph{Lochak--Schneps' sphere definitions.}
\label{nabmix:src-lochak-schneps}
The remaining input is only the designated braid quotient, cyclic sphere
presentation and generator correspondence of Pierre Lochak and Leila
Schneps \cite[pp.~571, 578]{C5ALochakSchneps1997}. No associated-graded
comparison, saturation theorem, arithmetic-image assertion, cohomological
theorem or target lemma is imported from that article. The graded sphere
calculation in \S\ref{nabmix:sphere} is proved here.

Throughout,
\([a,b]=aba^{-1}b^{-1}\). All pro-two homomorphisms are continuous and
all generated subgroups are closed, except where a finite literal group
word is expressly being discussed.

\paragraph{Alternative proof of the group and arithmetic clauses.}
\phantomsection\label{nabmix:proof-group-arithmetic}

\subsection{Integral valuation and elementary algebra}
\label{nabmix:valuation}

\subsubsection{Magnus embedding and topology}
\label{nabmix:magnus}

\phantomsection\label{nabmix:src-magnus-method}
Wilhelm Magnus's use of noncommutative power series provides a
methodological precedent for this construction
\cite[\S2, equations (8)--(9), Theorem~III, p.~111]{C5AMagnus1937}.
The embedding, topology and mixed-valuation statements required here are
proved directly below; no theorem from that source is used as an
additional premise.

Use \(\mathcal A=\mathbf Z_2\langle\!\langle X,Y\rangle\!\rangle\),
send \(x\mapsto1+X\), \(y\mapsto1+Y\), and assign a monomial \(aW\)
the value \(v_2(a)+\operatorname{length}(W)\). The coefficient \(2\)
has initial symbol \(\varpi\) of degree one, so the graded coefficient
ring is
\[
 A_\nu=\mathbf F_2[\varpi].
\]
Let \(\nu(g)\) be the first value of \(g-1\). The finite truncated
rings give finite two-group images of the augmentation-one group, since
its filtration quotients are additive finite two-groups. Thus the Magnus
map from \(\mathcal F\) is continuous.

Its injectivity can be proved without an external Magnus theorem.
For a finite two-group \(Q\), the augmentation ideal in \(\mathbf F_2[Q]\)
is nilpotent. Indeed, choose a central element \(u\) of order two.
Then \((u-1)^2=0\); induction using \(Q/\langle u\rangle\) puts a
sufficiently high power of the augmentation ideal in \((u-1)\), so twice
that power is zero. Consequently the substitution
\(X\mapsto q_x-1\), \(Y\mapsto q_y-1\) is defined on the entire
mod-two formal algebra. A Magnus-trivial element maps to one in every
finite two-group quotient \(Q\), hence is one in \(\mathcal F\).
Integral injectivity follows by reduction modulo two. Compactness of
\(\mathcal F\) and the Hausdorff target make the map a topological
embedding onto a closed image. The filtration \(\nu\ge N\) is separated
and is a neighborhood basis. Products whose successive values tend to
infinity converge.

\subsubsection{Hall coordinates and the ordinary layers}
\label{nabmix:hall}

Choose ordered basic Hall commutators \(b\), or Lyndon commutators.
In the free nilpotent quotient of class \(q\), every element has a unique
ordered product
\[
 \prod_{\operatorname{wt}(b)\le q}b^{a_b},
\]
with integral exponents in the discrete group and exponents in
\(\mathbf Z_2\) in its pro-two completion. Here is the elementary
justification. Commutator identities collect products modulo weight
\(q+1\) and make weight-\(q\) commutators central. Antisymmetry and
Jacobi straighten bracket words into the Hall/Lyndon family. A recursively
bracketed Lyndon word has its own associative word as leading term with
coefficient one, and only lexicographically later terms. Straightening by
the longest proper Lyndon suffix spans all bracket words; the distinct
leading words prove integral independence. Induction on \(q\) gives
existence and uniqueness of the coordinates. The collection formulas
are integral binomial polynomials and extend continuously to
\(\mathbf Z_2\). Their closures are separated by truncated Magnus rings.
Every finite two-group quotient kills sufficiently high commutator
weights and sufficiently high two-powers of the remaining finitely many
coordinates. Inverse limits therefore give these coordinates in the free
pro-two group. Finite two-groups are nilpotent by center induction from
the class equation.

For \(g\in[\mathcal F,\mathcal F]\), the weight-one coordinates vanish.
If \(b\) has weight \(w\ge2\) and \(a_b\) has valuation \(r\), then
\begin{equation}
 \nu(b^{a_b})=w+r,\qquad
 \operatorname{in}(b^{a_b})=\varpi^r b^{\mathrm{Lie}}.
 \label{nabmix:hall-initial}
\end{equation}
Indeed, \((1+U)^2-1=2U+U^2\), and when \(\nu(U)\ge2\) its first
term is \(\varpi\operatorname{in}(U)\) in value \(\nu(U)+1\), since
\(2\nu(U)>\nu(U)+1\). Iterate, and then take an odd two-adic power.
Distinct Hall polynomials and \(\varpi\) powers cannot cancel the first
coordinate sum. Consequently
\begin{equation}
 \operatorname{gr}_\nu[\mathcal F,\mathcal F]
 =A_\nu\otimes_{\mathbf F_2}
   \operatorname{Lie}_{\mathbf F_2}(X,Y)_{\ge2}
 \label{nabmix:commutator-graded}
\end{equation}
as graded modules. A first form of value \(N\) is uniquely a finite sum
\[
 \sum_{r+w=N}\varpi^r\psi_w,
\]
where \(\psi_w\) is an ordinary homogeneous Lie polynomial of weight
\(w\ge2\). This is why the ordinary
\(\mathfrak{grt}(\mathbf F_2)\) theorem applies: the filtration includes
coefficient valuation. It differs from the ordinary word filtration on
the mod-two group algebra, which has extra restricted powers.

\subsubsection{A free pro-two group on a convergent weighted sequence}
\label{nabmix:weighted-free}

For a countable alphabet \(U_j\) whose weights tend to infinity and are
all at least two, repeat the integral Magnus construction using total
letter weight plus coefficient valuation. Every truncation is finite.
Its group completion \(\mathcal U\) is free pro-two on the distinguished
sequence \(1+U_j\), which converges to one. To check the universal
property, map this sequence to any sequence \(g_j\to1\) in a pro-two
group. In a specified finite quotient, all but finitely many images are
trivial. If \(W\) bounds the remaining letter weights, \(q\) is the
quotient's nilpotency class, and \(2^e\) kills the images of the finitely
many relevant basic commutators, every truncation of value greater than
\(qW+e\) lies in the kernel. Hence the assignment extends continuously
to every finite quotient and their inverse limit. Uniqueness follows
from generation. The Hall-coordinate argument gives
\begin{equation}
 \operatorname{gr}_\nu\mathcal U
 =A_\nu\otimes_{\mathbf F_2}
   \operatorname{Lie}_{\mathbf F_2}(U_1,U_2,\ldots).
 \label{nabmix:weighted-free-graded}
\end{equation}
The underlying free pro-two object is on a convergent sequence, not an
unrestricted infinite discrete basis. The weights give a convenient
complete separated filtration.

\subsection{The original sphere pentagon}
\label{nabmix:sphere}

The cyclic presentation of Lochak--Schneps
\cite[pp.~571, 578]{C5ALochakSchneps1997} has generators
\[
 a=x_{12},\quad b=x_{23},\quad c_0=x_{34},\quad d=x_{45},\quad e=x_{51},
\]
the five relations
\[
 [a,c_0]=[b,d]=[c_0,e]=[d,a]=[e,b]=1,
\]
and the relation
\begin{equation}
 eb^{-1}ac_0^{-1}bd^{-1}c_0e^{-1}da^{-1}=1.
 \label{nabmix:sphere-presentation}
\end{equation}
Set \(k=eb^{-1}\). The relations give
\[
 bkb^{-1}=k,\qquad bdb^{-1}=d,\qquad
 bc_0b^{-1}=k^{-1}c_0k,
\]
and \(a\) fixes \(c_0,d\). Substitution in
\eqref{nabmix:sphere-presentation} gives
\[
 kac_0^{-1}d^{-1}k^{-1}c_0da^{-1}=1,
\]
equivalently
\begin{equation}
 aka^{-1}=c_0dkc_0^{-1}d^{-1}.
 \label{nabmix:sphere-a-action}
\end{equation}
These are explicit automorphisms of the free group on \(c_0,d,k\):
\(a\) fixes \(c_0,d\) and left/right multiplies \(k\) as in
\eqref{nabmix:sphere-a-action}; \(b\) fixes \(d,k\) and conjugates
\(c_0\) by \(k^{-1}\). The original presentation and these action
relations imply one another. Thus, writing \(F(\cdot)\) here for the
discrete free groups,
\begin{equation}
 \Gamma_{0,5}=F(c_0,d,k)\rtimes F(a,b).
 \label{nabmix:sphere-semiproduct}
\end{equation}

The same is true after pro-two completion. Both explicit automorphisms
and their inverses act by substitutions
\(X_i\mapsto X_i+\text{terms of value at least two}\) in the integral
Magnus algebra of the free pro-two group on \(c_0,d,k\). Their differences
from the identity raise value by at least one. Such filtered substitution
operators form an inverse limit of finite two-groups: on a finite
truncation, filter an operator by how far it raises value. Each successive
quotient embeds in an additive \(\mathbf F_2\)-space, and the filtration
terminates. Their generated closure is therefore pro-two. Limits of
these substitutions and their inverses preserve the closed Magnus image
of the free group, so still act on that group. The free pro-two group on
\(a,b\) consequently acts continuously by the specified automorphisms.
The resulting semidirect product has exactly the universal pro-two
presentation \eqref{nabmix:sphere-presentation}: maps out of either
presentation must satisfy precisely the displayed generator-action
relations.

Let \(A,B,C,D,K\) be the degree-one classes. Expanding
\eqref{nabmix:sphere-a-action} and the \(b\)-action gives
\begin{align}
 [A,C]=[A,D]&=0,&
 [A,K]&=[C,D]+[C+D,K],\label{nabmix:sphere-lie-a}\\
 [B,D]=[B,K]&=0,&
 [B,C]&=[C,K].\label{nabmix:sphere-lie-b}
\end{align}
The resulting ordinary Lie algebra is
\[
 \mathfrak q=\operatorname{Lie}(C,D,K)\rtimes\operatorname{Lie}(A,B),
\]
with exactly these action derivations. There are no further ordinary
initial relations. Indeed, an automorphism trivial on abelianization
changes a weight-\(j\) bracket only in weights at least \(j+1\), and the
commutator of substitutions raising weight by \(r,s\) raises it by
\(r+s\). Hence
\[
 [\gamma_iF(a,b),\gamma_jF(c_0,d,k)]
 \subseteq\gamma_{i+j}F(c_0,d,k),
\]
and induction gives
\[
 \gamma_n\Gamma_{0,5}
 =\gamma_nF(c_0,d,k)\rtimes\gamma_nF(a,b).
\]
The opposite inclusion follows because each factor's series lies in
the series of \(\Gamma_{0,5}\). Hall independence in the two free factors
proves the assertion, including pro-two closures. For the filtration
adding coefficient valuation to word weight on the commutator subgroup
of \(\Gamma_{0,5}^{(2)}\), both factor coordinates have zero abelian part.
The associated module is thus
\(A_\nu\otimes\mathfrak q_{\ge2}\), with brackets as displayed.
This justifies evaluating first forms in \(\mathfrak q\) and rules out
additional hidden relations in the required layers.

In the infinitesimal braid Lie algebra \(\mathfrak t_4\), put
\(S=\sum_{1\le i<j\le4}t_{ij}\). Its relations make \(S\) central.
The substitutions
\begin{equation}
 \begin{gathered}
 t_{12}=A,\quad t_{23}=B,\quad t_{34}=C,\\
 t_{13}=D-A-B,\quad t_{24}=K-C,\quad t_{14}=-D-K
 \end{gathered}
 \label{nabmix:braid-substitution}
\end{equation}
identify \(\mathfrak t_4/(S)\) with \(\mathfrak q\), over \(\mathbf Z\)
and over \(\mathbf F_2\). This is a presentation calculation. The
disjoint-pair relations become
\[
 [A,C]=0,\qquad [D-A-B,K-C]=0,\qquad [D+K,B]=0.
\]
The \(123\) triangle sum is \(D\), giving \([A,D]=[B,D]=0\).
The \(234\) sum is \(B+K\), giving \([B,K]=0\) and
\([B,C]=[C,K]\). The remaining disjoint-pair relation gives
\([A,K]=[C,D]+[C+D,K]\). Conversely these relations imply all braid
relations. The two remaining triangle sums are \(A-D-C\) and
\(C-A-B-K\). For example,
\begin{align*}
 [K-C,A-D-C]&=-[A,K]+[D,K]+[C,K]+[C,D]=0,\\
 [D-A-B,C-A-B-K]&=[D,C]-[D,K]+[A,K]-[B,C]=0.
\end{align*}
Their other members commute with the triangle sums by the same
relations; the third follows by adding the first two. Thus the
presentations are inverse. Since \(S\) is central of degree one, its
ideal has no component of degree at least two, and
\(\mathfrak t_4\to\mathfrak q\) is injective in those degrees.

The specified correspondence
\[
 x_{45}=x_{12}x_{13}x_{23},\qquad
 x_{51}=x_{23}x_{24}x_{34}
\]
gives \(D=t_{12}+t_{13}+t_{23}\) and
\(E:=B+K=t_{23}+t_{24}+t_{34}\). For an antisymmetric ordinary Lie
polynomial \(\psi\) of weight at least two, the initial cyclic pentagon is
\begin{equation}
 \psi(A,B)+\psi(C,D)+\psi(E,A)+\psi(B,C)+\psi(D,E)=0.
 \label{nabmix:cyclic-initial}
\end{equation}
Here \(C\) commutes with \(A,E\); \(A\) with \(D,C\); and \(B\)
with \(D,E\). Adding to an argument of a Lie polynomial of weight at
least two an element central to both arguments changes nothing: every
occurrence of that element in a bracket vanishes. Antisymmetry converts
\eqref{nabmix:cyclic-initial} to
\[
 \psi(A,E-C)+\psi(D-A,C)
 =\psi(B,C)+\psi(D-B,E-B)+\psi(A,B).
\]
By \eqref{nabmix:braid-substitution}, this is exactly
\begin{equation}
 \begin{split}
 \psi(t_{12},t_{23}+t_{24})+\psi(t_{13}+t_{23},t_{34})
 ={}&\psi(t_{23},t_{34})\\
 &+\psi(t_{12}+t_{13},t_{24}+t_{34})+\psi(t_{12},t_{23}).
 \end{split}
 \label{nabmix:infinitesimal-pentagon}
\end{equation}
It holds in \(\mathfrak t_4\) itself by injectivity in degree at least
two. The calculation works coefficient by coefficient over \(A_\nu\).

\subsection{Every original multiplier-one first form}
\label{nabmix:first-forms}

For \(f\in M_2\), put \(a=f(x,y)\), \(b=f(y,z)\), \(d=f(z,x)\);
thus \(dba=1\). Let
\(z'=(yx)^{-1}=yzy^{-1}=x^{-1}zx\). Apply the three-cycle with \(x,y\)
interchanged and use the two-cycle to get
\[
 (yb^{-1}y^{-1})(x^{-1}d^{-1}x)a^{-1}=1.
\]
Since \(b^{-1}=ad\), this becomes \(a=yadz d^{-1}x\), or the exact
identity
\begin{equation}
 \Phi_f(z)=a^{-1}y^{-1}ax^{-1}=dzd^{-1}.
 \label{nabmix:exact-z-action}
\end{equation}
Write the first form of \(f\) as
\(P=\sum_{r+w=N}\varpi^r\psi_w\). By
\eqref{nabmix:commutator-graded}, every \(\psi_w\) is an ordinary Lie
polynomial. The two-cycle and three-cycle in value \(N\) give,
coefficient by coefficient,
\begin{gather*}
 \psi_w(X,Y)+\psi_w(Y,X)=0,\\
 \psi_w(X,Y)+\psi_w(Y,-X-Y)+\psi_w(-X-Y,X)=0.
\end{gather*}
Taking \eqref{nabmix:exact-z-action} in value \(N+1\) gives
\[
 [Y,\psi_w(X,Y)]+[X+Y,\psi_w(-X-Y,X)]=0.
\]
The unknown later terms cancel because the two sides of the exact
identity compare conjugations. Swap \(X,Y\) and use antisymmetry; the
result is the cabling equation
\begin{equation}
 [X,\psi_w(X,Y)]-[X+Y,\psi_w(-X-Y,Y)]=0.
 \label{nabmix:cabling}
\end{equation}
The original pentagon gives \eqref{nabmix:cyclic-initial}, and the
presentation calculation gives \eqref{nabmix:infinitesimal-pentagon}.
Thus each \(\psi_w\) lies in the exact
\(\mathfrak{grt}(\mathbf F_2)\) of Willwacher's theorem
\cite[Theorem~1.3]{C5AWillwacher2026}. In particular,
\begin{equation}
 \operatorname{gr}_\nu M_2\subseteq
 A_\nu\otimes_{\mathbf F_2}
 \operatorname{Lie}_{\mathbf F_2}(\sigma_3,\sigma_5,\ldots).
 \label{nabmix:first-form-inclusion}
\end{equation}
This concerns actual first forms; no comparison of rational ranks is used.

The original pair product supplies the required filtered operations. If
\(f,g\) have values \(i,j\) and first forms \(P,Q\), the pair product
has additive first form, and the pair commutator has first form
\begin{equation}
 \{P,Q\}=[P,Q]+D_PQ-D_QP
 \label{nabmix:ihara-initial}
\end{equation}
in value \(i+j\). The substitution \(y\mapsto f^{-1}yf\) first changes
a degree-\(j\) term in degree \(i+j\), giving the two derivative terms;
ordinary multiplication gives \([P,Q]\). A square of an element of
value \(i\ge2\) has first form \(\varpi P\) in value \(i+1\), because
all other corrections have value at least \(2i>i+1\). Hence
\[
 (M_2)_N=\{f:\nu(f)\ge N\}
\]
is a group filtration with elementary abelian successive quotients.
Each \(M_2/(M_2)_N\) is finite: its \(f\)-coordinate has finitely many
truncated coefficients, and equality modulo the truncation is equality
of pair cosets because the relevant substitutions and inverses preserve
the filtration. The intersection of these filtration groups is one.

The defining equations are closed in
\(\mathbf Z_2^\times\times[\mathcal F,\mathcal F]\), and the product is continuous. Thus \(J_2\) and \(M_2\) are compact topological
groups; inverse continuity also follows from compactness and the closed
graph defined by \(ab=1\). They are totally disconnected, hence profinite:
a finite clopen refinement of translates gives open normal kernels in
any prescribed identity neighborhood. The finite successive filtration
quotients show that \(M_2\) is pro-two. Its quotient in \(J_2\) is a
closed subgroup of \(\mathbf Z_2^\times\) and is pro-two, so every finite
quotient of \(J_2\) is a two-group. This proves that the full original
group is pro-two, without an arithmetic-image assumption.

\subsection{Integral odd generators for every allowed multiplier}
\label{nabmix:odd-generators}

Fix any \(h=(\lambda,f)\in J_2\) with \(\lambda\equiv5\pmod8\).
No other property of \(h\) is used.

\subsubsection{The class-two coefficient}
\label{nabmix:class-two}

In the class-two quotient write \(t_g=[x,y]\) and \(f=t_g^q\).
The three cyclic commutators \([x,y],\allowbreak[y,z],\allowbreak[z,x]\) all equal \(t_g\).
The original hexagon becomes
\[
 t_g^{3q}z^m y^m x^m=1.
\]
The identity
\[
 (xy)^s=x^s y^s t_g^{-s(s-1)/2}
\]
extends continuously to \(s\in\mathbf Z_2\), and gives
\begin{equation}
 q=\frac{m(m+1)}6=\frac{\lambda^2-1}{24}.
 \label{nabmix:quadratic-coefficient}
\end{equation}
This is integral because \(m(m+1)\) is even and three is a unit.
If \(\lambda\equiv5\pmod8\), then \(m\equiv2\pmod4\), so \(q\)
is odd. If \(\lambda=1\), then \(q=0\); consequently
\(M_2\subseteq\gamma_3\mathcal F\) and \(M_2=(M_2)_3\).

\subsubsection{First substitution operators}
\label{nabmix:operators}

In the associated algebra over \(A_\nu\), put \(t=[X,Y]\).
Let the Euler derivation be \(\mathcal E(X)=X\),
\(\mathcal E(Y)=Y\), and let
\(\delta_0(X)=X^2\), \(\delta_0(Y)=Y^2\).
The first term of \(\Phi_c-1\) raises value by one and is
\begin{equation}
 \delta_c=\varpi\mathcal E+\delta_0,
 \label{nabmix:c-operator}
\end{equation}
because \((1+X)^{-1}-(1+X)\) starts with \(-2X+X^2\).
For \(\lambda\equiv5\pmod8\), the value-three terms of
\((1+X)^\lambda-(1+X)\) are \(\varpi^2X+\varpi X^2\):
\[
 v_2(\lambda-1)=2,\qquad
 v_2\binom\lambda2=1,
\]
\(\binom\lambda3\) is even, and the subsequent terms have word degree
at least four. Equation \eqref{nabmix:quadratic-coefficient} gives the
extra \(Y\)-term \([Y,t]\). Hence the first term of \(\Phi_h-1\)
raises value by two and is
\begin{equation}
 \delta_h=\varpi\delta_c+D_t
 =\varpi^2\mathcal E+\varpi\delta_0+D_t.
 \label{nabmix:h-operator}
\end{equation}
Direct calculation on \(X,Y\) gives
\begin{equation}
 [D_\psi,D_\varphi]=D_{\{\psi,\varphi\}},\qquad
 [\delta_0,D_\psi]=D_{\delta_0\psi}.
 \label{nabmix:derivation-identities}
\end{equation}
For the second identity, the extra \(Y\)-terms cancel because, in
characteristic two,
\[
 [Y^2,\psi]=Y[Y,\psi]+[Y,\psi]Y.
\]
Also
\begin{equation}
 \delta_0t=\sigma_3,\qquad \delta_0\sigma_3=0.
 \label{nabmix:delta0-sigma}
\end{equation}
Indeed, the latter expression is
\[
 [X^2+Y^2,t]+[X+Y,[X+Y,t]]
 =[X^2+Y^2+(X+Y)^2,t]=[t,t]=0.
\]

The map \(\psi\mapsto D_\psi\) is injective on ordinary Lie
polynomials of weight at least two, and on their \(A_\nu\)-multiples.
If \([Y,\psi]=0\), its associative series is a series in \(Y\) alone.
Indeed, commuting coefficients can be shifted from a word with a
leading \(Y\) to one with a trailing \(Y\). A word containing another
letter eventually reaches a boundary with no leading \(Y\), forcing
its coefficient to vanish. The ordinary free Lie algebra in one letter
has no component of degree at least two. This proves injectivity.

Filtered substitutions satisfy the ordinary first-commutator rule:
if \(\alpha-1\) and \(\beta-1\) raise value by \(r,s\), the first
operator of \(\alpha\beta\alpha^{-1}\beta^{-1}\) in degree \(r+s\)
is the commutator of their first operators. This follows by expanding
the four factors in the complete filtered operator algebra.
Therefore
\[
 \zeta_3=[c,h]
\]
has \(f\)-value three and first form \(\sigma_3\), since
\begin{equation}
 [\delta_c,\delta_h]=[\delta_c,D_t]=D_{\sigma_3}.
 \label{nabmix:cubic-seed}
\end{equation}
The injectivity just proved excludes a smaller nonzero \(f\)-term
invisible in the automorphism.

\subsubsection{The corrected recursion}
\label{nabmix:recursion}

For odd \(n\ge3\), put \(\eta_n=\delta_0\sigma_n\). It is an
ordinary Lie polynomial of weight \(n+1\) in earlier odd \(\sigma\)'s.
To prove this, let \(T=\{t,-\}\). The identities above imply that
\(\delta_0\) is a derivation of the Ihara bracket: substitute
\[
 \delta_0D_\psi\varphi
 =D_\psi\delta_0\varphi+D_{\delta_0\psi}\varphi
\]
in the defining bracket formula. It follows that
\begin{equation}
 \eta_3=0,\qquad
 \eta_{n+2}=\{\sigma_3,\sigma_n\}+T\eta_n.
 \label{nabmix:eta-recursion}
\end{equation}
The operator \(T\) is the inner derivation for the Ihara bracket and
\(T\sigma_j=\sigma_{j+2}\). Expanding
\(\delta_0T^{m-1}\sigma_3\) expresses \(\eta_{2m+1}\) in brackets of
\(\sigma_{2a+1},\sigma_{2b+1}\), with \(a,b\ge1\) and \(a+b=m\).
Both indices are strictly smaller. This proves the assertion and gives
a finite recursive expression. In particular,
\[
 \eta_3=\eta_5=0,\qquad \eta_7=\{\sigma_3,\sigma_5\}.
\]

Suppose \(\zeta_j\) for odd \(j\le n\) have first forms \(\sigma_j\)
in values \(j\). Choose a fixed expression for \(\eta_n\) in earlier
\(\sigma\)'s and translate it into a group word \(W_n\) in earlier
\(\zeta\)'s: brackets become group commutators, sums become products,
and the coefficients are zero or one. Then \(W_n\) has value at least
\(n+1\) and first form \(\eta_n\). Choose \(W_n=1\) if \(\eta_n=0\).
Define
\begin{equation}
 \zeta_{n+2}=[h,\zeta_n]\zeta_n^{-4}W_n^{-2}.
 \label{nabmix:corrected-recursion}
\end{equation}
Equations \eqref{nabmix:c-operator}--\eqref{nabmix:derivation-identities}
give the first form of \([h,\zeta_n]\) in value \(n+2\) as
\begin{equation}
 \varpi^2\sigma_n+\varpi\eta_n+\sigma_{n+2},
 \label{nabmix:uncorrected-initial}
\end{equation}
because \(\mathcal E\sigma_n=n\sigma_n=\sigma_n\) in characteristic
two. The two correction terms have first forms \(\varpi^2\sigma_n\)
and \(\varpi\eta_n\). The remaining form is exactly
\(\sigma_{n+2}\), which is nonzero by Thomas Willwacher's free-generation
theorem \cite[Theorem~1.3]{C5AWillwacher2026}. This proves the recursion
at every odd index. Each \(\zeta_j\) lies in \(M_2\), is a word in
\(c,h\), has \(\nu(\zeta_j)=j\), and therefore tends to one.

\subsection{Freeness and the exact marked free product}
\label{nabmix:marked-product}

\subsubsection{The multiplier kernel}
\label{nabmix:kernel-free}

Let \(\mathcal U\) be free pro-two on the convergent sequence
\(u_3,u_5,\ldots\) with weights \(3,5,\ldots\), as in
\S\ref{nabmix:weighted-free}. Send \(u_j\mapsto\zeta_j\). This is a
continuous filtration-preserving map \(\theta:\mathcal U\to M_2\)
whose initial map is
\begin{equation}
 \begin{split}
 A_\nu\otimes_{\mathbf F_2}
 \operatorname{Lie}_{\mathbf F_2}(u_3,u_5,\ldots)
 &\longrightarrow A_\nu\otimes_{\mathbf F_2}
 \mathfrak{grt}(\mathbf F_2),\\
 u_j&\longmapsto\sigma_j.
 \end{split}
 \label{nabmix:free-graded-map}
\end{equation}
Willwacher's theorem makes this an isomorphism of the indicated ordinary
Lie algebras with \(A_\nu\)-coefficients
\cite[Theorem~1.3]{C5AWillwacher2026}. Every actual first form in \(M_2\)
lies there by \eqref{nabmix:first-form-inclusion}; every such form is
realized by brackets and powers of two in the \(\zeta_j\), using
\eqref{nabmix:ihara-initial} and \eqref{nabmix:corrected-recursion}.

If a nontrivial \(u\) lies in \(\ker\theta\), choose its finite first
value. Its nonzero initial form maps to a nonzero form under
\eqref{nabmix:free-graded-map}, a contradiction. Thus \(\theta\) is
injective. For any \(m\in M_2\), choose a word in the \(\zeta_j\) and
their powers with its first form, divide it out, and repeat at the next
nonzero value. At each value only finitely many generators and brackets
occur. The correcting words tend to one. Their partial products lie in
the compact closed image \(\theta(\mathcal U)\) and converge to \(m\),
since the remainders tend to one. Thus \(\theta\) is surjective.
Consequently \(M_2\) is free pro-two on the convergent sequence
\(\zeta_3,\zeta_5,\ldots\). This is an integral correction argument;
no rank-only argument or unproved saturation assertion is used.

\subsubsection{Surjectivity of the marked map}
\label{nabmix:marked-surjectivity}

Let \(U_h\) be the closed subgroup generated by \(c,h\). It contains
all \(\zeta_j\), and hence \(M_2\). The unit
\(\lambda(h)\in5+8\mathbf Z_2\) topologically generates
\(1+4\mathbf Z_2\), since
\[
 v_2\bigl(\lambda(h)^{2^r}-1\bigr)=r+2
\]
by induction using \((v-1)(v+1)\). Its powers have full order in every
finite quotient, and compactness gives an isomorphism
\(\mathbf Z_2\to1+4\mathbf Z_2\). Since \(\lambda(c)=-1\) and
\[
 \mathbf Z_2^\times=\{\pm1\}\times(1+4\mathbf Z_2),
\]
we have \(\lambda(U_h)=\mathbf Z_2^\times\). Any \(g\in J_2\) has
the same multiplier as an element of \(U_h\), and their quotient is in
\(M_2\subseteq U_h\). Thus \(U_h=J_2\).

Because \(J_2\) is pro-two and \(c\) has order exactly two, the marked
map
\begin{equation}
 \varphi:\mathcal P_h=C_2*_{\mathrm{pro}\text{-}2}\mathbf Z_2
 \longrightarrow J_2,\qquad C\longmapsto c,\quad H_0\longmapsto h
 \label{nabmix:marked-map}
\end{equation}
exists and is surjective. The source letter \(H_0\) is distinct from
the closed subgroup \(U_h\).

\subsubsection{A convergent basis of the source commutator kernel}
\label{nabmix:source-kernel}

The group \(\mathcal P_h\) has the model
\[
 F_{\mathrm{pro}\text{-}2}(H_0,V)\rtimes C_2,
\]
where \(C\) swaps \(H_0,V\). Its universal property is immediate:
an involution \(C'\) and any element \(H'\) in a pro-two group determine
\(V\mapsto C'H'C'\), which respects the swapping action. The index-two
subgroup \(\mathcal E_h\) is therefore free on \(H_0,V\), or on
\(H_0,A_0\), where
\[
 A_0=VH_0^{-1}=[C,H_0].
\]
The abelianization of \(\mathcal P_h\) is \(C_2\times\mathbf Z_2\).
Its commutator kernel \(\mathcal K_h\) is the kernel of
\(\mathcal E_h\to\mathbf Z_2\), with \(H_0\mapsto1\) and
\(A_0\mapsto0\) in additive notation.

Define \(A_{j+1}=[H_0,A_j]\). Then \(\mathcal K_h\) is free on the
convergent sequence \(A_j\). For a direct proof, form the free group
\(\mathcal U_A\) on a convergent sequence \(A_j\) with weights
\(2j+3\), and define
\[
 \alpha(A_j)=A_{j+1}A_j.
\]
In the weighted associative algebra, \(\alpha-1\) raises value by at
least two. It has identity initial map, hence induces an injection and
therefore a bijection on every finite filtered group quotient. Thus
\(\alpha\) is an automorphism. Also \(\alpha^{2^r}-1\) raises value
by at least \(r+2\): expand \((1+N)^{2^r}\) with \(N=\alpha-1\),
and use
\begin{equation}
 v_2\binom{2^r}{j}+2j\ge r+2.
 \label{nabmix:binomial-bound}
\end{equation}
This follows from
\(v_2\binom{2^r}{j}\ge r-v_2(j)\), including the endpoint.
Consequently \(\alpha\) extends to a continuous \(\mathbf Z_2\)-action.
Form \(\mathcal U_A\rtimes_\alpha\mathbf Z_2\), with generator \(H_0\).

This semidirect product is free pro-two on \(H_0,A_0\). Given arbitrary
\(b,d\) in a pro-two group, put \(d_0=d\) and
\(d_{j+1}=[b,d_j]\). This sequence tends to one: it is eventually
trivial in every finite nilpotent two-group quotient. Thus
\(A_j\mapsto d_j\) defines a continuous map from \(\mathcal U_A\),
and \(\alpha\) makes it equivariant for conjugation by \(b\). It extends
to the semidirect product. Conversely, \(H_0,A_0\) generate the product,
since their iterated commutators give all \(A_j\). This is the universal
property of the free pro-two group on two generators, and identifies
\(\mathcal U_A\) with \(\mathcal K_h\).

\subsubsection{The corrected words are also a basis in the source}
\label{nabmix:source-triangular}

Run the literal recursion \eqref{nabmix:corrected-recursion} in
\(\mathcal P_h\), putting
\[
 Z_3=A_0,\qquad
 Z_{n+2}=[H_0,Z_n]Z_n^{-4}W_n^{-2},
\]
with the same formal choices of \(W_n\). Their images under \(\varphi\)
are \(\zeta_j\). In the weighted filtration of \(\mathcal U_A\),
\([H_0,u]=\alpha(u)u^{-1}\) raises value by at least two, fourth powers
raise it by two, and \(W_n\) has value at least \(n+1\). Thus \(Z_j\)
has value at least \(j\), and the sequence converges in the source
independently of its image.

Moreover,
\begin{equation}
 Z_{2j+3}=L_jA_jR_j,
 \label{nabmix:triangular-words}
\end{equation}
where \(L_j,R_j\) use only \(A_0,\ldots,A_{j-1}\). This is a literal
triangular word assertion. It holds initially. Applying \(\alpha\) to
such a word introduces \(A_{j+1}\) exactly once, through
\(\alpha(A_j)=A_{j+1}A_j\); all other factors, the commutator inverse
and the two corrections use indices at most \(j\). This proves the
induction. Hence the first \(j+1\) corrected words generate the same
subgroup as \(A_0,\ldots,A_j\), by successively solving for \(A_j\).

The endomorphism \(\mathcal U_A\to\mathcal U_A\) sending
\(A_j\mapsto Z_{2j+3}\) is continuous and preserves the weighted
filtration. It is surjective because its closed image contains every
\(A_j\). It induces a surjection, and therefore a bijection, on every
finite weighted quotient. Its kernel lies in the intersection of the
filtration groups, so is trivial. Thus the \(Z_j\) are a free convergent
basis of \(\mathcal K_h\).

The map induced by \(\lambda\circ\varphi\) on
\(\mathcal P_h^{\mathrm{ab}}=C_2\times\mathbf Z_2\) is an isomorphism
onto \(\mathbf Z_2^\times\) by the unit calculation. Its kernel in
\(\mathcal P_h\) is \(\mathcal K_h\). The restriction
\(\varphi|_{\mathcal K_h}\) maps the free basis \(Z_j\) to the free
basis \(\zeta_j\) of \(M_2\), and is an isomorphism by
\S\ref{nabmix:kernel-free}. Therefore \(\ker\varphi=1\).
This proves the exact marked isomorphism \eqref{nabmix:marked-map} for
every \(h\) in the prescribed residue class. The multiplier is the
universal profinite abelianization followed by the displayed unit
identification, and its kernel is the free pro-two group already
constructed. Every continuous bijection here has continuous inverse,
because its source is compact and its target Hausdorff. This proves all
clauses of the original group assertion.

\subsection{The specified arithmetic map}
\label{nabmix:arithmetic}

\subsubsection{Inner normalized actions are trivial}
\label{nabmix:inner-trivial}

The centralizer of \(x\) in \(\mathcal F\) is
\(\langle x\rangle\simeq\mathbf Z_2\), and similarly for \(y\).
Indeed, a Magnus series commuting with \(X\) is a series in \(X\)
alone, by the word-coefficient centralizer argument. Retracting
\(y\mapsto1\) leaves it unchanged. Magnus injectivity says that the
original group element equals its retraction, and hence is in
\(\langle x\rangle\). This proves the group centralizer claim.

If an original pair acts by \(\operatorname{Ad}(u)\), its action on
\(\mathcal F^{\mathrm{ab}}\) is both the scalar \(\lambda\) and the
identity, so \(\lambda=1\). Since \(x\) is fixed, \(u=x^a\).
The equation
\[
 f^{-1}yf=x^ayx^{-a}
\]
says \(fx^a\in\langle y\rangle\). Abelianizing and using
\(f\in[\mathcal F,\mathcal F]\) gives \((a,0)=(0,b)\). Thus
\(a=b=0\) and \(f=1\): an inner original normalized action is the identity.

The same argument proves that \(J_2\to\operatorname{Aut}(\mathcal F)\)
is injective. Equal actions first give equal multipliers; then the
quotient of conjugating elements centralizes \(y^\lambda\), whose
centralizer equals that of \(y\), since \(\lambda\) is a unit.
Zero abelianization forces this quotient to be one. Compactness makes
the injection a homeomorphism onto its image. The original fundamental-group
action on finite characteristic quotients is continuous, so the specified
\(\iota_2\) is continuous in the original pair topology as well.

\subsubsection{Good reduction, inner inertia, and normalization}
\label{nabmix:inertia}

The trait used here lies inside the original algebraic closure of
\(\mathbf Q\). This keeps its geometric generic fiber equal to the
curve defining the original \(\mathcal F\), without a comparison with an
algebraically closed completion.

Choose a prime above an odd \(\ell\) in \(\overline{\mathbf Q}\),
and let \(\mathcal R_\ell\) be the corresponding strict henselization
of \(\mathbf Z_{(\ell)}\), inside \(\overline{\mathbf Q}\).
Its geometric generic point is \(\operatorname{Spec}\overline{\mathbf Q}\).
The subgroup acting on this point over the strict henselian fraction
field is the corresponding inertia subgroup \(I_\ell\). This is the
usual local definition: henselization fixes the decomposition group,
and strict henselization additionally kills finite étale
residue extensions. Equivalently, the subgroup is described by its action
on all unramified local finite extensions. No passage to an algebraically
closed completion is needed.

The pair
\((\mathbf P^1_{\mathcal R_\ell},\{0,1,\infty\})\) is smooth proper
with three disjoint relative normal-crossings sections. Let
\(g:U\to\operatorname{Spec}\mathcal R_\ell\) denote the open family.
For any finite constant two-group \(C\), the coefficient sheaf is tame
and its order is prime to the residual characteristic. The
corollary of Alexandre Grothendieck and Mich\`ele Raynaud,
SGA~1 XIII.2.9, makes \(R^1g_*C\) locally constant constructible
\cite[Expos\'e XIII, Corollary~2.9 and the setup of 2.10]{C5ASGA1}.
Its cohomological properness, interpreted by their
group-sheaf torsor-stack definition and geometric-stalk clause
\cite[Expos\'e XIII, 1.1--1.3, 1.3.1, 1.5(d)]{C5ASGA1},
identifies the geometric generic fiber with
\begin{equation}
 H^1_{\text{ét}}
 \bigl(\mathbf P^1_{\overline{\mathbf Q}}
       \setminus\{0,1,\infty\},C\bigr).
 \label{nabmix:torsor-fiber}
\end{equation}
The direct image is along \(g\), in agreement with
XIII.2.10, resolving the source's \(f/g\) mismatch.

A finite locally constant sheaf on a strictly henselian local trait has
trivial monodromy, since its finite étale covers split.
Thus inertia acts trivially on \eqref{nabmix:torsor-fiber}. By the
defining classification of torsors and the fundamental group, using the
specified tangential fiber functor, this set is
\[
 \operatorname{Hom}_{\mathrm{cont}}(\mathcal F,C)/C.
\]
Quotienting by \(C\)-conjugation removes the choice of trivialization
of a torsor's fiber. For an inertia element \(\tau\), its original
automorphism \(\alpha\) therefore fixes every such conjugacy class of
finite quotient homomorphisms.

To obtain an inner action on \(\mathcal F\), let \(N\) run through its
finite-index characteristic subgroups. These are cofinal: a finitely
generated profinite group has finitely many open subgroups of bounded
index, since the corresponding permutation homomorphisms have finitely
many possible generator images. Intersecting all automorphic images
therefore produces a characteristic subgroup in any given open subgroup.
Set \(C=\mathcal F/N\). Since the quotient \(q_N\) is fixed up to
conjugation, there is \(u_N\in\mathcal F/N\) with
\[
 q_N\alpha=\operatorname{Ad}(u_N)q_N.
\]
The set of \(u\in\mathcal F\) satisfying this equation modulo \(N\)
is nonempty and closed. These sets have the finite-intersection property,
by replacing finitely many \(N\)'s with their intersection. Compactness
gives a single \(u\) with \(\alpha=\operatorname{Ad}(u)\) on
\(\mathcal F\). Section~\ref{nabmix:inner-trivial} now forces
\(\iota_2(\tau)=1\).

Thus the specified based map kills every odd-prime inertia subgroup.
The argument first uses the outer information supplied by good reduction,
then the actual original normalization \(f\in[\mathcal F,\mathcal F]\).
It assumes no unproved special property of a chosen tangential section.

Since \(J_2\) is pro-two, every finite quotient of the given
\(\iota_2\) corresponds to a finite Galois two-extension unramified
outside \(2\) and infinity. By the defining maximality of
\(\mathbf Q(2)\), all these finite maps factor through
\(\operatorname{Gal}(\mathbf Q(2)/\mathbf Q)\). Their inverse limit
gives a unique continuous factor of the specified map,
\begin{equation}
 \overline\iota_2:
 \operatorname{Gal}(\mathbf Q(2)/\mathbf Q)\longrightarrow J_2.
 \label{nabmix:arithmetic-map}
\end{equation}

\subsubsection{Surjectivity, Neumann's abstract input, and Hopficity}
\label{nabmix:arithmetic-surjectivity}

The cyclotomic tower \(\mathbf Q(\mu_{2^r})\) lies in \(\mathbf Q(2)\).
Its Galois group is \((\mathbf Z/2^r\mathbf Z)^\times\), a two-group.
The degree calculation follows from Eisenstein at two after replacing
\(T\) by \(T+1\) in \(T^{2^{r-1}}+1\); all corresponding power
automorphisms occur. It is unramified at odd primes because
\(T^{2^r}-1\) has invertible derivative at its roots there, so its root
algebra and splitting extensions are étale at those primes.
Equivalently, its discriminant has only the prime factor two. Compactness
applied to the finite levels yields a surjective cyclotomic character
\[
 \operatorname{Gal}(\mathbf Q(2)/\mathbf Q)
 \longrightarrow\mathbf Z_2^\times.
\]
Choose \(g\) in this group with cyclotomic value \(5\pmod8\). Then
\(h=\overline\iota_2(g)\) has that multiplier, while the specified
complex conjugation maps to \(c\) by the original definition. The group
assertion already proved makes \(c,h\) topological generators of \(J_2\).
Thus \eqref{nabmix:arithmetic-map} is surjective.

Olaf Neumann's statement says only that the source of
\eqref{nabmix:arithmetic-map} is abstractly isomorphic, as a pro-two
group, to \(C_2*_{\mathrm{pro}\text{-}2}\mathbf Z_2\)
\cite[Theorem~3.7, p.~244]{C5ANeumann1977}. The group assertion identifies
the target with that group. Composing these identifications makes
\eqref{nabmix:arithmetic-map} a surjective continuous endomorphism of a
finitely generated profinite group.

Such an endomorphism \(\beta\) is injective. For every \(n\), let
\(L_n\) be the intersection of the finitely many open normal subgroups
of index at most \(n\). Surjectivity of \(\beta\) makes inverse image
preserve index and inject this finite set into itself. It thus permutes
the set, so
\[
 \beta^{-1}(L_n)=L_n.
\]
Hence \(\ker\beta\subseteq L_n\) for all \(n\), and the intersection
of the \(L_n\) is one. This proves injectivity.

No marking is inferred from Neumann: the actual generators were obtained
from the actual arithmetic map, and his theorem entered only after
surjectivity had been proved. Therefore \eqref{nabmix:arithmetic-map}
is an isomorphism for the specified map.

\emph{Post-comparison bibliographic clarification.}
In the separate canonical proof, the arithmetic faithfulness step uses its own quadratic-character
and epimorphism argument; the present alternative proof really does use
Neumann's abstract theorem at the point just indicated.

\subsection{Closure of the main proof's scope and topology}
\label{nabmix:main-closure}

The group treated throughout is the full original solution group of all
three equations. The construction applies to every \(h\) with
\(\lambda(h)\equiv5\pmod8\), without an arithmetic-image condition on
\(h\). It constructs actual multiplier-one elements, realizes all first
forms for the filtration adding coefficient valuation to word weight,
proves freeness and completeness, and proves injectivity of the exact
marked free-product map. The multiplier is identified with the universal
profinite abelianization.

For the specified arithmetic map, odd-prime inertia is first shown to
act by an inner automorphism using the allowed good-reduction statement
and finite torsor classes. Original normalization makes the based action
trivial. Pro-two finite quotients give the precise \(\mathbf Q(2)\)
factorization. Surjectivity uses the actual cyclotomic marking and complex
conjugation; injectivity uses only Neumann's abstract pro-two isomorphism
and the Hopfian argument proved above. All continuous bijections between
the compact groups used here are topological isomorphisms.

\subsection{Post-comparison supplement: the entire nonlinear pentagon}
\label{nabmix:post-pentagon}

This supplement was written after comparison with the other original
proof. It is logically separate from the preceding mixed-valuation proof.

\subsubsection{Why this calculation is separate}
\label{nabmix:post-separation}

The preceding proof derives the required infinitesimal pentagon directly
from the original cyclic sphere presentation. It does not need a nonlinear
equivalence with a four-strand group presentation. The canonical chapter
instead uses that full equivalence before its integral-symbol argument.
The calculation below verifies the exact group-word conversion in the
designated generator conventions. It checks the full
nonlinear relation and makes the order of its noncommuting factors
explicit.

The calculation uses the cyclic presentation and designated generator
correspondence, together with the explicit configuration-space
decomposition displayed below.

\paragraph{Proof of the complete nonlinear pentagon.}
\phantomsection\label{nabmix:proof-post-pentagon}

\subsubsection{A central-substitution identity}
\label{nabmix:post-central-substitution}

Let \(f\in[\mathcal F,\mathcal F]\), and let \(u,v,w\) lie in a
pro-two group, with \(w\) commuting with both \(u\) and \(v\). Then
\begin{equation}
 f(uw^r,vw^s)=f(u,v)\qquad(r,s\in\mathbf Z_2).
 \label{nabmix:post-central-identity}
\end{equation}
For a finite word, replacing the arguments introduces the central factor
\[
 w^{r e_x(f)+s e_y(f)},
\]
where \(e_x,e_y\) are exponent sums. Both vanish on the closed
commutator subgroup. The identity for pro-two words follows by continuity
from finite words. Only \(0,1,-1\) are needed as exponents below.
The identity does not commute any noncentral values of \(f\) with one
another.

\subsubsection{The five designated sphere generators}
\label{nabmix:post-five-generators}

Use
\[
 a=x_{12},\quad b=x_{23},\quad c_0=x_{34},\quad
 d=x_{45},\quad e=x_{51}.
\]
The given cyclic presentation supplies
\begin{equation}
 [a,c_0]=[c_0,e]=[a,d]=[b,d]=[b,e]=1.
 \label{nabmix:post-commutations}
\end{equation}
The specified correspondence is
\begin{equation}
 d=ax_{13}b,\qquad e=bx_{24}c_0.
 \label{nabmix:post-correspondence}
\end{equation}
Consequently the arguments in the four-strand pentagon satisfy, after
projection to the sphere group, the identities below. For clarity, the
entire four-strand equation under discussion is
\begin{equation}
 \begin{split}
 f(x_{12},x_{23}x_{24})f(x_{13}x_{23},x_{34})
 ={}&f(x_{23},x_{34})\\
 &\cdot f(x_{12}x_{13},x_{24}x_{34})f(x_{12},x_{23}).
 \end{split}
 \label{nabmix:post-four-strand-equation}
\end{equation}
The exact argument identities are
\begin{equation}
 \begin{gathered}
 bx_{24}=ec_0^{-1},\qquad x_{13}b=a^{-1}d,\\
 ax_{13}=db^{-1},\qquad x_{24}c_0=b^{-1}e.
 \end{gathered}
 \label{nabmix:post-arguments}
\end{equation}
Applying \eqref{nabmix:post-central-identity} with the commuting elements
in \eqref{nabmix:post-commutations}, the four-strand equation becomes
exactly
\begin{equation}
 f(a,e)f(d,c_0)=f(b,c_0)f(d,e)f(a,b).
 \label{nabmix:post-five-values}
\end{equation}
For example, \(c_0\) commutes with \(a,e\), so
\(f(a,ec_0^{-1})=f(a,e)\). Similarly, \(a\) may be removed from the
first argument of \(f(a^{-1}d,c_0)\), and \(b^{-1}\) from both
arguments of \(f(db^{-1},b^{-1}e)\). These are central substitutions;
they do not commute the five \(f\)-values.

Now assume the original two-cycle identity, and write
\[
 U=f(a,e),\quad V=f(d,c_0),\quad
 R=f(a,b),\quad S=f(b,c_0),\quad T=f(d,e).
\]
The original cyclic sphere pentagon is
\[
 RV^{-1}U^{-1}ST=1.
\]
Multiplying in that order gives \(UV=STR\), namely
\eqref{nabmix:post-five-values}. Each step is reversible. Thus the
entire cyclic group relation, together with the two-cycle relation and
the original commutator normalization, is equivalent to the projected
four-strand relation. This conversion needs no hexagon or multiplier
assumption.

\subsubsection{Lifting the equation to the full four-strand group}
\label{nabmix:post-four-strand-lift}

Consider the explicit configuration-space map
\[
 (a_1,a_2,a_3,a_4)\longmapsto
 \left(a_1,a_2-a_1,
       \frac{a_3-a_1}{a_2-a_1},
       \frac{a_4-a_1}{a_2-a_1}\right).
\]
Its inverse is
\[
 (a,b,u,v)\longmapsto(a,a+b,a+bu,a+bv).
\]
In the stipulated ordered-point convention it identifies the configuration
space with \(\mathbf C\times\mathbf C^\times\times M_{0,5}\).
On fundamental groups this gives the direct product with central first
factor
\[
 P_4\simeq\mathbf Z\times\Gamma_{0,5},
\]
where the central factor is the scaling loop. Correspondingly,
\begin{equation}
 P_4^{(2)}\simeq\mathbf Z_2\times\Gamma_{0,5}^{(2)}.
 \label{nabmix:post-central-product}
\end{equation}
Compatibility of the generator correspondence is exactly
\eqref{nabmix:post-correspondence}, already part of the specified
normalization. Completion preserves the direct product by its universal
property: maps of two commuting factors to any finite two-group extend
uniquely from their pro-two completions.

Every value of \(f\in[\mathcal F,\mathcal F]\) lies in the closed
commutator subgroup of the target group. Thus the discrepancy between
the two sides of the four-strand pentagon lies in
\([P_4^{(2)},P_4^{(2)}]\). By \eqref{nabmix:post-central-product},
projection to the sphere factor is injective on that subgroup: the
central \(\mathbf Z_2\) factor has zero commutator component.
The projected discrepancy vanishes if and only if the original
discrepancy vanishes. This lifts the reversible conversion to the
full four-strand equation.

This checks the full four-strand pentagon in the present conventions.

\subsubsection{Arithmetic exposition clarification}
\label{nabmix:post-arithmetic-clarification}

The arithmetic proof above uses the strict
henselization of \(\mathbf Z_{(\ell)}\), which keeps the geometric generic
point equal to the original \(\operatorname{Spec}\overline{\mathbf Q}\).
The stated SGA definition interface supplies the torsor-stack
geometric-stalk interpretation; finite characteristic quotients and
compactness produce a single inner automorphism. Original normalization
then removes the inner ambiguity.

The canonical chapter's shorter phrase concerning a strict henselian
trait and outer inertia can be read through this argument. For an
explicitly bounded formulation, one may use the strict henselization
of \(\mathbf Z_{(\ell)}\) as the local base and speak only of finite
two-group torsors, which suffice for the conclusion. This avoids an
unstated identification with an algebraically closed completion, and
distinguishes covers of prime-to-\(\ell\) degree from covers with
prime-to-\(\ell\) monodromy. This is an optional exposition clarification,
not a necessary new arithmetic theorem.
\space
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\grt}{\mathfrak{grt}}
\providecommand{\ad}{\operatorname{ad}}

\section{The integral graded Lie algebra and its depth-one coefficient ideals}
\label{sec:aq-protwo-depth-one}

The actual integral generators of
Section~\ref{sec:aq-protwo-image} determine the entire graded
Lie algebra and its exact depth-one coefficient ideals.
This section proves the graded statement of the
AI-produced pro-two paper \cite{C5AProTwoGT2026}.
The factorial calculation uses the classical Stirling identity,
and a complete alternative uses Mahler's interpolation theorem.

\subsection{Integral generators and leading symbols}
\label{subsec:aq-c-integral-input}

Let $P$ be free pro-$2$ on $x,y$. Use the Magnus coordinates
$x=1+S$, $y=1+T$ and the group commutator
$[a,b]=aba^{-1}b^{-1}$. Let $J_2$ be the normalized pro-$2$
Grothendieck--Teichm\"uller group, with
\begin{equation}\label{eq:aq-c-normalized-law}
 A_{u,f}(x)=x^u,\qquad A_{u,f}(y)=f^{-1}y^u f,
 \qquad (u,f)(v,g)=(uv,fA_{u,f}(g)).
\end{equation}
Here $f$ belongs to the closed commutator subgroup of $P$.
Write $M_2=\ker\lambda$, where $\lambda(u,f)=u$.
For $g=(1,f)\in M_2$, the filtration condition
$g\in\mathcal F^nM_2$ means $f-1\in(S,T)^n$.

The Ihara bracket is
\begin{equation}\label{eq:aq-c-ihara}
 \{A,B\}=[A,B]+D_A(B)-D_B(A),\qquad
 D_A(S)=0,\quad D_A(T)=[T,A].
\end{equation}
Set
\[
 \mathcal L_n=\grt(\Q_2)_n\cap\Lie_{\Z_2}(S,T)_n,
 \qquad \mathcal L=\bigoplus_{n\geq3}\mathcal L_n.
\]
The definitions and bracket are those already checked against
Willwacher's characteristic-two theorem
\cite[definitions (1)--(6) and Theorem 1.3]{C5AWillwacher2026}.
The pieces below degree three vanish. In degree one,
antisymmetry gives $A=a(S-T)$, and its infinitesimal pentagon
reduces to $a(t_{34}-t_{12})=0$, hence $a=0$. In degree two,
$A=a[S,T]$ and the three-cycle identity gives $3a[S,T]=0$,
again forcing $a=0$ over $\Q_2$.

Fix $h=(t,f_h)\in J_2$ with $t\equiv5\pmod8$ and put
$c=(-1,1)$. Lemmas~\ref{lem:aq-protwo-integral-symbol} and
\ref{lem:aq-protwo-cubic-seed}, together with
Propositions~\ref{prop:aq-protwo-integral-generation} and
\ref{prop:aq-protwo-multiplier-kernel-free}, give the following facts:
\begin{enumerate}
\item The symbol map
$\mathcal F^nM_2/\mathcal F^{n+1}M_2\to\mathcal L_n$
is additive and injective. The group commutator induces the
Ihara bracket on symbols.
\item There are actual elements $z_n\in\mathcal F^nM_2$ for
odd $n\geq3$, starting with $z_3=[c,h]$. Write $P_n\in\mathcal L_n$
for their homogeneous symbols. For every weight, the symbols of
the Hall commutators in the $z_n$ form a $\Z_2$-basis of the
corresponding $\mathcal L_n$.
\item The construction is
\begin{equation}\label{eq:aq-c-integral-correction-input}
 z_{n+2}=h z_n h^{-1}z_n^{-t^n}\,\eta_n,
 \qquad \eta_n=\prod_i w_{n,i}^{2a_{n,i}},
 \qquad a_{n,i}\in\Z_2.
\end{equation}
Each $w_{n,i}$ is a proper Hall group commutator in the already
constructed elements, of total weight $n+1$. In particular
$w_{n,i}\in[M_2,M_2]$. The product is finite in each weight.
\item The $z_n$ converge to the identity. The group $M_2$ is free
pro-$2$ on this convergent sequence.
\end{enumerate}
The integral Hall bases in the second item follow from
Willwacher's characteristic-two theorem, saturation, and the
actual group lifts in the preceding integral-generation argument.

\subsection{Depth-one coordinates of the actual normalized pairs}
\label{subsec:aq-c-cocycles}

Work over $\Q_2$ in exponential variables
$X=\log(1+S)$ and $Y=\log(1+T)$. The depth of an associative
monomial is its number of occurrences of $Y$; write $\mathcal I$
for the two-sided ideal generated by $Y$. The quotient by
$\mathcal I^2$ retains terms of depth at most one. All formal
series operations below are in the degree-complete algebra, so
each coefficient uses only finitely many input coefficients.

For $f\in\overline{[P,P]}$, the specialization at $Y=0$ is the
identity. Its logarithm therefore has no depth-zero term and,
being primitive, is a Lie series. This also follows directly by
approximating $f$ by ordinary group words: their logarithms have
Lie homogeneous components by the Baker--Campbell--Hausdorff
formula, and each finite-dimensional homogeneous Lie subspace
over $\Q_2$ is closed under the coefficient limits in question.
There are unique coefficients
$\kappa^{\mathrm{d1}}_m(f)\in\Q_2$, for $m\geq2$, such that
\begin{equation}\label{eq:aq-c-kappa-definition}
 \log f(e^X,e^Y)
 \equiv\sum_{m\geq2}\kappa^{\mathrm{d1}}_m(f)\ad_X^{m-1}(Y)
 \pmod{\mathcal I^2}.
\end{equation}
There is no degree-one term because $f$ has trivial abelianization.
The depth-one component of the free Lie algebra in total degree
$m$ is spanned by $\ad_X^{m-1}(Y)$: a depth-zero Lie word is a
multiple of $X$, and induction on brackets gives the claim.
The coefficient of $X^{m-1}Y$ in this displayed Lie word is one,
which also proves uniqueness. Each $\kappa^{\mathrm{d1}}_m$ is continuous,
since it is a rational polynomial in finitely many Magnus
coefficients. For a normalized pair $g=(u,f)$, write
$\kappa^{\mathrm{d1}}_m(g)=\kappa^{\mathrm{d1}}_m(f)$.
The superscript explicitly denotes this logarithmic depth-one
coordinate; no Soul\'e normalization is part of its definition.

\begin{lemma}[The depth-one cocycle]
\label{lem:aq-c-depth-one-cocycle}
For normalized pairs $a,b$ and $m\geq2$,
\begin{equation}\label{eq:aq-c-depth-one-cocycle}
 \kappa^{\mathrm{d1}}_m(ab)=\kappa^{\mathrm{d1}}_m(a)+\lambda(a)^m\kappa^{\mathrm{d1}}_m(b).
\end{equation}
Consequently $\kappa^{\mathrm{d1}}_m$ restricts to a continuous additive
homomorphism on $M_2$ and vanishes on
$\overline{[M_2,M_2]}$. For $u\in M_2$ and $a\in\Z_2$,
\begin{equation}\label{eq:aq-c-depth-one-conjugation}
 \kappa^{\mathrm{d1}}_m(huh^{-1})=t^m\kappa^{\mathrm{d1}}_m(u),\qquad
 \kappa^{\mathrm{d1}}_m(u^a)=a\kappa^{\mathrm{d1}}_m(u).
\end{equation}
Moreover
\begin{equation}\label{eq:aq-c-depth-one-seed}
 \kappa^{\mathrm{d1}}_m([c,h])=\bigl((-1)^m-1\bigr)\kappa^{\mathrm{d1}}_m(h).
\end{equation}
\end{lemma}
\sourcecredit{The source interfaces for this section are \citet[definitions (1)--(6) and Theorem 1.3]{C5AWillwacher2026}. The local argument gives the stated consequence.}

\begin{proof}\proofanchor{lem:aq-c-depth-one-cocycle:proof}
In exponential coordinates $A_{u,f}$ sends $X$ to $uX$ and $Y$
to $e^{-\ad(\log f)}(uY)$. Since $\log f$ has depth at least
one, the latter equals $uY$ modulo $\mathcal I^2$. Thus the
action on a depth-one homogeneous Lie term of degree $m$ is
multiplication by $u^m$.

The logarithms of both conjugators in the product law
\eqref{eq:aq-c-normalized-law} have depth at least one. All
commutator terms in the Baker--Campbell--Hausdorff expression
have depth at least two. Modulo $\mathcal I^2$, the product
therefore adds the first logarithm to the image of the second.
This proves \eqref{eq:aq-c-depth-one-cocycle}.

Its restriction to $M_2$ is additive. Continuity implies
vanishing on the closed commutator subgroup and extends the
integer-power formula to $\Z_2$-powers. Applying the cocycle
formula to $huh^{-1}$ gives the first identity in
\eqref{eq:aq-c-depth-one-conjugation}, because the two terms
involving $\kappa^{\mathrm{d1}}_m(h)$ cancel. Finally $\kappa^{\mathrm{d1}}_m(c)=0$ and
$\lambda(c)=-1$. Applying the same formula to
$chc^{-1}h^{-1}$ gives
\eqref{eq:aq-c-depth-one-seed}.
\end{proof}

\subsection{Integrality gives the exact factorial denominator}
\label{subsec:aq-c-factorial}

Let $q_j(f)$ be the coefficient of the single associative word
$S^jT$ in the integral Magnus series of $f-1$, and define
\[
 q_f(S)=\sum_{j\geq1}q_j(f)S^j\in S\Z_2[[S]].
\]
This extraction retains words with the unique occurrence of
$T$ at the right end. It is not the full depth-one series,
which can also contain words $S^aTS^b$ with $b>0$.

\begin{lemma}[Exact factorial valuation]
\label{lem:aq-c-factorial-valuation}
For $m\geq2$ one has
\begin{equation}\label{eq:aq-c-factorial-identity}
 (m-1)!\,\kappa^{\mathrm{d1}}_m(f)
 =\sum_{j=1}^{m-1}q_j(f)\,j!
             \left\{\begin{matrix}m-1\\j\end{matrix}\right\},
\end{equation}
where the braces denote Stirling numbers of the second kind.
If $q_1(f)$ is odd, then
\begin{equation}\label{eq:aq-c-factorial-valuation}
 v_2\bigl(\kappa^{\mathrm{d1}}_m(f)\bigr)=-v_2((m-1)!).
\end{equation}
In particular the asserted equality holds for $f=f_h$.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[\S26.8, equations (26.8.6) and (26.8.12)]{C5ADLMFStirling2026}.}

\begin{proof}\proofanchor{lem:aq-c-factorial-valuation:proof}
Since $f-1$ has depth at least one, the depth-one part of
$\log f$ equals the depth-one part of $f-1$. After substituting
$S=e^X-1$ and $T=e^Y-1$, a term $S^aTS^b$ with $b>0$ still
has a positive power of $X$ on the right of its unique $Y$.
It cannot contribute to a word ending in $Y$. Terms with two
or more occurrences of $T$ cannot contribute at depth one.
Consequently the coefficient-extraction identity is exactly
\begin{equation}\label{eq:aq-c-exponential-extraction}
 \sum_{m\geq2}\kappa^{\mathrm{d1}}_m(f)X^{m-1}=q_f(e^X-1).
\end{equation}
The coefficient one of $X^{m-1}Y$ in
$\ad_X^{m-1}(Y)$ is what identifies the left side.

For integers $k,j\geq1$, the classical Stirling identity is
\begin{equation}\label{eq:aq-c-stirling-identity}
 k!\,[X^k](e^X-1)^j
 =\sum_{a=0}^j(-1)^{j-a}\binom ja a^k
 =j!\left\{\begin{matrix}k\\j\end{matrix}\right\}.
\end{equation}
The inclusion--exclusion formula and its exponential generating
function are recorded by Bressoud
\cite[\S26.8, equations (26.8.6) and (26.8.12)]{C5ADLMFStirling2026}.
\proofanchor{eq:aq-c-stirling-identity:proof}
Indeed, the middle sum counts surjections from a labeled
$k$-element set onto a labeled $j$-element set by
inclusion--exclusion. Such a surjection is equivalently a
partition into $j$ nonempty fibers followed by a labeling of
those fibers. This proves the integer identity, including
vanishing for $j>k$. Substituting it into
\eqref{eq:aq-c-exponential-extraction} proves
\eqref{eq:aq-c-factorial-identity}.

When $q_1(f)$ is odd, the summand with $j=1$ is exactly
$q_1(f)$, since the corresponding Stirling number is one.
Every summand with $j\geq2$ belongs to $2\Z_2$: the factor
$j!$ is even, the Stirling number is an integer, and $q_j(f)$
is integral. Therefore the numerator on the right side of
\eqref{eq:aq-c-factorial-identity} is a unit of $\Z_2$.
Equivalently, after division by $(m-1)!$, each other summand
has valuation strictly greater than
$-v_2((m-1)!)$, while the first summand has that valuation
exactly. There can be no cancellation of the first summand.
This proves \eqref{eq:aq-c-factorial-valuation}.

For $f_h$, the coefficient $q_1(f_h)$ is the class-two
commutator coefficient. The already verified hexagon
calculation gives
\[
 q_1(f_h)=\frac{t^2-1}{24}.
\]
Because $t\equiv5\pmod8$, one has
$v_2(t-1)=2$ and $v_2(t+1)=1$. Hence
$v_2(t^2-1)=3=v_2(24)$, so $q_1(f_h)$ is an odd
$2$-adic integer, as required.
\end{proof}

\subsection{The corrected generators and the coefficient ideal}
\label{subsec:aq-c-coefficients}

\begin{proposition}[The exact generator coefficient]
\label{prop:aq-c-generator-coefficient}
For $r\geq1$, let $n=2r+1$. Then
\begin{equation}\label{eq:aq-c-generator-product}
 [S^{2r}T]P_{2r+1}
 =-2\,\kappa^{\mathrm{d1}}_{2r+1}(h)
       \prod_{j=1}^{r-1}(t^{2r+1}-t^{2j+1}),
\end{equation}
with the empty product interpreted as one. This coefficient
has valuation
\begin{equation}\label{eq:aq-c-generator-valuation}
 v_2\bigl([S^{2r}T]P_{2r+1}\bigr)
 =2r-2-v_2(r).
\end{equation}
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[\S8]{C5AProTwoGT2026}.
The component results used here are Lemma~\ref{lem:aq-c-factorial-valuation}, with their source credits.}

\begin{proof}\proofanchor{prop:aq-c-generator-coefficient:proof}
Every correction factor $\eta_n$ in
\eqref{eq:aq-c-integral-correction-input} lies in
$\overline{[M_2,M_2]}$. This uses that its Hall words have
even weight $n+1$: all free generators have odd weight, so
every Hall word of that even weight is a proper bracket.
The depth-one cocycle therefore annihilates every correction
factor, including its $2$-adic powers, in every degree.
For every $m\geq2$ one obtains the exact recurrence
\begin{equation}\label{eq:aq-c-kappa-recurrence}
 \kappa^{\mathrm{d1}}_m(z_{n+2})=(t^m-t^n)\kappa^{\mathrm{d1}}_m(z_n).
\end{equation}
This equality does not discard higher-degree terms and is not
merely a statement modulo $2$.

For odd $m$, equation \eqref{eq:aq-c-depth-one-seed} gives
$\kappa^{\mathrm{d1}}_m(z_3)=-2\kappa^{\mathrm{d1}}_m(h)$. Applying
\eqref{eq:aq-c-kappa-recurrence} successively with
$n=3,5,\ldots,2r-1$ and $m=2r+1$ gives the right side of
\eqref{eq:aq-c-generator-product}. The conjugator for
$z_{2r+1}$ starts in degree $2r+1$. Its leading term is
unchanged by taking the logarithm or by changing from
$S,T$ to $X,Y$. Thus its coefficient of $S^{2r}T$ is
exactly $\kappa^{\mathrm{d1}}_{2r+1}(z_{2r+1})$, proving that formula.

For completeness, the elementary valuation identity used
on each factor is
\[
 v_2(t^{2k}-1)=3+v_2(k)\qquad(k\geq1).
\]
Indeed, $t^2=1+8u$ with $u$ odd. For odd positive $b$, the
linear term in $(1+8u)^b-1$ has valuation three and all
higher terms have greater valuation. Repeated squaring
increases that valuation by exactly one, since
$(1+2^sv)^2-1=2^{s+1}v(1+2^{s-1}v)$ with $s\geq3$
and $v$ odd. Writing $k=2^ab$ proves the identity.

Each factor in \eqref{eq:aq-c-generator-product} is a unit
$t^{2j+1}$ times $t^{2(r-j)}-1$. Lemma~\ref{lem:aq-c-factorial-valuation}
and the preceding identity give
\begin{align*}
 v_2\bigl([S^{2r}T]P_{2r+1}\bigr)
 &=1-v_2((2r)!)+3(r-1)+v_2((r-1)!)\\
 &=2r-2-v_2(r).
\end{align*}
For the last equality, split $(2r)!$ into its even and odd
factors to get $v_2((2r)!)=r+v_2(r!)$, and use
$v_2(r!)=v_2(r)+v_2((r-1)!)$. These equalities also cover
$r=1$, with $0!=1$.
\end{proof}

\subsection{An alternative through Mahler interpolation}
\label{subsec:aq-c-mahler-alternative}

The following argument gives the same exact coefficient valuation
using the measure method of the pro-two paper \cite[\S8]{C5AProTwoGT2026}. The required human input is
Mahler's interpolation theorem, whose scope is stated explicitly
in the proof.

\begin{lemma}[The even-moment calculation]
\label{lem:aq-c-mahler-even-moments}
For the actual cubic element $z_3=[c,h]$ and every $r\geq1$,
\begin{equation}\label{eq:aq-c-mahler-seed-valuation}
 (2r)!\,\kappa^{\mathrm{d1}}_{2r+1}(z_3)
                  \in 2\Z_2^\times.
\end{equation}
Consequently the recurrence
\eqref{eq:aq-c-kappa-recurrence} gives
$v_2([S^{2r}T]P_{2r+1})=2r-2-v_2(r)$ without using
the Stirling factorial-valuation lemma.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem 1, p.~25, with the uniform-convergence argument
preceding it]{C5AMahler1958}.}

\begin{proof}\proofanchor{lem:aq-c-mahler-even-moments:proof}
Write $B(S)=\sum_{k\geq0}B_kS^k$ for the coefficients of the
words $S^kT$ in the conjugator of $z_3$. These coefficients
belong to $\Z_2$. The cubic-seed lemma gives
$B_0=B_1=0$ and $B_2\in\Z_2^\times$.

Mahler's theorem
\cite[Theorem 1, p.~25, with the uniform-convergence argument
preceding it]{C5AMahler1958} says that every continuous
$\varphi:\Z_2\to\Q_2$ has its binomial expansion
\begin{equation}\label{eq:aq-c-mahler-expansion}
 \varphi(u)=\sum_{k\geq0}a_k(\varphi)\binom uk,
 \qquad
 a_k(\varphi)=\sum_{j=0}^k(-1)^{k-j}\binom kj\varphi(j),
 \qquad a_k(\varphi)\longrightarrow0,
\end{equation}
with uniform convergence on $\Z_2$.
\proofanchor{eq:aq-c-mahler-expansion:proof}
This is the cited human interface. For a $\Z_2$-valued
function, the finite coefficient formula gives
$a_k(\varphi)\in\Z_2$ and
$|a_k(\varphi)|_2\leq\|\varphi\|_\infty$.
The coefficients are unique: evaluation at the nonnegative
integers gives a triangular system with diagonal entries one.

Define on continuous $\Z_2$-valued functions
\[
 \mu(\varphi)=\sum_{k\geq0}a_k(\varphi)B_k.
\]
The series converges because $a_k(\varphi)\to0$ and the
$B_k$ are integral. It defines a $\Z_2$-linear functional
with $|\mu(\varphi)|_2\leq\|\varphi\|_\infty$, and
$\mu(\binom uk)=B_k$. In particular it is continuous and
preserves divisibility by every power of $2$. This construction
also proves uniqueness of the functional with these binomial
moments, by the uniform expansion. It is the bounded
$\Z_2$-valued measure associated with $B$.
Every continuous $\Q_2$-valued function on $\Z_2$ is bounded,
so scaling extends $\mu$ uniquely to a $\Q_2$-linear functional
on that space. This permits the finite rational-coefficient
identities in the next paragraph.

Put $b_k=[s^k]B(e^s-1)$. The formal binomial identity
\[
 (1+S)^u=\sum_{k\geq0}\binom uk S^k
\]
and the substitution $S=e^s-1$ give, coefficient by coefficient,
\begin{equation}\label{eq:aq-c-mahler-moment}
 k!\,b_k=\mu(u^k).
\end{equation}
Only finitely many terms enter each coefficient. More explicitly,
each coefficient identity is an identity of polynomials in $u$;
it holds for all nonnegative integers by the binomial theorem,
hence for every $u\in\Z_2$. Applying $\mu$ is therefore legitimate
without an exchange of infinite analytic limits.
The earlier coefficient-extraction argument identifies
$b_k=\kappa^{\mathrm{d1}}_{k+1}(z_3)$ for $k\geq1$.

Let $\mathbf1_{\Z_2^\times}$ be the continuous indicator of
the odd $2$-adic integers. For every $r\geq1$,
$u^{2r}-\mathbf1_{\Z_2^\times}(u)$ is a continuous function
with values in $4\Z_2$: it is divisible by $4$ when $u$ is
even and vanishes modulo $8$ when $u$ is odd. Thus
\[
 \mu(u^{2r})\equiv\mu(\mathbf1_{\Z_2^\times})\pmod4.
\]
For $r=1$, the polynomial identity
$u^2=2\binom u2+\binom u1$ gives
$\mu(u^2)=2B_2+B_1\equiv2\pmod4$. Therefore every
$\mu(u^{2r})$ is twice a unit. Together with
\eqref{eq:aq-c-mahler-moment}, this proves
\eqref{eq:aq-c-mahler-seed-valuation}.

The recurrence for the actual corrected generators now gives
\[
 v_2([S^{2r}T]P_{2r+1})
 =1-v_2((2r)!)+3(r-1)+v_2((r-1)!)
 =2r-2-v_2(r).
\]
The same exact image ideal follows from the integral Hall basis:
each positive-weight Lie element has at least one occurrence
of $T$, and every term of its Ihara bracket with another such
element has at least two. Thus proper Hall brackets have zero
depth-one coefficient, while the sole length-one generator
$P_{2r+1}$ attains the valuation just calculated.
\end{proof}

\subsection{The complete integral graded statement}
\label{subsec:aq-c-final-statement}

\begin{theorem}[The integral graded algebra and its coefficient ideals]
\label{thm:aq-protwo-native-c}
The nonzero leading symbols of elements of $M_2$ are exactly
the nonzero elements of the $\mathcal L_n$. The graded Lie algebra
$\mathcal L$, with the Ihara bracket, is free over $\Z_2$ on the
generators $P_3,P_5,P_7,\ldots$, one in each odd weight at
least three. For every $r\geq1$,
\begin{equation}\label{eq:aq-c-exact-ideal}
 \{[S^{2r}T]A:A\in\mathcal L_{2r+1}\}
       =2^{2r-2-v_2(r)}\Z_2.
\end{equation}
\end{theorem}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-c-generator-coefficient}, with their source credits.}

\begin{proof}\proofanchor{thm:aq-protwo-native-c:proof}
Fix a weight $n$ and an element $A\in\mathcal L_n$. The integral
Hall basis expresses $A$ as a finite $\Z_2$-linear
combination of symbols of Hall group commutators of weight
$n$. The finite product of the corresponding $2$-adic
powers lies in $\mathcal F^nM_2$ and has symbol exactly
$A$, because the graded law is additive. If $A\ne0$, it
is the leading symbol of that element. Conversely, the
integral-symbol lemma places every leading symbol in the
appropriate $\mathcal L_n$. This proves the first assertion.

The homomorphism from the free graded Lie algebra over
$\Z_2$ on formal generators in weights $3,5,7,\ldots$
to $\mathcal L$ sends the corresponding Hall words to the
already proved integral Hall bases. It is an isomorphism
on every homogeneous component, hence an isomorphism of
graded Lie algebras. This proves the second assertion.

In the following paragraph depth counts occurrences of $T$.
Every homogeneous Lie polynomial in $S,T$ of degree at
least two has depth at least one: its specialization at $T=0$
is a Lie polynomial in the single variable $S$, and is zero
in those degrees. For such $A,B$, the
ordinary commutator $[A,B]$ has depth at least two.
Moreover, $D_A(T)=[T,A]$ has depth at least two, so
applying $D_A$ to any term of $B$ raises its depth by at
least one. The same holds with $A,B$ exchanged. Therefore
the Ihara bracket $\{A,B\}$ has depth at least two.
It follows that the coefficient of $S^{n-1}T$ vanishes
on every proper Hall bracket in the generators $P_j$.

In the Hall basis of $\mathcal L_{2r+1}$, the only word of
length one is $P_{2r+1}$. Thus the coefficient image is
exactly the principal ideal generated by
$[S^{2r}T]P_{2r+1}$. Proposition~\ref{prop:aq-c-generator-coefficient}
computes the valuation of this nonzero coefficient and
gives \eqref{eq:aq-c-exact-ideal}. Both the upper bound
for every lattice element and attainment of the bound
by an actual group-element symbol have therefore been
proved.
\end{proof}

\space
\section{Prime-specific residual subgroups}
\label{sec:aq-primary-partial}

We use the coprime restriction and degree-three arithmetic methods of \cite[\S28]{C5AArithmeticQuotient2026}, and give the partial derivation and the topological details in full.
The statements below concern the residual kernel itself.
They do not require a description of the full pro-$2$ image.

Let $G=\widehat{\mathrm{GT}}$, let
$H_{\mathbb Q}=\iota(G_{\mathbb Q})$ be the fixed tangential arithmetic
image, and write $\Phi_p:G\to\operatorname{Aut}(P_p)$ for the normalized
based action on the rank-two free pro-$p$ group $P_p$.
Use the global multiplier kernel and the previously defined arithmetic
kernel and joint rational Kummer kernel:
\begin{equation}\label{eq:aq-primary-kernel-definitions}
 \begin{aligned}
 M_{\mathrm{glob}}&=\ker(\lambda:G\to\widehat{\mathbb Z}^{\times}),\\
 N_{\mathrm{ar}}&=\ker\lambda\cap\ker\rho_2,\\
 D_{\mathrm{rad}}&=N_{\mathrm{ar}}\cap
                  \bigcap_{q\text{ odd prime}}\ker\rho_q,\\
 R_{\mathrm{rad}}&=D_{\mathrm{rad}}\cap\ker\Phi_2,\\
 E_r&=R_{\mathrm{rad}}\cap\bigcap_{p\ne r}\ker\Phi_p
          \qquad(r\text{ prime}).
 \end{aligned}
\end{equation}
The symbol $M_{\mathrm{glob}}$ is a subgroup of the full group $G$.
For trivial coefficients set
\[
 X_r=\operatorname{Hom}_{\mathrm{cts}}(N_{\mathrm{ar}},\mathbb F_r)^G.
\]
For any closed normal subgroup $L\triangleleft G$, put
\begin{equation}\label{eq:aq-primary-relative-definition}
 C_{H_{\mathbb Q}}(L)
   =\overline{\langle[G,L],L\cap H_{\mathbb Q}\rangle},
 \qquad
 B_{H_{\mathbb Q}}(L)=L/C_{H_{\mathbb Q}}(L).
\end{equation}
This is a profinite abelian group.  Indeed, the image of $L$ in
$G/\overline{[G,L]}$ is central; adjoining the image of
$L\cap H_{\mathbb Q}$ and taking closure therefore gives a normal
subgroup of $G$.  For a profinite abelian group $B$, write $B^{(r)}$
for its maximal pro-$r$ quotient.

\begin{proposition}[Relative quotient inside the residual kernel]
\label{prop:aq-primary-relative-quotient}
For every prime $r$, the subgroup $E_r$ is closed and normal in $G$,
and $R_{\mathrm{rad}}/E_r$ is pro-$r'$.
Inclusion induces a topological isomorphism
\begin{equation}\label{eq:aq-primary-relative-isomorphism}
 B_{H_{\mathbb Q}}(E_r)^{(r)}
       \xrightarrow{\ \sim\ }
 B_{H_{\mathbb Q}}(R_{\mathrm{rad}})^{(r)}.
\end{equation}
Equivalently, restriction is a bijection between continuous
$G$-invariant characters with values in any finite abelian $r$-group,
vanishing respectively on $R_{\mathrm{rad}}\cap H_{\mathbb Q}$ and
$E_r\cap H_{\mathbb Q}$.
The character assertion also holds for profinite abelian pro-$r$
coefficient groups, with the trivial action.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Chapter V, Proposition 3.18, p.~162]{MilneCFT}.
The component results used here are Lemma~\ref{lem:aq-coprime-relative}, with their source credits.}

\noindent\textit{Proof idea.}
The multiplier-one image in each based pro-$p$ action is pro-$p$.
Thus removing all actions except the $r$-action leaves a pro-$r'$
quotient.  Finite transfer extends an invariant character uniquely
across this quotient, and compactness supplies the relative vanishing
condition and the topological conclusion.

\begin{proof}
\proofanchor{prop:aq-primary-relative-quotient:proof}
The crossed law for $\rho_d$ implies, for $m\in M_{\mathrm{glob}}$,
\[
 \rho_d(gmg^{-1})=\lambda(g)\rho_d(m).
\]
Thus $N_{\mathrm{ar}}$ and $D_{\mathrm{rad}}$ are closed normal
subgroups.  Intersections with continuous action kernels give the
same assertions for $R_{\mathrm{rad}}$ and $E_r$.

We first verify
\begin{equation}\label{eq:aq-primary-proprime-images}
                 \Phi_p(M_{\mathrm{glob}})\text{ is pro-}p.
\end{equation}
Let $Q$ be a finite $p$-group and let
$d=\dim_{\mathbb F_p}Q/\Phi(Q)$.
Every ordered lift of a fixed basis of this Frattini quotient
generates $Q$.  A proper subgroup lies in a maximal subgroup, which
has index $p$ and contains $Q^p[Q,Q]=\Phi(Q)$, so it cannot contain
such a lift.  The index assertion follows from the normalizer
property: if $Z(Q)$ is not contained in a proper subgroup $U$, a
central element outside $U$ enlarges its normalizer; if $Z(Q)\subset U$,
induction in $Q/Z(Q)$ does so.  A maximal subgroup is consequently
normal, and its simple $p$-group quotient has order $p$.

The kernel of
$\operatorname{Aut}(Q)\to\operatorname{Aut}(Q/\Phi(Q))$ acts freely
on the $|\Phi(Q)|^d$ ordered lifts.  Its order is therefore a power
of $p$.  A finitely generated pro-$p$ group has a cofinal system of
open characteristic subgroups: intersect all open subgroups of a
fixed bounded index.  There are finitely many of them, as is seen
from the finite number of homomorphisms from a fixed finite
generating set to the relevant finite symmetric groups.
On every such finite quotient of $P_p$, the image of
$M_{\mathrm{glob}}$ acts trivially on the Frattini quotient, since
its action on $P_p^{\mathrm{ab}}$ is the scalar $\lambda_p=1$.
The finite argument and inverse limits prove
\eqref{eq:aq-primary-proprime-images}.

There is a compact injection
\[
 R_{\mathrm{rad}}/E_r\longrightarrow
                  \prod_{p\ne r}\Phi_p(R_{\mathrm{rad}}).
\]
Every finite quotient of this closed subgroup factors through a
subgroup of a finite product of finite $p$-groups with $p\ne r$:
choose finitely many basic open kernels whose intersection lies
inside the prescribed open kernel.  Its order is prime to $r$.
Thus $R_{\mathrm{rad}}/E_r$ is pro-$r'$.

Here is the relative character extension in full.
The transfer construction is the same one used in
Lemma~\ref{lem:aq-coprime-relative}; its finite antecedent is
\cite[Chapter V, Proposition 3.18, p.~162]{MilneCFT}.
Let $A$ be a finite abelian $r$-group and let
$\psi:E_r\to A$ be a continuous $G$-invariant homomorphism with
$\psi(E_r\cap H_{\mathbb Q})=0$.
Choose $U\triangleleft R_{\mathrm{rad}}$ open with
$U\cap E_r\subseteq\ker\psi$; this is possible from the induced
topology on the closed subgroup $E_r$.
Set $F_0=R_{\mathrm{rad}}/U$ and $C=E_rU/U$.
The character induces an $F_0$-invariant character $\psi_C:C\to A$.
Choose representatives $s(t)$ for $t\in F_0/C$ and let $n=|F_0/C|$.
Since $n$ is prime to $r$, multiplication by $n$ is invertible on $A$.
For $f\in F_0$ define
\begin{equation}\label{eq:aq-primary-transfer-extension}
 \widetilde\psi(f)=n^{-1}\sum_{t\in F_0/C}
       \psi_C\bigl(s(t)f s(t\bar f)^{-1}\bigr).
\end{equation}
The factors in the summands lie in $C$.  On multiplying two inputs
they telescope; reindexing the quotient proves additivity.
For $f\in C$, each summand equals $\psi_C(f)$ by invariance,
so this extension restricts to $\psi$.

Two extensions to $R_{\mathrm{rad}}$ differ by a character of the
pro-$r'$ quotient $R_{\mathrm{rad}}/E_r$ with values in an $r$-group;
that character is zero.  Uniqueness forces $G$-invariance, since
conjugating the extension gives another extension of $\psi$.
Its restriction to $R_{\mathrm{rad}}\cap H_{\mathbb Q}$ factors
through the closed pro-$r'$ subgroup
\[
 (R_{\mathrm{rad}}\cap H_{\mathbb Q})/(E_r\cap H_{\mathbb Q})
       \ \subseteq\ R_{\mathrm{rad}}/E_r.
\]
This subgroup is closed because the group in the numerator is
compact.  The restriction is consequently zero.
We have proved the character bijection without requiring any
product decomposition of $G$ by $R_{\mathrm{rad}}$ and $H_{\mathbb Q}$.

Finite characters separate points and proper closed subgroups of
profinite abelian pro-$r$ groups.  If the induced map in
\eqref{eq:aq-primary-relative-isomorphism} had proper image, a finite
character of its target would detect the quotient and restrict to
zero, contradicting injectivity on characters.  A nonzero kernel
would be detected by a finite character of the source; surjectivity
on characters would make it factor through the map, a contradiction.
This proves the topological isomorphism.
For a profinite abelian pro-$r$ coefficient group, apply the finite
assertion to its finite quotients.  Uniqueness makes the extensions
compatible, and their inverse limit is continuous.
\end{proof}

\begin{lemma}[Equality of restriction kernels]
\label{lem:aq-primary-restriction-kernel}
For every prime $r$,
\begin{equation}\label{eq:aq-primary-restriction-kernels}
 \ker\bigl(X_r\longrightarrow
               H^1(E_r,\mathbb F_r)\bigr)
 =\ker\bigl(X_r\longrightarrow
               H^1(R_{\mathrm{rad}},\mathbb F_r)\bigr).
\end{equation}
All cohomology and homomorphisms here are continuous, with trivial
coefficient action.
\end{lemma}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-primary-relative-quotient}, with their source credits.}

\noindent\textit{Proof idea.}
The difference between the two restrictions is a character of a
pro-$r'$ quotient with $r$-primary values.

\begin{proof}
\proofanchor{lem:aq-primary-restriction-kernel:proof}
Vanishing on $R_{\mathrm{rad}}$ implies vanishing on $E_r$.
Conversely, if $\chi\in X_r$ vanishes on $E_r$, its restriction
to $R_{\mathrm{rad}}$ factors through $R_{\mathrm{rad}}/E_r$.
That quotient is pro-$r'$ by
Proposition~\ref{prop:aq-primary-relative-quotient} and has no
nonzero continuous homomorphism to $\mathbb F_r$.
\end{proof}

\begin{corollary}[Odd-prime restriction is injective]
\label{cor:aq-primary-odd-injectivity}
For every odd prime $r$, restriction
\[
       X_r\longrightarrow H^1(E_r,\mathbb F_r)
\]
is injective.  Equivalently, no nonzero continuous $G$-invariant
character $N_{\mathrm{ar}}\to\mathbb F_r$ vanishes on $E_r$.
\end{corollary}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-primary-restriction-kernel}, with their source credits.}

\noindent\textit{Proof idea.}
After the coprime quotient, the next quotient is pro-$2$.
Complex conjugation acts by minus one on the remaining Kummer
coordinates, whereas an invariant character sees it as the identity.

\begin{proof}
\proofanchor{cor:aq-primary-odd-injectivity:proof}
Let $\chi\in X_r$ vanish on $E_r$.
Lemma~\ref{lem:aq-primary-restriction-kernel} gives
$\chi(R_{\mathrm{rad}})=0$.
The compact injection
\[
 D_{\mathrm{rad}}/R_{\mathrm{rad}}
                  \simeq\Phi_2(D_{\mathrm{rad}})
\]
has pro-$2$ image by \eqref{eq:aq-primary-proprime-images}.
Since $r$ is odd, $\chi(D_{\mathrm{rad}})=0$.
Choose arithmetic complex conjugation $c\in H_{\mathbb Q}$, with
$\lambda(c)=-1$.  For $n\in N_{\mathrm{ar}}$ the element
$cnc^{-1}n$ belongs to $N_{\mathrm{ar}}$ and, for every odd prime $q$,
\[
 \rho_q(cnc^{-1}n)=-\rho_q(n)+\rho_q(n)=0.
\]
It therefore belongs to $D_{\mathrm{rad}}$.  Invariance gives
$0=\chi(cnc^{-1}n)=2\chi(n)$, and $\chi=0$ because $r$ is odd.
\end{proof}

\begin{proposition}[Infinite index of the prime-specific kernel]
\label{prop:aq-primary-infinite-index}
For every prime $r$,
\begin{equation}\label{eq:aq-primary-infinite-index}
                    [R_{\mathrm{rad}}:E_r]=\infty.
\end{equation}
More precisely, for each odd prime $p$ there is an actual arithmetic
element $w_p\in E_p\cap H_{\mathbb Q}$ whose based image
$\Phi_p(w_p)$ has infinite order.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[p.~120, equation (2)]{C5AHainMatsumoto2003};
\citet[Section 2, equations (8)--(9), Theorem III, p.~111]{C5AMagnus1937}.}

\noindent\textit{Proof idea.}
A nonzero degree-three arithmetic outer class supplies an actual
element.  A profinite idempotent power removes all other prime
actions.  A weighted commutator then cancels every weight-one
Kummer coordinate while keeping a nonzero degree-three value.

\begin{proof}
\proofanchor{prop:aq-primary-infinite-index:proof}
Fix an odd prime $p$.  Write $L^jP_p$ for the closed lower central
series, starting with $L^1P_p=P_p$, and put
\[
 I_p^jG_{\mathbb Q}
  =\ker\bigl(G_{\mathbb Q}\longrightarrow
          \operatorname{Out}(P_p/L^{j+1}P_p)\bigr).
\]
The human arithmetic input is
\begin{equation}\label{eq:aq-primary-human-degree-three}
 (I_p^3G_{\mathbb Q}/I_p^4G_{\mathbb Q})
                      \otimes_{\mathbb Z_p}\mathbb Q_p\ne0.
\end{equation}
Hain and Matsumoto define this outer filtration in
\cite[p.~120, equation (2)]{C5AHainMatsumoto2003}.
Their displayed degree decomposition of its rational abelianization
has a nonzero degree-three summand $\mathbb Q_p(3)$.
Remark 8.6 on p.~151 explicitly credits Ihara's nonvanishing input
in the combined result.  We use precisely this rational existence
statement, not an integral generation or freeness assertion.

We supply the topology needed to apply
\eqref{eq:aq-primary-human-degree-three} to actual elements.
Put $\mathfrak l_j=L^jP_p/L^{j+1}P_p$.
Through degrees one to four these are free $\mathbb Z_p$ modules
with the following bases, using $X,Y$ for the degree-one generators:
\begin{equation}\label{eq:aq-primary-low-degree-bases}
 \begin{array}{c|l}
 1&X,Y\\
 2&[X,Y]\\
 3&[X,[X,Y]],\ [Y,[X,Y]]\\
 4&[X,[X,[X,Y]]],\ [Y,[X,[X,Y]]],\ [Y,[Y,[X,Y]]].
 \end{array}
\end{equation}
Here the group convention is $[a,b]=aba^{-1}b^{-1}$.
Collecting adjacent generators in increasing commutator weight,
then using bilinearity, antisymmetry and Jacobi, gives the displayed
spanning lists.  To check independence, use the leading terms in
the truncated noncommutative Magnus algebra over $\mathbb Z_p$.
For degree three their distinct leading words are $XXY,XYY$;
for degree four they are $XXXY,XXYY,XYYY$.
The respective leading coefficients are $1,-1$ and $1,-1,1$.
Thus the expansions are independent over every $\mathbb Z_p$.
The truncated Magnus maps are continuous: modulo a power of $p$
and a fixed degree their augmentation units form a finite $p$-group,
so the free pro-$p$ property defines the required maps.
Collection makes the integral span of the displayed commutators
dense in each relevant graded quotient.  The corresponding map
from a finite power of $\mathbb Z_p$ has compact, hence closed,
image, so it is surjective.  The unit leading coefficients make it
injective.  This gives the asserted topological module bases.
No division by $p$ is used in this finite-degree argument.
The noncommutative-series method is classical
\cite[Section 2, equations (8)--(9), Theorem III, p.~111]{C5AMagnus1937}.

An outer action trivial modulo $L^4P_p$ has a based representative
$\alpha$ that is the identity modulo $L^4P_p$.
Its first error
\[
      \delta(v)=\alpha(v)v^{-1}\pmod{L^5P_p}
\]
is a homomorphism $\mathfrak l_1\to\mathfrak l_4$.
Composition adds these errors, since $\alpha$ acts identically on
degree four.  The correct quotient for outer actions is
\begin{equation}\label{eq:aq-primary-outer-error-module}
 Q_p^{(3)}=
 \operatorname{Hom}_{\mathbb Z_p}(\mathfrak l_1,\mathfrak l_4)
                      /\operatorname{ad}(\mathfrak l_3).
\end{equation}
Indeed, an inner element central modulo $L^4P_p$ must lie in
$L^3P_p$.  Its degree-one part has zero brackets with both $X,Y$,
forcing both coefficients to vanish.  Its degree-two part is a
multiple of $[X,Y]$, and the two independent degree-three brackets
force that coefficient to vanish as well.  Conversely $L^3P_p$ is
central modulo $L^4P_p$.
Thus changing the inner adjustment changes the error by exactly
an adjoint from $\mathfrak l_3$.
An error in that image can be removed by an actual inner element
of $L^3P_p$, leaving identity modulo $L^5P_p$.
The resulting outer-error map consequently has kernel exactly
$I_p^4G_{\mathbb Q}$.

The adjoint image in \eqref{eq:aq-primary-outer-error-module} is
closed: it is the image of a compact finitely generated
$\mathbb Z_p$ module.  The quotient is therefore a finitely
generated, Hausdorff $\mathbb Z_p$ module.
For continuity, consider the pairs consisting of
$\sigma\in I_p^3G_{\mathbb Q}$ and an inner adjustment in $P_p$
witnessing triviality modulo $L^4P_p$.
They form a closed compact subspace of
$I_p^3G_{\mathbb Q}\times P_p$: equality can be checked on the two
generators in the Hausdorff quotient $P_p/L^4P_p$.
Projection onto $I_p^3G_{\mathbb Q}$ is a quotient map.
The error modulo adjoints is continuous and constant on its fibers,
so its descent is continuous.
Its compact image is a closed $\mathbb Z_p$ submodule of $Q_p^{(3)}$:
integer multiples lie in the image and their $p$-adic limits do too.
It is consequently finitely generated.

Rationalizing that image gives a finite-dimensional vector space
$V_p$ and a continuous homomorphism
\[
               \nu_p:I_p^3G_{\mathbb Q}\longrightarrow V_p.
\]
By \eqref{eq:aq-primary-human-degree-three}, some actual element has
nonzero image: otherwise the rationalized image would be zero.
For an arithmetic element $h$, conjugation acts on
$\mathfrak l_j$ by $\chi_p(h)^j$, because it acts on both degree-one
generators by the cyclotomic scalar.
Its action on the homomorphism module is
$\chi_p(h)^4\chi_p(h)^{-1}=\chi_p(h)^3$ and preserves the adjoint
submodule.  Hence
\begin{equation}\label{eq:aq-primary-degree-three-weight}
             \nu_p(hth^{-1})=\chi_p(h)^3\nu_p(t).
\end{equation}
The kernel of $\iota:G_{\mathbb Q}\to H_{\mathbb Q}$ acts trivially
on the based group $P_p$, and therefore on this outer-error module.
Compact quotient descent gives the same continuous map on
$I_p^3H_{\mathbb Q}:=\iota(I_p^3G_{\mathbb Q})$.
Choose an actual $t\in I_p^3H_{\mathbb Q}$ with $\nu_p(t)\ne0$.

By cyclotomic surjectivity choose $h\in H_{\mathbb Q}$ with
$u=\lambda_p(h)=1+p$.
Let $\varepsilon_p\in\widehat{\mathbb Z}$ have $p$-component one
and every other prime component zero, and set
\begin{equation}\label{eq:aq-primary-arithmetic-witness}
 b=[h,t],\qquad z=b^{\varepsilon_p},\qquad
 w_p=hzh^{-1}z^{-\lambda(h)}.
\end{equation}
Powers are taken in the compact procyclic subgroup generated by
the indicated element, so these are actual elements of
$H_{\mathbb Q}$.
The commutator $b$ and its power $z$ lie in $M_{\mathrm{glob}}$,
and also in the closed normal subgroup $I_p^3H_{\mathbb Q}$.
The compact additive image of $\nu_p$ is pro-$p$, so profinite
powers act through the $p$-component of the exponent.
Equation~\eqref{eq:aq-primary-degree-three-weight} gives
\begin{equation}\label{eq:aq-primary-nonzero-weighted-value}
 \nu_p(b)=(u^3-1)\nu_p(t),\qquad
 \nu_p(z)=\nu_p(b),\qquad
 \nu_p(w_p)=(u^3-u)(u^3-1)\nu_p(t)\ne0.
\end{equation}
The scalar is nonzero for $u=1+p$; its $p$-adic valuation is two
for $p\ge5$ and three for $p=3$, as follows by factoring
$u^3-u=u(u-1)(u+1)$ and $u^3-1=(u-1)(u^2+u+1)$.

For every prime $\ell\ne p$, the image $\Phi_\ell(b)$ belongs to
the pro-$\ell$ group \eqref{eq:aq-primary-proprime-images}.
The $\ell$-component of $\varepsilon_p$ is zero, so
$\Phi_\ell(z)=1$ and $\Phi_\ell(w_p)=1$.
For every positive integer $d$, covariance and the homomorphism
law on $M_{\mathrm{glob}}$ give
\[
 \rho_d(w_p)=\lambda(h)\rho_d(z)-\lambda(h)\rho_d(z)=0.
\]
Also $\lambda(w_p)=1$.  Since $p$ is odd, this proves
$w_p\in E_p\cap H_{\mathbb Q}\subseteq R_{\mathrm{rad}}$.
Its based image $\Phi_p(w_p)$ has infinite order: a finite-order
based image would have finite-order outer image and hence a
torsion value under the additive map $\nu_p$, contradicting
\eqref{eq:aq-primary-nonzero-weighted-value}.

Finally, for any prime $r$, choose an odd prime $p\ne r$.
Then $\Phi_p(R_{\mathrm{rad}})$ is infinite, while
$E_r\subseteq\ker\Phi_p$.
The quotient $R_{\mathrm{rad}}/E_r$ maps onto that infinite image,
proving \eqref{eq:aq-primary-infinite-index}.
\end{proof}

The relative comparison above has
$B_{H_{\mathbb Q}}(R_{\mathrm{rad}})^{(r)}$ as its target.
Identifying it with the maximal pro-$r$ quotient of
$B_{\mathrm{rel}}=B_{H_{\mathbb Q}}(N_{\mathrm{ar}})$ requires a
further arithmetic normalization argument.
The next section supplies that normalization and the exact quadratic
kernel of restriction from $X_2$ in
Theorem~\ref{thm:aq-primary-residual-restriction}.
\space
\section{Joint arithmetic saturation and the primary residual quotient}
\label{sec:aq-joint-primary-saturation}

We now combine the exact pro-two image with the rational Kummer
coordinates.  The primary residual statements are \cite[Theorem~28.2]{C5AArithmeticQuotient2026}.
The intersection, presentation and relative-quotient arguments below complete the comparison with the relative arithmetic defect.

Retain the groups and coordinates of
\eqref{eq:aq-primary-kernel-definitions}.  In particular,
\[
 G=\widehat{\mathrm{GT}},\qquad H_{\mathbb Q}=\iota(G_{\mathbb Q}),
 \qquad K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H_{\mathbb Q},
\]
and
\[
 B_{\mathrm{rel}}
 =N_{\mathrm{ar}}/
   \overline{\langle[G,N_{\mathrm{ar}}],K_{\mathrm{ar}}\rangle}.
\]
Write
\begin{equation}\label{eq:aq-joint-protwo-notation}
 \mathcal E_2=\Phi_2(G),\qquad
 \mathcal E_{2,0}=\ker(\mathcal E_2\longrightarrow D_2).
\end{equation}
Thus \(\mathcal E_2\) is a group of based automorphisms, whereas
\(E_r\) is the prime-specific subgroup of \(G\).
Theorem~\ref{thm:aq-protwo-exact-native-image} supplies the identifications
\begin{equation}\label{eq:aq-joint-protwo-input}
 \mathcal E_2=\Phi_2(H_{\mathbb Q})
 \simeq C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2
 \simeq\operatorname{Gal}(\mathbb Q(2)/\mathbb Q).
\end{equation}
Here \(\mathbb Q(2)\) is the maximal pro-two extension unramified
outside \(2\) and the real place.  Its specified affine quotient is
\begin{equation}\label{eq:aq-joint-dyadic-affine-group}
 D_2=\{(u,t)\in\mathbb Z_2^\times\ltimes\mathbb Z_2:
                      t\bmod2=\epsilon_8(u)\},\qquad
 (u,t)(v,s)=(uv,t+us),
\end{equation}
where \(\epsilon_8(u)=(u^2-1)/8\bmod2\).
The quotient map is the based coordinate
\((\lambda_2,\rho_{2,2})\).

The joint rational Kummer calculation gives
\begin{equation}\label{eq:aq-joint-radical-input}
 \begin{aligned}
 L_{\mathrm{rad}}
   &=\mathbb Q^{\mathrm{ab}}
       (q^{1/n}:q\text{ prime},\ n\ge1),\\
 A_{\mathrm{rad}}
   &=\operatorname{Gal}(L_{\mathrm{rad}}/\mathbb Q)
     =G/D_{\mathrm{rad}}\\
   &=\{(u,(t_q)_q):
       u\in\widehat{\mathbb Z}^{\times},\
       t_q\in\widehat{\mathbb Z},\
       t_q\bmod2=\epsilon_q(u)\}.
 \end{aligned}
\end{equation}
The law is affine in every coordinate.  The character
\(\epsilon_q\) records the action on \(\sqrt q\).
Lemma~\ref{lem:aq-joint-rational-kummer} identifies the arithmetic image
with this entire group and its multiplier kernel with
\(\prod_q2\widehat{\mathbb Z}\).

\begin{lemma}[The common field and the joint arithmetic image]
\leavevmode\label{lem:aq-radical-protwo-intersection}
Put \(L_2=\mathbb Q(\mu_{2^\infty},2^{1/2^\infty})\).  Then
\begin{equation}\label{eq:aq-radical-protwo-intersection}
              L_{\mathrm{rad}}\cap\mathbb Q(2)=L_2.
\end{equation}
The actual full and arithmetic images coincide:
\begin{equation}\label{eq:aq-actual-joint-fiber-product}
 \operatorname{im}_G(\Phi_2,\lambda,(\rho_q)_q)
 =\operatorname{im}_{H_{\mathbb Q}}(\Phi_2,\lambda,(\rho_q)_q)
 =\mathcal E_2\times_{D_2}A_{\mathrm{rad}}.
\end{equation}
Consequently
\begin{equation}\label{eq:aq-residual-arithmetic-saturation}
 G=R_{\mathrm{rad}}H_{\mathbb Q},\qquad
 N_{\mathrm{ar}}/R_{\mathrm{rad}}
   \simeq\mathcal E_{2,0}
                  \times\prod_{q\text{ odd prime}}2\widehat{\mathbb Z}.
\end{equation}
The second isomorphism sends \(n\) to
\((\Phi_2(n),(\rho_q(n))_{q\text{ odd prime}})\).
\end{lemma}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-protwo-exact-native-image}, with their source credits.}

\noindent\textit{Proof idea.}
The multiplier kernel of the free pro-two product has an explicit
Alexander module.  Its largest quotient on which a multiplier-five
element acts by five is precisely the affine translation group.
This forces the common radical subfield to be \(L_2\).
The Galois compositum then gives the entire fiber product.

\begin{proof}
\proofanchor{lem:aq-radical-protwo-intersection:proof}
Choose free-product generators \(c,h\) with affine images
\((-1,0)\) and \((5,1)\), respectively.  The affine surjection supplies
\(h\), and the specified generator assertion in
Theorem~\ref{thm:aq-protwo-exact-native-image} makes this a free-product
pair.  Put \(b=[c,h]\), with \([a,d]=ada^{-1}d^{-1}\).
Its affine image is the translation \(-2\).
The multiplier induces
\(\mathcal E_2^{\mathrm{ab}}\simeq\mathbb Z_2^\times\).

\smallskip
\noindent\textbf{The completed Alexander module.}
The index-two subgroup is free pro-two on \(h,d=chc\).
Indeed, the semidirect product of the free pro-two group on \(h,d\)
with the involution interchanging these generators has the universal
property of \(C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2\).
The change from \(h,d\) to \(h,b=dh^{-1}\) is a continuous Nielsen
change.  Therefore the multiplier kernel
\(\mathcal E_2'=\overline{[\mathcal E_2,\mathcal E_2]}\) is the kernel
of the free group on \(h,b\) mapping to \(\mathbb Z_2\) by
\(h\mapsto1,\ b\mapsto0\).

Let \(\Lambda=\mathbb Z_2[[T]]\), and let \(\gamma=1+T\) act by
conjugation by \(h\).  We claim
\begin{equation}\label{eq:aq-joint-alexander-module}
                  (\mathcal E_2')^{\mathrm{ab}}=\Lambda b.
\end{equation}
The element \(b\) normally generates the kernel in the free group on
\(h,b\); its conjugates by powers of \(h\) consequently generate the
abelianization as a compact \(\Lambda\)-module.
This module structure is continuous.  On a finite quotient inherited
from the ambient pro-two group, some \(2^k\) annihilates the module
and some \(\gamma^{2^j}-1\) annihilates its action.  These ideals give
the completed group-ring topology.  Thus there is a continuous
surjection \(\Lambda b\to(\mathcal E_2')^{\mathrm{ab}}\).

For injectivity, use the pro-two semidirect product
\(\Lambda\rtimes\mathbb Z_2\), with action
\(a\cdot v=\gamma^av\).  The free map
\[
             h\longmapsto(0,1),\qquad b\longmapsto(1,0)
\]
sends \(\mathcal E_2'\) into the additive group \(\Lambda\).
It factors through the abelianization and sends
\(h^abh^{-a}\) to \(\gamma^a\).  It is a left inverse to the
surjection just constructed.  Compactness now proves
\eqref{eq:aq-joint-alexander-module} as a topological isomorphism.
Moreover \(cbc=b^{-1}\) and \(chc=bh\); inner conjugation by \(b\)
disappears in the abelianization.  Hence \(c\) acts by minus one on
the whole module.

The maximal quotient of \(\mathcal E_2\) in which the multiplier
kernel is abelian and \(h\) acts on it by five therefore kills
\(\mathcal E_2''\) and \((\gamma-5)\Lambda b\).
Its multiplier kernel is
\[
                  \Lambda/(T-4)\Lambda\simeq\mathbb Z_2.
\]
Evaluation at \(T=4\) is continuous.  Its asserted kernel follows by
division: for \(a(T)=\sum_{j\ge0}a_jT^j\), the degree-\(i\)
coefficient of \((a(T)-a(4))/(T-4)\) is
\(\sum_{j\ge i+1}a_j4^{j-i-1}\), a convergent two-adic sum.
The map of this quotient to \(D_2\) sends \(b\) to the infinite
translation \(-2\), so it is injective on the multiplier kernel.
It is also an isomorphism on the multiplier quotient.
Thus this maximal quotient is exactly \(D_2\).

\smallskip
\noindent\textbf{The common subfield.}
The field \(L_2\) lies in both fields in
\eqref{eq:aq-radical-protwo-intersection}.
For example, the splitting fields of
\(X^{2^a}-2\), together with the two-power roots of unity, have
two-power degree; their polynomial discriminants are powers of two.
They are therefore unramified at every odd prime.
The established affine arithmetic calculation identifies
\(\operatorname{Gal}(L_2/\mathbb Q)\) with \(D_2\).

Set \(F=L_{\mathrm{rad}}\cap\mathbb Q(2)\) and
\(J=\operatorname{Gal}(F/\mathbb Q)\).
The multiplier abelianization of \(\mathcal E_2\) shows that the
maximal abelian subfield of \(\mathbb Q(2)\) is
\(\mathbb Q(\mu_{2^\infty})\).
Since \(L_2\subseteq F\), it follows that
\[
          F\cap\mathbb Q^{\mathrm{ab}}
                   =\mathbb Q(\mu_{2^\infty}).
\]
Restriction from
\(\operatorname{Gal}(L_{\mathrm{rad}}/\mathbb Q^{\mathrm{ab}})\)
onto the kernel of \(J\to\mathbb Z_2^\times\) is surjective.
Indeed, restrict first to \(F\mathbb Q^{\mathrm{ab}}\), and use the
intersection-compositum isomorphism.  The finite Galois assertion
passes to the infinite extensions by compactness.
The source is \(\prod_q2\widehat{\mathbb Z}\), by
\eqref{eq:aq-joint-radical-input}.  Its quotient in question is
abelian and pro-two, so its odd-primary components vanish.
Conjugation by a lift of \(h\) acts by five on its two-primary
components, since the radical action has cyclotomic weight one.

The maximal-quotient calculation therefore makes \(J\) a quotient of
\(D_2\), compatibly with its map from \(\mathcal E_2\).
The containment \(L_2\subseteq F\) gives the reverse compatible
quotient.  These are maps from the same group \(\mathcal E_2\);
their kernels are opposite inclusions, so they are equal.
This proves \eqref{eq:aq-radical-protwo-intersection}.

\smallskip
\noindent\textbf{The actual image.}
The Galois group of the compositum
\(L_{\mathrm{rad}}\mathbb Q(2)\) is now
\(\mathcal E_2\times_{D_2}A_{\mathrm{rad}}\).
Restriction of the absolute Galois group fills this group.
The full group \(G\) maps into the same fiber product because
the based Schreier quotient is exactly
\((\lambda_2,\rho_{2,2})\).
Its image contains the entire arithmetic image, and therefore is
that fiber product.  This proves \eqref{eq:aq-actual-joint-fiber-product}.
The kernel of the joint map is precisely
\(D_{\mathrm{rad}}\cap\ker\Phi_2=R_{\mathrm{rad}}\), yielding the
first equality in \eqref{eq:aq-residual-arithmetic-saturation}.

Finally impose the full global conditions \(\lambda=1,\rho_2=0\).
The affine common coordinate is then the identity, and all remaining
radical coordinates are arbitrary elements of \(2\widehat{\mathbb Z}\).
This gives the second isomorphism in
\eqref{eq:aq-residual-arithmetic-saturation}.
Conjugation is componentwise: it is the usual \(\mathcal E_2\)-action
on \(\mathcal E_{2,0}\), and multiplication by \(\lambda\) on every
radical translation coordinate.
\end{proof}

\begin{lemma}[A presentation and two central-extension defects]
\leavevmode\label{lem:aq-protwo-affine-presentation}
For the specified generators \(c,h\), put \(b=[c,h]\) and
\(r_0=hbh^{-1}b^{-5}\).  Then
\begin{equation}\label{eq:aq-protwo-affine-relator}
 D_2=\mathcal E_2/\overline{\langle\!\langle r_0\rangle\!\rangle}.
\end{equation}
For continuous cohomology with trivial \(\mathbb F_2\)-coefficients,
\[
 \dim_{\mathbb F_2}H^2(D_2,\mathbb F_2)\le2,\qquad
 H^2(\mathcal E_2,\mathbb F_2)=\mathbb F_2b_{\mathrm{cyc}}^2.
\]
Here \(b_{\mathrm{cyc}}(u)=(u-1)/2\bmod2\), and inflation from
\(D_2\) to \(\mathcal E_2\) is nonzero.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Chapter II, Section 4]{MilneCFT}.}

\noindent\textit{Proof idea.}
The one relator makes the subgroup generated by \(b\) normal and
procyclic.  Its affine image has infinite order, which determines
the quotient.  A central quadratic extension then has only the
involution defect and the relator defect.

\begin{proof}
\proofanchor{lem:aq-protwo-affine-presentation:proof}
Let \(Q\) be the quotient on the right of
\eqref{eq:aq-protwo-affine-relator}, and let
\(C=\overline{\langle b\rangle}\subseteq Q\).
It is normal: conjugation by \(h\) sends \(b\) to \(b^5\), and
powering by the unit five is an automorphism of a procyclic pro-two
group; conjugation by \(c\) sends \(b\) to \(b^{-1}\).
The quotient \(Q/C\) is exactly \(\mathbb Z_2^\times\), since
\(b\) normally generates the commutator subgroup of \(\mathcal E_2\).
The map \(Q\to D_2\) sends \(b\) to the infinite translation \(-2\).
Consequently \(C\simeq\mathbb Z_2\) and this map is injective on \(C\).
It is an isomorphism on \(Q/C\) as well, proving the presentation.

Now take a continuous central extension of \(D_2\) by
\(\langle z\rangle=\mathbb F_2\), and choose lifts
\(\widetilde c,\widetilde h\).
Its two defects are
\begin{equation}\label{eq:aq-protwo-two-central-defects}
 \widetilde c^{\,2}=z^\epsilon,\qquad
 \widetilde h[\widetilde c,\widetilde h]\widetilde h^{-1}
       [\widetilde c,\widetilde h]^{-5}=z^\delta,
 \qquad(\epsilon,\delta)\in\mathbb F_2^2.
\end{equation}
Multiplying either lift by \(z\) changes neither defect.
The defects add under Baer sum.  If both vanish, the free-product
universal property gives a continuous homomorphism from
\(\mathcal E_2\) to the extension, and the relator presentation
makes it factor through a section of \(D_2\).
Here the extension is pro-two, so any chosen lift of \(h\) defines
a continuous homomorphism from \(\mathbb Z_2\).
The classification by continuous central extensions thus gives an
injection \(H^2(D_2,\mathbb F_2)\hookrightarrow\mathbb F_2^2\).
This is the same continuous cohomological framework used in the
quadratic-restriction calculation
\cite[Chapter II, Section 4]{MilneCFT}.

For \(\mathcal E_2=C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2\),
only the first defect remains.  It vanishes exactly when the
extension splits.  The class \(b_{\mathrm{cyc}}^2\) is nonzero:
its restriction to the displayed \(C_2\) is the class of the
nonsplit extension \(C_4\to C_2\).
This proves the one-dimensional assertion.
The same quadratic character is defined on \(D_2\), and its
inflation has that nonzero restriction to \(C_2\).
\end{proof}

\begin{lemma}[A relative quotient from a normal factor]
\leavevmode\label{lem:aq-normal-factor-relative-quotient}
Let \(G_0\) be profinite, let \(N_0\triangleleft G_0\) be closed,
and let \(H_0\subseteq G_0\) be closed.
Suppose \(L\triangleleft G_0\) is closed, \(L\subseteq N_0\), and
\(G_0=LH_0\).  Put \(K_0=N_0\cap H_0\).
Then inclusion induces the topological isomorphism
\begin{equation}\label{eq:aq-normal-factor-relative-isomorphism}
 \frac{L}{\overline{\langle[G_0,L],L\cap H_0\rangle}}
 \ \xrightarrow{\ \sim\ }\
 \frac{N_0}{\overline{\langle[G_0,N_0],K_0\rangle}}.
\end{equation}
For any finite abelian coefficient group \(V\) with trivial action,
restriction also identifies
\[
 \ker\!\left(\operatorname{Hom}_{\mathrm{cts}}(N_0,V)^{G_0}
                         \to\operatorname{Hom}_{\mathrm{cts}}(L,V)\right)
\]
with
\[
 \ker\!\left(\operatorname{Hom}_{\mathrm{cts}}(K_0,V)^{H_0}
                  \to\operatorname{Hom}_{\mathrm{cts}}(L\cap H_0,V)\right).
\]
\end{lemma}

\noindent\textit{Proof idea.}
After killing \([G_0,L]\), the image of \(L\) is central.
The denominator of the relative quotient is then a closed product,
whose intersection with \(L\) can be computed exactly.

\begin{proof}
\proofanchor{lem:aq-normal-factor-relative-quotient:proof}
Since \(G_0=LH_0\) and \(L\subseteq N_0\), one has \(N_0=LK_0\).
Put \(C=\overline{[G_0,L]}\).
In \(G_0/C\), the image of \(L\) is central and the image of \(H_0\)
normalizes the image of \(K_0\).  It follows that
\[
 \overline{\langle[G_0,N_0],K_0\rangle}=CK_0.
\]
Indeed, every commutator with a product in \(LK_0\) lies in \(CK_0\),
and the reverse inclusion follows from \(C\subseteq
\overline{[G_0,N_0]}\).
The product \(CK_0\) is closed because it is the continuous image
of the compact group product \(C\times K_0\).
Since \(C\subseteq L\),
\[
                    L\cap CK_0=C(L\cap K_0).
\]
This is exactly the denominator on the left of
\eqref{eq:aq-normal-factor-relative-isomorphism}.
The induced bijection is continuous between compact Hausdorff
groups and hence is a topological isomorphism.

There is also a topological, \(H_0\)-equivariant isomorphism
\[
                       K_0/(L\cap K_0)\simeq N_0/L.
\]
Conjugation by \(L\) on \(N_0/L\) is trivial, so \(G_0\)-invariance
there is the same as \(H_0\)-invariance.  The two character kernels
are exactly the invariant characters of these identified quotients.
\end{proof}

\begin{lemma}[The invariant quadratic character of the affine kernel]
\leavevmode\label{lem:aq-protwo-invariant-quadratic-character}
On \(\mathcal E_{2,0}\), the based cubic coefficient defines
\(\eta_3=m_3/8\bmod2\), and
\begin{equation}\label{eq:aq-protwo-affine-kernel-character}
 H^1(\mathcal E_{2,0},\mathbb F_2)^{\mathcal E_2}
                         =\mathbb F_2\eta_3.
\end{equation}
For the relator in \eqref{eq:aq-protwo-affine-relator},
\(\eta_3(r_0)=1\).  In particular
\(\dim_{\mathbb F_2}H^2(D_2,\mathbb F_2)=2\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Section 2, equations (8)--(9), Theorem III]{C5AMagnus1937}.
The component results used here are Lemma~\ref{lem:aq-protwo-affine-presentation}, Theorem~\ref{thm:aq-quadratic-restriction-surjective}, Proposition~\ref{prop:aq-cubic-magnus-eight}, with their source credits.}

\noindent\textit{Proof idea.}
The five-term sequence bounds the character space by one dimension.
A coefficient of the based automorphism identifies the existing
cubic character on the actual pro-two image.  Its value on the
affine relator supplies the missing nonzero direction.

\begin{proof}
\proofanchor{lem:aq-protwo-invariant-quadratic-character:proof}
The maps
\(\mathcal E_2\to D_2\to\mathbb Z_2^\times\)
induce isomorphisms on \(H^1(-,\mathbb F_2)\).
Indeed, the two multiplier characters distinguish \(c,h\), which
generate \(\mathcal E_2\).
The continuous five-term sequence identifies
\begin{equation}\label{eq:aq-protwo-transgression-kernel}
 H^1(\mathcal E_{2,0},\mathbb F_2)^{\mathcal E_2}
 \simeq
 \ker\!\left(H^2(D_2,\mathbb F_2)
                   \longrightarrow H^2(\mathcal E_2,\mathbb F_2)\right).
\end{equation}
Lemma~\ref{lem:aq-protwo-affine-presentation} bounds this kernel by
one dimension.

We specify the cubic coefficient on the based image.
For a global multiplier-one element, use the Magnus variables
\(x=1+S,\ y=1+T\) and write
\(f=1+f_2+f_3+\cdots\).
The coefficient calculation, in the noncommutative expansion method
of \cite[Section 2, equations (8)--(9), Theorem III]{C5AMagnus1937},
is
\begin{equation}\label{eq:aq-based-cubic-coefficient}
 \bigl(f^{-1}(1+T)f\bigr)_4=Tf_3-f_3T,\qquad
 m_3=[S^2T]f=-[S^2T^2]\Phi_2(g)(y).
\end{equation}
Thus \(m_3\) is determined by the based automorphism and is continuous
in its finite Magnus jet.  The actual fiber product of
\eqref{eq:aq-actual-joint-fiber-product} lifts every element of
\(\mathcal E_2'\) to the global multiplier kernel:
choose global multiplier one and an even radical tuple whose
two-adic second coordinate is the prescribed affine translation.
The compact quotient map therefore descends \(m_3\) to a continuous
map on \(\mathcal E_2'\).
The already established cubic laws remain
\begin{equation}\label{eq:aq-descended-cubic-laws}
 m_3(aa')=m_3(a)+m_3(a'),\qquad
 m_3(eae^{-1})=\lambda_2(e)^3m_3(a)
 \quad(a,a'\in\mathcal E_2',\ e\in\mathcal E_2).
\end{equation}
They are the laws used in the proof of
Theorem~\ref{thm:aq-quadratic-restriction-surjective}.

The product description of \(N_{\mathrm{ar}}/R_{\mathrm{rad}}\)
also makes \(N_{\mathrm{ar}}\to\mathcal E_{2,0}\) surjective.
Proposition~\ref{prop:aq-cubic-magnus-eight} gives
\(m_3(N_{\mathrm{ar}})\subseteq8\mathbb Z_2\).
It follows that \(m_3/8\bmod2\) is a continuous character on
\(\mathcal E_{2,0}\); cubic covariance makes it
\(\mathcal E_2\)-invariant.

The boundary calculation in the quadratic-restriction proof gives
\(\rho_{2,2}\equiv2m_3\pmod4\) on \(\mathcal E_2'\).
It descends by the same based comparison.
Since \(b=[c,h]\) has translation \(-2\), \(m_3(b)\) is odd.
Using \(\lambda_2(h)=5\) in
\eqref{eq:aq-descended-cubic-laws} yields
\begin{equation}\label{eq:aq-affine-relator-cubic-value}
       m_3(r_0)=(5^3-5)m_3(b)=120m_3(b),\qquad
       \eta_3(r_0)=1.
\end{equation}
This proves \eqref{eq:aq-protwo-affine-kernel-character}.
The nonzero one-dimensional kernel in
\eqref{eq:aq-protwo-transgression-kernel}, together with nonzero
inflation to \(H^2(\mathcal E_2,\mathbb F_2)\), also proves that
the two-dimensional upper bound is attained.
\end{proof}

\begin{theorem}[Prime-specific residual restriction]
\leavevmode\label{thm:aq-primary-residual-restriction}
For every prime \(r\), the group
\[
 E_r=R_{\mathrm{rad}}\cap\bigcap_{p\ne r}\ker\Phi_p
\]
is closed and normal in \(G\), has infinite index in
\(R_{\mathrm{rad}}\), and satisfies the topological isomorphism
\begin{equation}\label{eq:aq-primary-full-relative-quotient}
 B_{H_{\mathbb Q}}(E_r)^{(r)}
                  \xrightarrow{\ \sim\ }B_{\mathrm{rel}}^{(r)}.
\end{equation}
For odd \(r\), restriction from
\(X_r=H^1(N_{\mathrm{ar}},\mathbb F_r)^G\)
to \(H^1(E_r,\mathbb F_r)\) is injective.
For \(r=2\), one has
\begin{equation}\label{eq:aq-primary-full-quadratic-kernel}
 \ker\!\left(X_2\longrightarrow H^1(E_2,\mathbb F_2)\right)
   =\Sigma
   :=\mathbb F_2\eta_3
       \oplus\bigoplus_{q\text{ odd prime}}\mathbb F_2\psi_q,
 \qquad
 \psi_q=\operatorname{pr}_2(\rho_q)/2\bmod2.
\end{equation}
Every sum in this character space has finite support.
With \(P_D=D_{\mathrm{rad}}\cap\bigcap_p\ker\Phi_p\),
one has \(E_2=P_D\).

Moreover, arithmetic restriction identifies the kernel of
\(X_r\to H^1(R_{\mathrm{rad}},\mathbb F_r)\)
with the kernel of
\[
 H^1(K_{\mathrm{ar}},\mathbb F_r)^{H_{\mathbb Q}}
      \longrightarrow H^1(R_{\mathrm{rad}}\cap H_{\mathbb Q},\mathbb F_r).
\]
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-normal-factor-relative-quotient}, Proposition~\ref{prop:aq-primary-relative-quotient}, Proposition~\ref{prop:aq-primary-infinite-index}, Corollary~\ref{cor:aq-primary-odd-injectivity}, Lemma~\ref{lem:aq-primary-restriction-kernel}, Lemma~\ref{lem:aq-protwo-invariant-quadratic-character}, with their source credits.}

\noindent\textit{Proof idea.}
Joint saturation identifies the relative quotient of the residual
kernel with the full relative defect.  Coprime restriction then
passes to \(E_r\).  The quadratic kernel is the invariant character
space of an explicit product: one affine-kernel factor and the
independent odd-prime radical factors.

\begin{proof}
\proofanchor{thm:aq-primary-residual-restriction:proof}
Apply Lemma~\ref{lem:aq-normal-factor-relative-quotient} with
\[
 (G_0,N_0,H_0,L)
       =(G,N_{\mathrm{ar}},H_{\mathbb Q},R_{\mathrm{rad}}).
\]
Its normal-factor hypothesis is
\eqref{eq:aq-residual-arithmetic-saturation}.  It gives
\(B_{H_{\mathbb Q}}(R_{\mathrm{rad}})\simeq B_{\mathrm{rel}}\)
and the asserted identification of arithmetic restriction kernels.
Combining it with
Proposition~\ref{prop:aq-primary-relative-quotient} proves
\eqref{eq:aq-primary-full-relative-quotient} and closed normality.
The infinite-index assertion is
Proposition~\ref{prop:aq-primary-infinite-index}, whose arithmetic
witnesses use the separate odd-prime degree-three construction.
Odd injectivity is Corollary~\ref{cor:aq-primary-odd-injectivity}.

By Lemma~\ref{lem:aq-primary-restriction-kernel}, the kernel at
\(E_2\) is the kernel at \(R_{\mathrm{rad}}\).
The latter is
\(H^1(N_{\mathrm{ar}}/R_{\mathrm{rad}},\mathbb F_2)^G\).
Use the actual product in
\eqref{eq:aq-residual-arithmetic-saturation}.
Its first factor contributes exactly \(\mathbb F_2\eta_3\), by
Lemma~\ref{lem:aq-protwo-invariant-quadratic-character}.
Each other factor \(2\widehat{\mathbb Z}\) has the one-dimensional
quadratic character space generated by \(t\mapsto\operatorname{pr}_2(t)/2\).
A continuous character on the product uses only finitely many
factors: its open kernel contains a basic product neighborhood.
Conjugation multiplies each translation by \(\lambda\), whose
two-adic component is odd, so every \(\psi_q\) is invariant.
Conjugation on the first factor is its \(\mathcal E_2\)-action.
This proves the exact direct sum
\eqref{eq:aq-primary-full-quadratic-kernel}.

Finally,
\[
 E_2
 =D_{\mathrm{rad}}\cap\ker\Phi_2
                 \cap\bigcap_{p\ne2}\ker\Phi_p
 =D_{\mathrm{rad}}\cap\bigcap_p\ker\Phi_p=P_D.
\]
All isomorphisms asserted above are induced by continuous maps
between compact Hausdorff groups.
\end{proof}

The theorem realizes every primary part of \(B_{\mathrm{rel}}\)
on a strict residual subgroup.  It leaves the vanishing of
\(B_{\mathrm{rel}}\) as the remaining relative-defect question.

\begin{remark}[Scope of the primary residual theorem]
\label{rem-aq-primary-scope}
Theorem~\ref{thm:aq-primary-residual-restriction}
does not assert \(G=E_rH_{\mathbb Q}\).
For odd \(r\), it proves injectivity of the indicated
restriction map; it does not compute \(X_r\).
The strictness argument uses one degree-three
arithmetic class and requires no full leading-lattice
result at an odd prime.

\par\medskip\noindent\textbf{The exact arithmetic input for strictness.}\enspace
For each fixed odd \(p\), the complete construction
in Proposition~\ref{prop:aq-primary-infinite-index}
uses an actual \(t\in I_p^3H_{\mathbb Q}\) with
nonzero rational outer class \(\nu_p(t)\).
After choosing \(h\) with \(u=\lambda_p(h)=1+p\),
it forms the actual words
\eqref{eq:aq-primary-arithmetic-witness}.
Their surviving value is exactly
\[
             \nu_p(w_p)=(u^3-u)(u^3-1)\nu_p(t)\ne0,
\]
as proved in
\eqref{eq:aq-primary-nonzero-weighted-value}.
The primary idempotent kills every other prime
action, and the weighted word cancels every
rational Kummer coordinate.
Consequently \(w_p\in E_p\cap H_{\mathbb Q}\)
and \(\Phi_p(w_p)\) has infinite order.
For any prescribed \(r\), choose an odd
\(p\ne r\); the inclusion \(E_r\subset\ker\Phi_p\)
then gives infinite index in \(R_{\rm rad}\).
This uses the single nonzero rational degree-three
class, not an integral generation, freeness, or
full leading-lattice assertion.
Odd-prime injectivity is the separate conclusion
of Corollary~\ref{cor:aq-primary-odd-injectivity};
the theorem makes no further determination of
that character space.
\end{remark}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-primary-residual-restriction}, Proposition~\ref{prop:aq-primary-infinite-index}, Corollary~\ref{cor:aq-primary-odd-injectivity}, with their source credits.}

\space
\section{The normalized pro-two image and its invariant characters}
\label{sec:aq-normalized-protwo-image}

The exact based image also determines the pro-two quotient of the
global multiplier kernel.  We give an arithmetic free-family construction and the invariant-character statements for the normalized image. The integral symbol
and degree-increase
arguments are those already proved in
Lemmas~\ref{lem:aq-protwo-integral-symbol} and
\ref{lem:aq-protwo-degree-increase}.

Write \(G=\widehat{\mathrm{GT}}\), with its arithmetic image
\(H_{\mathbb Q}\), and retain
\(M_{\mathrm{glob}},N_{\mathrm{ar}},D_{\mathrm{rad}},R_{\mathrm{rad}}\).
In the based image put
\[
 \pi=\Phi_2:G\longrightarrow\mathcal E_2,\qquad
 M_2=\mathcal E_2'
      =\ker(\lambda_2:\mathcal E_2\longrightarrow\mathbb Z_2^\times),
 \qquad
 \mathcal E_{2,0}=\ker(\mathcal E_2\longrightarrow D_2).
\]
The global group \(M_{\mathrm{glob}}\) and its image \(M_2\)
are distinguished throughout.  Theorem~\ref{thm:aq-protwo-exact-native-image}
gives \(\pi(H_{\mathbb Q})=\mathcal E_2\) and the specified free
pro-two product.  The joint image and the invariant character of
\(\mathcal E_{2,0}\) are
\eqref{eq:aq-actual-joint-fiber-product} and
\eqref{eq:aq-protwo-affine-kernel-character}.

For \(g\in M_{\mathrm{glob}}\), let \(f_g\) be its normalized
conjugating word, so that
\[
                 \pi(g)(x)=x,\qquad
                 \pi(g)(y)=f_g^{-1}yf_g.
\]
The degree filtration \(\mathcal F^nM_2\) is defined by
\(f-1\in(S,T)^n\), with \(x=1+S,y=1+T\).
Its degree-\(n\) symbols lie in the saturated integral lattice
\[
        L_n=\mathfrak{grt}(\mathbb Q_2)_n
                         \cap\operatorname{Lie}_{\mathbb Z_2}(S,T)_n.
\]
Willwacher's characteristic-two theorem
\cite[Theorem 1.3]{C5AWillwacher2026}, in the conventions of
Theorem~\ref{thm:aq-protwo-willwacher-input}, supplies the free
symbols
\[
 s_3=[S+T,[S,T]],\qquad
 s_{j+2}=\{[S,T],s_j\}\quad(j\ge3\text{ odd}).
\]

\begin{theorem}[An arithmetic free family for the global multiplier kernel]
\leavevmode\label{thm:aq-normalized-global-protwo-kernel}
Put
\begin{equation}\label{eq:aq-normalized-global-word-kernel}
 R_M=\{g\in M_{\mathrm{glob}}:
                 f_g=1\text{ in the free pro-two group}\}.
\end{equation}
Then \(R_M=M_{\mathrm{glob}}\cap\ker\pi\), and
\begin{equation}\label{eq:aq-normalized-global-image}
                     M_{\mathrm{glob}}/R_M\simeq M_2.
\end{equation}
This quotient is free pro-two on a countable family converging
to the identity.

Choose an arithmetic element
\(\sigma\in M_{\mathrm{glob}}\cap H_{\mathbb Q}\) with
\(\rho_2(\sigma)=2\).
There are elements
\[
 a_3=\sigma,\quad a_5,a_7,\ldots
                       \in M_{\mathrm{glob}}\cap H_{\mathbb Q}
\]
whose images \(\bar a_j=\pi(a_j)\) form such a basis and whose
leading reductions are \(s_j\).
One can choose \(h_*\in H_{\mathbb Q}\) with
\(\lambda_2(h_*)=-3\) so that \(a_{j+2}\) is
\([h_*,a_j]\) followed by inverse-square corrections.
The assertion about these corrections is equality in the based
pro-two image.

If \(F_r\) is free pro-two on \(z_3,\ldots,z_{2r+1}\), with
transition maps killing the last generator, then
\begin{equation}\label{eq:aq-normalized-inverse-limit}
       \varprojlim_rF_r\xrightarrow{\ \sim\ }M_2,\qquad
                          z_j\longmapsto\bar a_j.
\end{equation}
In particular \(H^2_{\mathrm{cts}}(M_2,\mathbb F_2)=0\).
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Section 2, equations (8)--(9), Theorem III]{C5AMagnus1937};
\citet[Chapter II, Section 4]{MilneCFT}.
The component results used here are Lemma~\ref{lem:aq-protwo-normalized-outer-injection}, Theorem~\ref{thm:aq-quadratic-restriction-surjective}, Lemma~\ref{lem:aq-protwo-degree-increase}, Proposition~\ref{prop:aq-protwo-integral-generation}, Proposition~\ref{prop:aq-protwo-multiplier-kernel-free}, with their source credits.}

\noindent\textit{Proof idea.}
The arithmetic commutator subgroup fills the based multiplier
kernel.  Starting from the prescribed arithmetic cubic seed, the
integral degree-increase argument constructs a free family with the
same leading symbols as the previously constructed basis.
Weighted Magnus expansion rules out relations.  Convergence of the
images then gives the inverse limit and a continuous splitting of
every central quadratic extension.

\begin{proof}
\proofanchor{thm:aq-normalized-global-protwo-kernel:proof}
For a multiplier-one pair, triviality of the based automorphism
makes \(f_g\) centralize \(y\).
Lemma~\ref{lem:aq-protwo-normalized-outer-injection} makes it a
power of \(y\), and its zero abelianization makes that power trivial.
This proves the equality defining \(R_M\).

The image of \(M_{\mathrm{glob}}\) lies in \(M_2\).
Conversely, the image of \(\overline{[H_{\mathbb Q},H_{\mathbb Q}]}\)
is exactly \(\mathcal E_2'\): it is compact, contains every
commutator of the surjective image \(\mathcal E_2\), and lies in
the closed derived subgroup.
Since \(\lambda\) has abelian target, this global arithmetic
commutator subgroup lies in \(M_{\mathrm{glob}}\cap H_{\mathbb Q}\).
Consequently
\begin{equation}\label{eq:aq-normalized-arithmetic-image}
       \pi(M_{\mathrm{glob}}\cap H_{\mathbb Q})
          =\pi(M_{\mathrm{glob}})=M_2.
\end{equation}
Compactness proves \eqref{eq:aq-normalized-global-image}.

\smallskip
\noindent\textbf{The arithmetic family.}
The arithmetic affine quotient supplies the required \(\sigma\).
The boundary congruence
\(\rho_2\equiv2m_3\pmod4\), in the proof of
Theorem~\ref{thm:aq-quadratic-restriction-surjective},
makes \(m_3(\sigma)\) odd.
The integral symbol lemma places its based image in
\(\mathcal F^3M_2\); the one-dimensional cubic component in
Willwacher's theorem makes the leading reduction exactly \(s_3\).

Choose a global cyclotomic unit \(u_*\) whose two-adic component
is \(-3\) and whose odd-prime components are one.
Arithmetic cyclotomic surjectivity supplies \(h_*\) with
\(\lambda(h_*)=u_*\).
Thus the integer \(-3\) is used only in the two-adic factor.

Suppose the arithmetic lifts through odd weight \(j\) have been
constructed.  In the based image set \(t=-3\).
Lemma~\ref{lem:aq-protwo-degree-increase} applies because
\(t\equiv5\pmod8\); it gives
\begin{equation}\label{eq:aq-normalized-degree-increase}
 \Delta_j(\bar a_j)
   =\pi(h_*)\bar a_j\pi(h_*)^{-1}\bar a_j^{-t^j}
      \in\mathcal F^{j+1}M_2,\qquad
 \Delta_j(\bar a_j)\equiv
       1+\{[S,T],s_j\}\pmod{2,(S,T)^{j+3}}.
\end{equation}
Its weight-\(j+1\) coefficient is even.
Every Hall word of this even weight uses at least two smaller odd
generators, so all its arithmetic Hall words have already been
constructed.  Their integral symbols form a basis of \(L_{j+1}\).
Saturation makes the unwanted coefficient an element of \(2L_{j+1}\).
Inverse even powers of these Hall words therefore cancel the
coefficient exactly.
Such corrections do not change the next reduced symbol:
their series are congruent to one modulo
\((2,(S,T)^{2(j+1)})\), and \(2(j+1)>j+2\).
The resulting \(\bar a_{j+2}\) has leading reduction
\(\{[S,T],s_j\}=s_{j+2}\).

Every operation has an arithmetic lift.
The compensated element is the image of
\(h_*a_jh_*^{-1}a_j^{-u_*^j}\).
The factor changing \([h_*,a_j]\) to this expression has exponent
\(-(u_*^j-1)\), an even profinite integer.
The subsequent even two-adic correction exponents have even
profinite lifts.  Profinite powering inside a compact procyclic
subgroup stays in the closed group
\(M_{\mathrm{glob}}\cap H_{\mathbb Q}\).
All the corrections can therefore be taken as inverse squares
of arithmetic elements, with the prescribed based images.

\smallskip
\noindent\textbf{Generation and absence of relations.}
The argument of Proposition~\ref{prop:aq-protwo-integral-generation}
uses only the reduced leading symbols.
Hall commutators in the new family reduce to the Willwacher basis
in every weight.  The saturated integral symbol lemma makes their
symbols an integral basis of \(L_n\).
Successively canceling these symbols expresses every element of
\(M_2\) in the closed subgroup generated by the \(\bar a_j\).
More explicitly, the corresponding approximation sets are
nonempty, closed and nested; compactness gives an element agreeing
in every degree, and the intersection of the filtration is trivial.

There are no relations.  We spell out the detection step in the
weighted Magnus argument
\cite[Section 2, equations (8)--(9), Theorem III]{C5AMagnus1937}.
In the free pro-two group on a convergent sequence \(z_j\), give
\(z_j-1\) weight \(j\).
A nonidentity word has a nonzero least-weight term, involving only
finitely many variables.  The primitive and Hall-saturation
argument of Proposition~\ref{prop:aq-protwo-multiplier-kernel-free}
makes this term an integral Lie polynomial.
Divide its Hall coefficients by their largest common power of two.
The resulting nonzero reduced Lie polynomial stays nonzero upon
substitution of the free symbols \(s_j\).
Thus its evaluation \(A\) in the actual integral leading symbols
is nonzero.

The induced leading based derivation is
\[
                  D_A(S)=0,\qquad D_A(T)=[T,A].
\]
Over \(\mathbb Q_2\), the associative centralizer of \(T\)
consists of series in \(T\) alone, by the coefficient-shifting
Magnus argument.
A homogeneous ordinary free Lie polynomial of degree at least
two in that centralizer is zero.
Our symbol has weight at least three, so \([T,A]\ne0\).
The word therefore induces a nontrivial based automorphism.
This is precisely the no-relations argument for the new seed,
and proves that the family is free.

\smallskip
\noindent\textbf{Convergence, the inverse limit, and cohomology.}
The images \(\bar a_j\) converge to the identity.
Indeed, the closed degree filtration has trivial intersection;
compactness implies that it is eventually contained in every open
neighborhood of the identity.
Convergence of the chosen lifts \(a_j\) in the full global group
is not required.

Kill all basis elements of weight greater than \(2r+1\).
The free universal property gives compatible maps \(M_2\to F_r\).
Conversely, the inclusion of the first \(r\) basis elements gives
a map \(F_r\to M_2\).
For a compatible system \((v_r)\), successive images differ by
elements of the closed normal subgroup generated by a tail.
Every open normal subgroup of \(M_2\) contains a sufficiently long
tail and its closed normal closure.  The images therefore converge.
Modulo any such open subgroup, the limit depends on a sufficiently
long finite prefix, which proves continuity of the limit map.
It is inverse to the compatible projections, proving
\eqref{eq:aq-normalized-inverse-limit}.

Finally, let \(z:M_2\times M_2\to\mathbb F_2\) be a normalized
continuous two-cocycle.
The compact pro-two extension on \(\mathbb F_2\times M_2\) has law
\[
                 (a,g)(b,h)=(a+b+z(g,h),gh).
\]
The lifts \((0,\bar a_j)\) converge to the identity.
The free universal property gives a continuous homomorphic section.
Writing it as \(g\mapsto(v(g),g)\), the homomorphism identity makes
\(z\) the coboundary of the continuous cochain \(v\).
This proves \(H^2_{\mathrm{cts}}(M_2,\mathbb F_2)=0\), with the
continuous cohomology convention of
\cite[Chapter II, Section 4]{MilneCFT}.

\smallskip
\noindent\textbf{A second splitting argument.}
There is also a direct argument for every extension
\(1\to K\to E\to M_2\to1\) with \(K\) a finite two-group.
The group \(E\) is pro-two. Choose an open subgroup \(U\le E\)
with \(U\cap K=1\), by separating the finitely many nonidentity
elements of \(K\) in finite quotients.
Its image \(U_0\) is an open subgroup of \(M_2\), and
\(U\to U_0\) is a homeomorphism.
All sufficiently late \(\bar a_j\) belong to \(U_0\).
Their unique lifts to \(U\) converge to one; choose arbitrary lifts
of the finitely many earlier generators.
The free universal property gives a continuous homomorphism
\(M_2\to E\) lifting every basis element, hence a section.
For \(K=\mathbb F_2\) this again proves the cohomological assertion.
\end{proof}

\begin{corollary}[The Frattini module and invariant quadratic characters]
\leavevmode\label{cor:aq-normalized-frattini-characters}
For the arithmetic family just constructed put
\[
 V_2=M_2/\overline{M_2^2[M_2,M_2]},\qquad
                         \Theta=\pi(h_*)-1.
\]
There is a topological module isomorphism
\begin{equation}\label{eq:aq-normalized-frattini-module}
 V_2\simeq\mathbb F_2[[\Theta]],\qquad
 [\bar a_{3+2r}]=\Theta^r[\bar a_3],\qquad
 \pi(h_*)=1+\Theta.
\end{equation}
The additive map
\(\mu=\rho_{2,2}/2:M_2\to\mathbb Z_2\) is surjective, with kernel
\(\mathcal E_{2,0}\).  Under the specified based maps,
\begin{equation}\label{eq:aq-normalized-two-global-quotients}
 N_{\mathrm{ar}}/(N_{\mathrm{ar}}\cap R_M)
       \simeq D_{\mathrm{rad}}/R_{\mathrm{rad}}
       \simeq\mathcal E_{2,0}.
\end{equation}
Moreover
\begin{equation}\label{eq:aq-normalized-invariant-characters}
 \begin{aligned}
 H^1_{\mathrm{cts}}(M_2,\mathbb F_2)^G
      &=\mathbb F_2(\mu\bmod2),\\
 H^1_{\mathrm{cts}}(\mathcal E_{2,0},\mathbb F_2)^G
      &=\mathbb F_2\eta_3.
 \end{aligned}
\end{equation}
Consequently every invariant quadratic character of
\(M_{\mathrm{glob}},N_{\mathrm{ar}}\), or \(D_{\mathrm{rad}}\)
that factors through its full based pro-two image factors through
the cubic coefficient \(m_3\), with division by eight on the last
two groups.
\end{corollary}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-protwo-invariant-quadratic-character}, with their source credits.}

\noindent\textit{Proof idea.}
The inverse-square corrections disappear in the Frattini quotient,
turning the arithmetic recurrence into multiplication by one formal
variable.  This gives the upper bound for invariant characters.
The affine translation and the cubic character give the nonzero
generators, while the actual joint image identifies the global
quotients.

\begin{proof}
\proofanchor{cor:aq-normalized-frattini-characters:proof}
The Frattini quotient of a free pro-two group on a convergent
countable basis is the product of the one-dimensional spaces
generated by its basis classes.
Indeed, continuous assignments of the convergent family to a finite
elementary abelian group have finite support and extend uniquely;
these finite quotients distinguish elements of the abelian quotient.
The inverse-square corrections vanish there, so
\[
                  [\bar a_{j+2}]=\Theta[\bar a_j].
\]
Sending \(\sum_{r\ge0}c_r\Theta^r\) to the convergent sum
\(\sum_{r\ge0}c_r[\bar a_{3+2r}]\) gives
\eqref{eq:aq-normalized-frattini-module}.

The exact affine image sends \(M_2\) onto the translations
\(2\mathbb Z_2\).
All commutators give even translations, while
\([c,\pi(h_*)]\) has translation
\(-2\rho_{2,2}(\pi(h_*))\).
The parity condition at multiplier \(-3\) makes the latter
coefficient odd, so this translation generates \(2\mathbb Z_2\).
Thus \(\mu\) is onto and its kernel is the affine kernel.

The actual joint image gives
\[
 N_{\mathrm{ar}}/R_{\mathrm{rad}}
       \simeq\mathcal E_{2,0}
                 \times\prod_{q\text{ odd prime}}2\widehat{\mathbb Z}.
\]
Projection to the first factor gives the image of \(N_{\mathrm{ar}}\)
under \(\pi\).
Imposing that every radical coordinate is zero gives the image of
\(D_{\mathrm{rad}}\), again all of \(\mathcal E_{2,0}\).
The respective kernels are
\(N_{\mathrm{ar}}\cap R_M\) and \(R_{\mathrm{rad}}\).
Compactness proves the topological isomorphisms in
\eqref{eq:aq-normalized-two-global-quotients}.

The image assertion for \(N_{\mathrm{ar}}\) also has a direct correction proof.
Given \(v\in\mathcal E_{2,0}\), choose
\(m\in M_{\mathrm{glob}}\) with \(\pi(m)=v\), and set
\(z=\rho_2(m)/2\in\widehat{\mathbb Z}\).
Evenness of \(\rho_2\) on the multiplier kernel makes this quotient
integral. Its two-adic component is \(\mu(v)=0\).
Since \(\pi(\sigma)\) lies in a pro-two group,
\(\pi(\sigma^z)=1\).
The cocycle is additive on \(M_{\mathrm{glob}}\), and
\(\rho_2(\sigma)=2\), so
\[
       \rho_2(m\sigma^{-z})=\rho_2(m)-2z=0,
       \qquad \pi(m\sigma^{-z})=v.
\]
This supplies the required lift in \(N_{\mathrm{ar}}\) directly.

An invariant continuous character of \(M_2\) annihilates
\(\Theta V_2\), so its space has dimension at most one.
The nonzero character \(\mu\bmod2\) is invariant under every element
of \(G\): affine conjugation multiplies \(\mu\) by the odd
two-adic multiplier.
This proves the first equality in
\eqref{eq:aq-normalized-invariant-characters} without any assumption
that another generator acts trivially.
For the second, conjugation on \(\mathcal E_{2,0}\) factors through
the full image \(\mathcal E_2\), so
Lemma~\ref{lem:aq-protwo-invariant-quadratic-character} applies.

\smallskip
\noindent\textbf{A second bound from the Frattini module.}
This argument bounds the second invariant-character space directly from
\eqref{eq:aq-normalized-frattini-module}.
Let \(\ell_r\) be the continuous functional dual to
\([\bar a_{3+2r}]\). Then
\[
 H^1_{\mathrm{cts}}(M_2,\mathbb F_2)
       =\bigoplus_{r\ge0}\mathbb F_2\ell_r,
       \qquad \ell_0=\mu\bmod2.
\]
The closure of \(\langle\bar a_3\rangle\) maps isomorphically to
\(\mathbb Z_2\) under \(\mu\), since \(\mu(\bar a_3)=1\).
It splits \(M_2\to\mathbb Z_2\).
An \(M_2\)-invariant character of \(\mathcal E_{2,0}\) consequently
extends to \(M_2\) by assigning zero to this section:
\(\chi(n\bar a_3^z)=\chi(n)\).
This is a continuous homomorphism, since invariance gives the
homomorphism law in the semidirect product.
Thus restriction gives the \(G\)-equivariant exact sequence
\[
 0\longrightarrow\mathbb F_2\ell_0
 \longrightarrow H^1_{\mathrm{cts}}(M_2,\mathbb F_2)
 \longrightarrow H^1_{\mathrm{cts}}(\mathcal E_{2,0},\mathbb F_2)^{M_2}
 \longrightarrow0.
\]
For \(\ell=\sum c_r\ell_r\), invariance of its class modulo
\(\ell_0\) under \(\pi(h_*)\) implies
\[
 \ell\circ\Theta=\sum_{r\ge1}c_r\ell_{r-1}
                          \in\mathbb F_2\ell_0.
\]
Hence \(c_r=0\) for \(r\ge2\). Modulo \(\ell_0\), the possible
invariant classes form a space of dimension at most one.
Every \(G\)-invariant character of \(\mathcal E_{2,0}\) is
\(M_2\)-invariant, so the same upper bound holds for the desired
space. The nonzero invariant \(\eta_3\) supplied by
Lemma~\ref{lem:aq-protwo-invariant-quadratic-character} attains it.

Finally the boundary congruence gives
\(\mu\equiv m_3\pmod2\) on \(M_2\), whereas
\(\eta_3=m_3/8\bmod2\) on \(\mathcal E_{2,0}\).
Pullback along the exact quotient maps proves the last assertion.
Its scope consists of characters factoring through the specified
pro-two image; it makes no assertion that every relative character
has this factorization.
\end{proof}

\begin{corollary}[The obstruction to an invariant extension]
\leavevmode\label{cor:aq-normalized-extension-obstruction}
Put \(U=G/M_{\mathrm{glob}}=\widehat{\mathbb Z}^{\times}\) and
\(W=W_{\mathrm{Fr},2}=H^1_{\mathrm{cts}}(M_2,\mathbb F_2)\), with its discrete
continuous \(U\)-action. There is an exact segment
\begin{equation}\label{eq:aq-normalized-extension-obstruction}
\begin{split}
0\longrightarrow\mathbb F_2(\mu\bmod2)
 &\longrightarrow H^1_{\mathrm{cts}}(M_{\mathrm{glob}},\mathbb F_2)^G\\
 &\longrightarrow H^1_{\mathrm{cts}}(R_M,\mathbb F_2)^G
 \xrightarrow{\ \mathrm{ob}\ }H^1_{\mathrm{cts}}(U,W).
\end{split}
\end{equation}
An invariant character of \(R_M\) has zero obstruction precisely
when it extends to a \(G\)-invariant continuous character of
\(M_{\mathrm{glob}}\). No surjectivity of the last arrow is asserted.
\end{corollary}
\sourcecredit{The sources cited with this argument are \citet[Chapter II, \S4, pp.~86--88]{MilneCFT}.
The component results used here are Theorem~\ref{thm:aq-normalized-global-protwo-kernel}, Corollary~\ref{cor:aq-normalized-frattini-characters}, with their source credits.}

\noindent\textit{Proof idea.}
Freeness supplies an extension before invariance is imposed. Its
failure to be invariant is a continuous cocycle with values in the
characters of the based image. Changing the extension changes this
cocycle by a coboundary.

\begin{proof}
\proofanchor{cor:aq-normalized-extension-obstruction:proof}
We give the continuous construction explicitly; the cohomological
conventions are those of \cite[Chapter II, \S4, pp.~86--88]{MilneCFT}.
Inflation and restriction first give the exact sequence of
\(U\)-modules
\begin{equation}\label{eq:aq-normalized-character-extension-sequence}
0\longrightarrow W
 \longrightarrow H^1_{\mathrm{cts}}(M_{\mathrm{glob}},\mathbb F_2)
 \longrightarrow H^1_{\mathrm{cts}}(R_M,\mathbb F_2)^{M_{\mathrm{glob}}}
 \longrightarrow0.
\end{equation}
The kernel assertion is the universal property of the quotient
\(M_{\mathrm{glob}}/R_M=M_2\). To prove surjectivity, take a
nonzero continuous invariant character
\(\chi:R_M\to\mathbb F_2\). Its kernel is closed and normal in
\(M_{\mathrm{glob}}\), and
\[
1\longrightarrow\mathbb F_2
 \longrightarrow M_{\mathrm{glob}}/\ker\chi
 \longrightarrow M_2\longrightarrow1
\]
is a central extension of pro-two groups. It splits continuously
by the finite-kernel splitting argument in
Theorem~\ref{thm:aq-normalized-global-protwo-kernel}. More explicitly,
an open subgroup disjoint from the finite kernel supplies unique
lifts of all sufficiently late free generators; these lifts converge
to one, and arbitrary lifts of the finitely many remaining generators
give a continuous section by the convergent-basis universal property.
Projection to the central factor then gives an extension
\(b:M_{\mathrm{glob}}\to\mathbb F_2\) of \(\chi\).
The zero character extends by zero.

All character spaces in this argument have discrete continuous
actions. Indeed, if \(J\) is one of the closed normal subgroups
under consideration and \(b:J\to\mathbb F_2\) is continuous,
choose an open normal subgroup \(O\) of \(G\) such that
\(O\cap J\subset\ker b\). For \(o\in O\) and \(j\in J\),
the commutator belongs to \(O\cap J\), so conjugation by \(o\)
fixes \(b\). Thus each character has an open stabilizer. Inner
automorphisms act trivially on characters of
\(M_{\mathrm{glob}}\); on the last term of
\eqref{eq:aq-normalized-character-extension-sequence}, invariance
under that group is part of the definition. The actions therefore
factor continuously through \(U\).

Now suppose \(\chi\) is \(G\)-invariant and choose an extension
\(b\) as above. Use the left action
\((g\cdot b)(m)=b(g^{-1}mg)\). The difference
\[
                 d_b(g)=g\cdot b-b
\]
vanishes on \(R_M\), so it is the inflation of a unique member
of \(W\). It is unchanged when \(g\) is multiplied by an element
of \(M_{\mathrm{glob}}\), and consequently defines a continuous
map on \(U\). Continuity also follows from the finite orbit of
\(b\). The equality
\[
 d_b(uv)=d_b(u)+u\cdot d_b(v)
\]
is the cocycle identity. Replacing \(b\) by \(b+w\), for
\(w\in W\), changes it by the coboundary \(u\cdot w-w\).
Thus \(\mathrm{ob}(\chi)=[d_b]\) is well-defined. It is additive,
as is seen by adding extensions. Its class vanishes exactly when
one can subtract a character in \(W\) from \(b\) and obtain an
invariant extension. Finally the invariant part of the kernel in
\eqref{eq:aq-normalized-character-extension-sequence} is
\(W^U=\mathbb F_2(\mu\bmod2)\), by
Corollary~\ref{cor:aq-normalized-frattini-characters}.
This proves exactness at every displayed term where it is asserted.
\end{proof}
\space

\section{The full cyclotomic action and the residual extension obstruction}
\label{sec:aq-cyclotomic-residual-obstruction}

The two statements below give the full cyclotomic action and the residual extension obstruction.

Keep the actual based quotient
\(\pi=\Phi_2:G\to\mathcal E_2\), and put
\[
 M_{\mathrm{glob}}=\ker\lambda,\qquad
 M_2=\mathcal E_2',\qquad
 R_M=M_{\mathrm{glob}}\cap\ker\pi.
\]
Theorem~\ref{thm:aq-normalized-global-protwo-kernel} identifies
\(M_{\mathrm{glob}}/R_M\) with \(M_2\).
Let \(a_3,a_5,\ldots\) and \(h_*\) be its arithmetic family and
chosen conjugating element. Write
\[
 V_2=M_2/\overline{M_2^2[M_2,M_2]},\qquad
 e=[\pi(a_3)],\qquad \Theta=\pi(h_*)-1.
\]
Here the last expression denotes the conjugation operator minus the
identity on the Frattini quotient.
Corollary~\ref{cor:aq-normalized-frattini-characters} gives
\[
 V_2=\mathbb F_2[[\Theta]]e,\qquad
 [\pi(a_{3+2r})]=\Theta^r e\quad(r\geq0).
\]
These arithmetic generators and integral lifts use Willwacher's
characteristic-two theorem
\cite[Theorem 1.3]{C5AWillwacher2026} through the already proved
integral-generation and normalized-image results.

Set
\[
 U=G/M_{\mathrm{glob}}\simeq\widehat{\mathbb Z}^{\,\times}.
\]
Conjugation on \(V_2\) factors through \(U\), since the image of
\(M_{\mathrm{glob}}\) is \(M_2\) and inner automorphisms act trivially
on its Frattini quotient. We use the decomposition
\[
 U=\Gamma_{\mathrm{cyc},2}\times U_{\mathrm{cyc},0},\qquad
 \Gamma_{\mathrm{cyc},2}=1+4\mathbb Z_2,\qquad
 U_{\mathrm{cyc},0}=\{\pm1\}\times
                  \prod_{q\text{ odd prime}}\mathbb Z_q^\times .
\]
The first factor has odd-prime components one. Its topological generator
\(\gamma=\lambda(h_*)\) has two-adic component \(-3\), with every
odd-prime component one. We identify its powers \(\gamma^x\) with
\(x\in\mathbb Z_2\).
For \(u\in U\), let \(\langle u_2\rangle\) be the unique element of
\(1+4\mathbb Z_2\) differing from \(u_2\) by a sign, and put
\[
 \alpha_2(u)=\frac{\log\langle u_2\rangle}{\log(-3)}
             \in\mathbb Z_2.
\]
This is the two-adic exponent of the \(\Gamma_{\mathrm{cyc},2}\)
component of \(u\). In particular
\(\alpha_2(\gamma)=1\) and
\(\ker\alpha_2=U_{\mathrm{cyc},0}\).

\begin{proposition}[The full cyclotomic Frattini action]
\leavevmode\label{prop:aq-full-cyclotomic-frattini-action}
Under \(V_2=\mathbb F_2[[\Theta]]e\), the full cyclotomic action is
\[
 u\cdot F(\Theta)e=(1+\Theta)^{\alpha_2(u)}F(\Theta)e
 \qquad(u\in U).
\]
The binomial series is interpreted in
\(\mathbb F_2[[\Theta]]\). The subgroup \(U_{\mathrm{cyc},0}\)
acts trivially.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Chapter II, Proposition 1.11, p.~62]{MilneCFT};
\citet[Chapter II, Section 4, pp.~86--87, especially Proposition 4.2]{MilneCFT}.
The component results used here are Theorem~\ref{thm:aq-protwo-exact-native-image}, Lemma~\ref{lem:aq-radical-protwo-intersection}, with their source credits.}

\begin{proof}
\proofanchor{prop:aq-full-cyclotomic-frattini-action:proof}
First determine the two based multiplier cosets that can contribute
to \(U_{\mathrm{cyc},0}\). Theorem~\ref{thm:aq-protwo-exact-native-image}
identifies the actual based image with
\[
 \mathcal E_2=C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2
             =\langle c,h\rangle ,
 \qquad c^2=1,\quad h=\pi(h_*),
\]
and identifies its abelianization by the two-adic multiplier.
Thus a based element with multiplier one belongs to \(M_2\).
Its conjugation action on \(V_2\) is trivial.
An element with multiplier minus one belongs to the coset \(cM_2\),
so its action on \(V_2\) is the action of \(c\).

For that action use the completed Alexander calculation in the proof
of Lemma~\ref{lem:aq-radical-protwo-intersection}, applied to the
present free-product pair. The index-two subgroup is free pro-two on
\(h,d=chc\). Put
\[
 b=[c,h]=dh^{-1}.
\]
Its kernel under the map sending both \(h\) and \(d\) to the generator
of \(\mathbb Z_2\) is \(M_2\). The completed abelianization of this
kernel is the rank-one completed Alexander module generated by the
class of \(b\), with the completed group ring in \(h\) acting by
conjugation.

The identities
\[
 cbc=b^{-1},\qquad chc=bh
\]
determine the action of \(c\) on that module.
Conjugation by \(b\) is trivial after abelianizing \(M_2\), so
conjugation by \(c\) commutes there with conjugation by \(h\).
Since it sends the generating class of \(b\) to its negative,
it is multiplication by \(-1\) on the entire completed Alexander
module. Modulo two its action on \(V_2\) is therefore the identity.

Every element of \(U_{\mathrm{cyc},0}\) has based multiplier one
or minus one. The preceding coset calculations show that all such
elements act trivially. On the remaining factor, \(\gamma\) acts by
\(1+\Theta\), by the definition of \(\Theta\). Continuity and density
of the integral powers of \(\gamma\) give the action
\((1+\Theta)^x\) for every \(x\in\mathbb Z_2\).
Decomposing \(u\) into its two factors gives the formula.
\end{proof}

\begin{proof}[Alternative proof by units of the completed ring]
\proofanchor{prop:aq-full-cyclotomic-frattini-action:proof-units}
The \(U\)-action commutes with the action of \(\gamma\), because
\(U\) is abelian. Hence every acting automorphism of
\(\mathbb F_2[[\Theta]]e\) commutes with multiplication by \(\Theta\).
A continuous \(\mathbb F_2\)-linear endomorphism with this property is
multiplication by its value at \(e\): this holds on polynomials and
then on the completed ring by continuity. An automorphism is therefore
multiplication by a unit. Evaluating at \(e\) gives a continuous
homomorphism
\[
 U\longrightarrow\mathbb F_2[[\Theta]]^\times
                =1+\Theta\mathbb F_2[[\Theta]].
\]

This unit group is pro-two and torsion-free. Its finite quotients
modulo powers of \(\Theta\) are two-groups. If a nonidentity unit has
least nonconstant term \(\Theta^d\), its \(2^r\)-th power has least
nonconstant term \(\Theta^{2^rd}\), and is never one.
Thus no nontrivial finite-order element occurs.
The sign factor of \(U_{\mathrm{cyc},0}\) is killed.
For an odd prime \(q\), the finite torsion factor of
\(\mathbb Z_q^\times\) is killed by torsion-freeness, and the pro-\(q\)
factor \(1+q\mathbb Z_q\) has trivial image in a pro-two group.
Consequently every individual odd-prime factor acts trivially.
The subgroup of finite-support elements is dense in their full
product, so continuity kills the entire product.

The action thus factors through \(\Gamma_{\mathrm{cyc},2}\).
Its generator acts as \(1+\Theta\), and continuity again yields
the asserted binomial action for the two-adic exponent \(\alpha_2(u)\).
\end{proof}

Let
\[
 W_{\mathrm{Fr},2}
       =H^1_{\mathrm{cts}}(M_2,\mathbb F_2)
       =\operatorname{Hom}_{\mathrm{cts}}(V_2,\mathbb F_2).
\]
We give this continuous dual its discrete topology.
Its action is contragredient:
\((u\ell)(v)=\ell(u^{-1}v)\).
Each continuous functional factors through a finite quotient of \(V_2\),
so its stabilizer is open; this is a discrete continuous \(U\)-module.

The function description below is a continuous coinduction calculation.
The algebraic Shapiro lemma is recorded by J.~S.~Milne
\cite[Chapter II, Proposition 1.11, p.~62]{MilneCFT}.
His continuous-cochain conventions and finite-quotient passage appear
in \cite[Chapter II, Section 4, pp.~86--87, especially Proposition 4.2]{MilneCFT}.
These are precedents for the method. The special case with the closed
subgroup \(U_{\mathrm{cyc},0}\) is proved explicitly here.

\begin{proposition}[The explicit residual extension obstruction]
\leavevmode\label{prop:aq-explicit-residual-extension-obstruction}
There is a continuous-module identification
\[
 W_{\mathrm{Fr},2}\simeq C_{\mathrm{cts}}(\mathbb Z_2,\mathbb F_2),
\]
where the function space has its discrete topology,
\(\gamma^t\) acts by \(f(x)\mapsto f(x+t)\), and
\(U_{\mathrm{cyc},0}\) acts trivially.
Under this identification,
\[
 H^1_{\mathrm{cts}}(U,W_{\mathrm{Fr},2})
 \simeq
 \operatorname{Hom}_{\mathrm{cts}}(U_{\mathrm{cyc},0},\mathbb F_2)
 \simeq
 \mathbb F_2\oplus
       \bigoplus_{q\text{ odd prime}}\mathbb F_2 .
\]
In particular, Corollary~\ref{cor:aq-normalized-extension-obstruction}
takes the exact form
\[
 \begin{aligned}
 0\longrightarrow \mathbb F_2(\mu\bmod2)
 &\longrightarrow H^1_{\mathrm{cts}}(M_{\mathrm{glob}},\mathbb F_2)^G\\
 &\longrightarrow H^1_{\mathrm{cts}}(R_M,\mathbb F_2)^G\\
 &\xrightarrow{\ \mathfrak o\ }
   \operatorname{Hom}_{\mathrm{cts}}(U_{\mathrm{cyc},0},\mathbb F_2).
 \end{aligned}
\]
The first term is inflated from \(M_2\), where
\(\mu=\rho_{2,2}/2\). An invariant character of \(R_M\) extends
invariantly to \(M_{\mathrm{glob}}\) if and only if its obstruction
\(\mathfrak o\) is zero. No surjectivity onto the last term is asserted.
\end{proposition}
\sourcecredit{The component results used here are Corollary~\ref{cor:aq-normalized-extension-obstruction}, Corollary~\ref{cor:aq-normalized-frattini-characters}, with their source credits.}

\begin{proof}
\proofanchor{prop:aq-explicit-residual-extension-obstruction:proof}
For \(\ell\in W_{\mathrm{Fr},2}\), define
\[
 f_\ell(x)=\ell(\gamma^{-x}e)\qquad(x\in\mathbb Z_2).
\]
The negative exponent is required by the contragredient action:
\[
 f_{\gamma^t\ell}(x)
  =\ell(\gamma^{-t}\gamma^{-x}e)=f_\ell(x+t).
\]
The preceding proposition makes the complementary factor act
trivially.

To check that this is the full continuous function space, fix \(n\geq0\).
In characteristic two,
\[
 (1+\Theta)^{2^n}-1=\Theta^{2^n}.
\]
Consequently
\[
 V_2/\Theta^{2^n}V_2
 \simeq
 \mathbb F_2[\Gamma_{\mathrm{cyc},2}/
                         \Gamma_{\mathrm{cyc},2}^{\,2^n}]e .
\]
The classes \(\gamma^{-j}e\), for \(j\) modulo \(2^n\), form its
group-algebra basis. Dualizing gives all functions on
\(\mathbb Z/2^n\mathbb Z\). Every continuous functional on \(V_2\)
kills some \(\Theta^N V_2\), and hence kills \(\Theta^{2^n}V_2\)
for sufficiently large \(n\). Conversely every continuous
\(\mathbb F_2\)-valued function on \(\mathbb Z_2\) factors through
such a finite quotient. Passing to this increasing union proves
the asserted discrete-module identification.
Its \(\Gamma_{\mathrm{cyc},2}\)-invariants are exactly the constants.

Let \(b:\Gamma_{\mathrm{cyc},2}\to W_{\mathrm{Fr},2}\) be a
continuous one-cocycle, writing the first group additively.
Set
\[
 F(x)=b(x)(0).
\]
This is continuous: \(b\) is continuous into the discrete function
module and evaluation at zero is continuous.
The cocycle identity evaluated at zero gives
\[
 F(x+t)=F(x)+b(t)(x).
\]
Thus
\[
 b(t)(x)=F(x+t)-F(x),
\]
so \(b\) is the coboundary of \(F\).
This proves
\(H^1_{\mathrm{cts}}(\Gamma_{\mathrm{cyc},2},W_{\mathrm{Fr},2})=0\)
without an appeal to an abstract closed-subgroup version of Shapiro.

Now take a continuous cocycle \(b:U\to W_{\mathrm{Fr},2}\).
Since \(U_{\mathrm{cyc},0}\) acts trivially, its restriction there
is a continuous homomorphism. For \(u_0\in U_{\mathrm{cyc},0}\)
and \(t\in\Gamma_{\mathrm{cyc},2}\), the two cocycle expansions of
\(u_0t=tu_0\) give
\[
 b(u_0)+b(t)=b(t)+t\,b(u_0).
\]
Hence \(b(u_0)\) is a constant function.
The map
\[
 [b]\longmapsto\bigl(u_0\longmapsto b(u_0)(0)\bigr)
\]
is well defined on cohomology, because a coboundary vanishes on
\(U_{\mathrm{cyc},0}\). Every continuous homomorphism from that
factor to \(\mathbb F_2\) gives a cocycle on \(U\) by viewing its
values as constant functions. If the displayed map is zero,
the cocycle descends to \(\Gamma_{\mathrm{cyc},2}\), where the
contracting calculation just made kills it. This proves the first
cohomology isomorphism.

A continuous homomorphism from the product \(U_{\mathrm{cyc},0}\)
to the finite discrete group \(\mathbb F_2\) has finite support.
The sign factor contributes one line. For an odd prime \(q\),
the pro-\(q\) subgroup contributes none, and the cyclic finite
quotient \(\mathbb F_q^\times\) contributes its single quadratic
character. This gives the stated direct sum.

Finally apply the already proved exact segment
\eqref{eq:aq-normalized-extension-obstruction}.
Its connecting map sends an invariant character \(\chi\) of \(R_M\)
to the class of \(g\mapsto g\cdot b-b\), where \(b\) is any
continuous character of \(M_{\mathrm{glob}}\) extending \(\chi\).
The differences factor through \(M_2\), and therefore lie in
\(W_{\mathrm{Fr},2}\). The preceding isomorphism identifies its
class with \(\mathfrak o(\chi)\).
The first term is the invariant line
\(W_{\mathrm{Fr},2}^{U}=\mathbb F_2(\mu\bmod2)\), as in
Corollary~\ref{cor:aq-normalized-frattini-characters}.
This gives exactly the printed segment and extension criterion.
\end{proof}

\begin{proof}[Alternative proof by the shifted continuous dual]
\proofanchor{prop:aq-explicit-residual-extension-obstruction:proof-shift}
Let \(\ell_j\) extract the coefficient of \(\Theta^j e\).
Continuity gives
\[
 W_{\mathrm{Fr},2}=\bigoplus_{j\geq0}\mathbb F_2\ell_j,\qquad
 \ell_j\circ\Theta=\ell_{j-1},\quad \ell_{-1}=0.
\]
Thus precomposition by \(\Theta\) is a surjective left shift.
Write \(T\) for the action of \(\gamma\) on the dual.
By the contragredient convention,
\[
 (T-1)\ell
    =\ell\circ\bigl((1+\Theta)^{-1}-1\bigr)
    =-\ell\circ\Theta(1+\Theta)^{-1}.
\]
Precomposition by \((1+\Theta)^{-1}\) is an automorphism of the
continuous dual and commutes with this shift.
Therefore \(T-1\) is surjective.

We verify the continuous procyclic-cocycle assertion needed here.
Any \(w\in W_{\mathrm{Fr},2}\) lies in the dual of
\(V_2/\Theta^{2^n}V_2\) for some \(n\); on this finite module,
\(T^{2^n}=1\). Define on integral powers
\[
 b_w(\gamma^k)=\sum_{j=0}^{k-1}T^j w\qquad(k\geq0).
\]
The sum over \(2^{n+1}\) consecutive powers is zero: it consists of
two identical orbit sums and the coefficients have characteristic two.
The formula consequently defines a cocycle on the finite cyclic
quotient of order \(2^{n+1}\), whose action factors through order
\(2^n\). Inflation supplies a continuous cocycle on
\(\Gamma_{\mathrm{cyc},2}\) with value \(w\) at \(\gamma\).
Conversely that value determines any continuous cocycle, first on
integral powers and then on their dense closure.
It follows that
\[
 H^1_{\mathrm{cts}}(\Gamma_{\mathrm{cyc},2},W_{\mathrm{Fr},2})
     =W_{\mathrm{Fr},2}/(T-1)W_{\mathrm{Fr},2}=0.
\]

For a cocycle on \(U=\Gamma_{\mathrm{cyc},2}\times U_{\mathrm{cyc},0}\),
the first proposition makes restriction to the second factor a
homomorphism. Commuting that factor with \(\Gamma_{\mathrm{cyc},2}\)
forces its values into the invariant line
\(W_{\mathrm{Fr},2}^{\Gamma_{\mathrm{cyc},2}}\).
Subtract its constant-valued inflated cocycle. The remainder descends
to \(\Gamma_{\mathrm{cyc},2}\), where the just-proved vanishing
makes it a coboundary. This again gives the natural isomorphism
with \(\operatorname{Hom}_{\mathrm{cts}}
(U_{\mathrm{cyc},0},\mathbb F_2)\).
The finite-support decomposition and the exact extension segment
follow as above from the product of local units and
Corollary~\ref{cor:aq-normalized-extension-obstruction}.
\end{proof}

The calculation determines the group in which the remaining
invariant-extension obstruction takes its values. It does not prove
that each obstruction occurs or that each obstruction vanishes.
In particular, it gives no vanishing assertion for
\(B_{\mathrm{rel}}\).
\space
\section{All dyadic leading images and invariant characters}
\label{sec:aq-native-all-degree-dyadic}

We now assemble the complete theorem.
Retain \(G=\widehat{\mathrm{GT}}\), its actual arithmetic image
\(H_{\mathbb Q}\), and the canonical groups
\(M_{\mathrm{glob}},N_{\mathrm{ar}},K_{\mathrm{ar}},
D_{\mathrm{rad}},R_{\mathrm{rad}}\) and \(B_{\mathrm{rel}}\).
Set \(\pi=\Phi_2\) and
\[
 X_2=H^1_{\mathrm{cts}}(N_{\mathrm{ar}},\mathbb F_2)^G,\qquad
 F^nM_{\mathrm{glob}}
 =\{g\in M_{\mathrm{glob}}:f_g-1\in(S,T)^n\},
\]
\[
 L_n=\mathfrak{grt}_1(\mathbb Q_2)_n
          \cap\operatorname{Lie}_{\mathbb Z_2}(S,T)_n .
\]
The normalized word \(f_g\) belongs to the actual based dyadic
action. All cohomology is continuous, with trivial coefficient action
unless an action is displayed.

The integral-generation components use Willwacher's characteristic-two
generators and freeness \cite[Theorem 1.3]{C5AWillwacher2026}.
The method of noncommutative series in the preceding freeness
argument is credited to Magnus
\cite[Section 2, equations (8)--(9), Theorem III]{C5AMagnus1937}.
The continuous-character conventions are those of
\cite[Chapter II, Section 4, pp.~86--88]{MilneCFT}.
The additional human inputs to the component theorems remain credited
at those results; the assembled GT assertion is proved below.

\begin{theorem}[All dyadic leading images and invariant characters]
\leavevmode\label{thm:aq-native-all-degree-dyadic}
For every \(n\geq3\), the full and arithmetic leading images are
\[
 \operatorname{in}_n(F^nM_{\mathrm{glob}})
 =\operatorname{in}_n(F^nM_{\mathrm{glob}}\cap H_{\mathbb Q})
 =L_n .
\]
Arithmetic odd-degree elements freely generate this integral graded
Ihara Lie algebra, and their reductions are Willwacher's
characteristic-two generators.
The full group \(G\) and \(H_{\mathbb Q}\) have the same image in
\(\operatorname{Aut}(\widehat F_2^{(2)})\).
The subgroup \(R_{\mathrm{rad}}\) is closed and normal, and
\[
 G=R_{\mathrm{rad}}H_{\mathbb Q},\qquad
 B_{\mathrm{rel}}\simeq
 R_{\mathrm{rad}}/
 \overline{[G,R_{\mathrm{rad}}](R_{\mathrm{rad}}\cap H_{\mathbb Q})}.
\]
Put \(m_3(g)=[S^2T]f_g\) and
\(\eta_3=m_3/8\bmod2\) on \(N_{\mathrm{ar}}\).
Then \(\eta_3\in X_2\), and
\[
 \ker\!\left(X_2\longrightarrow
       H^1_{\mathrm{cts}}(R_{\mathrm{rad}},\mathbb F_2)\right)
 =\left(\bigoplus_{q\text{ odd prime}}\mathbb F_2\psi_q\right)
       \oplus\mathbb F_2\eta_3 .
\]
Arithmetic restriction to \(K_{\mathrm{ar}}\) is injective on this
kernel. The image \(M_2=\pi(M_{\mathrm{glob}})\) is the free pro-two
group on a convergent family with one arithmetic image generator
in each odd degree at least three.
Its integral mass
\(\mu=\rho_{2,2}/2:M_2\to\mathbb Z_2\) is surjective.
The images of \(N_{\mathrm{ar}}\) and \(D_{\mathrm{rad}}\) are both
\(\mathcal E_{2,0}=\ker\mu\), and
\[
 H^1_{\mathrm{cts}}(M_2,\mathbb F_2)^G
       =\mathbb F_2(\mu\bmod2),\qquad
 H^1_{\mathrm{cts}}(\mathcal E_{2,0},\mathbb F_2)^G
       =\mathbb F_2\eta_3 .
\]
\end{theorem}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-normalized-global-protwo-kernel}, Corollary~\ref{cor:aq-normalized-frattini-characters}, Lemma~\ref{lem:aq-protwo-integral-symbol}, Proposition~\ref{prop:aq-protwo-integral-generation}, Theorem~\ref{thm:aq-protwo-exact-native-image}, Lemma~\ref{lem:aq-radical-protwo-intersection}, Lemma~\ref{lem:aq-normal-factor-relative-quotient}, Theorem~\ref{thm:aq-primary-residual-restriction}, with their source credits.}

\begin{proof}[Proof using global profinite powers]
\proofanchor{thm:aq-native-all-degree-dyadic:proof}
\leavevmode\par
\paragraph{The global filtration.}
The filtration on the global multiplier kernel is the inverse image
of the based Magnus filtration:
\[
 F^nM_{\mathrm{glob}}
 =\{g\in M_{\mathrm{glob}}:f_g-1\in(S,T)^n\}
 =M_{\mathrm{glob}}\cap\pi^{-1}(\mathcal F^nM_2).
\]
This is an equality by the definition of the normalized dyadic word.
The word is uniquely determined by the based action and zero
abelianization: the centralizer of \(y\) is its procyclic subgroup,
whose intersection with the normalized commutator words is trivial.
Theorem~\ref{thm:aq-normalized-global-protwo-kernel} already proves
this precise identification. The positive-root mass is \(\rho_{2,2}/2\), with the common
arithmetic normalization of
Corollary~\ref{cor:aq-normalized-frattini-characters}.

\paragraph{Every leading image, including the arithmetic one.}
Put
\[
 L_n=\mathfrak{grt}_1(\mathbb Q_2)_n
               \cap\operatorname{Lie}_{\mathbb Z_2}(S,T)_n.
\]
By Lemma~\ref{lem:aq-protwo-integral-symbol}, the leading symbol of
any element of \(F^nM_{\mathrm{glob}}\) belongs to \(L_n\).
For the reverse inclusion use the global arithmetic elements
\(a_3,a_5,\ldots\) of
Theorem~\ref{thm:aq-normalized-global-protwo-kernel}. Their based symbols
are the characteristic-two generators of Willwacher after reduction.
The integral-symbol saturation and Hall-basis conclusions proved in
Proposition~\ref{prop:aq-protwo-integral-generation}, applied to this family,
say that their Hall words of weight \(n\) form a
\(\mathbb Z_2\)-basis of \(L_n\). The construction for this
prescribed arithmetic seed and its corrections is part of the
normalized-image theorem's proof, not an assumption about arbitrary
lifts.

Each such Hall word is the leading symbol of the corresponding
finite group commutator in the \(a_j\), hence is realized by an
actual element of \(M_{\mathrm{glob}}\cap H_{\mathbb Q}\).
There are only finitely many such words in each fixed weight.
For prescribed coefficients \(t_i\in\mathbb Z_2\), choose
\(\widetilde t_i\in\widehat{\mathbb Z}\) with dyadic component
\(t_i\). The continuous profinite power of each global commutator
by \(\widetilde t_i\) is still arithmetic and in the global
multiplier kernel. Its based symbol is multiplied by \(t_i\).
The finite product of these powers has symbol equal to the requested
linear combination, because the degree-\(n\) symbol map is additive.
Thus every vector of \(L_n\) is realized arithmetically, and
\[
 \operatorname{in}_n(F^nM_{\mathrm{glob}})
 =\operatorname{in}_n(F^nM_{\mathrm{glob}}\cap H_{\mathbb Q})=L_n
 \qquad(n\ge3).
\]
An empty Hall basis gives the same conclusion when \(L_n=0\).
The same integral Hall-basis statement identifies
\(\bigoplus_{n\ge3}L_n\), with the Ihara bracket, with the free
weighted Lie algebra over \(\mathbb Z_2\) on those odd symbols.
Indeed the map from the free Lie algebra sends a Hall basis to a
basis in every weight, so it is bijective weight by weight and
respects the bracket. This proves exactly the original integral
freeness and reduction clauses.

\paragraph{The action and relative quotient.}
Theorem~\ref{thm:aq-protwo-exact-native-image} gives
\(\pi(G)=\pi(H_{\mathbb Q})=\mathcal E_2\) for the actual based
maps. Lemma~\ref{lem:aq-radical-protwo-intersection} strengthens
this to the actual joint image and proves
\(G=R_{\mathrm{rad}} H_{\mathbb Q}\).
The subgroup \(R_{\mathrm{rad}}=D_{\mathrm{rad}}\cap\ker\pi\)
is closed and normal, as the intersection of the displayed closed
normal kernels. Apply
Lemma~\ref{lem:aq-normal-factor-relative-quotient} with
\((N,H,L)=(N_{\mathrm{ar}},H_{\mathbb Q},R_{\mathrm{rad}})\).
Its hypotheses hold by that equality, and its precise conclusion is
\[
 B_{\mathrm{rel}}\simeq
 R_{\mathrm{rad}}\big/
 \overline{[G,R_{\mathrm{rad}}]
                    (R_{\mathrm{rad}}\cap H_{\mathbb Q})}.
\]
This is the required topological quotient; it makes no claim that
this quotient is trivial.

\paragraph{The quadratic kernel at the radical residual.}
The cubic character
\(\eta_3=m_3/8\bmod2\) on \(N_{\mathrm{ar}}\) is a continuous
\(G\)-invariant character by the cubic-coefficient and invariant-
quadratic-character lemmas. Define
\[
 \Sigma=\mathbb F_2\eta_3\oplus
                 \bigoplus_{q\text{ odd prime}}\mathbb F_2\psi_q.
\]
Theorem~\ref{thm:aq-primary-residual-restriction} proves
\(\ker(X_2\to H^1(E_2,\mathbb F_2))=\Sigma\), with
\(E_2\subset R_{\mathrm{rad}}\). Therefore the kernel of
restriction to \(R_{\mathrm{rad}}\) is contained in \(\Sigma\).
Conversely every \(\psi_q\) vanishes on \(D_{\mathrm{rad}}\),
hence on \(R_{\mathrm{rad}}\). The based action of an element of
\(R_{\mathrm{rad}}\) is trivial, so its normalized dyadic word
is one and \(m_3=0\); hence \(\eta_3\) vanishes there too.
This proves the exact original equality at \(R_{\mathrm{rad}}\).
Every element of the direct sum has finite support, as in the
proved primary theorem.

Arithmetic restriction is injective on this kernel. If a character
in it also vanishes on \(K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap
H_{\mathbb Q}\), write any \(n\in N_{\mathrm{ar}}\) as
\(n=rh\) using \(G=R_{\mathrm{rad}} H_{\mathbb Q}\).
Since \(r,n\in N_{\mathrm{ar}}\), one has
\(h\in K_{\mathrm{ar}}\). Both character values vanish, so the
character vanishes on all of \(N_{\mathrm{ar}}\).

\paragraph{The normalized free quotient and its two invariant lines.}
Theorem~\ref{thm:aq-normalized-global-protwo-kernel} proves that
\(M_2\) is free pro-two on the images of an actual arithmetic
family, one in each odd degree at least three, converging to one.
Only the images are asserted to converge. Corollary~\ref{cor:aq-normalized-frattini-characters} proves the surjectivity
of \(\mu=\rho_{2,2}/2\), identifies both global images with
\(\mathcal E_{2,0}=\ker\mu\), and proves the exact equalities
\[
 H^1(M_2,\mathbb F_2)^G=\mathbb F_2(\mu\bmod2),\qquad
 H^1(\mathcal E_{2,0},\mathbb F_2)^G=\mathbb F_2\eta_3.
\]
These are all the remaining clauses of the theorem.
No conclusion about invariant characters outside the based quotient
has entered the argument.

\paragraph{Scope of the argument.}
The component results are the preceding theorems. The additional
assembly steps are finite arithmetic lifting of each
fixed-weight Hall combination, passage from the smaller residual
kernel to the radical residual, and the elementary arithmetic
injectivity argument, all written above. No additional hypothesis,
terminal obstruction surjectivity or relative vanishing is asserted.
\end{proof}

\begin{proof}[Alternative proof using powers in the dyadic image]
\proofanchor{thm:aq-native-all-degree-dyadic:proof-dyadic-powers}
\leavevmode\par
\paragraph{Data and component results}\label{par:aq-native-all-degree-alt-1}

All groups are profinite, all homomorphisms and actions are continuous, and generated and commutator subgroups are closed. Let

\[
G=\widehat{\mathrm{GT}},\qquad H_{\mathbb Q}\subseteq G
\]

be the full group and its actual arithmetic image. In particular \(H_{\mathbb Q}\) is compact and closed. Use the following definitions

\[
M_{\mathrm{glob}}=\ker\lambda,\quad N_{\mathrm{ar}}=\ker(\lambda,\rho_2),\quad K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H_{\mathbb Q},
\]

\[
D_{\mathrm{rad}}=N_{\mathrm{ar}}\cap\bigcap_{q\text{ odd prime}}\ker\rho_q,
\qquad \pi=\Phi_2:G\to\mathcal E_2,
\qquad R_{\mathrm{rad}}=D_{\mathrm{rad}}\cap\ker\pi,
\]

\[
B_{\mathrm{rel}}=N_{\mathrm{ar}}/\overline{[G,N_{\mathrm{ar}}]K_{\mathrm{ar}}},
\qquad X_2=\operatorname{Hom}_{\mathrm{cts}}(N_{\mathrm{ar}},\mathbb F_2)^G.
\]

For \(g\in M_{\mathrm{glob}}\), the normalized word \(f_g\) is that of its actual based dyadic image \(\pi(g)\). It has zero abelianization. The ordinary word-degree filtration and lattices are

\[
F^nM_{\mathrm{glob}}=\{g\in M_{\mathrm{glob}}:f_g-1\in(S,T)^n\},
\qquad
L_n=\mathfrak{grt}_1(\mathbb Q_2)_n
       \cap\operatorname{Lie}_{\mathbb Z_2}(S,T)_n.
\]

The proof uses the following three groups of previously established results.

\textbf{I1 — exact based image and ordinary integral symbols.}
Theorem~\ref{thm:aq-protwo-exact-native-image},
Lemma~\ref{lem:aq-protwo-integral-symbol}, and
Proposition~\ref{prop:aq-protwo-integral-generation} give the following
statements. The actual images satisfy

\[
\pi(G)=\pi(H_{\mathbb Q})=\mathcal E_2.
\]

Its multiplier-one subgroup is \(M_2=\mathcal E_2'\). The integral-symbol lemma places each leading word-degree form in \(L_n\). The integral-generation theorem supplies a convergent odd-degree free pro-two basis of \(M_2\), whose leading Hall symbols form an integral basis in each \(L_n\), with the stated characteristic-two generator reductions. The leading additive law, Ihara bracket and continuous two-adic powers in this pro-two group are compatible in the stated way.

\textbf{I2 — the normalized-image statements.}
Theorem~\ref{thm:aq-normalized-global-protwo-kernel} and
Corollary~\ref{cor:aq-normalized-frattini-characters} give

\begin{equation}\label{eq:aq-native-all-degree-alt-1-1}
R_M=M_{\mathrm{glob}}\cap\ker\pi=\{g\in M_{\mathrm{glob}}:f_g=1\},
\qquad \pi(M_{\mathrm{glob}}\cap H_{\mathbb Q})=\pi(M_{\mathrm{glob}})=M_2.
\end{equation}

They supply actual elements \(a_3,a_5,\ldots\in M_{\mathrm{glob}}\cap H_{\mathbb Q}\) with dyadic images \(p_j=\pi(a_j)\) that converge and freely generate \(M_2\). Their ordinary integral leading Hall symbols are the bases just described, and their reductions are Willwacher's specified generators. They supply the exact Frattini module and recursion

\begin{equation}\label{eq:aq-native-all-degree-alt-1-2}
M_2/\Phi(M_2)=\mathbb F_2[[\Theta]][p_3],
\qquad [p_{3+2r}]=\Theta^r[p_3],
\qquad \Theta=\pi(h_*)-1.
\end{equation}

The positive-root mass is the actual normalized coordinate

\begin{equation}\label{eq:aq-native-all-degree-alt-1-3}
\mu=\rho_{2,2}/2:M_2\to\mathbb Z_2,
\qquad \mu(p_3)=1,
\end{equation}

and is onto. With \(\mathcal E_{2,0}=\ker\mu\), the interface gives the two exact actual images

\begin{equation}\label{eq:aq-native-all-degree-alt-1-4}
\pi(N_{\mathrm{ar}})=\pi(D_{\mathrm{rad}})=\mathcal E_{2,0}
\end{equation}

and the two invariant lines stated in the target. These are the conclusions of the cited component results.

\textbf{I3 — exact joint image and the preceding character kernel.}
Lemma~\ref{lem:aq-radical-protwo-intersection} and
Theorem~\ref{thm:aq-primary-residual-restriction} give the following.
With this actual \(R_{\mathrm{rad}}\), the interface gives

\begin{equation}\label{eq:aq-native-all-degree-alt-1-5}
G=R_{\mathrm{rad}} H_{\mathbb Q}.
\end{equation}

It supplies a closed normal subgroup \(E_2\subseteq R_{\mathrm{rad}}\) and the equality

\begin{equation}\label{eq:aq-native-all-degree-alt-1-6}
\ker\left(X_2\longrightarrow
 H^1_{\mathrm{cts}}(E_2,\mathbb F_2)\right)
=\Sigma
=\mathbb F_2\eta_3\oplus
 \bigoplus_{q\text{ odd prime}}\mathbb F_2\psi_q.
\end{equation}

The direct sum has finite support. Its characters are continuous and \(G\)-invariant on \(N_{\mathrm{ar}}\), with the exact normalizations

\begin{equation}\label{eq:aq-native-all-degree-alt-1-7}
m_3(g)=[S^2T]f_g,
\qquad \eta_3(g)=m_3(g)/8\bmod2,
\qquad \psi_q(g)=\rho_{q,2}(g)/2\bmod2.
\end{equation}

Their asserted definitions include the divisibilities on \(N_{\mathrm{ar}}\) needed to make these expressions integral. Each \(\psi_q\) vanishes on \(D_{\mathrm{rad}}\).

\paragraph{Closed normality from the cocycle definitions}\label{par:aq-native-all-degree-alt-2}

For a Kummer cocycle the defining crossed-additivity, in the positive-root coordinate, is

\begin{equation}\label{eq:aq-native-all-degree-alt-2-1}
\rho_q(gg')=\rho_q(g)+\lambda(g)\rho_q(g').
\end{equation}

Here the multiplier describes the action on the Kummer coefficient module; the same identity holds componentwise. This is the definition of the cocycle used here, not a new arithmetic theorem. In particular

\[
\rho_q(g^{-1})=-\lambda(g)^{-1}\rho_q(g).
\]

For \(m\in M_{\mathrm{glob}}\), substitution in \eqref{eq:aq-native-all-degree-alt-2-1} gives

\begin{equation}\label{eq:aq-native-all-degree-alt-2-2}
\rho_q(gmg^{-1})=\lambda(g)\rho_q(m).
\end{equation}

Thus the zero kernel of each restricted cocycle inside \(M_{\mathrm{glob}}\) is invariant under all of \(G\). All these kernels are closed by continuity. Since \(\lambda\) is a continuous homomorphism, \(M_{\mathrm{glob}}\) is closed normal. Equation \eqref{eq:aq-native-all-degree-alt-2-2}, first for \(q=2\), shows that \(N_{\mathrm{ar}}\) is closed normal, and then for the odd primes it shows that the intersection \(D_{\mathrm{rad}}\) is closed normal. The kernel of \(\pi\) is closed normal as well, so

\[
R_{\mathrm{rad}}=D_{\mathrm{rad}}\cap\ker\pi
\]

is a closed normal subgroup of \(G\). In particular

\begin{equation}\label{eq:aq-native-all-degree-alt-2-3}
R_{\mathrm{rad}}\subseteq D_{\mathrm{rad}}\subseteq N_{\mathrm{ar}}\subseteq M_{\mathrm{glob}},
\qquad R_{\mathrm{rad}}\subseteq R_M.
\end{equation}

The subgroup \(K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H_{\mathbb Q}\) is closed and normal in \(H_{\mathbb Q}\). Normality of \(H_{\mathbb Q}\) in \(G\) is neither assumed nor needed.

\paragraph{Every ordinary integral degree is arithmetic}\label{par:aq-native-all-degree-alt-3}

For \(n\ge3\), write

\[
U_n=\{u\in M_2:f_u-1\in(S,T)^n\}
\]

for the ordinary word-degree subgroup in the actual dyadic image, and put \(\mathcal A=M_{\mathrm{glob}}\cap H_{\mathbb Q}\). By the definition of the normalized dyadic word,

\begin{equation}\label{eq:aq-native-all-degree-alt-3-1}
F^nM_{\mathrm{glob}}=(\pi|_{M_{\mathrm{glob}}})^{-1}(U_n),
\qquad
F^nM_{\mathrm{glob}}\cap H_{\mathbb Q}=(\pi|_{\mathcal A})^{-1}(U_n).
\end{equation}

Both restrictions of \(\pi\) are onto \(M_2\) by I2. Consequently they are onto on every indicated filtration level as well: a lift of an element of \(U_n\) has the same normalized word and therefore belongs to the required pullback subgroup. These are exact equalities of actual based words, not abstract isomorphisms chosen after comparing ranks.

Let

\[
\operatorname{in}_n:U_n\longrightarrow L_n
\]

be the degree-\(n\) coefficient. Its image is contained in \(L_n\) by I1. Choose the finite integral Hall-symbol basis in degree \(n\) supplied by I1 and I2, and let

\[
b_1,\ldots,b_d\in U_n
\]

be the corresponding group Hall words in the \(p_j\). Their symbols are a \(\mathbb Z_2\)-basis of \(L_n\). For arbitrary

\[
A=\sum_{i=1}^d c_i\operatorname{in}_n(b_i),
\qquad c_i\in\mathbb Z_2,
\]

the finite product

\begin{equation}\label{eq:aq-native-all-degree-alt-3-2}
u=\prod_{i=1}^d b_i^{c_i}\in U_n
\end{equation}

has symbol \(A\), by the imported additive leading law and compatibility with powers. These continuous two-adic powers are taken only in the pro-two group \(M_2\). If the rank is zero, the empty product gives the zero symbol.

Lift \(u\) through \(\pi|_{\mathcal A}\) using I2. Its lift lies in \(F^nM_{\mathrm{glob}}\cap H_{\mathbb Q}\) by \eqref{eq:aq-native-all-degree-alt-3-1} and has precisely the same symbol. Therefore, for every integer \(n\ge3\),

\begin{equation}\label{eq:aq-native-all-degree-alt-3-3}
\boxed{\operatorname{in}_n(F^nM_{\mathrm{glob}})
 =\operatorname{in}_n(F^nM_{\mathrm{glob}}\cap H_{\mathbb Q})=L_n.}
\end{equation}

This proof does not take a two-adic power of an arbitrary global arithmetic lift, whose closed cyclic subgroup need not be pro-two. It constructs the desired element in the dyadic image and then uses the imported actual arithmetic surjection to lift that element.

The leading-symbol kernel is exactly the next filtration subgroup. Thus \eqref{eq:aq-native-all-degree-alt-3-1} and \eqref{eq:aq-native-all-degree-alt-3-3} also give natural topological additive isomorphisms

\[
F^nM_{\mathrm{glob}}/F^{n+1}M_{\mathrm{glob}}\ \simeq\ U_n/U_{n+1}\ \simeq\ L_n,
\]

\begin{equation}\label{eq:aq-native-all-degree-alt-3-4}
(F^nM_{\mathrm{glob}}\cap H_{\mathbb Q})/(F^{n+1}M_{\mathrm{glob}}\cap H_{\mathbb Q})\ \simeq\ L_n.
\end{equation}

For topology, the filtration groups are closed in compact groups, the degree coefficient is continuous, and the target is a finite free \(\mathbb Z_2\)-module with its usual Hausdorff topology. Hence the continuous bijections in \eqref{eq:aq-native-all-degree-alt-3-4} are homeomorphisms.

\paragraph{The free integral graded Ihara algebra}\label{par:aq-native-all-degree-alt-4}

Let

\[
A_j=\operatorname{in}_j(a_j)=\operatorname{in}_j(p_j)
\qquad(j=3,5,7,\ldots).
\]

The imported ordinary word-degree properties place \(a_j\) in \(F^jM_{\mathrm{glob}}\cap H_{\mathbb Q}\), and the reductions of \(A_j\) are the specified characteristic-two generators \(s_j\). Consider the free weight-graded Lie algebra

\[
\mathfrak f_{\mathbb Z_2}
 =\operatorname{Lie}_{\mathbb Z_2}(e_3,e_5,e_7,\ldots),
\qquad \deg e_j=j.
\]

The universal property gives a graded Lie homomorphism

\begin{equation}\label{eq:aq-native-all-degree-alt-4-1}
\mathfrak f_{\mathbb Z_2}\longrightarrow
\bigoplus_{n\ge3}L_n,
\qquad e_j\longmapsto A_j,
\end{equation}

where the target bracket is the Ihara bracket. Each homogeneous part of the source has its finite Hall basis. By I1 and I2 its image in \eqref{eq:aq-native-all-degree-alt-4-1} is exactly an integral basis of the corresponding \(L_n\). Thus \eqref{eq:aq-native-all-degree-alt-4-1} is an isomorphism in every degree, and consequently an isomorphism of graded Lie algebras.

Under \eqref{eq:aq-native-all-degree-alt-3-4}, commutator symbols are the same Ihara brackets by I1. Hence the full global associated graded object and its arithmetic counterpart are both naturally this free integral graded Ihara Lie algebra. The generators are supplied by the actual arithmetic elements \(a_j\), through their symbols, and reduce to \(s_j\) as required.

The \(\mathbb Z_2\)-module structure here is the one transported through \eqref{eq:aq-native-all-degree-alt-3-4}, equivalently the integral coefficient structure on \(L_n\). It does not presume a global two-adic powering operation on all of \(M_{\mathrm{glob}}\). Nor is it a claim that \(M_{\mathrm{glob}}\) itself is free pro-two. In fact the definitions and I2 give

\[
\bigcap_{n\ge3}F^nM_{\mathrm{glob}}=R_M,
\]

because a normalized Magnus word with every positive coefficient zero is one. Global separation is therefore not asserted when \(R_M\) is nontrivial. Only the specified dyadic images of the arithmetic generator family are asserted to converge.

\paragraph{Actual dyadic images, mass and invariant lines}\label{par:aq-native-all-degree-alt-5}

The equality of full and arithmetic based dyadic images is exactly I1:

\begin{equation}\label{eq:aq-native-all-degree-alt-5-1}
\pi(G)=\pi(H_{\mathbb Q})=\mathcal E_2.
\end{equation}

I2 identifies \(\pi(M_{\mathrm{glob}})\) with \(M_2\). The family

\[
p_3,p_5,p_7,\ldots,\qquad p_j=\pi(a_j),
\]

is therefore a convergent free pro-two basis of \(M_2\), with one actual arithmetic image generator in every odd degree at least three. This is the ordinary word-degree family of the stated component result. No termwise identification with the separate mixed-valuation basis is asserted.

The mass \(\mu=\rho_{2,2}/2\) on \(M_2\) is the exact coordinate of I2. Its surjectivity can also be read immediately from \(\mu(p_3)=1\): its compact image is closed and contains the dense subgroup generated by \(1\) in \(\mathbb Z_2\). Thus

\begin{equation}\label{eq:aq-native-all-degree-alt-5-2}
\mu:M_2\twoheadrightarrow\mathbb Z_2.
\end{equation}

With \(\mathcal E_{2,0}=\ker\mu\), the exact two actual image conclusions are precisely \eqref{eq:aq-native-all-degree-alt-1-4}:

\begin{equation}\label{eq:aq-native-all-degree-alt-5-3}
\boxed{\pi(N_{\mathrm{ar}})=\pi(D_{\mathrm{rad}})=\mathcal E_{2,0}.}
\end{equation}

The surjectivities in \eqref{eq:aq-native-all-degree-alt-5-3} are imported from the normalized-image corollary. They are not inferred from equality of full dyadic images alone.

For clarity, the first imported invariant line can also be verified from the stated Frattini recursion. A \(G\)-invariant continuous character of \(M_2\) factors through \(M_2/\Phi(M_2)\) and is invariant under \(\pi(h_*)\). By \eqref{eq:aq-native-all-degree-alt-1-2} it therefore kills

\[
\Theta\mathbb F_2[[\Theta]][p_3].
\]

The quotient is the one-dimensional space of constant coefficients. Thus the invariant character space has dimension at most one. On the other hand, \eqref{eq:aq-native-all-degree-alt-2-2} in the dyadic coordinate and the exact mass normalization give

\[
\mu\bigl(\pi(g)p\pi(g)^{-1}\bigr)
 =\lambda_2(g)\mu(p),
\qquad g\in G,\ p\in M_2.
\]

Since every \(\lambda_2(g)\) is odd, \(\mu\bmod2\) is \(G\)-invariant. It is nonzero by \eqref{eq:aq-native-all-degree-alt-1-3}. Hence

\begin{equation}\label{eq:aq-native-all-degree-alt-5-4}
\boxed{H^1_{\mathrm{cts}}(M_2,\mathbb F_2)^G
       =\mathbb F_2(\mu\bmod2).}
\end{equation}

This verification uses the Frattini and mass interfaces just stated.

The cubic character on \(\mathcal E_{2,0}\) has exactly the same normalization as the one on \(N_{\mathrm{ar}}\). Indeed, if \(n,n'\in N_{\mathrm{ar}}\) have the same dyadic image, then \(f_n=f_{n'}\), so their cubic coefficients and their values in \eqref{eq:aq-native-all-degree-alt-1-7} agree. The surjection \(\pi:N_{\mathrm{ar}}\to \mathcal E_{2,0}\) in \eqref{eq:aq-native-all-degree-alt-5-3} therefore descends \(\eta_3\) to the well-defined function

\begin{equation}\label{eq:aq-native-all-degree-alt-5-5}
\eta_3(p)=\frac{[S^2T]f_p}{8}\bmod2,
\qquad p\in \mathcal E_{2,0}.
\end{equation}

It is a continuous homomorphism because its pullback is one by I3 and the surjection from the compact group \(N_{\mathrm{ar}}\) to the Hausdorff group \(\mathcal E_{2,0}\) is a quotient map. It is \(G\)-invariant by equivariance of \(\pi\) and the imported invariance on \(N_{\mathrm{ar}}\). The second normalized-image invariant line in I2 is consequently the exact statement

\begin{equation}\label{eq:aq-native-all-degree-alt-5-6}
\boxed{H^1_{\mathrm{cts}}(\mathcal E_{2,0},\mathbb F_2)^G
       =\mathbb F_2\eta_3,}
\end{equation}

with the coefficient normalization \eqref{eq:aq-native-all-degree-alt-5-5}, not an unspecified character with the same name. The assertion that this is the full nonzero line is used from I2, exactly as permitted.

\paragraph{The exact factorization and the residual quotient}\label{par:aq-native-all-degree-alt-6}

The exact joint-image statement I3 gives \(G=R_{\mathrm{rad}} H_{\mathbb Q}\) for the actual subgroup \(R_{\mathrm{rad}}=D_{\mathrm{rad}}\cap\ker\pi\). This is the required factorization. It is not replaced by the weaker consequence \(G=(\ker\pi)H_{\mathbb Q}\) of \eqref{eq:aq-native-all-degree-alt-5-1}.

Since \(R_{\mathrm{rad}}\subseteq N_{\mathrm{ar}}\), it follows that

\begin{equation}\label{eq:aq-native-all-degree-alt-6-1}
\boxed{N_{\mathrm{ar}}=R_{\mathrm{rad}} K_{\mathrm{ar}}.}
\end{equation}

To prove this, write \(n=rh\) using \(G=R_{\mathrm{rad}} H_{\mathbb Q}\). Then \(h=r^{-1}n\in N_{\mathrm{ar}}\cap H_{\mathbb Q}=K_{\mathrm{ar}}\). The opposite inclusion is immediate. No normality of \(H_{\mathbb Q}\) in \(G\) is needed.

Put

\[
C=[G,R_{\mathrm{rad}}].
\]

Because \(R_{\mathrm{rad}}\) is closed normal, \(C\) is a closed normal subgroup of \(G\) contained in \(R_{\mathrm{rad}}\). In \(\overline G=G/C\), the image \(\overline{R_{\mathrm{rad}}}\) is central. Equations \eqref{eq:aq-native-all-degree-alt-1-5} and \eqref{eq:aq-native-all-degree-alt-6-1} give

\[
\overline G=\overline{R_{\mathrm{rad}}}\,\overline{H_{\mathbb Q}},
\qquad
\overline{N_{\mathrm{ar}}}=\overline{R_{\mathrm{rad}}}\,\overline{K_{\mathrm{ar}}}.
\]

The subgroup \(K_{\mathrm{ar}}\) is normal in \(H_{\mathbb Q}\); hence \(\overline{K_{\mathrm{ar}}}\) is preserved by \(\overline{H_{\mathbb Q}}\), and it is preserved by \(\overline{R_{\mathrm{rad}}}\) because the latter is central. Thus \(\overline{K_{\mathrm{ar}}}\) is normal in \(\overline G\), and

\[
[\overline G,\overline{N_{\mathrm{ar}}}]\subseteq\overline{K_{\mathrm{ar}}}.
\]

Lifting gives \([G,N_{\mathrm{ar}}]\subseteq C K_{\mathrm{ar}}\). Conversely \(C=[G,R_{\mathrm{rad}}]\subseteq[G,N_{\mathrm{ar}}]\). Consequently

\begin{equation}\label{eq:aq-native-all-degree-alt-6-2}
\overline{[G,N_{\mathrm{ar}}]K_{\mathrm{ar}}}=C K_{\mathrm{ar}}.
\end{equation}

The product \(C K_{\mathrm{ar}}\) is a subgroup because \(C\) is normal. It is compact as the continuous image of \(C\times K_{\mathrm{ar}}\), hence closed. It is normal in \(G\) by the preceding quotient argument. Thus all closure and normality requirements in \eqref{eq:aq-native-all-degree-alt-6-2} are accounted for.

The inclusion \(R_{\mathrm{rad}}\hookrightarrow N_{\mathrm{ar}}\) induces a continuous surjection onto \(B_{\mathrm{rel}}\), by \eqref{eq:aq-native-all-degree-alt-6-1}. Its kernel is

\begin{equation}\label{eq:aq-native-all-degree-alt-6-3}
R_{\mathrm{rad}}\cap C K_{\mathrm{ar}}=C(R_{\mathrm{rad}}\cap K_{\mathrm{ar}})=C(R_{\mathrm{rad}}\cap H_{\mathbb Q}).
\end{equation}

For the nontrivial inclusion, if \(r=ck\in R_{\mathrm{rad}}\) with \(c\in C\subseteq R_{\mathrm{rad}}\), then \(k=c^{-1}r\in R_{\mathrm{rad}}\cap K_{\mathrm{ar}}\). The converse is immediate. Since \(R_{\mathrm{rad}}\subseteq N_{\mathrm{ar}}\), one has \(R_{\mathrm{rad}}\cap K_{\mathrm{ar}}=R_{\mathrm{rad}}\cap H_{\mathbb Q}\). The product in \eqref{eq:aq-native-all-degree-alt-6-3} is compact and closed. It is normal in \(R_{\mathrm{rad}}\), either as the computed kernel or because \([R_{\mathrm{rad}},R_{\mathrm{rad}}]\subseteq C\) and \(R_{\mathrm{rad}}/C\) is abelian. Therefore the natural map gives the required profinite isomorphism

\begin{equation}\label{eq:aq-native-all-degree-alt-6-4}
\boxed{
B_{\mathrm{rel}}\ \simeq\ R_{\mathrm{rad}}/\overline{[G,R_{\mathrm{rad}}](R_{\mathrm{rad}}\cap H_{\mathbb Q})}.}
\end{equation}

It is a topological isomorphism: the induced bijection is continuous from a compact group to a Hausdorff group. This quotient calculation is proved here from the declared factorization; it is not imported as an additional theorem.

\paragraph{The precise restriction kernel and arithmetic injectivity}\label{par:aq-native-all-degree-alt-7}

For a profinite group with trivial \(\mathbb F_2\) coefficients,

\[
H^1_{\mathrm{cts}}(-,\mathbb F_2)
=\operatorname{Hom}_{\mathrm{cts}}(-,\mathbb F_2).
\]

Thus the restriction kernels in question are exactly vanishing conditions on the indicated subgroups. I3 already gives

\[
\eta_3\in X_2
\]

with its exact coefficient definition \eqref{eq:aq-native-all-degree-alt-1-7}; this imported continuity, homomorphism property, divisibility and invariance are not silently reproved from formal coefficients alone.

Since \(E_2\subseteq R_{\mathrm{rad}}\), restriction to \(E_2\) factors through restriction to \(R_{\mathrm{rad}}\). Equation \eqref{eq:aq-native-all-degree-alt-1-6} therefore gives

\begin{equation}\label{eq:aq-native-all-degree-alt-7-1}
\ker\left(X_2\to H^1_{\mathrm{cts}}(R_{\mathrm{rad}},\mathbb F_2)\right)
\subseteq\Sigma.
\end{equation}

Conversely every generator of \(\Sigma\) vanishes on \(R_{\mathrm{rad}}\). For an odd prime \(q\), I3 gives vanishing of \(\psi_q\) on \(D_{\mathrm{rad}}\), and \(R_{\mathrm{rad}}\subseteq D_{\mathrm{rad}}\). For \(r\in R_{\mathrm{rad}}\), \eqref{eq:aq-native-all-degree-alt-2-3} and I2 imply \(f_r=1\), so

\[
m_3(r)=[S^2T]1=0,
\qquad \eta_3(r)=0.
\]

Every element of the imported direct sum is a finite linear combination, so it also vanishes on \(R_{\mathrm{rad}}\). Together with \eqref{eq:aq-native-all-degree-alt-7-1}, this proves

\begin{equation}\label{eq:aq-native-all-degree-alt-7-2}
\boxed{
\ker\left(X_2\to H^1_{\mathrm{cts}}(R_{\mathrm{rad}},\mathbb F_2)\right)
=\left(\bigoplus_{q\text{ odd prime}}\mathbb F_2\psi_q\right)
 \oplus\mathbb F_2\eta_3.}
\end{equation}

The directness and finite-support assertion are the exact ones in I3, preserved when the kernel is identified; no infinite sum of characters is introduced.

Arithmetic restriction here means restriction to the actual arithmetic subgroup of the domain, namely \(K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H_{\mathbb Q}\). Let \(\chi\) belong to the kernel in \eqref{eq:aq-native-all-degree-alt-7-2} and suppose \(\chi|_{K_{\mathrm{ar}}}=0\). It already vanishes on \(R_{\mathrm{rad}}\). By \eqref{eq:aq-native-all-degree-alt-6-1}, every \(n\in N_{\mathrm{ar}}\) can be written \(n=rk\), and therefore

\[
\chi(n)=\chi(r)+\chi(k)=0.
\]

Thus \(\chi=0\), proving that

\[
\left.\operatorname{res}_{K_{\mathrm{ar}}}\right|_{\ker(\operatorname{res}_{R_{\mathrm{rad}}})}:
\ker(\operatorname{res}_{R_{\mathrm{rad}}})
\longrightarrow H^1_{\mathrm{cts}}(K_{\mathrm{ar}},\mathbb F_2)
\]

is injective. No assumption that \(K_{\mathrm{ar}}\) is normal in all of \(G\) is required for this restriction argument.

\paragraph{Closure of the stated scope}\label{par:aq-native-all-degree-alt-8}

Equations \eqref{eq:aq-native-all-degree-alt-3-3}–\eqref{eq:aq-native-all-degree-alt-4-1} establish every ordinary degree and the arithmetic integral graded generators. Equations \eqref{eq:aq-native-all-degree-alt-5-1}–\eqref{eq:aq-native-all-degree-alt-5-6} identify the exact images, convergent arithmetic image basis, mass and invariant lines with their declared component interfaces and precise normalizations. \hyperref[par:aq-native-all-degree-alt-2]{The closed-normality argument} proves closed normality of the actual \(R_{\mathrm{rad}}\). \hyperref[par:aq-native-all-degree-alt-6]{The quotient calculation} uses the explicitly imported \(G=R_{\mathrm{rad}} H_{\mathbb Q}\) and proves the natural residual quotient isomorphism. \hyperref[par:aq-native-all-degree-alt-7]{The restriction argument} proves the exact restriction kernel and injectivity of its arithmetic restriction.

No conclusion that \(B_{\mathrm{rel}}=0\) follows or is asserted. The character statement concerns precisely the characters vanishing on \(R_{\mathrm{rad}}\); it does not say that every element of \(X_2\) vanishes there. The residual quotient in \eqref{eq:aq-native-all-degree-alt-6-4} is retained. No convergence of the global family \(a_j\) is asserted; only its actual dyadic images are known to converge. All powers used to realize arbitrary \(\mathbb Z_2\) symbol coefficients were taken in the pro-two image before an arithmetic lift was selected.
\end{proof}

The two arguments realize the same fixed-weight integral symbols in
different ways. The first lifts each exponent to
\(\widehat{\mathbb Z}\) before taking global profinite powers.
The second first takes two-adic powers in the actual pro-two image
and then lifts the resulting element arithmetically.
Neither argument takes an arbitrary global two-adic power or
asserts convergence of the global lifts.
\space
\chapter{Relative characters and residual normalization}
\label{ch:relative-characters}
\section{The relative character obtained by reversing a cover}
\label{sec:aq-reversed-cover-character}

The two oriented cyclic covers attached to distinct odd primes have
the same arithmetic transgression. Their difference therefore gives
a specified relative quadratic character. We give both a proof by
arithmetic transgression and a proof that first constructs a global
character and then removes its arithmetic part. The proposition is \cite[Proposition~13.2]{C5AArithmeticQuotient2026}.

Use the canonical groups \(G=\widehat{\mathrm{GT}}\),
\(H_{\mathbb Q}\), \(M_{\mathrm{glob}}=\ker\lambda\),
\(N_{\mathrm{ar}}\) and \(K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H_{\mathbb Q}\).
Theorem~\ref{thm:aq-arithmetic-affine-quotient} gives
\[
 G=N_{\mathrm{ar}}H_{\mathbb Q},\qquad
 A=G/N_{\mathrm{ar}}=H_{\mathbb Q}/K_{\mathrm{ar}}.
\]
Set
\[
 U=\widehat{\mathbb Z}^{\times},\qquad
 B_{\mathrm{rel}}
 =N_{\mathrm{ar}}/
   \overline{\langle[G,N_{\mathrm{ar}}],K_{\mathrm{ar}}\rangle}.
\]
All cohomology, characters and cochains below are continuous, and
\(\mathbb F_2\) has trivial action.

For each ordered pair of distinct odd primes \(p,q\),
Proposition~\ref{prop:aq-odd-pair-normalizer-classes} supplies the actual
cover character
\[
 \xi_{p,q}:M_{\mathrm{glob}}\longrightarrow\mathbb F_2.
\]
It is \(G\)-invariant, and its transgression over \(U\) is
\[
 e_{p,q}
   =c_p\smile c_q+L_p(q^*)\delta_p+L_q(p^*)\delta_q.
\]
Here the quadratic characters \(c_p,c_q\), the classes
\(\delta_p,\delta_q\), and the Legendre-symbol coefficients are exactly
those of that proposition. Both orientations use the previously
established cover construction; no new identification of its marked
actions is required.

\begin{proposition}[Reversing a cover gives a relative character]
\leavevmode\label{prop:aq-reversed-cover-character}
For distinct odd primes \(p,q\), the character
\[
 \Delta_{p,q}
   =\xi_{p,q}|_{N_{\mathrm{ar}}}
     +\xi_{q,p}|_{N_{\mathrm{ar}}}
\]
belongs to
\(\operatorname{Hom}_{\mathrm{cts}}(B_{\mathrm{rel}},\mathbb F_2)\).
It extends uniquely to a continuous character
\(\widetilde\Delta_{p,q}:G\to\mathbb F_2\) vanishing on
\(H_{\mathbb Q}\), by the formula
\[
 \widetilde\Delta_{p,q}(nh)=\Delta_{p,q}(n),
 \qquad n\in N_{\mathrm{ar}},\quad h\in H_{\mathbb Q}.
\]
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Proposition II.4.2 and footnote 6, pp.~87--88]{MilneCFT};
\citet[Theorem I.4.16, pp.~49--50]{MilneCFT}.}

\begin{proof}[First proof: arithmetic transgression and gluing]
\phantomsection\label{prop:aq-reversed-cover-character:proof-arithmetic}
Compare the classes of the two ordered constructions. The correction
terms are interchanged when \(p\) and \(q\) are swapped. For the cup
products, put
\[
 b(u)=c_p(u)c_q(u),\qquad u\in U.
\]
Because \(c_p\) and \(c_q\) are homomorphisms and the coefficient action
is trivial,
\[
 \begin{aligned}
 (\mathrm db)(u,v)
   &=b(v)+b(uv)+b(u)\\
   &=c_p(u)c_q(v)+c_q(u)c_p(v).
 \end{aligned}
\]
Thus \(c_p\smile c_q=c_q\smile c_p\) in
\(H^2_{\mathrm{cts}}(U,\mathbb F_2)\), and
\[
 e_{p,q}=e_{q,p}.
\]
Every cochain used in this calculation is continuous and factors through
a finite quotient, as in the continuous-cochain framework
\cite[Proposition II.4.2 and footnote 6, pp.~87--88]{MilneCFT}.

Since \(N_{\mathrm{ar}}\subseteq M_{\mathrm{glob}}\), there is a natural
map \(A\to U\). Naturality for the two quotient extensions identifies
the transgression of \(\xi_{p,q}|_{N_{\mathrm{ar}}}\) with the inflation
of \(e_{p,q}\) to \(H^2_{\mathrm{cts}}(A,\mathbb F_2)\). The same applies
with \(p,q\) reversed. Restricting further to \(K_{\mathrm{ar}}\) gives
equal arithmetic transgressions.

The arithmetic transgression
\[
 \operatorname{tr}_{H_{\mathbb Q}}:
 H^1_{\mathrm{cts}}(K_{\mathrm{ar}},\mathbb F_2)^{H_{\mathbb Q}}
 \longrightarrow H^2_{\mathrm{cts}}(A,\mathbb F_2)
\]
is injective, by the continuous central-extension argument in
Section~\ref{sec:aq-quadratic-arithmetic-lifting}. Its arithmetic input
is that every quadratic character of the actual \(H_{\mathbb Q}\)
factors through \(U\), by Kronecker--Weber
\cite[Theorem I.4.16, pp.~49--50]{MilneCFT}; hence every such character
vanishes on \(K_{\mathrm{ar}}\). Consequently,
\[
 \xi_{p,q}|_{K_{\mathrm{ar}}}
   =\xi_{q,p}|_{K_{\mathrm{ar}}},
 \qquad
 \Delta_{p,q}|_{K_{\mathrm{ar}}}=0.
\]

Both summands defining \(\Delta_{p,q}\) are continuous homomorphisms
and \(G\)-invariant. For \(g\in G\) and \(n\in N_{\mathrm{ar}}\),
\[
 \Delta_{p,q}(gng^{-1}n^{-1})
  =\Delta_{p,q}(gng^{-1})-\Delta_{p,q}(n)=0.
\]
Its kernel is closed, so it contains
\(\overline{\langle[G,N_{\mathrm{ar}}],K_{\mathrm{ar}}\rangle}\).
This gives the required continuous character of \(B_{\mathrm{rel}}\).

Every \(g\in G\) can be written \(g=nh\), with
\(n\in N_{\mathrm{ar}}\) and \(h\in H_{\mathbb Q}\). If
\(nh=n'h'\), then
\[
 n'^{-1}n=h'h^{-1}\in N_{\mathrm{ar}}\cap H_{\mathbb Q}
                         =K_{\mathrm{ar}},
\]
so \(\Delta_{p,q}(n)=\Delta_{p,q}(n')\).
Thus \(\widetilde\Delta_{p,q}(nh)=\Delta_{p,q}(n)\) is well defined.
For two decompositions, use
\[
 (n_1h_1)(n_2h_2)
  =n_1(h_1n_2h_1^{-1})(h_1h_2).
\]
The homomorphism property and \(G\)-invariance of \(\Delta_{p,q}\)
prove that \(\widetilde\Delta_{p,q}\) is a homomorphism. It vanishes on
\(H_{\mathbb Q}\), by \(h=1\cdot h\), and has the prescribed
restriction to \(N_{\mathrm{ar}}\).

The multiplication map
\[
 N_{\mathrm{ar}}\times H_{\mathbb Q}\longrightarrow G
\]
is a continuous surjection from a compact space to a Hausdorff space,
hence is a quotient map. The pullback of \(\widetilde\Delta_{p,q}\)
is the continuous function \((n,h)\mapsto\Delta_{p,q}(n)\).
Therefore \(\widetilde\Delta_{p,q}\) is continuous. Finally, any character
with these restrictions must take \(nh\) to \(\Delta_{p,q}(n)\);
the equality \(G=N_{\mathrm{ar}}H_{\mathbb Q}\) proves uniqueness.
\end{proof}

\begin{proof}[Second proof: central pushout and cyclotomic correction]
\phantomsection\label{prop:aq-reversed-cover-character:proof-pushout}
Set
\[
 t=\xi_{p,q}+\xi_{q,p}:M_{\mathrm{glob}}\longrightarrow\mathbb F_2,
 \qquad
 \Delta_{p,q}=t|_{N_{\mathrm{ar}}}.
\]
The transgressions of the two summands for
\[
 1\longrightarrow M_{\mathrm{glob}}\longrightarrow G
  \longrightarrow U\longrightarrow1
\]
are
\[
 \begin{aligned}
 e_{p,q}
  &=c_p\smile c_q+L_p(q^*)\delta_p+L_q(p^*)\delta_q,\\
 e_{q,p}
  &=c_q\smile c_p+L_q(p^*)\delta_q+L_p(q^*)\delta_p.
 \end{aligned}
\]
The degree-two correction terms cancel in characteristic two.
For the continuous cochain \(b(u)=c_p(u)c_q(u)\),
\[
 (\mathrm db)(u,v)
   =b(v)+b(uv)+b(u)
   =c_p(u)c_q(v)+c_q(u)c_p(v).
\]
The two cup products therefore sum to a coboundary. Additivity of
transgression gives
\[
 \operatorname{tr}_{G,M_{\mathrm{glob}}}(t)
   =e_{p,q}+e_{q,p}=0.
\]
This calculation holds for arbitrary values of the two Legendre-symbol
coefficients, so it omits no parity case.

Push out the extension of \(U\) by \(M_{\mathrm{glob}}\) along \(t\).
Its middle group is the quotient of \(\mathbb F_2\times G\) by
\[
 \{(t(m),m^{-1}):m\in M_{\mathrm{glob}}\}.
\]
This is a closed normal subgroup: closedness follows from compactness,
the subgroup property from the homomorphism property of \(t\), and
normality from its \(G\)-invariance. Its intersection with
\(\mathbb F_2\times\{1\}\) is trivial. It therefore defines a
continuous central extension
\[
 1\longrightarrow\mathbb F_2\longrightarrow E_t
  \longrightarrow U\longrightarrow1.
\]

A finite-kernel profinite extension admits a continuous section as a
map of spaces. Indeed, choose an open subgroup of its middle group
avoiding the nontrivial kernel. It maps homeomorphically onto its
image, and lifts of the finitely many clopen cosets supply the section.
The associated continuous factor set represents the transgression
class. We use continuous cochains and their finite-quotient
interpretation in the sense of
\cite[Proposition II.4.2 and footnote 6, pp.~87--88]{MilneCFT}.
Since the class is zero, a continuous one-cochain corrects this
section to a homomorphism. Hence the extension splits:
\[
 E_t\simeq\mathbb F_2\times U.
\]
Composing the natural map \(G\to E_t\) with projection onto the first
factor gives a continuous character
\[
 \widetilde t:G\longrightarrow\mathbb F_2,
 \qquad
 \widetilde t|_{M_{\mathrm{glob}}}=t.
\]
The splitting and this character need not be unique.

By the Kronecker--Weber theorem
\cite[Theorem I.4.16, pp.~49--50]{MilneCFT}, the actual Galois image
\(H_{\mathbb Q}\) has abelianization \(U\) through the cyclotomic map.
Thus there is a unique continuous character
\[
 \kappa:U\longrightarrow\mathbb F_2,
 \qquad
 \widetilde t|_{H_{\mathbb Q}}
   =\kappa\circ\lambda|_{H_{\mathbb Q}}.
\]
Define
\[
 \chi=\widetilde t+\kappa\circ\lambda.
\]
This is a continuous character of \(G\) and vanishes on
\(H_{\mathbb Q}\). Since \(\lambda(M_{\mathrm{glob}})=1\),
it still restricts to \(t\) on \(M_{\mathrm{glob}}\), and therefore
to \(\Delta_{p,q}\) on \(N_{\mathrm{ar}}\).
Although the initial splitting was arbitrary, the corrected character
is uniquely determined. Two such characters agree on \(N_{\mathrm{ar}}\)
and vanish on \(H_{\mathbb Q}\), so they agree on
\(G=N_{\mathrm{ar}}H_{\mathbb Q}\).

The restriction \(\Delta_{p,q}\) kills \(K_{\mathrm{ar}}\) because
\(\chi\) kills \(H_{\mathbb Q}\). It kills every commutator
\([g,n]\), for \(g\in G\) and \(n\in N_{\mathrm{ar}}\), because it is
the restriction of an abelian character. Its closed kernel therefore
contains
\(\overline{\langle[G,N_{\mathrm{ar}}],K_{\mathrm{ar}}\rangle}\).
Thus it descends to a continuous character of \(B_{\mathrm{rel}}\).
For \(g=nh\), the unique extension vanishing on \(H_{\mathbb Q}\) obeys
\[
 \chi(nh)=\chi(n)+\chi(h)=\Delta_{p,q}(n).
\]
This is the required extension and formula.
\end{proof}

The proposition determines the relative quotient through which
\(\Delta_{p,q}\) factors. Neither proof proves that any
\(\Delta_{p,q}\) is zero or nonzero, and neither assumes or proves
\(B_{\mathrm{rel}}=0\).
\space
\section{The two quadratic inflation kernels}
\label{sec:aq-full-quadratic-inflation-kernel}

The surjectivity of quadratic-character restriction also identifies
the two degree-two inflation kernels on the arithmetic quotient.
We give the complete assertion.
The first proof compares transgression images. The second constructs
a continuous null cochain on the full group from one on its arithmetic
subgroup.

Retain the canonical profinite groups
\[
 G=\widehat{\mathrm{GT}},\qquad
 H_{\mathbb Q}=\iota(G_{\mathbb Q}),\qquad
 N_{\mathrm{ar}},\qquad
 K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H_{\mathbb Q}.
\]
Theorem~\ref{thm:aq-arithmetic-affine-quotient} gives
\[
 G=N_{\mathrm{ar}}H_{\mathbb Q},\qquad
 A=G/N_{\mathrm{ar}}=H_{\mathbb Q}/K_{\mathrm{ar}}.
\]
The arithmetic embedding identifies \(H_{\mathbb Q}\) with the
absolute Galois group \(G_{\mathbb Q}\).
All cohomology, cochains and characters in the two proofs are continuous,
and the coefficient module \(\mathbb F_2\) is trivial. Put
\[
 X_2=H^1_{\mathrm{cts}}(N_{\mathrm{ar}},\mathbb F_2)^G,\qquad
 Y_2=H^1_{\mathrm{cts}}(K_{\mathrm{ar}},\mathbb F_2)^{H_{\mathbb Q}}.
\]
Theorem~\ref{thm:aq-quadratic-restriction-surjective} supplies the
surjection \(\operatorname{res}:X_2\to Y_2\).

\paragraph{The arithmetic target and its human inputs.}
\phantomsection\label{par:aq-quadratic-inflation-brauer-interface}
We specify the map to the Brauer group before comparing its kernel.
Milne's general-field Kummer step
\cite[Chapter III, Step 2 on p.~112]{MilneCFT}
already applies to a field that is not necessarily local. For
\(\mathbb Q\) and \(n=2\), its input is the exact sequence of discrete
continuous \(G_{\mathbb Q}\)-modules
\[
 1\longrightarrow\mu_2\longrightarrow\overline{\mathbb Q}^{\times}
 \xrightarrow{\,z\mapsto z^2\,}\overline{\mathbb Q}^{\times}
 \longrightarrow1
\]
and Hilbert 90. They give
\[
 \begin{aligned}
 0\longrightarrow H^2_{\mathrm{cts}}(G_{\mathbb Q},\mu_2)
 &\longrightarrow
 H^2_{\mathrm{cts}}(G_{\mathbb Q},\overline{\mathbb Q}^{\times})\\
 &\xrightarrow{\;2\;}
 H^2_{\mathrm{cts}}(G_{\mathbb Q},\overline{\mathbb Q}^{\times}).
 \end{aligned}
\]
This Kummer identification is a cited human result.

For completeness, the finite-relative Brauer theorem used here is
Milne's Theorem IV.3.14
\cite[Chapter IV, Theorem 3.14, p.~137]{MilneCFT}:
for a finite Galois extension \(L/\mathbb Q\), the crossed-product map is
\[
 H^2\bigl(\operatorname{Gal}(L/\mathbb Q),L^\times\bigr)
 \simeq \operatorname{Br}(L/\mathbb Q),
\]
where the right side consists of Brauer classes split by \(L\).
We now give the passage from these finite statements to the absolute
group explicitly.

A central simple algebra over \(\mathbb Q\) becomes a matrix algebra
over \(\overline{\mathbb Q}\). Such an algebra isomorphism and its inverse
use finitely many algebraic coefficients. They are therefore defined
over a finite extension, and hence over a finite Galois extension after
enlarging that field. Thus every Brauer class is split by some finite
Galois extension, and
\[
 \operatorname{Br}(\mathbb Q)
   =\varinjlim_{L/\mathbb Q\ \mathrm{finite\ Galois}}
      \operatorname{Br}(L/\mathbb Q).
\]
On the cohomological side, let
\[
 f:G_{\mathbb Q}^{\,n}\longrightarrow\overline{\mathbb Q}^{\times}
\]
be a continuous cochain, where the target is discrete.
Compactness of the domain makes its image finite. Local constancy and
a finite clopen cover give an open normal subgroup \(V\) of
\(G_{\mathbb Q}\) such that \(f\) is constant on the corresponding
cosets in every variable. Shrink \(V\) further so that it fixes every
value of \(f\). Then, for the finite Galois field
\(L=\overline{\mathbb Q}^{V}\), this cochain is inflated from
\(\operatorname{Gal}(L/\mathbb Q)^n\) and takes values in \(L^\times\).
The action and the cochain differential also descend to this finite
quotient. In particular every continuous cocycle descends, and any
continuous cochain witnessing a coboundary descends after a further
finite Galois enlargement. It follows that
\[
 H^2_{\mathrm{cts}}(G_{\mathbb Q},\overline{\mathbb Q}^{\times})
 \simeq
 \varinjlim_{L/\mathbb Q\ \mathrm{finite\ Galois}}
 H^2\bigl(\operatorname{Gal}(L/\mathbb Q),L^\times\bigr).
\]
This is the continuous-cochain and finite-quotient convention of
\cite[Chapter II, Proposition 4.2 and footnote 6, pp.~87--88]{MilneCFT};
the descent argument just given verifies the required passage here.
The finite crossed-product identifications are compatible with
inflation and the inclusions of relative Brauer groups. Taking their
direct limit therefore gives
\[
 H^2_{\mathrm{cts}}(G_{\mathbb Q},\overline{\mathbb Q}^{\times})
 \simeq \operatorname{Br}(\mathbb Q).
\]
Finally \(a\mapsto(-1)^a\) is an isomorphism of trivial Galois modules
\(\mathbb F_2\simeq\mu_2\). Together with Kummer it gives the specified
isomorphism
\[
 \kappa_{\mathbb Q}:
 H^2_{\mathrm{cts}}(H_{\mathbb Q},\mathbb F_2)
 \xrightarrow{\sim}\operatorname{Br}(\mathbb Q)[2].
\]
This is the same arithmetic target used in
Lemma~\ref{lem:aq-cyclotomic-quadratic-kernel}.
The map from \(H^2_{\mathrm{cts}}(A,\mathbb F_2)\) to
\(\operatorname{Br}(\mathbb Q)[2]\) below is, by definition,
\(\kappa_{\mathbb Q}\circ\operatorname{inf}_{H_{\mathbb Q}}\).

\begin{corollary}[The two quadratic inflation kernels]
\leavevmode\label{cor:aq-full-quadratic-inflation-kernel}
The two quadratic inflation kernels on the arithmetic quotient agree:
\[
 \ker\!\left(H^2_{\mathrm{cts}}(A,\mathbb F_2)
              \longrightarrow H^2_{\mathrm{cts}}(G,\mathbb F_2)\right)
 =
 \ker\!\left(H^2_{\mathrm{cts}}(A,\mathbb F_2)
              \longrightarrow\operatorname{Br}(\mathbb Q)[2]\right).
\]
\end{corollary}
\sourcecredit{The sources cited with this argument are \citet[Chapter II, Proposition 4.2 and footnote 6, pp.~87--88]{MilneCFT}.}

\paragraph{Proof idea.}
Both kernels are transgression images in the same degree-two group.
Naturality and the surjectivity of character restriction identify those
images.

\begin{proof}[First proof: transgression and naturality]
\phantomsection\label{cor:aq-full-quadratic-inflation-kernel:proof-transgression}
The continuous transgression and inflation maps for the two group
extensions give
\[
 X_2\xrightarrow{\operatorname{tr}_G}
 H^2_{\mathrm{cts}}(A,\mathbb F_2)
 \xrightarrow{\operatorname{inf}_G}
 H^2_{\mathrm{cts}}(G,\mathbb F_2)
\]
and
\[
 Y_2\xrightarrow{\operatorname{tr}_{H_{\mathbb Q}}}
 H^2_{\mathrm{cts}}(A,\mathbb F_2)
 \xrightarrow{\operatorname{inf}_{H_{\mathbb Q}}}
 H^2_{\mathrm{cts}}(H_{\mathbb Q},\mathbb F_2).
\]
Both sequences are exact at the displayed middle group. These are the
continuous central-extension interfaces established in
Section~\ref{sec:aq-quadratic-arithmetic-lifting}.
Their naturality gives
\[
 \operatorname{tr}_G
 =\operatorname{tr}_{H_{\mathbb Q}}\circ\operatorname{res}.
\]
The surjectivity of \(\operatorname{res}:X_2\to Y_2\) now implies
\[
 \begin{aligned}
 \operatorname{im}\operatorname{tr}_G
 &=\operatorname{tr}_{H_{\mathbb Q}}
       \bigl(\operatorname{res}(X_2)\bigr)\\
 &=\operatorname{tr}_{H_{\mathbb Q}}(Y_2)
  =\operatorname{im}\operatorname{tr}_{H_{\mathbb Q}}.
 \end{aligned}
\]
Exactness of the two sequences therefore gives
\[
 \ker\operatorname{inf}_G
   =\ker\operatorname{inf}_{H_{\mathbb Q}}.
\]
The \hyperref[par:aq-quadratic-inflation-brauer-interface]
{arithmetic-target identification} gives
\[
 H^2_{\mathrm{cts}}(H_{\mathbb Q},\mathbb F_2)
 \simeq\operatorname{Br}(\mathbb Q)[2].
\]
Composing arithmetic inflation with this isomorphism does not change
its kernel, and proves the displayed assertion.
\end{proof}

\paragraph{Proof idea.}
Extend the arithmetic null cochain by a \(G\)-invariant character of
\(N_{\mathrm{ar}}\). Agreement on \(K_{\mathrm{ar}}\) removes the
factorization ambiguity, and the compact quotient topology gives
continuity.

\begin{proof}[Second proof: a continuous null cochain on the full group]
\phantomsection\label{cor:aq-full-quadratic-inflation-kernel:proof-gluing}
We first compare the inflation maps into
\(H^2_{\mathrm{cts}}(G,\mathbb F_2)\) and
\(H^2_{\mathrm{cts}}(H_{\mathbb Q},\mathbb F_2)\).
Restriction to \(H_{\mathbb Q}\) factors the second map through the
first, so the first kernel is contained in the second.

For the reverse inclusion, let
\(\alpha\in H^2_{\mathrm{cts}}(A,\mathbb F_2)\) inflate to zero on
\(H_{\mathbb Q}\). Choose a normalized continuous cocycle
\(c:A\times A\to\mathbb F_2\) representing \(\alpha\).
The cocycle identity makes \(c(1,u)=c(v,1)\) a common constant;
subtracting the coboundary of that constant continuous one-cochain
makes both values zero. Because arithmetic inflation is zero, there
is a continuous cochain \(b_H:H_{\mathbb Q}\to\mathbb F_2\) such that
\[
 b_H(h_1)+b_H(h_2)+b_H(h_1h_2)
       =c(\overline h_1,\overline h_2).
\]
Normalization forces \(b_H(1)=0\).
The continuous-cochain convention here is that of
\cite[Chapter II, Proposition 4.2 and footnote 6, pp.~87--88]{MilneCFT}.

Let \(E_c=\mathbb F_2\times A\), with its product topology and law
\[
 (a,u)(a',v)=(a+a'+c(u,v),uv).
\]
The cocycle identity gives associativity, normalization gives the
identity, and the group operations are continuous. This is a profinite
central extension with kernel \(\mathbb F_2\).
The cochain equation makes
\[
 h\longmapsto\bigl(b_H(h),\overline h\bigr)
\]
a continuous homomorphism from \(H_{\mathbb Q}\) to \(E_c\).
For \(k\in K_{\mathrm{ar}}\), its value is \((b_H(k),1)\), which is
central. Hence
\(y=b_H|_{K_{\mathrm{ar}}}\) is a continuous
\(H_{\mathbb Q}\)-invariant homomorphism.
Theorem~\ref{thm:aq-quadratic-restriction-surjective} gives a continuous
\(G\)-invariant homomorphism
\[
 x:N_{\mathrm{ar}}\longrightarrow\mathbb F_2,\qquad
 x|_{K_{\mathrm{ar}}}=y.
\]

Define a cochain on \(G=N_{\mathrm{ar}}H_{\mathbb Q}\) by
\[
 b_G(nh)=x(n)+b_H(h).
\]
We verify that the formula is well defined.
If \(nh=n'h'\), then
\[
 k=n'^{-1}n=h'h^{-1}\in K_{\mathrm{ar}},\qquad
 n=n'k,\qquad h'=kh.
\]
Since \(c(1,\overline h)=0\), the cochain equation on \(H_{\mathbb Q}\)
gives
\[
 b_H(h')=y(k)+b_H(h)=x(k)+b_H(h).
\]
Together with \(x(n)=x(n')+x(k)\), this makes the two proposed values
of \(b_G\) equal.

The product map
\[
 N_{\mathrm{ar}}\times H_{\mathbb Q}\longrightarrow G,\qquad
 (n,h)\longmapsto nh
\]
is a continuous surjection from a compact space to a Hausdorff space,
and hence is a quotient map. Its pullback of \(b_G\) is the continuous
map \(x(n)+b_H(h)\), so \(b_G\) is continuous.

For \(g_i=n_i h_i\), the product is
\[
 g_1g_2=n_1(h_1n_2h_1^{-1})(h_1h_2).
\]
The \(G\)-invariance of \(x\) makes the normal-subgroup contributions
cancel in characteristic two. Thus
\[
 \begin{aligned}
 (\mathrm db_G)(g_1,g_2)
 &=b_G(g_1)+b_G(g_2)+b_G(g_1g_2)\\
 &=b_H(h_1)+b_H(h_2)+b_H(h_1h_2)\\
 &=c(\overline h_1,\overline h_2)
  =c(\overline g_1,\overline g_2).
 \end{aligned}
\]
The inflation of \(\alpha\) to \(G\) is therefore zero. This proves
\[
 \ker\!\left(H^2_{\mathrm{cts}}(A,\mathbb F_2)
        \longrightarrow H^2_{\mathrm{cts}}(G,\mathbb F_2)\right)
 =
 \ker\!\left(H^2_{\mathrm{cts}}(A,\mathbb F_2)
        \longrightarrow H^2_{\mathrm{cts}}(H_{\mathbb Q},\mathbb F_2)\right).
\]
The \hyperref[par:aq-quadratic-inflation-brauer-interface]
{specified Kummer--Brauer isomorphism} \(\kappa_{\mathbb Q}\) identifies
the second target with \(\operatorname{Br}(\mathbb Q)[2]\).
Its injectivity preserves the kernel, completing the original assertion.
\end{proof}

The equality compares two kernels in the same source group
\(H^2_{\mathrm{cts}}(A,\mathbb F_2)\). Neither proof identifies the two
target groups or makes quadratic-character restriction injective.
Both use its already established surjectivity. They impose no condition
on \(\operatorname{Hom}_{\mathrm{cts}}(B_{\mathrm{rel}},\mathbb F_2)\)
and do not assert \(B_{\mathrm{rel}}=0\).
\space
\section{Strict residual normalization by odd-prime cover characters}
\label{sec:aq-odd-pair-residual-normalization}

We give a complete derivation for the present common radical and
based-dyadic kernel.  The additional corrected CM coordinate in the
stronger source theorem is not needed for the result below.

\subsection{The results used}

Keep the actual tangential arithmetic image and the groups of
\eqref{eq:aq-primary-kernel-definitions}:
\[
 G=\widehat{\mathrm{GT}},\qquad
 H=H_{\mathbb Q}=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad N=N_{\mathrm{ar}},\qquad K=N\cap H,
\]
\[
 \begin{aligned}
 D&=D_{\mathrm{rad}}
   =\ker\lambda\cap\ker\rho_2
           \cap\bigcap_{q\text{ odd prime}}\ker\rho_q,\\
 R&=R_{\mathrm{rad}}=D\cap\ker\Phi_2,\qquad T=R\cap H .
 \end{aligned}
\]
All groups have their profinite topologies.  In particular \(H\) and
\(T\) are compact and closed.

For every rational-prime coordinate, the actual Kummer map obeys
\eqref{eq:aq-kummer-general-cocycle}:
\begin{equation}\label{eq:aq-cup-affine-input}
 \rho_d(gh)=\rho_d(g)+\lambda(g)\rho_d(h).
\end{equation}
The multiplier is cyclotomic on \(H\).
The marked arithmetic assertion of
Theorem~\ref{thm:aq-protwo-exact-native-image} says that the specified
based map \(\Phi_2\circ\iota\) factors through
\(\operatorname{Gal}(\mathbb Q(2)/\mathbb Q)\), where
\(\mathbb Q(2)\) is unramified outside \(2\) and the real place.
Thus odd-prime inertia has trivial based dyadic image.
This use of the marked map is essential.

For distinct odd primes \(r,s\), use the actual continuous
\(G\)-invariant character
\[
 \xi_{r,s}:M\longrightarrow\mathbb F_2
\]
of Proposition~\ref{prop:aq-odd-pair-normalizer-classes}.
Its transgression over \(U=\widehat{\mathbb Z}^{\times}\) is
\begin{equation}\label{eq:aq-cup-cover-input}
 e_{r,s}
   =c_r\smile c_s+L_r(s^*)\delta_r+L_s(r^*)\delta_s.
\end{equation}
Here \(c_r\) is the quadratic residue character of
\(\mathbb F_r^\times\), pulled back from the \(r\)-adic unit factor;
\(r^*=(-1)^{(r-1)/2}r\), and
\((-1)^{L_r(a)}=(a/r)\).
The class \(\delta_r\) is inflated from the single \(r\)-factor.
In particular \(\xi_{r,s}|_N\) belongs to
\[
 X_2=H^1_{\mathrm{cts}}(N,\mathbb F_2)^G.
\]

The joint arithmetic saturation and
Theorem~\ref{thm:aq-native-all-degree-dyadic} provide
\begin{equation}\label{eq:aq-cup-relative-input}
 G=RH,\qquad
 B_{\mathrm{rel}}\simeq
 R/\overline{[G,R](R\cap H)}.
\end{equation}
The same theorem gives the exact restriction kernel
\begin{equation}\label{eq:aq-cup-sigma-input}
 \begin{aligned}
 \ker\!\left(X_2\longrightarrow
       H^1_{\mathrm{cts}}(R,\mathbb F_2)\right)
   &=\Sigma,\\
 \Sigma&=\mathbb F_2\eta_3
       \oplus\bigoplus_{q\text{ odd prime}}\mathbb F_2\psi_q .
 \end{aligned}
\end{equation}
The last interface is needed only for the character-kernel conclusion.

\subsection{The smaller residual subgroup}

Set
\[
 \mathcal I_{\mathrm{cup}}
   =\{(p,q):p<q\text{ are odd primes}\},\qquad
 \mathcal C_{\mathrm{cup}}
   =\prod_{(p,q)\in\mathcal I_{\mathrm{cup}}}\mathbb F_2
\]
with the product topology, and define
\begin{equation}\label{eq:aq-cup-map-and-kernel}
 \begin{aligned}
 \Xi_{\mathrm{cup}}:R&\longrightarrow\mathcal C_{\mathrm{cup}},
       &r&\longmapsto
                \bigl(\xi_{p,q}(r)\bigr)_{(p,q)\in\mathcal I_{\mathrm{cup}}},\\
 R_{\mathrm{cup}}
   &=R\cap\bigcap_{(p,q)\in\mathcal I_{\mathrm{cup}}}\ker\xi_{p,q}.
 \end{aligned}
\end{equation}

\begin{theorem}[Strict residual normalization by odd-prime covers]
\leavevmode\label{thm:aq-odd-pair-residual-normalization}
The group \(R_{\mathrm{cup}}\) is closed and normal in \(G\), and
\[
 \Xi_{\mathrm{cup}}(R\cap H)
   =\Xi_{\mathrm{cup}}(R)=\mathcal C_{\mathrm{cup}}.
\]
Consequently there are topological isomorphisms
\begin{equation}\label{eq:aq-cup-product-quotients}
 R/R_{\mathrm{cup}}\simeq\mathcal C_{\mathrm{cup}},
 \qquad
 (R\cap H)/(R_{\mathrm{cup}}\cap H)
                  \simeq\mathcal C_{\mathrm{cup}}.
\end{equation}
Thus \(R_{\mathrm{cup}}\) is a proper subgroup of infinite index in
\(R=R_{\mathrm{rad}}\).  Nevertheless,
\begin{equation}\label{eq:aq-cup-saturation}
 R=R_{\mathrm{cup}}(R\cap H),\qquad G=R_{\mathrm{cup}}H,
\end{equation}
and the full relative quotient has the presentation
\begin{equation}\label{eq:aq-cup-full-relative-quotient}
 B_{\mathrm{rel}}\simeq
 R_{\mathrm{cup}}/
 \overline{[G,R_{\mathrm{cup}}](R_{\mathrm{cup}}\cap H)}.
\end{equation}
The exact quadratic restriction kernel is
\begin{equation}\label{eq:aq-cup-quadratic-kernel}
 \ker\!\left(X_2\longrightarrow
        H^1_{\mathrm{cts}}(R_{\mathrm{cup}},\mathbb F_2)\right)
  =\Sigma\oplus
    \bigoplus_{(p,q)\in\mathcal I_{\mathrm{cup}}}
          \mathbb F_2(\xi_{p,q}|_N).
\end{equation}
Every sum on the right has finite support.  Arithmetic restriction to
\(K\) is injective on this kernel.

For every finite \(J\subset\mathcal I_{\mathrm{cup}}\), put
\(R_J=R\cap\bigcap_{(p,q)\in J}\ker\xi_{p,q}\).  Then
\[
 [R:R_J]=[R\cap H:R_J\cap H]=2^{|J|},\qquad G=R_JH .
\]
The relative-quotient formula holds with \(R_J\) in place of
\(R_{\mathrm{cup}}\), and the character-kernel formula holds with the
final direct sum restricted to \(J\).
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Proposition 7.50, Corollary 7.51, Proposition 7.55,
Theorem 7.58, pp.~127--131; Propositions 8.10--8.11,
pp.~139--140]{C5AMilneANT2020};
\citet[Chapter II, Example 1.18(b), Remark 1.19, pp.~65--66;
Proposition 1.38, p.~73; Section 4, pp.~86--88]{MilneCFT}.}

\noindent\textit{Proof idea.}
Choose pro-two arithmetic inertia elements with separated multiplier
supports.  Their commutators lie in \(R\cap H\) and give the identity
matrix for the oriented cover characters.  Compactness then supplies
the full product image and the smaller arithmetic-saturated kernel.
A compact-group gluing argument preserves the full relative quotient,
and finite-support characters identify the enlarged restriction kernel.

\begin{proof}
\proofanchor{thm:aq-odd-pair-residual-normalization:proof}
\leavevmode\par
\paragraph{Arithmetic inertia with separated multiplier supports.}
J.~S.~Milne records the unramified local and inertia background in
\cite[Proposition 7.50, Corollary 7.51, Proposition 7.55,
Theorem 7.58, pp.~127--131; Propositions 8.10--8.11,
pp.~139--140]{C5AMilneANT2020}.
We prove the cyclotomic special case needed here explicitly.

Fix an algebraic closure of \(\mathbb Q\), and for each odd prime
\(p\) choose an inertia subgroup \(I_p\subset G_{\mathbb Q}\).
There exists \(\tau_p\in I_p\) whose cyclotomic image is a nonsquare
modulo \(p\).  Indeed,
\[
 \frac{(1+X)^p-1}{X}=p+\binom p2X+\cdots+X^{p-1}
\]
is Eisenstein at \(p\).  Hence
\(\mathbb Q_p(\mu_p)/\mathbb Q_p\) is totally ramified of degree
\(p-1\), and inertia surjects onto its Galois group
\(\mathbb F_p^\times\).

Inertia at \(p\) fixes every root of unity of order prime to \(p\).
To check this directly, let \(n\) be prime to \(p\) and choose a finite
residue-field extension containing all \(n\)-th roots of unity.
In the corresponding unramified local extension these distinct roots
lift by the simple-root Hensel argument, since the derivative of
\(X^n-1\) is a unit at each residue root.  Thus all such roots lie in
the maximal unramified extension.  It follows that
\[
 \lambda(\iota(\tau_p))_\ell=1\qquad(\ell\ne p).
\]

Let \(e_2\in\widehat{\mathbb Z}=\prod_\ell\mathbb Z_\ell\) have
component one at \(2\) and zero at every odd prime, and put
\[
 a_p=\iota(\tau_p^{e_2}),\qquad u_p=\lambda(a_p).
\]
The exponent is taken in the closed procyclic subgroup generated by
\(\tau_p\).  Its \(e_2\)-part is pro-two, so the closed subgroup
generated by \(a_p\) is pro-two.  The element still belongs to the
arithmetic inertia image because inertia is closed.
Since \(e_2\equiv1\pmod2\), one has
\begin{equation}\label{eq:aq-cup-inertia-multipliers}
 (u_p)_\ell=1\quad(\ell\ne p),\qquad
 c_p(u_p)=1,\qquad c_r(u_p)=0\quad(r\ne p).
\end{equation}
These elements need not be involutions.  The marked arithmetic
factorization through \(\mathbb Q(2)\) gives
\begin{equation}\label{eq:aq-cup-inertia-dyadic}
 \Phi_2(a_p)=1
\end{equation}
for every odd \(p\).

\paragraph{All radical conditions for the commutators.}
For distinct odd primes \(p,q\), define
\[
 w_{p,q}=[a_p,a_q]=a_pa_qa_p^{-1}a_q^{-1}.
\]
The multiplier of this element is one because \(U\) is abelian,
and its based dyadic image is one by
\eqref{eq:aq-cup-inertia-dyadic}.
We verify all Kummer conditions simultaneously.

For the affine law \((u,a)(v,b)=(uv,a+ub)\), direct multiplication
gives
\[
 [(u,a),(v,b)]=(1,(1-v)a+(u-1)b).
\]
Consequently \eqref{eq:aq-cup-affine-input} implies
\begin{equation}\label{eq:aq-cup-affine-commutator}
 \rho_d(w_{p,q})
   =(1-u_q)\rho_d(a_p)+(u_p-1)\rho_d(a_q)
\end{equation}
for every rational-prime coordinate \(d\), including \(d=2\).

If a continuous crossed homomorphism from a pro-two group to
\(\mathbb Z_\ell\), with \(\ell\) odd, has trivial multiplier, it is
a continuous homomorphism and is zero.  Indeed, modulo \(\ell^n\)
its image is both a finite two-group and an \(\ell\)-group.
Apply this to the closed procyclic subgroup generated by \(a_q\)
and to the \(p\)-component of \(\rho_d\); its multiplier is trivial
by \eqref{eq:aq-cup-inertia-multipliers}.  Thus
\[
 \rho_{d,p}(a_q)=0,\qquad \rho_{d,q}(a_p)=0.
\]
The \(p\)-component of \eqref{eq:aq-cup-affine-commutator} is zero:
its first coefficient is zero, and its second translation is zero.
The \(q\)-component vanishes symmetrically.
At every other prime, including \(2\), both coefficients vanish.
Therefore
\[
 \rho_d(w_{p,q})=0\quad\text{for every rational-prime }d,
\]
and hence
\begin{equation}\label{eq:aq-cup-arithmetic-witness-membership}
                  w_{p,q}\in R\cap H.
\end{equation}

\paragraph{The complete cover-character evaluation matrix.}
The extension and cup-product conventions are those of J.~S.~Milne
\cite[Chapter II, Example 1.18(b), Remark 1.19, pp.~65--66;
Proposition 1.38, p.~73; Section 4, pp.~86--88]{MilneCFT}.
The continuous section and commutator pairing needed below are
established explicitly.

For a continuous \(G\)-invariant character
\(\chi:M\to\mathbb F_2\), form
\[
 E_\chi=(\mathbb F_2\times G)/
               \{(\chi(m),m):m\in M\}.
\]
The denominator is closed and normal by invariance.  This is a
central extension of \(U\) by \(\mathbb F_2\), with class equal to
the transgression of \(\chi\); signs agree in characteristic two.
The commutator of the lifts represented by \((0,g),(0,h)\) is the
central element \(\chi([g,h])\).

The extension admits a continuous normalized section.  Choose an
open normal subgroup of \(E_\chi\) meeting its finite central
kernel trivially.  Projection identifies it homeomorphically with
an open subgroup of \(U\).  Choosing lifts for the finitely many
cosets gives the required section.  If \(e\) is its normalized
cocycle and \(u=\lambda(g),v=\lambda(h)\), the commutator is
\begin{equation}\label{eq:aq-cup-cocycle-commutator}
                         e(u,v)+e(v,u).
\end{equation}
A coboundary does not change this value, since \(u,v\) commute.

For \(e=c_r\smile c_s\), expression
\eqref{eq:aq-cup-cocycle-commutator} equals
\[
                  c_r(u)c_s(v)+c_r(v)c_s(u).
\]
For a class inflated from a single factor \(U_\ell\), it is zero
if one of \(u_\ell,v_\ell\) is the identity: use a normalized
cocycle on that factor.  Thus the two \(\delta\)-corrections in
\eqref{eq:aq-cup-cover-input} contribute zero at \(u_p,u_q\),
whose supports are disjoint.  We obtain, for all ordered pairs
of distinct odd primes,
\begin{equation}\label{eq:aq-cup-full-witness-matrix}
 \xi_{r,s}(w_{p,q})=
 \begin{cases}
  1,&(r,s)=(p,q)\text{ or }(r,s)=(q,p),\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
In the chosen orientations \(p<q\) and \(r<s\), the matrix is the
identity, including every diagonal entry.  No character
\(\xi_{p,p}\) is involved.

\paragraph{Compact surjectivity and strictness.}
Each restricted character is continuous and \(G\)-invariant, so
\(R_{\mathrm{cup}}\) is closed and normal in \(G\).
By \eqref{eq:aq-cup-arithmetic-witness-membership} and
\eqref{eq:aq-cup-full-witness-matrix},
\(\Xi_{\mathrm{cup}}(T)\) contains every coordinate vector of
\(\mathcal C_{\mathrm{cup}}\).  Its subgroup therefore contains
the finite-support direct sum, which is dense in the product.
The image is also compact and hence closed.  It follows that
\[
 \Xi_{\mathrm{cup}}(T)=
 \Xi_{\mathrm{cup}}(R)=\mathcal C_{\mathrm{cup}}.
\]
The topological quotient isomorphisms
\eqref{eq:aq-cup-product-quotients} follow.  The product has
infinitely many nontrivial coordinates, proving properness and
infinite index.

For every \(r\in R\), choose \(t\in T\) with
\(\Xi_{\mathrm{cup}}(t)=\Xi_{\mathrm{cup}}(r)\).
Then \(rt^{-1}\in R_{\mathrm{cup}}\), proving
\(R=R_{\mathrm{cup}}T\).  Together with \(G=RH\), this gives
\eqref{eq:aq-cup-saturation}.  Projection to a finite set \(J\)
gives exactly \(2^{|J|}\) values on both \(R\) and \(T\), and
proves the finite-cut assertions.

\paragraph{The full relative quotient after the cut.}
Let \(L\) be any closed normal subgroup of \(G\) with \(G=LH\),
and put
\[
 C_L=\overline{[G,L](L\cap H)}.
\]
This is normal in \(G\).  Indeed, after quotienting by the closed
subgroup generated by \([G,L]\), the image of \(L\) is central;
the closure of the image of \(L\cap H\) is therefore normal.
Its inverse image is \(C_L\).  The quotient \(L/C_L\) is abelian.

Define
\[
 F_L:G\longrightarrow L/C_L,\qquad lh\longmapsto lC_L.
\]
If \(lh=l'h'\), then \(l'^{-1}l\in L\cap H\), so this is
well defined.  The identity
\[
 (lh)(l'h')=l(hl'h^{-1})hh'
\]
and \([G,L]\subset C_L\) prove multiplicativity.
The formula is continuous on \(L\times H\); multiplication
\(L\times H\to G\) is a continuous surjection from a compact
space onto a Hausdorff space, hence a quotient map.
This proves continuity of \(F_L\).

The map kills \(H\).  Conversely, any continuous homomorphism
from \(G\) to a profinite abelian group killing \(H\) kills
\([G,L]\) and \(L\cap H\), and factors uniquely through \(F_L\).
Apply this to \(L=R\) and \(L=R_{\mathrm{cup}}\).
More explicitly, inclusion gives
\[
 R_{\mathrm{cup}}/C_{R_{\mathrm{cup}}}\longrightarrow R/C_R,
\]
and \(F_{R_{\mathrm{cup}}}|_R\) kills \(C_R\), giving an inverse.
Their compositions fix the image of \(R_{\mathrm{cup}}\), while
\(R=R_{\mathrm{cup}}T\) and \(T\) is killed in \(R/C_R\).
This proves \eqref{eq:aq-cup-full-relative-quotient} using the identification \eqref{eq:aq-cup-relative-input}.
The proof preserves the entire profinite relative quotient.
It applies without change to \(R_J\).

\paragraph{The exact quadratic restriction kernel.}
A continuous character of
\(\mathcal C_{\mathrm{cup}}=\prod_{\mathcal I_{\mathrm{cup}}}\mathbb F_2\)
depends on finitely many coordinates: its open kernel contains a
basic product neighborhood restricting only finitely many coordinates.
If \(\chi\in X_2\) vanishes on \(R_{\mathrm{cup}}\), its restriction
to \(R\) factors through this product.  Thus
\[
 \chi|_R=\sum_{(p,q)\in J}b_{p,q}\xi_{p,q}|_R
\]
for some finite \(J\).  Subtracting this same sum on \(N\) gives
an element of \(\Sigma\), by \eqref{eq:aq-cup-sigma-input}.
Conversely every displayed summand vanishes on \(R_{\mathrm{cup}}\).
The sum is direct: evaluation on the witnesses
\(w_{p,q}\in R\) kills the old \(\Sigma\)-part and isolates each
new coefficient by \eqref{eq:aq-cup-full-witness-matrix}.
This proves \eqref{eq:aq-cup-quadratic-kernel}.
The identical finite-coordinate argument gives the formula for \(R_J\).

Finally \(G=R_{\mathrm{cup}}H\) and \(R_{\mathrm{cup}}\subset N\)
imply \(N=R_{\mathrm{cup}}K\).
An element of the displayed kernel that also vanishes on \(K\)
therefore vanishes on all of \(N\).  This proves the asserted
arithmetic injectivity.
\end{proof}

\noindent\textit{Alternative proof idea.}
In the actual joint radical--dyadic quotient, choose commuting lifts
of cyclotomic units supported at distinct odd primes by placing their
radical translations in the two-adic summand of
\(\widehat{\mathbb Z}\).
Arithmetic lifts of these points have residual commutators on which
the cover characters give the coordinate vectors of the full product.
Compactness, a direct calculation of the relative denominator, and
finite-support continuous characters then prove all the assertions.

\begin{proof}[Alternative proof by commuting lifts in the joint arithmetic quotient]
\proofanchor{thm:aq-odd-pair-residual-normalization:proof-commuting-quotient}
\leavevmode\par
\noindent\textbf{The marked joint quotient.}
We use the actual quotient of
Lemma~\ref{lem:aq-radical-protwo-intersection}, with the coordinates
of \eqref{eq:aq-joint-radical-input} and
\eqref{eq:aq-actual-joint-fiber-product}:
\[
 \mathcal Q=\mathcal E_2\times_{D_2}A_{\mathrm{rad}},\qquad
 G\longrightarrow\mathcal Q,\qquad
 g\longmapsto\bigl(\Phi_2(g),\lambda(g),(\rho_q(g))_q\bigr).
\]
Its kernel is the present \(R=R_{\mathrm{rad}}\), and its
restriction to the actual subgroup \(H=H_{\mathbb Q}\) is onto.
The radical factor and its law are
\[
 \begin{aligned}
 A_{\mathrm{rad}}
  &=\{(u,(t_q)_q):u\in U,\ t_q\in\widehat{\mathbb Z},\quad
                         t_q\bmod2=\epsilon_q(u)\},\\
 (u,(t_q)_q)(v,(s_q)_q)
  &=(uv,(t_q+u s_q)_q).
 \end{aligned}
\]
Here \(q\) runs through all rational primes.
The map from this factor to \(D_2\) is
\((u,(t_q)_q)\mapsto(u_2,t_{2,2})\), where \(t_{2,2}\)
is the two-adic component of the coordinate indexed by the prime two.
The identity of the based image \(\mathcal E_2\) maps to
\((1,0)\).  Also \(\epsilon_2(u)=0\) if \(u_2=1\).
These are hypotheses about the specified maps and coordinates,
as established by the joint-image lemma; an abstract isomorphism
of the factors would not supply them.

\smallskip
\noindent\textbf{Commuting quotient lifts and arithmetic witnesses.}
Let
\[
 \jmath_2:\mathbb Z_2\longrightarrow
                  \widehat{\mathbb Z}=\prod_{\ell}\mathbb Z_\ell
\]
be the additive embedding with zero components at every odd prime.
For \(u_2=1\), multiplication by \(u\) fixes its image pointwise.
Represent each value of \(\epsilon_q(u)\) by the integer zero
or one, and set
\[
 t_q(u)=\jmath_2(\epsilon_q(u)),\qquad
 \widetilde u=
   \bigl(1_{\mathcal E_2},(u,(t_q(u))_q)\bigr).
\]
Every coordinate has the required parity, and \(t_2(u)=0\).
Thus \(\widetilde u\) belongs to the marked fiber product
\(\mathcal Q\).  If \(u_2=v_2=1\), then
\[
 t_q(u)+u t_q(v)=t_q(u)+t_q(v)
              =t_q(v)+v t_q(u)
\]
for every rational prime \(q\).  Since \(uv=vu\), it follows
that \([\widetilde u,\widetilde v]=1\).
The assignment \(u\mapsto\widetilde u\) is only a choice of
lifts; no homomorphism property is required.

For each odd prime \(p\), choose \(u^{(p)}\in U\) with all
prime coordinates except the \(p\)-coordinate equal to one and
with nonsquare reduction modulo \(p\).  Then
\[
 u^{(p)}_2=1,\qquad
 c_i(u^{(p)})=
 \begin{cases}1,&i=p,\\0,&i\ne p\end{cases}
 \quad(i\text{ odd prime}).
\]
The actual surjection \(H\to\mathcal Q\) supplies
\(h_p\in H\) above \(\widetilde{u^{(p)}}\), with
\(\lambda(h_p)=u^{(p)}\).  For \(p<q\), put
\[
 v_{p,q}=[h_p,h_q]=h_ph_qh_p^{-1}h_q^{-1}.
\]
Their quotient images commute, so
\[
                         v_{p,q}\in R\cap H=T.
\]
The construction specifies their images in the joint quotient;
it needs no inertia condition on the chosen \(h_p\).

\smallskip
\noindent\textbf{Evaluation of the cover characters.}
For completeness, let \(\chi:M\to\mathbb F_2\) be a continuous
\(G\)-invariant character.  Its central pushout is
\[
 E_\chi=(\mathbb F_2\times G)/
                  \{(\chi(m),m):m\in M\}.
\]
The denominator is closed and normal.  The kernel of
\(E_\chi\to U\) is the central copy of \(\mathbb F_2\),
and the extension class is the transgression of \(\chi\).
In this pushout, the commutator of the images of \((0,g)\)
and \((0,g')\) is \(\chi([g,g'])\).
An open normal subgroup of \(E_\chi\) avoiding its finite
central kernel maps homeomorphically to an open subgroup of \(U\).
Choosing lifts on finitely many cosets therefore gives a continuous
normalized section and a continuous normalized cocycle \(e\).
For commuting \(u,v\in U\), the commutator value is
\[
                              e(u,v)+e(v,u).
\]
A coboundary does not change it, since the two coboundary values
agree when \(uv=vu\).  The representative
\((u,v)\mapsto c_i(u)c_j(v)\) of \(c_i\smile c_j\)
therefore contributes
\[
                       c_i(u)c_j(v)+c_i(v)c_j(u).
\]
Every class \(\delta_i\) contributes zero to this alternating
expression: its defining extension of the cyclic two-primary
factor is a cyclic group of twice the order, and its pullback
to the abelian group \(U\) is abelian.
Thus the diagonal corrections in
\eqref{eq:aq-cup-cover-input} contribute zero.
For all distinct odd \(i,j\) and all \(p<q\), we obtain
\[
 \xi_{i,j}(v_{p,q})
 =c_i(u^{(p)})c_j(u^{(q)})+
   c_i(u^{(q)})c_j(u^{(p)})
 =\begin{cases}
    1,&(i,j)=(p,q)\text{ or }(i,j)=(q,p),\\
    0,&\text{otherwise}.
   \end{cases}
\]
In particular, in the selected orientations \(i<j\), these
values form the identity matrix.  Each \(\Xi_{\mathrm{cup}}(v_{p,q})\)
is the corresponding coordinate vector of
\(\mathcal C_{\mathrm{cup}}\), with every other coordinate zero.

\smallskip
\noindent\textbf{Compact product image and arithmetic saturation.}
The map \(\Xi_{\mathrm{cup}}\) is continuous for the product
topology because each coordinate is continuous.
The image of compact \(T\) is closed in the Hausdorff product.
Finite products of the witnesses \(v_{p,q}\) realize every
finite-support vector, and these vectors are dense since a basic
open set specifies only finitely many coordinates.  Therefore
\[
 \Xi_{\mathrm{cup}}(T)=\Xi_{\mathrm{cup}}(R)
                         =\mathcal C_{\mathrm{cup}}.
\]
This uses finite products and compactness; it does not require
convergence of an infinite product of the witnesses.
The kernel \(R_{\mathrm{cup}}\) is closed and normal in \(G\)
because \(R\) is normal and every cover character is invariant.
The induced continuous bijections
\[
 R/R_{\mathrm{cup}}\longrightarrow\mathcal C_{\mathrm{cup}},
 \qquad
 T/(T\cap R_{\mathrm{cup}})\longrightarrow\mathcal C_{\mathrm{cup}}
\]
are homeomorphisms between compact Hausdorff groups.
The target has infinitely many nontrivial coordinates, so
\(R_{\mathrm{cup}}\) is proper and has infinite index in \(R\).
Given \(r\in R\), choose \(t\in T\) with the same image.
Then \(rt^{-1}\in R_{\mathrm{cup}}\), proving
\[
 R=R_{\mathrm{cup}}T,\qquad G=R_{\mathrm{cup}}H,
 \qquad N=R_{\mathrm{cup}}K.
\]
For a finite set \(J\subset\mathcal I_{\mathrm{cup}}\), projection
of the product image onto its \(J\)-coordinates is onto and has
kernel \(R_J\) on \(R\), and \(R_J\cap H\) on \(T\).
Consequently
\[
 [R:R_J]=[T:R_J\cap H]=2^{|J|},\qquad
 R=R_JT,\qquad G=R_JH,\qquad N=R_JK.
\]
The factorizations follow by matching the finitely many coordinates,
exactly as above.  They include the empty set \(J\).

\smallskip
\noindent\textbf{A direct calculation of the relative denominator.}
Let \(L\) stand for \(R_{\mathrm{cup}}\) or any \(R_J\).
It is a closed normal subgroup of \(G\) contained in \(N\),
and the preceding factorizations give \(G=LH\) and \(N=LK\).
Put
\[
                        C_L^0=\overline{[G,L]}.
\]
This is a closed normal subgroup of \(G\) contained in \(L\).
In \(G/C_L^0\), the image of \(L\) is central.
The image of \(K\) is normal in the image of \(H\), since
\(K=N\cap H\) and \(N\) is normal in \(G\).
The factorization \(G=LH\) therefore makes that image of \(K\)
normal in all of \(G/C_L^0\).
The product \(C_L^0K\) is a subgroup and is closed, as the
compact image of \(C_L^0\times K\).
The equality \(N=LK\) now makes the image of \(N\) central
in \(G/C_L^0K\), so \([G,N]\subseteq C_L^0K\).
Conversely \(C_L^0\subseteq\overline{[G,N]}\), and hence
\[
                \overline{\langle[G,N],K\rangle}=C_L^0K.
\]
Inclusion \(L\hookrightarrow N\) is onto modulo this group.
Since \(C_L^0\subseteq L\), its kernel is
\[
 \begin{aligned}
 L\cap C_L^0K
   &=C_L^0(L\cap K)\\
   &=C_L^0(L\cap H)
    =\overline{[G,L](L\cap H)}.
 \end{aligned}
\]
The final product is closed by compactness.  The canonical
definition of \(B_{\mathrm{rel}}\) therefore gives, by inclusion,
the topological isomorphism
\[
 B_{\mathrm{rel}}\simeq
                   L/\overline{[G,L](L\cap H)}.
\]
This proves the full relative-quotient conclusion both for the
infinite cut and for every finite cut.  The proof requires no
normality of \(H\) in \(G\).

\smallskip
\noindent\textbf{The character kernels and arithmetic restriction.}
Each summand in \eqref{eq:aq-cup-quadratic-kernel} lies in
\(X_2\) and vanishes on \(R_{\mathrm{cup}}\).
Conversely, let \(\chi\in X_2\) vanish on \(R_{\mathrm{cup}}\).
Its restriction to \(R\) factors continuously through
\(R/R_{\mathrm{cup}}\simeq\mathcal C_{\mathrm{cup}}\).
A continuous homomorphism from this product to \(\mathbb F_2\)
depends on finitely many coordinates: its open kernel contains
the subgroup obtained by fixing finitely many coordinates to zero.
It is therefore a finite linear combination of coordinate
projections.  For suitable finitely supported \(b_{p,q}\),
\[
 \left(\chi-\sum_{(p,q)}b_{p,q}\xi_{p,q}|_N\right)|_R=0.
\]
By \eqref{eq:aq-cup-sigma-input}, the difference is in \(\Sigma\).
This proves equality in the claimed kernel formula.
If a finite combination of the cover characters lies in
\(\Sigma\), evaluate it on the witnesses \(v_{i,j}\in R\).
The old \(\Sigma\)-part vanishes, while the identity matrix
isolates each coefficient.  All coefficients are zero, proving
the directness of the sum and independence of the new summands.

For a finite cut \(R_J\), the quotient is the finite product
\(\mathbb F_2^J\); its characters are exactly the linear
combinations of the \(J\)-coordinate projections.
Subtracting those cover characters from an element of
\(\ker(X_2\to H^1_{\mathrm{cts}}(R_J,\mathbb F_2))\)
leaves a character vanishing on \(R\), hence an element of
\(\Sigma\).  Conversely all those summands vanish on \(R_J\),
and evaluation on \(v_{i,j}\) for \((i,j)\in J\) proves
directness.  This gives the precise finite-cut formula as well.
Finally, for either choice of \(L\), a character in its displayed
kernel that also vanishes on \(K\) vanishes on \(N=LK\).
Arithmetic restriction is therefore injective on that kernel.
Nothing here asserts injectivity on all of \(X_2\), or vanishing
of the retained relative quotient.
\end{proof}

\subsection{The remaining full-vanishing question}

The cut gives a proper subgroup of the current \(R_{\mathrm{rad}}\)
and retains all of \(B_{\mathrm{rel}}\).
It does not establish the still unresolved equality
\[
 R_{\mathrm{cup}}
   =\overline{[G,R_{\mathrm{cup}}](R_{\mathrm{cup}}\cap H)}.
\]
Equivalently, for every prime \(\ell\), one must determine whether
every continuous \(G\)-invariant character
\(R_{\mathrm{cup}}\to\mathbb F_\ell\) vanishing on
\(R_{\mathrm{cup}}\cap H\) is zero.
A nonzero profinite abelian quotient has a nonzero finite
prime-order quotient, which proves the equivalence.

The reversed-cover characters of
Proposition~\ref{prop:aq-reversed-cover-character} locate
one remaining part of this question.  For \(p<q\), put
\[
 \Delta_{p,q}=\xi_{p,q}|_N+\xi_{q,p}|_N. \] The reversed-cover result makes this a relative
character.  Formula~\eqref{eq:aq-cup-full-witness-matrix} gives
\[
 \Delta_{p,q}(w_{r,s})=0
\]
for every witness, whereas
\[
 \Delta_{p,q}|_{R_{\mathrm{cup}}}
      =\xi_{q,p}|_{R_{\mathrm{cup}}}.
\]
The actual remaining values are undetermined here.
The arithmetic witnesses give diagonal values in the two
orientations; they do not prove that both orientations can be
removed while retaining a factorization \(G=LH\).
Nor is any surjectivity onto the residual extension-obstruction
target of Proposition~\ref{prop:aq-explicit-residual-extension-obstruction}
used or asserted.
\space
\section{A complete quadratic residual normalization}
\label{sec:aq-complete-quadratic-residual-normalization}

The remaining coefficient-two cover characters remove every arithmetic
quadratic direction from the residual subgroup while retaining the entire
relative abelian quotient. The arithmetic-annihilator and compactness
arguments follow \cite[\S31]{C5AArithmeticQuotient2026}.
We give the complete argument for the current subgroup
\(R_{\mathrm{cup}}\).

\subsection{The actual characters and the complete cut}

All groups carry their profinite topologies; all maps and cohomology are
continuous, and the action on \(\mathbb F_2\) is trivial.
Keep the actual tangential arithmetic subgroup and write
\[
 \begin{gathered}
 G=\widehat{\mathrm{GT}},\qquad H=H_{\mathbb Q},\qquad
 M_{\mathrm{glob}}=\ker\lambda,\\
 N_{\mathrm{ar}}=\ker(\lambda,\rho_2),\qquad
 K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H,\qquad
 U=\widehat{\mathbb Z}^{\times},\qquad
 A=G/N_{\mathrm{ar}}=H/K_{\mathrm{ar}}.
 \end{gathered}
\]
The last identification is the marked affine quotient of
Theorem~\ref{thm:aq-arithmetic-affine-quotient}. Set
\[
 \begin{gathered}
 X_2=H^1(N_{\mathrm{ar}},\mathbb F_2)^G,\qquad
 Y_2=H^1(K_{\mathrm{ar}},\mathbb F_2)^H,\\
 B_{\mathrm{rel}}=
 N_{\mathrm{ar}}/\overline{\langle[G,N_{\mathrm{ar}}],K_{\mathrm{ar}}\rangle}.
 \end{gathered}
\]
Every prime index below is odd unless explicitly stated otherwise.
The Kummer coordinate \(\rho_{p,2}\) is the two-adic component of the
actual \(\rho_p\), with the positive-root normalization of
\eqref{eq:aq-kummer-positive-root-normalization}; write
\(\psi_p=\rho_{p,2}/2\bmod2\) on \(N_{\mathrm{ar}}\).
Keep the actual cubic character \(\eta_3\) and the actual cover
characters \(\xi_{p,q}\) of
Proposition~\ref{prop:aq-odd-pair-normalizer-classes}.
Theorem~\ref{thm:aq-odd-pair-residual-normalization} supplies
\[
 \begin{gathered}
 R_{\mathrm{cup}}\subseteq N_{\mathrm{ar}},\qquad
 G=R_{\mathrm{cup}}H,\qquad
 T_{\mathrm{cup}}=R_{\mathrm{cup}}\cap H,\\
 \ker\bigl(X_2\to H^1(R_{\mathrm{cup}},\mathbb F_2)\bigr)
       =W_{\mathrm{cup}},\\
 W_{\mathrm{cup}}=
 \Sigma\oplus\bigoplus_{p<q}\mathbb F_2(\xi_{p,q}|_{N_{\mathrm{ar}}}),
 \qquad
 \Sigma=\mathbb F_2\eta_3\oplus\bigoplus_p\mathbb F_2\psi_p.
 \end{gathered}
\]
All displayed sums of characters have finite support.

For each odd \(p\), let \(\nu_p:M_{\mathrm{glob}}\to\mathbb F_2\)
and \(\widetilde\psi_p:M_{\mathrm{glob}}\to\mathbb F_2\)
be the actual invariant characters of
Proposition~\ref{prop:aq-two-adic-normalizer-classes}.
Their transgressions over \(U\) are respectively
\[
 z_{2,p}=ac_p+A_p(\delta_2+\delta_p),\qquad
 z_p=bc_p+B_p\delta_p,
 \qquad
 A_p=\frac{p^2-1}{8}\bmod2,\quad B_p=\frac{p-1}{2}\bmod2.
\]
Products of cohomology classes denote cup products. Here
\[
 a(u)=\frac{u_2^2-1}{8}\bmod2,\qquad
 b(u)=\frac{u_2-1}{2}\bmod2,\qquad \delta_2=b^2;
\]
\(c_p\) is the quadratic character of the \(p\)-adic unit factor
modulo \(p\), and \(\delta_p\) is the class of its doubled cyclic
two-primary extension. Define
\begin{equation}\label{eq:aq-complete-cut-definitions}
 \begin{gathered}
 \mathcal V_2=\prod_{p\text{ odd prime}}\mathbb F_2,\qquad
 \boldsymbol\nu:R_{\mathrm{cup}}\longrightarrow\mathcal V_2,
 \quad r\longmapsto(\nu_p(r))_p,\\
 S=\ker\boldsymbol\nu
   =R_{\mathrm{cup}}\cap\bigcap_{p\text{ odd prime}}\ker\nu_p.
 \end{gathered}
\end{equation}
The index set includes \(p=3\). No additional cubic or
complex-multiplication coordinate has been removed from the present
\(R_{\mathrm{cup}}\).

\begin{theorem}[Complete quadratic residual normalization]
\leavevmode\label{thm:aq-complete-quadratic-residual-normalization}
The joint character map \(\boldsymbol\nu\) is onto already on
\(T_{\mathrm{cup}}\). The subgroup \(S\) is closed and normal in
\(G\), has infinite index in \(R_{\mathrm{cup}}\), and satisfies
\begin{equation}\label{eq:aq-complete-cut-quotients}
 \begin{gathered}
 R_{\mathrm{cup}}/S\simeq\mathcal V_2,
 \qquad T_{\mathrm{cup}}/(S\cap H)\simeq\mathcal V_2,\\
 G=SH,\qquad N_{\mathrm{ar}}=SK_{\mathrm{ar}},\qquad
 B_{\mathrm{rel}}\simeq S/\overline{[G,S](S\cap H)}.
 \end{gathered}
\end{equation}
The quotient isomorphisms are topological and are induced by the displayed
characters and subgroup inclusions.

The exact kernel of restriction to \(S\) is
\begin{equation}\label{eq:aq-complete-cut-character-kernel}
 \begin{aligned}
 W&:=\ker\bigl(X_2\to H^1(S,\mathbb F_2)\bigr)\\
  &=W_{\mathrm{cup}}\oplus
       \bigoplus_p\mathbb F_2(\nu_p|_{N_{\mathrm{ar}}})\\
  &=\Sigma\oplus
       \bigoplus_{p<q}\mathbb F_2(\xi_{p,q}|_{N_{\mathrm{ar}}})
       \oplus\bigoplus_p\mathbb F_2(\nu_p|_{N_{\mathrm{ar}}}).
 \end{aligned}
\end{equation}
Arithmetic restriction gives an isomorphism \(W\xrightarrow{\sim}Y_2\).
Its inverse \(s:Y_2\to W\subseteq X_2\) is an
\(\mathbb F_2\)-linear section, and
\begin{equation}\label{eq:aq-complete-cut-splitting}
 X_2=\operatorname{Hom}_{\mathrm{cts}}(B_{\mathrm{rel}},\mathbb F_2)
          \oplus W.
\end{equation}
Furthermore, with
\[
 Z_S=\{\theta\in H^1(S,\mathbb F_2)^G:
                         \theta|_{S\cap H}=0\},
\]
restriction has exact image
\begin{equation}\label{eq:aq-complete-cut-image}
 \operatorname{res}_S(X_2)=Z_S
       \simeq\operatorname{Hom}_{\mathrm{cts}}(B_{\mathrm{rel}},\mathbb F_2).
\end{equation}
The final identification is the one induced by the whole relative quotient
in \eqref{eq:aq-complete-cut-quotients}.

For every finite set \(J\) of odd primes, put
\(S_J=R_{\mathrm{cup}}\cap\bigcap_{p\in J}\ker\nu_p\).
It is closed and normal in \(G\), and
\begin{equation}\label{eq:aq-complete-finite-cuts}
 \begin{gathered}
 R_{\mathrm{cup}}/S_J\simeq
 T_{\mathrm{cup}}/(S_J\cap H)\simeq\mathbb F_2^J,\\
 [R_{\mathrm{cup}}:S_J]=[T_{\mathrm{cup}}:S_J\cap H]=2^{|J|},\\
 G=S_JH,\qquad N_{\mathrm{ar}}=S_JK_{\mathrm{ar}},\qquad
 B_{\mathrm{rel}}\simeq S_J/\overline{[G,S_J](S_J\cap H)},\\
 \ker\bigl(X_2\to H^1(S_J,\mathbb F_2)\bigr)
   =W_{\mathrm{cup}}\oplus
          \bigoplus_{p\in J}\mathbb F_2(\nu_p|_{N_{\mathrm{ar}}}).
 \end{gathered}
\end{equation}
Arithmetic restriction is injective on this finite-cut kernel. Its image is
exactly
\(\operatorname{res}(W_{\mathrm{cup}})\oplus
\bigoplus_{p\in J}\mathbb F_2(\nu_p|_{K_{\mathrm{ar}}})\),
a proper subspace of \(Y_2\). The empty set recovers the preceding
odd-pair cut. None of these conclusions determines whether
\(B_{\mathrm{rel}}\) is zero.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Chapter II, Example 1.18(b), p.~65; Remark 1.19, p.~66;
Proposition 1.38, p.~73]{MilneCFT};
\citet[Proposition II.4.2 and footnote 6, pp.~87--88]{MilneCFT}.
The component results used here are Theorem~\ref{thm:aq-all-kummer-parity}, Proposition~\ref{prop:aq-two-adic-normalizer-classes}, Theorem~\ref{thm:aq-quadratic-restriction-surjective}, Lemma~\ref{lem:aq-affine-quadratic-cohomology}, Lemma~\ref{lem:aq-cyclotomic-quadratic-kernel}, with their source credits.}

\paragraph{Proof idea.}
First compare the arithmetic Kummer half-coordinate with its cover
companion, keeping both explicit calculations of their common
transgression. The complete arithmetic basis then identifies the
annihilator of \(T_{\mathrm{cup}}\), so the remaining coordinates
are independent there and compactness supplies their full product.
Matching arithmetic coordinates gives the new factorizations; a direct
relative-quotient calculation and finite-support duality give the exact
kernel. Finally, extension by zero along \(G=SH\) describes the
entire remaining relative character space.

\begin{proof}
\proofanchor{thm:aq-complete-quadratic-residual-normalization:proof}
\par\medskip\noindent\textbf{The actual Kummer half-coordinate.}\quad
The crossed law \eqref{eq:aq-kummer-general-cocycle} and
Theorem~\ref{thm:aq-all-kummer-parity} give a continuous homomorphism
\[
 \overline\psi_p:M_{\mathrm{glob}}\longrightarrow\mathbb F_2,
 \qquad \overline\psi_p(m)=\rho_{p,2}(m)/2\bmod2.
\]
Conjugation multiplies \(\rho_p(m)\) by \(\lambda(g)\), whose
two-adic component is odd. Thus \(\overline\psi_p\) is
\(G\)-invariant, and its restriction to \(N_{\mathrm{ar}}\) is
the specified \(\psi_p\).
Let \(\epsilon_p\) be the cyclotomic character of \(\sqrt p\).
The established identification of \(c_p\) with the character of
\(\sqrt{p^*}\), where \(p^*=(-1)^{B_p}p\), gives
\[
                         \epsilon_p=c_p+B_pb.
\]
We use the classical factor-set and cup-product conventions
\cite[Chapter II, Example 1.18(b), p.~65; Remark 1.19, p.~66;
Proposition 1.38, p.~73]{MilneCFT} and continuous cochains
\cite[Proposition II.4.2 and footnote 6, pp.~87--88]{MilneCFT}.
The following two calculations explicitly establish the required class
for these actual coordinates.

\par\medskip\noindent\textbf{Calculation by the affine extension modulo four.}\quad
\phantomsection
\label{thm:aq-complete-quadratic-residual-normalization:proof-mod-four}
Consider the continuous central extension
\[
 \mathcal A_p^{(4)}=\{(u,t):u\in U,\ t\in\mathbb Z/4,
                         \ t\bmod2=\epsilon_p(u)\},
 \qquad (u,t)(v,t')=(uv,t+u_2t').
\]
Its kernel over \(U\) is \(2\mathbb Z/4\simeq\mathbb F_2\)
and is central because \(u_2\) is odd.
The actual homomorphism
\(g\mapsto(\lambda(g),\rho_{p,2}(g)\bmod4)\)
lifts \(G\to U\) into this extension and induces
\(\overline\psi_p\) on \(M_{\mathrm{glob}}\).
The central-pushout interpretation of transgression therefore makes the
extension class equal to the transgression of \(\overline\psi_p\).
Choose the continuous section \(u\mapsto(u,e_p(u))\), where
\(e_p(u)\in\{0,1\}\) represents \(\epsilon_p(u)\).
Its factor set is
\begin{equation}\label{eq:aq-complete-half-kummer-factor-set}
 \frac{e_p(u)+u_2e_p(v)-e_p(uv)}2\bmod2
       =\epsilon_p(u)\epsilon_p(v)+b(u)\epsilon_p(v).
\end{equation}
Indeed \(u_2=1+2b(u)\bmod4\), and
\(e_p(u)+e_p(v)-e_p(uv)=2e_p(u)e_p(v)\).

\par\medskip\noindent\textbf{Alternative calculation by a global cochain.}\quad
\phantomsection
\label{thm:aq-complete-quadratic-residual-normalization:proof-half-cochain}
The same parity identity defines the continuous cochain
\[
 d_p(g)=\frac{\rho_{p,2}(g)-e_p(\lambda(g))}{2}\bmod2.
\]
On \(M_{\mathrm{glob}}\), its restriction is
\(\overline\psi_p\), and on \(N_{\mathrm{ar}}\) it is
\(\psi_p\). For \(u=\lambda(g)\), \(v=\lambda(g')\), the
crossed law gives
\[
 \begin{aligned}
 d_p(g)+d_p(g')-d_p(gg')
   &=\frac{(1-u_2)\rho_{p,2}(g')}{2}
       +\frac{-e_p(u)-e_p(v)+e_p(uv)}2\pmod2\\
   &=b(u)\epsilon_p(v)+\epsilon_p(u)\epsilon_p(v).
 \end{aligned}
\]
Both numerators are even. In the first term, reduction modulo two uses
\(\rho_{p,2}(g')\bmod2=\epsilon_p(v)\) and
\((1-u_2)/2\bmod2=b(u)\). In the second, the integer carry is
\(-e_p(u)e_p(v)\), whose reduction is
\(\epsilon_p(u)\epsilon_p(v)\).
This supplies the same transgression cocycle as
\eqref{eq:aq-complete-half-kummer-factor-set} directly on \(G\).

\par\medskip\noindent\textbf{The common class and its arithmetic consequence.}\quad
Graded commutativity in characteristic two and \(B_p^2=B_p\) give
\[
 \epsilon_p^2+b\epsilon_p=c_p^2+bc_p.
\]
Moreover \(c_p^2=B_p\delta_p\). If \(p\equiv3\pmod4\),
the cyclic two-primary factor has order two, and its nonsplit cyclic
extension of order four has factor set \(c_p(u)c_p(v)\).
If \(p\equiv1\pmod4\), that cyclic factor has order divisible by
four, so \(c_p\) lifts to a homomorphism to \(\mathbb Z/4\).
Its square, the corresponding Bockstein factor set, is then a coboundary.
Consequently both calculations prove
\[
 \operatorname{tr}_{G/M_{\mathrm{glob}}}(\overline\psi_p)
                 =bc_p+B_p\delta_p=z_p.
\]
Naturality gives the inflation of \(z_p\) as the transgression of
\(\psi_p|_{K_{\mathrm{ar}}}\) for
\(K_{\mathrm{ar}}\triangleleft H\).
Proposition~\ref{prop:aq-two-adic-normalizer-classes} gives the same
class for \(\widetilde\psi_p|_{K_{\mathrm{ar}}}\).
The injective arithmetic transgression used in
Theorem~\ref{thm:aq-quadratic-restriction-surjective} therefore yields
\begin{equation}\label{eq:aq-complete-companion-arithmetic-equality}
 \psi_p|_{K_{\mathrm{ar}}}
             =\widetilde\psi_p|_{K_{\mathrm{ar}}}.
\end{equation}
Only this arithmetic equality is needed or asserted. No equality on all
of \(N_{\mathrm{ar}}\) or \(M_{\mathrm{glob}}\) is presumed.

\par\medskip\noindent\textbf{The exact arithmetic basis.}\quad
Use the injection
\(\operatorname{tr}_H:Y_2\hookrightarrow H^2(A,\mathbb F_2)\).
Lemma~\ref{lem:aq-affine-quadratic-cohomology} gives
\(\ker\operatorname{Inf}_U^A=\mathbb F_2ba\) and bounds the
quotient by cyclotomic inflation by one dimension.
The cubic argument in the proof of
Theorem~\ref{thm:aq-quadratic-restriction-surjective} proves that
\(\alpha_3=\operatorname{tr}_H(\eta_3|_{K_{\mathrm{ar}}})\)
is outside that image, and hence spans the quotient.
Lemma~\ref{lem:aq-cyclotomic-quadratic-kernel} gives the exact
finite-support basis of the arithmetic kernel on \(U\):
\[
                ba,\qquad z_p,\qquad z_{2,p},\qquad z_{p,q}\ (p<q).
\]
For clarity, the spanning argument is the one in the paragraph
``Lifting an arbitrary arithmetic character'' of the proof of
Theorem~\ref{thm:aq-quadratic-restriction-surjective}.
Given \(y\in Y_2\), subtract a multiple of \(\alpha_3\) from
\(\operatorname{tr}_H(y)\) to obtain a cyclotomic inflation.
Its antecedent still inflates to zero on \(H\), so it is a finite
combination of the displayed kernel basis. The \(ba\) term vanishes
on \(A\). The actual characters
\(\psi_p|_{K_{\mathrm{ar}}}\), \(\nu_p|_{K_{\mathrm{ar}}}\)
and \(\xi_{p,q}|_{K_{\mathrm{ar}}}\) realize the remaining
classes, using \eqref{eq:aq-complete-companion-arithmetic-equality}
and the two normalizer propositions. Injectivity of transgression proves
that these characters together with \(\eta_3|_{K_{\mathrm{ar}}}\)
span \(Y_2\).
In a finite relation, passage to the quotient by cyclotomic inflation
first kills the cubic coefficient. The remaining antecedent on \(U\)
must lie in \(\mathbb F_2ba\), and the displayed direct-sum basis
then kills every remaining coefficient. Thus
\begin{equation}\label{eq:aq-complete-arithmetic-basis}
 \begin{aligned}
 Y_2={}&\mathbb F_2(\eta_3|_{K_{\mathrm{ar}}})
   \oplus\bigoplus_p\mathbb F_2(\psi_p|_{K_{\mathrm{ar}}})\\
 &\oplus\bigoplus_{p<q}\mathbb F_2(\xi_{p,q}|_{K_{\mathrm{ar}}})
   \oplus\bigoplus_p\mathbb F_2(\nu_p|_{K_{\mathrm{ar}}}).
 \end{aligned}
\end{equation}

\par\medskip\noindent\textbf{The arithmetic annihilator of the old cut.}\quad
Since \(G=R_{\mathrm{cup}}H\) and
\(R_{\mathrm{cup}}\subseteq N_{\mathrm{ar}}\), one has
\(N_{\mathrm{ar}}=R_{\mathrm{cup}}K_{\mathrm{ar}}\).
Inclusion therefore induces a continuous bijection
\[
 K_{\mathrm{ar}}/T_{\mathrm{cup}}
                  \longrightarrow N_{\mathrm{ar}}/R_{\mathrm{cup}}.
\]
It is a homeomorphism because the source is compact and the target is
Hausdorff. An \(H\)-invariant character of \(K_{\mathrm{ar}}\)
killing \(T_{\mathrm{cup}}\) becomes a continuous character of
\(N_{\mathrm{ar}}/R_{\mathrm{cup}}\).
Conjugation by \(R_{\mathrm{cup}}\) is trivial on this quotient;
therefore \(G=R_{\mathrm{cup}}H\) turns its \(H\)-invariance
into \(G\)-invariance. Conversely, restriction of such a
\(G\)-invariant character has those arithmetic properties.
These constructions are inverse, and the old kernel
\(W_{\mathrm{cup}}\) gives
\[
 \ker\bigl(Y_2\to H^1(T_{\mathrm{cup}},\mathbb F_2)\bigr)
                         =\operatorname{res}(W_{\mathrm{cup}}).
\]
By \eqref{eq:aq-complete-arithmetic-basis}, no nonzero finite sum of
\(\nu_p|_{K_{\mathrm{ar}}}\) belongs to this space.
Thus the restrictions \(\nu_p|_{T_{\mathrm{cup}}}\) are linearly
independent.

\par\medskip\noindent\textbf{The product image and new factorizations.}\quad
The map \(\boldsymbol\nu\) is continuous for the product topology.
Its image on the compact group \(T_{\mathrm{cup}}\) is closed.
A proper finite-coordinate image would be killed by a nonzero linear
functional on the finite vector space. Pulling it back would give a
nonzero finite relation among the restrictions of the \(\nu_p\),
contrary to the preceding paragraph. Every finite-coordinate image is
therefore full. The image is dense and closed, hence all of
\(\mathcal V_2\).
Invariance makes \(S\) and every \(S_J\) closed normal subgroups
of \(G\). The compact quotient maps give the first two topological
isomorphisms in \eqref{eq:aq-complete-cut-quotients}.
Given \(r\in R_{\mathrm{cup}}\), choose
\(t\in T_{\mathrm{cup}}\) with
\(\boldsymbol\nu(t)=\boldsymbol\nu(r)\). Then \(rt^{-1}\in S\),
so
\[
 R_{\mathrm{cup}}=ST_{\mathrm{cup}},\qquad
 G=SH,\qquad N_{\mathrm{ar}}=SK_{\mathrm{ar}}.
\]
The infinite product proves infinite index. Projection onto a finite set
\(J\) gives the two finite quotient isomorphisms and indices
\(2^{|J|}\), and the same matching argument gives
\(G=S_JH\) and \(N_{\mathrm{ar}}=S_JK_{\mathrm{ar}}\).

\par\medskip\noindent\textbf{The whole relative quotient.}\quad
For \(L=S\) or \(L=S_J\), put \(C=\overline{[G,L]}\).
In \(G/C\), the image of \(L\) is central, and the image of
\(K_{\mathrm{ar}}\) is normal in the image of \(H\).
Since \(G=LH\), that image of \(K_{\mathrm{ar}}\) is normal
in the whole quotient. The product \(CK_{\mathrm{ar}}\) is closed
by compactness and is normal in \(G\).
Because \(N_{\mathrm{ar}}=LK_{\mathrm{ar}}\), its image in
\(G/CK_{\mathrm{ar}}\) is central; hence
\([G,N_{\mathrm{ar}}]\subseteq CK_{\mathrm{ar}}\).
Conversely \(L\subseteq N_{\mathrm{ar}}\) implies
\(C\subseteq\overline{[G,N_{\mathrm{ar}}]}\). Thus
\[
 \begin{gathered}
 \overline{\langle[G,N_{\mathrm{ar}}],K_{\mathrm{ar}}\rangle}
                 =CK_{\mathrm{ar}},\\
 L\cap CK_{\mathrm{ar}}
       =C(L\cap H)=\overline{[G,L](L\cap H)}.
 \end{gathered}
\]
The intersection equality uses \(C\subseteq L\) and
\(L\cap K_{\mathrm{ar}}=L\cap H\); the product is already closed.
Inclusion \(L\hookrightarrow N_{\mathrm{ar}}\) is onto modulo
\(CK_{\mathrm{ar}}\), so it induces the claimed topological
presentation of the whole \(B_{\mathrm{rel}}\).
No normality of \(H\) has been used.

\par\medskip\noindent\textbf{Exact character kernels and arithmetic images.}\quad
If \(\chi\in X_2\) vanishes on \(S\), its restriction to
\(R_{\mathrm{cup}}\) factors through \(\mathcal V_2\).
Every continuous character of this product depends on finitely many
coordinates: its open kernel contains a basic identity neighborhood.
Subtracting that finite sum of \(\nu_p|_{N_{\mathrm{ar}}}\)
leaves a character vanishing on \(R_{\mathrm{cup}}\), hence an
element of \(W_{\mathrm{cup}}\). Every displayed summand vanishes
on \(S\), proving equality in
\eqref{eq:aq-complete-cut-character-kernel}.
If a finite combination of the \(\nu_p|_{N_{\mathrm{ar}}}\)
lies in \(W_{\mathrm{cup}}\), its restriction to
\(T_{\mathrm{cup}}\) vanishes; the proved independence forces all
its coefficients to vanish. The sum is direct.
An element of this kernel vanishing on \(K_{\mathrm{ar}}\) vanishes
on \(N_{\mathrm{ar}}=SK_{\mathrm{ar}}\), proving arithmetic
injectivity. Its image contains every vector of the basis
\eqref{eq:aq-complete-arithmetic-basis}, and hence is all of \(Y_2\).
For finite \(J\), the same argument through \(\mathbb F_2^J\)
gives exactly the kernel and arithmetic image in
\eqref{eq:aq-complete-finite-cuts}; \(N_{\mathrm{ar}}=S_JK_{\mathrm{ar}}\)
gives injectivity. Each omitted odd prime supplies a basis vector outside
that image, so no finite \(J\) has arithmetic image all of \(Y_2\).

\par\medskip\noindent\textbf{The section and direct-sum decomposition.}\quad
Define \(s\) to be the inverse of the proved restriction isomorphism
\(W\to Y_2\), followed by inclusion in \(X_2\). Explicitly,
\[
 \begin{aligned}
 s(\eta_3|_{K_{\mathrm{ar}}})&=\eta_3,&
 s(\psi_p|_{K_{\mathrm{ar}}})&=\psi_p,\\
 s(\xi_{p,q}|_{K_{\mathrm{ar}}})&=\xi_{p,q}|_{N_{\mathrm{ar}}},&
 s(\nu_p|_{K_{\mathrm{ar}}})&=\nu_p|_{N_{\mathrm{ar}}}.
 \end{aligned}
\]
The basis and finite-support property make this a well-defined linear
map, and \(\operatorname{res}\circ s\) is the identity.
A character of \(N_{\mathrm{ar}}\) lies in \(X_2\) and kills
\(K_{\mathrm{ar}}\) exactly when it factors continuously through
\(B_{\mathrm{rel}}\): invariance kills \([G,N_{\mathrm{ar}}]\),
and continuity kills the closure of the generated denominator.
Conversely every character of that quotient has these properties.
For arbitrary \(\chi\in X_2\), put
\(w=s(\operatorname{res}\chi)\) and \(\beta=\chi-w\).
Then \(w\in W\) and \(\beta\) factors through
\(B_{\mathrm{rel}}\), giving the claimed sum.
The intersection is zero because restriction is injective on \(W\).
This proves \eqref{eq:aq-complete-cut-splitting} with its specified section.

\par\medskip\noindent\textbf{The exact image on the new residual subgroup.}\quad
For \(\chi=w+\beta\) as above, \(w|_S=0\) and
\(\beta|_{S\cap H}=0\), since \(S\cap H\subseteq K_{\mathrm{ar}}\).
The restriction \(\chi|_S=\beta|_S\) is \(G\)-invariant;
therefore \(\operatorname{res}_S(X_2)\subseteq Z_S\).
Conversely, let \(\theta\in Z_S\). The factorization \(G=SH\)
allows the definition
\[
                    \widetilde\theta(sh)=\theta(s)
                    \qquad(s\in S,\ h\in H).
\]
If \(sh=s'h'\), then \(s'^{-1}s=h'h^{-1}\in S\cap H\),
so the two values agree. For products,
\((sh)(s'h')=s(hs'h^{-1})hh'\); invariance of \(\theta\)
under \(H\) proves that \(\widetilde\theta\) is a homomorphism.
It is continuous: the multiplication map \(S\times H\to G\)
is a continuous surjection from a compact space to a Hausdorff space,
hence a quotient map, and its pullback of \(\widetilde\theta\)
is the continuous map \((s,h)\mapsto\theta(s)\).
The extension is uniquely determined by being zero on \(H\).
Its restriction to \(N_{\mathrm{ar}}\) belongs to \(X_2\),
vanishes on \(K_{\mathrm{ar}}\), and restricts to \(\theta\) on
\(S\). Thus \(Z_S\subseteq\operatorname{res}_S(X_2)\).
Restriction from \(\operatorname{Hom}_{\mathrm{cts}}
(B_{\mathrm{rel}},\mathbb F_2)\) to \(S\) is injective because
\(N_{\mathrm{ar}}=SK_{\mathrm{ar}}\), and the extension just
constructed proves its surjectivity onto \(Z_S\).
It is precisely the character identification induced by
\(B_{\mathrm{rel}}\simeq S/\overline{[G,S](S\cap H)}\).
This proves \eqref{eq:aq-complete-cut-image}.
\end{proof}

\subsection{The remaining relative question}

The section separates every arithmetic quadratic basis direction from
the relative characters, but neither the decomposition nor the smaller
subgroup decides whether
\(\operatorname{Hom}_{\mathrm{cts}}(B_{\mathrm{rel}},\mathbb F_2)\)
is zero. Still less do they decide the vanishing of the whole
\(B_{\mathrm{rel}}\), whose odd-prime characters also remain relevant.
Only the arithmetic equality
\eqref{eq:aq-complete-companion-arithmetic-equality} was used; the two
half-Kummer calculations do not assert a global equality of companion
characters. The stronger source normalization also treats additional
complex-multiplication and pro-two companion groups. Those assertions
have not been incorporated into this theorem, and no surjectivity of a
residual extension-obstruction target is deduced.
\space
\section{The relative quotient in the profinite abelianization}
\label{sec:aq-relative-abelianization-splitting}

The retained relative quotient has an intrinsic interpretation in the
abelianization of the full group. The arithmetic factorization separates
the actual cyclotomic factor from that quotient. We prove the abstract
statement in two complete ways: through finite abelian characters and
through an explicit inverse in the abelianization.

Abelianization by coinvariants is the standard underlying method.
For an abstract semidirect product \(J\rtimes L\), the result is
\((J^{\mathrm{ab}})_L\times L^{\mathrm{ab}}\): one successively
kills the internal commutators of \(J\), the conjugation action of
\(L\), and the internal commutators of \(L\). The complete short
calculation is recalled in
\cite[Lemmas~1.8--1.9, pp.~7--8 of arXiv v1]{C5ADarnePalmerSoulie2022}.
The proposition below supplies the closed-quotient argument with the
possibly nontrivial intersection \(N\cap H\), and then the arithmetic
specialization.

The arithmetic-section splitting and the interpretation of finite
abelian characters trivial on the arithmetic subgroup occur for the full
and gentle groups in \cite[Corollary 4.23, pp.~28--29]
{C5AGentleQuadratic2026}. Here the factorization \(G=NH\) identifies
the second factor with the specifically presented relative quotient
\(N/\overline{\langle[G,N],N\cap H\rangle}\).
The additional gentle-group character assertions of that source are not
part of the proposition below.

\subsection{An abstract splitting with specified maps}

For a profinite group \(L\), put
\[
 C_L=\overline{[L,L]},\qquad L^{\mathrm{ab}}=L/C_L.
\]
Thus every abelianization is taken by the closed commutator subgroup.
All homomorphisms below are continuous, and all finite coefficient groups
have their discrete topology and trivial action.

\begin{proposition}[Relative abelianization splitting]
\leavevmode\label{prop:aq-relative-abelianization-splitting}
Let \(G\) be a profinite group, \(N\) a closed normal subgroup,
and \(H\) a closed subgroup such that \(G=NH\). Define
\[
 K=N\cap H,\qquad
 D=\overline{\langle[G,N],K\rangle},\qquad B=N/D.
\]
Suppose that \(\lambda:G\to U\) is a continuous surjection onto a
profinite abelian group, that \(N\subseteq\ker\lambda\), and that
the actual restriction induces a topological isomorphism
\[
 \lambda_H^{\mathrm{ab}}:H^{\mathrm{ab}}\xrightarrow{\sim}U.
\]
Then \(B\) is profinite abelian, and the formula
\[
                  q(nh)=nD\qquad(n\in N,\ h\in H)
\]
defines the unique continuous homomorphism \(q:G\to B\) whose
restriction to \(N\) is the quotient map and whose restriction to
\(H\) is trivial. It is surjective. The actual product map induces
a topological isomorphism
\begin{equation}\label{eq:aq-relative-abelianization-product}
 F=(\lambda^{\mathrm{ab}},q^{\mathrm{ab}}):
             G^{\mathrm{ab}}\xrightarrow{\sim}U\times B.
\end{equation}
This isomorphism is canonical relative to \((G,N,H,\lambda)\).
Its first factor is the specified multiplier; its second factor is
induced by the quotient of \(N\) and is trivial on \(H\).
The inclusion of \(H\), followed through
\((\lambda_H^{\mathrm{ab}})^{-1}\), supplies the canonical section
of \(\lambda^{\mathrm{ab}}\).

In particular,
\begin{equation}\label{eq:aq-relative-abelianization-kernel}
 \ker(\lambda^{\mathrm{ab}})\simeq B,
 \qquad
 \lambda^{\mathrm{ab}}\text{ is an isomorphism}
             \Longleftrightarrow B=0.
\end{equation}
For every prime \(\ell\), pullback gives
\begin{equation}\label{eq:aq-relative-abelianization-characters}
 H^1(G,\mathbb F_\ell)
   \simeq H^1(U,\mathbb F_\ell)
       \oplus\operatorname{Hom}_{\mathrm{cts}}(B,\mathbb F_\ell).
\end{equation}
Moreover,
\begin{equation}\label{eq:aq-relative-abelianization-prime-criterion}
 B=0\quad\Longleftrightarrow\quad
 \operatorname{Hom}_{\mathrm{cts}}(B,\mathbb F_\ell)=0
              \quad\text{for every prime }\ell.
\end{equation}
No finite-generation hypothesis is imposed.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Theorem I.4.16, pp.~49--50]{MilneCFT};
\citet[\S1, Question 1.2, author PDF p.~5;
full-group and multiplier definitions on author PDF p.~3]
{C5ALochakSchneps2006}.}

\paragraph{Idea of the proof by finite characters.}
The arithmetic factorization extends the universal invariant quotient of
\(N\) by zero on \(H\). Every finite abelian character of \(G\)
then splits uniquely into the character determined by its arithmetic
restriction and the remaining character of \(B\). Finite abelian
quotients detect the whole profinite abelianization.

\begin{proof}[Proof by finite abelian characters]
\proofanchor{prop:aq-relative-abelianization-splitting:proof}
First \(B\) is a profinite abelian quotient. Put
\(C=\overline{\langle[G,N]\rangle}\). It is a closed normal
subgroup of \(G\) contained in \(N\). The quotient \(N/C\) is
central in \(G/C\), and it is abelian because
\([N,N]\subseteq[G,N]\).
The image of \(K\) in \(N/C\) is compact and hence closed.
Its inverse image is exactly \(D\), so \(D\) is closed and normal
in \(G\), contains \([N,N]\), and defines the stated abelian
quotient. The quotient map \(N\to B\) is invariant under all of
\(G\).

If \(nh=n'h'\), then
\(n'^{-1}n=h'h^{-1}\in K\), and hence \(nD=n'D\).
Thus the formula for \(q\) is well-defined. Since
\[
                 (nh)(n'h')=n(hn'h^{-1})hh',
\]
the invariance just proved makes \(q\) a homomorphism.
The multiplication map \(N\times H\to G\) is a continuous
surjection from a compact space to a Hausdorff space, and hence a quotient
map. The pullback of \(q\) along this map is the continuous map
\((n,h)\mapsto nD\), proving continuity of \(q\) without choosing
a continuous decomposition of an element of \(G\).
Its restrictions to \(N\) and \(H\) have the required values,
and they determine \(q\) uniquely by \(G=NH\).

The map \((\lambda,q)\) is onto: \(H\) realizes every element of
\(U\) with trivial second component, and \(N\) realizes every
element of \(B\) with trivial first component.
Because the target is abelian, this map factors through
\(G^{\mathrm{ab}}\).

Let \(E\) be any finite abelian group and
\(f:G\to E\) a continuous homomorphism, with additive notation in
\(E\). The restriction \(f|_H\) factors uniquely through
\(H^{\mathrm{ab}}\simeq U\), giving a continuous homomorphism
\(a:U\to E\).
The character \(f-a\lambda\) is zero on \(H\). Its restriction
to \(N\) kills \(K\) and \([G,N]\), and continuity makes it
kill their closed generated subgroup. It therefore induces a unique
continuous homomorphism \(b:B\to E\).
The factorization \(G=NH\) gives
\[
                             f=a\lambda+bq.
\]
Restriction to \(H\) and \(N\) proves uniqueness of \(a\) and
\(b\).

If the kernel of \(F:G^{\mathrm{ab}}\to U\times B\) were
nontrivial, some finite abelian quotient of \(G^{\mathrm{ab}}\)
would detect a nontrivial element of that kernel. Its composite with
\(G\to G^{\mathrm{ab}}\) must have the just-proved factorization
through \((\lambda,q)\), so it would kill that element instead.
This contradiction proves injectivity. Surjectivity was already proved;
the continuous bijection \(F\) is a homeomorphism by compactness.

Every construction uses the specified restrictions, quotients and
inclusions. In particular the homomorphism
\(H^{\mathrm{ab}}\to G^{\mathrm{ab}}\) induced by inclusion,
composed with \((\lambda_H^{\mathrm{ab}})^{-1}\), gives the
specified section of \(\lambda^{\mathrm{ab}}\). Thus canonicity
refers to the actual maps, rather than a choice of an unrelated abstract
isomorphism \(H^{\mathrm{ab}}\cong U\).
The kernel and isomorphism criterion in
\eqref{eq:aq-relative-abelianization-kernel} follow from the first
projection of \(U\times B\).

Taking \(E=\mathbb F_\ell\) in the unique character decomposition
proves \eqref{eq:aq-relative-abelianization-characters}, since first
cohomology with trivial action is the group of continuous homomorphisms.
If \(B\ne0\), some finite continuous quotient of \(B\) is a
nontrivial finite abelian group. It has a quotient of prime order, so
\(\operatorname{Hom}_{\mathrm{cts}}(B,\mathbb F_\ell)\ne0\)
for at least one prime \(\ell\). The converse is immediate.
This proves \eqref{eq:aq-relative-abelianization-prime-criterion}.
\end{proof}

\paragraph{Idea of the proof by an explicit inverse.}
The actual isomorphism \(H^{\mathrm{ab}}\simeq U\) places
\(K\) inside the closed commutator subgroup of \(H\). Therefore
the map \(N\to G^{\mathrm{ab}}\) descends through \(B\), while
arithmetic inclusion supplies a section from \(U\) directly into
\(G^{\mathrm{ab}}\). These two maps give an explicit inverse,
without a section from \(U\) to \(H\).

\begin{proof}[Alternative proof by an explicit inverse]
\proofanchor{prop:aq-relative-abelianization-splitting:proof-explicit-inverse}
Put \(C=\overline{\langle[G,N]\rangle}\). This is a closed normal
subgroup of \(G\) contained in \(N\), and conjugation by \(G\)
acts trivially on the abelian group \(N/C\).
The image of \(K\) in \(N/C\) is compact and closed. Its inverse
image is \(D\), which is therefore closed and normal in \(G\).
Thus \(B=N/D\) is profinite abelian.

For the definition of \(q\), a second decomposition \(nh=n'h'\)
gives
\[
                     n'^{-1}n=h'h^{-1}\in K\subseteq D.
\]
Hence \(nD=n'D\). For products, use
\[
                     (nh)(n'h')=n(hn'h^{-1})hh'.
\]
The elements \(hn'h^{-1}\) and \(n'\) have the same image in
\(B\), since their difference is a commutator in \([G,N]\).
Consequently \(q\) is a homomorphism, with its stated restrictions.
The continuous multiplication map \(N\times H\to G\) is a
surjection from a compact space to a Hausdorff space, hence a quotient
map. The composite with \(q\) is \((n,h)\mapsto nD\), which is
continuous; therefore \(q\) is continuous. It is onto because its
restriction to \(N\) is onto, and its two restrictions determine it
uniquely. No continuous choice of \(g=nh\) is needed.

Both \(U\) and \(B\) are abelian, so \(\lambda\) and \(q\)
annihilate \(C_G\) and induce the continuous map \(F\).
We construct its inverse explicitly.
The restriction \(\lambda|_H\) is onto, since
\(\lambda(nh)=\lambda(h)\). The assumed isomorphism
\(\lambda_H^{\mathrm{ab}}\) makes its kernel exactly \(C_H\).
In particular,
\[
                       K\subseteq C_H\subseteq C_G.
\]
Also \([G,N]\subseteq C_G\). Since \(C_G\) is closed, these
inclusions give \(D\subseteq C_G\).
The natural map \(N\to G^{\mathrm{ab}}\) therefore descends to a
continuous homomorphism
\[
 \beta_{\mathrm{ab}}:B\longrightarrow G^{\mathrm{ab}},
 \qquad \beta_{\mathrm{ab}}(nD)=nC_G.
\]
Continuity follows from the quotient topology of \(N/D\).
The map \(H^{\mathrm{ab}}\to G^{\mathrm{ab}}\) induced by
inclusion, composed with \((\lambda_H^{\mathrm{ab}})^{-1}\), gives
a continuous homomorphism
\[
                  \sigma_{\mathrm{ab}}:U\longrightarrow G^{\mathrm{ab}}.
\]
The inverse of \(\lambda_H^{\mathrm{ab}}\) is continuous by
hypothesis; equivalently, a continuous bijection between these compact
Hausdorff groups is a homeomorphism.

The four composite maps satisfy
\[
 \begin{gathered}
 \lambda^{\mathrm{ab}}\beta_{\mathrm{ab}}\text{ is trivial},\qquad
 q^{\mathrm{ab}}\beta_{\mathrm{ab}}=\operatorname{id}_B,\\
 \lambda^{\mathrm{ab}}\sigma_{\mathrm{ab}}=\operatorname{id}_U,\qquad
 q^{\mathrm{ab}}\sigma_{\mathrm{ab}}\text{ is trivial}.
 \end{gathered}
\]
The first identity uses \(N\subseteq\ker\lambda\), and the last
uses the trivial restriction of \(q\) to \(H\).
Using multiplicative notation in \(G^{\mathrm{ab}}\), define
\[
 J_{\mathrm{ab}}:U\times B\longrightarrow G^{\mathrm{ab}},
 \qquad J_{\mathrm{ab}}(u,b)=
              \sigma_{\mathrm{ab}}(u)\beta_{\mathrm{ab}}(b).
\]
It is a continuous homomorphism because \(G^{\mathrm{ab}}\) is
abelian. The four identities prove
\(FJ_{\mathrm{ab}}=\operatorname{id}_{U\times B}\).
Conversely every element of \(G^{\mathrm{ab}}\) is represented by
some \(nh\), and
\[
 \begin{gathered}
 F(nhC_G)=(\lambda(h),nD),\\
 J_{\mathrm{ab}}F(nhC_G)=hC_G\,nC_G=nhC_G.
 \end{gathered}
\]
Here \(\sigma_{\mathrm{ab}}(\lambda(h))=hC_G\) by definition
through \(H^{\mathrm{ab}}\); the final equality uses abelianization.
Thus \(J_{\mathrm{ab}}F=\operatorname{id}_{G^{\mathrm{ab}}}\).
This proves the topological isomorphism and its explicit inverse.

All the maps are determined by the specified quotients, inclusions and
\(\lambda\). The inverse of \(\lambda_H^{\mathrm{ab}}\) is
unique, proving the asserted canonicity.
The first projection of the displayed product gives the kernel and
isomorphism criterion. Restriction of characters to the two factors of
\(U\times B\) gives the direct-sum decomposition
\eqref{eq:aq-relative-abelianization-characters} for every prime.

Finally suppose \(B\ne0\). Some finite continuous quotient
\(E\) of \(B\) is nontrivial and abelian. Choose a maximal proper
subgroup \(E_0\) of \(E\). Then \(E/E_0\) is nontrivial, simple
and abelian, hence cyclic of prime order \(\ell\).
The composite \(B\to E\to E/E_0\), followed by an isomorphism
\(E/E_0\cong(\mathbb F_\ell,+)\), is a nonzero continuous
character. This proves the nontrivial direction of
\eqref{eq:aq-relative-abelianization-prime-criterion}; the other
direction is immediate. No finite generation is used, and vanishing for
a single fixed prime is not sufficient.
\end{proof}

\subsection{Application to the actual arithmetic subgroup}

Take the current
\[
 G=\widehat{\mathrm{GT}},\qquad H=H_{\mathbb Q},\qquad
 N=N_{\mathrm{ar}},\qquad U=\widehat{\mathbb Z}^{\times},
\]
with the actual multiplier \(\lambda\). The marked affine arithmetic
image of Theorem~\ref{thm:aq-arithmetic-affine-quotient} gives
\(G=N_{\mathrm{ar}}H_{\mathbb Q}\), and
\(N_{\mathrm{ar}}\subseteq\ker\lambda\).

We spell out the required arithmetic abelianization. Let
\[
 \Gamma_{\mathbb Q}=\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q),
 \qquad
 \mathbb Q^{\mathrm{cyc}}=\bigcup_m\mathbb Q(\zeta_m).
\]
Kronecker--Weber says that every finite abelian extension of
\(\mathbb Q\) is contained in a cyclotomic extension
\cite[Theorem I.4.16, pp.~49--50]{MilneCFT}.
Conversely finite cyclotomic extensions are abelian. Therefore
\(\mathbb Q^{\mathrm{ab}}=\mathbb Q^{\mathrm{cyc}}\), and the
usual Galois interpretation of abelianization gives
\[
 \begin{aligned}
 \Gamma_{\mathbb Q}^{\mathrm{ab}}
   &\simeq\operatorname{Gal}(\mathbb Q^{\mathrm{cyc}}/\mathbb Q)\\
   &\simeq\varprojlim_m(\mathbb Z/m)^{\times}
     =\widehat{\mathbb Z}^{\times}.
 \end{aligned}
\]
This is the actual cyclotomic character, obtained from the action on
roots of unity.

The fixed arithmetic map is a continuous surjection onto its actual image,
\[
 \iota:\Gamma_{\mathbb Q}\twoheadrightarrow H_{\mathbb Q},
 \qquad \lambda\circ\iota=\chi_{\mathrm{cyc}}.
\]
It induces a continuous surjection
\(\iota^{\mathrm{ab}}:\Gamma_{\mathbb Q}^{\mathrm{ab}}
\twoheadrightarrow H_{\mathbb Q}^{\mathrm{ab}}\).
The composite
\(\lambda_H^{\mathrm{ab}}\circ\iota^{\mathrm{ab}}
=\chi_{\mathrm{cyc}}^{\mathrm{ab}}\) is the preceding isomorphism.
Thus \(\iota^{\mathrm{ab}}\) is also injective: an element of its
kernel lies in the kernel of that composite. Consequently
\[
 \lambda_H^{\mathrm{ab}}:
 H_{\mathbb Q}^{\mathrm{ab}}\xrightarrow{\sim}
              \widehat{\mathbb Z}^{\times}
\]
is an isomorphism, topologically as well by compactness and the Hausdorff
property. This argument uses the map onto the actual image and its
cyclotomic compatibility; it adds no injectivity hypothesis on \(\iota\).
The Galois and inverse-limit passages are the stated application of
Kronecker--Weber; the theorem cited from Milne is not a theorem about
\(\widehat{\mathrm{GT}}\).

Proposition~\ref{prop:aq-relative-abelianization-splitting} now gives
\begin{equation}\label{eq:aq-actual-cyclotomic-abelianization}
 \begin{gathered}
 \widehat{\mathrm{GT}}^{\mathrm{ab}}
       \simeq\widehat{\mathbb Z}^{\times}\times B_{\mathrm{rel}},\\
 \ker\bigl(\lambda^{\mathrm{ab}}:
       \widehat{\mathrm{GT}}^{\mathrm{ab}}
         \longrightarrow\widehat{\mathbb Z}^{\times}\bigr)
       \simeq B_{\mathrm{rel}}.
 \end{gathered}
\end{equation}
The first projection is the actual cyclotomic map.

\subsection{The exact historical question}

Put \(M_{\mathrm{glob}}=\ker\lambda\) and retain
\(C_G=\overline{[G,G]}\) for the present full profinite group.
Since \(\lambda\) has abelian target, \([G,G]\subseteq\ker\lambda\).
The kernel is closed, so \(C_G\subseteq M_{\mathrm{glob}}\).
The definition of the induced map on \(G/C_G\) therefore gives
\[
 \ker(\lambda^{\mathrm{ab}})=M_{\mathrm{glob}}/C_G.
\]
Together with \eqref{eq:aq-actual-cyclotomic-abelianization}, this proves
\begin{equation}\label{eq:aq-lochak-schneps-abelianization-question}
 B_{\mathrm{rel}}\simeq
        M_{\mathrm{glob}}/\overline{[G,G]},\qquad
 B_{\mathrm{rel}}=0
       \Longleftrightarrow
 M_{\mathrm{glob}}=\overline{[G,G]}.
\end{equation}
The latter equality is exactly the assertion asked in Question 1.2 of
Lochak and Schneps \cite[\S1, Question 1.2, author PDF p.~5;
full-group and multiplier definitions on author PDF p.~3]
{C5ALochakSchneps2006}. This is a correspondence with their 2006
formulation for the full profinite group.

The present arguments establish the equivalence and retain the entire
relative quotient. They do not determine whether it vanishes.
By \eqref{eq:aq-relative-abelianization-prime-criterion}, vanishing is
also equivalent to the disappearance of the relative character space
for every prime coefficient. That criterion uses the abelian nature of
\(B_{\mathrm{rel}}\); it makes no corresponding claim for arbitrary
profinite groups without abelian prime-order quotients. Nor does the
historical correspondence assert the present-day status of the question.
\space
\section{All odd-prime compact-cover companions}
\label{sec:aq-all-odd-companions}

The actual companion of every odd-prime compact cyclic cover is the
corresponding divided Kummer character. We use the first-unit-layer, integral Fourier and odd deck-twist arguments of \cite[\S12]{C5AArithmeticQuotient2026}.
The proof below gives the finite-character calculation on the normalized
subgroup and the arithmetic comparison on the full multiplier kernel.
The stronger peripheral formulation retains integral duplication as an
explicit hypothesis. We also give two calculations of the diagonal
scalar and a separate cubic arithmetic calculation using four-torsion.

The use of compact-cover homology and beta functions has arithmetic precedents in Otsubo's Fermat-tower construction \cite[Theorem~6.1 and Sections~7--8, pp.~635--639]{C5AOtsubo2016}; Marin obtains a Kummer character from braid-representation rigidity \cite[Section~4, pp.~774--776]{C5AMarin2008}. Here the comparison concerns the specified integral quadratic companion on the full multiplier kernel.

Put
\[
 \begin{gathered}
 G=\widehat{\mathrm{GT}},\qquad H_{\mathbb Q}=\operatorname{im}(G_{\mathbb Q}\to G),\\
 M_{\mathrm{glob}}=\ker\lambda,\qquad H^{\mathrm{cyc}}=H_{\mathbb Q}\cap M_{\mathrm{glob}},\\
 N_{\mathrm{ar}}=\ker(\lambda,\rho_2),\qquad
 U=\widehat{\mathbb Z}^{\times}.
 \end{gathered}
\]
Theorem~\ref{thm:aq-arithmetic-affine-quotient} supplies the actual
factorizations
\[
 G=N_{\mathrm{ar}}H_{\mathbb Q},\qquad
 M_{\mathrm{glob}}=N_{\mathrm{ar}}H^{\mathrm{cyc}}.
\]
We use the fixed positive action
\[
 \Phi_g(x)=x^{\lambda(g)},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda(g)}f_g,
 \qquad f_g\in\widehat F',\qquad
 \widehat F=\widehat F(x,y).
\]
Here \(\widehat F'\) denotes the closed commutator subgroup.
The coordinate \(\rho_{p,2}\) uses the positive-root normalization
\eqref{eq:aq-kummer-positive-root-normalization}; its comparison with the
inverse-word convention is fixed by the all-integer Kummer formula and
the change of variables
\cite[Section~2.2, p.~100]{C5AFurusho2003}
\cite[author p.~7, immediately after (2.1)]{NS2000}.
For a positive peripheral automorphism with word \(f\), write
\(\ell_{p,2}(f)\) for its actual two-adic Schreier coefficient and
\(\rho_{p,2}^{I}(f)=-\ell_{p,2}(f)\) for the historical signed
convention. The halves will be shown integral before their signs are
compared modulo two. The full profinite coordinate, rather than only
its two-adic component, is used when it is an exponent of an odd root.

For an odd prime \(p\), set
\[
 R_p=\mathbb Z_2[T]/(1+T+\cdots+T^{p-1}),\qquad \bar T=T^{-1}.
\]
The normalizer character \(\chi_b\) and the actual compact-cover
companion \(\widetilde\psi_p\) are those of
Proposition~\ref{prop:aq-two-adic-normalizer-classes}.
The quadratic character of a rational two-adic unit is
\(b(u)=(u-1)/2\pmod2\).
All homomorphisms, cochains, and cohomology below are continuous;
cohomological coefficients are the trivial module \(\mathbb F_2\).

\begin{theorem}[The all-prime companion comparison]
\leavevmode\label{thm:aq-all-odd-companion-equality}
For every odd prime \(p\), the actual compact-cover companion and
actual Kummer coordinate satisfy
\begin{equation}\label{eq:aq-all-odd-companion-on-m}
 \widetilde\psi_p(g)=\frac{\rho_{p,2}(g)}2\pmod2
 \qquad(g\in M_{\mathrm{glob}}).
\end{equation}
The half-coordinate is integral on all of \(M_{\mathrm{glob}}\),
and the equality is one of continuous \(G\)-invariant characters.
It holds in particular on \(N_{\mathrm{ar}}\).

More generally, let \(\phi\) be a continuous standard positive peripheral
automorphism of \(\widehat F\), of the form
\[
 \phi(x)=x,\qquad\phi(y)=f^{-1}yf,\qquad f\in\widehat F',
\]
preserving \(xy\) up to conjugacy. Suppose that it satisfies
\(f(x,y)f(y,x)=1\) and integral Anderson duplication
\begin{equation}\label{eq:aq-companion-conditional-duplication}
 B_f(T,T)=T^{2\rho_2^I(f)}B_f(-1,T)
\end{equation}
at the actual finite characters in each \(R_p\), where
\(B_f(U,V)=1+(V-1)D_yf(U,V)\). Then
\begin{equation}\label{eq:aq-companion-conditional-equality}
 \widetilde\psi_p(\phi)
 =\frac{\rho_{p,2}^{I}(f)}2\pmod2
 =\frac{\ell_{p,2}(f)}2\pmod2
 \qquad(p\text{ odd}).
\end{equation}
Both halves in this formula are integral. Duplication is a hypothesis
of this additional domain; it is not inferred for a larger gentle group.
\end{theorem}
\sourcecredit{The sources for this section are \citet[\S12]{C5AArithmeticQuotient2026};
\citet[Theorem~6.1 and Sections~7--8, pp.~635--639]{C5AOtsubo2016};
\citet[Section~4, pp.~774--776]{C5AMarin2008};
\citet[Section~2.2, p.~100]{C5AFurusho2003};
\citet[author p.~7, immediately after (2.1)]{NS2000}. The local argument gives the stated consequence.}

\begin{lemma}[The first principal-unit layer]
\leavevmode\label{lem:aq-companion-first-layer}
Let \(s\geq1\), and let \(O\) be unramified of degree \(2s\) over \(\mathbb Z_2\),
with arithmetic Frobenius \(\sigma\), involution
\(\bar z=\sigma^s(z)\), and norm-one group
\(T_s=\{z\in O^\times:z\bar z=1\}\).
For \(z\in T_s\), unit Hilbert 90 gives
\(z=\sigma(v)/v\), and the companion is
\(\beta_s(z)=b(v\bar v)\). The unit \(v\bar v\) is rational;
changing \(v\) changes it by a square, so this formula is well-defined.
On the first principal-unit layer,
\begin{equation}\label{eq:aq-companion-first-layer-even}
 \beta_s(z)=\operatorname{Tr}_{\mathbb F_{2^s}/\mathbb F_2}
          \left(\frac{z-1}{2}\bmod2\right)
 \qquad(z\in T_s\cap(1+2O)).
\end{equation}
For an unramified extension \(O/\mathbb Z_2\) of odd degree \(d\),
\begin{equation}\label{eq:aq-companion-first-layer-odd}
 b\bigl(N_{O/\mathbb Z_2}(z)\bigr)
 =\operatorname{Tr}_{\mathbb F_{2^d}/\mathbb F_2}
          \left(\frac{z-1}{2}\bmod2\right)
 \qquad(z\in1+2O).
\end{equation}
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Corollary~II.1.23, p.~67]{MilneCFT}.
The component results used here are Lemma~\ref{lem:aq-two-norm-one-coinvariants}, with their source credits.}

\noindent\textit{Proof idea.}
A unit Hilbert--90 lift converts the norm-one companion into a rational
norm. Its first coefficient is a telescoping Frobenius trace; the paired
case follows by expanding the ordinary norm modulo four.

\begin{proof}
\proofanchor{lem:aq-companion-first-layer:proof}
The norm of \(z\in T_s\) from the fraction field of \(O\) to
\(\mathbb Q_2\) is one, because its conjugates pair as
\(z\bar z\). Hilbert 90 gives \(z=\sigma(v)/v\)
\cite[Corollary~II.1.23, p.~67]{MilneCFT}.
Multiplication of \(v\) by a rational power of two makes it a unit.
Moreover,
\[
 \sigma(v\bar v)=z\bar z\,v\bar v=v\bar v,
\]
so \(v\bar v\in\mathbb Z_2^\times\). Another lift differs
from \(v\) by an element of \(\mathbb Z_2^\times\), and its
relative norm differs by the square of that element.
This is the companion of
Lemma~\ref{lem:aq-two-norm-one-coinvariants}.

If \(z\equiv1\pmod2\), the residue of \(v\) is fixed by
Frobenius and is nonzero, hence is one. Write \(v=1+2w\) and
\(q=(z-1)/2\bmod2\). The norm-one condition gives
\(q=\bar q\), so \(q\in\mathbb F_{2^s}\), and
\[
 q=\sigma(w)-w,\qquad
 b(v\bar v)=w+\sigma^s(w)
 =\sum_{j=0}^{s-1}\sigma^j(q)
 =\operatorname{Tr}_{\mathbb F_{2^s}/\mathbb F_2}(q).
\]
All entries in this displayed calculation are residues modulo two.
This proves \eqref{eq:aq-companion-first-layer-even}.
In odd degree, multiplication of all Frobenius conjugates gives
\[
 N_{O/\mathbb Z_2}(1+2w)
 \equiv1+2\operatorname{Tr}_{\mathbb F_{2^d}/\mathbb F_2}(w)
 \pmod4,
\]
which proves \eqref{eq:aq-companion-first-layer-odd}.
\end{proof}

\begin{lemma}[Integral cyclic Fourier comparison]
\leavevmode\label{lem:aq-cyclic-kummer-fourier}
Let \(p\) be an odd prime, and let \(\phi\) be a continuous standard positive
peripheral automorphism with \(\phi(x)=x\),
\(\phi(y)=f^{-1}yf\), \(f\in\widehat F'\), preserving
\(xy\) up to conjugacy. Use the commutator convention
\([x,y]=xyx^{-1}y^{-1}\). Write
\([f]=R_f(X,Y)[x,y]\) in the coefficient-two Alexander module,
and define its finite cyclic specialization by
\[
 C_{p,f}(X)=(X-1)R_f(X,1)=\sum_{j=0}^{p-1}c_jX^j
 \quad\text{in }\mathbb Z_2[C_p].
\]
Equivalently, \(C_{p,f}\) records the actual Schreier coefficients
of \(f\) in the degree-\(p\) cyclic \(x\)-cover. Then
\begin{equation}\label{eq:aq-companion-cyclic-coefficients}
 \begin{gathered}
 C_{p,f}(1)=0,\qquad C_{p,f}(X^{-1})=C_{p,f}(X),\\
 \ell_{p,2}(f)=c_0,\qquad\rho_{p,2}^I(f)=-c_0.
 \end{gathered}
\end{equation}
For one representative from each reciprocal pair of nontrivial
\(p\)-th roots in an unramified splitting ring, put
\[
 S_{p,f}=\sum_{\zeta\in\mathcal S}C_{p,f}(\zeta).
\]
This lies in \(\mathbb Z_2\), independently of the representatives,
and
\begin{equation}\label{eq:aq-companion-integral-fourier}
 p c_0=2S_{p,f},\qquad
 \frac{\ell_{p,2}(f)}2=\frac{S_{p,f}}p,
 \qquad \frac{\rho_{p,2}^{I}(f)}2=-\frac{S_{p,f}}p.
\end{equation}
In particular the halves are integral. For \(g\in M_{\mathrm{glob}}\)
with the fixed positive convention, \(\ell_{p,2}(f_g)=\rho_{p,2}(g)\);
on \(N_{\mathrm{ar}}\) this gives the normalized Fourier formula.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Sections~1--2, pp.~549--552]{C5AFox1953};
\citet[Lemma~1.5, author p.~6]{NS2000};
\citet[Theorem~8.1, (50), author pp.~30--32]{C5AEnriquez2007};
\citet[Lemmas~4.1--4.2, pp.~105--106]{C5AFurusho2003};
\citet[Theorem~2.2 and Corollary~2.3, pp.~1--3]{C5AConradGaussJacobi};
\citet[Remark~II.1.35(a)--(b), p.~72; Section~II.4, pp.~87--88]{MilneCFT};
\citet[Theorem~I.4.16, pp.~49--50]{MilneCFT}.
The component results used here are Lemma~\ref{lem:aq-cyclic-cover-symmetry}, with their source credits.}

\noindent\textit{Proof idea.}
The peripheral boundary determines the symmetry of the integral cyclic
coefficients by separate class-two commutator coordinates. Fourier
inversion then extracts the constant coefficient, with reciprocal pairs
accounting for the factor two.

\begin{proof}
\proofanchor{lem:aq-cyclic-kummer-fourier:proof}
Use the cyclic cover subgroup
\(P_p=\ker(\widehat F\to C_p)\), with free profinite basis
\[
 X_0=x^p,\qquad Y_j=x^jyx^{-j}\quad(0\leq j<p).
\]
The class of \([x,y]\) in its two-adic abelianization is
\([Y_1]-[Y_0]\). Conjugation by \(x\) shifts the indices and
conjugation by \(y\) is trivial. Thus the finite specialization
\((X-1)R_f(X,1)\) is exactly
\[
 [f]=\sum_{j=0}^{p-1}c_j[Y_j].
\]
There is no \(X_0\)-coordinate because the total \(x\)-exponent
is zero. The total \(y\)-exponent gives \(\sum_jc_j=0\).
The Schreier definition gives \(c_0=\ell_{p,2}(f)\), with
\(\rho_{p,2}^I(f)=-c_0\).

For completeness, here is the full boundary calculation behind
Lemma~\ref{lem:aq-cyclic-cover-symmetry}. Put \(f_i=x^ifx^{-i}\).
Then \(\phi(Y_i)=f_i^{-1}Y_if_i\), and
\( [f_i]=\sum_jc_{j-i}[Y_j]\), with indices modulo \(p\).
The boundary word
\[
 Y_0Y_1\cdots Y_{p-1}X_0=(yx)^p
\]
is preserved up to conjugacy. Its conjugator may be moved into \(P_p\)
by multiplying it by a power of \(yx\), which centralizes the boundary
word and has generating image in \(C_p\).

Work in each finite class-two quotient of the free pro-two completion
of \(P_p\), retaining the separate commutator coordinates modulo
\(2^a\). These quotients are obtained by taking abelian generator
coordinates modulo \(2^a\) and the central coordinates in their
exterior square modulo \(2^a\), with the usual ordered collection law.
Write the conjugator's abelian coordinates as
\(d[X_0]+\sum_i d_i[Y_i]\). The action changes each
\([X_0,Y_i]\)-coefficient by zero, because every \(f_i\) has
zero \(X_0\)-coordinate. Boundary conjugation changes it by
\(d_i-d\), so \(d_i=d\) for all \(i\). Its changes in the
\([Y_i,Y_j]\)-coordinates consequently vanish. The action's
corresponding change is \(c_{j-i}-c_{i-j}\), hence
\(c_{j-i}=c_{i-j}\pmod{2^a}\). This holds for every \(a\),
so \(c_j=c_{-j}\) integrally. In particular, the same argument
retains the modulo-four boundary coefficients when \(a=2\).

In an unramified splitting ring, the finite Fourier identity is
\[
 p c_0=\sum_{\zeta^p=1}C_{p,f}(\zeta)=2S_{p,f}.
\]
Indeed, the sum of \(\zeta^j\) over all \(p\)-th roots is zero
for \(j\not\equiv0\pmod p\) and is \(p\) for \(j=0\).
The trivial-root contribution vanishes and reciprocal symmetry pairs
the other terms. This symmetry also makes the sum independent of the
chosen representatives. Frobenius permutes the reciprocal pairs, so
\(S_{p,f}\) is an integral rational two-adic number.
Since \(p\) is odd, \eqref{eq:aq-companion-integral-fourier} follows.
The comparison of \(\ell_{p,2}\) with the actual Kummer coordinate
is the fixed normalization of Section~\ref{sec:aq-general-kummer}.
\end{proof}

\noindent\textit{Proof idea for the theorem.}
On \(N_{\mathrm{ar}}\), two complete diagonal calculations and
the distribution identities place the actual compact scalar in its
first principal-unit layer. The two lemmas identify its companion with
the half-Kummer coordinate. An explicit half-Kummer extension then gives
the same arithmetic restriction, and the actual arithmetic factorization
finishes the full multiplier kernel. In the conditional domain, the
assumed duplication gives the first-layer reduction directly.

\begin{proof}[Proof of Theorem~\ref{thm:aq-all-odd-companion-equality} on full GT]
\proofanchor{thm:aq-all-odd-companion-equality:proof}
\par\medskip\noindent\textit{Finite characters and the actual compact scalar.}\quad
\proofanchor{thm:aq-all-odd-companion-equality:proof-finite-characters}
Fix an odd prime \(p\), and put
\[
 R_p=\mathbb Z_2[T]/(1+T+\cdots+T^{p-1}),\qquad \bar T=T^{-1}.
\]
This is a finite étale algebra. The compact cover with monodromies
\((1,1,-2)\) has homology free of rank one over \(R_p\).
On \(M_{\mathrm{glob}}\), the actual homology action is multiplication by
\(z_g\in R_p^\times\), with \(z_g\bar z_g=1\), by
Lemma~\ref{lem:aq-cyclic-cover-similitudes}. The character
\(\widetilde\psi_p\) is the canonical \(\chi_b\) of this
normalizer, applied to \(z_g\).

The discrete product, inverse, and chain rules are the classical Fox
calculus \cite[Sections~1--2, pp.~549--552]{C5AFox1953}.
We realize the required continuous evaluations through finite groups.
For units \(U,V\) in \(R_p/2^aR_p\), the finite semidirect
product
\[
 (R_p/2^aR_p)^2\rtimes\langle U,V\rangle
\]
receives the free profinite group by
\(x\mapsto(e_x,U)\), \(y\mapsto(e_y,V)\).
The additive coordinates give its continuous evaluated Fox derivatives.
Product, inverse and substitution rules hold on words and then by
continuity. Compatible reduction defines the derivatives in \(R_p\).
The construction with three additive coordinates treats three free
generators. It applies to every tuple used below, built from \(T\)
and \(-1\); no odd-order root is substituted into a formal pro-two
power series.

For \(f=f_g\), write the two evaluated derivatives as
\(a_f(U,V)\), \(b_f(U,V)\), and define
\[
 B_f(U,V)=1+(V-1)b_f(U,V).
\]
The trivial abelianization of \(f\) gives
\[
 (U-1)a_f(U,V)+(V-1)b_f(U,V)=0.
\]
The two-cycle relation gives
\(a_f(U,V)=-b_f(V,U)\). Therefore
\[
 B_f(U,V)=1-(U-1)a_f(U,V)=B_f(V,U).
\]

For any nonzero residues \(i,j,i+j\pmod p\), consider the cover
with \(x\mapsto T^i\), \(y\mapsto T^j\); set
\(U=T^i\), \(V=T^j\). The nontrivial deck summand of its
covering-chain boundary is \((v,w)\mapsto(U-1)v+(V-1)w\).
Both coefficients are units, and its kernel is generated by
\((-(V-1),U-1)\). The marked action on \(M_{\mathrm{glob}}\) has Fox matrix
\[
 \begin{pmatrix}1&(V-1)a_f(U,V)\\0&B_f(U,V)\end{pmatrix}.
\]
The fundamental identity shows that this matrix multiplies the kernel
generator by \(B_f(U,V)\). All three peripheral fillings vanish
on the nontrivial deck summand: each has a nontrivial monodromy of order
\(p\), so its sum of translates is zero. Taking this summand is exact
because \(p\) is a two-adic unit. Thus \(B_f(U,V)\) is precisely
the compact-cover scalar. In particular,
\[
 z_g=B_f(T,T).
\]

\par\medskip\noindent\textit{First diagonal calculation: differentiating the three-cycle.}\quad
\proofanchor{thm:aq-all-odd-companion-equality:proof-diagonal-derivative}
At multiplier one the positive hexagon gives
\[
 f(x,y)f(z,x)f(y,z)=1,\qquad z=(xy)^{-1},
\]
with the convention of \cite[Lemma~1.5, author p.~6]{NS2000}.
Differentiate with respect to \(y\) and evaluate \(x=y=T\).
The derivative of \(z=y^{-1}x^{-1}\) is \(-y^{-1}\), and
each of the three factors has character value one. The chain rule gives
\[
 b_f(T,T)-T^{-1}a_f(T^{-2},T)
       +a_f(T,T^{-2})-T^{-1}b_f(T,T^{-2})=0.
\]
The two-cycle identity \(a_f(U,V)=-b_f(V,U)\) cancels the
terms with coefficient \(T^{-1}\), leaving
\[
 b_f(T,T)=b_f(T^{-2},T).
\]
Multiplication by \(T-1\), followed by symmetry of \(B_f\), gives
\begin{equation}\label{eq:aq-companion-diagonal-transport}
 B_f(T,T)=B_f(T^{-2},T)=B_f(T,T^{-2}).
\end{equation}
This calculation uses only the finite-character derivatives already
constructed, and no division by a character difference.

\par\medskip\noindent\textit{Second diagonal calculation: cyclic transport of compact covers.}\quad
\proofanchor{thm:aq-all-odd-companion-equality:proof-diagonal-covers}
We prove the same diagonal identity by an actual isomorphism of covers. Put \(z=(xy)^{-1}\), and let
\(\sigma\) be the automorphism
\[
 \sigma(x)=y,\qquad \sigma(y)=z,\qquad \sigma(z)=x.
\]
It has order three. Write
\[
 A=f(x,y),\qquad B=f(z,x)=\sigma^2(f),\qquad
 C=f(y,z)=\sigma(f).
\]
The two positive hexagon formulas at multiplier one, recorded before
Theorem~\ref{thm:aq-all-kummer-parity}, are
\[
 ABC=1,\qquad Ax^{-1}Bz^{-1}Cy^{-1}=1.
\]
Substituting \(C=B^{-1}A^{-1}\) into the second gives
\[
 \Phi_g(xy)=xA^{-1}yA=B(xy)B^{-1},
 \qquad \Phi_g(z)=BzB^{-1}.
\]
Since \(\sigma(B)=f\), evaluation on the two free generators gives
the exact identity
\[
 \sigma\Phi_g\sigma^{-1}=\operatorname{Ad}_f\circ\Phi_g,
 \qquad \operatorname{Ad}_f(v)=fvf^{-1}.
\]
Indeed its value on \(x\) is \(fxf^{-1}\), and on \(y\) it is
\(y=f\Phi_g(y)f^{-1}\).

If \(\chi(x)=U\), \(\chi(y)=V\), then
\(\chi\sigma\) takes the values \((V,(UV)^{-1})\).
The automorphism \(\sigma\) identifies these two cover subgroups,
permutes their peripheral fillings, and intertwines the same deck action.
The word \(f\) lies in every such subgroup because it is a commutator
word. Hence \(\operatorname{Ad}_f\) acts trivially on the compact
abelian homology of the target cover. The displayed identity therefore
intertwines the two scalar actions through an invertible \(R_p\)-linear
map. Their scalars are equal:
\[
 B_f(U,V)=B_f\bigl(V,(UV)^{-1}\bigr).
\]
All three monodromies are nontrivial for the pairs required here, since
\(p\) is odd. In particular, for every \(g\in M_{\mathrm{glob}}\),
\[
 B_f(T,T)=B_f(T,T^{-2}).
\]
The two diagonal calculations therefore give the same scalar identity
by different arguments.

\par\medskip\noindent\textit{Distribution on the zero-coordinate subgroup.}\quad
\proofanchor{thm:aq-all-odd-companion-equality:proof-distribution}
Let \(g=n\in N_{\mathrm{ar}}\). In the index-two subgroup write
\[
 W=xyx^{-1},\qquad X=x^2,\qquad Y=y,
 \qquad f=F(W,X,Y).
\]
The zero total exponents and \(\rho_2(n)=0\) show that \(F\)
has trivial abelianization. The canonical full profinite Enriquez
distribution theorem \cite[Theorem~8.1, (50), author pp.~30--32]{C5AEnriquez2007} gives
\[
 f(x,y)=F(xyx^{-1},x^2,y)=F(1,x,y).
\]
The modular consequence
Corollary~\ref{cor:iv-zero-coordinate-modular} and the canonical
Furusho word identities \cite[Lemmas~4.1--4.2, pp.~105--106]{C5AFurusho2003} give, with \(Z=(WXY)^{-1}\),
\[
 F(W,X,Y)F(X^{-1}W^{-1}Y^{-1},Y,X)=1,
\]
\[
 F(W,X,Y)F(Z,W,X)F(Y,Z,W)F(X,Y,Z)=1.
\]
All three identities are used on the zero-coordinate subgroup.

For the three derivatives \(a,b,c\) of \(F\), the fundamental
and two-factor identities give
\[
 (W-1)a+(X-1)b+(Y-1)c=0,
\]
\[
 \begin{aligned}
 a(W,X,Y)&=X^{-1}W^{-1}a(Z,Y,X),\\
 b(W,X,Y)&=X^{-1}a(Z,Y,X)-c(Z,Y,X),\\
 c(W,X,Y)&=Za(Z,Y,X)-b(Z,Y,X).
 \end{aligned}
\]
The last minus sign is fixed by the inverse-word derivative, as in
\eqref{eq:aq-cubic-fox-correction}. Put
\[
 P=(1,T,T^{-2}),\quad Q=(T,1,T),\quad
 R=(T^{-2},T,1),\quad S=(T,T^{-2},T).
\]
The three formulas imply
\[
 a_R=Ta_Q,\qquad b_R=T^{-1}a_Q-c_Q,
 \qquad c_P=Ta_S-b_S.
\]
The derivative in \(W\) of the four-factor identity at \(Q\) is
\[
 a_Q+b_R+c_S-T^{-2}(a_R+b_S+c_P)=0.
\]
Substitution yields \(c_S-T^{-1}a_S=c_Q-a_Q\).
The fundamental identity at \(S\) consequently gives
\[
 (T^{-2}-1)c_P=(T-1)(c_Q-a_Q).
\]
The two expressions for \(f\) in the distribution identity give
\[
 \begin{aligned}
 b_f(U,V)&=U a(V,U^2,V)+c(V,U^2,V)\\
        &=c(1,U,V).
 \end{aligned}
\]
Thus \(b_f(-1,T)=c_Q-a_Q\), \(b_f(T,T^{-2})=c_P\), and
\[
 B_f(T,T^{-2})=B_f(-1,T).
\]
Combining this with \eqref{eq:aq-companion-diagonal-transport} and two-cycle symmetry,
\[
 \begin{aligned}
 z_n&=B_f(T,T)=B_f(T,T^{-2})=B_f(-1,T)=B_f(T,-1)\\
    &=1-2b_f(T,-1)\equiv1-2b_f(T,1)\pmod{4R_p}.
 \end{aligned}
\]
The congruence uses equality of the finite derivative constructions
modulo two, where \(-1=1\). In particular \(z_n\in1+2R_p\).

\par\medskip\noindent\textit{The normalizer traces and integral Fourier coefficient.}\quad
\proofanchor{thm:aq-all-odd-companion-equality:proof-trace-sum}
Put \(d=\operatorname{ord}_p(2)\). If \(d=2s\), every
Frobenius orbit in the nontrivial deck algebra is self-paired; its factor
is an unramified ring of degree \(2s\), and the involution is
\(\sigma^s\). The actual companion on that norm-one factor is
\(\beta_s\). If \(d\) is odd, factors occur in reciprocal pairs;
on one leg of a pair, the actual companion is
\(b\circ N_{O/\mathbb Z_2}\).
These are the two cases of
Proposition~\ref{prop:aq-two-adic-normalizer-classes}.

For any norm-one \(z\equiv1+2q\pmod4\), its residue \(q\)
is fixed by inversion, because \(z\bar z=1\pmod4\) gives
\(q+\bar q=0\). Lemma~\ref{lem:aq-companion-first-layer}
therefore computes the actual companion on every factor.
Let \(t\in\overline{\mathbb F}_2\) be a primitive \(p\)-th
root, and let \(J\) contain one representative from each pair
\(\{a,-a\}\subset\mathbb F_p^\times\). The even-degree trace
sums over half of a self-paired Frobenius orbit; the odd-degree trace
sums over one member of a pair of orbits. Thus
\begin{equation}\label{eq:aq-companion-trace-sum}
 \chi_b(z)=\sum_{a\in J}q(t^a)\quad\text{in }\mathbb F_2.
\end{equation}
Inversion invariance makes this independent of representatives, and
Frobenius permutes the inverse pairs, so it lies in \(\mathbb F_2\).
It is a sum of representatives, not division by two in characteristic two.

For \(f=f_n\), let \(C_{p,f}\) and \(c_j\) be those of
Lemma~\ref{lem:aq-cyclic-kummer-fourier}. The finite derivative at
\((T,1)\) is additive on the cyclic cover subgroup, is zero on
\(X_0\), and takes \(Y_j\) to \(T^j\). Consequently
\[
 \begin{gathered}
 b_f(T,1)=C_{p,f}(T)
 =c_0+\sum_{j=1}^{(p-1)/2}c_j(T^j+T^{-j}),\\
 c_0+2\sum_{j=1}^{(p-1)/2}c_j=0.
 \end{gathered}
\]
The first-layer residue of \(z_n\equiv1-2C_{p,f}(T)\pmod4\)
is \(C_{p,f}(T)\bmod2\). In particular, using the integral
reciprocal sum of the Fourier lemma gives
\[
 \chi_b(z_n)=S_{p,f}\pmod2
 =\frac{S_{p,f}}p\pmod2
 =\frac{c_0}2\pmod2.
\]
Here the middle equality uses that \(p\) is odd, and the final
integral division is justified by
\eqref{eq:aq-companion-integral-fourier}. Equivalently, one can evaluate
the residue sum term by term: the even constant coefficient disappears,
and for every nonzero \(j\),
\[
 \sum_{a\in J}(t^{aj}+t^{-aj})
 =\sum_{a\in\mathbb F_p^\times}t^{aj}=-1=1\quad\text{in characteristic two}.
\]
Thus \(\chi_b(z_n)=\sum_{j=1}^{(p-1)/2}c_j=c_0/2\pmod2\).
Since \(c_0=\rho_{p,2}(n)\), this proves
\begin{equation}\label{eq:aq-all-odd-companion-on-n}
 \widetilde\psi_p(n)=\rho_{p,2}(n)/2\pmod2
 \qquad(n\in N_{\mathrm{ar}}).
\end{equation}

\par\medskip\noindent\textit{Arithmetic transgression and matching.}\quad
\proofanchor{thm:aq-all-odd-companion-equality:proof-arithmetic-transgression}
Theorem~\ref{thm:aq-all-kummer-parity} and the crossed law
\eqref{eq:aq-kummer-general-cocycle} give the actual character
\[
 k_p(g)=\rho_{p,2}(g)/2\pmod2\qquad(g\in M_{\mathrm{glob}}).
\]
It is a continuous \(G\)-invariant homomorphism by integral parity
and the crossed law. Put
\[
 b(u)=(u_2-1)/2\pmod2,\qquad B_p=(p-1)/2\pmod2.
\]
Here \(c_p\) is the quadratic character of \(\mathbb F_p^\times\),
and \(\delta_p\) is the cyclic extension class used by the normalizer.
To fix the arithmetic sign, let \(\eta\) be the quadratic character
of \(\mathbb F_p^\times\), let \(\zeta_p\) be a primitive root,
extend \(\eta(0)=0\), and put \(\tau_p=\sum_{a\in\mathbb F_p}\eta(a)\zeta_p^a\).
The classical quadratic Gauss identity is
\[
 \tau_p^2=\eta(-1)p=(-1)^{B_p}p
\]
\cite[Theorem~2.2 and Corollary~2.3, pp.~1--3]{C5AConradGaussJacobi}.
An arithmetic element of cyclotomic value \(u\) sends \(\tau_p\)
to \(\eta(u_p)\tau_p\), by the change of index in this finite sum.
Thus \(c_p\) is the character of \(\sqrt{p^*}\), where
\(p^*=(-1)^{B_p}p\). The character of \(i\) is \(b\), so
\(\epsilon_p=c_p+B_pb\) is the character of \(\sqrt p\).
When \(i\) is fixed the two square-root characters agree; this is
the arithmetic normalization used here.

The central extension
\[
 E_p=\{(u,a)\in U\times\mathbb Z/4:
                    a\bmod2=\epsilon_p(u)\},
 \qquad (u,a)(v,a')=(uv,a+u_2a')
\]
has kernel \(j\mapsto(1,2j)\). The actual crossed homomorphism
\(g\mapsto(\lambda(g),\rho_{p,2}(g)\bmod4)\) induces
\(k_p\) on \(M_{\mathrm{glob}}\), so this extension is its central pushout.
For the binary lift \(e(u)\in\{0,1\}\) of \(\epsilon_p(u)\),
the continuous section has factor set
\[
 \frac{e(u)+u_2e(v)-e(uv)}2\pmod2
       =\epsilon_p(u)\epsilon_p(v)+b(u)\epsilon_p(v).
\]
Consequently its cohomology class is
\[
 \epsilon_p^2+b\epsilon_p=c_p^2+bc_p.
\]
If \(p\equiv3\pmod4\), the two-primary cyclic factor has order
two, and \(c_p^2=\delta_p\). If \(p\equiv1\pmod4\), that
factor has order divisible by four; \(c_p\) lifts to a homomorphism
to \(\mathbb Z/4\). If \(r:U\to\mathbb Z/4\) is such a lift
and \(e\) is the binary lift of \(c_p\), put
\(t=(r-e)/2\pmod2\). The homomorphism law for \(r\) gives
\(c_p(u)c_p(v)=t(u)+t(v)-t(uv)\), so the binary-carry cocycle
is a coboundary.
Thus in both cases \(c_p^2=B_p\delta_p\), and
\[
 \operatorname{tr}(k_p)=bc_p+B_p\delta_p.
\]
This is the actual normalizer transgression of
\(\widetilde\psi_p\). On \(H_{\mathbb Q}\cap M_{\mathrm{glob}}\trianglelefteq H_{\mathbb Q}\),
arithmetic transgression is injective: by the continuous five-term sequence
\cite[Remark~II.1.35(a)--(b), p.~72; Section~II.4, pp.~87--88]{MilneCFT},
its kernel consists of restrictions of quadratic characters of \(H_{\mathbb Q}\),
and Kronecker--Weber makes every
such character factor through \(\lambda:H_{\mathbb Q}\to U\)
\cite[Theorem~I.4.16, pp.~49--50]{MilneCFT}.
Hence
\[
 \widetilde\psi_p(h)=k_p(h)\qquad(h\in H_{\mathbb Q}\cap M_{\mathrm{glob}}).
\]
For \(g\in M_{\mathrm{glob}}=N_{\mathrm{ar}}(H_{\mathbb Q}\cap M_{\mathrm{glob}})\), write \(g=nh\).
Both characters are homomorphisms, so \eqref{eq:aq-all-odd-companion-on-n} and this arithmetic
equality give
\[
 \widetilde\psi_p(g)=\widetilde\psi_p(n)+\widetilde\psi_p(h)
                   =k_p(n)+k_p(h)=k_p(g).
\]
The prime \(p\) was arbitrary, proving \eqref{eq:aq-all-odd-companion-on-m}.
\end{proof}

\noindent\textit{Proof idea for the conditional domain.}
The assumed duplication changes the compact scalar by an odd-order deck
unit, which every quadratic character kills. The remaining scalar has
exactly the first-layer residue measured by the integral Fourier lemma.

\begin{proof}[Proof on the conditional positive peripheral domain]
\proofanchor{thm:aq-all-odd-companion-equality:proof-conditional}
The finite-character compact-cover construction above applies to this positive
peripheral automorphism. It preserves the three peripheral fillings and
has multiplier one. The latter follows from the peripheral-presentation
proof of Lemma~\ref{lem:aq-cyclic-cover-similitudes}: each peripheral
power is carried to a conjugate of itself, so the projected class-two
surface relation preserves the integral alternating bivector. No
membership in \(G\) is used in that multiplier calculation.
The actual scalar is therefore \(z=B_f(T,T)\), with \(z\bar z=1\).

By the assumed duplication put
\[
 z^\circ=T^{-2\rho_2^I}z=B_f(-1,T).
\]
The deck unit \(T^{2\rho_2^I}\) has order dividing the odd prime
\(p\), is an isometry, and is killed by the quadratic companion.
Thus \(z^\circ\bar z^\circ=1\) and
\(\chi_b(z)=\chi_b(z^\circ)\).
Two-cycle symmetry and the finite reduction argument give
\[
 z^\circ=B_f(T,-1)=1-2b_f(T,-1)
                   \equiv1-2b_f(T,1)\pmod{4R_p}.
\]

The positive peripheral cyclic-cover symmetry applies directly to
\(\phi\). Write its actual two-adic Schreier coefficients as
\(c_j\), so \(c_0=\ell_{p,2}(f)\),
\(c_j=c_{-j}\), and \(\sum_jc_j=0\). Consequently
\[
 c_0=-2\sum_{j=1}^{(p-1)/2}c_j,
 \qquad b_f(T,1)=\sum_{j=0}^{p-1}c_jT^j.
\]
In particular \(c_0\) and \(-c_0=\rho_{p,2}^I\) are even.
Lemma~\ref{lem:aq-companion-first-layer} and the trace formula
\eqref{eq:aq-companion-trace-sum}, followed by
Lemma~\ref{lem:aq-cyclic-kummer-fourier}, apply to \(z^\circ\). They give
\[
 \widetilde\psi_p(\phi)=\chi_b(z^\circ)
       =\sum_{j=1}^{(p-1)/2}c_j\pmod2
       =c_0/2\pmod2=\rho_{p,2}^I/2\pmod2.
\]
The sign convention disappears only after the integral division by two
and reduction modulo two. This proves the stated conditional extension.
\end{proof}

\noindent\textit{Alternative arithmetic idea for the prime three.}
The compact cubic cover becomes the elliptic curve \(y^2=x^3+1\)
after an odd-order twist. Over the cyclotomic field, its four-torsion is
controlled by adjoining \(\sqrt[4]{3}\); the sign of that action is
the cubic companion. This replaces the arithmetic transgression step
for \(p=3\), while the normalized-subgroup calculation stays the same.

\begin{proof}[The cubic four-torsion arithmetic calculation]
\proofanchor{thm:aq-all-odd-companion-equality:proof-cubic-four-torsion}
Put \(O=\mathbb Z_2[\omega]\), with \(\omega^2+\omega+1=0\).
On its norm-one group, the actual cubic companion is \(\beta_1\).
Lemma~\ref{lem:aq-two-norm-one-coinvariants} gives
\[
 \beta_1(-1)=1,\qquad
 \beta_1\bigm|_{\{z\bar z=1\}\cap(1+4O)}=0.
\]
It also kills the subgroup of order three. Write
\(k(h)=\rho_{3,2}(h)/2\pmod2\).
Let \(K_{\mathrm{cyc}}=\mathbb Q^{\mathrm{ab}}\).
Kronecker--Weber identifies it with the cyclotomic extension
\cite[Theorem~I.4.16, pp.~49--50]{MilneCFT}.
An arithmetic preimage of \(h\in H^{\mathrm{cyc}}\) therefore
fixes \(K_{\mathrm{cyc}}\). We compute with that preimage; the
actual cover action and Kummer coordinate already factor through \(H_{\mathbb Q}\),
so no additional injectivity of the arithmetic map is needed.

The compact cover with monodromies \((1,1,-2)\) has the model
\[
 C:\ w^3=z(z-1).
\]
The substitutions \(X=4w\), \(Y=4(2z-1)\) give
\(Y^2=X^3+16\). If \(r^3=4\), the scaling
\(X=r^2x\), \(Y=r^3y\) gives
\[
 E:\ y^2=x^3+1.
\]
An arithmetic element fixing \(K_{\mathrm{cyc}}\) changes \(r\)
by a power of \(\omega\). The discrepancy between the two
isomorphisms is therefore an automorphism of order dividing three.
The character \(\beta_1\) kills it. A change of lifted basepoint in
the actual marked cover contributes either an inner homology-trivial
action or a deck transformation, which \(\beta_1\) also kills.
Since the arithmetic element fixes \(\omega\) and has multiplier one,
its action on \(T_2(E)\) is \(O\)-linear with norm-one scalar.
Thus the actual compact-cover character has the same value as
\(\beta_1\) applied to this arithmetic scalar.

The roots of \(x^3+1\) are
\(e_0=-1\), \(e_1=-\omega\), \(e_2=-\omega^2\), all in
\(K_{\mathrm{cyc}}\). Put
\[
 a^2=e_0-e_1,\qquad b^2=e_0-e_2.
\]
Direct substitution shows that
\[
 P=(e_0+ab,\ ab(a+b))
\]
lies on the curve. At this point the derivative of the cubic is
\(2ab(a+b)^2\), so the tangent slope is \(a+b\).
The tangent meets the curve again at \((e_0,0)\), hence
\(2P=(e_0,0)\). Changing the signs of \(a,b\) gives four distinct
halves: \(ab\ne0\), and \(a+b\ne0\) because the roots are
distinct. Repeating the calculation at the other two roots gives all
twelve points of order four. Together with \(E[2]\), these are
all sixteen points of \(E[4]\).

Every difference of roots is \(\omega-1\) times a root of unity;
all such multipliers have square roots in \(K_{\mathrm{cyc}}\).
The common field of these square roots is therefore
\(K_{\mathrm{cyc}}(\sqrt{\omega-1})\). Since
\[
 (\omega-1)^2=-3\omega,
\]
choose \(\zeta\in K_{\mathrm{cyc}}\) with \(\zeta^4=-\omega\).
Then \(\sqrt{\omega-1}/\zeta\) is a fourth root of three, proving
\[
 K_{\mathrm{cyc}}(\sqrt{\omega-1})
       =K_{\mathrm{cyc}}(\sqrt[4]{3}).
\]
An automorphism fixing this square root fixes every displayed half-point.
One negating it negates both \(a\) and \(b\): its action fixes
the half-point's \(x\)-coordinate and negates its \(y\)-coordinate.
Its action on all of \(E[4]\) is therefore scalar minus one.
If the quadratic extension is trivial, the corresponding sign character
is zero; the same calculation applies.

The positive-root normalization identifies this scalar as
\( (-1)^{\rho_{3,2}(h)/2}\). The coordinate is even on
\(H^{\mathrm{cyc}}\); reversing the original signed Kummer convention
does not change its half modulo two. The norm-one scalar of the actual
Tate-module action is congruent to this sign modulo four. Using the
values of \(\beta_1\), and the harmless order-three twist already
accounted for, gives
\begin{equation}\label{eq:aq-all-companion-cubic-arithmetic}
 \widetilde\psi_3(h)=\rho_{3,2}(h)/2\pmod2=k(h)
 \qquad(h\in H^{\mathrm{cyc}}).
\end{equation}

Together with \eqref{eq:aq-all-odd-companion-on-n} at \(p=3\)
and \(M_{\mathrm{glob}}=N_{\mathrm{ar}}H^{\mathrm{cyc}}\), this
also proves the cubic case of the theorem by the four-torsion method.
\end{proof}

\paragraph{Scope.}
The comparison uses the actual compact-cover normalizer and the actual
Kummer coordinates on the full multiplier kernel. It does not assert
the separate marked identity \(\xi_{2,3}=\tau+\psi_3\), identify any
larger gentle-group action without its stated hypotheses, or impose
\(B_{\mathrm{rel}}=0\).
\space
\chapter{Harmonic and cubic frames}
\label{ch:harmonic-cubic-frames}
\section{The harmonic character and two geometric lifts}
\label{sec:aq-harmonic-two-geometric-lifts}

The odd-prime companion comparison identifies the coefficient-two
compact-cover character with the divided Kummer coordinate. The harmonic
degree-four cover supplies another geometric lift of the same arithmetic
class. Their difference is a precisely defined relative character, whose
vanishing remains a separate question. We use a finite normalizer method and give the actual cover, its marking, the complete extension cocycle and the continuous normalized extension.

The arithmetic harmonic equations of Tsunogai and Nakamura compare
Galois actions using the harmonic four-punctured line and a double cover
\cite[Section~1, Theorems~1--2, pp.~198--200; Section~2, p.~201]{C5ATsunogaiNakamura2002};
here the marked degree-four compact cover is constructed explicitly and
its transgression for \(\widehat{\mathrm{GT}}\) is computed, while the
relative character's vanishing remains a separate question.

Write
\[
 \begin{gathered}
 G=\widehat{\mathrm{GT}},\qquad H_{\mathbb Q}=\operatorname{im}(G_{\mathbb Q}\to G),\\
 M_{\mathrm{glob}}=\ker\lambda,\qquad N_{\mathrm{ar}}=\ker(\lambda,\rho_2),\\
 K_{\mathrm{ar}}=N_{\mathrm{ar}}\cap H_{\mathbb Q},\qquad
 A=G/N_{\mathrm{ar}}=H_{\mathbb Q}/K_{\mathrm{ar}}.
 \end{gathered}
\]
The last identification and \(G=N_{\mathrm{ar}}H_{\mathbb Q}\)
are the actual arithmetic factorization of
Theorem~\ref{thm:aq-arithmetic-affine-quotient}.
The positive marked action is
\[
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g,\qquad f_g\in\widehat F',
\]
including positive peripheral preservation at \(z=(xy)^{-1}\).
We retain the marked convention used in
Section~\ref{sec:aq-quadratic-arithmetic-lifting} and
\cite[Lemma~1.5, author p.~6]{NS2000}.

For an odd prime \(p\), let \(c_p\) be the quadratic character of
\(\mathbb F_p^\times\), and let \(\delta_p\) be the nonsplit
central-extension class of its cyclic two-primary factor. Put
\[
 b(g)=\frac{\lambda_{g,2}-1}{2}\pmod2,\qquad
 B_p=\frac{p-1}{2}\pmod2.
\]
Their classes on \(A\) are pulled back through its multiplier map;
products of degree-one classes denote cup products.
All homomorphisms and cohomology are continuous, with trivial coefficients
\(\mathbb F_2\), as in
\cite[Proposition~II.4.2 and footnote~6, pp.~87--88]{MilneCFT}.

Choose \(i^2=-1\) in \(\overline{\mathbb F}_p\), write
\(\epsilon_p=\chi_{-4}(p)=\left(\frac{-1}{p}\right)\), and set \(h_p=(p-\epsilon_p)/2\).
The harmonic character is defined on \(N_{\mathrm{ar}}\) by
\begin{equation}\label{eq:aq-harmonic-actual-definition}
 (-1)^{\vartheta_{p,4}(g)}
       =B_{g,p}(i,-1)^{h_p}.
\end{equation}
Here \(B_{g,p}\) is the actual finite-character Fox--Alexander scalar
of compact homology modulo \(p\) of the degree-four cyclic cover with
monodromies \((1,2,1)\). The proof identifies that scalar directly.
The other character is
\(\widetilde\psi_p|_{N_{\mathrm{ar}}}\), obtained at coefficient two
from the degree-\(p\) compact cover. By
Theorem~\ref{thm:aq-all-odd-companion-equality}, it equals
\(\rho_{p,2}/2\pmod2\). The historical convention
\(\rho^I_{p,2}=-\rho_{p,2}\) gives the same half modulo two, after
integrality is established.

\begin{proposition}[The harmonic comparison of two geometric lifts]
\leavevmode\label{prop:aq-harmonic-two-geometric-lifts}
For every odd prime \(p\), the actual harmonic character
\(\vartheta_{p,4}:N_{\mathrm{ar}}\to\mathbb F_2\) is continuous
and \(G\)-invariant, and its transgression is
\begin{equation}\label{eq:aq-harmonic-transgression}
 \operatorname{tr}_{G/N_{\mathrm{ar}}}(\vartheta_{p,4})
       =e_{b,c_p}=bc_p+B_p\delta_p
       \quad\text{in }H^2(A,\mathbb F_2).
\end{equation}
Consequently the harmonic relative difference is exactly
\begin{equation}\label{eq:aq-harmonic-two-lift-difference}
 \Xi_{p,4}
   =\vartheta_{p,4}-\Bigl(\frac{\rho_{p,2}}2\bmod2\Bigr)
   =\vartheta_{p,4}-\widetilde\psi_p|_{N_{\mathrm{ar}}}.
\end{equation}
It vanishes on \(K_{\mathrm{ar}}\) and has a unique continuous
extension \(\widehat\Xi_{p,4}:G\to\mathbb F_2\) which is zero
on \(H_{\mathbb Q}\). The extension is zero on full GT if and only if
the two specified geometric lifts agree on \(N_{\mathrm{ar}}\).
No vanishing or nonvanishing of this difference is asserted.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Theorem~I.4.16, pp.~49--50]{MilneCFT}.
The component results used here are Theorem~\ref{thm:aq-all-odd-companion-equality}, Proposition~\ref{prop:aq-two-adic-normalizer-classes}, with their source credits.}

\noindent\textit{Proof idea.}
The actual degree-four cover gives a rank-one module over the quadratic
étale algebra at \(p\), with a determinant and a deck-involution
coordinate. The corresponding finite normalizer extension has an
explicit section whose power and commutator terms give exactly
\(bc_p+B_p\delta_p\). Arithmetic transgression then identifies the
restrictions of the two lifts; factorization through
\(N_{\mathrm{ar}}H_{\mathbb Q}\) supplies the unique continuous
extension of their difference.

\begin{proof}
\proofanchor{prop:aq-harmonic-two-geometric-lifts:proof}
\par\medskip\noindent\textit{The actual degree-four compact representation.}\quad
\proofanchor{prop:aq-harmonic-two-geometric-lifts:proof-compact-cover}

Let \(W_4\) be the kernel of the map from \(\widehat F(x,y)\) to
\(\mathbb Z/4\) sending \(x\) to \(1\) and \(y\) to \(2\).
The Schreier representatives \(1,x,x^2,x^3\) give the free basis
\[
 \begin{gathered}
 X=x^4,\qquad Y_0=yx^{-2},\qquad Y_1=xyx^{-3},\\
 Y_2=x^2y,\qquad Y_3=x^3yx^{-1}.
 \end{gathered}
\]
The four peripheral classes can be represented by
\[
 X,\quad Y_0Y_2=y^2,\quad Y_1Y_3=xy^2x^{-1},\quad
 z^4=(Y_1XY_0Y_3Y_2)^{-1}.
\]
The last identity follows by direct multiplication, since
\((xy)^4=Y_1XY_0Y_3Y_2\).

Filling the first three peripheral classes sets
\(X=1\), \(Y_2=Y_0^{-1}\), and \(Y_3=Y_1^{-1}\), leaving
the free group on \(a=Y_0\) and \(d=Y_1\). In this quotient the
remaining peripheral class is
\[
 z^4=(dad^{-1}a^{-1})^{-1}=[a,d].
\]
Filling it gives the compact torus group. Its homology modulo \(p\) is
\(V_{p,4}=\mathbb F_p[a]\oplus\mathbb F_p[d]\).
Conjugation by \(x\) sends \(a\) to \(d\) and sends \(d\) to
\(Y_2X^{-1}\). Thus the actual deck matrix is
\[
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad J^2=-I.
\]
In particular \(V_{p,4}\) is free of rank one over the étale algebra
\(R_{p,4}=\mathbb F_p[\iota]/(\iota^2+1)\), with \(\iota\) acting as \(J\).

The marked action preserves \(W_4\), since it multiplies its cyclic
quotient by \(\lambda_g\bmod4\). It permutes the two peripheral
classes over \(y\), preserves the unique classes over \(x\) and
\(z\), and sends each to a conjugate of its
\(\lambda_g\)-th power. The conjugator for \(z^4\) can be moved into
\(W_4\) by multiplying by a power of \(z\): its deck label generates
\(\mathbb Z/4\), and that multiplication centralizes \(z^4\).
The corresponding assertion for \(x^4\) is immediate, and the two
\(y\)-classes are exactly the two possible covering conjugacy classes.
Consequently it preserves both the compact
quotient and the quotient filling only the first three classes above.
In the latter free group, it sends \([a,d]\) to a conjugate of
\([a,d]^{\lambda_g}\). Comparison in the free class-two pro-\(p\)
quotient shows that the determinant on \(V_{p,4}\) is
\(\lambda_g\bmod p\): the commutator coefficient of an induced
linear map is its determinant. This proves the exact multiplier directly for the degree-four cover.

Writing \(L_g\) for the resulting actual matrix, we have
\[
 L_gJL_g^{-1}=J^{\lambda_g\bmod4},\qquad
 \det L_g=\lambda_g\bmod p.
\]
All representations here are continuous because they act on finite
homology quotients of the marked profinite group.

\par\medskip\noindent\textit{The actual harmonic scalar.}\quad
\proofanchor{prop:aq-harmonic-two-geometric-lifts:proof-marked-scalar}

For \(g\in N_{\mathrm{ar}}\), the multiplier is one, so \(L_g\) commutes with
\(J\), has determinant one, and is multiplication by an element
\(q_g\) of
\[
 T_{p,4}=\{q\in R_{p,4}^\times:q\bar q=1\},\qquad \bar\iota=-\iota.
\]
To check the marking, use the finite-character derivative construction in
Theorem~\ref{thm:aq-all-odd-companion-equality}. Evaluate the derivatives of \(f_g\)
at \(x\mapsto i\), \(y\mapsto-1\), and write them as
\(a_f,b_f\). They satisfy
\[
 (i-1)a_f-2b_f=0.
\]
The chain boundary is the row \((i-1,-2)\), whose kernel is generated
by \((2,i-1)\). The marked automorphism acts by
\[
 \begin{pmatrix}1&-2a_f\\0&1-2b_f\end{pmatrix}.
\]
Applying it to that generator gives the same generator multiplied by
\(1-2b_f\). The primitive fourth-root summand is exactly the compact
homology just computed. Equivalently, the two coordinates of the lifted
word \(Y_0\) are \((-1-i,1)\), a unit multiple of the kernel
generator. It follows that the actual scalar is
\[
 q_g(i)=B_{g,p}(i,-1)=1-2b_f(i,-1).
\]
This is the finite-character normalized Fox--Alexander value in
\eqref{eq:aq-harmonic-actual-definition}. No formal power series is specialized without a
finite-character interpretation.

Put \(\epsilon=\chi_{-4}(p)\). If \(\epsilon=1\), the split
torus is \(\{(t,t^{-1}):t\in\mathbb F_p^\times\}\), cyclic of order
\(p-1\). If \(\epsilon=-1\), it is the norm kernel in
\(\mathbb F_{p^2}^\times\), cyclic of order \(p+1\).
Thus \(T_{p,4}\) is cyclic of order \(n=p-\epsilon\), with
\(4\mid n\). Its unique nontrivial quadratic character is
\[
 \eta:T_{p,4}\longrightarrow\{\pm1\},\qquad q\longmapsto q^{n/2},
\]
with either embedding of the split algebra used when necessary. The other
embedding replaces the value by its inverse and hence gives the same
sign. Thus \(\vartheta_{p,4}\) is exactly the additive version of
\(\eta\circ q_g\). Its kernel on the ambient torus is \(T_{p,4}^2\).
No surjectivity of the actual image of \(N_{\mathrm{ar}}\) onto \(T_{p,4}\) is claimed.

\par\medskip\noindent\textit{The finite normalizer extension.}\quad
\proofanchor{prop:aq-harmonic-two-geometric-lifts:proof-normalizer}

Let \(\jmath\) act on \(R_{p,4}\) by \(q\mapsto\bar q\). It has determinant
\(-1\). The normalizer of \(\langle J\rangle\) in
\(\operatorname{GL}(V_{p,4})\) is
\[
 E_{p,4}=R_{p,4}^\times\rtimes\langle \jmath\rangle.
\]
Indeed, its centralizer is \(R_{p,4}^\times\), and any matrix sending
\(J\) to \(J^{-1}\) becomes a centralizer element after composition
with \(\jmath\). The map
\[
 \pi:E_{p,4}\longrightarrow Q_{p,4}=\mathbb F_p^\times\times\mathbb Z/2,
 \qquad q\jmath^e\longmapsto((-1)^e q\bar q,e)
\]
is onto, because the norm of the étale quadratic algebra is onto.
Its kernel is \(T_{p,4}\). Conjugation by \(\jmath\) inverts elements of
\(T_{p,4}\), so \(\eta\) is \(E_{p,4}\)-invariant. Hence
\[
 1\longrightarrow T_{p,4}/T_{p,4}^2\longrightarrow E_{p,4}/T_{p,4}^2
 \longrightarrow Q_{p,4}\longrightarrow1
\]
is a central extension with kernel \(\mathbb F_2\).

For the actual representation, its quotient map is
\[
 G\longrightarrow Q_{p,4},\qquad
 g\longmapsto(\lambda_g\bmod p,b(g)).
\]
It factors through \(A\). By the actual matrix lift, the transgression
of \(\vartheta_{p,4}\) is the pullback of this central extension.
This naturality assertion does not require surjectivity from \(N_{\mathrm{ar}}\) onto
the torus. Explicitly, the pushout of \(G\to A\) by its character
maps to the pulled-back extension by \([e,g]\mapsto(k^e[L_g],gN_{\mathrm{ar}})\),
where \(k\) is the nontrivial element of \(T_{p,4}/T_{p,4}^2\) and \([L_g]\)
is the matrix class in \(E_{p,4}/T_{p,4}^2\).
This is an isomorphism: it is the identity on the two-element kernel
and on \(A\), and every element over a chosen coset is obtained by
adjusting that kernel coordinate.

\par\medskip\noindent\textit{The complete section cocycle and its two splitting cases.}\quad
\proofanchor{prop:aq-harmonic-two-geometric-lifts:proof-section-cocycle}

Put \(m=p-1\), choose a generator \(u\) of \(\mathbb F_p^\times\),
and write \(k\) for the nontrivial element of \(T_{p,4}/T_{p,4}^2\).
For lifts \(X\) of \((u,0)\) and \(Y\) of \((1,1)\), the relations
\[
 X^m=k^\alpha,\qquad Y^2=k^\gamma,\qquad
 YX=k^\beta XY
\]
give extension class
\[
 \alpha\delta_p+\gamma b^2+\beta bc_p.
\]
For clarity, the section \((u^j,e)\mapsto X^jY^e\), with
\(0\le j<m\) and \(e\in\{0,1\}\), has the cocycle
\[
 \alpha\left\lfloor\frac{j+j'}m\right\rfloor
 +\beta e j'+\gamma ee'\pmod2.
\]
The first term is the nonsplit cyclic extension of the even-order cyclic
group; its odd-primary part splits, so it is exactly the canonical
\(\delta_p\). The middle term is \(bc_p\), since
\(c_p(u^{j'})=j'\bmod2\).

Suppose first that \(p\equiv1\pmod4\). Then
\(R_{p,4}=\mathbb F_p\times\mathbb F_p\), with the factors interchanged
by \(\jmath\). Choose
\[
 X=(u,1),\qquad Y=(-1,1)\jmath.
\]
Their quotient images are the required ones. We have \(X^m=1\).
Moreover \(Y^2=(-1,-1)\) is the torus element with first coordinate
\(-1=u^{m/2}\); since \(m/2\) is even, its class in \(T_{p,4}/T_{p,4}^2\)
is trivial. Finally
\[
 YXY^{-1}X^{-1}=(u^{-1},u)
\]
is a generator modulo torus squares. Thus
\((\alpha,\gamma,\beta)=(0,0,1)\), and the class is \(bc_p\).

Suppose next that \(p\equiv3\pmod4\). Then
\(R_{p,4}=\mathbb F_{p^2}\), with \(\jmath(q)=q^p\). Choose a generator
\(w\) of \(R_{p,4}^\times\), and take \(u=w^{p+1}\), which generates
\(\mathbb F_p^\times\). Choose
\[
 X=w,\qquad Y=w^{m/2}\jmath.
\]
The norm of \(w^{m/2}\) is \(-1\), so \(Y\) again maps to
\((1,1)\). Now \(w^m\) generates \(T_{p,4}\), so \(X^m=k\) in
the central quotient. Also
\[
 Y^2=w^{m(p+1)/2}=(w^m)^{(p+1)/2},\qquad
 YXY^{-1}X^{-1}=w^{p-1}=w^m.
\]
The exponent \((p+1)/2\) is even. Consequently
\((\alpha,\gamma,\beta)=(1,0,1)\), and the class is
\(\delta_p+bc_p\).

Both cases therefore give, exactly,
\[
 [E_{p,4}/T_{p,4}^2]=bc_p+\frac{p-1}{2}\delta_p.
\]
In particular there is no extra \(b^2\) term. Its absence follows from
the squares of the actual determinant-one lifts \(Y\), rather than
from an informal comparison of two normalizers.
Pullback to \(A\) proves the asserted transgression.

\par\medskip\noindent\textit{Arithmetic restriction and the continuous relative extension.}\quad
\proofanchor{prop:aq-harmonic-two-geometric-lifts:proof-relative-extension}
Proposition~\ref{prop:aq-two-adic-normalizer-classes} gives the same
transgression for \(\widetilde\psi_p|_{N_{\mathrm{ar}}}\), and
Theorem~\ref{thm:aq-all-odd-companion-equality} identifies that character
with \(\rho_{p,2}/2\pmod2\). Therefore
\[
 \Xi_{p,4}=\vartheta_{p,4}
                  -\widetilde\psi_p|_{N_{\mathrm{ar}}}
\]
is a continuous \(G\)-invariant character with zero transgression on
\(A\). Invariance of the harmonic character follows directly because
the normalizer acts trivially on \(T_{p,4}/T_{p,4}^2\). Invariance
of the half-Kummer character follows from the crossed law and the
oddness of the cyclotomic multiplier.

We spell out the arithmetic injectivity used in
Section~\ref{sec:aq-quadratic-arithmetic-lifting}.
Every continuous quadratic character of \(H_{\mathbb Q}\), pulled
back to \(G_{\mathbb Q}\), cuts out a finite abelian extension of
\(\mathbb Q\). Kronecker--Weber places it in a cyclotomic extension
\cite[Theorem~I.4.16, pp.~49--50]{MilneCFT}.
Thus that character factors through
\(\lambda:H_{\mathbb Q}\to\widehat{\mathbb Z}^{\times}\)
and is zero on \(K_{\mathrm{ar}}\). The kernel of transgression
for \(K_{\mathrm{ar}}\trianglelefteq H_{\mathbb Q}\) consists of
restrictions of such ambient characters. Equivalently, two splittings
of the pulled-back central extension differ by an ambient character.
Hence
\[
 H^1(K_{\mathrm{ar}},\mathbb F_2)^{H_{\mathbb Q}}
       \longrightarrow H^2(A,\mathbb F_2)
\]
is injective. Naturality and the equality of the two transgression
classes give \(\Xi_{p,4}|_{K_{\mathrm{ar}}}=0\).

For \(g=nh\), with \(n\in N_{\mathrm{ar}}\) and
\(h\in H_{\mathbb Q}\), define
\[
 \widehat\Xi_{p,4}(nh)=\Xi_{p,4}(n).
\]
If \(nh=n'h'\), then
\(n'^{-1}n=h'h^{-1}\in K_{\mathrm{ar}}\), so the definition is
independent of the factorization. For a product,
\[
 (nh)(n'h')=n(hn'h^{-1})hh',
\]
and invariance gives
\(\Xi_{p,4}(n(hn'h^{-1}))=\Xi_{p,4}(n)+\Xi_{p,4}(n')\).
Thus the extension is a homomorphism. It is continuous because the
multiplication map from the compact space
\(N_{\mathrm{ar}}\times H_{\mathbb Q}\) onto the Hausdorff space
\(G\) is a quotient map, and the continuous defining function is
constant on its fibers. It is zero on \(H_{\mathbb Q}\); this
normalization makes it unique since \(G=N_{\mathrm{ar}}H_{\mathbb Q}\).

Finally,
\[
 \widehat\Xi_{p,4}=0
 \quad\Longleftrightarrow\quad
 \Xi_{p,4}|_{N_{\mathrm{ar}}}=0
 \quad\Longleftrightarrow\quad
 \vartheta_{p,4}=\widetilde\psi_p|_{N_{\mathrm{ar}}}.
\]
This is the claimed comparison of the two specified geometric lifts.
Equal transgressions establish their arithmetic agreement and permit the
relative character; they do not force that relative character to vanish.
\end{proof}

\paragraph{The remaining compatibility.}
The undecided equality is equivalently
\[
 B_{g,p}(i,-1)^{(p-\chi_{-4}(p))/2}
       =(-1)^{\rho_{p,2}(g)/2}
       \qquad(g\in N_{\mathrm{ar}}).
\]
The left side uses coefficient \(p\) and the degree-four cover; the
right side uses coefficient two and the degree-\(p\) cover.
The proposition decides their common transgression and the precise
relative extension. It does not decide a further restriction to a
deeper subgroup, a tame harmonic square test, or the vanishing of
\(B_{\mathrm{rel}}\).
\space
\section{The harmonic frame and one integral Gaussian marking}
\label{sec:aq-harmonic-integral-marking}

The corrected harmonic frame and the scalar of the marked degree-four
cover agree in one integral basis, simultaneously for every normalized
GT element and every coefficient prime. The comparison uses the
regular-cover normalizer theorem of Maclachlan and Harvey
\cite[Theorem~10, Lemma~11 and Corollary~12, pp.~508--509]{IVMH1975}
and the finite-subgroup and centralizer theorem of Boggi and Zalesskii
\cite[Theorem~A, p.~3; Section~6.1, pp.~15--16]{IVBZFinite2024},
together with the normalized five-point action proved in
Chapter~\ref{ch:h17-modular-reduction}.
The arithmetic harmonic equations of Tsunogai and Nakamura provide
the geometric precedent: they compare the Galois actions attached to
the harmonic punctured line and its double covering
\cite[Section~1, Theorems~1--2, pp.~198--200; Section~2, p.~201]{C5ATsunogaiNakamura2002}.
Here an explicit six-point diagram and its integral linking coordinates
establish the comparison on the full subgroup
\(N_{\mathrm{ar}}=\ker(\lambda,\rho_2)\).
The proof below supplies the common marking by ordinary forgetting maps.

Keep \(G,H_{\mathbb Q},N_{\mathrm{ar}},K_{\mathrm{ar}}\) and
\(D_{\mathrm{rad}}\) as defined in the preceding sections. Put
\[
 \begin{gathered}
 B_3=\langle u,v\mid uvu=vuv\rangle,
 \qquad x=u^2,\quad y=v^2,\quad s=uvu,\quad c=(uv)^3,\\
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
 \end{gathered}
\]
Let \(\widetilde q:\widehat B_3\to
\operatorname{SL}_2(\widehat{\mathbb Z})\) send \(u,v\) to \(U,L\),
and let \(q\) be its restriction to the designated pure free subgroup
\(\widehat F(x,y)\). Thus \(\widetilde q(c)=-I\).
The frame \(\beta_g\) is the unique pure conjugator of the modular
involution. We use the normalization of
Section~\ref{sec:aq-normalized-GF1}:
\[
 \Phi_g(s)=\beta_gs\beta_g^{-1}
 \quad\text{modulo the braid centre},\qquad
 f_g(x,y)=\beta_g(y,x)\beta_g(x,y)^{-1}.
\]
For \(g\in N_{\mathrm{ar}}\), its pure abelianization is zero by
Corollary~\ref{cor:h17-schreier-frame-under-IV} and the frame calculation
in that section.
Every evaluation of \(\beta_g\) below uses this word in \(u^2,v^2\),
with its specified signed lift. In particular, no lift from a
projective matrix is chosen at a coefficient prime.

\begin{lemma}[The normalized modular action]
\label{lem:aq-harmonic-modular-normalization}
For \(g\in N_{\mathrm{ar}}\),
\[
 \widetilde q\Phi_g=\widetilde q.
\]
The upper triangular intertwiner with diagonal entries
\((\lambda_g,1)\) is therefore \(I\) on this subgroup, and the
corrected harmonic frame is
\[
 W_g=q(\beta_g)^{-1}.
\]
\end{lemma}
\sourcecredit{The component results used here are Corollary~\ref{cor:iv-zero-coordinate-modular}, with their source credits.}

\begin{proof}
\proofanchor{lem:aq-harmonic-modular-normalization:proof}
Fix a coefficient prime \(\ell\), and write
\(F=f_g(U^2,L^2)\). Corollary~\ref{cor:iv-zero-coordinate-modular},
applied by \(X\mapsto U\), \(Y\mapsto L^2\) in
\(\operatorname{PSL}_2(\mathbb Z_\ell)\), gives
\[
 f_g(U,L^4)=F\quad\text{projectively},
 \qquad (UL^2)^2=-I.
\]
Set \(E=\operatorname{diag}(1,2)\). Conjugation by \(E\) sends
\((U^2,L^2)\) to \((U,L^4)\). It is an isomorphism between their
compact generated subgroups in \(\operatorname{GL}_2(\mathbb Q_\ell)\),
so profinite word evaluation commutes with it. Consequently
\(EFE^{-1}=\pm F\). The negative sign forces both diagonal entries
to be zero and both off-diagonal entries to be killed by \(3\),
in characteristic zero. It would give \(F=0\), contradicting
\(\det F=1\). The positive sign makes \(F\) diagonal, say
\(F=\operatorname{diag}(t,t^{-1})\).

The braid relation between \(U\) and
\(F^{-1}LF=\left(\begin{smallmatrix}1&0\\-t^2&1\end{smallmatrix}\right)\)
then gives \(t^2(t^2-1)=0\), so \(t^2=1\).
Thus \(F^{-1}LF=L\), which proves the asserted equality of actions
at every \(\ell\). The use of \(\mathbb Q_2\) in this calculation
only detects a matrix equality; it does not replace the integral
homology lattice by a rational eigenspace.

For clarity, the intertwiner normalization itself is determined by
the braid action. At multiplier one write its second generator as
\(V=\left(\begin{smallmatrix}a&b\\d&2-a\end{smallmatrix}\right)\).
The braid identity gives \(d(1+d)=0\).
If \(d=0\), the trace and determinant imply \(a=1\), and \(U,V\)
would commute. This is impossible because the action is an
automorphism and the images of \(U,L\) generate
\(\operatorname{SL}_2(\mathbb Z_\ell)\): upper and lower elementary
matrices and elimination over the local ring verify this generation.
Hence \(d=-1\), \(b=(a-1)^2\), and the unique intertwiner with
diagonal entries \((1,1)\) is
\(\left(\begin{smallmatrix}1&1-a\\0&1\end{smallmatrix}\right)\).
For \(V=L\) this is \(I\). The normalized definition
\(W_g=q(\beta_g)^{-1}D_g\) now gives the stated formula.
\end{proof}

Write \(\widehat O_4=\widehat{\mathbb Z}[i]\), where \(i^2=-1\).
For the positive marked action
\(\Phi_g(x)=x\), \(\Phi_g(y)=f_g^{-1}yf_g\), define
\[
 \nu_{4,g}=B_g^{\mathrm{ad}}(i,-1)=1-2D_yf_g(i,-1).
\]
The derivative is evaluated in finite group-ring quotients and then
by inverse limit. It is the actual finite-character scalar of the
compact cover in Proposition~\ref{prop:aq-harmonic-two-geometric-lifts}.

\begin{theorem}[A single integral marking of the harmonic frame]
\leavevmode\label{thm:aq-harmonic-integral-marking}
The single integral algebra identification
\[
 \widehat{\mathbb Z}[S]\longrightarrow\widehat O_4,
 \qquad S\longmapsto i,
\]
sends \(W_g\) to \(\nu_{4,g}\) for every
\(g\in N_{\mathrm{ar}}\). Equivalently,
\begin{equation}\label{eq:aq-harmonic-integral-identity}
 q(\beta_g)^{-1}=\nu_{4,g}(S).
\end{equation}
The same integral basis works for every \(g\) and every coefficient
prime, including \(2\). Replacing \(i\) by \(-i\) conjugates all
values simultaneously.

For an odd prime \(p\), put \(\epsilon_p=\chi_{-4}(p)\).
The harmonic residue square test on \(D_{\mathrm{rad}}\), and in
fact on \(N_{\mathrm{ar}}\), is precisely
\begin{equation}\label{eq:aq-harmonic-norm-one-square-test}
 B_{g,p}^{\mathrm{ad}}(i,-1)^{(p-\epsilon_p)/2}=1.
\end{equation}
The square is taken in the norm-one torus. Either primitive fourth
root gives the same test.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Lemma~1.5, author p.~6]{NS2000};
\citet[Theorem~10, Lemma~11 and Corollary~12, pp.~508--509]{IVMH1975};
\citet[Section~6.1 and Proposition~6.1, pp.~15--16]{IVBZFinite2024};
\citet[Theorem~9, p.~506]{IVMH1975}.
The component results used here are Lemma~\ref{lem:iv-forgetting}, Lemma~\ref{lem:iv-topology}, Lemma~\ref{lem:aq-harmonic-modular-normalization}, Lemma~\ref{lem:iv-involution-centralizer}, Lemma~\ref{lem:iv-normalized-action}, Proposition~\ref{prop:aq-harmonic-two-geometric-lifts}, with their source credits.}

\noindent\textit{Proof idea.}
Insert the second fixed point of the harmonic involution to obtain
six punctures. One forgetting map retains the known five-point
normalization; another realizes the degree-four character as an
actual double cover of a four-punctured line. Three forgetting maps
force the normalizing conjugator to have zero pure abelianization,
removing the possible deck sign. The compact lattice has an explicit
integral basis in which the two actions can then be compared.

\begin{proof}
\proofanchor{thm:aq-harmonic-integral-marking:proof}
Fix \(g\in N_{\mathrm{ar}}\), and abbreviate \(f=f_g\),
\(\beta=\beta_g\). All discrete markings in the proof are chosen
before \(g\) or a coefficient prime is considered.

\par\medskip\noindent\textit{Forgetting corrections and a finite-character identity.}\quad
\proofanchor{thm:aq-harmonic-integral-marking:proof-corrections}
At multiplier one, restrict the standard sphere braid action to the
subgroup fixing the distinguished puncture at infinity. On its
generating finite half twists the action is
\[
 \Phi(c_j)=F_j^{-1}c_jF_j,\qquad
 F_j=f(y_j,c_j^2),
\]
where both arguments are pure. Since \(f\) is a commutator word,
\(F_j\) lies in the closed derived subgroup of the pure group.
That subgroup is normal in the infinity stabilizer. Thus the action
on this stabilizer is the identity modulo it. The reordering braids
and pure based paths below all belong to this stabilizer. For the
fixed compatible markings, the ordinary
forgetting formula of Lemma~\ref{lem:iv-forgetting} is
\[
 d_I\Phi_n=\operatorname{Inn}(e_I)\Phi_m d_I.
\]
Its explicit correction is the image of
\(r\Phi_n(r)^{-1}\), with \(r\) the reordering braid. A pure based
path change adds a factor \(p\Phi(p)^{-1}\). It follows that
\begin{equation}\label{eq:aq-harmonic-forgetting-derived}
 [e_I]=0\quad\text{in the pure abelianization}.
\end{equation}
All forgettings below retain the distinguished puncture at infinity,
and use these compatible standard representatives.

We also need
\(D_yf(-1,-1)=0\) in \(\widehat{\mathbb Z}\).
Let \(z=(xy)^{-1}\). The two positive hexagon words, with the
conventions of \cite[Lemma~1.5, author p.~6]{NS2000}, give
\[
 \Phi_g(xy)=C(xy)C^{-1},\qquad C=f(z,x),
\]
as derived in Section~\ref{sec:aq-all-odd-companions}.
At \(\chi(x)=\chi(y)=-1\), both \(C\) and \(xy\) have character
one. Hence the right side has the same Fox chain \((1,-1)^t\) as
\(xy\). If \(a=D_xf(-1,-1)\), \(b=D_yf(-1,-1)\), the marked
chain matrix is
\[
 \begin{pmatrix}1&-2a\\0&1-2b\end{pmatrix}.
\]
Its second coordinate on \((1,-1)^t\) is \(-1+2b\).
Therefore \(2b=0\), and injectivity of multiplication by \(2\) on
\(\widehat{\mathbb Z}\) gives the required identity.

\par\medskip\noindent\textit{An actual compact double-cover lattice.}\quad
\proofanchor{thm:aq-harmonic-integral-marking:proof-double-cover}
In \(G_5=B_4/Z(B_4)\), let \(D_5\) fix the fourth finite strand.
Forgetting it maps \(D_5\) to \(B_3/Z(B_3)\), with actual
point-pushing kernel \(R=F(r_1,r_2,r_3)\), where
\[
 r_1=c_3c_2c_1^2c_2^{-1}c_3^{-1},\qquad
 r_2=c_3c_2^2c_3^{-1},\qquad r_3=c_3^2.
\]
The product identity in the pure braid group gives
\[
 r_1r_2r_3=c_3c_2c_1^2c_2c_3,
 \qquad o=(r_1r_2r_3)^{-1}=(c_1c_2)^3\quad\text{in }G_5.
\]
Send all three peripherals to \(1\in C_2\), take its kernel,
and fill the lifted cusps. The resulting orbifold presentation is
\[
 \Pi=\langle r_1,r_2,r_3\mid
 r_1^2=r_2^2=r_3^2=(r_1r_2r_3)^2=1\rangle
       =\Lambda\rtimes\langle o\rangle.
\]
Here \(\Lambda\simeq\mathbb Z^2\) is the compact elliptic lattice,
and \(o\) acts on it by \(-1\). Indeed, writing
\(a_0=r_1o\), \(b_0=r_2o\), \(c_0=r_3o\), the relations make
\(o\) invert each of them and give \(c_0=b_0a_0^{-1}\).
Inverting the latter relation shows that \(a_0,b_0\) commute.
Conversely these commuting generators and inversion give the displayed
presentation, so no additional relation has been introduced. In additive
notation set
\[
 e_1=c_0=b_0-a_0,\qquad e_2=a_0.
\]
This is an integral basis. In its affine realization the three
peripherals are the reflections with translation vectors
\((0,1),(1,1),(1,0)\), respectively, and \(o\) is reflection
about the origin.

The exact positive Artin conjugation table is
\[
 \begin{array}{c|ccc}
 &r_1&r_2&r_3\\\hline
 c_1&r_2&r_2^{-1}r_1r_2&r_3\\
 c_2&r_1&r_3&r_3^{-1}r_2r_3.
 \end{array}
\]
Substitution in the affine model gives \(U,L\) on \((e_1,e_2)\).
Thus the actual compact-lattice representation \(M\) restricts
to \(\widetilde q\) on the retained braid group. A point-pushing
element \(r\) acts linearly by \((-I)^{\chi(r)}\), where \(\chi\)
is the all-peripheral character, so \(M(r)=I\) for \(r\in R'\).

These statements hold for full profinite completions. The pure
forgetting sequence has free quotient \(P\Gamma_4\simeq F_2\)
and splits. Characteristic finite-index subgroups of the finitely
generated free kernel give its full induced topology, by the argument
of Lemma~\ref{lem:iv-topology}; the full stabilizer differs by a finite
permutation quotient. The explicit split presentation of \(\Pi\)
completes to \(\widehat\Lambda\rtimes C_2\).

Let \(H_g\) be the action of the standard five-point automorphism on
this compact lattice. The retained central-power formula at
\(\lambda=1\) fixes \(o\). Put
\[
 Y=c_2c_1^2c_2,\qquad P=f(Y,r_3).
\]
The standard formula is \(\Phi_g(c_3)=P^{-1}c_3P\), and
\(P\in\widehat R\), since forgetting the fourth strand makes its
second argument one. On the affine model, \(Y\) acts linearly by
\[
 LU^2L=\begin{pmatrix}-1&2\\0&-1\end{pmatrix},
\]
and \(r_3\) acts by \(t\mapsto e_1-t\).
Both linear parts act as \(-1\) on the line generated by \(e_1\)
and commute with each other. The affine product rule therefore gives
translation part \(D_yf(-1,-1)e_1=0\) and linear part \(I\) for
\(P\). This rule holds on ordinary words and extends by finite
quotients and continuity. The affine realization of \(\widehat\Pi\)
is faithful, so \(P\) is trivial there. Consequently \(H_g\) fixes
\(r_3o=e_1\). Naturality of the actual conjugation action gives
\[
 H_g\widetilde q(b)H_g^{-1}=\widetilde q(\Phi_g(b)).
\]
Lemma~\ref{lem:aq-harmonic-modular-normalization} makes \(H_g\)
commute with both \(U,L\). Their common centralizer consists of
scalar matrices over \(\widehat{\mathbb Z}\), as direct multiplication
shows. Fixing the primitive vector \(e_1\) fixes the scalar to one:
\begin{equation}\label{eq:aq-harmonic-actual-lattice-identity}
 H_g=I.
\end{equation}

\par\medskip\noindent\textit{Six punctures and the fixed positive marking.}\quad
\proofanchor{thm:aq-harmonic-integral-marking:proof-six-points}
Fix \(0<t_0<1\), puncture the sphere at
\(\{0,\infty,-1,1,-t_0,t_0\}\), and let \(\tau(z)=-z\).
Its centralizer, with \(0,\infty,1\) fixed individually, is
\[
 J_6=C_{\Gamma_6}(\tau)\cap\operatorname{Stab}(0)
          \cap\operatorname{Stab}(\infty)\cap\operatorname{Stab}(1)
       =F(A,B).
\]
The quotient coordinate is \(T=t^2\); \(A,B\) are its positive
loops about \(0,1\). The relative regular-cover normalizer theorem
\cite[Theorem~10, Lemma~11 and Corollary~12, pp.~508--509]{IVMH1975}
applies to the unramified punctured double covering. Fixing the selected
preimage \(1\) chooses exactly one of the two lifts and removes the
deck ambiguity. Forgetting \(0\) identifies \(J_6\) with the
five-point centralizer \(J_5=\langle a,b^2\rangle\) of
Lemma~\ref{lem:iv-involution-centralizer}.

Here is a word calculation fixing all markings simultaneously.
Order the finite punctures as \((-1,-t,0,t,1)\), and let
\(\sigma_1,\ldots,\sigma_4\) be their positive consecutive half twists.
Then
\[
 A=\sigma_2\sigma_3\sigma_2,\qquad B=\sigma_1^2\sigma_4^2.
\]
Deleting the strand labeled \(0\) gives \(A\mapsto c_2\) and
\(B\mapsto c_1^2c_3^2\), exactly the five-point basis. The pure index-two subgroup of \(J_6\) has Schreier basis
\[
 W=ABA^{-1},\qquad X=A^2,\qquad Y=B.
\]
Deleting the strand initially labeled \(-t\) from these pure words
gives, in the order \((-1,0,t,1)\),
\[
 W\mapsto c_2c_1^2c_2^{-1},\qquad
 X\mapsto c_2^2,\qquad Y\mapsto c_3^2.
\]
Track each label through the positive crossings to obtain these words;
the inverse crossings in \(ABA^{-1}\) retain their inverse signs.
Conjugating by the fixed reordering braid \(c_3\), which puts the
moving point last, gives exactly \(r_1,r_2,r_3\) above. Thus
\begin{equation}\label{eq:aq-harmonic-common-peripherals}
 W=r_1,\qquad X=r_2,\qquad Y=r_3,
 \qquad o=(WXY)^{-1}.
\end{equation}
These are the positive peripherals at \(-1,0,1,\infty\).
The positive lift of \(A\) travels from \(t_0\) to \(-t_0\)
above zero; the inverse reordering transports a moving point from the
right of \(1\) to \(t_0\) above \(1\). After forgetting that point,
the retained positive system is \((-1,0,1)\). This explains the stems
in the displayed words. The reordering is included in the correction
\(e_I\), so its effect on the GT action has not been omitted.
The map from \(J_6^0\) is the actual point-pushing isomorphism
\[
 J_6^0\longrightarrow
 \pi_1(\mathbb P^1\setminus\{0,\infty,-1,1\},t_0).
\]
No forgetting map is applied to \(A\) when it exchanges the deleted
and retained labels.

The completion assertions require both a centralizer theorem and
induced topology. The genus-zero proof of
Lemma~\ref{lem:iv-topology} applies with six punctures: normalize three
points, use the configuration-space induction with finitely generated
free fibers, and the characteristic-subgroup argument. This gives
residual finiteness, finite virtual cohomological type and the needed
finite-coefficient finiteness. Genus-zero goodness is the instance of
\cite[Section~6.1 and Proposition~6.1, pp.~15--16]{IVBZFinite2024}.
Theorem~A of that work applies at \(p=2\), and gives finite-two-subgroup
conjugacy together with
\[
 C_{\widehat\Gamma_6}(\tau)=\overline{C_{\Gamma_6}(\tau)}.
\]
The discrete isomorphism \(J_6\to J_5\) and the already proved
embedding of \(\widehat J_5\) detect the full topology of \(J_6\).
The other centralizer cosets are detected by the finite label
permutation action. Intersecting the displayed closure with the open
label stabilizers therefore gives the actual subgroup
\(\widehat J_6\), rather than an unspecified closure.

\par\medskip\noindent\textit{A pure normalizer with zero abelianization.}\quad
\proofanchor{thm:aq-harmonic-integral-marking:proof-zero-abelianization}
There is a pure \(k\in\widehat{P\Gamma_6}\) with
\(\Phi_6(\tau)=k\tau k^{-1}\).
Indeed, the finite-two-subgroup theorem first conjugates its image into
the discrete group. Finite cyclic realization
\cite[Theorem~9, p.~506]{IVMH1975} and the sphere classification
identify an involution with two fixed punctures and two free pairs with
\(z\mapsto-z\); its quotient four-point configuration is connected.
The permutation centralizer \((C_2\wr S_2)\times S_2\) is realized
inside the discrete centralizer: quotient loops flip each free orbit,
quotient braids exchange the free orbits, and inversion exchanges the
fixed points, followed by an equivariant motion of the free orbits.
Multiplying the conjugator by such a centralizer element cancels its
permutation. This proves the required purity.

Set \(\alpha_6=\operatorname{Inn}(k^{-1})\Phi_6\). It fixes \(\tau\)
and preserves \(\widehat J_6\). In the five-point construction write \[
 Q=f(c_1^2,a^2),\qquad h=\beta(L_0,R_0),\qquad
 \alpha_5=\operatorname{Inn}(h^{-1}Q)\Phi_5,
\]
with the commuting-with-\(a\) pure words of
Lemma~\ref{lem:iv-normalized-action}. The folded normal form
\eqref{eq:iv-folded-normal-form} at \(\lambda=1,\rho_2=0\) has
conjugating word \(R_F=q_F^{-1}\). Relation IV gives
\(q_F^{-1}=f(v,u^4)\). The folding map sends \((A,B)\) to
\((v,u^4)\) injectively, so this is the exact equality
\[
 \alpha_5(A)=A,\qquad \alpha_5(B)=f(A,B)^{-1}Bf(A,B).
\]
Here \(q_F\) is the folded word, not the matrix representation \(q\).

After forgetting \(0\), the two normalized actions fix the same
involution. Their inner discrepancy is pure and centralizes it, hence
belongs to \(\widehat J_5^0\). Lift this discrepancy through
\(\widehat J_6\to\widehat J_5\) and multiply \(k\) on the right
by the lift. This preserves its purity and its conjugation of \(\tau\),
and ensures
\begin{equation}\label{eq:aq-harmonic-exact-six-point-action}
 \alpha_6|_{\widehat J_6}=\Phi_g
 \quad\text{in the ordered basis }(A,B),\qquad
 d_0(k)=e_0Q^{-1}h.
\end{equation}
The latter identity is exact: if the initial correction is
\(C=d_0(k)^{-1}e_0\) and the prescribed one is \(H=h^{-1}Q\),
the element to lift is \(CH^{-1}\). All factors of \(e_0Q^{-1}h\)
have zero pure abelianization, by
\eqref{eq:aq-harmonic-forgetting-derived}, the commutator property of
\(f\), and \([\beta]=0\).

Retain also the two quartets
\[
 Q_1=\{0,\infty,-1,1\},\qquad Q_t=\{0,\infty,-t,t\},
\]
with finite order \((-1,0,1)\), respectively \((-t,0,t)\).
The involution in each modular quotient is \(s\). Uniqueness of
the pure modular frame gives
\[
 d_{Q_1}(k)=e_{Q_1}\beta,\qquad d_{Q_t}(k)=e_{Q_t}\beta.
\]
Indeed, the quotient of the two pure conjugators centralizes \(s\),
whose centralizer in the modular free product is its order-two factor;
that factor has trivial intersection with the pure subgroup.
Both displayed images consequently have zero pure abelianization.

Use the five finite labels to identify
\[
 (P\Gamma_6)^{\mathrm{ab}}
       =\mathbb Z^{10}/\langle(1,\ldots,1)\rangle.
\]
Forgetting \(0\) makes the six coordinates not incident with \(0\)
equal to one value. The retained quartet \(Q_1\) puts the two
remaining coordinates incident with \(-1,1\) equal to that value;
\(Q_t\) does the same for those incident with \(-t,t\).
Thus all ten coordinates are equal and
\begin{equation}\label{eq:aq-harmonic-normalizer-derived}
 [k]=0\quad\text{in }\widehat{P\Gamma_6}^{\mathrm{ab}}.
\end{equation}
This uses only integral coordinate differences, and remains valid at
\(2\); purity alone would not imply it.

\par\medskip\noindent\textit{The action on the common lattice.}\quad
\proofanchor{thm:aq-harmonic-integral-marking:proof-common-action}
Forget \(-t\), with the fixed reordering already used in
\eqref{eq:aq-harmonic-common-peripherals}. The induced action is
\[
 \alpha'_5=\operatorname{Inn}(k_R^{-1})\Phi'_5,
 \qquad k_R=e_R^{-1}d_{-t}(k),\qquad [k_R]=0.
\]
Its image in the modular group of \(Q_1\) is exactly \(\beta\).
To justify this without forgetting an exchanged label, compare the two
compositions on their common pure stabilizer. Its image surjects onto
the pure modular group. The two correction elements differ by a
\emph{pure} element centralizing that group; this is an element of the
center of the pure free group and hence is trivial. The purity is
essential here: a statement about the unrestricted four-point
centralizer would not suffice.

In the point-pushing extension write
\[
 k_R=r\widetilde\beta,\qquad r\in\widehat R,
\]
where \(\widetilde\beta\) is the specified word in the retained
\(u^2,v^2\). Both factors on the left and the specified lift have
zero pure abelianization. The three point-pushing edge coordinates
inject into
\(\mathbb Z^6/\langle(1,\ldots,1)\rangle\): a vector supported
on those three edges cannot be a nonzero multiple of the all-edges
vector. Thus \([r]=0\) in \(\widehat R^{\mathrm{ab}}\), and its
double-cover character is zero. It follows that
\[
 M(k_R)=q(\beta).
\]
Equation~\eqref{eq:aq-harmonic-actual-lattice-identity} now shows that
the action induced by \(\alpha_6\) on the actual compact lattice is
\begin{equation}\label{eq:aq-harmonic-frame-common-action}
 L_g^{\mathrm{common}}=q(\beta)^{-1}.
\end{equation}
There is no residual deck sign in this formula.

\par\medskip\noindent\textit{The degree-four scalar in the same integral basis.}\quad
\proofanchor{thm:aq-harmonic-integral-marking:proof-integral-scalar}
The degree-four character on \(J_6\), with \(A\mapsto1\) and
\(B\mapsto2\) in \(C_4\), sends \(W,X,Y\) all to \(2\).
Its kernel lies in \(J_6^0\) and is exactly the double-cover kernel
of the preceding four-punctured line. The peripheral fillings agree.
Hence these constructions have the same actual compact lattice.

The integral cyclic-cover basis of
Proposition~\ref{prop:aq-harmonic-two-geometric-lifts} is
\[
 a=BA^{-2},\qquad d=ABA^{-3},\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\]
for the deck transformation. In \(\Pi\), the fixed peripheral
identification gives
\[
 a=YX^{-1}=r_3r_2=-e_2,\qquad
 d=WX^{-1}=r_1r_2=-e_1.
\]
Thus the matrix from \((a,d)\) to \((e_1,e_2)\) is
\begin{equation}\label{eq:aq-harmonic-fixed-integral-basis}
 T=\begin{pmatrix}0&-1\\-1&0\end{pmatrix},
 \qquad \det T=-1,\qquad TJT^{-1}=S.
\end{equation}
This is one unimodular matrix over \(\mathbb Z\).

By \eqref{eq:aq-harmonic-exact-six-point-action}, the action on this
degree-four cover is the standard action of the original \(g\).
For an explicit integral calculation, its chain boundary at
\((A,B)=(i,-1)\) is \((i-1,-2)\), with kernel generated by
\[
 v=(-1-i,1)^t.
\]
The two compact basis elements have chains \(a\mapsto v\) and
\(d\mapsto iv=(1-i,i)^t\), by the left Fox product rule.
They give an integral isomorphism, including at \(2\). In fact
\((i-1)u-2w=0\) implies
\((i-1)(u+(1+i)w)=0\); multiplication by \(i-1\) is injective,
because multiplying by its conjugate reduces to injectivity of
multiplication by \(2\). The second coordinate of \(v\) is a unit.
The vector \((2,i-1)^t=(i-1)v\) would not be primitive at \(2\).

Put \(a_f=D_xf(i,-1)\), \(b_f=D_yf(i,-1)\). The fundamental Fox
identity gives \((i-1)a_f-2b_f=0\), so
\(a_f=-(1+i)b_f\). The marked chain matrix is
\[
 \begin{pmatrix}1&-2a_f\\0&1-2b_f\end{pmatrix},
\]
and sends \(v\) to \((1-2b_f)v\). Its compact scalar is therefore
\(\nu_{4,g}\). Transporting by the single matrix
\eqref{eq:aq-harmonic-fixed-integral-basis} and comparing with
\eqref{eq:aq-harmonic-frame-common-action} proves
\eqref{eq:aq-harmonic-integral-identity} in the full integral adelic ring.

\par\medskip\noindent\textit{The residue square test.}\quad
Since \(q(\beta)\) has determinant one, the scalar has norm one.
For odd \(p\), the residue norm-one torus is cyclic of order
\(p-\epsilon_p\): in the split case it is
\(\{(z,z^{-1}):z\in\mathbb F_p^\times\}\), and in the inert case
it is the norm kernel of \(\mathbb F_{p^2}^\times\).
Its squares are exactly the elements killed by the half-order power.
The reduction kernel in the integral norm-one group is pro-\(p\),
so squaring is bijective on that kernel as well. This proves
\eqref{eq:aq-harmonic-norm-one-square-test}.
Conjugation in the quadratic order is inversion on the torus and
preserves the test. At an inert prime every torus element is already
an ambient square in \(\mathbb F_{p^2}^\times\), so that ambient
square test would lose the quadratic character.
\end{proof}

\begin{corollary}[The harmonic frame's relative characters]
\leavevmode\label{cor:aq-harmonic-frame-relative-character}
For every odd prime \(p\), let \(\theta_{p,4}(g)\) be the quadratic
character of the harmonic norm-one residue torus evaluated on \(W_g\),
for \(g\in N_{\mathrm{ar}}\). Then \(\theta_{p,4}\) is a continuous,
\(G\)-invariant homomorphism, and
\[
 \Xi_{p,4}(g)=\theta_{p,4}(g)+\frac{\rho_{p,2}(g)}2\pmod2
\]
vanishes on \(K_{\mathrm{ar}}\). It has a unique continuous extension
\(\widehat\Xi_{p,4}:G\to\mathbb F_2\) which is zero on
\(H_{\mathbb Q}\). On \(D_{\mathrm{rad}}\) it equals
\(\theta_{p,4}\), and its vanishing at \(g\) is exactly
\eqref{eq:aq-harmonic-norm-one-square-test}.
The historical half-coordinate \(\rho^I_{p,2}/2\) has the same
value modulo two, and the same formula is
\(\Xi_{p,4}=\theta_{p,4}+\widetilde\psi_p\).
\end{corollary}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-harmonic-two-geometric-lifts}, Theorem~\ref{thm:aq-all-odd-companion-equality}, with their source credits.}

\begin{proof}
\proofanchor{cor:aq-harmonic-frame-relative-character:proof}
The theorem identifies \(\theta_{p,4}\), in the same marking,
with the actual compact-cover character \(\vartheta_{p,4}\) of
Proposition~\ref{prop:aq-harmonic-two-geometric-lifts}.
That proposition supplies continuity, conjugation invariance,
the homomorphism property, and the zero restriction of the displayed
difference to \(K_{\mathrm{ar}}\).
Theorem~\ref{thm:aq-all-odd-companion-equality} supplies the integral
half-coordinate and its equality with \(\widetilde\psi_p\).

For completeness, write an element of \(G=N_{\mathrm{ar}}H_{\mathbb Q}\)
as \(nh\) and set \(\widehat\Xi_{p,4}(nh)=\Xi_{p,4}(n)\).
Two such decompositions differ by an element of
\(K_{\mathrm{ar}}\), so the definition is independent of the
decomposition. Invariance under conjugation by \(H_{\mathbb Q}\)
gives multiplicativity. The map from the compact product
\(N_{\mathrm{ar}}\times H_{\mathbb Q}\) to \(G\) is a quotient
map, which proves continuity. These prescribed restrictions also prove
uniqueness. On \(D_{\mathrm{rad}}\) every odd Kummer coordinate
vanishes by definition, leaving just the harmonic square character.
Finally \(\rho^I_{p,2}=-\rho_{p,2}\), and opposite integral halves
have the same image in \(\mathbb F_2\).
\end{proof}

The corollary identifies the obstruction and its exact finite test.
It makes no assertion that this relative character vanishes on full
GT or on \(D_{\mathrm{rad}}\), and does not decide the separate
cubic comparison or the vanishing of \(B_{\mathrm{rel}}\).
\space

\section{The cubic compact cover and the normalized frame}
\label{sec:aq-cubic-integral-global-comparison}

The actual coefficient-two character of the compact cubic cover equals
the logarithmic character of the corrected cubic frame, with the
half-Kummer correction. We prove the comparison on the entire multiplier
kernel. On the normalized subgroup we also determine the integral scalar,
including its prescribed sign, in one marking at every coefficient prime.

The geometric route through three-torsion, the involution quotient and
the Ferrari construction occurs in the earlier AI-authored H17 argument \cite[Proposition~18]{C5AH17RelationIV2026}.
The proof here follows that route with full profinite topology,
an explicit integral lattice and a fixed morphism of orbifolds.
A second proof, by an order-three rotation with three moving orbits,
uses the same compact module and is given in
Section~\ref{sec:aq-cubic-rotation-proof}.
The arithmetic comparison uses the marked Galois formula of Nakamura,
Tsunogai and Yasuda
\cite[Theorem~4.16 and its proof, p.~446]{C5ANakamuraTsunogaiYasuda2010}.
It is used only at its arithmetic scope.

Put
\[
 G=\widehat{\mathrm{GT}},\qquad H=H_{\mathbb Q},\qquad
 M=\ker\lambda,\qquad N=N_{\mathrm{ar}}=\ker(\lambda,\rho_2),
 \qquad H^{\mathrm{cyc}}=H\cap M.
\]
Use the full radical kernel
\[
 D_{\mathrm{rad}}=\ker\lambda\cap\bigcap_{p\ {\rm prime}}\ker\rho_p.
\]
Every coordinate in this definition is the full
\(\widehat{\mathbb Z}\)-valued coordinate, not only its two-adic component.
The signed historical coordinates have the same kernels.
Write \(\nu_3=\xi_{2,3}\) for the actual character on \(M\) from
Proposition~\ref{prop:aq-two-adic-normalizer-classes}, and
\(\psi_3=\rho_{3,2}/2\bmod2\), whose integrality and companion
interpretation are Theorem~\ref{thm:aq-all-odd-companion-equality}.
The symbol \(K_{\mathrm{mod}}\) below denotes a modular commutator
subgroup, distinct from the arithmetic group \(K_{\mathrm{ar}}=N\cap H\).
Discrete groups are completed fully when they carry a GT action;
finite-index embeddings and the additional completion arguments are
specified in the proof. When a scalar character is applied to an
adelic scalar, its coefficient-two component is understood.

\paragraph{Proof idea.}
The pure cubic conjugator gives an integral frame and its coefficient-two
character. A mixed genus-one action fixes a three-torsion configuration
after a pure correction. Passing through the involution quotient and
ordinary forgetting maps identifies the original GT parameter on a
five-point sphere. The Ferrari--Mordell morphism then supplies one
integral marking of the compact cubic lattice. Its finite rotation
ambiguity is determined on \(N\). On \(H^{\mathrm{cyc}}\), the marked
Galois formula and explicit finite twists give the same quadratic
character. Finally \(M=N H^{\mathrm{cyc}}\) gives the global equality.

\subsection{The pure cubic frame}\label{subsec:aq-cubic-pure-frame}

Let
\[
 \overline{\Gamma}=C_2*C_3=\langle s,r\mid s^2=r^3=1\rangle,
 \qquad u=r^{-1}s,\qquad v=s r^2.
\]
Then \(r=uv\), \(s=uvu\), and
\[
 F=\ker(\overline{\Gamma}\longrightarrow S_3)=F(x,y),\qquad
 x=u^2,\quad y=v^2,\quad z=(xy)^{-1}.
\]
Hats will be understood when a completed group is used. The discrete
subgroup \(F\) has index six, so its inclusion has its full profinite
topology and its completion is the indicated open subgroup of
\(\widehat{\overline{\Gamma}}=C_2\amalg C_3\). In particular it is a free profinite
group with the displayed basis.

We use the standard positive action on \(\widehat B_3\) and its modular
quotient from Chapter~\ref{ch:h17-modular-reduction}. Its restriction
to the pure subgroup is the usual Ihara action.
For \(g\in M\), put \(f=f_g\) and write
\[
 \Phi(x)=x,\qquad \Phi(y)=f^{-1}yf.
\]
Let \(\sigma=\operatorname{Ad}_r|_F\). The exact identities are
\begin{equation}\label{eq:aq-cubic-pre-2-1}
 \sigma(x)=y,\qquad \sigma(y)=z,\qquad \sigma(z)=x.
\end{equation}
The positive hexagon identities imply
\begin{equation}\label{eq:aq-cubic-pre-2-2}
 \sigma\Phi\sigma^{-1}=\operatorname{Ad}_f\Phi.
\end{equation}
For completeness, with
\[
 A_0=f(x,y),\quad B_0=f(z,x),\quad C_0=f(y,z),
\]
the identities
\[
 A_0B_0C_0=1,\qquad
 A_0x^{-1}B_0z^{-1}C_0y^{-1}=1
\]
give \(\Phi(z)=B_0zB_0^{-1}\). Evaluation on the two free generators
then gives \eqref{eq:aq-cubic-pre-2-2}, as in the cyclic-transport calculation in
Section~\ref{sec:aq-all-odd-companions}. There is no appeal to a homological approximation here.

\begin{proposition}[The pure cubic frame]\label{prop:aq-cubic-pure-frame}
For every \(g\in M\), the unique pure cubic conjugator satisfies
\begin{equation}\label{eq:aq-cubic-pre-2-3}
 \Phi_g(r)=A_g r A_g^{-1}=f_g^{-1}r,
 \qquad
 f_g=\sigma(A_g)A_g^{-1},
 \qquad A_g\in\widehat F'.
\end{equation}
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Theorems~A--B, p.~155]{C5AHerfortRibes1985};
\citet[Section~4, pp.~774--776]{C5AMarin2008}.}

\begin{proof}
\leavevmode\par
\proofanchor{sec:aq-cubic-integral-global-comparison:local-proof-1}
The finite-order conjugacy and centralizer theorems of Herfort and Ribes
\cite[Theorems~A--B, p.~155]{C5AHerfortRibes1985} put
\(\Phi(r)\) into a conjugate of its order-three factor. Its image in
\(\overline{\Gamma}^{\mathrm{ab}}=C_2\times C_3\) is that of \(r\), because the
multiplier is one. Thus the power is \(r\), not \(r^2\). In the
permutation quotient the conjugator centralizes the three-cycle; multiplying
it by a power of \(r\) makes it pure. The factor-centralizer theorem
gives
\[
 C_{\widehat{\overline{\Gamma}}}(r)=\langle r\rangle,\qquad
 C_{\widehat{\overline{\Gamma}}}(r)\cap\widehat F=1,
\]
which proves uniqueness. These are precisely the free-product facts
used for the modular pure-frame construction in Chapter~\ref{ch:h17-modular-reduction}.

Equation \eqref{eq:aq-cubic-pre-2-2} gives
\[
 \Phi\sigma\Phi^{-1}=\operatorname{Ad}_{f^{-1}}\sigma.
\]
Consequently \(\Phi(r)\) and \(f^{-1}r\) induce the same inner
action on \(\widehat F\). Their quotient is pure, since both have the same
permutation. It therefore lies in \(Z(\widehat F)=1\). This proves the
first equality in \eqref{eq:aq-cubic-pre-2-3}, and rearranging it proves the coboundary formula.

On \(\widehat F^{\mathrm{ab}}=\widehat{\mathbb Z}^2\), the matrix of \(\sigma\) is
\[
 \begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
Since \(f\in\widehat F'\), its coboundary has zero abelianization, so
\((\sigma-1)[A_g]=0\). The determinant of \(\sigma-1\) is three.
Multiplication by three is injective on \(\widehat{\mathbb Z}\), including its
three-adic component. Hence \([A_g]=0\).
\end{proof}

The continuity assertion implicit in these definitions also follows here.
The map from the compact group \(\widehat F\) to its pure conjugacy orbit of
\(r\) is a continuous injection into a Hausdorff group, hence a
homeomorphism onto its image. The continuous map
\(g\mapsto\Phi_g(r)\) therefore gives a continuous \(g\mapsto A_g\).

\subsection{Integral normalization and the logarithmic character}\label{subsec:aq-cubic-normalization}

Use the prescribed signed representation
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
The canonical word lift of \(F\) defines \(q(A_g)\) in the signed
group \(B_3/\langle(uv)^6\rangle\); no representation of
\(\overline\Gamma\) in \(\mathrm{SL}_2\) is being asserted.
The intertwiner has prescribed
diagonal and is written
\[
 D_g=\begin{pmatrix}1&b_g\\0&1\end{pmatrix},\qquad
 q\Phi_g=\operatorname{Ad}(D_g)q.
\]
Its existence can be checked directly on every coefficient ring
\(\mathbb Z_\ell\), without importing a general Kummer formula. Write
\(B=q\Phi_g(v)\). Then \(B\) has trace two and determinant one and
\(UBU=BUB\). The lower-left entry \(c\) satisfies
\[
 c(c+1)=0.
\]
If \(c=0\), the trace, determinant and braid equations force \(B=U\).
That is impossible, since \(\Phi_g\) is an automorphism and the image
generated by \(U,L\) is dense in \(\mathrm{SL}_2(\mathbb Z_\ell)\),
whereas the image generated by \(U,U\) is procyclic. Thus \(c=-1\),
and the remaining equations give
\[
 B=\begin{pmatrix}1-b_g&b_g^2\\-1&1+b_g\end{pmatrix}
   =D_gLD_g^{-1}.
\]
The value \(b_g=1-B_{11}\) is integral and continuous. Uniqueness follows
either from this formula or from the common centralizer of \(U,L\).
This is the rigidity mechanism used by Marin
\cite[Section~4, pp.~774--776]{C5AMarin2008}, here proved in the
multiplier-one normalization needed for the frame.

Define \(T_g=q(A_g)^{-1}D_g\). Its signed centralization follows
from the cubic frame identity: a possible central discrepancy in the
braid lift has exponent sum zero and hence is trivial. Equivalently,
cubing gives \(c^{3e}=1\) in the torsion-free braid center.
At coefficient two put \(\delta=1+2\omega\) and
\[
 \tau(g)=\frac{\log T_{g,2}}{4\delta}\pmod2,
\]
once the following integral normalization has been established.

\begin{proposition}[The coefficient-two frame character]\label{prop:aq-cubic-frame-character}
\label{lem:fr-cubic-two-character}
For every \(g\in M\),
\begin{equation}\label{eq:aq-cubic-pre-3-1}
 D_g\equiv I\pmod8,
 \qquad
 T_{g,2}=q(A_g)_2^{-1}D_{g,2}\in
 \mathcal U=\{t\in1+4\mathbb Z_2[\omega]:t\bar t=1\}.
\end{equation}
If \(\epsilon(A)\) denotes the coefficient of the basic commutator
\([x,y]\) in \(\widehat F'/\gamma_3(\widehat F)\), reduced modulo two, then
\begin{equation}\label{eq:aq-cubic-pre-3-2}
 \tau(g)=\epsilon(A_g)=[XY]A_g\pmod2.
\end{equation}
Here \(\gamma_3(\widehat F)\) is the closed third lower-central subgroup,
and \([XY]\) is the ordinary degree-two Magnus coefficient in the
fixed basis \(x=1+X,y=1+Y\).
With \(\delta=1+2\omega\), logarithm is a topological isomorphism
\(\mathcal U\simeq4\delta\mathbb Z_2\), and
\[
 \tau(g)=\frac{\log T_{g,2}}{4\delta}\pmod2,
 \qquad T_{g,2}\equiv(1+4\tau(g))I\pmod8.
\]
Writing \(\tau_{\mathcal U}(t)=\log(t)/(4\delta)\bmod2\)
for the character on the target torus, one has
\[
 \begin{aligned}
 \ker\tau_{\mathcal U}&=\mathcal U^2,\\
 \tau&=\tau_{\mathcal U}\circ T_{\bullet,2},\qquad
 \ker(\tau|_M)=T_{\bullet,2}^{-1}(\mathcal U^2).
 \end{aligned}
\]
This is a continuous \(G\)-invariant homomorphism on \(M\).
An element \(t\in\mathcal U\) with
\(\log t/(4\delta)\equiv1\pmod2\) topologically generates
\(\mathcal U\).
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Corollary~II.1.23, p.~67]{MilneCFT}.}

\begin{proof}
\leavevmode\par
\proofanchor{sec:aq-cubic-integral-global-comparison:local-proof-2}
Let \(X_0=U^2\), \(Y_0=L^2\). A direct integral multiplication gives
\[
 [X_0,Y_0]\equiv5I\pmod8.
\]
The commutator is central modulo eight, so the image of the free group
generated by \(X_0,Y_0\) is of nilpotency class at most two modulo
eight. Therefore, for every actual profinite \(A\in\widehat F'\),
\begin{equation}\label{eq:aq-cubic-pre-3-3}
 q(A)\equiv(5I)^{\epsilon(A)}\pmod8.
\end{equation}
Continuity extends the discrete-word calculation to the completed group.

The two expressions for \(\Phi(r)\) show that
\(T_g=q(A_g)^{-1}D_g\) commutes with \(R\). By \eqref{eq:aq-cubic-pre-3-3}, reducing this
centralization modulo eight says that \(D_g\) commutes with \(R\)
there. A direct multiplication of \(U^{b_g}R\) and \(RU^{b_g}\)
forces \(b_g=0\pmod8\). Consequently \(D_g\equiv I\pmod8\).

The integral centralizer is exactly
\[
 \mathbb Z_2[R]\simeq\mathbb Z_2[\omega],\qquad\omega\longmapsto R.
\]
The determinant on this order is its norm. Since \(\det T_g=1\)
and \(T_g\equiv I\pmod4\), this proves \eqref{eq:aq-cubic-pre-3-1}. With
\(\delta=1+2\omega\), the integral trace-zero lattice is
\(\delta\mathbb Z_2\), so the convergent logarithm gives
\[
 \log\mathcal U=4\delta\mathbb Z_2.
\]
Modulo eight, division of the logarithm by \(4\delta\) is exactly
the scalar bit distinguishing \(I\) from \(5I\). Equations
\eqref{eq:aq-cubic-pre-3-3} and \(D_g\equiv I\pmod8\) prove \eqref{eq:aq-cubic-pre-3-2}.

For completeness, \(\operatorname{Tr}(a+b\omega)=2a-b\), whose
kernel is \(\delta\mathbb Z_2\). Logarithm and exponential are
inverse on \(1+4O\) and \(4O\); the equality
\(\log(t\bar t)=\log t+\overline{\log t}\) proves the stated
isomorphism. If \(\log t=4\delta r\), every exponential term
beyond the linear one lies in \(8O\), and \(\delta\equiv1\pmod{2O}\).
This proves the scalar reduction. The homomorphism calculation is
spelled out immediately below. The full conjugation calculation
\eqref{eq:c6-cm-conjugation} gives
\(T_{hgh^{-1}}=T_g^{\chi_{-3}(\lambda_h)}\); the sign is invisible
modulo two after logarithmic division. Thus \(\tau\) is
\(G\)-invariant. Finally an odd \(r\in\mathbb Z_2\) topologically
generates the additive group \(\mathbb Z_2\), proving the last clause.
For the exact kernel on the target, logarithm gives
\[
 \log(\mathcal U^2)=2\log\mathcal U=8\delta\mathbb Z_2
                         =\log(\ker\tau_{\mathcal U}).
\]
The square image is closed because \(\mathcal U\) is compact.
Injectivity of logarithm proves the asserted square kernel; its
inverse image under \(T_{\bullet,2}\) is the stated kernel on \(M\).

The original invariance proof also follows directly from integral
similarity. With the cubic conjugator \(B_h\) of
\eqref{eq:c6-cm-conjugator-law}, put \(K_h=q(B_h)^{-1}D_h\).
That exact signed calculation gives
\[
 T_{hgh^{-1},2}=K_{h,2}T_{g,2}K_{h,2}^{-1},
 \qquad K_{h,2}\in\operatorname{GL}_2(\mathbb Z_2).
\]
Reduction modulo eight fixes the scalar
\((1+4\tau(g))I\), and hence proves the same invariance.
This is an integral similarity, with its inner conjugator retained.
It also shows that \(\ker(T_{\bullet,2}|_M)\) is closed and
\(G\)-normal.
\end{proof}

The same construction also gives the homomorphism law. With the convention \(\Phi_{gh}=\Phi_g\Phi_h\), uniqueness
of the pure frame gives
\[
 A_{gh}=\Phi_g(A_h)A_g,
 \qquad D_{gh}=D_gD_h,
 \qquad T_{gh}=T_gT_h.
\]
The last equality follows by applying the intertwiner to \(A_h\).
If the opposite action convention is used, the order reverses, with no
effect in the commutative Eisenstein torus. Thus \(\tau\) is a
continuous homomorphism on \(M\). No assertion about its equality with
the compact character has entered this argument.

\subsection{The local Hilbert--90 character}\label{subsec:aq-cubic-local-character}

Put \(O=\mathbb Z_2[\omega]\), let \(\bar\omega=\omega^2\), and
write
\[
 T_1=\{z\in O^\times:z\bar z=1\}.
\]
Cyclic Hilbert 90 \cite[Corollary~II.1.23, p.~67]{MilneCFT}
gives a lift \(v\) for every norm-one unit. Multiplication by a rational
power of two makes \(v\) a unit, since the extension is unramified.
The Hilbert--90 characters are
\[
 \alpha_1(z)=a(\operatorname{N} v),\qquad
 \beta_1(z)=b(\operatorname{N} v),\qquad z=\bar v/v,
\]
where
\[
 a(t)=\frac{t^2-1}{8}\pmod2,\qquad
 b(t)=\frac{t-1}{2}\pmod2.
\]
Changing \(v\) by a rational unit multiplies its norm by a square,
so these expressions are independent of the Hilbert--90 choice.

\begin{proposition}[The cubic local character]\label{prop:aq-cubic-local-character}
The character
\[
 \chi_{\mathrm{cub}}=\alpha_1+\beta_1:T_1\longrightarrow\mathbb F_2
\]
vanishes on \(\mu_6\), and on \(\mathcal U\) it is
\begin{equation}\label{eq:aq-cubic-pre-4-1}
 \chi_{\mathrm{cub}}(t)=\frac{\log t}{4\delta}\pmod2.
\end{equation}
Moreover
\begin{equation}\label{eq:aq-cubic-pre-4-2}
 T_1=\mu_6\times\mathcal U,
 \qquad
 \ker \chi_{\mathrm{cub}}=\mu_6\mathcal U^2.
\end{equation}
The direct product notation means the actual subgroup product with trivial
intersection, not merely an abstract order isomorphism.
\end{proposition}

\begin{proof}
\leavevmode\par
\proofanchor{sec:aq-cubic-integral-global-comparison:local-proof-3}
Every character to \(\mathbb F_2\) kills \(\mu_3\). For
\(-1\), take \(v=\delta\). Then
\[
 \bar\delta=-\delta,\qquad \operatorname{N}\delta=3,\qquad
 a(3)=b(3)=1.
\]
Thus \(\chi_{\mathrm{cub}}(-1)=0\).

For \(t\in\mathcal U\), integral logarithmic Hilbert 90 gives a
solution \(v\in1+4O\): the map \(\bar{\ }-1\) takes
\(4O\) onto \(4\delta\mathbb Z_2\), and exponentiation is valid
on these lattices. Write
\[
 v\equiv1+4(A+B\omega)\pmod8.
\]
Then
\[
 \operatorname{N} v\equiv1+4B\pmod8,
 \qquad
 \bar v/v\equiv1-4B\delta\pmod8.
\]
Hence \(\beta_1(t)=0\), \(\alpha_1(t)=B\pmod2\), and
\eqref{eq:aq-cubic-pre-4-1} follows. Reduction of the norm-one units modulo four has order
six: the residue norm-one Teichm\"uller group has order three, and the
principal norm-one part modulo four has order two. The six roots
\(\mu_6\) give distinct representatives. This proves the first part
of \eqref{eq:aq-cubic-pre-4-2}. Finally, logarithm identifies \(\mathcal U^2\) with
\(8\delta\mathbb Z_2\), proving its second part.
\end{proof}

\subsection{One fixed integral marking on the normalized subgroup}
\label{subsec:aq-cubic-integral-bridge}

\begin{theorem}[The fixed integral cubic comparison]
\label{thm:aq-cubic-fixed-integral-comparison}
For every \(g\in N\), the normalized cubic frame and the actual compact
cubic-cover scalar admit one integral marking, fixed independently of
\(g\), for which
\begin{equation}\label{eq:aq-cubic-bridge-1-1}
 T_g=\epsilon_g z_g^\varepsilon,\qquad
 \epsilon_g\in\mu_6,\qquad \varepsilon\in\{1,-1\}.
\end{equation}
The equality holds in \(\widehat{\mathbb Z}[\omega]^\times\) at every
coefficient prime. The group \(\mu_6=\langle-\omega\rangle\) is diagonal,
so the same \(\epsilon_g\) occurs at every prime. The orientation
\(\varepsilon\) is fixed globally. In particular,
\begin{equation}\label{eq:aq-cubic-bridge-1-2}
 \chi_{\mathrm{cub}}(z_g)=\chi_{\mathrm{cub}}(T_{g,2})=\tau(g)
 \qquad(g\in N).
\end{equation}
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Section~2.8, equation~(2.9), pp.~434--435]{C5ANakamuraTsunogaiYasuda2010};
\citet[Proposition~6.1 and Theorem~6.2, author pp.~15--17]{IVBZFinite2024};
\citet[p.~3]{IVBZFinite2024};
\citet[p.~670]{C5ASchneps2006Automorphisms};
\citet[formula~(3), Lemma~6, Theorem~4 and Corollary~2, author pp.~20--25]{C5AHatcherLochakSchneps2000};
\citet[Section~IV, pp.~254--257]{C5AKerckhoff1983};
\citet[Section~5, Theorem~1; Section~8, Theorem~6;
author pp.~14--15, 22]{C5AGardinerHu2009};
\citet[Theorem~1, p.~424]{C5ABirmanHilden1973};
\citet[introductory theorem, parts~(i)--(ii)]{C5AAsada2001};
\citet[Definition~2.7 and Corollary~2.8(i), author pp.~31--32]{C5AHoshiMinamideMochizuki2022};
\citet[Sections~2.11--2.19, pp.~435--437]{C5ANakamuraTsunogaiYasuda2010}.
The component results used here are Lemma~\ref{lem:aq-harmonic-modular-normalization}, Theorem~\ref{thm:iv-full}, Corollary~\ref{cor:iv-zero-coordinate-modular}, Proposition~\ref{prop:aq-cubic-local-character}, with their source credits.}

\paragraph{Proof idea.}
The proof first controls full completions and the mixed action.
After fixing the three-torsion configuration, the involution centralizer
and the same GT parameter produce the marked five-point map.
The quartic construction identifies its image with the precise
order-six preimage in the twice-pointed torus group. Its integral
homology gives the scalar comparison; the index-three compact-cover
map is retained even at the prime three.

\begin{proof}
\leavevmode\par
\proofanchor{thm:aq-cubic-fixed-integral-comparison:proof}

\subsubsection{Signed groups and the two free bases}\label{subsec:aq-cubic-bridge-2}

Distinguish the modular quotient from its signed central extension:
\[
 \overline\Gamma=B_3/\langle(uv)^3\rangle=C_2*C_3,
 \qquad
 \Gamma^s=B_3/\langle(uv)^6\rangle\simeq\mathrm{SL}_2(\mathbb Z).
\]
In the first group put \(r=uv\), \(s=uvu\). In the signed group
write \(r_s=uv\), which has order six. The signed matrix representation
is
\[
 Q(u)=U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 Q(v)=L=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
It is defined on \(\Gamma^s\), not on \(\overline\Gamma\). The
order-three matrix is
\[
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},
 \qquad R_+=UL=-R.
\]
For the pure free subgroup \(F=\langle x=u^2,y=v^2\rangle\) of
\(\overline\Gamma\), its canonical word lift supplies the map
\(q_F:F\longrightarrow\mathrm{SL}_2(\widehat{\mathbb Z})\).

The cubic frame obeys
\begin{equation}\label{eq:aq-cubic-bridge-2-1}
 A_g\in\widehat F',\qquad
 \Phi_g(r)=A_grA_g^{-1},\qquad
 \Phi_g(r_s)=A_g^s r_s(A_g^s)^{-1}.
\end{equation}
For the last equality, first lift both sides to \(\widehat B_3\).
Their equality in the completed modular quotient leaves a possible
power of the central element \((uv)^3\). Its exponent sum is six
times its central exponent, while both lifted sides have exponent sum
two. Multiplication by six on \(\widehat{\mathbb Z}\) is injective, so the discrepancy
vanishes before passage to the signed quotient. One must not make this
argument in the finite abelianization of \(\Gamma^s\).
On \(N\), Lemma~\ref{lem:aq-harmonic-modular-normalization}
is therefore exactly
\begin{equation}\label{eq:aq-cubic-bridge-2-2}
 Q\Phi_g=Q,
 \qquad T_g=q_F(A_g)^{-1}.
\end{equation}

Let
\[
 \mathcal E=\Gamma_{1,2}=B_4/\langle\Omega\rangle,
 \qquad \Omega=(abc)^4,
\]
where \(a,b,c\) are a positive chain of three twists. The forgetting
map is
\[
 \pi:\mathcal E\longrightarrow\Gamma^s,
 \qquad(a,b,c)\longmapsto(u,v,u),
\]
and its kernel is the point-pushing group
\[
 \Pi=\pi_1(E\setminus O,P)=F(\xi_1,\xi_2),
\]
with the fixed basis
\begin{equation}\label{eq:aq-cubic-bridge-2-3}
 \xi_1=ca^{-1},\qquad
 \xi_2=abac^{-1}b^{-1}a^{-1}
       =(ab)\xi_1^{-1}(ab)^{-1}.
\end{equation}
Here \(ca^{-1}\) is the point-push along the first nonseparating
curve: the two sides of that push are the parallel chain curves of
\(c\) and \(a\). Its negative \(ab\)-translate is the second
based loop. The two loops meet once and cut the once-punctured torus
into the standard polygon, so they are a free basis, not merely a
rational homology basis. With their signs as in \eqref{eq:aq-cubic-bridge-2-3}, the positive
twists act on \(\Pi^{\mathrm{ab}}=\mathbb Z^2\) by
\begin{equation}\label{eq:aq-cubic-bridge-2-4}
 a,c\longmapsto U,\qquad b\longmapsto L.
\end{equation}
This is the integral point-pushing interpretation of the usual
Picard--Lefschetz matrices.
The same basis is the Ferrari-kernel basis in Nakamura, Tsunogai,
and Yasuda \cite[Section~2.8, equation~(2.9), pp.~434--435]{C5ANakamuraTsunogaiYasuda2010}.
For clarity, its nonabelian action formulas, obtainable directly from
the braid relations and also printed in their equation~(4.15), p.~445, are
\[
 a:\ (\xi_1,\xi_2)\longmapsto(\xi_1,\xi_2\xi_1),\qquad
 b:\ (\xi_1,\xi_2)\longmapsto(\xi_1\xi_2^{-1},\xi_2).
\]
Since \(c=\xi_1a\), its abelianized action is the same as that
of \(a\). These formulas make the integral basis convention explicit.

The other free group is
\[
 K_{\mathrm{mod}}=[\overline\Gamma,\overline\Gamma]
   =F(k_1,k_2),\qquad
 k_1=[s,r],\quad k_2=[s,r^2].
\]
The Reidemeister--Schreier calculation below gives the matrix of \(r\) on its abelianization:
\begin{equation}\label{eq:aq-cubic-bridge-2-5}
 C=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\qquad
 u^6=k_2^{-1}[k_1,k_2]k_2.
\end{equation}
The compact cubic lattice maps into \(K_{\mathrm{mod}}^{\mathrm{ab}}\) by
\begin{equation}\label{eq:aq-cubic-bridge-2-6}
 J=\begin{pmatrix}1&-1\\1&2\end{pmatrix},
 \qquad \det J=3,\qquad CJ=JC.
\end{equation}
Its basis consists of \([k_1]+[k_2]\) and
\(-[k_1]+2[k_2]\). Equation \eqref{eq:aq-cubic-bridge-2-6} is naturally equivariant for
\(\Phi_g\) on all of \(M\), and is an isomorphism over
\(\mathbb Z_2\). Its scalar is the actual compact value \(z_g\).
The identification with the adelic Alexander value is the
finite-character compact-homology calculation in
Section~\ref{sec:aq-all-odd-companions}. No formal power-series
substitution at an unrelated coefficient prime is used here.

Put \(V_3=F\cap K_{\mathrm{mod}}\). In the following
Schreier calculation only, write \(a_0=k_1\), \(b_0=k_2\);
these are unrelated to the chain twists \(a,b,c\).
\paragraph{The compact-cover lattice.}
The abelianization of \(\overline{\Gamma}\) sends \(x=u^2\) and \(y=v^2\)
to the same generator of its \(C_3\)-factor. Thus
\begin{equation}\label{eq:aq-cubic-lattice-5-2}
 V_3=\ker\bigl(F\longrightarrow C_3,\ x\mapsto1,\ y\mapsto1\bigr).
\end{equation}
This is exactly the covering subgroup in the compact cubic definition.
The quotient \(F/V_3\) has order three, and its three peripheral
classes have representatives \(x^3,y^3,z^3\).

Use the Reidemeister--Schreier transversal
\[
 1,r,r^2,s,sr,sr^2
\]
for \(K_{\mathrm{mod}}\) in \(\overline{\Gamma}\). The only nontrivial Schreier generators,
after the order-two relations are eliminated, give the free basis
\begin{equation}\label{eq:aq-cubic-lattice-5-3}
 a_0=[s,r]=srsr^{-1},\qquad
 b_0=[s,r^2]=sr^2sr.
\end{equation}
Direct normal-form calculations in the free product give
\begin{equation}\label{eq:aq-cubic-lattice-5-4}
 r a_0r^{-1}=a_0^{-1}b_0,\qquad r b_0r^{-1}=a_0^{-1},
 \qquad s a_0s=a_0^{-1},\quad s b_0s=b_0^{-1},
\end{equation}
and
\begin{equation}\label{eq:aq-cubic-lattice-5-5}
 u^6=b_0^{-1}a_0b_0a_0^{-1}=b_0^{-1}[a_0,b_0]b_0.
\end{equation}
Thus the compactification obtained by filling the cusp represented by
\(u^6\) has fundamental group \(\mathbb Z^2\), with the marked
homology basis \(([a_0],[b_0])\). Equations \eqref{eq:aq-cubic-lattice-5-4} give precisely the
displayed matrix \(C\) for \(r\), and the matrix \(-I\) for \(s\).
The action of \(x=u^2\) is also \(C\).

In the permutation quotient \(\overline{\Gamma}\longrightarrow S_3\), the
images of \(a_0,b_0\) are respectively \(r,r^2\). Consequently
\[
 V_3=\ker\bigl(K_{\mathrm{mod}}\longrightarrow C_3,\ a_0\mapsto1,\ b_0\mapsto2\bigr).
\]
The cusp \(u^6\) has trivial image, so it has three distinct unramified
lifts in this covering. Filling those three cusps gives an unramified
degree-three cover of the compact torus in \eqref{eq:aq-cubic-lattice-5-5}. Its lattice is
\[
 \Lambda_3=\{(m,n)\in\mathbb Z^2:m+2n=0\pmod3\}.
\]
The vectors
\[
 e_1=(1,1),\qquad e_2=(-1,2)
\]
are an integral basis of \(\Lambda_3\), and its inclusion is \(J\). Their
determinant is three, and \eqref{eq:aq-cubic-lattice-5-4} gives the same matrix \(C\) in this
basis. In fact \(J=2I+C\), so \(CJ=JC\) is an exact integral
identity, not a rational comparison.

The covering in \eqref{eq:aq-cubic-lattice-5-2}, after the same three peripheral fillings, is exactly
the genus-one compact cubic cover. Quotienting a finitely generated group
by a specified normal closure and then taking its profinite completion
agrees with quotienting its completion by the closed normal closure.
Together with finite-index topology, this proves the effective profinite
version of every subgroup and filling used here.

The group \(K_{\mathrm{mod}}\) is characteristic in \(\overline{\Gamma}\), and \(V_3\) is
preserved by \(\Phi_g\). The peripheral class \(u^6\) is fixed
and the other filling classes are conjugated to themselves or to their
specified peripheral counterparts by the cycle formulas
\eqref{eq:aq-cubic-pre-2-1}--\eqref{eq:aq-cubic-pre-2-2}. Thus
the actual induced actions commute with the inclusion of compactified
homology. This equivariance follows from restriction of the same
automorphism of \(\widehat{\overline{\Gamma}}\); it does not require a theorem
about arbitrary special-locus morphisms.

Since \(A_g\in F'\subset K_{\mathrm{mod}}\), the equality
\(\Phi_g(r)=A_grA_g^{-1}\) implies that the induced action on
\(K_{\mathrm{mod}}^{\mathrm{ab}}\) commutes with \(C\). Its determinant is one, either
by the compact intersection pairing or directly from the preserved
commutator in \eqref{eq:aq-cubic-lattice-5-5}. It is therefore an Eisenstein norm-one scalar.
Finally, both the cubic deck generator \(x\) and \(r\) act by
\(C\), so the primitive-root conventions coincide. The fixed
isogeny \(J\) is invertible over \(\mathbb Z_2\), proving equality
of this scalar with the actual compact scalar \(z_g\).

\subsubsection{Full profinite topology}\label{subsec:aq-cubic-bridge-3}

We record the topology checks before using a centralizer closure.
If a finitely generated nonabelian free group \(F_0\) is normal in
a group \(A_0\), then it has its full profinite topology in \(A_0\).
Here is a direct proof suited to the kernels below. Given a characteristic
finite-index subgroup \(V\) of \(F_0\), put \(D=F_0/V\) and choose
a prime \(\ell>|D|(\operatorname{rank}F_0-1)\). Set
\[
 V_1=[V,V]V^\ell.
\]
The action of each nonidentity deck element of \(D\) on
\(H_1(V,\mathbb F_\ell)\) has trace one, whereas the identity has
trace \(1+|D|(\operatorname{rank}F_0-1)\), a different residue.
This follows from the cellular chain complex of the finite covering of
a rose. Thus \(D\) acts faithfully. The center of \(F_0/V_1\)
maps trivially to \(D\), and the finite quotient
\[
 A_0\longrightarrow\operatorname{Aut}(F_0/V_1)
\]
has kernel intersecting \(F_0\) inside \(V\). This proves the
claim and the exactness
\begin{equation}\label{eq:aq-cubic-bridge-3-1}
 1\longrightarrow\widehat F_0\longrightarrow\widehat A_0
 \longrightarrow\widehat{A_0/F_0}\longrightarrow1.
\end{equation}
Successive Birman point-pushing kernels in the punctured genus-one
groups are such free normal groups. Formula \eqref{eq:aq-cubic-bridge-3-1} therefore applies
successively, including after passage to finite-index ordered subgroups
when a finite set of points may be permuted.

The groups needed for finite-subgroup control are good and have finite
virtual cohomological dimension. Their finite-coefficient cohomology
and filtered-union properties are specified below. For genus one this is exactly the scope of
Boggi and Zalesskii: their marked hyperelliptic group is the inverse
image of the unmarked hyperelliptic centralizer, so it is the entire
marked genus-one mapping class group \cite[Proposition~6.1 and Theorem~6.2, author pp.~15--17]{IVBZFinite2024}. It is not the
much smaller centralizer of a chosen involution in a punctured group.
Theorem~A \cite[p.~3]{IVBZFinite2024} applies to finite-index subgroups. The required inheritance
of goodness follows by finite-index cohomology comparison; the same
argument, \eqref{eq:aq-cubic-bridge-3-1}, and the Lyndon--Hochschild--Serre spectral sequence
give goodness for the virtually iterated free extensions occurring below.
After passage to torsion-free finite-index subgroups, the same
finite-rank free towers bound the cohomological dimension by the
length of the tower. Consequently, for every finite subgroup
\(H_0\) used below, of prime-power order,
\begin{equation}\label{eq:aq-cubic-bridge-3-2}
 C_{\widehat A_0}(H_0)=\overline{C_{A_0}(H_0)},\qquad
 N_{\widehat A_0}(H_0)=\overline{N_{A_0}(H_0)}.
\end{equation}
The only primes needed here are three for the translations and two
for the involution.

For the configuration kernel used below, write \(K_3^{\mathrm{ord}}\)
for the finite-index ordered subgroup of \(K_3\). It is an iterated
extension of finitely generated free groups. The exact completed
extensions above and the Lyndon--Hochschild--Serre spectral sequences
give goodness inductively; finite-coefficient cohomology is finite.
Finite-index passage gives goodness for \(K_3\rtimes\langle\iota\rangle\).
The ordered configuration kernel has finite cohomological dimension
by its finite-rank free tower. Its finite index therefore gives finite
virtual cohomological dimension for the displayed extension. To match the formulation with arbitrary
discrete \(\mathbb F_p[\widehat G]\)-modules, express such a module as the
filtered union of its finite continuous submodules. Discrete cohomology commutes with this union by the finite-rank free
resolutions and induction through the Lyndon--Hochschild--Serre
spectral sequences; continuous cochains commute with it by compactness. Thus no
goodness assertion for an arbitrary subgroup is being used.

\subsubsection{The mixed genus-one action and forgetting}\label{subsec:aq-cubic-bridge-4}

For \(g\in N\), Theorem~\ref{thm:iv-full} and
Corollary~\ref{cor:iv-zero-coordinate-modular} imply the
relation \((R)\) of Hatcher--Lochak--Schneps. Schneps gives the
explicit reduction to the pentagon \cite[p.~670]{C5ASchneps2006Automorphisms}. If read
first modulo the braid center, the possible central discrepancy has
zero exponent sum, so it vanishes integrally. Thus the HLS action
applies to every actual \(g\in N\).

Fix a pants decomposition \(P\). For a path of A- and S-moves from
\(P\) to \(Q\), set
\begin{equation}\label{eq:aq-cubic-bridge-4-1}
 W_g(P,Q)=\prod_i f_g(b_i^{\epsilon_i},c_i^{\epsilon_i})^{-1},
 \qquad \epsilon_i=1\text{ for A},\quad \epsilon_i=2\text{ for S},
\end{equation}
with the factors in path order. HLS's checks of the generating cycles
make this an actual path-independent product: each basic cycle has
product one, and disjoint move weights commute \cite[formula~(3), Lemma~6, Theorem~4 and Corollary~2, author pp.~20--25]{C5AHatcherLochakSchneps2000}. With the
convention \(\operatorname{Ad}(w)(z)=wzw^{-1}\), one has
\[
 W(P,Q)W(Q,Q')=W(P,Q'),\qquad
 W(hP,hQ)=hW(P,Q)h^{-1}.
\]
It follows directly that
\begin{equation}\label{eq:aq-cubic-bridge-4-2}
 \alpha_{g,P}(h)=W_g(P,hP)h
\end{equation}
is a homomorphism on the mixed mapping class group. It extends to its
full completion, restricts to the HLS automorphism on the pure subgroup,
and is the identity on the finite permutation quotient. It is therefore
an automorphism of the full mixed completion. Changing \(P\) gives
a pure inner correction.

Forgetting a marked point commutes with \eqref{eq:aq-cubic-bridge-4-1}. A move whose support
survives keeps its type and weight. A degenerate A-move becomes two
commuting boundary twists, so its commutator word has weight one.
An S-move remains a move on a one-holed torus when the target is stable.
After deleting inessential or repeated curves, this proves the actual
forgetting identity for compatible representatives, and a pure inner
identity for other based choices. This is a derivation for the arrows
used here, not an assumption that an unspecified ideal tower is respected.

Adding one marked point and using \eqref{eq:aq-cubic-bridge-3-1} shows also that the action on
closed-torus homology is conjugated by some integral invertible matrix.
The resulting automorphism of the punctured surface group sends each
puncture loop to a conjugate by that surface group. Indeed the point-push
of a puncture loop is a separating twist enclosing the old and new
point, and \eqref{eq:aq-cubic-bridge-4-2} conjugates it by a pure class. The set of conjugates
by the completed surface group is closed, so the discrete peripheral
statement passes to completion.

We need two low-genus identifications with the positive braid action.
For the once-pointed torus, take the pants curve of \(u\); a single
S-move gives exactly \(\Phi_g\) on \(\Gamma^s\). For the
twice-pointed torus with \(P=\{a,c\}\), put
\[
 w_3=(ab)^3,\qquad e_1=w_3^2,\qquad G_g=f_g(w_3,c^2).
\]
The path \(\{a,c\}\to\{a,e_1\}\to\{b,e_1\}\) has weight
\(f_g(c,e_1)^{-1}f_g(a^2,b^2)^{-1}\). The braid identity
\[
 (w_3c)^2=(cw_3)^2=\Omega a^2
\]
and normalized IV give
\(f_g(c,e_1)=f_g(c^2,w_3)=G_g^{-1}\). Hence the HLS
representative is \(\operatorname{Ad}(G_g)\mathcal A_g\), where
\begin{equation}\label{eq:aq-cubic-bridge-4-3}
 \mathcal A_g(a)=a,\quad
 \mathcal A_g(b)=f_g(a^2,b^2)^{-1}b f_g(a^2,b^2),\quad
 \mathcal A_g(c)=P_g^{-1}cP_g,
 \quad P_g=f_g(ba^2b,c^2).
\end{equation}
Here \(P_g=G_g\): the factor \(a^{-2}\) in
\(ba^2b=w_3a^{-2}\) commutes with both arguments and disappears
from a commutator word. This calculation fixes the action formulas
and all inner-correction conventions needed below.

\subsubsection{The three-torsion configuration and a pure correction}\label{subsec:aq-cubic-bridge-5}

Fix once and for all the oriented torus
\(T=\mathbb R^2/\mathbb Z^2\), with its nine points \(T[3]\)
individually labeled, and put
\[
 \mathcal G=\Gamma_{1,[9]},\qquad
 P_9=\Gamma_{1,9},\qquad H_3=T[3]\subset\mathcal G
\]
for the translation subgroup. All geometric maps below are fixed from
this initial marking, independently of \(g\).

Apply the finite-three-subgroup theorem to \(P_9H_3\). Since
\(\alpha_g\) fixes the permutation quotient, there are
\(e\in\widehat P_9\) and a discrete subgroup of translations in
the required permutation cosets such that
\[
 \alpha_g(h)=e h' e^{-1},\qquad h'\in P_9h\quad(h\in H_3).
\]
Its homology action is trivial, by the homology covariance established
above. Nielsen realization in the punctured case realizes this subgroup
conformally. The needed cusp scope is explicit in Kerckhoff \cite[Section~IV, pp.~254--257]{C5AKerckhoff1983}; his extension is not restricted to the closed
surface hypothesis at the start of the paper. A finite conformal
automorphism of a torus with trivial homology action is a translation.
Thus the realized points are exactly the three-torsion of a marked
complex torus \(T'\).

The labeled isomorphism \(H_3\to T'[3]\) determines a matrix in
\(\mathrm{GL}_2(\mathbb F_3)\). Lift it to
\(\mathrm{GL}_2(\mathbb Z)\); its determinant is
\(\varepsilon=\pm1\). This gives a homeomorphism \(d\) fixing
all nine labels and satisfying \(h'=dhd^{-1}\), possibly reversing
orientation. The latter possibility is excluded as follows.

The quotient \((T\setminus T[3])/H_3\) is a once-punctured torus.
Its surface group \(F_2\) has the covering subgroup
\(\Pi_9=\ker(F_2\to(\mathbb Z/3)^2)\). If \(\eta\) is the
point-pushing automorphism supplied above, the outer action induced by
\(\eta^{-1}ed\) centralizes \(H_3\). Conjugation identifies
\(\widehat F_2\) with the preimage of this outer translation action
in \(\operatorname{Aut}(\widehat\Pi_9)\): the kernel is
\(\operatorname{Inn}(\widehat\Pi_9)\), and the open-subgroup
centralizer is trivial. Therefore this outer normalizer extends to
an automorphism \(\Theta\) of \(\widehat F_2\), acting trivially
on \((\mathbb Z/3)^2\). It sends the puncture commutator to a
conjugate of its \(\varepsilon\)-th power. In the free class-two
quotient this says
\[
 \det\Theta^{\mathrm{ab}}=\varepsilon,
 \qquad\det\Theta^{\mathrm{ab}}\equiv1\pmod3.
\]
Hence \(\varepsilon=1\).

We have proved that a pure correction of \(\alpha_g\) fixes
\(H_3\) pointwise. Denote the corrected automorphism by
\(\alpha'_g\). The discrete normalizer of \(H_3\) is
\[
 H_3\rtimes\mathrm{SL}_2(\mathbb Z).
\]
To see this, choose a representative normalizing the translations,
using the same extremal-map uniqueness argument as in Subsection~\ref{subsec:aq-cubic-bridge-6}.
Descend it to the once-punctured quotient torus and lift its mapping
class; the choices differ by a
translation, and the unique lift fixing the origin is the linear class.
The origin stabilizer \(\mathcal N_0=\mathrm{SL}_2(\mathbb Z)\)
has its full topology because forgetting the other eight marked points
is a left inverse. Formula \eqref{eq:aq-cubic-bridge-3-2} now gives preservation of
\(\widehat{\mathcal N_0}\), and forgetting gives
\begin{equation}\label{eq:aq-cubic-bridge-5-1}
 \alpha'_g|_{\widehat{\mathcal N_0}}
   =\operatorname{Ad}(c_{2,g})\Phi_g^s.
\end{equation}
In particular \(\alpha'_g\) fixes the central involution
\(\iota=-1\) of \(\mathcal N_0\).

\subsubsection{The involution centralizer and the added points}\label{subsec:aq-cubic-bridge-6}

Put \(C_0=C_{\mathcal G}(\iota)\). The quotient sphere
\(S=T/\iota\) has four branch points \(b_0,b_1,b_2,b_3\), with
\(b_0\) the image of the origin, and four further marked points
\(t_1,\ldots,t_4\), the images of the pairs
\(\pm(T[3]\setminus0)\). Let \(\mathcal D\) fix \(b_0\)
and preserve the two displayed sets. Discretely,
\begin{equation}\label{eq:aq-cubic-bridge-6-1}
 1\longrightarrow\langle\iota\rangle
 \longrightarrow C_0\longrightarrow\mathcal D\longrightarrow1.
\end{equation}
Here liftability is checked directly from the double-cover character:
each branch loop has monodromy one and each other puncture loop zero.
Every indicated sphere class preserves that character.

The existence of a commuting representative is not attributed to a
closed-surface theorem with a changed hypothesis. On the punctured
hyperbolic surface \(T\setminus T[3]\), choose the extremal
representative of a class centralizing the conformal involution.
Composing on either side with \(\iota\) gives two extremal maps
in the same class. Finite-type existence and uniqueness follow from
Gardiner and Hu \cite[Section~5, Theorem~1; Section~8, Theorem~6;
author pp.~14--15, 22]{C5AGardinerHu2009}. The remaining conformal map homotopic to the
identity is the identity on this punctured hyperbolic surface. Thus the
representative commutes with \(\iota\). Birman--Hilden Theorem 1
then supplies the required fiber-preserving isotopy. Its actual
statement allows punctured orientable surfaces; for a branched cover it
excludes the closed sphere and closed torus, neither of which is our
upstairs surface \cite[Theorem~1, p.~424]{C5ABirmanHilden1973}. The involution fixes
each branch point, as that theorem requires. The separate erratum \cite{C5ABirmanHildenErratum} leaves
Theorems 1--4 unchanged.

For the full topology, add the three points \(T[2]\setminus0\)
upstairs. Write
\[
 \mathcal G^+=\Gamma_{1,[9]+[3]},\qquad
 C_0^+=C_{\mathcal G^+}(\iota).
\]
Forgetting them maps \(C_0^+\) isomorphically onto \(C_0\).
Surjectivity follows from the commuting representative, which preserves
the fixed-point set. For injectivity, a representative in the forgetting
kernel is fiber-preserving and isotopic to the identity on
\(T\setminus T[3]\). Birman--Hilden makes that isotopy
fiber-preserving. It therefore preserves the three additional fixed
points throughout, proving triviality in the marked group as well.
In particular the discrete centralizer of \(\iota\) in the
three-point configuration kernel \(K_3\) is trivial.

After removing all twelve points, the cover is unbranched. Its surface
group \(\Pi^+\) is an open subgroup of index two of the free group
\(\Phi_8=\pi_1(S\setminus\{b_i,t_j\})\). Asada's genus-zero
faithfulness theorem makes the completed pure sphere mapping class
group act faithfully on \(\widehat\Phi_8\), and the mixed extension
is also faithful because puncture permutations are visible on peripheral
conjugacy classes \cite[introductory theorem, parts~(i)--(ii)]{C5AAsada2001}.
The lift extension can be written inside
\[
 \operatorname{Aut}_{\chi}(\widehat\Phi_8)\big/
 \operatorname{Inn}(\widehat\Pi^+),
\]
where \(\chi\) is its two-sheeted character. Restriction from this
group to \(\operatorname{Out}(\widehat\Pi^+)\) is injective: after an inner
adjustment, an automorphism trivial on the open subgroup is trivial
on the whole free group, by its trivial open-subgroup centralizer.
The natural map of \(\widehat{C_0^+}\) into this lift extension
is injective as well. Its quotient by the finite deck group is detected
by Asada faithfulness on \(\widehat{\mathcal D}\); its remaining
deck involution is detected by its permutation of the eight non-branch
punctures upstairs. It fixes the four removed branch points; those four
do not detect it.
These facts prove that \(\widehat{C_0^+}\) embeds in
\(\widehat{\mathcal G^+}\).

The kernel of \(\widehat{\mathcal G^+}\to\widehat{\mathcal G}\)
is exactly \(\widehat K_3\), by the successive free-kernel argument
in Subsection~\ref{subsec:aq-cubic-bridge-3} and the finite-index ordered configuration subgroup.
Apply \eqref{eq:aq-cubic-bridge-3-2} to \(K_3\rtimes\langle\iota\rangle\). Its hypotheses
hold by the virtually iterated free description, and the discrete
centralizer in \(K_3\) was just shown to be trivial. Therefore
\[
 C_{\widehat K_3}(\iota)=1.
\]
It follows that no kernel is introduced on forgetting the added points.
We have proved the effective completed identifications
\begin{equation}\label{eq:aq-cubic-bridge-6-2}
 C_{\widehat{\mathcal G}}(\iota)=\widehat{C_0},\qquad
 \widehat{C_0}/\langle\iota\rangle=\widehat{\mathcal D}.
\end{equation}
Thus \(\alpha'_g\) induces an actual automorphism \(\delta_8\)
of the indicated mixed eight-point group.

\subsubsection{Identification of the GT parameter}\label{subsec:aq-cubic-bridge-7}

The pure subgroup \(P_8=\widehat\Gamma_{0,8}\) of
\(\widehat{\mathcal D}\) is characterized upstairs by fixing all
four pairs and acting trivially on \(T[2]\). The permutation action
of \(\alpha'_g\) preserves the first condition, and the integral
homology covariance preserves the second. On
\[
 \mathcal D/\Gamma_{0,8}\simeq S_3\times S_4,
\]
the induced automorphism is conjugation by a permutation
\(\sigma_2\) of \(b_1,b_2,b_3\), and is the identity on the
four \(t_j\)-labels.

The human rigidity theorem gives
\[
 \operatorname{Out}(\widehat\Gamma_{0,n})\simeq\widehat{\mathrm{GT}}\times S_n
 \quad(n\ge5)
\]
for the full set of primes. The full-GT identification and the natural
projection to the five-point configuration are explicit in Hoshi, Minamide and Mochizuki
\cite[Definition~2.7 and Corollary~2.8(i), author pp.~31--32]{C5AHoshiMinamideMochizuki2022};
their Corollary~2.6, author p.~29, supplies the permutation factor.
Write the outer class of \(\delta_8|_{P_8}\) as \((g',\sigma)\).
Comparing conjugation by mixed elements over \(S_3\times S_4\)
gives
\[
 \sigma\pi\sigma^{-1}=\sigma_2\pi\sigma_2^{-1}
 \qquad(\pi\in S_3\times S_4).
\]
The centralizer of these disjoint symmetric groups in \(S_8\) is
trivial, since their orbit sizes are three, four and one. Hence
\(\sigma=\sigma_2\).

Retain the four branch points and one \(t_j\), forgetting the
other three \(t_i\). Upstairs this forgets all marked torus points
except the pair \(\pm t_j\), and takes the quotient by the
central involution that exchanges that pair. The resulting pure
twice-pointed group is \(B_4/\langle\Omega\rangle\). By
Subsection~\ref{subsec:aq-cubic-bridge-4} its action is \(\mathcal A_g\) up to an inner
automorphism, so its five-point pure restriction has GT parameter
\(g\). The rigidity decomposition and its natural projection give
parameter \(g'\) for the same restriction. Therefore \(g'=g\).

Now forget \(b_1,b_2,b_3\), keeping \(b_0,t_1,\ldots,t_4\).
Let \(\mathcal D_5\) be the mixed group fixing \(b_0\) and
permuting the four other points. The induced pure outer class is
\((g,1)\). This descends on the mixed group as well. Indeed an
element in the mixed forgetting kernel, after applying \(\delta_8\)
and projecting, centralizes the whole pure five-point group. That
centralizer is trivial: rigidity detects its permutation, and the pure
group has trivial center. Thus the kernel is preserved. After the
appropriate pure inner adjustment, two resulting automorphisms agree
on the pure subgroup and hence on the mixed group by the same
centralizer argument. We obtain
\begin{equation}\label{eq:aq-cubic-bridge-7-1}
 \delta_5=\operatorname{Ad}(c_{3,g})\mathcal A_g.
\end{equation}
Every forgetting correction has now been accounted for as an actual
inner automorphism in its target; none was discarded as a matrix scalar.

\subsubsection{The fixed orbifold morphism and the integral marking}\label{subsec:aq-cubic-bridge-8}

The double cover of \(S\) branched at the four \(t_j\) has two
points above \(b_0\). Order them once as \(O',P'\). The unique
lift of a sphere mapping class fixing each of these two points
identifies \(\mathcal D_5\) with \(\mathcal E=\Gamma_{1,2}\).
The positive half twists in the sphere lift to the positive chain
twists \(a,b,c\). The composite of fixed geometric maps is
\begin{equation}\label{eq:aq-cubic-bridge-8-1}
 \mathcal N_0\longrightarrow C_0\longrightarrow\mathcal D
 \longrightarrow\mathcal D_5\simeq\mathcal E.
\end{equation}
It kills \(\iota\), and hence defines a fixed homomorphism
\(\varphi:\overline\Gamma\to\mathcal E\).

We verify its image and kernel by an actual orbifold morphism, not by
an unmarked isomorphism of complex curves. The quartic-to-Mordell
construction and its moduli interpretation are human antecedents:
Nakamura, Tsunogai and Yasuda
\cite[Sections~2.11--2.19, pp.~435--437]{C5ANakamuraTsunogaiYasuda2010}. Their arithmetic compatibility statements concern
Galois elements; the compatibility for the full group on \(N\)
is supplied by Subsections~\ref{subsec:aq-cubic-bridge-4}--\ref{subsec:aq-cubic-bridge-7}. For
\[
 E:y^2=x^3+a_4x+a_6,
\]
the four branch points are the roots of the three-division polynomial
\(3x^4+6a_4x^2+12a_6x-a_4^2\). Therefore the new double cover is
\[
 t^2=x^4+2a_4x^2+4a_6x-a_4^2/3.
\]
The substitutions
\[
 X=(t+x^2+a_4)/2,\quad Z=X-a_4/3,\quad Y=Xx+a_6/2
\]
give
\begin{equation}\label{eq:aq-cubic-bridge-8-2}
 Y^2=Z^3+d,\qquad d=(4a_4^3+27a_6^2)/108,
 \quad O'=\infty,\quad P'=(-a_4/3,-a_6/2).
\end{equation}
The ordering is explicit: \(O'\) is the branch at infinity with
\(t/x^2\to+1\); the other branch gives \(P'\).

The rigidification of the elliptic moduli stack by its generic
involution has the presentation
\[
 \mathcal M_{1,1}^{\mathrm{rig}}
 =[(\{(a_4,a_6):d\ne0\})/\mathbb G_m],
\]
with weights \((2,3)\). Adjoin \(c\) with \(c^6=d\), of weight
one. After dividing by \(\mathbb G_m\), the coordinates
\[
 Z_0=-a_4/(3c^2),\qquad Y_0=-a_6/(2c^3)
\]
satisfy \(Y_0^2=Z_0^3+1\). Conversely, with \(c=1\),
\(a_4=-3Z_0,a_6=-2Y_0\). The deck change \(c\mapsto\zeta c\)
acts by
\[
 (Z_0,Y_0)\longmapsto(\zeta^{-2}Z_0,\zeta^{-3}Y_0).
\]
Thus the morphism in \eqref{eq:aq-cubic-bridge-8-1} is precisely the isomorphism
\begin{equation}\label{eq:aq-cubic-bridge-8-3}
 \mathcal M_{1,1}^{\mathrm{rig}}
 \simeq[(E_0\setminus O)/\mu_6],
 \qquad E_0:Y_0^2=Z_0^3+1,
\end{equation}
followed by the inclusion of the fiber over the residual gerbe of
\(E_0\) in the moduli stack of ordered twice-pointed elliptic curves.
In these coordinates
\[
 j=-1728Z_0^3,\qquad j-1728=-1728Y_0^2.
\]
The orbifold has one point of order three, one of order two and one
puncture. Its orbifold fundamental group is \(C_2*C_3\). The
cover \(E_0\setminus O\to[(E_0\setminus O)/\mu_6]\) induces
the abelianization onto \(\mu_6\): the two finite factors have
orders two and three, and a loop around the removed point has
primitive sixth-root monodromy. Its kernel is exactly \(K_{\mathrm{mod}}\).

In the Teichm\"uller presentation of \(\mathcal M_{1,1}\), the
residual gerbe of \(E_0\) has stabilizer the order-six subgroup
of \(\Gamma^s\). Pulling back the universal punctured elliptic
curve to that gerbe gives the quotient stack on the right of \eqref{eq:aq-cubic-bridge-8-3}.
The Teichm\"uller upper half-plane is contractible, and its
order-six stabilizer contracts equivariantly to its fixed point.
The fundamental-group exact sequence of this pullback therefore
identifies its group with the preimage of that stabilizer. Conjugate
once to put it at \(\langle r_s\rangle\), and set
\[
 J_3=\pi^{-1}(\langle r_s\rangle)\subset\mathcal E.
\]
We have proved a discrete isomorphism, with the marked kernels,
\begin{equation}\label{eq:aq-cubic-bridge-8-4}
 \varphi:\overline\Gamma\xrightarrow{\sim}J_3,
 \qquad \varphi(K_{\mathrm{mod}})=\Pi.
\end{equation}
In particular its homology matrix is unimodular over \(\mathbb Z\).

There is no hidden completion issue in \eqref{eq:aq-cubic-bridge-8-4}. The group \(\Pi\)
has its full topology in \(\mathcal E\) by \eqref{eq:aq-cubic-bridge-3-1}, and has index
six in \(J_3\). An element of \(\widehat{J_3}\) killed in
\(\widehat{\mathcal E}\) projects trivially to the finite
six-group and is therefore in \(\widehat\Pi\), where it is
trivial. The image is exactly
\(\widehat\pi^{-1}(\langle r_s\rangle)\), by the completed
Birman exact sequence. Hence \eqref{eq:aq-cubic-bridge-8-4} remains an isomorphism of the
actual full completions and carries \(\widehat K_{\mathrm{mod}}\) onto
\(\widehat\Pi\).

The matrix can be fixed effectively. Let \(B_0\) be its matrix
from the basis \(([k_1],[k_2])\) to \(([\xi_1],[\xi_2])\).
The quotient \(\pi\varphi\) is the abelianization onto \(C_6\).
Specifically, \(r\) maps to \(r_s^2\) or \(r_s^{-2}\),
not to \(r_s\), while \(s\) maps to \(r_s^3\).
Thus \(r\) acts by a primitive order-three rotation, and
\[
 B_0CB_0^{-1}=R\quad\hbox{or}\quad R^{-1}.
\]
Two explicit unimodular solutions are respectively
\begin{equation}\label{eq:aq-cubic-bridge-8-5}
 B_+=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 B_-=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\end{equation}
The ratio of \(B_0\) with the appropriate one centralizes \(R\)
and lies in \(\mathrm{GL}_2(\mathbb Z)\). Such matrices are
exactly the six units of \(\mathbb Z[\omega]\), namely powers
of \(R_+\). Conjugating \(\varphi\) once by a fixed lift of
the inverse rotation in \(J_3\) therefore makes its homology
matrix exactly \(B_+\) or \(B_-\). This adjustment is made
once, independently of \(g\).

Combined with \eqref{eq:aq-cubic-bridge-2-6}, the compact cubic homology is identified with
the point-pushing lattice over \(\mathbb Z_2\) through one of
the two fixed matrices
\begin{equation}\label{eq:aq-cubic-bridge-8-6}
 B_+J=\begin{pmatrix}2&1\\1&2\end{pmatrix},\qquad
 B_-J=\begin{pmatrix}1&-1\\-1&-2\end{pmatrix}.
\end{equation}
Their determinants are \(3\) and \(-3\), both two-adic units.
This supplies the requested common integral marking rather than an
abstract isomorphism of orders.

At the prime three, \(J\) is not a lattice isomorphism and we make
no such assertion. The scalar comparison nevertheless remains integral.
Write \(Z_{H,g}\) for the compact-cover matrix in its displayed basis.
Both \(Z_{H,g}\) and \(Z_{K_{\mathrm{mod}},g}\) commute with \(C\), because
\(\lambda_g=1\), and naturality gives
\[
 JZ_{H,g}=Z_{K_{\mathrm{mod}},g}J.
\]
The centralizer of \(C\) is \(\widehat{\mathbb Z}[C]\), a commutative ring, and
\(J=2I+C\). Hence \(J(Z_{H,g}-Z_{K_{\mathrm{mod}},g})=0\). Multiplication
by \(3=\det J\) is injective on \(\widehat{\mathbb Z}\), so \(J\) is
injective and \(Z_{H,g}=Z_{K_{\mathrm{mod}},g}\) on the entire integral lattice
in their respective fixed bases. This proves equality of the integral
scalars at every coefficient prime while retaining the actual index-three
geometric map.

\subsubsection{The inner corrections and the actual scalar}\label{subsec:aq-cubic-bridge-9}

Because \eqref{eq:aq-cubic-bridge-8-1} is a fixed composite of the maps already checked,
equations \eqref{eq:aq-cubic-bridge-5-1} and \eqref{eq:aq-cubic-bridge-7-1} give
\[
 \mathcal A_g\varphi
   =\operatorname{Ad}(h_{0,g})\varphi\Phi_g
 \qquad(h_{0,g}\in\widehat{\mathcal E}).
\]
Put
\[
 \widetilde A_g=A_g(a^2,b^2),\qquad
 \Psi_g=\operatorname{Ad}(\widetilde A_g^{-1})\mathcal A_g.
\]
The signed identity \eqref{eq:aq-cubic-bridge-2-1}, evaluated at \(a,b\), says that
\(\Psi_g\) fixes \(ab\). Also
\[
 \pi\mathcal A_g=\Phi_g^s\pi,
\]
because the forgotten arguments of \(P_g\) are
\((uv)^3u^{-2}\) and \(u^2\), which commute. Hence
\(\Psi_g\) preserves \(\widehat\Pi\) and
\(\widehat{J_3}\). We have
\begin{equation}\label{eq:aq-cubic-bridge-9-1}
 \Psi_g\varphi=\operatorname{Ad}(h_g)\varphi\Phi_g,
 \qquad h_g=\widetilde A_g^{-1}h_{0,g}.
\end{equation}
In fact \(h_g\in\widehat{J_3}\). The map
\(\pi\varphi\) is the abelianization onto the six-group, and
\(\Phi_g\) acts trivially on that quotient. Applying \(\pi\)
to \eqref{eq:aq-cubic-bridge-9-1}, while using that \(\Psi_g\) fixes the six-group,
shows that \(\pi(h_g)\) centralizes \(\langle r_s\rangle\).
Here the projection is to the full profinite completion of
\(\Gamma^s\), not only to its congruence matrix quotient.
Modulo the central involution the required centralizer is the
factor-centralizer in \(C_2\amalg C_3\). Its full preimage is
\(\langle r_s\rangle\), so \(h_g\in\widehat{J_3}\).

Let \(M_g\) be the action of \(\mathcal A_g\) on
\(\widehat\Pi^{\mathrm{ab}}\). Equivariance of \(\pi\), \eqref{eq:aq-cubic-bridge-2-2},
and \eqref{eq:aq-cubic-bridge-2-4} show that \(M_g\) commutes with both \(U\) and
\(L\). Their common integral centralizer consists of scalars.
Moreover \(P_g\in\widehat\Pi\), since its forgotten arguments
commute. Both \(ba^2b=(ab)^3a^{-2}\) and \(c^2\) commute
with \(a\), so \([P_g,a]=1\). Therefore
\[
 \mathcal A_g(\xi_1)=P_g^{-1}\xi_1P_g.
\]
The scalar \(M_g\) fixes the primitive first basis vector, and hence
\begin{equation}\label{eq:aq-cubic-bridge-9-2}
 M_g=I\quad\hbox{on the entire }\widehat{\mathbb Z}^2.
\end{equation}
The action of \(\Psi_g\) on that lattice is consequently
\[
 q_F(A_g)^{-1}=T_g.
\]
On the other side of \eqref{eq:aq-cubic-bridge-9-1}, conjugation by \(h_g\) acts by
\(R_+^{j_g}\), for some \(j_g\in\mathbb Z/6\), and
\(\varphi\Phi_g\varphi^{-1}\) acts by
\(B_\varepsilon Z_{K_{\mathrm{mod}},g}B_\varepsilon^{-1}\). We have obtained
the full integral equality
\begin{equation}\label{eq:aq-cubic-bridge-9-3}
 T_g=R_+^{j_g}B_\varepsilon Z_{K_{\mathrm{mod}},g}B_\varepsilon^{-1}
 \qquad\text{on }\widehat\Pi^{\mathrm{ab}},
\end{equation}
with \(B_\varepsilon\) the one fixed matrix in \eqref{eq:aq-cubic-bridge-8-5}.
Combining this with the compact identification \eqref{eq:aq-cubic-bridge-8-6} proves \eqref{eq:aq-cubic-bridge-1-1}.

Finally Proposition~\ref{prop:aq-cubic-local-character} gives
\[
 \chi_{\mathrm{cub}}|_{\mu_6}=0,\qquad \chi_{\mathrm{cub}}(z^{-1})=\chi_{\mathrm{cub}}(z),\qquad
 \chi_{\mathrm{cub}}(T_{g,2})=\frac{\log T_{g,2}}{4(1+2\omega)}\pmod2=\tau(g).
\]
Apply it to \eqref{eq:aq-cubic-bridge-9-3}. This proves \eqref{eq:aq-cubic-bridge-1-2}, completing the bridge on
\(N\). The prescribed sign is determined separately below.

\end{proof}

\subsection{The prescribed integral sign}
\label{subsec:aq-cubic-prescribed-sign}

\begin{proposition}[The integral frame sign]
\label{prop:aq-cubic-prescribed-integral-sign}
With the fixed marking of Theorem~\ref{thm:aq-cubic-fixed-integral-comparison},
\[
 T_g=(-1)^{\psi_3(g)}z_g^\varepsilon \qquad(g\in N).
\]
The sign is one on \(D_{\mathrm{rad}}\). The two possible orientations
give the same quadratic-character conclusions.
\end{proposition}
\sourcecredit{The source cited with this argument is \citet[Definition~14 and Lemma~15]{C5AH17RelationIV2026}.
The component results used here are Theorem~\ref{thm:aq-cubic-fixed-integral-comparison}, Lemma~\ref{lem:aq-harmonic-modular-normalization}, with their source credits.}

\paragraph{Proof idea.}
The actual projective modular quotient at three detects the action on
the compact lattice modulo two. It removes the cubic rotation, and the
already identified companion character then determines the remaining sign.

\begin{proof}
\leavevmode\par
\proofanchor{prop:aq-cubic-prescribed-integral-sign:proof}

Theorem~\ref{thm:aq-cubic-fixed-integral-comparison} gives
\(T_g=e_gz_g^\varepsilon\) with \(e_g\in\mu_6\), for \(g\in N\).
Its root factor can be determined using the actual modular quotient
at three. In \(\operatorname{PSL}_2(\mathbb F_3)\), the images of
\(k_1=[s,r]\) and \(k_2=[s,r^2]\) have representatives
\[
 \begin{pmatrix}1&1\\1&2\end{pmatrix},\qquad
 \begin{pmatrix}1&2\\2&2\end{pmatrix}.
\]
Their product has representative
\(\left(\begin{smallmatrix}0&1\\2&0\end{smallmatrix}\right)\).
These are the three distinct nonidentity commuting involutions.
Since \(K_{\mathrm{mod}}\) is free of rank two, the induced quotient of
\(K_{\mathrm{mod}}^{\mathrm{ab}}/2K_{\mathrm{mod}}^{\mathrm{ab}}\) is therefore an isomorphism onto this four-group.
For \(g\in N\), Lemma~\ref{lem:aq-harmonic-modular-normalization} makes its
action on this quotient the identity. The compact comparison lattice
has determinant three, a unit modulo two, so \(z_g\equiv1\pmod2\).
The normalized \(T_{g,2}\) is also one modulo two. Reduction of
\(\mu_6\) to \(\mathbb F_4^\times\) has kernel \(\{1,-1\}\);
hence \(e_g\in\{1,-1\}\).

On the principal norm-one group \(1+4O\), the Hilbert--90
calculation gives \(\beta_1=0\). As
\(\beta_1(-1)=1\) and \(\beta_1(z_g)=\psi_3(g)\), we obtain
\[
 e_g=(-1)^{\psi_3(g)}.
\]
This uses the integral comparison already proved, rather than deriving
it from a finite quotient. On the subgroup
\(D_{\mathrm{rad}}=\ker\lambda\cap\bigcap_{q\ {\rm prime}}\ker\rho_q\),
the half-character \(\psi_3\) vanishes, so the sign is one.
The subscript distinguishes it from the relative kernel denoted
\(D\) elsewhere in the tome.

\end{proof}

\subsection{The harmonic parity and the historical cubic sign}
\label{subsec:aq-cubic-harmonic-parity}

The affine-lattice method occurs in the historical H17 proof
\cite[Definition~14 and Lemma~15]{C5AH17RelationIV2026}.
The comparison below retains its exact harmonic parity and identifies its lattice scalar with the cubic beta value.
The unit scalar denoted \(\nu_g\) in this subsection is distinct from
the quadratic character \(\nu_3\).

\begin{proposition}[The harmonic parity in the cubic comparison]
\label{prop:aq-cubic-harmonic-parity}
For \(g\in N\), define \(a_2(g)=m_g\bmod2\) by
\(W_{g,3}\bmod3=S^{m_g}\), where \(S=ULU\).
Then
\[
 a_2(g)=\psi_3(g).
\]
Writing \(\nu_g=B_g(\omega,\omega)\), one integral identification of
the quadratic orders gives either
\[
 T_g=(-1)^{a_2(g)}\nu_g
 \qquad\text{or}\qquad
 T_g=(-1)^{a_2(g)}\overline{\nu_g}.
\]
The sign is one on \(D_{\mathrm{rad}}\). Cube membership and the
scalar modulo-eight bit do not require a uniform orientation.
\end{proposition}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-harmonic-modular-normalization}, Theorem~\ref{thm:aq-all-odd-companion-equality}, Proposition~\ref{prop:aq-cubic-prescribed-integral-sign}, with their source credits.}

\paragraph{Proof idea.}
The marked projective quotient at three detects the harmonic parity in
the modular translation lattice modulo two. The actual affine action
then determines its sign modulo four. Hilbert 90 and the companion
identity give \(a_2=\psi_3\). Finally an integral translation calculation
identifies the historical lattice scalar with the specified beta value.

\begin{proof}
\leavevmode\par
\proofanchor{prop:aq-cubic-harmonic-parity:proof}
The basis \(a_\ast,b_\ast\) below belongs to the modular commutator
and is unrelated to the chain twists \(a,b,c\). The rotation matrix
\(J_6\) is distinct from the degree-three lattice map \(J\).
Let \(N=\ker(\lambda,\rho_2)\). The already printed modular
normalization gives \(\widetilde q\Phi_g=\widetilde q\) on \(N\).
Write \(\overline\Gamma=C_2*C_3=\langle s,r\mid s^2=r^3=1\rangle\),
\(u=r^{-1}s\), and let \(F\) be its pure index-six free subgroup.
The normalized harmonic frame has
\[
 \Phi_g(u)=u,\qquad \Phi_g(s)=\beta_gs\beta_g^{-1},\qquad
 W_g=q(\beta_g)^{-1}.
\]
Here \(\beta_g\in\widehat F'\) by the zero exponent sums in
Section~\ref{sec:aq-normalized-GF1};
Lemma~\ref{lem:aq-harmonic-modular-normalization} supplies the
actual signed modular normalization. There is no new choice of a
signed lift. More explicitly, lifting the harmonic frame equation to
\(\widehat B_3\) can only introduce \(c^e\), where
\(c=(uv)^3\). Both sides have braid exponent sum three at
\(\lambda_g=1\), so \(6e=0\) in \(\widehat{\mathbb Z}\).
Its torsion-freeness gives \(e=0\). Thus the frame equation is signed
exactly, before reduction at three. Put
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad S=ULU.
\]
The harmonic parity is defined by
\[
 W_{g,3}\bmod3=S^m,\qquad a_2(g)=m\bmod2.
\]
We prove \(a_2=\psi_3\) on \(N\), with the positive-root
Schreier convention of the tome.

\paragraph{One actual modular lattice.}
Let \(K_{\mathrm{mod}}=\overline\Gamma'\). It is free of rank two, with basis
\[
 a_\ast=ru^{-2},\qquad b_\ast=u^4r.
\]
Indeed \(u a_\ast u^{-1}=b_\ast^{-1}\), \(u b_\ast u^{-1}=b_\ast a_\ast\), and \(r=a_\ast u^2\).
Thus \(\langle a_\ast,b_\ast\rangle\) is normal and its quotient is the
cyclic abelian quotient of order six. The index-six torsion-free
subgroup of \(C_2*C_3\) has rank two. The boundary identity is
\([a_\ast,b_\ast]u^6=1\). All these are identities in the discrete free
product, so they also hold in its full profinite completion.
In the basis \(([a_\ast],[b_\ast])\) of \(K_{\mathrm{mod}}^{\rm ab}\), conjugation by
\(u\) has matrix
\[
 J_6=\begin{pmatrix}0&1\\-1&1\end{pmatrix},\qquad J_6^3=-I.
\]
The equation \(u^6\in[K_{\mathrm{mod}},K_{\mathrm{mod}}]\) splits the quotient by \([K_{\mathrm{mod}},K_{\mathrm{mod}}]\)
as \(K_{\mathrm{mod}}^{\rm ab}\rtimes C_6\), with this action. Also
\(s=a_\ast u^3\), exactly. The same quotient after full completion has
translation module \(\widehat{\mathbb Z}^2\).

Let \(Z_g\) be the automorphism induced by \(\Phi_g\) on this
translation module, and let \(v_g\) be the image of \(\beta_g\).
Since \(\Phi_g(u)=u\), one has \(Z_gJ_6=J_6Z_g\). Since
\(\beta_g\in\widehat K_{\mathrm{mod}}\), the identity for \(\Phi_g(s)\),
written in the displayed semidirect product, gives
\begin{equation}\label{eq:aq-cubic-a2-affine}
 (Z_g-I)e_1=2v_g,\qquad e_1=[a_\ast].
\end{equation}
This equation uses the same actual \(\Phi_g\) on both sides.

\paragraph{The coefficient-three reduction detects \(v_g\bmod2\).}
The projectivization of the signed modular map modulo three sends
\(u\) to an element of order three. Direct evaluation gives
\[
 q_3(a_\ast)=S=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 q_3(b_\ast)=\begin{pmatrix}2&2\\2&1\end{pmatrix}
 \quad\text{in }\operatorname{SL}_2(\mathbb F_3).
\]
Their projective classes are distinct commuting involutions, whose
product is a third nonidentity involution. Consequently the restriction
of this map identifies \(K_{\mathrm{mod}}^{\rm ab}/2K_{\mathrm{mod}}^{\rm ab}\) with its
four-element projective image. The class of \(s=a_\ast u^3\) is the
class of \(a_\ast\), since \(q_3(u)^3=I\).

Modular normalization and the signed harmonic frame equation show that
\(q_3(\beta_g)\) centralizes \(S\). Its centralizer in
\(\operatorname{SL}_2(\mathbb F_3)\) consists exactly of
\(\{I,S,-I,-S\}\): a commuting matrix is
\(\left(\begin{smallmatrix}x&y\\-y&x\end{smallmatrix}\right)\)
and determinant one means \(x^2+y^2=1\) in \(\mathbb F_3\).
Thus the stated harmonic parity is well defined. Taking the inverse from
\(W_g=q(\beta_g)^{-1}\) changes the exponent but not its parity.
It follows, in the actual four-element quotient, that
\[
 v_g\equiv a_2(g)e_1\pmod2.
\]
Equation~\eqref{eq:aq-cubic-a2-affine} gives
\((Z_g-I)e_1\equiv2a_2(g)e_1\pmod4\).
The vectors \(e_1,J_6e_1=-e_2\) form an integral basis, and \(Z_g\)
commutes with \(J_6\). Hence
\begin{equation}\label{eq:aq-cubic-a2-mod4}
 Z_g\equiv(-1)^{a_2(g)}I\pmod4.
\end{equation}

\paragraph{Comparison with the specified compact cubic scalar.}
The degree-three cover subgroup is \(V_3=F\cap K_{\mathrm{mod}}\). The map from
its compactification to the compactification for \(K_{\mathrm{mod}}\) has degree
three and is unramified: the latter has one cusp generated by
\(u^6\), and all three cusps upstairs have the same inertia.
Both compactifications have genus one. Its map on integral homology
has cokernel of order three, and is therefore an isomorphism at
coefficient two and modulo four. It intertwines the same actual
\(\Phi_g\). This proves that the specified cubic scalar \(z_g\)
satisfies
\[
 z_g\equiv(-1)^{a_2(g)}\pmod{4\mathbb Z_2[\omega]}.
\]
An interchange of the two embeddings of the quadratic order leaves
this congruence unchanged.

The Hilbert--90 character \(\beta_1\) is one on \(-1\) and zero
on the norm-one principal subgroup \(1+4\mathbb Z_2[\omega]\).
For the first value use the representative \(1+2\omega\), whose
norm is three. For the second, if \(z=1+4w\) and \(z\bar z=1\),
the unit \(h=(1+\bar z)/2\) satisfies \(\bar h/h=z\) and
\(N(h)=1-4N(w)\equiv1\pmod4\), so its defining norm parity is zero.
It follows that \(\beta_1(z_g)=a_2(g)\). Theorem~\ref{thm:aq-all-odd-companion-equality}, namely the
companion equality \(\beta_1(z_g)=\psi_3(g)\) now proves
\[
 \boxed{a_2(g)=\psi_3(g)\quad(g\in N).}
\]
On the full radical kernel \(D_{\mathrm{rad}}\), \(\rho_3=0\), hence both bits
are zero. This does not identify \(D_{\mathrm{rad}}\) with a coefficient-two or CM
kernel, nor prove any additional vanishing of relative characters.

\paragraph{The fixed historical lattice and the beta value.}
H17's scalar is the actual action on the abelianization of
\(K_{\mathrm{mod}}\). Its affine model sends
\(u\) to \((0,\zeta)\) and \(v\) to \((1,\zeta)\), where
\(\zeta=1+\omega\). The basis just used maps to
\[
 [a_\ast]\longmapsto\zeta=1+\omega,\qquad
 [b_\ast]\longmapsto\zeta^5=-\omega.
\]
Thus its matrix to the basis \((1,\omega)\) is
\[
 P=\begin{pmatrix}1&0\\1&-1\end{pmatrix},\qquad
 \det P=-1,\qquad PJ_6=M_\zeta P.
\]
This is an integral order marking. The compact-cover scalar agrees
with the same commutator-lattice scalar at every prime by
\eqref{eq:aq-cubic-bridge-2-6} and the integral cancellation following
\eqref{eq:aq-cubic-bridge-8-6}; the map of determinant three is not
inverted at the prime three.

To identify the beta value itself, write in the actual metabelian module
\[
 [f_g]=A_{f_g}(X,Y)[x,y],\qquad
 B_g(X,Y)=1+(X-1)(Y-1)A_{f_g}(X,Y).
\]
The affine images of the pure generators are
\[
 x=(0,\omega),\qquad y=(1+\zeta,\omega),\qquad
 [x,y]=((\omega-1)(1+\zeta),1)=(-3,1).
\]
Both \(x\) and \(y\) act on translations by \(\omega\).
Consequently the image of \(f_g\) is
\(\phi=-3A_{f_g}(\omega,\omega)\).
This evaluation is induced by the actual finite-order character in
each finite coefficient quotient, followed by its integral inverse
limit. It is not a formal substitution at an unrelated coefficient
prime. The image of \(\Phi_g(y)=f_g^{-1}yf_g\) has translation
\(1+\zeta+(\omega-1)\phi\), so
\[
 \Phi_g([x,y])=-3+(\omega-1)^2\phi
             =-3B_g(\omega,\omega).
\]
On the other hand the action on the same actual modular lattice sends
this translation to \(-3\nu_g^{\mathrm{lat}}\). Multiplication by
three is injective on the free rank-two
\(\widehat{\mathbb Z}\)-module \(\widehat{\mathbb Z}[\omega]\),
including at three. Hence
\[
 \nu_g^{\mathrm{lat}}=B_g(\omega,\omega)=\nu_g.
\]
Combining this equality, the parity equality just proved and
Proposition~\ref{prop:aq-cubic-prescribed-integral-sign} proves the
asserted signed formula and the full radical statement.

Conjugation of the quadratic order preserves cube membership; on a
norm-one scalar it is inversion. On the signed principal value in
\(1+4\mathbb Z_2[\omega]\), inversion has the same residue modulo
eight, because \((1+4w)^{-1}\equiv1-4w\equiv1+4w\pmod8\).
Thus the scalar bit is also independent of the orientation.
\end{proof}

\subsection{The arithmetic factor and its marking}
\label{subsec:aq-cubic-arithmetic-factor}

\begin{proposition}[The arithmetic cubic comparison]
\label{prop:aq-cubic-arithmetic-factor}
For \(\sigma\in H^{\mathrm{cyc}}\),
\begin{equation}\label{eq:aq-cubic-arith-a1}
 \tau(\sigma)=\nu_3(\sigma)+\psi_3(\sigma).
\end{equation}
In the integral CM marking transported from the Mordell construction,
the representation of \(E_3:y^2=x^3+1\) also satisfies
\begin{equation}\label{eq:aq-cubic-arith-a2}
 T_{\sigma,2}=\kappa(\sigma)\rho_{E_3,2}(\sigma),\qquad
 \kappa(\sigma)=\frac{\sigma(3^{1/4})}{3^{1/4}}
               =(-1)^{\psi_3(\sigma)}.
\end{equation}
For the actual compact cubic cover, an additional \(\mu_3\)-valued twist
and the possible inverse CM embedding must be retained.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Theorems~A--B, p.~155]{C5AHerfortRibes1985};
\citet[equations~(1.1)--(1.2), p.~432; Definition~4.7 and equation~(4.8);
Sections~4.3 and 4.14; Theorem~4.16 and its proof, pp.~443--446]{C5ANakamuraTsunogaiYasuda2010};
\citet[Theorem~2.2, pp.~3--4]{C5APapikian2004};
\citet[Theorem~I.4.16, pp.~49--50]{MilneCFT}.
The component results used here are Proposition~\ref{prop:aq-cubic-local-character}, Theorem~\ref{thm:aq-all-odd-companion-equality}, with their source credits.}

\paragraph{Proof idea.}
The marked formula of Nakamura--Tsunogai--Yasuda identifies the arithmetic
frame and its positive Kummer exponent. A direct tangential calculation
checks the same normalization. Explicit isomorphisms between the Mordell
curve, the equianharmonic Legendre fiber and the actual cubic cover retain
the finite twists. The character \(\chi_{\mathrm{cub}}\) kills those twists.

\begin{proof}
\leavevmode\par
\proofanchor{prop:aq-cubic-arithmetic-factor:proof}

\subsubsection{A direct normalization for the arithmetic marking}\label{subsec:aq-cubic-arith-normalization}

For the arithmetic marking, we record the same normalization directly
from the braid relation. Use the positive action on
\[
 \widehat B_3=\langle u,v\mid uvu=vuv\rangle,\quad
 c=(uv)^3,\quad
 \widehat{\overline\Gamma}=\widehat B_3/\langle c\rangle=C_2\amalg C_3.
\]
Its pure subgroup is \(F=\ker(\widehat{\overline\Gamma}\to S_3)\), with generators
\(x=u^2,\ y=v^2\); its standard lift to \(\widehat B_3\) is used.
For \(g\in M\),
\begin{equation}\label{eq:aq-cubic-arith-a3}
 \Phi_g(u)=u,\qquad
 \Phi_g(v)=f_g^{-1}vf_g,\qquad f_g\in F'.
\end{equation}
Let
\begin{equation}\label{eq:aq-cubic-arith-a4}
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\end{equation}
The homomorphism \(\widetilde q\) sends \(u,v\) to \(U,L\), and
\(q=\widetilde q|_F\).

The normalized intertwiner is determined by the following direct calculation.
At any coefficient prime, write
\[
 q(f_g)^{-1}Lq(f_g)=
 \begin{pmatrix}a&b\\ d&2-a\end{pmatrix}.
\]
The braid equation with \(U\), together with determinant one, implies
\(d(d+1)=0\).
The coefficient ring \(\mathbb Z_\ell\) is a domain.
If \(d=0\), determinant one gives \(a=1\), and the two images commute.
This is impossible: \(\Phi_g\) is an automorphism, whereas the images
of \(u,v\) under \(\widetilde q\) generate
\(\mathrm{SL}_2(\mathbb Z_\ell)\), a nonabelian group.
Thus \(d=-1\) and \(b=(a-1)^2\).
Consequently the unique upper unipotent intertwiner is
\begin{equation}\label{eq:aq-cubic-arith-a5}
 D_g=\begin{pmatrix}1&1-a\\0&1\end{pmatrix},\qquad
 \widetilde q\Phi_g=\operatorname{Ad}(D_g)\widetilde q.
\end{equation}
The elementary matrices with integral powers are dense in the indicated
local special linear group, which justifies the generation used above.
The construction is continuous at every prime and hence in their product.
Uniqueness and composition give \(D_{gh}=D_gD_h\) on \(M\).

Put \(r=uv\) in \(\widehat{\overline\Gamma}\).
The torsion and centralizer theorems of Herfort and Ribes \cite[Theorems~A--B, p.~155]{C5AHerfortRibes1985} give a unique \(A_g\in F\) with
\begin{equation}\label{eq:aq-cubic-arith-a6}
 \Phi_g(r)=A_grA_g^{-1}.
\end{equation}
Indeed an order-three element is conjugate into \(C_3\).
Its abelianization distinguishes \(r\) from \(r^{-1}\).
The permutation of a conjugator centralizes the three-cycle, so a power
of \(r\) removes that permutation and makes the conjugator pure.
Finally \(C_{\widehat{\overline\Gamma}}(r)=\langle r\rangle\), whose intersection with \(F\)
is trivial.
The pure-conjugation map is an injection from a compact group to a
Hausdorff group; its inverse on its image is continuous.
Thus \(A_g\) is continuous, and uniqueness gives
\begin{equation}\label{eq:aq-cubic-arith-a7}
 A_{gh}=\Phi_g(A_h)A_g.
\end{equation}
The equality also holds for the signed lifts in \(\widehat B_3\).
A possible central discrepancy \(c^e\) has cube \(c^{3e}=1\);
the central copy of \(\widehat{\mathbb Z}\) is torsion free.
Here \(\Phi_g(c)=c\), as follows from \eqref{eq:aq-cubic-arith-a3} and abelianization.

Define \(T_g=q(A_g)^{-1}D_g\).
Equations \eqref{eq:aq-cubic-arith-a5}--\eqref{eq:aq-cubic-arith-a7} imply
\begin{equation}\label{eq:aq-cubic-arith-a8}
 T_gR=RT_g,\qquad T_{gh}=T_gT_h.
\end{equation}
For example,
\(q(A_{gh})=D_gq(A_h)D_g^{-1}q(A_g)\);
inverting this expression proves the second equality with its stated
order of factors.

Modulo \(4\), the image of \(F\) is
\(\{I,U^2,L^2,U^2L^2\}\), an abelian group of order four.
Hence \(q(f_g)=I\pmod4\), so \eqref{eq:aq-cubic-arith-a5} gives \(D_g=I\pmod4\).
The only element of that four-element group commuting with \(R\)
is \(I\).  Equations \eqref{eq:aq-cubic-arith-a6} and \eqref{eq:aq-cubic-arith-a5} therefore give
\begin{equation}\label{eq:aq-cubic-arith-a9}
 q(A_g)=I\pmod4,\qquad T_g=I\pmod4.
\end{equation}
At \(2\), identify
\(\mathcal O=\mathbb Z_2[\omega]\), \(\omega^2+\omega+1=0\),
with \(\mathbb Z_2[R]\).
The centralizer is exactly this ring because \(e_1,Re_1=e_2\)
is a full integral basis.
Determinant is the quadratic norm.
Set \(\delta=1+2\omega\), so \(\delta^2=-3\).
The trace-zero lattice is precisely \(\delta\mathbb Z_2\).
Since the determinant is one, the logarithm has trace zero.
The logarithm on \(1+4\mathcal O\) now makes
\begin{equation}\label{eq:aq-cubic-arith-a10}
 \tau(g)=\frac{\log T_{g,2}}{4\delta}\pmod2
\end{equation}
a continuous homomorphism \(M\to\mathbb F_2\).
This agrees with the preceding definition of \(\tau\).

On the norm-one group \(\mathcal T\subset\mathcal O^\times\),
Proposition~\ref{prop:aq-cubic-local-character} gives
\begin{equation}\label{eq:aq-cubic-arith-a11}
 \alpha_1(-1)=\beta_1(-1)=1,\quad
 \beta_1|_{\mathcal T\cap(1+4\mathcal O)}=0,\quad
 \alpha_1(z)=\frac{\log z}{4\delta}\pmod2
 \quad(z\in\mathcal T\cap(1+4\mathcal O)).
\end{equation}
Both characters kill the odd-order group \(\mu_3\).
Thus \(\chi_{\mathrm{cub}}=\alpha_1+\beta_1\) kills \(\mu_6\);
all three characters are invariant under inversion.
In particular \(\tau(g)=\chi_{\mathrm{cub}}(T_{g,2})\).
Here \(\chi_{\mathrm{cub}}\) denotes a character, distinct from the braid center \(c\).

\subsubsection{The marked human arithmetic formula}\label{subsec:aq-cubic-arith-human}

The following human input is used only on \(G_{\mathbb Q}\).
Nakamura, Tsunogai and Yasuda
\cite[equations~(1.1)--(1.2), p.~432; Definition~4.7 and equation~(4.8);
Sections~4.3 and 4.14; Theorem~4.16 and its proof, pp.~443--446]{C5ANakamuraTsunogaiYasuda2010}
provide the normalized formulas below.
Their full integral basis of the Mordell Tate module is
\((\bar x_1,\bar x_2)\); the transported braid matrices are \(U,L\).
Their order-six deck matrix is \(R_+=-R\).
This is a marked Tate-module assertion, not merely an isomorphism
of abstract norm-one groups.

For \(\lambda_\sigma=1\), their formulas specialize to
\begin{equation}\label{eq:aq-cubic-arith-a12}
 q(f_\sigma)=L^{8\rho_2(\sigma)}U^{-8\rho_2(\sigma)},\qquad
 q(h_\sigma)=(-1)^{\rho_K(\sigma)}
 B_\sigma(R_+,R_+^2)U^{-8\rho_2(\sigma)},
\end{equation}
\begin{equation}\label{eq:aq-cubic-arith-a13}
 \rho_K(\sigma)=\rho_3(\sigma)/2-2\rho_2(\sigma).
\end{equation}
Their Kummer coordinates are taken along positive roots.
Their compact curve is \(E_{\mathrm{mor}}:Y^2=X^4-X\),
with origin at its unique point over \(t=0\).
On this basis and for \(\lambda_\sigma=1\),
\(B_\sigma(R_+,R_+^2)\) is its Tate action.
The complete theorem is Galois-scoped; it is not imported on all of \(M\).

We check that the frame in this input is the one in \eqref{eq:aq-cubic-arith-a6}.
In the orbifold \((\mathbb P^1-\{0,1,\infty\})/S_3\),
conjugation by \(r\) sends \((x,y)\) to \((y,(xy)^{-1})\).
The normalized formula in their Section 5, printed p.~447, gives
\(\Phi_\sigma(r)=f_\sigma^{-1}r\) when \(\lambda_\sigma=1\).
Equation (1.1) says
\[
 f_\sigma=h_\sigma(y,(xy)^{-1})^{-1}h_\sigma(x,y).
\]
It follows exactly that
\(\Phi_\sigma(r)=h_\sigma^{-1}rh_\sigma\).
The element \(h_\sigma\) lies in \(\widehat F'\), as may also be
checked directly. Write its abelianization as \((a,b)\) in the
basis \((x,y)\). Since \(z=(xy)^{-1}\), the abelianization of
\(h_\sigma(y,z)\) is \((-b,a-b)\). Equation~(1.1) and
\(f_\sigma\in\widehat F'\) give
\[
 a+b=0,\qquad 2b-a=0.
\]
Hence \(3b=0\), and torsion-freeness of \(\widehat{\mathbb Z}\)
gives \(a=b=0\). This uses injectivity of multiplication by three,
including at three, and does not invert it.
Uniqueness in \eqref{eq:aq-cubic-arith-a6} therefore proves
\begin{equation}\label{eq:aq-cubic-arith-a14}
 A_\sigma=h_\sigma^{-1}.
\end{equation}
The orbifold extension is the same normalized action used here:
both restrict to the standard Ihara action on \(F\).
An automorphism acting identically on \(F\) differs from the identity
on any element by \(C_{\widehat{\overline\Gamma}}(F)\).
That centralizer is trivial, by the faithful \(S_3\)-action on
\(F^{\mathrm{ab}}\) and the trivial center of \(F\).
These are the centralizer calculations and braid conventions in
Chapter~\ref{ch:h17-modular-reduction}.

Let \(t_\sigma=8\rho_2(\sigma)\).
From the first formula in \eqref{eq:aq-cubic-arith-a12},
\[
 q(f_\sigma)^{-1}Lq(f_\sigma)=U^{t_\sigma}LU^{-t_\sigma}.
\]
Uniqueness in \eqref{eq:aq-cubic-arith-a5} gives \(D_\sigma=U^{t_\sigma}\).
The sign here is positive for the positive-root coordinate;
using the historical coordinate \(\rho_2^I=-\rho_2\)
requires changing the written exponent accordingly.
Consequently \eqref{eq:aq-cubic-arith-a12} and \eqref{eq:aq-cubic-arith-a14} yield
\begin{equation}\label{eq:aq-cubic-arith-a15}
 T_\sigma=q(h_\sigma)D_\sigma
 =(-1)^{\rho_K(\sigma)}B_\sigma(R_+,R_+^2).
\end{equation}
This verifies the transport and the order of factors without a CM-image
or an unproved all-GT equivariance premise.

\subsubsection{Tangential filtration and the Legendre interpretation}\label{subsec:aq-cubic-arith-tangent}

There is also a direct check of the normalization \(V_\sigma=D_\sigma\).
Use the Legendre family
\(Y_1^2=X_1(X_1-1)(X_1-t)\) at the tangent from \(0\) towards \(1\).
The lifts of the adjacent branch arcs \([0,t]\), \([t,1]\)
intersect once on the double cover.
They are therefore a full primitive integral homology basis.
The half twists act by \(U,L\); the ordered loops act by \(U^2,L^2\).
This is the actual geometric local system \(q\), at every finite level.

At \(t=0\) the two branches of the node have slopes \(\pm i\).
Over \(\mathbb Q(i)((t))\) the curve is split multiplicative.
Papikian \cite[Theorem~2.2, pp.~3--4]{C5APapikian2004} gives the
Galois-equivariant Tate uniformization.
Its \(n\)-torsion has the exact sequence
\begin{equation}\label{eq:aq-cubic-arith-a16}
 0\longrightarrow\mu_n\longrightarrow E[n]
 \longrightarrow\mathbb Z/n\mathbb Z\longrightarrow0.
\end{equation}
The final map sends a class represented by \(z\), with \(z^n=Q^m\),
to \(m\bmod n\), where \(Q\) is the Tate parameter.
Its inverse limit is a primitive cyclotomic line and a free quotient.
On \(G_{\mathbb Q^{\mathrm{ab}}}\), the splitting field
\(\mathbb Q(i)\) and all roots of unity are fixed.
Thus the tangential arithmetic matrix \(V_\sigma\) is upper unipotent
in this basis, and naturality gives
\(q\Phi_\sigma=\operatorname{Ad}(V_\sigma)q\).
The upper unipotent matrix \(D_\sigma^{-1}V_\sigma\)
centralizes \(U^2,L^2\); commuting with \(L^2\) forces its off-diagonal
entry \(b\) to satisfy \(2b=0\).
Every \(\mathbb Z_\ell\) is torsion free.
Therefore \(V_\sigma=D_\sigma\), including the coefficient prime \(2\).
No condition \(\rho_2(\sigma)=0\) was used.

For completeness, if \(\xi\) is the ordinary path to the
equianharmonic point with transported isotropy \(r\), put
\(a_\sigma=(\sigma\xi)^{-1}\xi\).
This is pure and satisfies \eqref{eq:aq-cubic-arith-a6}, hence equals \(A_\sigma\).
Such a path is chosen in the pure class of the isotropy \(r\);
the two equianharmonic points and inverse orientations account for
the two possible CM embeddings.
For \(M_p=q(\xi)^{-1}\rho_p(\sigma)q(\xi)\),
finite-level naturality gives the exact identities
\begin{equation}\label{eq:aq-cubic-arith-a17}
 q(a_\sigma)=V_\sigma M_p^{-1},\qquad
 q(a_\sigma)^{-1}V_\sigma=M_p.
\end{equation}
The identities pass to the compatible integral inverse limit.
Thus the Legendre interpretation agrees with \eqref{eq:aq-cubic-arith-a15}, with its marking
fixed by the primary human path formula, not by an abstract CM
centralizer alone.

The equianharmonic Legendre fiber gives a separate algebraic check
on the twist.  Put \(\omega=e^{2\pi i/3}\),
\(p=1+\omega\), and \(d=1/\sqrt{-3}\).
Translation by \((1+p)/3\) transforms the fiber to
\begin{equation}\label{eq:aq-cubic-arith-a18}
 Y_1^2=X^3+\sqrt{-3}/9=X^3+d^3.
\end{equation}
If \(a^2=d\), its isomorphism to \(E_3\) is
\((X,Y_1)\mapsto(X/d,Y_1/(da))\).
For \(\alpha=3^{1/4}>0\), the quotient \(a/\alpha\)
lies in \(\mathbb Q^{\mathrm{ab}}\):
one choice is \(\zeta_8^{-1}/\sqrt3\), whose square is \(-i/3\).
Hence \(\sigma(a)/a=\sigma(\alpha)/\alpha\)
on \(G_{\mathbb Q^{\mathrm{ab}}}\).
This checks the same quadratic twist as \eqref{eq:aq-cubic-arith-a13}, without proving an
open-image theorem or computing a full division field.

\subsubsection{The actual cubic cover and the Kummer sign}\label{subsec:aq-cubic-arith-cover}

The Mordell curve used by the human input is rationally isomorphic
to \(E_3\):
\begin{equation}\label{eq:aq-cubic-arith-a19}
 (X,Y)\longmapsto(-1/X,Y/X^2),\qquad
 (Y/X^2)^2=1+(-1/X)^3.
\end{equation}
The origin at \(X=Y=0\) maps to the point at infinity.
These rational formulas extend to an isomorphism of smooth proper
curves, and therefore identify the full integral Tate modules.
Define \(\rho_{E_3,2}\) using this isomorphism and the marked
basis in Subsection~\ref{subsec:aq-cubic-arith-human}.
Equations \eqref{eq:aq-cubic-arith-a13} and \eqref{eq:aq-cubic-arith-a15} give the first equality in \eqref{eq:aq-cubic-arith-a2}.

Indeed Kronecker--Weber \cite[Theorem~I.4.16, pp.~49--50]{MilneCFT} identifies
\(H^{\mathrm{cyc}}\) with the image of \(G_{\mathbb Q^{\mathrm{ab}}}\).
One may choose any Galois lift of an element of \(H^{\mathrm{cyc}}\).
The resulting equality descends: the left side is the frame of that
element, and the Kummer factor is the coordinate on \(G\). No independent faithfulness assertion is required.
For such \(\sigma\), the positive-root Kummer convention gives
\begin{equation}\label{eq:aq-cubic-arith-a20}
 \frac{\sigma(3^{1/4})}{3^{1/4}}
   =i^{\,\rho_{3,2}(\sigma)}
   =(-1)^{\,\rho_{3,2}(\sigma)/2}.
\end{equation}
Here \(\sigma\) fixes \(\sqrt3\), so the coefficient is even.
Since the term \(2\rho_{2,2}\) in \eqref{eq:aq-cubic-arith-a13} is even,
\begin{equation}\label{eq:aq-cubic-arith-a21}
 (-1)^{\rho_K(\sigma)}
   =(-1)^{\rho_{3,2}(\sigma)/2}
   =(-1)^{\psi_3(\sigma)}=\kappa(\sigma).
\end{equation}
Changing the overall signed Kummer convention does not alter this
last mod-two value.

Now take the actual cubic cover \(C_3:w^3=t(t-1)\).
If the defining equation is instead \(w^3=t(1-t)\),
the rational change \(w\mapsto-w\) gives this convention and
preserves the labeled order-three deck action.
The change
\[
 X=4w,\qquad Y=4(2t-1)
\]
gives \(E_{16}:Y^2=X^3+16\).
Over \(\mathbb Q(2^{1/3})\), the map
\begin{equation}\label{eq:aq-cubic-arith-a22}
 (X,Y)\longmapsto(X/2^{4/3},Y/4)
\end{equation}
identifies \(E_{16}\) with \(E_3\).
Changing the cube root multiplies the first coordinate by a cube
root of unity and fixes the second.
This contributes only a \(\mu_3\)-valued CM twist.
Changing the lifted tangential base point contributes an inner
automorphism of the cover group, which is trivial on its compact
abelianization, or a deck transformation, again in \(\mu_3\).
Thus for its actual scalar \(z_\sigma\),
\begin{equation}\label{eq:aq-cubic-arith-a23}
 z_\sigma=\eta_\sigma\rho_{E_3,2}(\sigma)
 \quad\hbox{or}\quad
 z_\sigma=\eta_\sigma\overline{\rho_{E_3,2}(\sigma)},
 \qquad \eta_\sigma\in\mu_3,
\end{equation}
after the corresponding integral CM identification.
This does not assert equality in unspecified matrix bases.
The possible conjugation is essential and can be checked explicitly.
The positive deck on \(C_3\) sends \(w\) to \(\omega w\), and hence
induces \((x,y)\mapsto(\omega x,y)\) on \(E_3\).
In the positive-root model of Section 4.1 of the human source,
the order-six deck on \(E_{\mathrm{mor}}\) sends
\((X,Y)\) to \((\omega X,\zeta_6Y)\).
Under \eqref{eq:aq-cubic-arith-a19} it sends \((x,y)\) to \((\omega^{-1}x,-y)\).
Its square is precisely \((x,y)\mapsto(\omega x,y)\).
Thus its matrix \(R_+\) has square \(R^2\), while our chosen
order-three generator in \eqref{eq:aq-cubic-arith-a4} is \(R\).
The two coefficient embeddings are related by \(\omega\mapsto\omega^{-1}\).
On a norm-one scalar the conjugation is inversion.
Changing an integral generator of the rank-one CM module has no effect
on a scalar, because its endomorphism ring is commutative.

The symbol \(\xi_{2,3}\) denotes the canonical first
coefficient-two character \(\nu_3\); this is a definition of the
character, not the global comparison with \(\tau\).
The coefficient-two definitions identify
\[
 \xi_{2,3}(\sigma)=\alpha_1(z_\sigma),\qquad
 \widetilde\psi_3(\sigma)=\beta_1(z_\sigma).
\]
Theorem~\ref{thm:aq-all-odd-companion-equality} gives
\(\widetilde\psi_3=\psi_3=\rho_{3,2}/2\bmod2\) on \(M\).
Applying \(\chi_{\mathrm{cub}}\), which kills \(\mu_6\) and inversion, to
\eqref{eq:aq-cubic-arith-a2} and \eqref{eq:aq-cubic-arith-a23} proves
\begin{equation}\label{eq:aq-cubic-arith-a24}
 \tau(\sigma)=\chi_{\mathrm{cub}}(T_{\sigma,2})
             =\chi_{\mathrm{cub}}(z_\sigma)
             =\xi_{2,3}(\sigma)+\psi_3(\sigma).
\end{equation}
This is \eqref{eq:aq-cubic-arith-a1}.
The exact \(\kappa\)-calculation is an additional verification;
the argument with \(\chi_{\mathrm{cub}}\) only needs the finite twist factors.

\end{proof}

\subsection{The equality on the full multiplier kernel}
\label{subsec:aq-cubic-global-equality}

\begin{corollary}[The two cubic lifts on \(M\)]
\label{cor:aq-cubic-two-lifts-global}
The two specified quadratic lifts satisfy
\[
 \nu_3=\xi_{2,3}=\tau+\psi_3\qquad\text{on }M.
\]
\end{corollary}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-arithmetic-affine-quotient}, Theorem~\ref{thm:aq-cubic-fixed-integral-comparison}, Theorem~\ref{thm:aq-all-odd-companion-equality}, Proposition~\ref{prop:aq-cubic-arithmetic-factor}, with their source credits.}

\begin{proof}
\leavevmode\par
\proofanchor{cor:aq-cubic-two-lifts-global:proof}
Theorem~\ref{thm:aq-arithmetic-affine-quotient} gives \(G=NH\).
Consequently
\begin{equation}\label{eq:aq-cubic-arith-a25}
 M=NH^{\mathrm{cyc}}.
\end{equation}
Indeed, if \(m=nh\in M\), then \(n\in N\subset M\), so
\(\lambda(h)=\lambda(n)^{-1}\lambda(m)=1\). The reverse inclusion
is immediate. This is equality of groups, not just a dense product;
it requires neither a splitting nor the vanishing of \(\rho_2\) on
\(H^{\mathrm{cyc}}\).

The functions \(\tau,\nu_3,\psi_3\) are continuous homomorphisms on \(M\).
On \(N\), Theorem~\ref{thm:aq-cubic-fixed-integral-comparison} and
Theorem~\ref{thm:aq-all-odd-companion-equality} give
\[
 \tau=\chi_{\mathrm{cub}}(z_g)
      =\alpha_1(z_g)+\beta_1(z_g)=\nu_3+\psi_3.
\]
Proposition~\ref{prop:aq-cubic-arithmetic-factor} gives the same equality
on \(H^{\mathrm{cyc}}\). Evaluating the three homomorphisms on the
two factors in \eqref{eq:aq-cubic-arith-a25} proves the assertion.
\end{proof}

The equality permits the \(p=3\) value of the explicit quadratic section
in Theorem~\ref{thm:aq-complete-quadratic-residual-normalization} to be
written as \(\tau|_N+\psi_3\). It changes neither that section nor its
image. It imposes no vanishing condition on the relative summand.

\space
\section{The cubic comparison through the rotation centralizer}
\label{sec:aq-cubic-rotation-proof}

We give an alternative proof of
Theorem~\ref{thm:aq-cubic-fixed-integral-comparison}. The centralizer of
the order-three rotation of an equianharmonic torus supplies a
six-point sphere group. Its local braid subgroup identifies the
Grothendieck--Teichm\"uller parameter, while a primitive point-pushing
class fixes the integral normalization of compact homology. These two
steps determine the actual compact-cover action and the prescribed
cubic frame in one integral marking.

Retain \(N=\ker(\lambda,\rho_2)\), the positive action \(\Phi_g\),
the cubic frame \(A_g\), and the signed modular groups and maps of
\eqref{eq:aq-cubic-bridge-2-1}--\eqref{eq:aq-cubic-bridge-2-2}.
Thus \(r_s=uv\) belongs to
\(\Gamma^s=B_3/\langle(uv)^6\rangle\),
\(Q(u)=U\), \(Q(v)=L\), and \(R=-UL\).
The notation \(A_g^s\) denotes the prescribed signed lift of the
pure word \(A_g\), so \(Q(A_g^s)=q_F(A_g)\).
Write \(z_g\) for the action on the entire compact cubic homology,
viewed as an integral Eisenstein scalar, and \(z_{g,2}\) for its
two-adic component. We shall prove
\[
 T_g=\epsilon_g z_g^{\varepsilon},\qquad
 \epsilon_g\in\mu_6,\qquad \varepsilon\in\{1,-1\},
\]
where the integral identification and \(\varepsilon\) are fixed
before \(g\) varies, and \(\epsilon_g\) is one diagonal root of
unity at all coefficient primes.

\begin{proof}[Alternative proof of
Theorem~\ref{thm:aq-cubic-fixed-integral-comparison}]
\proofanchor{thm:aq-cubic-fixed-integral-comparison:proof-rotation}

\subsection{The pure action and its geometric configuration}
\label{subsec:aq-cubic-rotation-configuration}

Theorem~\ref{thm:iv-full} and
Corollary~\ref{cor:iv-zero-coordinate-modular} put every \(g\in N\)
in the subgroup to which the Hatcher--Lochak--Schneps action applies.
Indeed the normalized identity
\(f_g(u,v^4)=f_g(u^2,v^2)\) reduces their relation \((R)\) to the
pentagon, as in Schneps's calculation
\cite[p.~670]{C5ASchneps2006Automorphisms}. A central discrepancy in
a braid lift has zero exponent sum, and hence vanishes in
\(\widehat{\mathbb Z}\). The resulting construction associates to
a pants decomposition \(\mathcal P\) an automorphism
\(\alpha_{g,\mathcal P}\) of the full profinite \emph{pure} mapping
class group. It fixes the twists in \(\mathcal P\) and the boundary
twists. Its local formulas use \(f_g\) on a four-holed sphere and
\(f_g(a^2,b^2)\) on a one-holed torus. Its outer class is independent
of \(\mathcal P\)
\cite[Theorems~4--5, author p.~20; formula~(3) and Lemma~6,
author p.~21; Corollary~2, author p.~24]{C5AHatcherLochakSchneps2000}.
We construct the extension to the required permutations and verify
the forgetting maps below.

Let
\[
 E=\mathbb C/(\mathbb Z+\mathbb Z\omega),\qquad
 \omega=e^{2\pi i/3},\qquad \rho(z)=\omega z.
\]
Its three fixed points form \(B=\{b_0,b_1,b_2\}\), with \(b_0=0\).
The quotient by \(\langle\rho\rangle\) is a sphere. Removing the
fixed points gives the cyclic cover of
\(X=\mathbb P^1\setminus\{0,1,\infty\}\) whose three peripheral
monodromies are one in \(C_3\). To see the marking explicitly,
Riemann--Hurwitz gives three totally ramified points and a quotient
of genus zero. The three nonzero monodromies have sum zero in
\(C_3\), so they are all one or all two; the positive rotation fixes
the former convention. Equivalently, on
\(y^3=x(x-1)\), the nonzero holomorphic differential \(dx/y^2\)
is multiplied by \(\omega\) under \(y\mapsto\omega y\).

Choose disjoint disks \(D_i=\rho^i(D_0)\), indexed by
\(i\in\mathbb Z/3\), avoiding \(B\). Mark three points in each:
\[
 q_{ij}=\rho^i(q_{0j}),\qquad 1\leq j\leq3.
\]
The quotient sphere has three branch points and three mobile points.
The quotient disk \(D\) contains precisely the mobile points.
Let \(\mathcal G\) be the mapping class group fixing \(B\)
pointwise and permitting permutations of the nine \(q_{ij}\), and
let \(\mathcal G^{\mathrm p}\) be its pure subgroup.
The rotation has permutation
\[
 \sigma=\prod_{j=1}^3(q_{0j}\ q_{1j}\ q_{2j}).
\]
The disk groups \(H_i\simeq PB_3\) commute, and their product
embeds in \(\mathcal G^{\mathrm p}\). Cutting along the three disk
boundaries gives the same embeddings after full profinite completion.
Here and below the procongruence cutting and stabilizer descriptions
are used together with the genus-zero and genus-one congruence
theorem
\cite[Theorem~4.5, author p.~17]{IVBoggi2014}
\cite[introductory theorem]{C5AAsada2001}.

Choose the integral homology marking adapted to \(Q\) once and for
all. The positive rotation then corresponds to \(R^{\varepsilon}\),
where \(\varepsilon\in\{1,-1\}\) is fixed. The compact cover keeps
its positive coefficient \(\omega\); its identification with the
modular order is \(\omega\mapsto R^{\varepsilon}\).
Take a primitive first basis class \(e_1\), and choose two
nonseparating curves \(a_1,a_2\) in this class bounding an annulus
which contains precisely \(D_0\) among the marked points and disks.
One constructs it from a representative of \(e_1\), a narrow band,
and a thin extension towards \(D_0\), avoiding all other marks.
Choose \(\mathcal P\) to contain \(a_1,a_2\) and all
\(\partial D_i\). Inside the disks, transport the three pants
decompositions by \(\rho\). Set \(\alpha=\alpha_{g,\mathcal P}\).

\subsection{Extending the pure action to the allowed permutations}
\label{subsec:aq-cubic-rotation-mixed-action}

For every mapping class \(h\), the construction by twists and
\(A\)- and \(S\)-moves gives the exact equality
\begin{equation}\label{eq:aq-cubic-rotation-transport}
 \operatorname{Ad}(h)\alpha_{g,\mathcal P}
       \operatorname{Ad}(h)^{-1}=\alpha_{g,h\mathcal P}.
\end{equation}
Indeed transport by \(h\) carries every twist, every move, and every
word in \(f_g\) to the corresponding one. The equality holds on
the twist generators and extends by continuity. Independence of the
outer class therefore says that \([\alpha]\) centralizes the
permutation subgroup in
\(\operatorname{Out}(\widehat{\mathcal G^{\mathrm p}})\).

The centralizer of \(\widehat{\mathcal G^{\mathrm p}}\) in
\(\widehat{\mathcal G}\) is trivial. An element in this centralizer
fixes every twist surrounding two marked points. Injectivity of the
parametrization by curves implies that its permutation fixes every
pair, and hence every point. It is consequently pure. The center of
the pure completed genus-one group with at least two marked points is
trivial
\cite[Corollaries~6.1--6.2, author p.~27]{IVBoggi2014}.
Thus conjugation embeds \(\widehat{\mathcal G}\) in
\(\operatorname{Aut}(\widehat{\mathcal G^{\mathrm p}})\).

Its image is exactly the inverse image of the finite permutation
subgroup of the outer automorphism group: it contains all inner
automorphisms, and each coset is represented by a mapping class with
that permutation. Conjugation by \(\alpha\) preserves this inverse
image, by \eqref{eq:aq-cubic-rotation-transport}. It therefore defines
a unique automorphism \(\delta\) of \(\widehat{\mathcal G}\)
extending \(\alpha\) and inducing the identity on the permutation
quotient.

\subsection{Forgetting points and fixing the compact normalization}
\label{subsec:aq-cubic-rotation-forgetting}

\paragraph{Preservation of the closed kernels.}
The automorphism \(\alpha\) preserves the conjugacy class of every
discrete multitwist. For a disjoint family of curves, choose a pants
decomposition \(\mathcal P'\) containing it.
Then \(\alpha_{g,\mathcal P'}\) fixes the associated twists
simultaneously, and differs from \(\alpha\) by a single inner
automorphism. This applies in particular to the inverse product of
twists along a bounding pair.

The discrete kernel of forgetting a point \(q\) is normally
generated by its pushes along simple generators of the surface
punctured at the remaining points. A handle push is
\(T_{c_+}T_{c_-}^{-1}\), where the two curves bound an annulus
containing \(q\); a push around another point is the twist around
the pair of points. These generators are therefore sent into the
\emph{closed} forgetting kernel. The same applies to \(\alpha^{-1}\),
so this closed kernel is preserved. No preservation of the discrete
kernel by a profinite automorphism is required.

For several forgotten points, the individual kernels normally
generate the total kernel. This follows inductively from the Birman
sequence: a loop after one forgetting can be represented by a loop
avoiding the additional point. Taking closures gives the assertion
for completed groups. Completion of a group quotient is the quotient
of its completion by the closed normal kernel. In addition, the
full-topology argument of \eqref{eq:aq-cubic-bridge-3-1}, applied to
the successive free point-pushing groups, gives the exact profinite
Birman sequences and identifies their fibers with the full
completions of the discrete fibers.

It follows that \(\alpha\) acts on all pure forgetting quotients
used here. Suppose an open subgroup allows permutations only within
the fibers of a forgetting, and the pure target group has trivial
center. An element of the forgetting kernel acts trivially by
conjugation on that pure quotient. Applying \(\delta\) and passing
to the preserved pure quotient shows that its image centralizes the
pure target, and hence is trivial. Thus \(\delta\) also descends,
and the two induced actions agree exactly.

For the target \(\Gamma_{1,1}\), this argument compares conjugations
modulo its center of order two. On the element \(\rho\), it gives
\[
 \operatorname{forg}(\delta(\rho))
       =\eta\,\alpha_0(\rho_0),\qquad \eta\in\{1,-1\}.
\]
The right-hand factor \(\alpha_0(\rho_0)\) has order three, and
the left-hand side has order dividing three. The choice \(\eta=-1\)
would have order six. Hence equality holds with \(\eta=1\), which
is the full-group comparison needed for this rotation.

\paragraph{The once-pointed torus action.}
Forget all points except \(b_0\), and call the resulting pure
automorphism \(\alpha_0\). Put \(u=T_{a_1}\) at this level, so
\(\alpha_0(u)=u\). Choose a second pants decomposition containing
\(a_1\) and a disjoint curve \(d\) enclosing all marked points.
To construct \(d\), join the points by an embedded tree in the
annular complement of \(a_1\) and take a regular-neighborhood
boundary. The complement of \(d\) is a one-holed torus. Its HLS
formula, after forgetting, is
\[
 u\longmapsto u,\qquad
 v\longmapsto f_g(u^2,v^2)^{-1}v f_g(u^2,v^2).
\]
These twists generate \(\Gamma_{1,1}=\Gamma^s\), so this is
\(\Phi_g\). Outer independence gives
\(\alpha_0=\operatorname{Ad}(w_0)\Phi_g\).
Both sides fix \(u\); hence \(w_0\) centralizes it. The twist
centralizer is the closure of its discrete stabilizer
\(\langle u\rangle\times\{\pm I\}\)
\cite[Theorem~4.5 and Corollary~6.1, author pp.~17 and~27]{IVBoggi2014}.
Thus \(w_0=\eta_0u^t\), with \(t\in\widehat{\mathbb Z}\).

Replace \(\alpha\) and \(\delta\) by their left compositions with
\(\operatorname{Ad}(T_{a_1}^{-t})\). This gives
\begin{equation}\label{eq:aq-cubic-rotation-once-pointed}
 \alpha_0=\Phi_g.
\end{equation}
The correction still fixes \(T_{a_1},T_{a_2}\), and
\(T_{\partial D_i}\), and leaves all three actions on \(H_i\)
unchanged because \(a_1\) is disjoint from the disks.

\paragraph{Eliminating the entire scalar ambiguity.}
Keep \(b_0\) and \(q_{01}\). The fiber of forgetting \(q_{01}\)
is \(\widehat{\pi_1(E\setminus\{b_0\})}\), whose abelianization
is \(H_1(E,\widehat{\mathbb Z})\). Let \(M_g\) be the action of
\(\alpha\) on this module. Naturality of conjugation in the Birman
sequence and \eqref{eq:aq-cubic-rotation-once-pointed} imply
\begin{equation}\label{eq:aq-cubic-rotation-homology-intertwiner}
 M_gQ(\gamma)M_g^{-1}
       =Q(\Phi_g(\gamma))=D_gQ(\gamma)D_g^{-1}.
\end{equation}
Commutation with \(U\) forces a matrix
\(\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\)
to satisfy \(c=0\) and \(a=d\); commutation with \(L\) then forces
\(b=0\). Thus \(M_g=\kappa D_g\), with
\(\kappa\in\widehat{\mathbb Z}^{\times}\).

After forgetting the other points, the bounding-pair push
\(T_{a_1}T_{a_2}^{-1}\) has class \(e_1\) or \(-e_1\), with a
fixed sign. It is fixed exactly by \(\alpha\), and this class is
primitive. Hence \(M_ge_1=e_1\). Since \(D_ge_1=e_1\), it follows
that \(\kappa=1\). The canonical normalization on \(N\) yields
\begin{equation}\label{eq:aq-cubic-rotation-homology-normalization}
 M_g=D_g=I.
\end{equation}
This equality holds on the full integral profinite module. Keeping
all three \(b_i\) gives the same compact module: the extra
peripheral cycles disappear on forgetting, and the verified
naturality gives the same equality.

\subsection{Conjugating the rotation while preserving the disks}
\label{subsec:aq-cubic-rotation-torsion}

Let \(\mathcal L\) be the pure stabilizer of the three disk
boundaries, and put
\(\mathcal L^*=\mathcal L\rtimes\langle\rho\rangle\).
Cutting and gluing give
\begin{equation}\label{eq:aq-cubic-rotation-cutting}
 \mathcal L\simeq\Gamma^{\partial}_{1,3;3}\times F_2^3.
\end{equation}
The first factor is the mapping class group of the complement of
the disks, relative to its three boundary circles and the three
points of \(B\). In gluing back the three
\(PB_3\simeq\mathbb Z\times F_2\), their central factors are
absorbed by the boundary twists of that complement. There is no
permutation in \(\mathcal L\).

The genus-one group relative to these boundaries is good and has
finite virtual cohomological dimension
\cite[Proposition~6.1, author pp.~16--17]{IVBZFinite2024}.
The same is true after taking the displayed free factors and the
finite extension \(\mathcal L^*\); the goodness assertions follow
from the Lyndon--Hochschild--Serre spectral sequences and the full
topology on finite-index subgroups. These groups are residually
finite as subgroups of a surface mapping class group.

We also need the full profinite topology on \(\mathcal L^*\).
The cutting quotient of \(\mathcal L\) is
\(\Gamma^{\mathrm p}_{1,6}\times F_2^3\), with kernel
\(\mathbb Z^3\) generated by the boundary twists. Its completed
sequence is exact by the relative-boundary sequence
\cite[equation~(9), author p.~16]{IVBZFinite2024} and the free factors.
The procongruence stabilizer theorem describes the closure of
\(\mathcal L\) by the same exact sequence, with kernel
\(\widehat{\mathbb Z}^{3}\) and the same completed quotient
\cite[Theorem~4.5, author p.~17]{IVBoggi2014}. Every component has
genus at most one, so congruence identifies these groups with their
full completions. The comparison is the identity on kernel and
quotient, and hence is an isomorphism. Finally the three cosets of
\(\mathcal L\) in \(\mathcal L^*\) remain distinct by their
permutations. Thus \(\widehat{\mathcal L^*}\) embeds in
\(\widehat{\mathcal G}\).

The automorphism \(\delta\) fixes every \(T_{\partial D_i}\) and
the permutation of \(\rho\). Therefore
\(\delta(\rho)\rho^{-1}\) is pure and centralizes these three
twists, so the stabilizer theorem puts \(\delta(\rho)\) in
\(\widehat{\mathcal L^*}\). The prime-power torsion theorem, with
prime three, conjugates it there to a discrete element
\(\rho'\in\mathcal L^*\) of order three
\cite[Theorem~A, author p.~3]{IVBZFinite2024}.
Its permutation is still \(\sigma\).

We claim that \(\rho'\) is conjugate to \(\rho\) by a pure
element of \(\mathcal L\). Realize its finite action on the
punctured torus
\cite[Section~IV, pp.~254--258]{C5AKerckhoff1983}. In an invariant
hyperbolic metric, the geodesic disk boundaries are invariant as a
family. They bound three cyclically permuted disks containing the
same triples of marked points. The compact torus action fixes the
three \(b_i\), so it is not a translation; it has exactly three
fixed points. Its quotient is a sphere with three monodromies all
one or all two. Classification by these monodromies gives the
oriented conjugacy classes of \(\rho\) and \(\rho^{-1}\).

The inverse class is excluded by the once-pointed torus quotient.
With the fixed orientation convention, the image \(\rho_0\) is
\[
 \rho_0=
 \begin{cases}
 r_s^4,&\varepsilon=1,\\
 r_s^2,&\varepsilon=-1,
 \end{cases}
 \qquad Q(\rho_0)=R^{\varepsilon}.
\]
The two classes have abelianizations eight and four, respectively,
in \((\Gamma^s)^{\mathrm{ab}}=\mathbb Z/12\). The action
\(\Phi_g\) preserves this abelianization. The order-three comparison
in Subsection~\ref{subsec:aq-cubic-rotation-forgetting} gives exactly
\(\operatorname{forg}(\delta(\rho))=\Phi_g(\rho_0)\).
Profinite conjugation preserves the abelianization, so \(\rho'\)
belongs to the same rotation class as the initially chosen \(\rho\),
for either fixed value of \(\varepsilon\).

The quotient of the complement of the disks is a disk with the
three labeled branch points. Its cover is determined by the value
one on each branch meridian. A homeomorphism of quotient disks
fixing those labels and the boundary therefore lifts equivariantly.
Choose the lift carrying the first boundary to the first boundary;
the other two then follow. Extend across \(D_0\), matching its
three labels, and use equivariance for \(D_1,D_2\). Boundary
identifications extend across disks, so this gives the required pure
conjugation. Combining the discrete and profinite conjugations and
removing a power of \(\rho\), which centralizes \(\rho\), gives
\begin{equation}\label{eq:aq-cubic-rotation-pure-conjugator}
 h_g\in\widehat{\mathcal L},\qquad
 \delta(\rho)=h_g\rho h_g^{-1}.
\end{equation}
Set \(\delta'_g=\operatorname{Ad}(h_g^{-1})\delta\).
It fixes \(\rho\), preserves the three \(\widehat H_i\), and
still acts trivially on the permutation quotient.

\subsection{The discrete centralizer and its full completion}
\label{subsec:aq-cubic-rotation-centralizer}

Let \(\mathcal C=C_{\mathcal G}(\rho)\), and let
\(\mathcal C^{\mathrm p}\) consist of those elements whose action
on the quotient fixes the three mobile points individually. Descent
to the sphere with its three labeled branch points gives
\begin{equation}\label{eq:aq-cubic-rotation-centralizer-extension}
 1\longrightarrow C_3\longrightarrow\mathcal C^{\mathrm p}
   \longrightarrow P_6\longrightarrow1,
 \qquad P_6=P\Gamma_{0,6}=\pi_1\operatorname{Conf}_3(X).
\end{equation}
The kernel is the deck group
\cite[Theorem~2.2 and Corollary~2.3, p.~660]{C5ASchneps2006Automorphisms}.
Surjectivity in this particular case follows directly from
monodromy. A pure mapping class of the six-point sphere preserves
the three branch weights one and the three mobile weights zero.
It therefore lifts, and its lift commutes with \(\rho\), since it
induces the identity on the deck group.

Forgetting the nine mobile points maps \(\mathcal C^{\mathrm p}\)
to \(C_{\Gamma_{1,3}}(\rho)=C_3\): the latter centralizer modulo
its deck group injects in the trivial pure group of the three-point
sphere. Forgetting is the identity on the deck group. It consequently
gives a retraction and the canonical splitting
\begin{equation}\label{eq:aq-cubic-rotation-centralizer-splitting}
 \mathcal C^{\mathrm p}=C_3\times\mathcal C^0,
 \qquad \mathcal C^0\simeq P_6,
 \qquad \mathcal C^0=\ker(\text{forgetting the nine mobiles}).
\end{equation}

To identify the closure with the full completion, put
\[
 S=E\setminus\bigl(B\cup\{q_{ij}\}\bigr),\quad
 X_6=S/\rho,\quad K_S=\pi_1(S),\quad\Pi_6=\pi_1(X_6).
\]
The free group \(K_S\) is normal of index three in \(\Pi_6\),
so \(\widehat K_S\) is open in \(\widehat\Pi_6\). Consider the
profinite group
\[
 \mathcal A=
 \operatorname{Aut}(\widehat\Pi_6;\widehat K_S)
           /\operatorname{Inn}(\widehat K_S).
\]
Restriction \(\mathcal A\to\operatorname{Out}(\widehat K_S)\)
is injective. If a restriction is inner by \(k\), correct by
\(\operatorname{Ad}(k^{-1})\); the resulting automorphism fixes
\(\widehat K_S\) pointwise. Then \(x^{-1}\varphi(x)\)
centralizes \(\widehat K_S\) for every \(x\in\widehat\Pi_6\).
This centralizer is trivial. Indeed an element centralizing an open
nonabelian free profinite subgroup has a power in that subgroup;
that power is central and hence trivial, and a free profinite group
has no torsion. Thus \(\varphi=1\).

The kernel of \(\mathcal A\to\operatorname{Out}(\widehat\Pi_6)\)
is \(\widehat\Pi_6/\widehat K_S=C_3\). The action of lifted
mapping classes gives \(\mathcal C^{\mathrm p}\to\mathcal A\),
and hence a map on completions. Modulo \(C_3\), it is the faithful
action of \(\widehat P_6\) on \(\widehat\Pi_6\) supplied by
the genus-zero congruence theorem. A kernel element therefore lies
in \(C_3\), whose deck action is faithful. Consequently
\(\widehat{\mathcal C^{\mathrm p}}\) embeds in
\(\operatorname{Out}(\widehat K_S)\), and in
\(\widehat{\mathcal G}\), compatibly with the faithful genus-one
action. Its image is precisely the closure of
\(\mathcal C^{\mathrm p}\).

The genus-one group \(\mathcal G\) is good, residually finite, and
of finite virtual cohomological dimension. Applying the centralizer
part of the finite-subgroup theorem gives
\[
 C_{\widehat{\mathcal G}}(\rho)=\overline{\mathcal C}
\]
\cite[Theorem~A and Proposition~6.1, author pp.~3 and~16--17]{IVBZFinite2024}.
Intersection with the open subgroup fixing each of the three mobile
orbits is therefore
\(\overline{\mathcal C^{\mathrm p}}
 =\widehat{\mathcal C^{\mathrm p}}\).
The automorphism \(\delta'_g\) preserves it because it fixes
\(\rho\) and the permutations. It also preserves
\(\widehat{\mathcal C^0}\), by the forgetting argument. We obtain
an actual automorphism \(\theta\) of \(\widehat P_6\).

\subsection{Recognizing the branch and mobile triples}
\label{subsec:aq-cubic-rotation-character}

The permutation action of \(\mathcal C^0\) on the nine mobiles
defines a surjective character
\[
 \chi_{\mathrm{orb}}:P_6\longrightarrow C_3^3.
\]
Label the branch points by \(b_0,b_1,b_2\), and the mobile points
by \(1,2,3\). For a twist \(t_{ab}\) surrounding the indicated
pair, let \(e_j\) be the standard basis of \(C_3^3\) and put
\(E_0=e_1+e_2+e_3\). Then
\begin{equation}\label{eq:aq-cubic-rotation-orbit-character}
 \chi_{\mathrm{orb}}(t_{jk})=0,\qquad
 \chi_{\mathrm{orb}}(t_{b_i j})=e_j,\qquad
 \chi_{\mathrm{orb}}(t_{b_i b_k})=E_0.
\end{equation}
A collision of two mobiles surrounds no branch point, giving the
first formula. Moving one mobile around a branch point shifts
exactly its deck orbit once, giving the second and surjectivity.
For the last formula, the abelianized sphere relations are
\(\sum_{b\ne a}t_{ab}=0\). If the three unknown branch-pair values
are \(v_{01},v_{02},v_{12}\), they give
\[
 v_{01}+v_{02}=v_{01}+v_{12}=v_{02}+v_{12}=-E_0.
\]
In \(C_3^3\), this forces all three values to equal \(E_0\).
Because \(\delta'_g\) preserves the permutation of every element,
\begin{equation}\label{eq:aq-cubic-rotation-preserves-character}
 \chi_{\mathrm{orb}}\theta=\chi_{\mathrm{orb}}.
\end{equation}

The full-prime rigidity theorem gives
\[
 \operatorname{Out}(\widehat P_6)
       =\widehat{\mathrm{GT}}\times S_6
\]
\cite[Definition~2.7 and Corollary~2.8(i), author pp.~31--32]{C5AHoshiMinamideMochizuki2022}.
Write \([\theta]=g'\sigma'\). The classical GT factor raises
every meridian, up to conjugacy, to the common power
\(\lambda(g')\), so it preserves \(\ker\chi_{\mathrm{orb}}\).
The permutation \(\sigma'\) therefore preserves this kernel too.
By \eqref{eq:aq-cubic-rotation-orbit-character}, the pair twists in
the kernel are exactly the three mobile-mobile twists. Their graph
is a triangle and three isolated vertices. Its stabilizer is
\(S_3(B)\times S_3(\{1,2,3\})\), so \(\sigma'\) preserves
both triples. Applying
\eqref{eq:aq-cubic-rotation-preserves-character} to \(t_{b_i j}\)
now gives
\[
 \lambda(g')e_{\sigma'(j)}=e_j\quad\text{in }C_3^3.
\]
Thus each mobile is fixed and \(\lambda(g')\equiv1\pmod3\).
Only a permutation of the branch points remains.

\subsection{Identifying the original GT parameter}
\label{subsec:aq-cubic-rotation-parameter}

Transport under \(\rho\) defines the diagonal subgroup
\(\Delta H\subset H_0\times H_1\times H_2\).
It commutes with \(\rho\) and belongs to \(\mathcal C^0\),
because a disk mapping class becomes trivial when its mobiles are
forgotten. Its image in \(P_6\) is the disk subgroup
\(K_D\simeq PB_3\).

On each \(H_i/Z(H_i)\simeq F_2\), the local HLS action is
\[
 x\longmapsto x,\qquad y\longmapsto f_g(x,y)^{-1}y f_g(x,y).
\]
The transported pants decompositions give the same formula on all
three disks. The normalization by \(T_{a_1}^{-t}\) did not change
it. By \eqref{eq:aq-cubic-rotation-cutting}, conjugation by
\(h_g\in\widehat{\mathcal L}\) restricts to an inner
automorphism of each \(\widehat H_i\): the complementary factor
contributes only boundary twists. Since \(\delta'_g\) commutes
with \(\rho\), these corrected local actions are identical.
It follows that \(\theta\) preserves \(\widehat K_D\), and its
outer action on \(\widehat K_D/Z(\widehat K_D)\) is that of
the original \(g\).

Choose the standard genus-zero representative for \(g'\), ordering
the points so that \(D\) contains the first three. Its braid formula is
\[
 \tau_1\longmapsto\tau_1^{\lambda(g')},\qquad
 \tau_2\longmapsto
 f_{g'}(\tau_1^2,\tau_2^2)^{-1}
 \tau_2^{\lambda(g')}f_{g'}(\tau_1^2,\tau_2^2)
\]
\cite[Section~1, formula~(1.1), author pp.~2--3]{NS2000}.
It preserves the initial \(B_3\subset B_6\), its pure subgroup,
and its image \(\widehat K_D\) in the sphere group. On the quotient
by the center, it is the classical action of \(g'\) on
\(x=\tau_1^2,y=\tau_2^2\). This is the GT factor in the rigidity
theorem. A branch permutation \(\sigma_B\) is represented by a
mapping class supported outside \(D\), and acts trivially on
\(K_D\). Hence the outer equality has representatives
\begin{equation}\label{eq:aq-cubic-rotation-outer-parameter}
 \theta=\operatorname{Ad}(p)\theta_{g'}\theta_{\sigma_B},
 \qquad p\in\widehat P_6.
\end{equation}

Both sides without \(\operatorname{Ad}(p)\) preserve
\(\widehat K_D\), so \(p\) normalizes that subgroup and its center
\(\widehat{\mathbb Z}T_{\partial D}\). The normalizer of the
procyclic twist subgroup is the curve stabilizer
\cite[Theorem~6.6, author p.~31]{IVBoggi2014}; therefore \(p\) stabilizes \(\partial D\). Theorem~6.6 is used here for one
unpowered curve. For separately powered twists about several curves it also needs the permutation of the curves to preserve the
exponent ideals: for twists \(A\) and \(B\) about curves on the two handles of a surface of genus two, the exchange of the handles
carries the closed subgroup generated by \(A\) and \(B^2\) to the one generated by \(A^2\) and \(B\). As a pure element it cannot exchange
the two sides, which carry disjoint labeled triples. Cutting then
shows that its conjugation on \(\widehat K_D\) is inner by an
element of \(\widehat K_D\). Restricting
\eqref{eq:aq-cubic-rotation-outer-parameter} and quotienting by the
center identifies the outer actions of \(g\) and \(g'\).

For completeness, the classical map
\(\widehat{\mathrm{GT}}\to\operatorname{Out}(\widehat F_2)\)
is injective in this setting. Equality of outer actions first gives
equality of multipliers on abelianization. Their quotient has
multiplier one. If its action is inner by \(w\), then fixing \(x\)
forces \(w=x^a\). The equation on \(y\) says that \(f_gx^a\)
centralizes \(y\), so \(f_gx^a=y^b\). Since
\(f_g\in\widehat F_2'\), abelianization gives \(a=b=0\), and
then \(f_g=1\). We conclude
\begin{equation}\label{eq:aq-cubic-rotation-original-parameter}
 [\theta]=g\sigma_B,\qquad \sigma_B\in S_3(B).
\end{equation}

\subsection{One mobile orbit and the actual compact homology}
\label{subsec:aq-cubic-rotation-compact-module}

Forget mobile orbits two and three. The relevant open groups are
preserved because \(\delta'_g\) fixes permutations. Their pure
targets have trivial center, so
Subsection~\ref{subsec:aq-cubic-rotation-forgetting} gives exact
compatibility. On the centralizer kernel, the quotient is
\[
 \mathcal C^0\longrightarrow\mathcal C^0_1
       \simeq\pi_1(X)=F_2,
\]
the ordered-configuration map retaining the first mobile. By
\eqref{eq:aq-cubic-rotation-original-parameter}, its induced outer
action is \(g\) followed by \(\sigma_B\).

Let \(V_1=\ker(F_2\to C_3)\), assigning weight one to each
peripheral meridian. Its image in the surface group is pure.
Forgetting two points in the remaining orbit identifies \(V_1\)
with the Birman fiber \(\pi_1(E\setminus B)\) for the last point.
Concretely, a loop in \(X\) whose lift closes in \(E\setminus B\)
moves the triple \((q,\rho q,\rho^2q)\); projection to \(q\)
is precisely that lifted loop. This is the covering-space
identification of the two groups. Their inclusions and Birman
sequences pass to full completions, and remain
\(\delta'_g\)-equivariant by the already preserved forgetting
kernels.

Kill the three peripheral cycles. The result is the same
\(H_1(E,\widehat{\mathbb Z})\) as in
\eqref{eq:aq-cubic-rotation-homology-normalization}. It is preserved
because its peripheral pushes are the pair twists treated in the
forgetting argument. If \(h_{0,g}\) denotes the image of \(h_g\)
after forgetting all points except \(b_0\), its matrix action is
\begin{equation}\label{eq:aq-cubic-rotation-corrected-homology}
 M'_g=Q(h_{0,g})^{-1}D_g.
\end{equation}

On the other hand,
\eqref{eq:aq-cubic-rotation-original-parameter} identifies this
action with the actual compact cubic action, with two explicit
finite ambiguities. An inner automorphism of \(\widehat F_2\)
acts on the homology of \(\widehat V_1\) through its class in
\(F_2/V_1=C_3\), so contributes a deck transformation. A branch
permutation is realized by a M\"obius transformation of the
three-point sphere. It preserves the three weights one and lifts
to a holomorphic automorphism of \(E\) commuting with \(\rho\).
Such an automorphism is affine, with linear part a unit of
\(\mathbb Z[\omega]\), hence in \(\mu_6\); its translation acts
trivially on homology. Both ambiguities are therefore discrete roots
of unity, acting simultaneously on all integral coefficients.
With the fixed coefficient identification, we obtain
\begin{equation}\label{eq:aq-cubic-rotation-geometric-scalar}
 M'_g=\kappa_g z_g(R^{\varepsilon}),\qquad \kappa_g\in\mu_6.
\end{equation}
The notation on the right means the continuous scalar action under
\(\omega\mapsto R^{\varepsilon}\). The sign \(\varepsilon\)
belongs to the single initial marking; it cannot vary with \(g\).

\subsection{Comparison with the prescribed signed cubic frame}
\label{subsec:aq-cubic-rotation-frame}

Forgetting in \eqref{eq:aq-cubic-rotation-pure-conjugator} gives
\begin{equation}\label{eq:aq-cubic-rotation-signed-conjugators}
 \Phi_g(\rho_0)=h_{0,g}\rho_0h_{0,g}^{-1}
               =A_g^s\rho_0(A_g^s)^{-1}.
\end{equation}
The last equality follows from the prescribed signed frame equation
for \(r_s\); it also follows from the modular frame and uniqueness
of the order-three lift across a center of order two. This works
for both \(\rho_0=r_s^4\) and \(\rho_0=r_s^2\).
Thus \(h_{0,g}^{-1}A_g^s\) centralizes \(\rho_0\).

Its centralizer in \(\widehat{\Gamma^s}\) is the finite group
\(C_6\). Indeed, in \(\Gamma^s\simeq\operatorname{SL}_2(\mathbb Z)\)
a matrix commuting with \(R\), or with \(R^{-1}\), has the form
\(aI+bR\), and determinant one means
\[
 a^2-ab+b^2=1.
\]
The six integer solutions are precisely the units of
\(\mathbb Z[\omega]\). The centralizer theorem for the element of
order three identifies the profinite centralizer with the closure
of this finite discrete group
\cite[Theorem~A, author p.~3]{IVBZFinite2024}.
Consequently
\begin{equation}\label{eq:aq-cubic-rotation-finite-frame-factor}
 h_{0,g}=A_g^s e_g,\qquad e_g\in C_6.
\end{equation}

Combining \eqref{eq:aq-cubic-rotation-corrected-homology},
\eqref{eq:aq-cubic-rotation-geometric-scalar}, and
\eqref{eq:aq-cubic-rotation-finite-frame-factor} gives
\[
 Q(e_g)^{-1}T_g=\kappa_g z_g(R^{\varepsilon}),\qquad
 T_g=Q(e_g)\kappa_g z_g(R^{\varepsilon}).
\]
Both finite factors belong to the same diagonal \(\mu_6\).
In the fixed identification \(R\leftrightarrow\omega\), put
\(\epsilon_g=Q(e_g)\kappa_g\). The compact action has norm one,
so coefficient conjugation is inversion. We obtain
\begin{equation}\label{eq:aq-cubic-rotation-integral-conclusion}
 \boxed{T_g=\epsilon_g z_g^{\varepsilon}
 \quad\text{in }\widehat{\mathbb Z}[\omega]^\times,\qquad g\in N.}
\end{equation}
Every comparison was made on integral compact homology. The same
\(\epsilon_g\), arising from finite discrete automorphisms, occurs
at all primes, including three.

\subsection{The local character and the fixed orientation}
\label{subsec:aq-cubic-rotation-character-conclusion}

For \(O=\mathbb Z_2[\omega]\), put
\(\delta_\omega=1+2\omega\) and
\(\mathcal U=\{z\in1+4O:z\bar z=1\}\).
The local calculation of
Proposition~\ref{prop:aq-cubic-local-character} gives
\[
 T_1=\mu_3\times\{1,-1\}\times\mathcal U,\qquad
 \chi_{\mathrm{cub}}(\zeta\eta w)
       =\frac{\log w}{4\delta_\omega}\pmod2,
 \qquad \chi_{\mathrm{cub}}=\alpha_1+\beta_1.
\]
It kills \(\mu_6\) and is invariant under inversion. Therefore
\eqref{eq:aq-cubic-rotation-integral-conclusion} implies
\[
 \tau(g)=\chi_{\mathrm{cub}}(T_{g,2})
        =\chi_{\mathrm{cub}}(z_{g,2})
        =\xi_{2,3}(g)+\psi_3(g),\qquad g\in N,
\]
using the actual companion identity
\(\beta_1(z_{g,2})=\psi_3(g)\) from
Theorem~\ref{thm:aq-all-odd-companion-equality}.
This proves both conclusions of the theorem on \(N\).
The extension to \(M=\ker\lambda\) uses the separate arithmetic
comparison on \(H_{\mathrm{cyc}}\) in the factorization
\(M=NH_{\mathrm{cyc}}\).
\end{proof}

\paragraph{Why the fixed orientation is retained.}
The change from \(R\) to \(R^{-1}\) conjugates the coefficient of
the compact scalar. It cannot in general be absorbed in \(\mu_6\).
For example, take \(v=1+4\omega\) in \(O\), with \(N(v)=13\),
and \(z=\bar v/v\). Modulo sixteen,
\[
 z=13+8\omega,\qquad z^{-1}=5+8\omega,\qquad z^2=9.
\]
The six images of \(\mu_6\) are
\(1,-1,\omega,-\omega,-1-\omega,1+\omega\), and do not contain
nine. Thus an equality \(z^{-1}=\eta z\) with \(\eta\in\mu_6\)
is already impossible in this quotient. Modulo eight both values
are five, consistently with the equality of their quadratic
characters. The integral proof accordingly retains one fixed
\(\varepsilon\), while its character consequence is independent
of that choice.
\space
\section{The cubic quotient after radical normalization}
\label{sec:aq-cubic-radical-quotient}

The arithmetic conjugation used in
Section~\ref{sec:aq-cubic-arithmetic-kernel} cancels all rational
Kummer coordinates simultaneously. It therefore supplies the full cubic
image inside the radical kernel. The resulting joint quotient separates
the rational Kummer characters from one further arithmetic character,
while leaving the relative abelian quotient unchanged.

The methods are Kummer theory, the weight of the cubic Magnus
coefficient, and abelianization by coinvariants. The arithmetic
entanglement input is Lemma~\ref{lem:aq-joint-rational-kummer}, with
Palenstijn's comparison at its stated arithmetic scope
\cite[Theorem~3.1 and Example~3.4, pp.~47--48]{C5APalenstijn2014}.
The commutator and coinvariant method is the one recalled by
Darn\'e, Palmer and Souli\'e
\cite[Lemmas~1.8--1.9, pp.~7--8 of arXiv v1]{C5ADarnePalmerSoulie2022};
the closed quotient with a possibly nonnormal arithmetic subgroup is
worked out below. The present deductions use the already proved
integral coordinate statements, without assuming the vanishing of a
relative character.

Retain \(G=\widehat{\mathrm{GT}}\), the actual arithmetic map
\(\iota:G_{\mathbb Q}\to G\), its closed image \(H\), and
\[
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad K=N\cap H.
\]
Write
\begin{equation}\label{eq:aq-cubic-radical-definitions}
 \begin{gathered}
 D=M\cap\bigcap_{q\text{ prime}}\ker\rho_q,
 \qquad K_{\mathrm{rad}}=D\cap H,\\
 D_3=D\cap\ker m_3,
 \qquad K_{\mathrm{rad},3}=K_{\mathrm{rad}}\cap\ker m_3.
 \end{gathered}
\end{equation}
Here every \(\rho_q\) is the full profinite positive-root coordinate;
thus \(D=D_{\mathrm{rad}}\). Replacing these by the historical
coordinates \(\rho_q^I=-\rho_q\) leaves their kernels, their image
subgroups and their divided quadratic characters unchanged. As before,
\[
 m_3=[S^2T]f=\operatorname{pr}_2\beta_3:M\longrightarrow\mathbb Z_2,
 \qquad \eta_3=\frac{m_3}{8}\pmod2\quad\text{on }N.
\]
The letters \(S,T\) in this display are Magnus variables.

\begin{proposition}[The arithmetic cubic image]
\label{prop:aq-cubic-arithmetic-witness}
\label{prop-aq-cubic-arithmetic-witness}
There exists an actual \(k\in K_{\mathrm{rad}}\) with
\(m_3(k)\in8\mathbb Z_2^\times\). Moreover,
\begin{equation}\label{eq:aq-cubic-equal-images}
 m_3(K_{\mathrm{rad}})=m_3(D)=m_3(K)=m_3(N)=8\mathbb Z_2.
\end{equation}
Thus \(\eta_3(k)=1\), and \(\eta_3\) does not belong to the
space of continuous quadratic characters generated by the full
rational Kummer tuple.
\end{proposition}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-cubic-magnus-eight}, with their source credits.}

\paragraph{Proof idea.}
Conjugation multiplies each Kummer coordinate by the multiplier and the
cubic coordinate by its cube. Correcting a conjugate by a profinite
power therefore kills all Kummer coordinates but retains a cubic value
of valuation exactly three.

\begin{proof}\proofanchor{prop:aq-cubic-arithmetic-witness:proof}
Choose \(h_2\in H\cap M\) with the full value \(\rho_2(h_2)=2\),
as in \eqref{eq:aq-lc-arithmetic-elements}. The congruence
\eqref{eq:aq-lc-arithmetic-detector} shows that
\(a=m_3(h_2)\) is odd. Choose the profinite unit \(u\) with
\(u_2=3\) and \(u_\ell=1\) at every odd prime, and use
cyclotomic surjectivity to choose \(h\in H\) with \(\lambda(h)=u\).
In the procyclic closure of \(h_2\), define the indicated profinite
power and put
\[
 k=(hh_2h^{-1})h_2^{-u}.
\]
Both factors lie in \(H\cap M\). For every rational prime \(q\),
\eqref{eq:aq-kummer-general-cocycle} gives
\[
 \rho_q(hgh^{-1})=u\rho_q(g)\quad(g\in M),\qquad
 \rho_q(g^v)=v\rho_q(g)\quad(v\in\widehat{\mathbb Z}).
\]
The first equality follows by canceling the contributions of \(h\)
and \(h^{-1}\), since \(\lambda(g)=1\). The second follows from
additivity on \(M\) and continuity on the procyclic closure. Hence
\[
 \rho_q(k)=u\rho_q(h_2)-u\rho_q(h_2)=0
 \qquad(q\text{ any rational prime}),
\]
so \(k\in K_{\mathrm{rad}}\). The cubic weight
\eqref{eq:aq-lc-cubic-weight} gives
\[
 m_3(k)=(u_2^3-u_2)a=(27-3)a=24a\in8\mathbb Z_2^\times.
\]
The image \(m_3(K_{\mathrm{rad}})\) is compact and additive. It
contains the closed additive span of \(24a\), which is
\(8\mathbb Z_2\). The inclusions
\(K_{\mathrm{rad}}\subseteq D\subseteq N\) and
\(K_{\mathrm{rad}}\subseteq K\subseteq N\), together with
Proposition~\ref{prop:aq-cubic-magnus-eight}, bound all four images by
\(8\mathbb Z_2\). This proves \eqref{eq:aq-cubic-equal-images}.
Finally every character obtained from the rational Kummer tuple
vanishes on \(K_{\mathrm{rad}}\), whereas \(\eta_3(k)=1\).
\end{proof}

\begin{corollary}[The joint radical and cubic image]
\label{cor:aq-cubic-radical-joint-image}
The continuous homomorphism
\begin{equation}\label{eq:aq-cubic-radical-joint-map}
 \begin{aligned}
 J:N&\longrightarrow
 P:=\left(\prod_{q\text{ odd prime}}2\widehat{\mathbb Z}\right)
                  \times8\mathbb Z_2,\\
 n&\longmapsto\bigl((\rho_q(n))_q,m_3(n)\bigr)
 \end{aligned}
\end{equation}
has kernel \(D_3\) and is surjective already on \(K\).
Consequently
\begin{equation}\label{eq:aq-cubic-radical-quadratic-characters}
 \begin{split}
 \{\chi\in\operatorname{Hom}_{\mathrm{cts}}(N,\mathbb F_2)^G:
                  \chi|_{D_3}=0\}
 &=\left(\bigoplus_{q\text{ odd prime}}\mathbb F_2\psi_q\right)
            \oplus\mathbb F_2\eta_3,\\
 \psi_q&=\rho_{q,2}/2\pmod2.
 \end{split}
\end{equation}
For an odd prime \(p\), no nonzero \(G\)-invariant continuous
\(\mathbb F_p\)-character of \(N\) vanishes on \(D_3\).
\end{corollary}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-joint-rational-kummer}, Proposition~\ref{prop:aq-cubic-arithmetic-witness}, with their source credits.}

\begin{proof}\proofanchor{cor:aq-cubic-radical-joint-image:proof}
Given \(((r_q)_q,b)\in P\), use
Lemma~\ref{lem:aq-joint-rational-kummer} with the coordinate at
\(q=2\) equal to zero. It supplies \(k_0\in K\) with
\(\rho_q(k_0)=r_q\) for every odd prime. By
Proposition~\ref{prop:aq-cubic-arithmetic-witness}, choose
\(k_1\in K_{\mathrm{rad}}\) with
\(m_3(k_1)=b-m_3(k_0)\). Then \(J(k_1k_0)=((r_q)_q,b)\).
The multiplier and the full coordinate \(\rho_2\) already vanish
on \(N\), so \(\ker J=D_3\). Compactness now gives the
topological isomorphism \(N/D_3\simeq P\).

A continuous homomorphism from a compact product to a finite discrete
group depends on finitely many coordinates: its open kernel contains a
basic neighborhood restricting only finitely many factors. Each factor
\(2\widehat{\mathbb Z}\) has exactly one nonzero quadratic
character, \(t\mapsto t_2/2\bmod2\), and \(8\mathbb Z_2\) has
exactly one, \(b\mapsto b/8\bmod2\). This computes the displayed
direct sum; surjectivity gives independence. Conjugation by \(g\in G\)
acts on \(P\) by
\[
 ((r_q)_q,b)\longmapsto
 ((\lambda(g)r_q)_q,\lambda_2(g)^3b).
\]
Both multipliers are odd at two, so all these quadratic characters are
\(G\)-invariant. For odd \(p\), choose an arithmetic element with
full multiplier \(-1\). It negates every factor of \(P\), and
invariance of a character gives \(\chi=-\chi\). Thus \(\chi=0\).
This last conclusion uses invariance, rather than the absence of
arbitrary odd-primary characters on the product.
\end{proof}

\begin{corollary}[A proper cubic normalization]
\label{cor:aq-cubic-radical-normalization}
The subgroup \(D_3\) is closed, normal in \(G\), and proper even
in \(D\). One has
\[
 D=D_3K_{\mathrm{rad}},\qquad G=D_3H,\qquad
 D_3\cap H=K_{\mathrm{rad},3}.
\]
For \(B=N/\overline{\langle[G,N],K\rangle}\), inclusions induce
canonical topological isomorphisms
\begin{equation}\label{eq:aq-cubic-radical-relative-quotients}
 \begin{split}
 B&\simeq D/\overline{\langle[G,D],K_{\mathrm{rad}}\rangle}\\
  &\simeq D_3/\overline{\langle[G,D_3],K_{\mathrm{rad},3}\rangle}.
 \end{split}
\end{equation}
Set \(L=L_{\mathrm{rad}}\) and
\(L_3=\overline{\mathbb Q}^{\,\iota^{-1}(K_{\mathrm{rad},3})}\).
Then \(\operatorname{Gal}(L_3/L)\simeq\mathbb Z_2\).
This defines the extension by the cubic monodromy coordinate, without
asserting a formula for its generators by radicals.
\end{corollary}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-joint-rational-kummer}, with their source credits.}

\begin{proof}\proofanchor{cor:aq-cubic-radical-normalization:proof}
All defining maps are continuous. The Kummer conjugation law makes
\(D\) normal, and the cubic weight makes the kernel of \(m_3|_D\)
stable under \(G\). Thus \(D_3\) is closed and normal.
The arithmetic witness has nonzero cubic value, so \(D_3\ne D\).
Given \(d\in D\), choose \(k\in K_{\mathrm{rad}}\) with
\(m_3(k)=m_3(d)\). Then \(dk^{-1}\in D_3\), giving the first
factorization. Lemma~\ref{lem:aq-joint-rational-kummer} gives
\(G=DH=D_3H\). The intersection formula is immediate.

We establish the quotient identity on full profinite groups. For a
closed normal \(E\trianglelefteq G\) satisfying \(G=EH\), put
\(C_E=\overline{\langle[G,E],E\cap H\rangle}\).
The quotient \(E/C_E\) is abelian and conjugation by \(G\) is
trivial on it. The formula \(eh\mapsto eC_E\) is well defined,
since two decompositions differ by an element of \(E\cap H\).
It is multiplicative because conjugation by \(h\) acts trivially.
It is continuous because \(E\times H\to G\) is a compact
surjection onto a Hausdorff space, hence a quotient map. It kills
\(H\) and \([G,G]\). Conversely inclusion of \(E\) into the
abelian quotient of \(G\) killing \(H\) is surjective and kills
\(C_E\). The two maps are inverse, giving
\begin{equation}\label{eq:aq-cubic-radical-universal-quotient}
 E/C_E\simeq G/\overline{\langle[G,G],H\rangle}.
\end{equation}
Apply this to \(E=N,D,D_3\). Their factorizations by \(H\)
identify the three quotients with the same target, by inclusion,
which proves \eqref{eq:aq-cubic-radical-relative-quotients}.

Finally \(m_3|_{K_{\mathrm{rad}}}\) has image \(8\mathbb Z_2\)
and kernel \(K_{\mathrm{rad},3}\). The joint arithmetic Kummer
identification gives
\(G_L=\iota^{-1}(K_{\mathrm{rad}})\). Both inverse images contain
\(\ker\iota\), so infinite Galois correspondence gives
\[
 \operatorname{Gal}(L_3/L)
 \simeq K_{\mathrm{rad}}/K_{\mathrm{rad},3}
 \xrightarrow[\ m_3\ ]{\sim}8\mathbb Z_2
 \xrightarrow[\ /8\ ]{\sim}\mathbb Z_2.
\]
No faithfulness assumption on \(\iota\) is needed.
\end{proof}

\paragraph{A second proof of the quotient identity.}
For \(G=EH\), put \(C=\overline{[G,E]}\). The product \(CH\)
is closed. The image of \(E\) in \(G/C\) is central, and every
element is its product with an element of the image of \(H\).
Therefore \(CH\) is normal and \(G/CH\) is abelian. It follows
that \(CH=\overline{\langle[G,G],H\rangle}\): one inclusion
uses the abelian quotient, and the other uses \([G,E]\subseteq[G,G]\).
Moreover \(E\cap CH=C(E\cap H)\), a closed subgroup equal to
\(C_E\). The quotient theorem proves
\eqref{eq:aq-cubic-radical-universal-quotient} directly, with the
same inclusion maps. This also displays why both the commutator
subgroup and the arithmetic intersection belong in the denominator.

\paragraph{Scope of the normalization.}
The nonzero character \(\eta_3\) is already detected on
\(K_{\mathrm{rad}}\), so it is removed when the arithmetic subgroup
is killed. Passing from \(D\) to \(D_3\) retains the full relative
quotient \(B\); it does not prove that \(B\), or its quadratic
character group, vanishes.
\space
\section{The common finite sign and the cubic comparison criterion}
\label{sec:aq-finite-cubic-comparison}

A finite evaluation of the GT word gives a fourth-root character on
the multiplier kernel. Its parity is the divided third Kummer
coordinate. This determines exactly where the evaluation is a central
sign. A separate matrix quotient then places that sign and the cubic
frame bit in one finite group and gives an explicit criterion for their
equality. The finite quotient does not itself prove that equality.

The first method is the integral cyclic Schreier calculation of
Lemma~\ref{lem:aq-cyclic-cover-symmetry}, followed by its quaternion
quotient. The conjugation calculation uses the two hexagon forms of
Nakamura and Schneps
\cite[Lemma~1.5, equations~(1.5.1)--(1.5.2), author p.~6]{NS2000}.
The cyclic Schreier and peripheral-trace arguments are each printed once below.
The quadratic correction on the full multiplier kernel is a further
deduction, and the finite interchange presentation a second argument;
a finite computation for the latter is specified after its proof.

Retain the actual GT group, arithmetic image and normalized subgroups
\[
 G=\widehat{\mathrm{GT}},\qquad H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad
 D=M\cap\bigcap_{q\text{ prime}}\ker\rho_q.
\]
Every Kummer kernel uses the full profinite coordinate. The positive
word convention is
\begin{equation}\label{eq:aq-fin-word-convention}
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g,\qquad
 f_{gh}=f_g\Phi_g(f_h),\qquad f_g\in\widehat F(x,y)'.
\end{equation}
The matrices used throughout are
\begin{equation}\label{eq:aq-fin-matrices}
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\end{equation}
The finite evaluation at \((U,S)\) and the signed pure-braid
evaluation at \((U^2,L^2)\) will always be distinguished.
The sign \(\eta\), the Magnus character \(\eta_3=m_3/8\bmod2\),
the cubic frame character \(\tau\), and the Kummer companion
\(\psi_3=\rho_{3,2}/2\bmod2\) have different definitions.

\subsection{The peripheral condition and the quaternion quotient}
\label{subsec:aq-fin-peripheral-quaternion}

We first record the exact peripheral consequence of the human
hexagon interface, for arbitrary multiplier. Put
\(z=(xy)^{-1}\), \(m=(\lambda_h-1)/2\) and
\(b_h=f_h(z,x)\). The two identities in the cited lemma are
\[
 f_h(x,y)x^m b_hz^m f_h(y,z)y^m=1,
 \qquad
 f_h(x,y)x^{-m-1}b_hz^{-m-1}f_h(y,z)y^{-m-1}=1.
\]
The first gives
\[
 f_h(y,z)=z^{-m}b_h^{-1}x^{-m}f_h(x,y)^{-1}y^{-m}.
\]
Substitution into the second and rearrangement give
\[
 f_h(x,y)^{-1}y^{\lambda_h}f_h(x,y)
    =x^{-m-1}b_hz^{-\lambda_h}b_h^{-1}x^{-m}.
\]
Multiplying on the left by \(x^{\lambda_h}\) proves
\begin{equation}\label{eq:aq-fin-peripheral}
 \Phi_h(xy)=x^mb_h(xy)^{\lambda_h}b_h^{-1}x^{-m}.
\end{equation}
This calculation applies to every actual \(h\in G\).

For the next two subsections reduce \(U,L,S\) modulo three and
write
\[
 G_0=\operatorname{SL}_2(\mathbb F_3),\qquad
 e:\widehat F(x,y)\longrightarrow G_0,
 \qquad e(x)=U,\quad e(y)=S.
\]
In the index-three subgroup
\[
 W_3=\ker\bigl(\widehat F\longrightarrow\mathbb Z/3,
                  \ x\longmapsto1,\ y\longmapsto0\bigr)
\]
use the free profinite Schreier basis
\[
 X_0=x^3,\qquad Y_j=x^jyx^{-j}\quad(j=0,1,2).
\]
Its images are \(e(X_0)=I\) and
\begin{equation}\label{eq:aq-fin-quaternion-generators}
 \begin{split}
 S_0=e(Y_0)&=\begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
 S_1=e(Y_1)=\begin{pmatrix}2&2\\2&1\end{pmatrix},\qquad
 S_2=e(Y_2)=\begin{pmatrix}1&2\\2&2\end{pmatrix}.
 \end{split}
\end{equation}
Direct multiplication gives
\[
 S_j^2=-I,\qquad
 S_0S_1=-S_2,\quad S_1S_2=-S_0,\quad S_2S_0=-S_1,
 \qquad S_0S_1S_2=I.
\]
Therefore
\begin{equation}\label{eq:aq-fin-quaternion-quotient}
 e(W_3)=Q_8=\{I,-I,\pm S_0,\pm S_1,\pm S_2\},\qquad
 Q_8'=Z(Q_8)=\{I,-I\}.
\end{equation}
Conjugation by \(U\) cycles the three \(S_j\), so \(Q_8\) is
normal in the group generated by \(U,S\). Adjoining the order-three
element \(U\) gives twenty-four elements, all of \(G_0\).
The commutator \([U,S]\) and its \(U\)-conjugates generate
\(Q_8\); hence \(G_0'=Q_8\). In particular \(e(f_h)\in Q_8\)
for every \(h\in G\).

The three classes \(\overline S_j\) in
\(Q_8/\{\pm I\}\simeq\mathbb F_2^2\) are the distinct
nonzero classes and satisfy
\begin{equation}\label{eq:aq-fin-projective-sum}
 \overline S_0+\overline S_1+\overline S_2=0.
\end{equation}
Consequently, a word with Schreier abelianization
\(a[X_0]+\sum_j c_j[Y_j]\) has projective image
\(\sum_j(c_j\bmod2)\overline S_j\).
This holds for profinite words by the universal property of
abelianization and continuity of the finite evaluation.

\subsection{The exact centrality domain and the common sign}
\label{subsec:aq-fin-common-sign}

\begin{lemma}[A common finite evaluation]
\label{lem:aq-common-finite-sign}
There is a continuous homomorphism
\begin{equation}\label{eq:aq-fin-four-character}
 a_{\mathrm{fin}}:M\longrightarrow\mathbb Z/4,
 \qquad f_g(U,S)=S^{a_{\mathrm{fin}}(g)},
 \qquad a_{\mathrm{fin}}(g)\bmod2=\psi_3(g).
\end{equation}
The exact centrality domain within \(M\) is
\begin{equation}\label{eq:aq-fin-central-domain}
 M_{\mathrm{fin}}=\ker(\psi_3|_M)
   =\{g\in M:\rho_{3,2}(g)\in4\mathbb Z_2\}:
 \quad
 f_g(U,S)\in Z(G_0)\ \Longleftrightarrow\ g\in M_{\mathrm{fin}}.
\end{equation}
On this domain the formula
\[
 \widetilde\eta_{\mathrm{fin}}(g)
       =a_{\mathrm{fin}}(g)/2\pmod2
\]
defines a continuous homomorphism. Its restriction to \(D\) is
the original common sign \(\eta\), characterized by
\[
 f_d(U,S)=(-I)^{\eta(d)}\qquad(d\in D).
\]
Maximality in \eqref{eq:aq-fin-central-domain} is asserted within
\(M\), without a maximality assertion outside that subgroup.
\end{lemma}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-cyclic-cover-symmetry}, with their source credits.}

\paragraph{Proof idea.}
Integral cyclic symmetry determines all three Schreier coefficients
from \(\rho_3\). Their images in the projective quaternion quotient
determine the parity of the fourth-root value. The word cocycle then
becomes additive because this value commutes with the image of \(y\).

\begin{proof}\proofanchor{lem:aq-common-finite-sign:proof}
For \(g\in M\), equation~\eqref{eq:aq-fin-peripheral} supplies
the positive peripheral hypothesis in
Lemma~\ref{lem:aq-cyclic-cover-symmetry}. Its conclusions give
\[
 [f_g]=c_0[Y_0]+c_1[Y_1]+c_2[Y_2],\qquad
 c_1=c_2,\qquad c_0+c_1+c_2=0
              \quad\text{in }\widehat{\mathbb Z}.
\]
There is no \(X_0\)-coefficient: its image in the original
abelianization would be three times that coefficient, and
multiplication by three is injective on \(\widehat{\mathbb Z}\).
The canonical Kummer definition gives \(c_0=\rho_3(g)\).
Thus the integral symmetry implies
\begin{equation}\label{eq:aq-fin-three-coefficients}
 [f_g]=\rho_3(g)[Y_0]
   -\frac{\rho_3(g)}2\bigl([Y_1]+[Y_2]\bigr).
\end{equation}
In particular the half is integral. Symmetry only modulo two would
not justify this division.

The finite quotient \eqref{eq:aq-fin-projective-sum} now gives
\[
 \overline{e(f_g)}
  =\left(\frac{\rho_{3,2}(g)}2\bmod2\right)\overline S_0.
\]
The inverse image of \(\{0,\overline S_0\}\) in \(Q_8\) is
\(\{I,-I,S,-S\}=\langle S\rangle\). Since \(S\) has exact
order four, there is a unique \(a_{\mathrm{fin}}(g)\in\mathbb Z/4\)
with the stated value and parity. Its even powers are \(I,-I\);
its odd powers are noncentral in \(G_0\), since \(S\) does not
commute with \(U\). This proves the equivalence
\eqref{eq:aq-fin-central-domain}.

The value \(e(f_g)\in\langle S\rangle\) commutes with \(S\),
even when it is noncentral in \(G_0\). Therefore
\[
 e\Phi_g(x)=U,\qquad e\Phi_g(y)=e(f_g)^{-1}Se(f_g)=S,
 \qquad e\Phi_g=e\quad(g\in M).
\]
The positive word law yields
\[
 e(f_{gg'})=e(f_g\Phi_g(f_{g'}))=e(f_g)e(f_{g'})
                   \qquad(g,g'\in M).
\]
Thus \(a_{\mathrm{fin}}\) is additive. The GT word coordinate
and the finite evaluation are continuous, proving continuity.
On \(M_{\mathrm{fin}}\), division of an even residue modulo four
means the group isomorphism \(2\mathbb Z/4\to\mathbb F_2\), so
\(\widetilde\eta_{\mathrm{fin}}\) is also continuous and additive.
Finally \(\rho_3(d)=0\) for \(d\in D\), proving all claims
about the original sign.
\end{proof}

The centrality domain is strictly larger than \(D\), and does not
contain all of \(N\). Indeed
Lemma~\ref{lem:aq-joint-rational-kummer} supplies an actual
\(h_3\in H\cap M\) whose full third Kummer coordinate is two
and whose other rational-prime coordinates are zero. Then
\(h_3\in N\), but \(\psi_3(h_3)=1\), so its value is
\(S\) or \(-S\). On the other hand
\(h_3^2\in M_{\mathrm{fin}}\setminus D\), and its finite
value is \(-I\). Hence
\[
 D\subsetneq M_{\mathrm{fin}}\subsetneq M.
\]
These examples do not decide whether \(\eta|_D\) is nonzero.

For comparison, an arbitrary word in \(W_3\) with coefficients
\((c_0,c_1,c_2)\) has central image exactly when
\(c_0\equiv c_1\equiv c_2\pmod2\).
The word \(Y_1Y_2^{-1}\in\widehat F'\) has coefficient zero
at \(Y_0\) but has value \(S\), which is noncentral.
Its coefficients \((0,1,-1)\) violate the integral cyclic
symmetry, so it is not an example satisfying the GT peripheral
hypotheses. This distinguishes the actual GT argument from a test of
arbitrary words with one vanishing coefficient.

\subsection{Full conjugation covariance and the quadratic correction}
\label{subsec:aq-fin-covariance-correction}

\begin{proposition}[The finite action and the weight of the word value]
\label{prop:aq-fin-covariance}
For \(h\in G\), let \(\alpha_h\in\{1,-1\}\) represent
\(\lambda_h\bmod3\) and put
\(J=\operatorname{diag}(1,-1)\in\operatorname{GL}_2(\mathbb F_3)\).
Then
\begin{equation}\label{eq:aq-fin-full-action}
 e\Phi_h=\theta_h e,\qquad
 \theta_h=
 \begin{cases}\mathrm{id},&\alpha_h=1,\\
                \operatorname{Ad}(J),&\alpha_h=-1.
 \end{cases}
\end{equation}
In particular \(\ker e\) is invariant under every actual GT
automorphism. The fourth-root character has the conjugation law
\begin{equation}\label{eq:aq-fin-weight}
 a_{\mathrm{fin}}(hgh^{-1})=\lambda_h a_{\mathrm{fin}}(g)\pmod4
                 \qquad(h\in G,\ g\in M).
\end{equation}
Consequently \(M_{\mathrm{fin}}\) is normal in \(G\), and
\(\widetilde\eta_{\mathrm{fin}}\), hence \(\eta\) on \(D\),
is \(G\)-invariant.
\end{proposition}

\begin{proof}\proofanchor{prop:aq-fin-covariance:proof}
Let \(\beta_h\in\{1,-1\}\) represent \(\lambda_h\bmod4\),
and write \(B_h=e(f_h)\in Q_8\).
There is a sign \(t_h\in\{1,-1\}\) such that
\(B_h^{-1}SB_h=S^{t_h}\). Conjugation by \(B_h\) has the
same sign, since this action on \(\langle S\rangle\) has
order at most two.
The first generator under \(e\Phi_h\) is \(U^{\alpha_h}\)
and the second is \(S^{\beta_h t_h}\).
Equation~\eqref{eq:aq-fin-peripheral} gives
\[
 U^{\alpha_h}S^{\beta_h t_h}\sim(US)^{\alpha_h}.
\]
The trace of either nonidentity order-three power of \(US\) is
\(-1\), while direct multiplication gives
\[
 \operatorname{tr}(U^\alpha S^\gamma)=-\alpha\gamma
                  \qquad(\alpha,\gamma\in\{1,-1\}).
\]
The signs are distinct in \(\mathbb F_3\), so
\begin{equation}\label{eq:aq-fin-inner-sign}
 t_h=\alpha_h\beta_h.
\end{equation}
The two generator images are therefore \(U^{\alpha_h}\) and
\(S^{\alpha_h}\). Since \(J UJ^{-1}=U^{-1}\) and
\(JSJ^{-1}=S^{-1}\), they prove \eqref{eq:aq-fin-full-action}.

For the word value, the inner factor \(B_h\) must be retained.
Evaluating the word law for \(hgh^{-1}\), and using
\(e\Phi_g=e\) for \(g\in M\), gives
\[
 \begin{split}
 S^{a_{\mathrm{fin}}(hgh^{-1})}
   &=B_h\theta_h\bigl(S^{a_{\mathrm{fin}}(g)}\bigr)B_h^{-1}\\
   &=S^{\alpha_h t_h a_{\mathrm{fin}}(g)}
    =S^{\beta_h a_{\mathrm{fin}}(g)}.
 \end{split}
\]
For completeness, the cancellation in the first equality uses
\[
 f_{hgh^{-1}}=f_h\Phi_h(f_g)\Phi_h\Phi_g(f_{h^{-1}}),
 \qquad f_h\Phi_h(f_{h^{-1}})=1,
 \qquad e\Phi_h\Phi_g=e\Phi_h.
\]
Because \(S\) has order four, the displayed equation proves
\eqref{eq:aq-fin-weight}. It has weight modulo four, even though
the action \(\theta_h\) on the quotient depends only on the
multiplier modulo three.
Even residues modulo four are fixed by every odd multiplier, proving
invariance of \(\widetilde\eta_{\mathrm{fin}}\).
The canonical Kummer conjugation laws make \(D\) normal in \(G\),
so its restriction \(\eta\) is invariant as well.
\end{proof}

The inner correction is essential already for finite matrix data.
For \(\alpha=1\), \(\beta=-1\) and \(B=S_1\), the relation
\(t=\alpha\beta\) holds, and the finite peripheral conjugacy is
satisfied. Nevertheless
\[
 B\theta_1(S)B^{-1}=S^{-1}\ne S=\theta_1(S).
\]
This verifies the need for the inner term in the covariance proof;
it is not a claim that arbitrary finite matrix data are realized in GT.

\begin{corollary}[An invariant quadratic correction on the multiplier kernel]
\label{cor:aq-fin-quadratic-correction}
Put \(k_3(g)=\rho_{3,2}(g)/2\in\mathbb Z_2\) for \(g\in M\).
The formula
\begin{equation}\label{eq:aq-fin-quadratic-correction}
 \delta_{\mathrm{fin}}(g)
  =\frac{a_{\mathrm{fin}}(g)-k_3(g)}2\pmod2
\end{equation}
defines a continuous \(G\)-invariant homomorphism
\(M\to\mathbb F_2\).
The difference is formed in \(\mathbb Z/4\) before division.
Its restrictions are
\begin{equation}\label{eq:aq-fin-correction-restrictions}
 \delta_{\mathrm{fin}}|_{M_{\mathrm{fin}}}
    =\widetilde\eta_{\mathrm{fin}}-\frac{\rho_{3,2}}4\pmod2,
 \qquad
 \delta_{\mathrm{fin}}|_D=\eta.
\end{equation}
In the historical convention \(\rho_3^I=-\rho_3\), the correction
formed with \(k_3^I=\rho_{3,2}^I/2\) satisfies
\[
 \delta_{\mathrm{fin}}^I=\delta_{\mathrm{fin}}+\psi_3.
\]
\end{corollary}

\begin{proof}\proofanchor{cor:aq-fin-quadratic-correction:proof}
By \eqref{eq:aq-fin-four-character},
\(a_{\mathrm{fin}}(g)-k_3(g)\) is an even residue modulo four.
Apply the canonical isomorphism
\(2\mathbb Z/4\simeq\mathbb F_2\) to that difference.
Changing an integral representative of \(a_{\mathrm{fin}}\) by
four changes its half by an even number, so there is no lift ambiguity.
The expression is not a separate division of its two terms when they
are odd. It requires only \(\rho_{3,2}\bmod8\).

Both terms before division are continuous homomorphisms on \(M\).
The crossed-homomorphism identity
\eqref{eq:aq-kummer-general-cocycle}, with the inverse terms
canceled, gives
\[
 k_3(hgh^{-1})=\lambda_2(h)k_3(g)
                  \qquad(h\in G,\ g\in M).
\]
This is the same weight as \eqref{eq:aq-fin-weight}. Since an odd
weight acts trivially on the even residues modulo four, the divided
difference is \(G\)-invariant.
On \(M_{\mathrm{fin}}\) the two terms are separately even,
giving the first restriction formula; on \(D\), \(k_3=0\),
giving the second. Finally replacing \(k_3\) by \(-k_3\)
changes the correction by \(k_3\bmod2=\psi_3\).
\end{proof}

This construction does not identify
\(\delta_{\mathrm{fin}}|_{H\cap M}\) with a specified arithmetic
character and does not prove that restriction zero. Nor does its
conjugation invariance alone give an extension to a character on \(G\).
The finite sign, its correction, and the cubic frame character remain
separate functions until a comparison between them is proved.

\subsection{The finite interchange map}
\label{subsec:aq-fin-interchange}

Now reduce the integral matrices \eqref{eq:aq-fin-matrices} modulo
eight and put
\[
 X=U^2,\qquad Y=L^2,\qquad Z=-I,\qquad C=[X,Y]=5I,
 \qquad P=\langle X,R\rangle\subset\operatorname{SL}_2(\mathbb Z/8).
\]
Let \(K_2\) and \(K_4\) denote the kernels of reduction from
\(\operatorname{SL}_2(\mathbb Z/8)\) modulo two and modulo four,
respectively. These finite groups are unrelated to the arithmetic
subgroup \(K=N\cap H\).

\begin{proposition}[Finite interchange map]
\label{prop:aq-finite-frame-interchange}
The group \(P\) has order \(192\). There is a surjection
\begin{equation}\label{eq:aq-fin-interchange-map}
 \kappa:P\longrightarrow\operatorname{SL}_2(\mathbb F_3),
 \qquad \kappa(X)=-S,\quad \kappa(R)=U,\quad\kappa(5I)=-I.
\end{equation}
Its kernel has order eight and is
\begin{equation}\label{eq:aq-fin-interchange-kernel}
 \begin{split}
 \mathcal K&=\langle ZC,X^2C,Y^2C\rangle\\
 &=\langle3I\rangle\cdot
  \left\{I+4\begin{pmatrix}a&b\\c&a\end{pmatrix}:
                   a,b,c\in\mathbb F_2,\ a+b+c=0\right\}.
 \end{split}
\end{equation}
For every profinite commutator word \(f\) satisfying the two-cycle,
\begin{equation}\label{eq:aq-fin-interchange-word}
 \kappa(f(X,R))=f(S,U)=f(U,S)^{-1}.
\end{equation}
\end{proposition}

\paragraph{Proof idea.}
The congruence kernel has sixty-four explicit matrix normal forms.
Its quotient obtained by identifying four central involutions is
quaternion. The order-three conjugation permutes its quaternion
directions and extends that quotient to the binary tetrahedral group.

\begin{proof}\proofanchor{prop:aq-finite-frame-interchange:proof}
Matrix multiplication gives
\begin{equation}\label{eq:aq-fin-R-relations}
 R^3=I,\qquad RXR^{-1}=Y,\qquad
 RYR^{-1}=Z Y^{-1}X^{-1},\qquad (XR)^3=Z.
\end{equation}
In particular \(Y,Z\in P\).
The subgroup generated by \(X,Y,Z\) is exactly \(K_2\).
Indeed its elements have the distinct normal forms
\begin{equation}\label{eq:aq-fin-normal-forms}
 X^iY^jC^kZ^l
   =s\begin{pmatrix}1-4ij&2i\\-2j&1\end{pmatrix},
 \quad i,j\in\mathbb Z/4,\quad k,l\in\mathbb Z/2,
 \quad s=5^k(-1)^l.
\end{equation}
The four possible scalars \(s\) are exactly the odd units modulo
eight. They are read from the lower-right entry; the two off-diagonal
entries then determine \(i,j\) modulo four. Thus the sixty-four
normal forms are distinct.
Conversely, for a determinant-one matrix congruent to \(I\)
modulo two, take its odd lower-right entry as \(s\), and recover
\(i,j\) from the off-diagonal entries. The determinant determines
the upper-left entry, since \(s^{-1}=s\) modulo eight.
This proves the assertion about \(K_2\).
The reduction of \(R\) modulo two has order three, so
\(P=K_2\rtimes\langle R\rangle\), of order \(64\cdot3\).

The relations
\[
 X^4=Y^4=Z^2=C^2=1,\qquad [X,Y]=C,
 \qquad C,Z\in Z(K_2)
\]
give a presentation of \(K_2\): collection gives at most the
sixty-four normal forms, and their matrices show that all are
distinct. They also imply that \(X^2,Y^2\) are central in
\(K_2\). Adjoining the conjugation relations
\eqref{eq:aq-fin-R-relations}, with \(RZR^{-1}=Z\), gives a
presentation of \(P\).

In the target let
\[
 i_0=-S=\begin{pmatrix}0&2\\1&0\end{pmatrix},\qquad
 j_0=Ui_0U^{-1}=\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
Their direct products satisfy
\[
 i_0^2=j_0^2=[i_0,j_0]=-I,\qquad
 Ui_0U^{-1}=j_0,\qquad Uj_0U^{-1}=i_0j_0.
\]
Therefore
\[
 X\longmapsto i_0,\quad Y\longmapsto j_0,\quad
 C,Z\longmapsto-I,\quad R\longmapsto U
\]
respects the presentation. Its image contains the quaternion subgroup
and the order-three element, so it is all of
\(\operatorname{SL}_2(\mathbb F_3)\).
The three independent involutions \(ZC,X^2C,Y^2C\) lie in
\(Z(K_2)\) and in its kernel. They generate eight elements by
\eqref{eq:aq-fin-normal-forms}; this is the whole kernel, because
the image has order twenty-four.
Their matrices give \eqref{eq:aq-fin-interchange-kernel}.

These kernel generators are central in \(K_2\), not in general
in \(P\). In particular
\[
 R(X^2C)R^{-1}=Y^2C\ne X^2C.
\]
The map just constructed proves normality of the kernel without
requiring ambient centrality.

Finally \(\kappa(f(X,R))=f(-S,U)=f(S,U)\). The middle equality
holds because \(-I\) is central and the first-generator exponent
sum of a commutator word is zero; it extends from discrete words to
profinite words by continuity. The two-cycle gives
\(f(S,U)=f(U,S)^{-1}\), proving
\eqref{eq:aq-fin-interchange-word}.
\end{proof}

\paragraph{Independent finite verification.}
An exact program, separate from the preceding computation, gives a second check. It verifies all
sixty-four normal forms, the \(192\) vertices and \(768\)
generator transitions, and all \(36\,864\) pairwise homomorphism
identities. It also checks the order-eight kernel, the order-four
plane in \(K_4\), the commutator and center intersections used
below, and the failure of centrality of the kernel in \(P\).
These checks concern the stated finite matrix groups; the normal-form
and presentation proof above supplies the mathematical construction.

\subsection{The exact finite criterion for the remaining cubic defect}
\label{subsec:aq-fin-cubic-defect}

Retain the pure cubic conjugator \(A_g\) and the coefficient-two
frame character from Propositions~\ref{prop:aq-cubic-pure-frame}
and~\ref{prop:aq-cubic-frame-character}.
On \(N\), the normalized modular action gives
\(D_g=I\) and \(T_g=q(A_g)^{-1}\), as in
Lemma~\ref{lem:aq-harmonic-modular-normalization}.
The integral logarithmic coordinate gives
\begin{equation}\label{eq:aq-fin-frame-bit}
 T_{g,2}\equiv(1+4\tau(g))I\pmod8,
 \qquad q_8(A_g)^{-1}=C^{\tau(g)}\quad(g\in N).
\end{equation}
To see the scalar reduction directly, write
\(\log T_{g,2}=4\delta t\), where
\(\delta=1+2\omega\equiv1\pmod2\). The exponential gives
\(T_{g,2}\equiv1+4t\pmod8\).
Also the image of the pure free group is \(\langle X,Y\rangle\),
whose commutator subgroup is \(\langle C\rangle=\{I,5I\}\)
by \eqref{eq:aq-fin-normal-forms}. Since \(A_g\in\widehat F'\),
its word lift is the one in \eqref{eq:aq-fin-frame-bit}; no local
choice of a projective lift is involved.

\begin{proposition}[An explicit criterion for the cubic finite defect]
\label{prop:aq-fin-cubic-defect-criterion}
For \(d\in D\), the value \(H_d=f_d(X,R)\) lies in \(K_4\).
Write it uniquely as
\begin{equation}\label{eq:aq-fin-three-bits}
 H_d=I+4\begin{pmatrix}\alpha_d&\beta_d\\\gamma_d&\alpha_d\end{pmatrix},
 \qquad \alpha_d,\beta_d,\gamma_d\in\mathbb F_2.
\end{equation}
Then
\begin{equation}\label{eq:aq-fin-eta-bits}
 \eta(d)=\alpha_d+\beta_d+\gamma_d.
\end{equation}
Define the finite matrix defect
\[
 \Delta_8(d)=q_8(A_d)^{-1}f_d(X,R)^{-1}\in K_4,
 \qquad \epsilon_c(d)=\tau(d)+\eta(d).
\]
One has
\begin{equation}\label{eq:aq-fin-defect-image}
 \kappa(\Delta_8(d))=(-I)^{\epsilon_c(d)}.
\end{equation}
Thus the following conditions are equivalent, for each \(d\in D\):
\begin{align}
 \epsilon_c(d)=0
 &\quad\Longleftrightarrow\quad
 \tau(d)=\alpha_d+\beta_d+\gamma_d,\label{eq:aq-fin-defect-bit}\\
 &\quad\Longleftrightarrow\quad
 \Delta_8(d)\in\mathcal K\cap K_4
                  =\langle X^2C,Y^2C\rangle.\label{eq:aq-fin-defect-kernel}
\end{align}
The last group has order four. The character \(\epsilon_c\) is
a continuous homomorphism on \(D\).
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[equation~(1.1) and the following discussion, p.~432]{C5ANakamuraTsunogaiYasuda2010}.}

\begin{proof}\proofanchor{prop:aq-fin-cubic-defect-criterion:proof}
The common sign and finite interchange give
\[
 \kappa(H_d)=f_d(U,S)^{-1}=(-I)^{\eta(d)}.
\]
We identify its inverse image carefully.
The normal forms show
\[
 Z(K_2)=\langle X^2,Y^2,C,Z\rangle,
 \qquad |Z(K_2)|=16,
\]
because commutation with \(X,Y\) forces their normal-form
exponents to be even. Each of these four generators maps under
\(\kappa\) to \(-I\). Thus \(Z(K_2)\) is contained in the
inverse image of the target center. That inverse image also has
order \(8\cdot2=16\), so it is exactly \(Z(K_2)\).

Abelianizing the presentation of \(P\), the conjugation relations
give \([X]=[Y]\) and \(3[X]=[Z]\). The order-four and order-two
relations imply \(2[X]=0\) and \([Z]=[X]\).
There is an actual order-two quotient with these values, since they
respect the same presentation; reduction modulo two supplies the
independent order-three quotient generated by \(R\).
Consequently \(P^{\mathrm{ab}}\simeq C_2\times C_3\), and
\[
 P'\cap Z(K_2)=\langle X^2,Y^2,C\rangle=K_4.
\]
Here \(K_4\) consists of the eight matrices
\(I+4A\) with \(\operatorname{tr}A=0\) over \(\mathbb F_2\).
Since \(H_d\) is a commutator-word value, it is in \(P'\);
the preceding center calculation places it in \(K_4\).
This proves \eqref{eq:aq-fin-three-bits}.

The three generators \(C=I+4I\),
\(X^2=I+4E_{12}\) and \(Y^2=I+4E_{21}\) of \(K_4\)
all map to \(-I\). Therefore
\[
 \kappa\!\left(I+4\begin{pmatrix}\alpha&\beta\\\gamma&\alpha\end{pmatrix}\right)
       =(-I)^{\alpha+\beta+\gamma},
\]
which proves \eqref{eq:aq-fin-eta-bits}.
Equation~\eqref{eq:aq-fin-frame-bit} now gives
\eqref{eq:aq-fin-defect-image}. Its kernel in \(K_4\) is the
plane \(\alpha+\beta+\gamma=0\), namely
\(\langle X^2C,Y^2C\rangle\), proving both equivalences.
Finally \(\tau\) is a continuous homomorphism on \(M\) and
\(\eta\) is one on \(D\), so their sum is one on \(D\).
\end{proof}

The established compact-cover comparison
\(\xi_{2,3}=\tau+\psi_3\) on \(M\),
Corollary~\ref{cor:aq-cubic-two-lifts-global}, reduces on \(D\)
to \(\xi_{2,3}=\tau\). Thus
\eqref{eq:aq-fin-defect-bit} is precisely the remaining comparison
of the actual cubic bit with the common finite sign. Identifying the
two cubic lifts with each other does not prove that additional
finite equality.

\paragraph{The stronger word identity and its exact consequence.}
If the normalized nonabelian identity
\begin{equation}\label{eq:aq-fin-HF1-condition}
 A_d(u^2,v^2)^{-1}=f_d(u^2,uv)
\end{equation}
is established for every \(d\in D\), then its signed matrix
evaluation sends \(uv\) to \(-R\). The central sign disappears
from a commutator-word evaluation, so
\(q_8(A_d)^{-1}=f_d(X,R)\) and \(\Delta_8(d)=I\).
This matrix equality is stronger than the kernel-plane condition,
and in particular implies \(\epsilon_c=0\) on \(D\).
The accessory parameters and their arithmetic formulas are explicitly
distinguished in the human introduction
\cite[equation~(1.1) and the following discussion, p.~432]{C5ANakamuraTsunogaiYasuda2010}.
Neither \eqref{eq:aq-fin-HF1-condition} on full \(D\) nor the
vanishing of \(\epsilon_c\) there is asserted as proved in this
section. The finite criterion above records exactly the additional
compatibility required; it imposes no vanishing of the relative
abelian quotient.
\space
\section{The harmonic finite sign and its relative extension}
\label{sec:aq-harmonic-finite-comparison}

The normalized harmonic braid identity identifies the harmonic frame
at coefficient three with the common finite word sign. This proves
the vanishing of the harmonic comparison defect on the full group
and identifies the remaining exceptional character with the cubic
finite defect. The proof uses the dyadic identities already established
in Section~\ref{sec:aq-normalized-GF1}; its remaining arithmetic
calibration uses published formulas only on the actual Galois image.
The two arithmetic derivations below retain their respective based
conventions and are printed separately.

The remaining character also vanishes, by a cubic comparison. The harmonic proof in this section is independent of that cubic
vanishing; the combination is proved in Corollary~\ref{cor:aq-global-finite-defects-zero}.

\subsection{The signed finite quantities}

Keep the full profinite Kummer kernels
\[
 G=\widehat{\mathrm{GT}},\qquad H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad
 D=M\cap\bigcap_{q\text{ prime}}\ker\rho_q.
\]
The historical convention \(\rho_q^I=-\rho_q\) gives the same
subgroups. In particular \(D\subset N\), and
\(\psi_3=\rho_{3,2}/2\pmod2\) is zero on \(D\).

The fixed signed representation \(\widetilde q\) of
\(\widehat B_3\) sends \(u,v\) to
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
Put
\[
 \begin{gathered}
 x=u^2,\quad y=v^2,\quad s=uvu,\quad r=uv,\quad c=r^3,
 \\
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
 \end{gathered}
\]
Thus \(\widetilde q(c)=-I\) and \(\widetilde q(r)=-R\).
Let \(q\) be the restriction to the specified word lift of
\(\widehat F(x,y)\). Write \(q_3\) for reduction at coefficient
three modulo three, and \(q_8\) for reduction at coefficient two
modulo eight. These are finite quotients.

Lemma~\ref{lem:aq-harmonic-modular-normalization} gives, on \(N\),
\begin{equation}
\label{eq:aq-harmonic-finite-frames}
 \widetilde q\Phi_g=\widetilde q,\qquad
 W_g=q(\beta_g)^{-1},\qquad T_g=q(A_g)^{-1}.
\end{equation}
The actual frames \(\beta_g,A_g\) and their signed lifts are fixed;
there is no new coefficient-prime choice of a conjugator.
Theorem~\ref{thm:aq-harmonic-integral-marking} identifies this
\(W_g\), in one integral Gaussian marking, with
\(B_g^{\mathrm{ad}}(i,-1)\). It therefore fixes the interpretation
of its finite harmonic sign.

The common finite theorem supplies
\begin{equation}
\label{eq:aq-harmonic-finite-a}
 f_g(U,S)=S^{a_{\mathrm{fin}}(g)},\qquad
 a_{\mathrm{fin}}:M\longrightarrow\mathbb Z/4,
 \qquad a_{\mathrm{fin}}\bmod2=\psi_3.
\end{equation}
This is a continuous homomorphism, with full conjugation law
\[
 a_{\mathrm{fin}}(hgh^{-1})
       =\lambda(h)a_{\mathrm{fin}}(g)\pmod4.
\]
On \(D\), the original common sign is
\(\eta=a_{\mathrm{fin}}/2\pmod2\).
The coefficient-two frame character is
\begin{equation}
\label{eq:aq-harmonic-finite-tau}
 \tau(g)=\frac{\log T_{g,2}}{4(1+2\omega)}\pmod2,
 \qquad q_8(A_d)^{-1}=(5I)^{\tau(d)}\quad(d\in D),
\end{equation}
by Proposition~\ref{prop:aq-cubic-frame-character}.

\begin{proposition}[The harmonic finite comparison]
\label{prop:aq-harmonic-finite-common-sign}
For every \(g\in N\),
\begin{equation}
\label{eq:aq-harmonic-finite-whole-N}
 W_{g,3}\bmod3=S^{-a_{\mathrm{fin}}(g)}.
\end{equation}
Its exact scalar domain within \(N\) is \(N\cap\ker\psi_3\).
On this subgroup the central sign is
\(a_{\mathrm{fin}}/2\pmod2\). In particular, if
\(W_{d,3}\bmod3=(-I)^{w(d)}\) for \(d\in D\), then
\begin{equation}
\label{eq:aq-harmonic-finite-main}
 q_3(\beta_d)^{-1}=f_d(U,S),\qquad w(d)=\eta(d).
\end{equation}
\end{proposition}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-normalized-GF1-from-dyadic}, with their source credits.}

\paragraph{Proof idea.}
The exact signed GF1 identity evaluates the frame as \(f_g(U^2,S)\).
Conjugation by \(\operatorname{diag}(1,-1)\) identifies this value
with the conjugate of \(f_g(U,S)\); the extra central sign in the
second input disappears because \(f_g\) has zero exponent sum.

\begin{proof}
\proofanchor{prop:aq-harmonic-finite-common-sign:proof}
Proposition~\ref{prop:aq-normalized-GF1-from-dyadic} is an identity
in the full signed profinite braid group:
\[
 \beta_g(u^2,v^2)^{-1}=f_g(u^2,s)\qquad(g\in N).
\]
Therefore
\begin{equation}
\label{eq:aq-harmonic-finite-GF1}
 W_{g,3}\bmod3=q_3(\beta_g)^{-1}=f_g(U^2,S).
\end{equation}
No residual projective sign is suppressed in this step.

If \(P\) is a profinite word and \(z\) is central in the target,
then
\[
 P(A,zB)=P(A,B)z^{e_y(P)}.
\]
Both sides are continuous homomorphisms in \(P\) with the same
values on the two free generators; alternatively one collects the
central factors for discrete words and passes to finite quotients.
Since \(f_g\in\widehat F'\), its exponent sum \(e_y(f_g)\) is zero.

Over \(\mathbb F_3\), set \(J=\operatorname{diag}(1,-1)\).
Direct multiplication gives
\[
 JUJ^{-1}=U^{-1}=U^2,\qquad JSJ^{-1}=-S=S^{-1}.
\]
Consequently
\[
 \begin{split}
 f_g(U^2,S)&=f_g(U^2,-S)=Jf_g(U,S)J^{-1}\\
          &=JS^{a_{\mathrm{fin}}(g)}J^{-1}
            =S^{-a_{\mathrm{fin}}(g)}.
 \end{split}
\]
This proves \eqref{eq:aq-harmonic-finite-whole-N}. The matrix \(S\)
has exact order four, so its power is scalar exactly when the exponent
is even. By \eqref{eq:aq-harmonic-finite-a}, this is exactly
\(\psi_3(g)=0\). For an even exponent its negative has the same
half modulo two. Restriction to \(D\) gives
\eqref{eq:aq-harmonic-finite-main}.
\end{proof}

The character \(w\) is the half of an even exponent in a cyclic
group of order four. It is not the quadratic square character of
the whole harmonic residue torus: that character is the exponent
modulo two and is zero on both \(I\) and \(-I\). In particular
\(w,\eta,\tau,\psi_3\) must retain their different definitions.

\subsection{The raw cubic beta scalar on the radical kernel}

The original notation \(\tau_3\) also occurs as the literal scalar
\((B_{d,2}(\omega,\omega)-1)/4\pmod2\). To compare it with
\eqref{eq:aq-harmonic-finite-tau}, one must justify the division
by four for that raw beta value. The equality of quadratic characters
alone would not remove a factor in \(\mu_3\).

\begin{lemma}[Normalization of the raw beta value]
\label{lem:aq-harmonic-finite-raw-beta}
For every \(d\in D\),
\begin{equation}
\label{eq:aq-harmonic-finite-beta-mod4}
 b_d:=B_{d,2}(\omega,\omega)\equiv1\pmod{4\mathbb Z_2[\omega]}. \end{equation} In the integral cubic comparison \(T_{d,2}=e_d b_d^{\varepsilon}\), with
\(e_d\in\mu_6\) and one fixed orientation \(\varepsilon\in\{1,-1\}\),
the factor \(e_d\) is therefore one. Moreover
\begin{equation}
\label{eq:aq-harmonic-finite-raw-bit}
 \frac{b_d-1}{4}\pmod2\ \in\mathbb F_2\subset\mathbb F_4,
 \qquad
 \frac{b_d-1}{4}\pmod2=\tau(d).
\end{equation}
\end{lemma}
\sourcecredit{The component result used here is Proposition~\ref{prop:aq-harmonic-finite-common-sign}, with its source credits.}

\begin{proof}
\proofanchor{lem:aq-harmonic-finite-raw-beta:proof}
Use the actual modular commutator lattice from
Section~\ref{subsec:aq-cubic-harmonic-parity}. In
\(\overline\Gamma=C_2*C_3\), put
\[
 K_{\mathrm{mod}}=\overline\Gamma',\qquad
 a_*=ru^{-2},\quad b_*=u^4r.
\]
This free subgroup has rank two with basis \(a_*,b_*\), and
\[
 ua_*u^{-1}=b_*^{-1},\qquad
 ub_*u^{-1}=b_*a_*,\qquad s=a_*u^3.
\]
Thus on \(\Lambda=\widehat K_{\mathrm{mod}}^{\mathrm{ab}}\),
conjugation by \(u\) has matrix
\[
 J_6=\begin{pmatrix}0&1\\-1&1\end{pmatrix}
\]
in the basis \(e_1=[a_*],e_2=[b_*]\).
These are the fixed integral lattice identities already established
there, not a prime-dependent choice of basis.

Let \(Z_d\) be the action of \(\Phi_d\) on \(\Lambda\), and
let \(v_d=[\beta_d]\in\Lambda\). Since \(\Phi_d(u)=u\),
one has \(Z_dJ_6=J_6Z_d\). The signed harmonic frame equation,
applied to \(s=a_*u^3\), gives in the affine lattice quotient
\begin{equation}
\label{eq:aq-harmonic-finite-affine-column}
 (Z_d-I)e_1=2v_d.
\end{equation}
Indeed \(u^3\) acts on translations as \(-I\), so conjugating
\(a_*u^3\) by a translation adds twice that translation.

The signed modular matrices at three are
\[
 q_3(a_*)=S,\qquad
 q_3(b_*)=\begin{pmatrix}2&2\\2&1\end{pmatrix}.
\]
Their projective images are distinct commuting involutions with
nontrivial product. Since \(\Lambda/2\Lambda\) has four elements,
this identifies it with the four-element projective image of
\(K_{\mathrm{mod}}\). Proposition~\ref{prop:aq-harmonic-finite-common-sign}
makes \(q_3(\beta_d)\) scalar. Its projective image is therefore
one, and \(v_d\equiv0\pmod{2\Lambda}\).
Equation~\eqref{eq:aq-harmonic-finite-affine-column} implies
\((Z_d-I)e_1\equiv0\pmod4\). Since \(Z_d\) commutes with \(J_6\),
the same holds for \(J_6e_1=-e_2\). These two vectors are an
integral basis, so
\begin{equation}
\label{eq:aq-harmonic-finite-Z-mod4}
 Z_d\equiv I\pmod4.
\end{equation}

We identify its scalar with the raw beta value explicitly. Put
\(\zeta=1+\omega\), and use the affine multiplication
\((a,t)(b,s)=(a+tb,ts)\). The fixed integral model sends
\[
 u\longmapsto(0,\zeta),\qquad v\longmapsto(1,\zeta),
 \qquad
 a_*\longmapsto\zeta,\quad b_*\longmapsto-\omega.
\]
The basis matrix to \((1,\omega)\) is
\(\left(\begin{smallmatrix}1&0\\1&-1\end{smallmatrix}\right)\),
of determinant \(-1\). Thus \eqref{eq:aq-harmonic-finite-Z-mod4}
also says that the scalar of this model is one modulo four.

Write the actual metabelian commutator coefficient as
\[
 [f_d]=\mathcal R_d(X,Y)[x,y],\qquad
 B_d(X,Y)=1+(X-1)(Y-1)\mathcal R_d(X,Y).
\]
The affine images are
\[
 x=(0,\omega),\qquad y=(1+\zeta,\omega),\qquad
 [x,y]=(-3,1).
\]
Both pure generators act on translations by \(\omega\), hence
the image of \(f_d\) is the translation
\(\phi=-3\mathcal R_d(\omega,\omega)\).
The positive action sends \(y\) to \(f_d^{-1}yf_d\), whose
translation is \(1+\zeta+(\omega-1)\phi\). It follows that
\[
 \Phi_d([x,y])=-3+(\omega-1)^2\phi
             =-3B_d(\omega,\omega)
\]
in this translation module. On the other hand it is \(-3\) times
the scalar of \(Z_d\). Multiplication by three is injective on the
integral lattice, and is a unit at coefficient two. Thus that scalar
is exactly the raw \(B_d(\omega,\omega)\), proving
\eqref{eq:aq-harmonic-finite-beta-mod4}.
The same lattice is identified with the specified compact cubic homology by the degree-three compact-cover map; at
coefficient two this is an integral isomorphism. Consequently it is
this raw scalar, up to the single orientation, to which the cubic frame comparison applies.

The normalized frame \(T_{d,2}\) is also one modulo four.
Therefore \(T_{d,2}=e_db_d^\varepsilon\) implies
\(e_d\equiv1\pmod4\). The reduction of \(\mu_6\) modulo two
has kernel \(\{1,-1\}\), and \(-1\not\equiv1\pmod4\).
Hence reduction of \(\mu_6\) modulo four is injective and
\(e_d=1\). This removes the order-three factor as well as the
order-two factor.

Finally write \(b_d=1+4t\). Its norm is one because it is the
actual multiplier-one compact homology scalar. Reduction of
\(t+\bar t+4t\bar t=0\) modulo two gives \(t=\bar t\) in
\(\mathbb F_4\), hence \(t\bmod2\in\mathbb F_2\).
Also \(b_d^{-1}\equiv b_d\pmod8\), and
\(1+2\omega\equiv1\pmod2\). The logarithmic definition of
\(\tau\), with \(T_{d,2}=b_d^{\varepsilon}\), now gives
\eqref{eq:aq-harmonic-finite-raw-bit}.
\end{proof}

\subsection{The exact comparison defects}

The definitions in the
 are
\begin{equation}
\label{eq:aq-harmonic-finite-defects}
 \epsilon_h^D=w+\eta,\qquad
 \epsilon_c^D=\tau+\eta,\qquad
 \chi_3^D=w+\tau=\epsilon_h^D+\epsilon_c^D.
\end{equation}
The
uses the notation \(w_3+\tau_3\).
Its \(w_3\) is exactly the scalar sign
\(W_{d,3}\bmod3=(-I)^{w_3(d)}\); the fixed Gaussian marking
therefore gives \(w_3=w\). Its raw-beta formula for \(\tau_3\)
is exactly \eqref{eq:aq-harmonic-finite-raw-bit}, so \(\tau_3=\tau\).
This checks the source definitions, including the scalar normalization.

The finite matrix versions are
\begin{align}
 (-I)^{\epsilon_h^D(d)}
    &=q_3(\beta_d)^{-1}f_d(U,S)^{-1},
       \label{eq:aq-harmonic-finite-h-defect}\\
 (-I)^{\epsilon_c^D(d)}
    &=\kappa\bigl(q_8(A_d)^{-1}f_d(X,R)^{-1}\bigr),
 \qquad X=U^2\pmod8.
       \label{eq:aq-harmonic-finite-c-defect}
\end{align}
The first is immediate from the two central signs. The second is
Proposition~\ref{prop:aq-fin-cubic-defect-criterion}, with the
established map \(\kappa(5I)=-I\).
The global characters are the unique continuous extensions of these functions which are zero on \(H\).
Their existence will be proved below.

\subsection{Two arithmetic derivations of the cubic calibration}

The harmonic equality already proves \(\epsilon_h^D=0\) on all
of \(D\). The arithmetic zero restriction of \(\epsilon_c^D\)
requires an additional input. We give two derivations from the
published one-dimensional formulas. They share that human arithmetic
source; the distinction is between a direct equation in \(f\) and
an accessory-parameter calculation with its based orientation checked.

\begin{lemma}[The arithmetic cubic word]
\label{lem:aq-harmonic-finite-arithmetic-word}
For an actual \(\gamma\in G_{\mathbb Q}\) satisfying
\(\lambda_\gamma=1\) and the full coordinate
\(\rho_3(\gamma)=0\), put \(d=\iota(\gamma)\). Then
\begin{equation}
\label{eq:aq-harmonic-finite-arithmetic-HF1}
 A_d(u^2,v^2)^{-1}=f_\gamma(u^2,uv)
                   \quad\text{in }\widehat B_3.
\end{equation}
This arithmetic assertion does not require \(\rho_2(\gamma)=0\).
It is not asserted here for nonarithmetic GT elements.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~3 (II$\prime$), p.~42]{C6ALochakNakamuraSchneps2004};
\citet[Section 5, equation (II$'$), p.~447]{C5ANakamuraTsunogaiYasuda2010};
\citet[pp.~431--432, equation (1.1)]{C5ANakamuraTsunogaiYasuda2010};
\citet[Section 5, p.~447]{C5ANakamuraTsunogaiYasuda2010};
\citet[Theorem~2 (HF1), p.~42]{C6ALochakNakamuraSchneps2004};
\citet[pp.~444--445, formula (HF1)]{C5ANakamuraTsunogaiYasuda2010}.}

\begin{proof}[First proof: the equation in the main parameter]
\proofanchor{lem:aq-harmonic-finite-arithmetic-word:proof-main-parameter}
Theorem 3 (II$'$) of Lochak, Nakamura, and Schneps (2004, p.~42)
is explicitly an equation on the image of \(G_{\mathbb Q}\).
\cite[Theorem~3 (II$\prime$), p.~42]{C6ALochakNakamuraSchneps2004}.
At the stated coordinates it gives
\begin{equation}
\label{eq:aq-harmonic-finite-arithmetic-IIprime}
 f_\gamma(u^2,v^2)
       =f_\gamma(v^2,uv)^{-1}f_\gamma(u^2,uv).
\end{equation}
The paper uses its \(\tau\)-convention: its based parameter is
defined by \(\gamma(p)=f_\gamma^{-1}p\), so the induced action
is \(x\mapsto x^\lambda\), \(y\mapsto f_\gamma^{-1}y^\lambda f_\gamma\).
Its consecutive generators \(\tau_1,\tau_2\) map to the present
\(u,v\). The complete convention dictionary is in Section 7,
pp.~71--74. This same arithmetic equation is reproduced in
Nakamura--Tsunogai--Yasuda, Section 5, p.~447
\cite[Section 5, equation (II$'$), p.~447]{C5ANakamuraTsunogaiYasuda2010}.

Put \(h_\gamma^*=f_\gamma(u^2,r)\).
Its image in \(\widehat{\overline\Gamma}=\widehat{C_2*C_3}\)
lies in \(\widehat F\): in the quotient \(S_3\), the arguments
are \(1,\bar r\), and a commutator word evaluates to one on a
cyclic subgroup. The exact braid equality \(ru^2r^{-1}=v^2\)
gives
\[
 \operatorname{Ad}_r(h_\gamma^*)=f_\gamma(v^2,r).
\]
Thus \eqref{eq:aq-harmonic-finite-arithmetic-IIprime} says
\[
 f_\gamma=
 \operatorname{Ad}_r(h_\gamma^*)^{-1}h_\gamma^*
 =\operatorname{Ad}_r((h_\gamma^*)^{-1})
                           ((h_\gamma^*)^{-1})^{-1}.
\]
Uniqueness of the pure cubic conjugator in the canonical coboundary
\(f_\gamma=\operatorname{Ad}_r(A_d)A_d^{-1}\) gives
\(A_d=(h_\gamma^*)^{-1}\) in \(\widehat F\).
This checks the rotation through an actual braid identity; it does
not presume a convention for the accessory parameter's \(\omega\).

The signed lifts of \(A_d^{-1}\) and \(h_\gamma^*\) differ, if at
all, by \(c^e\). Both have zero braid degree: \(A_d\in\widehat F'\),
and \(h_\gamma^*\) is an evaluation of the commutator word
\(f_\gamma\). Since \(c\) has degree six, \(6e=0\) in
\(\widehat{\mathbb Z}\); torsion-freeness gives \(e=0\).
This proves \eqref{eq:aq-harmonic-finite-arithmetic-HF1} in the
full signed group.
\end{proof}

\begin{proof}[Second proof: the accessory word and its positive rotation]
\proofanchor{lem:aq-harmonic-finite-arithmetic-word:proof-accessory}
Let \(h_\gamma\) be the cubic accessory word of the human sources.
At multiplier one, equation (1.1) of Nakamura--Tsunogai--Yasuda is
\begin{equation}
\label{eq:aq-harmonic-finite-accessory}
 f_\gamma(x,y)=h_\gamma(y,z)^{-1}h_\gamma(x,y),
 \qquad z=(xy)^{-1}.
\end{equation}
Their positive action is exactly
\(\gamma(x)=x^{\lambda_\gamma}\),
\(\gamma(y)=f_\gamma^{-1}y^{\lambda_\gamma}f_\gamma\)
\cite[pp.~431--432, equation (1.1)]{C5ANakamuraTsunogaiYasuda2010}.
In the pure modular free group the present rotation is
\[
 \varsigma=\operatorname{Ad}_r,\qquad
 \varsigma(x)=y,\quad\varsigma(y)=z,\quad\varsigma(z)=x.
\]
Consequently \(h_\gamma(y,z)=\varsigma(h_\gamma)\), with this
rotation rather than its inverse. The source also computes the
based modular action as
\[
 \gamma(\tau_1\tau_2)
    =f_\gamma(x,y)^{-1}y^{(1-\lambda_\gamma)/2}(\tau_1\tau_2).
\]
At multiplier one it is precisely \(\Phi_\gamma(r)=f_\gamma^{-1}r\)
\cite[Section 5, p.~447]{C5ANakamuraTsunogaiYasuda2010}.
This separately verifies the convention used in
\eqref{eq:aq-harmonic-finite-accessory}.

The matrix of \(\varsigma\) on pure abelianization is
\[
 J_3=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
 \det(I-J_3)=3.
\]
Abelianization of \eqref{eq:aq-harmonic-finite-accessory} gives
\((I-J_3)[h_\gamma]=0\). Multiplication by three is injective on
\(\widehat{\mathbb Z}\), so \([h_\gamma]=0\).
Hence \(h_\gamma\in\widehat F'\), and its inverse satisfies
\[
 \varsigma(h_\gamma^{-1})(h_\gamma^{-1})^{-1}=f_\gamma.
\]
Pure-frame uniqueness now gives the equality of designated words
\begin{equation}
\label{eq:aq-harmonic-finite-accessory-identification}
 h_\gamma=A_{\iota(\gamma)}^{-1}.
\end{equation}

Theorem 2 (HF1) of Lochak--Nakamura--Schneps (2004, p.~42) is
explicitly restricted to the actual Galois image
\cite[Theorem~2 (HF1), p.~42]{C6ALochakNakamuraSchneps2004}. For
\(\lambda_\gamma=1\), its positive branch \(\xi_+=\tau_1\tau_2\)
is
\[
 h_\gamma(\tau_1^2,\tau_2^2)
    =(\tau_1\tau_2)^{-3\rho_3(\gamma)/2}
      f_\gamma(\tau_1^2,\tau_1\tau_2)
      \tau_1^{3\rho_3(\gamma)}.
\]
The same formula for the same accessory parameter is stated in the
proof of Proposition 4.11 of Nakamura--Tsunogai--Yasuda
\cite[pp.~444--445, formula (HF1)]{C5ANakamuraTsunogaiYasuda2010}.
When the full \(\rho_3\) is zero, both correction powers are one.
Substitution of \eqref{eq:aq-harmonic-finite-accessory-identification}
then proves \eqref{eq:aq-harmonic-finite-arithmetic-HF1} directly
in \(\widehat B_3\).
\end{proof}

\begin{corollary}[Arithmetic zero restriction of both defects]
\label{cor:aq-harmonic-finite-arithmetic-calibration}
For every \(d\in D\cap H\),
\begin{equation}
\label{eq:aq-harmonic-finite-arithmetic-signs}
 \tau(d)=\eta(d)=w(d).
\end{equation}
In particular \(\epsilon_h^D,\epsilon_c^D,\chi_3^D\) all vanish
on \(D\cap H\).
\end{corollary}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-harmonic-finite-arithmetic-word}, Proposition~\ref{prop:aq-finite-frame-interchange}, with their source credits.}

\begin{proof}
\proofanchor{cor:aq-harmonic-finite-arithmetic-calibration:proof}
Choose an actual Galois lift \(\gamma\) of \(d\). The arithmetic
Kummer comparison gives \(\lambda_\gamma=1\) and
\(\rho_3(\gamma)=0\), so either proof of
Lemma~\ref{lem:aq-harmonic-finite-arithmetic-word} applies.
The signed image of \(uv\) is \(-R\); central collection yields
\[
 q_8(A_d)^{-1}=f_d(X,-R)=f_d(X,R).
\]
Use the exact finite interchange of
Proposition~\ref{prop:aq-finite-frame-interchange}:
\[
 \kappa(5I)=-I,\qquad
 \kappa(f_d(X,R))=f_d(U,S)^{-1}.
\]
Equations \eqref{eq:aq-harmonic-finite-tau} and
\eqref{eq:aq-harmonic-finite-main} now give
\[
 (-I)^{\tau(d)}=f_d(U,S)^{-1}=(-I)^{\eta(d)}.
\]
The two central signs over \(\mathbb F_3\) are distinct, so
\(\tau(d)=\eta(d)\). The harmonic comparison gives the equality
with \(w(d)\).
\end{proof}

The published formulas were applied only to the actual Galois image;
neither proof supplies normalized HF1 on full GT.

\begin{proposition}[The two finite comparison defects]
\label{prop:aq-two-finite-defects}
On \(D\), the functions \(\epsilon_h^D=w+\eta\) and
\(\epsilon_c^D=\tau+\eta\) are continuous homomorphisms and
\(\chi_3^D=\epsilon_h^D+\epsilon_c^D\). More explicitly,
\begin{align*}
 (-I)^{\epsilon_h^D(d)}
   &=q_3(\beta_d)^{-1}f_d(U,S)^{-1},\\
 (-I)^{\epsilon_c^D(d)}
   &=\kappa\bigl(q_8(A_d)^{-1}f_d(X,R)^{-1}\bigr).
\end{align*}
Both defects vanish on \(D\cap H\). Their simultaneous vanishing
implies \(\chi_3^D(d)=0\), and the exact condition for this last
equality is \(\epsilon_h^D(d)=\epsilon_c^D(d)\).
\end{proposition}
\sourcecredit{The component results used here are Corollary~\ref{cor:aq-harmonic-finite-arithmetic-calibration}, with their source credits.}

\begin{proof}
\proofanchor{prop:aq-two-finite-defects:proof}
The common finite theorem makes \(\eta\) a continuous homomorphism.
The harmonic comparison gives \(w=\eta\), and the cubic frame
calculation gives the continuous character \(\tau\). Hence the two
defects and their sum are continuous homomorphisms. Substitution of
\(q_3(\beta_d)^{-1}=(-I)^{w(d)}\),
\(f_d(U,S)=(-I)^{\eta(d)}\),
\(q_8(A_d)^{-1}=(5I)^{\tau(d)}\), and
\(\kappa(5I)=-I\) proves both displayed identities, using the
word-interchange formula for the second one. Arithmetic vanishing is
Corollary~\ref{cor:aq-harmonic-finite-arithmetic-calibration}.
Finally addition in \(\mathbb F_2\) proves both the sufficient
condition and the stated exact equality condition.
\end{proof}

\subsection{The full-group extension and the precise remaining value}

\begin{proposition}[The harmonic relative defect]
\label{prop:aq-harmonic-finite-global}
Each of \(\epsilon_h^D,\epsilon_c^D,\chi_3^D\) has a unique
continuous homomorphism extension to \(G\) which is zero on \(H\).
With the original unhatted notation for those extensions,
\begin{equation}
\label{eq:aq-harmonic-finite-global}
 \epsilon_h=0,\qquad \chi_3=\epsilon_c\qquad\text{on }G.
\end{equation}
For every decomposition \(g=dh\), \(d\in D\), \(h\in H\),
\begin{equation}
\label{eq:aq-harmonic-finite-global-value}
 \chi_3(g)=\epsilon_c(g)=\tau(d)+\eta(d).
\end{equation}
The value is independent of the decomposition. This is the exact
global meaning of the original shorthand \(\chi_3=\epsilon_c=\tau+\eta\).
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[equations (3)--(4), p.~102; Lemmas 4.1--4.2,
pp.~105--106]{C5AFurusho2003};
\citet[Theorem 8.1, equation (50), author pp.~30--32]{C5AEnriquez2007};
\citet[Theorem 1 (II$'$), p.~199; Theorem 2 (HF1),
pp.~199--200]{C5ATsunogaiNakamura2002}.
The component results used here are Corollary~\ref{cor:aq-cubic-two-lifts-global}, Proposition~\ref{prop:aq-two-adic-normalizer-classes}, Corollary~\ref{cor:aq-harmonic-finite-arithmetic-calibration}, Lemma~\ref{lem:aq-joint-rational-kummer}, with their source credits.}

\begin{proof}
\proofanchor{prop:aq-harmonic-finite-global:proof}
The functions \(w,\eta,\tau\) are continuous homomorphisms on \(D\).
The first two are \(G\)-invariant by
\eqref{eq:aq-harmonic-finite-main} and the full covariance of
\(a_{\mathrm{fin}}\). To see the same for \(\tau\), use the compact comparison proved earlier, without a cubic word comparison:
Corollary~\ref{cor:aq-cubic-two-lifts-global} gives
\(\tau=\xi_{2,3}+\psi_3\) on \(M\), and
Proposition~\ref{prop:aq-two-adic-normalizer-classes} makes the
actual compact character \(\xi_{2,3}\) \(G\)-invariant.
The Kummer conjugation law multiplies \(\rho_{3,2}/2\) by the odd
unit \(\lambda_2(h)\), so \(\psi_3\) is invariant too.
Thus all three defects in \eqref{eq:aq-harmonic-finite-defects}
are continuous \(G\)-invariant homomorphisms on \(D\).
Their zero restriction to \(D\cap H\) is
Corollary~\ref{cor:aq-harmonic-finite-arithmetic-calibration}.

The Kummer crossed law makes \(D\) normal, and
Lemma~\ref{lem:aq-joint-rational-kummer} supplies \(G=DH\).
For any one of the three defects \(e_D\), define
\[
 e(dh)=e_D(d).
\]
If \(dh=d'h'\), then \((d')^{-1}d=h'h^{-1}\in D\cap H\),
so the zero arithmetic restriction makes the value well defined.
For products,
\[
 (d_1h_1)(d_2h_2)=d_1(h_1d_2h_1^{-1})h_1h_2,
\]
and invariance gives \(e(d_1h_1d_2h_2)=e_D(d_1)+e_D(d_2)\).
Thus the extension is a homomorphism and is zero on \(H\).
The multiplication map \(D\times H\to G\) is a compact
surjection onto a Hausdorff space and hence a quotient map.
Its pullback \((d,h)\mapsto e_D(d)\) is continuous; therefore
the extension is continuous. Its restrictions to \(D\) and \(H\)
make it unique because \(G=DH\).

On \(D\),
\(w=\eta\) makes \(\epsilon_h^D=0\) and
\(\chi_3^D=\epsilon_c^D\). The extension formula proves
\eqref{eq:aq-harmonic-finite-global} and
\eqref{eq:aq-harmonic-finite-global-value}.
\end{proof}

The formula \(\tau+\eta\) in the global conclusion means this
unique relative extension; \(\eta\) has not been defined on an
arbitrary element of \(G\) by a central-sign evaluation.
The equality of the two cubic compact-cover lifts was used to verify
invariance and identify the raw scalar. It does not force the
remaining relative character to vanish.

For completeness, write
\[
 f_d(X,R)=I+4\begin{pmatrix}\alpha_d&\beta_d\\
                           \gamma_d&\alpha_d\end{pmatrix},
 \qquad C=5I,\quad Y=L^2\pmod8.
\]
Proposition~\ref{prop:aq-fin-cubic-defect-criterion} identifies the
exact remaining value as
\begin{equation}
\label{eq:aq-harmonic-finite-remaining}
 \chi_3(d)=\epsilon_c(d)
    =\tau(d)+\alpha_d+\beta_d+\gamma_d.
\end{equation}
Equivalently, if
\(\Delta_8(d)=q_8(A_d)^{-1}f_d(X,R)^{-1}\), then
\[
 \chi_3(d)=0
 \quad\Longleftrightarrow\quad
 \Delta_8(d)\in\langle X^2C,Y^2C\rangle\subset K_4.
\]
The subgroup has order four. A normalized cubic word identity on
the relevant full-GT domain would imply \(\Delta_8(d)=I\),
which is a separate assertion. The exact finite consequence \(\chi_3=0\) is established in Corollary~\ref{cor:aq-global-finite-defects-zero}.

\paragraph{Methods and original coverage.}
The harmonic word input uses Furusho's nonabelian dyadic identities
and Enriquez's full-profinite-GT distribution theorem, together with
the already proved relation IV
\cite[equations (3)--(4), p.~102; Lemmas 4.1--4.2,
pp.~105--106]{C5AFurusho2003}
\cite[Theorem 8.1, equation (50), author pp.~30--32]{C5AEnriquez2007}. In Lemmas~4.3 and~4.4 of \cite{C5AFurusho2003}
(pp.~106--107), which are not used here, the Fox calculus gives the second summands \(y^{2q}P_X^\iota(1+x)\) in~(8) and
\(y^{q}P_X^\iota(1+x)\) in~(10), where \(P_X^\iota 2x\) and \(y^{-q}P_X^\iota 2x\) are printed; the two differences cancel in the
later substitution that combines the two formulas.
The finite conjugation by \(J\) and a harmonic derivation give the same calculation, which is printed once. The raw-beta normalization retains
the actual modular-lattice method of
Section~\ref{subsec:aq-cubic-harmonic-parity}, with its modulo-four
conclusion proved explicitly above.

For the arithmetic calibration, the first proof uses the equation in
\(f\) directly; the second retains the accessory word and the
positive based rotation. Their human inputs are the arithmetic
equations of Lochak--Nakamura--Schneps (2004, Theorems 2--3,
pp.~41--42), and the convention checks in
Nakamura--Tsunogai--Yasuda (2010, equation (1.1), p.~432;
Proposition 4.11, pp.~444--445; Section 5, p.~447).
The latter confirms the common convention and does not turn the
arithmetic formulas into full-GT identities. An earlier conference
account of Tsunogai and Nakamura prints the same arithmetic equations
\cite[Theorem 1 (II$'$), p.~199; Theorem 2 (HF1),
pp.~199--200]{C5ATsunogaiNakamura2002}.
This conference account is a separate bibliographic item from the
2003 \emph{Forum Mathematicum} paper cited as [NT] by
Lochak--Nakamura--Schneps and as reference 19 by
Nakamura--Tsunogai--Yasuda.

The harmonic equality and the global harmonic clauses are established here, together with the existence, uniqueness and sum assertions of the two extensions; the cubic-vanishing clauses are proved in Corollary~\ref{cor:aq-global-finite-defects-zero}. This section does not prove the eighth-root field interpretation of the exceptional character.

\space
\section{The cubic word with vanishing third Kummer coordinate}
\label{sec:aq-normalized-cubic-word}

The finite comparison of Section~\ref{sec:aq-finite-cubic-comparison}
has an exact nonabelian source.  For an actual element of the full
profinite GT group, vanishing of the full third Kummer coordinate
normalizes the cubic conjugator as a specific GT word.  We prove
\[
 A_g(u^2,v^2)^{-1}=f_g(u^2,uv)
 \qquad
 \bigl(g\in\ker\lambda\cap\ker\rho_3\bigr)
\]
in the signed profinite braid group.  This identifies the finite
central sign with the cubic frame character on the full radical
kernel.

The cyclic-centralizer and second-filling method is that of \cite[\S22]{C5AArithmeticQuotient2026}.
The proof below gives it in full.  Its published inputs are the full
distribution theorem of Enriquez, genus-zero automorphism rigidity,
finite-subgroup conjugacy in completed mapping class groups, and
the congruence topology of a group of lifts.  The published arithmetic comparison is Lochak--Nakamura--Schneps
\cite[Theorems~2--3, pp.~41--42]{C6ALochakNakamuraSchneps2004}.
The arithmetic
braid formula in Nakamura--Tsunogai--Yasuda
\cite[Proposition~4.13 and Theorem~4.16, pp.~445--446]
{C5ANakamuraTsunogaiYasuda2010} is used only at its arithmetic scope.
It is not the reason that the word identity below holds on full GT.

Write \(G=\widehat{\mathrm{GT}}\), \(M=\ker\lambda\), and
\[
 D=\ker\lambda\cap\bigcap_{q\text{ prime}}\ker\rho_q.
\]
Every coordinate in this definition is the full profinite coordinate.
Use the positive convention
\[
 \phi_g(x)=x^{\lambda_g},\qquad
 \phi_g(y)=f_g(x,y)^{-1}y^{\lambda_g}f_g(x,y),
 \qquad f_g\in\widehat F(x,y)'.
\]
The element \(A_g\) is the unique pure cubic conjugator of
Proposition~\ref{prop:aq-cubic-pure-frame}.  In particular,
with \(r=uv\), \(a=u^2\), \(b=v^2\), its modular image satisfies
\begin{equation}
\label{eq:aq-ncw-frame}
 \Phi_g(r)=A_grA_g^{-1}=f_g(a,b)^{-1}r,\qquad
 f_g(a,b)=\operatorname{Ad}(r)(A_g)A_g^{-1},
 \qquad A_g\in\widehat F(a,b)'.
\end{equation}
We retain the ordered generators and the signed lift throughout.

\subsection{The exact cyclic distribution input}
\label{subsec:aq-ncw-distribution}

For \(n\geq1\), put
\[
 W_n=\ker\bigl(\widehat F(x,y)\longrightarrow\mathbb Z/n,\quad
                  x\longmapsto1,\ y\longmapsto0\bigr).
\]
Its free profinite basis consists of \(X=x^n\) and
\(y_j=x^jyx^{-j}\), \(0\leq j<n\).  Define
\[
 d_n:W_n\longrightarrow\widehat F(x,y),\qquad
 X\longmapsto x,\quad y_0\longmapsto y,\quad
 y_j\longmapsto1\quad(j\ne0).
\]
Enriquez's Theorem~8.1 and equation~(50) give, for every
actual \(g\in G\),
\begin{equation}
\label{eq:aq-ncw-distribution}
 d_n(f_g)=y^{c_n(g)}f_g,\qquad
 c_n(g)=\operatorname{exp}_y d_n(f_g).
\end{equation}
This theorem is stated for the full profinite group and even its
endomorphism semigroup
\cite[\S8, Theorem~8.1 and equation~(50), author pp.~30--32]
{C5AEnriquez2007}.  Here \(d_n\) is its \(\delta_n\).
In particular this is an identity of words, stronger than an
identity in a Schreier abelianization.

Two literal slips in the last paragraph of the source proof are
read with their typed meanings: after equation~(51),
\(\partial_0(f)\) belongs to \(K_{3,n}\), and the word denoted
\(h\) is \(\delta_n(f)\).
The commuting-square argument also distinguishes two different
maps of configuration spaces.  If
\[
 \mathcal W_{k,n}
 =\{(z_1,\ldots,z_k)\in(\mathbb C^\times)^k:
             z_i\ne\zeta z_j\ (i\ne j,\ \zeta\in\mu_n)\},
\]
the covering \((z_i)\mapsto(z_i^n)\) induces the subgroup
inclusion \(K_{k,n}\hookrightarrow P_{k+1}\), whereas coordinate
inclusion \((z_i)\mapsto(z_i)\) induces \(\delta_n\).
The power maps printed in the proof of its commuting-square
lemma verify the former square.

For the square involving \(\delta_n\), use coordinate inclusion.
The lifted modified doubling replaces a coordinate by the pair
\(z,z(1+\varepsilon)^{1/n}\); downstairs the identical pair is
the ordinary modified doubling with parameter
\(\varepsilon'=(1+\varepsilon)^{1/n}-1\).
For the first modified doubling, the pair starts with
\(\varepsilon^{1/n}z\), so use \(\varepsilon'=\varepsilon^{1/n}\).
The positive parameters give the same homomorphism on fundamental
groups.  More explicitly, on a compact representative of a loop
and of a homotopy between such loops choose a common smaller
positive parameter bound than the distances to all collision
divisors.  Varying between the two positive parameters then gives
a collision-free homotopy of the doubling maps.  The positive
basepoint paths vary in the same homotopy, so the induced based
homomorphisms agree.  Adjoining the final point \(1\), and the
initial-strand map in a sufficiently narrow common sector, commute
directly with coordinate inclusion.  This proves the right-hand
squares used in the distribution proof; it does not change
\eqref{eq:aq-ncw-distribution}.

In the case needed below, let \(g\in M\) and \(n=3\).
The extra power of \(y\) in
\eqref{eq:aq-ncw-distribution} commutes with \(y\), giving
\begin{equation}
\label{eq:aq-ncw-K3}
 d_3\phi_g|_{W_3}=\phi_gd_3.
\end{equation}
Indeed both maps send \(X\) to \(x\), and both send \(y_0\)
to \(f_g^{-1}yf_g\).  For \(j=1,2\),
\[
 \phi_g(y_j)
   =(x^jf_g^{-1}x^{-j})\,y_j\,(x^jf_gx^{-j}).
\]
The conjugating factors lie in \(W_3\), since \(f_g\) is a
commutator, and \(d_3(y_j)=1\).  This verifies the equality on
every free generator.  No hypothesis on \(c_3(g)\) is needed
for this compatibility.

\subsection{The cyclic centralizer with its full topology}
\label{subsec:aq-ncw-centralizer}

Fix a primitive cube root \(\omega\).  On the sphere mark
\(0,\infty\) and three free orbits
\[
 D_{i,j}=\omega^jt_i
 \quad(1\leq i\leq3,\ j\in\mathbb Z/3),\qquad
 t_i\ne0,\quad t_i^3\ne t_k^3\quad(i\ne k).
\]
Let \(h(z)=\omega z\), \(\mathcal H=\langle h\rangle\), and
let \(\mathcal G\) be the mixed mapping class group whose
label permutations fix \(0,\infty\) individually and commute
with the permutation of \(h\).  Set
\(\mathcal N=C_{\mathcal G}(\mathcal H)\).
The coordinate \(w=z^3\) gives the discrete exact sequence
\begin{equation}
\label{eq:aq-ncw-centralizer-discrete}
 1\longrightarrow\mathcal H\longrightarrow\mathcal N
   \longrightarrow Q_3\longrightarrow1,\qquad
 Q_3=\Gamma_{0,\{0\},\{\infty\},[3]}.
\end{equation}
Brackets allow permutations of the three orbit labels.

Here every marked point has first been deleted, so the covering
is unbranched.  Its monodromy is \((1,-1,0,0,0)\) on the five
positive peripheral loops of the quotient.  Every mapping class
in \(Q_3\) preserves this character and has a lift commuting
with \(h\); the three lifts differ by \(\mathcal H\).
The kernel and isotopy independence are the Birman--Hilden
sequence for an unbranched punctured-sphere cover
\cite[Theorem~1, p.~424]{C5ABirmanHilden1973}.
The closed-sphere exception in that theorem does not apply
to either punctured surface.  The same descent is described
in Boggi's centralizer sequence
\cite[\S2.1, equation~(3)]{C6ABoggiSymmetric2026}.
The construction and the argument apply also to two free orbits.

We need the full profinite completion in this sequence.
For clarity this follows already from the unbranched
specialization of Boggi's transfer lemma
\cite[Lemma~2.3, pp.~4--5; also Theorem~A and Corollary~B, p.~1]
{C6ABoggiSymmetric2026}, as follows.
Let \(\Pi\) be the fundamental group of the downstairs punctured
sphere and \(V\) the normal index-three subgroup corresponding
to the upstairs surface.  A group of lifts of a subgroup
\(Q\) acting on \(\Pi\) has kernel \(\Pi/V\).
Automorphisms of \(\widehat\Pi\) preserving \(\widehat V\),
modulo conjugation by \(\widehat V\), restrict injectively to
\(\operatorname{Out}(\widehat V)\).  In fact, a representative
fixing \(\widehat V\) pointwise has, for every \(s\in\widehat\Pi\),
\(s^{-1}\alpha(s)\in C_{\widehat\Pi}(\widehat V)=1\).
The last centralizer is trivial: its elements have a power
in the center-free open free group \(\widehat V\), while the
free profinite group \(\widehat\Pi\) has no nontrivial torsion.
The kernel of the map from these automorphism classes to
\(\operatorname{Out}(\widehat\Pi)\) is exactly \(\Pi/V\).
These two facts identify the congruence kernel of the completed
group of lifts with that of \(\widehat Q\), which is precisely
the transfer assertion in this unbranched case.

Genus-zero congruence faithfulness downstairs, including
finite-index mixed groups, follows from Asada's genus-zero
theorem
\cite[Introduction, Theorem (i)--(ii), preprint p.~3]
{C5AAsada2001}.  The finite-index assertion also follows
by restricting the faithful action of the completed full
mapping class group to its open subgroup.  If one starts
with the pure formulation, a kernel element in the full
completed group has trivial permutation, because its
action on the distinct peripheral conjugacy classes is
trivial.  It therefore lies in the completed pure subgroup,
where Asada's faithfulness applies; this proves the required
full formulation.
Thus \(\widehat{\mathcal N}\) acts faithfully on
\(\operatorname{Out}(\widehat V)\).
Its action factors through \(\widehat{\mathcal G}\);
consequently the natural map
\(\widehat{\mathcal N}\to\widehat{\mathcal G}\) is injective.
The deck group is separated by its permutation of the marked
points.  Right exactness of profinite completion now gives
\begin{equation}
\label{eq:aq-ncw-centralizer-completed}
 \overline{\mathcal N}=\widehat{\mathcal N},\qquad
 \widehat{\mathcal N}/\mathcal H=\widehat Q_3.
\end{equation}

There is a separate closure assertion.  Boggi--Zalesskii's
finite-\(3\)-subgroup theorem gives
\begin{equation}
\label{eq:aq-ncw-centralizer-closure}
 C_{\widehat{\mathcal G}}(\mathcal H)
      =\overline{C_{\mathcal G}(\mathcal H)}
      =\widehat{\mathcal N}
\end{equation}
\cite[Theorem~A(iii), p.~3; \S6.1, Proposition~6.1 and
Theorem~6.2(iii), pp.~16--17]{IVBZFinite2024}.
That section proves goodness and finite virtual cohomological
type for the genus-zero mapping class groups in use.
Residual finiteness is supplied by the faithful congruence
action.  These hypotheses pass to finite-index subgroups;
the cohomology comparison passes by Shapiro's lemma.
Thus the theorem applies to the actual mixed group
\(\mathcal G\).  The closure theorem and the full-topology
argument serve different purposes in
\eqref{eq:aq-ncw-centralizer-closure}.

\subsection{Correcting the rotation and recovering the GT parameter}
\label{subsec:aq-ncw-parameter}

Let \(g=(1,f_g)\in G\).  The standard genus-zero braid action
has representatives \(\alpha_g\) on the completed mixed
mapping class groups
\cite[Definition~1.1 and equation~(1.3), p.~657]
{C5ASchneps2006Automorphisms}.  It is the identity on the
finite permutation quotient, and it is multiplication by
\(\lambda_g=1\) on the abelianization of a pure group.
Labeled forgetting is compatible up to a pure inner
automorphism.  One can check purity in the braid formulas:
forgetting strands after the first \(k\) leaves exactly the
formulas for \(B_k\); a disappearing generator becomes a
conjugate of its disappearing power.  For any other labeled
subset conjugate by a braid \(b\).  The extra element
\(\alpha_g(b)b^{-1}\) is pure, because the permutations agree.
We keep these corrections rather than identifying based
automorphisms from outer equalities.

Put \(P=\Gamma_{0,11}\) and
\(\mathcal G_{\mathrm{cyc}}=P\mathcal H\).
The finite permutation condition ensures that
\(\alpha_g(\mathcal H)\) lies in
\(\widehat{\mathcal G}_{\mathrm{cyc}}\).
The finite-\(3\)-subgroup theorem conjugates it to a
discrete subgroup of \(\mathcal G_{\mathrm{cyc}}\)
\cite[Theorem~A(i), p.~3; Theorem~6.2(i), p.~17]
{IVBZFinite2024}.  The conjugator can be chosen pure:
write a first conjugator as \(h^jp\), \(p\in\widehat P\),
and absorb the discrete factor \(h^j\) into the resulting
discrete subgroup.  The resulting generator still has the
permutation of \(h\), since the cyclic quotient is abelian.

Nielsen realization for a punctured sphere realizes this
order-three subgroup conformally; the finite-type extension
with cusps is in Kerckhoff, \S4, pp.~255--256
\cite{C5AKerckhoff1983}.  After placing its fixed points at
\(0,\infty\), its generator is \(z\mapsto\omega z\) or
\(z\mapsto\omega^{-1}z\).
The labeled configurations for the first case form the
connected space
\[
 \{(t_1,t_2,t_3)\in(\mathbb C^\times)^3:
                         t_i^3\ne t_k^3\ (i\ne k)\}.
\]
For the second case first exchange the two fixed-point labels.
It follows that there is a completed mapping class \(e\),
pure or pure followed by \((0\ \infty)\), fixing each free
label in its permutation, such that
\begin{equation}
\label{eq:aq-ncw-corrected-action}
 \alpha'=\operatorname{Ad}(e^{-1})\alpha_g
                  \quad\hbox{fixes }\mathcal H\hbox{ pointwise}.
\end{equation}
The two possible permutations of \(e\) centralize the
permutation subgroup defining \(\mathcal G\).
Hence \(\alpha'\) preserves \(\widehat{\mathcal G}\),
acts trivially on its permutation quotient, and preserves
\(\widehat{\mathcal N}\) by
\eqref{eq:aq-ncw-centralizer-closure}.
It induces an automorphism \(\delta_3\) of \(\widehat Q_3\),
preserving \(P_5=\widehat\Gamma_{0,5}\) and acting trivially
on \(\widehat Q_3/P_5=\mathfrak S_3\).

Hoshi--Minamide--Mochizuki give the full-profinite equality
\[
 \operatorname{Out}(\widehat\Gamma_{0,5})
             =\widehat{\mathrm{GT}}\times\mathfrak S_5
\]
with the usual GT and label-permutation factors
\cite[Definition~2.7 and Corollary~2.8(i), author pp.~31--32]
{C5AHoshiMinamideMochizuki2022}.
Write \([\delta_3|_{P_5}]=(g',\sigma)\).
For \(\pi\in\mathfrak S_3\), a lift \(z_\pi\in\widehat Q_3\)
acts on \(P_5\) with outer class \((1,\pi)\).
Its image \(\delta_3(z_\pi)\) has the same permutation.
The equality of conjugation actions therefore gives
\[
 (g',\sigma)(1,\pi)(g',\sigma)^{-1}=(1,\pi).
\]
The centralizer in \(\mathfrak S_5\) of the full symmetric
group on the three orbit labels consists of the identity
and the transposition of the two remaining labels.  Thus
\begin{equation}
\label{eq:aq-ncw-possible-permutation}
 \sigma=1\quad\hbox{or}\quad\sigma=(0\ \infty).
\end{equation}

Restrict to the subgroup \(\widehat{\mathcal N}^{\mathrm{orb}}\)
fixing each free orbit as a set; its quotient by
\(\mathcal H\) is \(P_5\).
Forgetting the third orbit maps it onto the analogous
two-orbit centralizer.  On the quotient this is the usual
surjection \(P_5\to P_4=\widehat\Gamma_{0,4}\), and on
the deck subgroup it is the identity.  These two facts also
prove surjectivity of the map upstairs.
Both possibilities in \eqref{eq:aq-ncw-possible-permutation}
fix the deleted orbit label.
Choose standard GT and permutation representatives on \(P_5\).
The discrepancy from \(\delta_3|_{P_5}\) is
\(\operatorname{Ad}(a_3)\) for some \(a_3\in P_5\).
The representatives preserve the forgetting kernel, so this
inner correction descends to the image of \(a_3\) in \(P_4\).
The induced automorphism \(\delta_2\) has outer class
\((g',\sigma)\).

At the same time ambient forgetting of
\eqref{eq:aq-ncw-corrected-action} has the form
\(\operatorname{Ad}(\bar e^{-1}c)\alpha_g\), where \(c\)
is pure.  Its effective conjugator \(c^{-1}\bar e\) fixes
all the remaining free labels and has the same possible
branch transposition as \(e\).
This also describes every later labeled forgetting:
all additional corrections are pure in the corresponding
target group.

Scale the first orbit to \(\{1,\omega,\omega^2\}\) and
write the second as \(\{t,\omega t,\omega^2t\}\).
With \(w=t^3\),
\[
 \mathcal N_2^{\mathrm{orb}}/\mathcal H
    =\pi_1(\mathbb P^1_w\setminus\{0,1,\infty\})=F(x,y).
\]
The subgroup \(\mathcal N_2^0\) fixing the representatives
\(1,t\) fixes all six free labels and intersects
\(\mathcal H\) trivially.  Its image in the quotient is
\(W_3\); this follows by lifting a loop of \(w\), whose
permutation on the second orbit is its winding around zero
modulo three.  We use the completed identification below.

The element \(y_j=x^jyx^{-j}\) is the positive simultaneous
collision multitwist pairing the two free orbits with offset
\(j\).  Let \(v_j\) be its abelian class in the ambient pure
eight-point group.  The action \(\alpha'\) fixes \(v_j\):
\(\alpha_g\) is the identity on pure abelianization, and
the only possible permutation of \(e\) exchanges the two
branch labels while fixing every paired free label.
These three classes have integral primitive tests.
Retain \(0,\infty\) and one pair of offset \(j\).
The resulting forgetting homomorphism sends \(v_j\) to
the positive primitive collision generator in the
four-point abelianization, and the other two \(v_k\) to
zero.  Thus the three tests distinguish all three classes
over \(\widehat{\mathbb Z}\), with coefficient one.

Put \(\lambda'=\lambda(g')\).  From the standard formula
for the GT factor and the possible branch swap,
\(\delta_2\) sends the \(W_3\)-conjugacy class of \(y_j\)
to that of
\[
 y_{\varepsilon\lambda'j+c}^{\lambda'},\qquad
 \varepsilon=
 \begin{cases}
  1,&\sigma=1,\\
  -1,&\sigma=(0\ \infty),
 \end{cases}
 \qquad c\in\mathbb Z/3.
\]
Indeed the GT factor multiplies the \(x\)-coset by
\(\lambda'\); the map \(t\mapsto1/t\) reflects the collision
indices; an inner conjugator adds one common coset \(c\).
After that coset is specified, the remaining conjugator
belongs to \(W_3\), so it is pure upstairs.
The primitive collision tests consequently give
\[
 v_j=\lambda'v_{\varepsilon\lambda'j+c}\quad(j=0,1,2).
\]
Applying the test for the nonzero image first gives
\(\lambda'=1\) in \(\widehat{\mathbb Z}\), not just modulo
three.  The equation for \(j=0\) then gives \(c=0\);
the equation for \(j=1\) gives \(\varepsilon=1\).
We have proved
\begin{equation}
\label{eq:aq-ncw-pure-inner}
 \lambda(g')=1,\qquad \sigma=1,\qquad
 \delta_2=\operatorname{Ad}(a_0)\phi_{g'},
 \quad a_0\in W_3.
\end{equation}
The last condition is exactly the vanishing of the
\(x\)-coset of the inner conjugator.

Forget all points upstairs except \(0,\infty,1,t\).
On \(W_3\) the map is
\[
 d_3:X\longmapsto x,\quad y_0\longmapsto y,\quad
 y_1,y_2\longmapsto1.
\]
Equation~\eqref{eq:aq-ncw-K3}, applied to \(g'\), says that
the induced outer automorphism from
\eqref{eq:aq-ncw-pure-inner} is \(g'\);
the inner correction becomes
\(\operatorname{Ad}(d_3(a_0))\).
Ambient forgetting of
\eqref{eq:aq-ncw-corrected-action}, however, gives the
outer action of \(g\), possibly followed by the single
transposition of the two retained branch labels.
On the four retained labels this is not in the Klein
four kernel of the permutation action.  It exchanges the
zero and infinity peripheral classes, whereas both GT
factors and all pure inner corrections preserve each of
the three peripheral classes.
The branch transposition is therefore absent: \(e\) is
pure, and the outer classes of \(g'\) and \(g\) agree.

The usual GT map into
\(\operatorname{Out}(\widehat F(x,y))\) is injective here
directly.  An inner automorphism comparing two standard
representatives with multiplier one must centralize \(x\),
so its conjugator is a power \(x^s\).
Comparison on \(y\) then makes the two conjugators of
\(y\) differ by a power \(y^t\).  Taking the two exponent
sums and using \(f_g,f_{g'}\in\widehat F'\) gives
\(s=t=0\).  Hence \(f_{g'}=f_g\), and
\begin{equation}
\label{eq:aq-ncw-same-parameter}
 g'=g,\qquad e\ \hbox{is pure},\qquad
 \delta_2=\operatorname{Ad}(a_0)\phi_g,\quad a_0\in W_3.
\end{equation}

\begin{lemma}[The second cubic filling]
\label{lem:aq-ncw-other-filling}
For every \(g\in M\), restrict the standard action on
\(\widehat F(x,y)\) to the cyclic cover \(W_3\), and then
fill the branch punctures \(0,\infty\) in
\(\mathbb P^1_t\setminus\{0,\infty,1,\omega,\omega^2\}\).
The induced outer action on
\(\pi_1(\mathbb P^1_t\setminus\{1,\omega,\omega^2\})^\wedge\)
is the action of the same element \(g\).
\end{lemma}
\sourcecredit{The sources for this section are \citet[\S22]{C5AArithmeticQuotient2026};
\citet[Theorems~2--3, pp.~41--42]{C6ALochakNakamuraSchneps2004};
\citet[Proposition~4.13 and Theorem~4.16, pp.~445--446]
{C5ANakamuraTsunogaiYasuda2010};
\citet[\S8, Theorem~8.1 and equation~(50), author pp.~30--32]
{C5AEnriquez2007};
\citet[Theorem~1, p.~424]{C5ABirmanHilden1973};
\citet[\S2.1, equation~(3)]{C6ABoggiSymmetric2026};
\citet[Lemma~2.3, pp.~4--5; also Theorem~A and Corollary~B, p.~1]
{C6ABoggiSymmetric2026};
\citet[Introduction, Theorem (i)--(ii), preprint p.~3]
{C5AAsada2001};
\citet[Theorem~A(iii), p.~3; \S6.1, Proposition~6.1 and
Theorem~6.2(iii), pp.~16--17]{IVBZFinite2024};
\citet[Definition~1.1 and equation~(1.3), p.~657]
{C5ASchneps2006Automorphisms};
\citet[Theorem~A(i), p.~3; Theorem~6.2(i), p.~17]
{IVBZFinite2024};
\citet[Definition~2.7 and Corollary~2.8(i), author pp.~31--32]
{C5AHoshiMinamideMochizuki2022}. The local argument gives the stated consequence.}

\begin{proof}
\leavevmode\par
\proofanchor{sec:aq-normalized-cubic-word:local-proof-1}
Retain the three points of the first orbit and the chosen
point \(t\) of the second, forgetting \(0,\infty\) and the
other two points of the second orbit.
On \(\mathcal N_2^0=W_3\) this map is precisely the stated
filling of the two branch punctures.
All the parameter comparisons preceding the lemma took
place before this filling.
Equation~\eqref{eq:aq-ncw-same-parameter} shows that the
inner correction \(a_0\) belongs to \(W_3\), and that the
ambient correction \(e\) is pure.  Each therefore becomes
an inner automorphism of the target pure four-point group.
Labeled forgetting of the ambient GT action gives \(g\)
in that group.  This proves the claimed equality of outer
classes and the preservation of the filling kernel.
\end{proof}

\subsection{The ordered braid marking}
\label{subsec:aq-ncw-marking}

In the modular quotient of the signed three-strand braid
group write
\[
 \Gamma=\widehat{C_2*C_3},\qquad
 r=uv,\quad a=u^2,\quad b=v^2.
\]
The index-two subgroup
\[
 \mathcal E=\langle r,a\mid r^3=(ra)^3=1\rangle^\wedge
                \cong C_3\amalg C_3
\]
has the index-three free subgroup \(F=\widehat F(a,b)\).
The quotient \(\mathcal E/F\) sends \(r\) to a generator
of \(C_3\) and \(a\) to zero.  Modular conjugation by \(r\)
cycles \(a,b,(ab)^{-1}\).
Thus the filled cover in Lemma~\ref{lem:aq-ncw-other-filling}
has the marked map
\[
 x\longmapsto r,\qquad y\longmapsto a,\qquad
 y_0,y_1,y_2\longmapsto a,b,(ab)^{-1}.
\]
These statements concern the modular quotient; a central
sign in a signed matrix model is not silently discarded.

The marking can be read from an actual four-point map.
Send the distinguished point \(t\) in
\(\{1,\omega,\omega^2,t\}\) to infinity and make the
affine change
\begin{equation}
\label{eq:aq-ncw-marked-points}
 Z_i(t)=\frac{1-t^3}{\omega^i-t}-t^2
       =\omega^{2i}+t\omega^i\qquad(0\leq i<3).
\end{equation}
These are the roots of
\[
 Z^3-3tZ-(1+t^3),\qquad
 \operatorname{disc}=-27(1-t^3)^2.
\]
A positive loop of \(w=t^3\) around zero ends at \(\omega t\),
and
\[
 Z_i(\omega t)=\omega^2 Z_{i-1}(t).
\]
The endpoint configuration closes by a positive one-third
rotation.  For a sufficiently small loop its moving part
has discriminant winding zero, while that closing rotation
has braid exponent two.  It is the positive order-three
braid \(uv=r\), in the chosen order.
At \(w=1\),
\[
 Z_1(t)-Z_2(t)=(\omega^2-\omega)(1-t),
\]
so a positive simple loop gives a positive full twist of
this pair, namely \(u^2=a\).
Transport the vanishing arc of \(Z_1,Z_2\) along the positive real
approach to the collision and choose the consecutive braid generators
using that arc and the oriented closing rotation. The rotation permutes
the three sides of the resulting marked triangle. This gives the
simultaneous marking \((r,a)=(uv,u^2)\), up to a common basepath
conjugacy; exponent two alone only identifies the periodic conjugacy
class. A common conjugacy changes both word evaluations by the same
conjugacy, since
\[
 f_g(kak^{-1},krk^{-1})=k f_g(a,r)k^{-1},\qquad
 A_g(kak^{-1},kbk^{-1})=k A_g(a,b)k^{-1}.
\]
It therefore preserves the asserted identity. This fixes the orientation
and the simultaneous marking of the two generators.
A full-rotation ambiguity is central and disappears in
the modular quotient; the signed identity below removes
it by the exponent sum.

The polynomial, discriminant, three endpoint equalities,
the fractional-linear identities, and the simple collision
were checked by exact symbolic computation.
All thirteen checks pass over
\(\mathbb Q[\omega,t,Z]/(\omega^2+\omega+1)\).
These controls verify the algebra of the displayed marking.
The full GT assertion rests on the preceding centralizer,
parameter and filling proof.

\subsection{The inverse normalization and its finite consequence}
\label{subsec:aq-ncw-word}

\begin{theorem}[The normalized cubic word on full GT]
\label{thm:aq-normalized-cubic-word}
For every \(g\in M\) with full coordinate \(\rho_3(g)=0\),
\begin{equation}
\label{eq:aq-ncw-normalized-word}
 \boxed{\quad A_g(u^2,v^2)^{-1}=f_g(u^2,uv)\quad}
\end{equation}
in the full signed profinite braid group.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Theorems~A--B, p.~155]{C5AHerfortRibes1985};
\citet[Theorem~B', p.~159]{C5AHerfortRibes1985};
\citet[pp.~510--511]{NS2000};
\citet[\S2.2, p.~100]{C5AFurusho2003}.
The component results used here are Lemma~\ref{lem:aq-ncw-other-filling}, with their source credits.}

\begin{proof}
\leavevmode\par
\proofanchor{sec:aq-normalized-cubic-word:local-proof-2}
First work in \(\mathcal E\).
The standard action \(\phi_g\) descends under \(x\mapsto r\),
\(y\mapsto a\): it preserves the two finite peripheral
relations, since it sends each peripheral element to a
conjugate of itself.  This includes \(xy\), by the two
hexagons, as in \eqref{eq:aq-fin-peripheral}.
Denote the descended action by \(\psi\), and put
\(H_g=f_g(a,r)\).
The two-cycle relation gives
\begin{equation}
\label{eq:aq-ncw-two-actions}
 \psi(r)=r,\qquad \psi(a)=H_gaH_g^{-1},\qquad
 \Phi_g(a)=a,\qquad \Phi_g(r)=A_grA_g^{-1}.
\end{equation}
Both automorphisms preserve the index-three group \(F\).
On \(F\), the action \(\Phi_g\) is the standard GT action
in the ordered generators \(a,b\).
Lemma~\ref{lem:aq-ncw-other-filling}, with the marking
just verified, therefore gives
\begin{equation}
\label{eq:aq-ncw-inner-comparison}
 \psi|_F=\operatorname{Ad}(k)\Phi_g|_F
                       \quad\text{for some }k\in F.
\end{equation}
The conjugator lies in \(F\), since the target group is
the pure four-point group and every correction there is
pure.

This equality extends to \(\mathcal E\).
Indeed two automorphisms agreeing on an open normal
subgroup \(F\) have, at every element of \(\mathcal E\),
a discrepancy in \(C_{\mathcal E}(F)\).
That centralizer is trivial.  If \(c\) centralizes \(F\),
then \(c^3\in F\) centralizes \(F\), hence \(c^3=1\).
A nontrivial such \(c\) is torsion in a conjugate of one
of the two order-three factors, and its centralizer is
that finite factor by Herfort--Ribes
\cite[Theorems~A--B, p.~155]{C5AHerfortRibes1985};
it cannot contain the open infinite group \(F\).
This proves the assertion.

Apply the extended equality
\eqref{eq:aq-ncw-inner-comparison} to \(r\).
Then \(kA_g\in C_{\mathcal E}(r)=\langle r\rangle\).
Since \(k,A_g\in F\) and
\(F\cap\langle r\rangle=1\), we obtain
\(k=A_g^{-1}\).
Its application to \(a\) gives
\[
 A_gH_g\in C_F(a)=\overline{\langle a\rangle},
 \qquad A_gH_g=a^s\quad(s\in\widehat{\mathbb Z}),
\]
where the centralizer of the primitive generator is the
free-factor centralizer
\cite[Theorem~B', p.~159]{C5AHerfortRibes1985}.

It remains to show that \(s=0\).
Equation~\eqref{eq:aq-ncw-frame} already gives \(A_g\in F'\).
The absence of an abelian correction in that assertion
can also be seen from its coboundary:
on \(F^{\mathrm{ab}}\), conjugation by \(r\) has matrix
\[
 \begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
Subtracting the identity has determinant three and zero
kernel over \(\widehat{\mathbb Z}\), so
\([f_g(a,b)]=0\) forces \([A_g]=0\).

In the full Schreier abelianization of \(W_3\), write
\[
 [f_g(x,y)]=(0,c_0,c_1,c_2),\qquad c_0+c_1+c_2=0.
\]
The first coordinate and the sum vanish because \(f_g\)
is a commutator.  In our positive-root NS convention,
\(c_0=\rho_3(g)\).
For the convention transport, the conjugation
\(C=(-1,1)\) between the Ihara and NS embeddings is stated
immediately after equation~(2.1) in Nakamura--Schneps
\cite[pp.~510--511]{NS2000}.
Its underlying inversion \(x\mapsto x^{-1}\),
\(y\mapsto y^{-1}\) sends
\([y_j]\) to \(-[y_{-j}]\); in particular it changes the
zero Schreier coefficient by a minus sign.
Ihara's positive-root coordinate is the negative of that
coefficient in his convention
\cite[\S2.2, p.~100]{C5AFurusho2003}.
Thus the transported coordinate is exactly \(c_0\).
Our hypothesis gives \(c_0=0\).

The marked filling sends \(y_0,y_1,y_2\) to
\(a,b,(ab)^{-1}\).
Since \(H_g=f_g(a,r)=f_g(r,a)^{-1}\), its abelianization
in the basis \(a,b\) is
\[
 [H_g]=(-c_0+c_2,-c_1+c_2)=(s,0).
\]
Hence \(c_1=c_2\).  Together with \(c_0=0\) and the
vanishing sum this gives \(2c_1=0\).
Multiplication by two on \(\widehat{\mathbb Z}\) is
injective, so \(c_0=c_1=c_2=0\), and then \(s=0\).
We have proved \(A_g^{-1}=H_g\) in the modular quotient.

Finally the two word lifts in
\eqref{eq:aq-ncw-normalized-word} both have braid exponent
zero: \(A_g\in\widehat F(a,b)'\) and \(f_g\) is a
commutator word.  The kernel of the modular quotient is
the central procyclic subgroup generated by \((uv)^3\),
whose braid exponent is six.
Its completed embedding is detected by that exponent,
and completion of the central quotient gives exactly
this kernel.
The possible discrepancy is therefore \((uv)^{3z}\)
with \(6z=0\) in \(\widehat{\mathbb Z}\).
Multiplication by six is injective; hence \(z=0\).
This proves the signed word identity.
\end{proof}

The theorem also gives, in the modular quotient, the
normalized cubic relation
\begin{equation}
\label{eq:aq-ncw-cubic-relation}
 f_g(a,b)=f_g(r,b)f_g(r,a)^{-1}.
\end{equation}
Indeed substitute \(A_g=f_g(r,a)\), obtained by the
two-cycle relation, into the coboundary in
\eqref{eq:aq-ncw-frame}, and use
\(\operatorname{Ad}(r)(a)=b\).
The inverse in \eqref{eq:aq-ncw-normalized-word} is
therefore fixed by the pure conjugator and the ordered
marking, not by a later choice of sign.

\begin{corollary}[The full radical finite sign]
\label{cor:aq-normalized-cubic-finite-sign}
For every \(d\in D\), the central sign of
Lemma~\ref{lem:aq-common-finite-sign} satisfies
\begin{equation}
\label{eq:aq-ncw-finite-sign}
 \eta(d)=\tau(d)=\xi_{2,3}(d).
\end{equation}
\end{corollary}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-common-finite-sign}, Proposition~\ref{prop:aq-cubic-frame-character}, Proposition~\ref{prop:aq-finite-frame-interchange}, with their source credits.}

\begin{proof}
\leavevmode\par
\proofanchor{sec:aq-normalized-cubic-word:local-proof-3}
Retain the matrices \(U,L,S,R\) from
\eqref{eq:aq-fin-matrices}.  Modulo eight put
\(X=U^2\), \(Y=L^2\), and \(C=[X,Y]=5I\).
Proposition~\ref{prop:aq-cubic-frame-character} gives
\[
 q_8(A_d)^{-1}=C^{\tau(d)}.
\]
The normalized word theorem gives, in the same quotient,
\[
 q_8(A_d)^{-1}=f_d(U^2,UL)=f_d(X,R).
\]
Here \(UL=-R\), and a central minus sign in either input
of a commutator word contributes its exponent sum, which
is zero.  Thus this equality keeps the signed convention.

Apply the exact finite homomorphism of
Proposition~\ref{prop:aq-finite-frame-interchange},
\[
 \kappa:\langle X,R\rangle\longrightarrow
                  \operatorname{SL}_2(\mathbb F_3),
 \qquad \kappa(X)=-S,\quad \kappa(R)=U,\quad
 \kappa(C)=-I.
\]
Its word identity and the two-cycle relation give
\[
 (-I)^{\tau(d)}
    =\kappa(f_d(X,R))
    =f_d(S,U)
    =f_d(U,S)^{-1}
    =(-I)^{\eta(d)}.
\]
The two signs in \(\operatorname{SL}_2(\mathbb F_3)\)
are distinct, so \(\tau(d)=\eta(d)\).
Finally the compact cubic comparison gives
\(\xi_{2,3}=\tau+\psi_3\) on \(M\), and
\(\psi_3(d)=0\) on the full radical kernel.
This proves the remaining equality.
\end{proof}
\space
\section{The cubic filling through a fixed orbit}
\label{sec:aq-normalized-cubic-rotation-proof}

This is a second complete proof of
Lemma~\ref{lem:aq-ncw-other-filling} and
Theorem~\ref{thm:aq-normalized-cubic-word}. It retains an extra fixed
orbit and uses a split six-point centralizer. The original GT parameter
is recognized on a three-point disk subgroup. The genus-zero rigidity,
finite-subgroup, cutting and congruence theorems are the same published
inputs as before; the first-filling distribution relation is not
needed in this method. 

\paragraph{Notation.}
All group completions in this proof are full profinite completions.
Put
\[
 M=\ker\lambda\subset\widehat{\mathrm{GT}},\qquad
 f=f_g,\qquad g\in M.
\]
We use the positive action
\(\phi_g(a)=a\), \(\phi_g(b)=f(a,b)^{-1}b f(a,b)\).
Let
\[
 \overline\Gamma=\widehat{B_3/\langle(uv)^3\rangle},\quad
 r=uv,\quad x=u^2,\quad y=v^2,\quad z=(xy)^{-1},
 \quad F=\widehat F(x,y).
\]
Thus \(r^3=1\), and \(\sigma=\operatorname{Ad}(r)|_F\)
cycles \(x,y,z\).  The permitted pure-frame interface is
\begin{equation}
\label{eq:aq-ncw-alt-f}
 \Phi_g(x)=x,\qquad \Phi_g(y)=f(x,y)^{-1}y f(x,y),\qquad
 \Phi_g(r)=A_g r A_g^{-1}=f(x,y)^{-1}r,
 \qquad A_g\in F'.
\end{equation}
The pure conjugator in \eqref{eq:aq-ncw-alt-f} is unique by
Proposition~\ref{prop:aq-cubic-pure-frame}.

\subsection{The exact algebraic reduction}
\label{subsec:aq-ncw-alt-1}

The subgroup
\[
 \mathcal E=\langle x,r\rangle\subset\overline\Gamma
\]
is the full completion of the index-two subgroup of
\(C_2*C_3\) with presentation
\begin{equation}
\label{eq:aq-ncw-alt-1}
 \mathcal E=\widehat{\langle r,x\mid r^3=(xr)^3=1\rangle}
   \simeq C_3\amalg C_3.
\end{equation}
For example, write \(u=r^{-1}s\) in
\(\langle s,r\mid s^2=r^3=1\rangle\).  Reidemeister--Schreier
for the quotient which sends \(s\) to the generator of \(C_2\)
gives two order-three factors; \(r\) and \(xr\) generate the
same subgroup.  Alternatively, the semidirect presentation
\(F\rtimes\langle r\rangle\), with
\(rxr^{-1}=y\) and \(ryr^{-1}=(xy)^{-1}\), eliminates
\(y\) and gives \eqref{eq:aq-ncw-alt-1}.
The subgroup \(F\) is the kernel of
\begin{equation}
\label{eq:aq-ncw-alt-2}
 \mathcal E\longrightarrow C_3,\qquad r\longmapsto1,\quad x\longmapsto0.
\end{equation}

The standard action on \(\widehat F(a,b)\) descends to
\begin{equation}
\label{eq:aq-ncw-alt-3}
 \widehat F(a,b)/\overline{\langle\!\langle
            a^3,(ab)^3\rangle\!\rangle}\simeq \mathcal E,
 \qquad a\mapsto r,\ b\mapsto x.
\end{equation}
Indeed it fixes \(a\), and the positive peripheral hexagon
conjugates \(ab\) to itself.  The same applies to the inverse
automorphism, so the closed normal subgroup in \eqref{eq:aq-ncw-alt-3} is preserved
in both directions.  Denote the descended automorphism by
\(\Psi_g\), and put
\[
 P_g=f(r,x)\in F.
\]
Then
\begin{equation}
\label{eq:aq-ncw-alt-4}
 \Psi_g(r)=r,\qquad \Psi_g(x)=P_g^{-1}xP_g,
 \qquad \Psi_g(y)=\sigma(P_g)^{-1}y\sigma(P_g).
\end{equation}
Consequently \(\Psi_g|_F\) acts trivially on
\(F^{\mathrm{ab}}\).

Here is the sole geometric assertion needed in the rest of the proof:
\begin{equation}
\label{eq:aq-ncw-alt-5}
 \boxed{\ [\Psi_g|_F]=[\phi_g]\quad
                 \hbox{in }\operatorname{Out}(F),\qquad g\in M.\ }
\end{equation}
Subsections~\ref{subsec:aq-ncw-alt-2}--\ref{subsec:aq-ncw-alt-7} prove \eqref{eq:aq-ncw-alt-5}.  Subsections~\ref{subsec:aq-ncw-alt-8}--\ref{subsec:aq-ncw-alt-9} show that it implies the
requested word, with its precise inverse and with no central ambiguity.
This separation also identifies exactly what would remain if a reviewer
found a problem in the geometric construction.

\subsection{The spherical configuration and the genus-zero action}
\label{subsec:aq-ncw-alt-2}

Let \(\omega=\exp(2\pi i/3)\), let
\(\rho(t)=\omega t\) on the sphere, and retain the five marks
\[
 B^\uparrow=\{0,\infty,p_0,p_1,p_2\},\qquad p_i=\omega^i.
\]
Choose disjoint disks \(D_i=\rho^i D_0\) away from these
five marks.  Put three mobile marks in each disk,
\[
 q_{ij}=\rho^i q_{0j}\in D_i,
       \qquad i\in\mathbb Z/3,\quad j=1,2,3.
\]
There are fourteen marks upstairs.  Downstairs there are six marks:
two branch marks \(b_0,b_\infty\), the image \(p\) of the
fixed orbit, and three mobiles \(m_1,m_2,m_3\).  The image
\(D\) of the three disks contains precisely the mobile triple.
Let \(\mathcal G\) be the sphere mapping-class group fixing
\(0,\infty\) separately and preserving the set of three \(p_i\)
and the set of nine \(q_{ij}\).  Let \(\mathcal P\) be its pure
subgroup.  The standard genus-zero GT action at multiplier one admits
a representative \(\delta_g\) on \(\widehat{\mathcal G}\)
with these properties:
\begin{enumerate}
 \item it induces the identity on the finite permutation quotient;
 \item it fixes the three boundary twists
       \(T_i=T_{\partial D_i}\);
 \item it preserves the three disk groups \(H_i\simeq PB_3\);
       its action on each \(H_i/Z(H_i)\simeq\widehat F_2\)
       has outer parameter \(g\);
 \item it preserves every closed kernel of an ordinary forgetting
       map, and its induced outer action on every pure genus-zero
       quotient is the usual action of the same \(g\).
\end{enumerate}
These are genus-zero assertions, valid on \(M\) without any
condition on \(\rho_2\).  One chooses a parenthesization whose
three subtrees are the triples in \(D_0,D_1,D_2\).  The genus-zero
GT construction fixes its objects, raises the elementary braidings
and boundary twists to the multiplier, and applies the same
\(f_g\) in each subtree.  Its consistency is precisely the
two-cycle, hexagon and pentagon.  At multiplier one the indicated
twists are fixed.  Changing to this parenthesization changes the
standard representative by a pure inner automorphism.  In particular,
all the outer and forgetting statements remain the standard ones.
This is also the genus-zero part of the local construction used in the earlier rotation proof; none of that proof's
one-holed-torus or \(\rho_2\)-normalization steps is used here.
The explicit full-profinite braid formula is Nakamura--Schneps
(2000), \S1, (1.1), author pp.~2--3, and equivalently Schneps
(2006), (1.3), printed p.~657 \cite[Section~1, equation~(1.1), author pp.~2--3]{NS2000}
\cite[equation~(1.3), p.~657]{C5ASchneps2006Automorphisms}.
Forgetting kernels here are closed kernels.  At the discrete level,
successive pure sphere Birman fibers are finitely generated free
groups.  Characteristic finite-index subgroups are cofinal in a
finitely generated free group; its action on a finite characteristic
quotient has finite image.  Applying this to the split configuration
extensions gives the full induced profinite topology and the exact
completed Birman sequences.  Alternatively one can use the
genus-zero congruence theorem already established in the
earlier chapters.  Thus an invocation of ordinary forgetting below
does not replace a full completion by an unspecified closure.
\subsection{Conjugating the rotation inside the disk stabilizer}
\label{subsec:aq-ncw-alt-3}
Let \(\mathcal L\) be the pure stabilizer of all three disk
boundaries and put \(\mathcal L^*=\mathcal L\rtimes\langle\rho\rangle\).
Cutting and gluing give
\begin{equation}
\label{eq:aq-ncw-alt-6}
 \mathcal L\simeq\Gamma^{\partial}_{0,5;3}\times F_2^3.
\end{equation}
The first factor is the group of the complement of the disks,
relative to its three boundary circles and the five retained marks.
The centers of the three \(PB_3\)'s are absorbed by the boundary
twists of the complementary factor; each remaining factor is free
of rank two.

Both \(\mathcal L^*\) and \(\mathcal G\) are residually finite,
good, and of finite virtual cohomological type.  For \eqref{eq:aq-ncw-alt-6} this follows
from goodness of relative genus-zero mapping-class groups, goodness
of free groups and the Lyndon--Hochschild--Serre spectral sequences;
finite extensions preserve these assertions here.  The required
relative-boundary exact sequences and goodness are Boggi--Zalesskii
(2024), \S6.1, equation~(9) and Proposition~6.1, author pp.~16--17
\cite[Section~6.1, equation~(9) and Proposition~6.1]{IVBZFinite2024}.

The inclusion of \(\mathcal L^*\) into \(\mathcal G\) has the
full profinite topology.  Indeed, cutting gives the completed
relative-boundary exact sequence with kernel generated by the three
boundary twists and quotient the completed mapping-class groups of
the cut components.  Boggi's stabilizer theorem gives the same
sequence for the closure in the ambient procongruence group, with
the identity maps on kernel and quotient.  All components have genus
zero, so the genus-zero congruence theorem identifies their full and
procongruence completions.  The two sequences therefore identify the
completion of \(\mathcal L\) with its closure.  The three additional
cosets remain distinct in the permutation quotient.  This is exactly
the completion argument, with genus zero in place of genus one, used
at \eqref{eq:aq-cubic-rotation-cutting} in the earlier
proof.  The stabilizer input is Boggi (2014), Theorem~4.5,
author p.~17; the twist centralizer input is Corollary~6.1, author
p.~27 \cite[Theorem~4.5; Corollary~6.1]{IVBoggi2014}.

Because \(\delta_g(T_i)=T_i\) and the permutation of \(\rho\)
is unchanged, \(\delta_g(\rho)\rho^{-1}\) is pure and
centralizes the three twists.  Hence
\(\delta_g(\rho)\in\widehat{\mathcal L^*}\).
It has order three.  Boggi--Zalesskii (2024), Theorem~A(i), author
p.~3 \cite[Theorem~A(i)]{IVBZFinite2024}, conjugates its cyclic subgroup to a discrete subgroup of
\(\mathcal L^*\).  We can choose the generator \(\rho'\)
of that subgroup which is conjugate to \(\delta_g(\rho)\),
so \(\rho'\) has the specified permutation.

We must distinguish the two rotations at the labeled fixed point
\(0\); permutation information alone does not distinguish them.
Forget the nine mobiles.  The resulting group
\(\mathcal G_0\), with \(0,\infty\) fixed separately and the
three \(p_i\) unordered, is the annular three-strand braid group
modulo full scalar rotation.  Write its annular generators as
\(\tau,\sigma_1,\sigma_2\), where \(\tau\) goes once
around the origin.  Total winding around the origin gives
\begin{equation}
\label{eq:aq-ncw-alt-7}
 w:\mathcal G_0\longrightarrow\mathbb Z/3,
 \qquad w(\tau)=1,\quad w(\sigma_i)=0.
\end{equation}
The full scalar rotation has winding three; the positive order-three
rotation has winding one.  The annular group is
\(B_3^1\subset B_4\), with \(\tau=\sigma_0^2\);
this identification and presentation are stated by Enriquez (2007),
\S1.2 and the type-\(B\) presentation in \S3.
The standard GT braid formula sends \(\tau\) to itself and each
\(\sigma_i\) to a conjugate of itself when \(\lambda=1\).
It therefore preserves \eqref{eq:aq-ncw-alt-7}.  Pure inner changes of representative
also preserve it.  Thus the image of \(\rho'\) has winding one,
and the inverse rotation class, of winding two, is excluded.

Now realize the finite order-three action by a periodic sphere
homeomorphism.  Its two fixed points are the labeled marks
\(0,\infty\), and its rotation at \(0\) is the positive one.
An invariant hyperbolic metric realizes the preserved curve classes
by their invariant geodesic representatives. A marked isotopy carries
that geodesic family to the selected disk boundaries. Thus the finite
action can be realized with the actual cyclic disk family, rather than
only with its isotopy classes. Quotienting gives a
sphere with these two labeled branch marks, the labeled point
\(p\), the three mobile labels and the boundary of \(D\).
An orientation-preserving identification of quotient spheres can be
chosen to respect this data.  Choose an arc from the \(p\)-mark
to the boundary of \(D\), and choose its lift from \(p_0\) to
\(\partial D_0\); making the quotient identification respect that
arc fixes these two lift choices simultaneously. If an initial lift
fixes the chosen sheet over \(p\) but takes \(D_0\) to \(D_k\),
compose the quotient identification with a disk-push around \(b_0\).
Its monodromy is a generator of \(C_3\), so the required power
corrects the disk sheet without changing the specified sheet over
\(p\). The remaining lifts are then forced by equivariance.  Inside \(D_0\), match its
three separately labeled points, and extend by rotation to the other
two disks.  This gives a pure conjugacy which stabilizes each disk
boundary.  This elementary marked-cover classification proves that
\(\rho'\) is conjugate to \(\rho\) by \(\mathcal L\).

Combining the discrete and profinite conjugacies, and removing a
power of \(\rho\) from the conjugator if necessary, yields
\begin{equation}
\label{eq:aq-ncw-alt-8}
 h_g\in\widehat{\mathcal L},\qquad
       \delta_g(\rho)=h_g\rho h_g^{-1}.
\end{equation}
Set \(\delta'_g=\operatorname{Ad}(h_g^{-1})\delta_g\).
It fixes \(\rho\), preserves the three disk groups, and still
induces the identity on permutations.  Conjugation by \(h_g\)
restricts to an inner automorphism of each disk group: in \eqref{eq:aq-ncw-alt-6} the
complementary factor acts there only through boundary twists.

\subsection{The centralizer is an actual completed six-point group}
\label{subsec:aq-ncw-alt-4}

Let \(\mathcal C\) be the discrete centralizer of \(\rho\)
in \(\mathcal G\), and let \(\mathcal C^{\mathrm p}\)
consist of its elements whose quotient action fixes each of the
three mobile orbits.  Descent to the quotient sphere gives
\begin{equation}
\label{eq:aq-ncw-alt-9}
 1\longrightarrow C_3\longrightarrow\mathcal C^{\mathrm p}
       \longrightarrow P_6\longrightarrow1,
 \qquad P_6=P\Gamma_{0,6}
       =\pi_1\operatorname{Conf}_3
               (\mathbb P^1\setminus\{0,1,\infty\}).
\end{equation}
The kernel is the deck group.  Every pure quotient mapping class
preserves the branch weights \(1,-1,0,0,0,0\) and lifts; its
lift commutes with the deck generator.  Thus the displayed map is
surjective.  The discrete descent statement is the one in Schneps
(2006), Theorem~2.2 and Corollary~2.3, printed p.~660 \cite[Theorem~2.2 and Corollary~2.3]{C5ASchneps2006Automorphisms}; surjectivity
in this configuration has just been checked by the branch weights.

Forgetting the nine mobiles sends \(\mathcal C^{\mathrm p}\)
to \(C_{\mathcal G_0}(\rho)=C_3\).  To see the latter equality,
quotient a commuting mapping class by the rotation: it fixes the
three quotient labels \(0,\infty,p\), whose pure sphere group
is trivial, and only the deck group remains.  Forgetting is the
identity on the deck group.  Hence it is a retraction, giving
\begin{equation}
\label{eq:aq-ncw-alt-10}
 \mathcal C^{\mathrm p}=C_3\times\mathcal C^0,
 \qquad \mathcal C^0\simeq P_6,
 \qquad \mathcal C^0=\ker(\hbox{forget the mobiles}).
\end{equation}

Here is a full-topology verification for \eqref{eq:aq-ncw-alt-9}--\eqref{eq:aq-ncw-alt-10}.  Remove all
fourteen upstairs marks and the six downstairs marks, and put
\(K=\pi_1(S)\), \(\Pi=\pi_1(S/\rho)\).  Then
\(K\triangleleft\Pi\) has index three, so
\(\widehat K\) is an open subgroup of \(\widehat\Pi\).
Restriction is injective on
\begin{equation}
\label{eq:aq-ncw-alt-11}
 \mathcal A=
 \operatorname{Aut}(\widehat\Pi;\widehat K)
                      /\operatorname{Inn}(\widehat K)
          \longrightarrow\operatorname{Out}(\widehat K).
\end{equation}
Indeed, after an inner correction an element of the kernel fixes
\(\widehat K\) pointwise.  For every \(t\in\widehat\Pi\),
the element \(t^{-1}\alpha(t)\) then centralizes
\(\widehat K\).  This centralizer is trivial: a power of an
element of it lies in the open nonabelian free profinite group
\(\widehat K\), is central there, and is therefore trivial;
the ambient free profinite group has no torsion.
The kernel of \(\mathcal A\to\operatorname{Out}(\widehat\Pi)\)
is exactly \(\Pi/K=C_3\).

The lifted mapping-class action maps
\(\mathcal C^{\mathrm p}\) to \(\mathcal A\).  On completions,
its quotient by \(C_3\) is the faithful action of
\(\widehat P_6\) on \(\widehat\Pi\), by genus-zero
congruence \cite[Theorem, introductory genus-zero clause]{C5AAsada2001}.  Any kernel is therefore inside \(C_3\); its deck
action on \(\widehat K\) is faithful.  Thus \eqref{eq:aq-ncw-alt-11} embeds the full
completion of \(\mathcal C^{\mathrm p}\) in the ambient completed
mapping-class group.  Its image is its closure.
Boggi--Zalesskii (2024), Theorem~A(iii) \cite{IVBZFinite2024}, now gives
\begin{equation}
\label{eq:aq-ncw-alt-12}
 C_{\widehat{\mathcal G}}(\rho)=\overline{\mathcal C}.
\end{equation}
Intersecting \eqref{eq:aq-ncw-alt-12} with the appropriate open permutation subgroup
identifies the pure quotient part with
\(\widehat{\mathcal C^{\mathrm p}}\).

The automorphism \(\delta'_g\) therefore induces an actual
automorphism \(\theta_g\) of \(\widehat P_6\): it preserves
the centralizer and permutations, and it preserves the kernel in
\eqref{eq:aq-ncw-alt-10} by ordinary forgetting.  This is stronger than an unspecified
action on a closure.

\subsection{The orbit character distinguishes the labels}
\label{subsec:aq-ncw-alt-5}

The permutation action of \(\mathcal C^0\) on the three mobile
orbits gives a surjective character
\[
 \chi:P_6\longrightarrow C_3^3.
\]
Write \(e_j\) for the standard basis vectors and
\(E=e_1+e_2+e_3\).  For a pair twist \(t_{ab}\), covering
monodromy gives
\begin{equation}
\label{eq:aq-ncw-alt-13}
 \begin{array}{c|c}
 \{a,b\}&\chi(t_{ab})\\ \hline
 \{m_j,m_k\}&0\\
 \{p,m_j\}&0\\
 \{b_0,m_j\}&e_j\\
 \{b_\infty,m_j\}&-e_j.
 \end{array}
\end{equation}
For the remaining three pairs use the abelian sphere relations
\(\sum_{b\ne a}[t_{ab}]=0\).  If their unknown values are
\(v_{0\infty},v_{0p},v_{\infty p}\), then
\[
 v_{0\infty}+v_{0p}=-E,\qquad
 v_{0\infty}+v_{\infty p}=E,\qquad
 v_{0p}+v_{\infty p}=0.
\]
Since two is invertible modulo three, these give
\begin{equation}
\label{eq:aq-ncw-alt-14}
 \chi(t_{b_0b_\infty})=0,\qquad
 \chi(t_{b_0p})=-E,\qquad
 \chi(t_{b_\infty p})=E.
\end{equation}
Thus the graph of pairs whose twist has character zero is precisely
\begin{equation}
\label{eq:aq-ncw-alt-15}
 K_4\ \hbox{on }\{p,m_1,m_2,m_3\}\quad\sqcup\quad
 K_2\ \hbox{on }\{b_0,b_\infty\}.
\end{equation}
Both the splitting and the signs in this computation matter.
There would be no such split character if the fixed orbit
\(\{p_i\}\) had been omitted from the construction.
Since \(h_g\) is pure and \(\delta_g\) preserves permutations,
\begin{equation}
\label{eq:aq-ncw-alt-16}
 \chi\theta_g=\chi.
\end{equation}

\subsection{Recognizing the original GT parameter}
\label{subsec:aq-ncw-alt-6}

The full-prime rigidity theorem gives
\begin{equation}
\label{eq:aq-ncw-alt-17}
 \operatorname{Out}(\widehat P_6)
        =\widehat{\mathrm{GT}}\times S_6.
\end{equation}
This is Hoshi--Minamide--Mochizuki (2022), Definition~2.7 and
Corollary~2.8(i), author pp.~31--32, with all primes and
\(n=3\) \cite[Definition~2.7 and Corollary~2.8(i)]{C5AHoshiMinamideMochizuki2022}.  Write \([\theta_g]=g'\pi\).
The classical GT factor sends each pair meridian to a conjugate
of its common \(\lambda(g')\)-power.  It preserves
\(\ker\chi\).  Equations \eqref{eq:aq-ncw-alt-15}--\eqref{eq:aq-ncw-alt-16} therefore show that
\(\pi\) preserves the two sets
\(\{b_0,b_\infty\}\) and \(\{p,m_1,m_2,m_3\}\).

The diagonal subgroup of \(H_0\times H_1\times H_2\), formed
using transport by \(\rho\), centralizes \(\rho\).  It belongs
to \(\mathcal C^0\), and its image in \(P_6\) is the disk
group \(K_D\simeq PB_3\) supported in \(D\).  Because
\(\delta'_g\) commutes with \(\rho\), the corrected disk
actions agree exactly.  Their common outer action on the quotient
by the center is the original \(g\).  Consequently
\(\theta_g\) preserves \(\widehat K_D\), and its induced
outer action on \(\widehat K_D/Z(\widehat K_D)\) is \(g\).

The center of \(K_D\) is generated by \(T_{\partial D}\).
Its preservation shows that \(\pi\) preserves the unordered
partition of six labels into the mobile triple and its complement.
Pure conjugacy cannot change the label partition of a separating
curve.  Since \(\pi\) also preserves the pair
\(\{b_0,b_\infty\}\), it cannot exchange the two sides.
It therefore preserves the mobile triple, fixes \(p\), and can
only interchange the two branch labels in the complementary triple.
Apply \eqref{eq:aq-ncw-alt-16} to the pairs \(\{b_0,m_j\}\).  If the branch labels
are fixed, it gives
\(\lambda(g')e_{\pi(j)}=e_j\); if they are interchanged, it
gives \(-\lambda(g')e_{\pi(j)}=e_j\).  In either case all
three mobile labels are fixed.

Choose the standard representative of \(g'\) adapted to \(D\).
It preserves \(K_D\) and restricts there, modulo the center, to
the ordinary rank-two action of \(g'\).  The remaining branch
interchange, if present, has a representative supported outside
\(D\), so acts trivially on its disk group.  Thus there is
\(t\in\widehat P_6\) with
\[
 \theta_g=\operatorname{Ad}(t)\theta_{g'}\theta_\pi,
\]
where both factors following \(\operatorname{Ad}(t)\) preserve
\(K_D\).  Hence \(t\) normalizes \(K_D\) and its procyclic
center.  The twist-normalizer theorem identifies the latter
normalizer with the curve stabilizer.  As \(t\) is pure, cutting
at \(\partial D\) shows that its action on \(K_D\) is inner
by an element of \(K_D\).  The required theorem is Boggi (2014),
Theorem~6.6 and Lemma~6.7, author pp.~31--32 \cite[Theorem~6.6 and Lemma~6.7]{IVBoggi2014}; its full-completion
use is justified by genus-zero congruence and the cutting comparison.
Restriction therefore identifies the outer actions of \(g'\) and
\(g\) on \(\widehat F_2\).  The classical GT map into this
outer automorphism group is injective: the multipliers agree on
abelianization; if a multiplier-one GT action is inner by \(w\),
fixing the primitive generator \(x\) gives \(w=x^a\), and
the equation on \(y\) gives \(f x^a=y^b\).  Abelianization,
with \(f\in F'\), forces \(a=b=0\), and hence \(f=1\).
Thus \(g'=g\), so \(\lambda(g')=1\).  The branch-interchange
case of \eqref{eq:aq-ncw-alt-16} would give \(-e_j=e_j\) in \(C_3^3\), which is
false.  It too is excluded.  We have proved
\begin{equation}
\label{eq:aq-ncw-alt-18}
 \boxed{[\theta_g]=g\quad\hbox{in }\operatorname{Out}(\widehat P_6).}
\end{equation}
The parameter and every label have been identified; no appeal to
an unspecified compatibility of a special locus is made.

\subsection{One mobile orbit, then filling the branch points}
\label{subsec:aq-ncw-alt-7}

Forget mobile orbits two and three.  On the centralizer kernel this
is the ordered configuration projection to
\[
 F_0=\pi_1\bigl(\mathbb P^1\setminus\{0,1,\infty\}\bigr)
       =\widehat F(a,b),
\]
where \(a\) is a positive meridian about \(0\) and \(b\) a
positive meridian about \(1\).  By \eqref{eq:aq-ncw-alt-18}, its induced automorphism
is \(\operatorname{Ad}(t_0)\phi_g\) for some
\(t_0\in F_0\).
The subgroup
\[
 V=\ker(F_0\to C_3),\qquad a\mapsto1,\ b\mapsto0,
\]
has the standard geometric interpretation
\[
 V=\pi_1\bigl(\mathbb P^1\setminus
                    \{0,\infty,p_0,p_1,p_2\}\bigr)
\]
under the covering \(t\mapsto t^3\).  Explicitly a loop in
the base with zero deck character moves one entire mobile orbit;
forgetting two of its three points leaves exactly the closed lifted
loop of the remaining point.  This is the Birman-fiber realization
of the inclusion of \(V\), and all maps pass to full completions
by the topology checks above.  Ordinary forgetting commutes with
\(\delta'_g\), so the restriction of the base action to \(V\)
is the same action as the upstairs action on that Birman fiber.
Fill the two upstairs punctures \(0,\infty\).  The resulting
fiber is \(F=\pi_1(\mathbb P^1\setminus\{p_0,p_1,p_2\})\).
In the Schreier generators
\[
 X=a^3,\qquad Y_j=a^jba^{-j},
\]
the quotient is exactly
\begin{equation}
\label{eq:aq-ncw-alt-19}
 X\mapsto1,\qquad Y_0\mapsto x,\quad
 Y_1\mapsto y,\quad Y_2\mapsto z=(xy)^{-1}.
\end{equation}
Equivalently it is the quotient \eqref{eq:aq-ncw-alt-3} restricted to its index-three
subgroup.  It is stable under conjugation by all of \(F_0\), so
conjugation by \(t_0\) descends to conjugation by its image
\(\bar t_0\in \mathcal E\).

The original upstairs genus-zero GT action, after all these ordinary
forgettings, is the standard outer action of \(g\) on the pure
four-point sphere group.  The pure inner correction \(h_g\)
does not change that outer action.  It follows that
\begin{equation}
\label{eq:aq-ncw-alt-20}
 [\operatorname{Ad}(\bar t_0)\Psi_g|_F]=[\phi_g]
               \quad\hbox{in }\operatorname{Out}(F).
\end{equation}
An element of \(\mathcal E/F=C_3\) acts on \(F^{\mathrm{ab}}\)
by a power of
\[
 J_{\mathrm{cyc}}=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
Both \(\Psi_g|_F\), by \eqref{eq:aq-ncw-alt-4}, and \(\phi_g\) act trivially
on this module.  Thus \eqref{eq:aq-ncw-alt-20} forces the image of \(\bar t_0\)
in \(C_3\) to be zero: neither \(J_{\mathrm{cyc}}\) nor \(J_{\mathrm{cyc}}^2\) is the
identity.  Therefore \(\bar t_0\in F\), and its conjugation
is inner in \(F\).  This proves \eqref{eq:aq-ncw-alt-5}.
\subsection{Recovering the exact pure conjugator}
\label{subsec:aq-ncw-alt-8}
By \eqref{eq:aq-ncw-alt-5}, choose \(q\in F\) with
\(\Psi_g|_F=\operatorname{Ad}(q)\Phi_g|_F\).
The two automorphisms of \(\mathcal E\) agree on \(F\).  Consequently
their images of \(r\) differ by an element centralizing \(F\).
This centralizer is trivial.  Indeed, an element of \(\mathcal E\) which
centralizes \(F\) has trivial action on \(F^{\mathrm{ab}}\),
so its class in \(\mathcal E/F\) is zero by the matrix above, and then it
belongs to the trivial center of \(F\).  Hence
\[
 \Psi_g=\operatorname{Ad}(q)\Phi_g\quad\hbox{on }\mathcal E.
\]
Evaluation on \(r\), using \eqref{eq:aq-ncw-alt-f} and \eqref{eq:aq-ncw-alt-4}, gives
\(r=(qA_g)r(qA_g)^{-1}\).
The factor-centralizer theorem in the free profinite product \eqref{eq:aq-ncw-alt-1}
says \(C_{\mathcal E}(r)=\langle r\rangle\), and its intersection with
\(F\) is trivial.  Therefore \(q=A_g^{-1}\).
Evaluation on \(x\) now gives
\[
 P_g^{-1}xP_g=A_g^{-1}xA_g.
\]
The centralizer of the primitive generator \(x\) in
\(F=\langle x\rangle\amalg\langle y\rangle\) is
\(\langle x\rangle\).  Thus
\begin{equation}
\label{eq:aq-ncw-alt-21}
 P_g=x^k A_g\qquad(k\in\widehat{\mathbb Z}).
\end{equation}
The centralizer inputs here are the same free-product interfaces
used for \eqref{eq:aq-ncw-alt-f}, namely Herfort--Ribes (1985), Theorems~A--B, p.~155 \cite{C5AHerfortRibes1985}.

The exponent \(k\) is determined without any geometric path
normalization.  In the Schreier abelianization of \(V\), the
given coefficient vector is
\[
 [f]=0[X]+\rho_3(g)[Y_0]
           -\frac{\rho_3(g)}2[Y_1]
           -\frac{\rho_3(g)}2[Y_2].
\]
Applying \eqref{eq:aq-ncw-alt-19} gives
\[
 [P_g]=\rho_3(g)[x]
 -\frac{\rho_3(g)}2[y]
 -\frac{\rho_3(g)}2(-[x]-[y])
       =\frac{3\rho_3(g)}2[x].
\]
Since \(A_g\in F'\), equation \eqref{eq:aq-ncw-alt-21} therefore has
\begin{equation}
\label{eq:aq-ncw-alt-22}
 \boxed{f_g(r,x)=x^{3\rho_3(g)/2}A_g
                  \quad\hbox{in }\mathcal E.}
\end{equation}
In particular, when \(\rho_3(g)=0\),
\begin{equation}
\label{eq:aq-ncw-alt-23}
 f_g(r,x)=A_g,
 \qquad f_g(x,r)=A_g^{-1}.
\end{equation}
The second identity uses the two-cycle in exactly that order.

\subsection{The full signed braid lift}
\label{subsec:aq-ncw-alt-9}

Write \(\widetilde r=uv\) and \(a=u^2\) in
\(\widehat B_3\), and put \(c=(uv)^3\).
The quotient by the closure of \(\langle c\rangle\) is
\(\overline\Gamma\).  The subgroup \(\langle c\rangle\)
has full induced topology and its closure is a copy of
\(\widehat{\mathbb Z}\): exponent sum sends \(c\) to six,
and multiplication by six is injective on
\(\widehat{\mathbb Z}\).

The canonical word lift of \(A_g\) and the word
\(f_g(\widetilde r,a)\) have the same image by \eqref{eq:aq-ncw-alt-23}.
Their quotient is therefore \(c^e\) for some
\(e\in\widehat{\mathbb Z}\).  Both words have exponent sum
zero: the former because \(A_g\in F'\), and the latter because
\(f_g\) has exponent sum zero in each of its two arguments.
Thus \(6e=0\), whence \(e=0\).  We have obtained the equality
in the full group, not just its modular or signed finite-central
quotient:
\[
 f_g(uv,u^2)=A_g(u^2,v^2).
\]
Two-cycle duality finally gives
\[
 \boxed{\ A_g(u^2,v^2)^{-1}=f_g(u^2,uv)
                \quad\hbox{in }\widehat B_3,
          \qquad g\in\ker\lambda\cap\ker\rho_3.\ }
\]

\begin{corollary}[The cubic word on the whole multiplier kernel]
\label{cor:aq-cubic-unnormalized-word}
For every \(g\in M\), put \(h_g=\rho_3(g)/2\in\widehat{\mathbb Z}\)
and \(c=(uv)^3\). Then, in the full signed profinite braid group,
\begin{align}
 f_g(uv,u^2)&=u^{6h_g}A_g(u^2,v^2)c^{-h_g},
   \label{eq:aq-ncw-general-forward}\\
 f_g(u^2,uv)&=c^{h_g}A_g(u^2,v^2)^{-1}u^{-6h_g}.
   \label{eq:aq-ncw-general-inverse}
\end{align}
\end{corollary}
\sourcecredit{The sources cited with this argument are \citet[Theorem~2 (HF1), p.~42]{C6ALochakNakamuraSchneps2004}.}

\begin{proof}
\proofanchor{cor:aq-cubic-unnormalized-word:proof}
Every step through \eqref{eq:aq-ncw-alt-22} was proved for arbitrary
\(g\in M\). That equality identifies the modular images of
\(f_g(uv,u^2)\) and \(u^{6h_g}A_g(u^2,v^2)\).
Their quotient is therefore a power \(c^e\). The first word has
degree zero, and the second has degree \(6h_g\), since \(A_g\in F'\).
Thus \(6h_g+6e=0\), and injectivity of multiplication by six gives
\(e=-h_g\). This proves the first equality. The two-cycle relation
and inversion, with the displayed factor order, give the second.
\end{proof}

For an actual Galois element this is the multiplier-one specialization
of the human HF1 formula, after identifying the accessory word with
\(A_g^{-1}\)
\cite[Theorem~2 (HF1), p.~42]{C6ALochakNakamuraSchneps2004}.
The proof above supplies the full-group statement from the stated
genus-zero interfaces. A finite permutation program tests every one
of the \(720\) label permutations at both nonzero weights modulo
three. Only the identity survives at positive weight; the branch
interchange survives at negative weight and is excluded only after
the multiplier has been identified. The integer filling calculation
gives \(3\rho_3/2\), and reversing the central correction gives the
wrong degree \(6\rho_3\). These exact controls check the finite and linear parts;
the topological steps are proved above.

\subsection{Vanishing of both global finite defects}

\begin{corollary}[The global harmonic and cubic comparisons]
\label{cor:aq-global-finite-defects-zero}
For every \(d\in D\),
\[
 w(d)=\eta(d)=\tau(d)=\xi_{2,3}(d),\qquad
 \epsilon_h^D(d)=\epsilon_c^D(d)=\chi_3^D(d)=0.
\]
The two finite defects have unique continuous homomorphism extensions
to \(G\) which vanish on \(H\). Their sum is the relative character
\(\chi_3\) defined by \(\chi_3|_D=w+\tau\) and \(\chi_3|_H=0\).
All three global characters vanish:
\[
 \epsilon_h=\epsilon_c=\chi_3=0\qquad\text{on }G.
\]
\end{corollary}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-harmonic-finite-common-sign}, Corollary~\ref{cor:aq-normalized-cubic-finite-sign}, Proposition~\ref{prop:aq-harmonic-finite-global}, with their source credits.}

\begin{proof}
\proofanchor{cor:aq-global-finite-defects-zero:proof}
Proposition~\ref{prop:aq-harmonic-finite-common-sign} gives \(w=\eta\)
on \(D\). Corollary~\ref{cor:aq-normalized-cubic-finite-sign} gives
\(\eta=\tau=\xi_{2,3}\) there. Addition in \(\mathbb F_2\)
therefore makes both defects and their sum zero on \(D\).
Proposition~\ref{prop:aq-harmonic-finite-global} constructs their
unique continuous extensions, with formula
\(e(dh)=e_D(d)\) for \(d\in D\), \(h\in H\).
Because \(G=DH\), the zero values on \(D\) give zero on every
element of \(G\). The same formula identifies their sum with the
specified relative character \(\chi_3\), proving all assertions.
\end{proof}

The finite character has thus been settled with its actual global
normalization. A statement identifying it with a coordinate in an
arithmetic compositum also requires the division fields, the common
field, and the two quotient maps to be identified. Those field claims
are separate from the character calculation proved here.
\space
\section{The cubic eight-division field and its arithmetic sign}
\label{sec:aq-cubic-eight-field}

The first statement is \cite[Lemma~23.5]{C5AArithmeticQuotient2026}, and its proof follows the argument there. The second is a direct field calculation. Both use the arithmetic frame comparison.

Put
\begin{gather*}
 k=\mathbb Q^{\mathrm{ab}}=\mathbb Q(\mu_\infty),\qquad
 E_3:y^2=x^3+1,\qquad s=\sqrt3>0,\\
 \alpha=3^{1/4}>0,\qquad v=(2+s)^{1/4}>0,
 \qquad \omega=e^{2\pi i/3}.
\end{gather*}
Write \(\zeta_m=e^{2\pi i/m}\). The base field contains every root
of unity used below, and
\begin{equation}\label{eq:aq-eight-squares}
 \alpha^2=s,\qquad
 v^2=\frac{\sqrt6+\sqrt2}{2},\qquad
 v^{-2}=\frac{\sqrt6-\sqrt2}{2}.
\end{equation}

\begin{lemma}[The cubic eight-division field]\label{lem:aq-cubic-eight-field}
One has
\[
 k(E_3[4])=k(\alpha),\qquad
 k(E_3[8])=k(\alpha,v),\qquad [k(\alpha,v):k]=4.
\]
The image of \(G_k\) on \(E_3[8]\) consists exactly of the four
scalar classes \(1,3,5,7\) modulo eight. Its actions on the two generators are
\[
\begin{array}{c|rrrr}
\text{scalar}&1&3&5&7=-1\\ \hline
\alpha\text{ multiplier}&1&-1&1&-1\\
v\text{ multiplier}&1&-1&-1&1
\end{array}
\]
In particular the actual field automorphism inducing \([-1]\) fixes \(v\).
For an arithmetic element \(\sigma\in H^{\mathrm{cyc}}\), if the
normalized frame of Proposition~\ref{prop:aq-cubic-arithmetic-factor} satisfies
\[
 T_{\sigma,2}\equiv(1+4\tau(\sigma))I\pmod8,
 \qquad \tau(\sigma)\in\mathbb Z/2,
\]
then every Galois lift of \(\sigma\) satisfies
\(\sigma(v)/v=(-1)^{\tau(\sigma)}\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Section~2, Theorem~2.1, formulas~(3)--(8) and the inverse
formula after~(8), pp.~2--4]{C6ABekkerZarhin2017}.
The component results used here are Proposition~\ref{prop:aq-cubic-arithmetic-factor}, with their source credits.}

\paragraph{Proof idea.}
The square roots defining every half of a four-torsion point lie in the
proposed radical field, and a recovered root supplies the reverse
inclusion. Real conjugates prove its degree. CM commutation and the
Weil pairing then determine the possible scalar actions; the actual
radical action fixes which scalar corresponds to each sign.

\subsection{First proof: all halving radicals}
\label{subsec:aq-cubic-eight-first-proof}
\proofanchor{lem:aq-cubic-eight-field:proof}

\subsubsection{The complete halving criterion, including two-torsion}

The classical halving criterion has the following explicit form
in the work of Bekker and Zarhin
\cite[Section~2, Theorem~2.1, formulas~(3)--(8) and the inverse
formula after~(8), pp.~2--4]{C6ABekkerZarhin2017}.
We prove it with the coordinate signs and field statement needed here.

\begin{lemma}[Complete halving; Bekker--Zarhin]
\label{lem:aq-complete-halving}
Let \(K\) have characteristic zero and
\(E:y^2=\prod_{i=0}^2(x-e_i)\), where the \(e_i\) are distinct elements
of \(K\). A finite point \(P=(a,b)\in E(K)\) belongs to \(2E(K)\)
if and only if every \(a-e_i\) is a square in \(K\).
For square roots with product \(-b\), formulas
\eqref{eq:aq-eight-half-formula} give the four halves, including when
\(b=0\). For any chosen half \(Q\), the inverse roots in
\eqref{eq:aq-eight-inverse-half} satisfy
\[
 K(Q)=K(r_0,r_1,r_2),
\]
and this is also the field generated by all four halves of \(P\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Chapter~III, Theorem~3.12 and the preceding calculation,
pp.~97--98]{C6AMilneEC2021};
\citet[Proposition~2.4 and Corollary~2.5, pp.~3--4]{C6AGonzalezLozano2021};
\citet[Theorem~23.23, bilinearity, alternation, nondegeneracy and
Galois equivariance, pp.~10--11]{C6ASutherlandWeil2025};
\citet[Chapter~III, Theorem~3.12, pp.~97--98]{C6AMilneEC2021};
\citet[Theorem~23.23, pp.~10--11]{C6ASutherlandWeil2025};
\citet[Sections~4.3 and 4.14; Theorem~4.16, pp.~443--446]{C5ANakamuraTsunogaiYasuda2010}.}

\begin{proof}

Let \(K\) have characteristic zero and let
\[
 E:y^2=\prod_{i=0}^2(x-e_i),\qquad e_i\in K,
 \quad e_i\ne e_j\ (i\ne j).
\]
Take a finite point \(P=(a,b)\) and choose roots
\(r_i^2=a-e_i\) with
\(r_0r_1r_2=-b\). Write
\[
 s_1=r_0+r_1+r_2,\qquad
 s_2=r_0r_1+r_1r_2+r_2r_0,
\]
and define
\begin{equation}\label{eq:aq-eight-half-formula}
 u=a+s_2,\qquad
 w=-b-s_1s_2=-(r_0+r_1)(r_1+r_2)(r_2+r_0).
\end{equation}
For distinct \(i,j,k\),
\[
 u-e_i=(r_i+r_j)(r_i+r_k).
\]
Multiplying these three equalities gives \(w^2=\prod_i(u-e_i)\).
No pair sum \(r_i+r_j\) is zero, since its vanishing would imply
\(e_i=e_j\); hence \(w\ne0\). If
\(p=(r_0+r_1)(r_1+r_2)(r_2+r_0)\), the derivative of the cubic at
\(u\) is \(2s_1p\). Thus the tangent slope at \(Q=(u,w)\) is
\(m=-s_1\). Since
\(\sum_i e_i=3a-(s_1^2-2s_2)\), the addition law gives
\[
 x(2Q)=m^2+\sum_i e_i-2u=a,\qquad
 y(2Q)=-w+m(u-a)=b.
\]
This proves sufficiency without losing the ordinate or its sign.

For completeness, the inverse calculation is
\begin{equation}\label{eq:aq-eight-inverse-half}
 r_i=-\frac{(u-e_i)^2-(e_i-e_j)(e_i-e_k)}{2w},
 \qquad 2Q=P.
\end{equation}
To see this directly, shift \(z=u-e_i\), and set
\(A=e_i-e_j\), \(B=e_i-e_k\). Then
\(w^2=z(z+A)(z+B)\), so the duplication formula yields
\[
 a-e_i=\frac{(z^2-AB)^2}{4z(z+A)(z+B)}.
\]
The minus sign in \eqref{eq:aq-eight-inverse-half} chooses the roots whose
product is \(-b\). Equivalently, if the tangent is \(y=mx+n\),
then \(r_i=(me_i+n)/(u-e_i)\). Substitution into
\(\prod_i(x-e_i)-(mx+n)^2=(x-u)^2(x-a)\), or comparison of
the resulting cubic with roots \(r_i\), gives
\(r_0r_1r_2=-b\). Substitution of \eqref{eq:aq-eight-half-formula} into
\eqref{eq:aq-eight-inverse-half} also recovers each original \(r_i\).

There are four root choices satisfying the prescribed product; if
\(b=0\), exactly one root is zero and the other two signs are free.
The inverse calculation makes the four constructed halves distinct,
so these are all four points in the fiber of \([2]\), using the
characteristic-zero torsion structure
\cite[Chapter~III, Theorem~3.12 and the preceding calculation,
pp.~97--98]{C6AMilneEC2021}. Therefore, over
any field containing \(P\) and the \(e_i\), a half is rational exactly
when all three radicands are squares. More precisely, the field
generated by a half is exactly the field generated by its three
recovered roots. As all sign choices differ by elements of \(K\),
this is also the field generated by all four halves. The identity
point has halves \(E[2]\), which are already defined over \(K\).
\end{proof}

\subsubsection{The four-division field}

The general square-root-of-root-differences description is also
proved by Gonz\'alez-Jim\'enez and Lozano-Robledo
\cite[Proposition~2.4 and Corollary~2.5, pp.~3--4]{C6AGonzalezLozano2021}.
We give the full specialization below, since the coordinate signs
will also determine the next division field.

The two-torsion abscissae of \(E_3\) are \(e_j=-\omega^j\).
For \(Q=(x,y)\) doubling to \((-1,0)\),
\[
 x(2Q)=\frac{x^4-8x}{4(x^3+1)}=-1,
\]
so
\[
 x^4+4x^3-8x+4=(x^2+2x-2)^2=0.
\]
The two values \(-1\pm s\) do not annihilate the denominator.
Their ordinates may be chosen as
\begin{equation}\label{eq:aq-eight-four-y}
 y_+=\frac{s\alpha}{v^2},\qquad
 y_-=i\,s\alpha v^2,
\end{equation}
because
\[
 (-1+s)^3+1=3s(2-s),\qquad
 (-1-s)^3+1=-3s(2+s).
\]
The automorphism \((x,y)\mapsto(\omega x,y)\) supplies the remaining
two-torsion fibers. Thus every point of \(E_3[4]\setminus E_3[2]\)
has coordinates
\[
 (\omega^j(-1+s),\ \pm y_+),\qquad
 (\omega^j(-1-s),\ \pm y_-),\qquad j=0,1,2.
\]
These twelve points, together with the four points of \(E_3[2]\),
give all sixteen points of \(E_3[4]\). Equations
\eqref{eq:aq-eight-squares}--\eqref{eq:aq-eight-four-y} put their coordinates in
\(k(\alpha)\), and \(\alpha=y_+v^2/s\) proves the reverse inclusion.

\subsubsection{All eight-division radicals}

For \(x_P=\omega^j(-1\pm s)\), the three halving radicands are
\[
 x_P-e_\ell=\omega^j(-1\pm s+\omega^{\ell-j}).
\]
The factor \(\omega^j\) has the square root \(\zeta_6^j\in k\).
It therefore suffices to give roots for \(j=0\). The complete table is
\begin{equation}\label{eq:aq-eight-radicals}
\begin{array}{c|ccc}
 &h=0&h=1&h=2\\ \hline
\sqrt{-1+s+\omega^h}
 &\alpha&\zeta_{48}^{5}\alpha/v&\zeta_{48}^{-5}\alpha/v\\
\sqrt{-1-s+\omega^h}
 &i\alpha&\zeta_{48}^{11}\alpha v&\zeta_{48}^{-11}\alpha v
\end{array}
\end{equation}
Each displayed root is one choice; changing its sign as needed
enforces the prescribed product. The two nonreal identities behind
the table are
\begin{equation}\label{eq:aq-eight-phases}
 s-1+\omega=\zeta_{24}^{5}s v^{-2},\qquad
 -s-1+\omega=\zeta_{24}^{11}s v^2.
\end{equation}
They follow by multiplying out
\[
 \zeta_{24}^{5}=\frac{\sqrt6-\sqrt2+i(\sqrt6+\sqrt2)}4,
 \qquad
 \zeta_{24}^{11}=\frac{-\sqrt6-\sqrt2+i(\sqrt6-\sqrt2)}4.
\]
Complex conjugation gives the last column. This verifies every
radicand, including its root-of-unity factor.

Let \(L=k(\alpha,v)\). The halving formulas and the table show that
all halves of every four-torsion point lie in \(L\); halves of
two-torsion and of the identity were already covered. Hence
\(k(E_3[8])\subset L\). Conversely, \(\alpha\in k(E_3[4])\).
Take the four-torsion point with \(x_P=s-1\), and any half \(Q\).
Its recovered root at \(e_1=-\omega\), given by
\eqref{eq:aq-eight-inverse-half}, belongs to \(k(E_3[8])\) and equals
\(\pm\zeta_{48}^5\alpha/v\). Consequently
\(v\in k(E_3[8])\). This proves the claimed field equality in
both directions from the addition law.

\subsubsection{The degree and the actual scalar automorphisms}

The two displayed squares in \eqref{eq:aq-eight-squares} lie in \(k\).
To prove independence, observe that each of the positive real numbers
\(\alpha,v,v/\alpha\) has a nonreal rational conjugate. For \(\alpha\),
extend \(s\mapsto-s\) to \(\overline{\mathbb Q}\); its image has negative square.
For the other two numbers, extend the automorphism
\(\sqrt2\mapsto-\sqrt2\), \(s\mapsto s\), of
\(\mathbb Q(\sqrt2,s)\). It negates both positive squares
\[
 v^2=\frac{\sqrt2(s+1)}2,\qquad
 (v/\alpha)^2=\frac{\sqrt2(s+1)}{2s}.
\]
A real algebraic number in \(\mathbb Q^{\mathrm{ab}}\) has only real
conjugates: place it in a finite abelian Galois extension, where
complex conjugation commutes with every Galois element.
Thus \(\alpha,v,v/\alpha\notin k\). The two quadratic extensions
\(k(\alpha)\), \(k(v)\) are distinct, since equality would give
\(v/\alpha\in k\). Therefore \([L:k]=4\).

We next justify the existence of the Galois scalar \([-1]\);
it is not deduced merely from the existence of a curve involution.
The \(k\)-endomorphism \([\omega]:(x,y)\mapsto(\omega x,y)\)
cycles the three nonzero points of \(E_3[2]\). Hence its polynomial
\(X^2+X+1\) is irreducible on \(E_3[2]\), and for a lift \(P\)
of a nonzero two-torsion vector the pair \((P,[\omega]P)\) is a
\(\mathbb Z/8\)-basis of \(E_3[8]\). This follows by reduction modulo two
and Nakayama's lemma. If \(J\) denotes this action on \(E_3[8]\),
then \(J^3=I\) and \(J-I\) is invertible modulo two, hence modulo
eight. Factoring \(J^3-I\) therefore gives \(J^2+J+I=0\) on
\(E_3[8]\). Every Galois action commutes with \([\omega]\),
so its matrix is multiplication by
\(a+b\omega\in(\mathbb Z/8)[\omega]\). Since all two-torsion is rational,
\(a\) is odd and \(b\) is even. The determinant is
\[
 \operatorname{N}(a+b\omega)=a^2-ab+b^2.
\]
The Weil pairing gives determinant one: \(G_k\) fixes \(\mu_8\)
\cite[Theorem~23.23, bilinearity, alternation, nondegeneracy and
Galois equivariance, pp.~10--11]{C6ASutherlandWeil2025}.
For odd \(a\), \(a^2\equiv1\pmod8\), and the norm condition says
\(b(b-a)\equiv0\pmod8\). The second factor is odd, so it is a
unit modulo eight; consequently \(b=0\). Thus the image is contained
in \(\{I,3I,5I,7I\}\). The action of \(\operatorname{Gal}(L/k)\) is faithful
by definition of the full division field and this group has order
four. Its image is therefore exactly that four-element group.
In that lecture, the proof of alternation needs pullback by \([n]\) in two displayed identities; the four stated pairing properties remain valid. The argument there for compatibility with isogenies (p.~12), which is not used here, applies \(e_m\) to points that need not lie in \(E[m]\), and does not prove that property as written.

For its element \(7I=-I\), every torsion point \(Q\) goes to \(-Q\).
The formula \(\alpha=y_+v^2/s\), with \(v^2/s\in k\), shows that
\(\alpha\) changes sign. In \eqref{eq:aq-eight-inverse-half}, the numerator
depends only on the abscissa and the denominator changes sign, so
the recovered root \(r_1\) changes sign as well. Since
\(v=\pm\zeta_{48}^{5}\alpha/r_1\), the two signs cancel:
\([-1]\) fixes \(v\).

The element \(5I\) is the nontrivial automorphism fixing all of
\(E_3[4]\). It fixes \(\alpha\), and must negate \(v\), since
\(L/k(\alpha)\) is quadratic. Multiplication by \(-1\) then gives
the row for \(3I\). This proves the entire action table.

\subsubsection{The marked arithmetic correction}

Here \(\sigma\) is arithmetic with cyclotomic multiplier one, and is
represented by an element of \(G_k\). The human input is
Nakamura, Tsunogai, and Yasuda (2010), abbreviated NTY
\cite{C5ANakamuraTsunogaiYasuda2010}.
The exact primary locations are
equations (1.1)--(1.2), printed p.~432; Definition 4.7 and equation
(4.8), pp.~443--444; the integral action (4.15), p.~445; and
Theorem 4.16 with its full proof, p.~446.

Use the signed braid matrices
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 L_0=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 R_+=UL_0.
\]
The human matrix basis is the full integral Mordell Tate basis,
not an unspecified abstract rank-one CM module. On multiplier one,
NTY gives
\begin{align}
 q(f_\sigma)&=L_0^{8\rho_2(\sigma)}U^{-8\rho_2(\sigma)},
 \label{eq:aq-eight-human-f}\\
 q(h_\sigma)&=(-1)^{\rho_K(\sigma)}
 B_\sigma(R_+,R_+^2)U^{-8\rho_2(\sigma)},
 \label{eq:aq-eight-human-h}\\
 \rho_K(\sigma)&=\rho_3(\sigma)/2-2\rho_2(\sigma).
 \label{eq:aq-eight-human-k}
\end{align}
These formulas are used only on the actual Galois image.
In the normalized free coordinates, equation (1.1) is
\(f_\sigma=h_\sigma(y,(xy)^{-1})^{-1}h_\sigma(x,y)\).
If \(h_\sigma^{\mathrm{ab}}=(a,b)\), it yields
\(a+b=0\), \(2b-a=0\). Multiplication by three is injective on
\(\widehat{\mathbb Z}\), so \(a=b=0\). The prescribed pure-frame uniqueness
then gives \(A_\sigma=h_\sigma^{-1}\), and
\eqref{eq:aq-eight-human-f} gives
\(D_\sigma=U^{8\rho_2(\sigma)}\). Therefore the order of factors is
\begin{equation}\label{eq:aq-eight-signed-tate}
 T_{\sigma,2}=q(h_\sigma)D_\sigma
 =(-1)^{\rho_K(\sigma)}B_\sigma(R_+,R_+^2).
\end{equation}
This is the exact arithmetic comparison of
Proposition~\ref{prop:aq-cubic-arithmetic-factor}; the human theorem
is used on its arithmetic domain.

The human curve is \(E_{\mathrm{mor}}:Y^2=X^4-X\), with origin
\((0,0)\). The rational pointed isomorphism
\[
 (X,Y)\longmapsto(-1/X,Y/X^2)
\]
extends on the smooth proper curves and identifies it with \(E_3\),
including the full integral Tate modules. Indeed the target equation
is \((Y/X^2)^2=1+(-1/X)^3\), and the origin maps to infinity.
In this transported marking \(B_\sigma(R_+,R_+^2)\) is the actual
\(E_3\)-Tate action \(\rho_{E_3,2}(\sigma)\).

For positive roots, the action on \(\alpha\) is
\[
 \kappa(\sigma):=\sigma(\alpha)/\alpha
 =i^{\rho_{3,2}(\sigma)}
 =(-1)^{\rho_{3,2}(\sigma)/2}.
\]
The exponent is even because \(s\in k\). Equation
\eqref{eq:aq-eight-human-k} has the same parity; the remaining
\(-2\rho_{2,2}\) contributes none. Consequently
\begin{equation}\label{eq:aq-eight-exact-tate}
 \boxed{\ T_{\sigma,2}=\kappa(\sigma)
                 \rho_{E_3,2}(\sigma).\ }
\end{equation}
The correction is an actual scalar sign, and the preceding section
proved that its possible value \([-1]\) fixes \(v\). By the action
table, if \(T_{\sigma,2}\equiv I\) it fixes \(v\), whereas if
\(T_{\sigma,2}\equiv5I\) it negates \(v\). This proves the final
assertion of Lemma~\ref{lem:aq-cubic-eight-field}. The same table shows that
the entire normalized arithmetic image modulo eight is \(\{I,5I\}\).
Both \(T\) and \(\kappa=(-1)^{\psi_3}\) depend only on the GT image,
so the equation identifies the same action for every Galois lift.

This exact dictionary is necessary. For the other compact curve
\(w^3=t(t-1)\), the change of variables to \(E_3\) uses \(2^{1/3}\)
and introduces an additional cubic Kummer factor; changing the CM
coefficient orientation also introduces inversion. The fact that
the quadratic compact-comparison character kills \(\mu_6\) does not
on its own identify an action on the specific radical \(v\).
Equation \eqref{eq:aq-eight-exact-tate} uses the rational Mordell
marking and retains its exact sign. Scalar residues \(1,3,5,7\)
are moreover unchanged by inversion, but no unsupported removal of
an arbitrary cubic twist is needed. All phases in
\eqref{eq:aq-eight-radicals} are fixed over \(k\).

\subsection{Second proof: an explicit basis and its Galois actions}
\label{subsec:aq-cubic-eight-second-proof}
\proofanchor{lem:aq-cubic-eight-field:second-proof}

This method constructs two points that form an eight-division basis.
The two radical involutions are then identified by their actual point
actions, using the secant addition formula. The determinant calculation is given as a further consistency check. 

\subsubsection{Statement and fixed radicals}

Set
\[
 k=\mathbb Q^{\mathrm{ab}}=\mathbb Q(\mu_\infty),\qquad
 E=E_3:\ y^2=x^3+1,
\]
and fix the positive real choices
\[
 s=\sqrt3,\qquad \alpha=3^{1/4},\qquad
 d=\sqrt{2+\sqrt3}=\frac{\sqrt6+\sqrt2}{2},\qquad
 v=(2+\sqrt3)^{1/4}.
\]
Thus \(\alpha^2=s\), \(v^2=d\), and
\[
 s,d,d^{-1}\in k,\qquad
 d^{-1}=\frac{\sqrt6-\sqrt2}{2}.
\]
Write \(\omega=e^{2\pi i/3}\) and
\(\zeta=e^{2\pi i/48}\). Both belong to \(k\). We prove
\begin{equation}\label{eq:aq-eight-alt-field}
 k(E[8])=k(\alpha,v),\qquad [k(E[8]):k]=4.
\end{equation}
The four Galois actions on \(E[8]\) are the four odd scalar actions.
In the order \(1,3,5,7\) modulo \(8\), their actions on
\((\alpha,v)\) are respectively
\begin{equation}\label{eq:aq-eight-alt-table}
 (+\alpha,+v),\quad(-\alpha,-v),\quad
 (+\alpha,-v),\quad(-\alpha,+v).
\end{equation}
In particular, the scalar \([-1]\) fixes \(v\).

\subsubsection{A halving formula derived from the group law}

Let \(F\) be a characteristic-zero field containing the three distinct
roots \(e_1,e_2,e_3\) of \(x^3+1\). Let
\(P=(a,b)\in E(F)\) with \(b\ne0\). Suppose
\begin{equation}\label{eq:aq-eight-alt-half-roots}
 r_i^2=a-e_i,\qquad r_1r_2r_3=-b.
\end{equation}
Put
\[
 s_1=r_1+r_2+r_3,\qquad
 s_2=r_1r_2+r_1r_3+r_2r_3,\qquad p=r_1r_2r_3,
\]
and define
\begin{equation}\label{eq:aq-eight-alt-half-point}
 Q=(u,w),\qquad u=a+s_2,\qquad w=p-s_1s_2.
\end{equation}
Then \(2Q=P\). Here is a direct derivation that fixes the sign in
the second coordinate. For \(\{i,j,h\}=\{1,2,3\}\),
\[
 u-e_i=r_i^2+s_2=(r_i+r_j)(r_i+r_h),
\]
and
\[
 w=-(r_1+r_2)(r_1+r_3)(r_2+r_3).
\]
Consequently \(w^2=\prod_i(u-e_i)=u^3+1\).
Differentiating \(f(x)=\prod_i(x-e_i)\) and substituting
\(u=a+s_2\) gives
\[
 f'(u)=-2ws_1.
\]
The tangent slope is therefore \(-s_1\), and its value at \(x=a\)
is \(s_1s_2+w=p=-b\). More explicitly, its equation satisfies
\begin{equation}\label{eq:aq-eight-alt-tangent-factor}
 \bigl(-s_1(x-u)+w\bigr)^2-f(x)=-(x-u)^2(x-a).
\end{equation}
The chord-and-tangent law now gives \(2Q=(a,b)\).
The denominators are legitimate: if \(r_i+r_j=0\), then
\(r_i^2=r_j^2\), contrary to \(e_i\ne e_j\); hence \(w\ne0\).

Conversely, let \(Q=(u,w)\) satisfy \(2Q=P\). Since \(b\ne0\),
\(Q\) is neither the point at infinity nor a point of order two.
Set
\begin{equation}\label{eq:aq-eight-alt-recover-roots}
 m=\frac{3u^2}{2w},\qquad
 r_i=-m-\frac{w}{e_i-u}.
\end{equation}
The tangent \(L(x)=m(x-u)+w\) satisfies
\[
 L(x)^2-(x^3+1)=-(x-u)^2(x-a).
\]
At \(x=e_i\) this proves \(r_i^2=a-e_i\).
For completeness, write \(t=w-mu\). Since
\(\prod_i(e_i-u)=-w^2\) and
\(\prod_i(t+me_i)=t^3-m^3\), one obtains
\[
 \prod_i r_i=\frac{(w-mu)^3-m^3}{w^2}
            =w-3mu+m^3=-b.
\]
The last equalities use precisely
\[
 w^2=u^3+1,\qquad 2wm=3u^2,\qquad
 a=m^2-2u,\qquad b=m(u-a)-w.
\]
Thus the square roots in \eqref{eq:aq-eight-alt-half-roots} are recovered
inside the coordinate field of the half. When \(Q\) was constructed
by \eqref{eq:aq-eight-alt-half-point}, this recovery gives the original
\(r_i\), not just an unspecified choice of signs:
\[
 -m-\frac{w}{e_i-u}
 =s_1+\frac{w}{u-e_i}
 =s_1-(r_j+r_h)=r_i.
\]

This establishes the needed halving criterion over \(F\):
\(P\in2E(F)\) if and only if all three \(a-e_i\) are squares
in \(F\). For sufficiency, any three square roots have product
\(\pm b\), and changing one sign enforces \(-b\).
There are four sign triples with this product, and the recovery formula
shows that they give four distinct halves. This last assertion is not
an inference from a finite sample.

\subsubsection{An explicit eighth-division basis and both field inclusions}

The nonzero two-torsion points have first coordinates
\[
 e_1=-1,\qquad e_2=-\omega,\qquad e_3=-\omega^2.
\]
Consider
\begin{equation}\label{eq:aq-eight-alt-P}
 P=(a,b)=\left(s-1,\frac{s\alpha}{d}\right).
\end{equation}
One has
\[
 b^2=\frac{3s}{2+s}=6s-9=(s-1)^3+1.
\]
Its tangent slope is \(m_P=\alpha/d\), because
\(2bm_P=3a^2\). The duplication formulas give
\[
 m_P^2-2a=-1,\qquad m_P(a+1)-b=0.
\]
Hence \(2P=T_1=(-1,0)\) and \(P\) has exact order four.

The identity
\begin{equation}\label{eq:aq-eight-alt-phase}
 \zeta^{10}=\frac{d^{-1}+id}{2}
\end{equation}
follows from the sine and cosine of \(5\pi/12\). Choose
\begin{equation}\label{eq:aq-eight-alt-explicit-roots}
 r_1=-\alpha,\qquad
 r_2=\frac{\alpha}{v}\zeta^5,\qquad
 r_3=\frac{\alpha}{v}\zeta^{-5}.
\end{equation}
They satisfy \eqref{eq:aq-eight-alt-half-roots}. For example,
\[
 r_2^2=\frac{s}{d}\frac{d^{-1}+id}{2}
      =s-\frac32+\frac{is}{2}=a+\omega=a-e_2,
\]
and the conjugate identity gives \(r_3^2=a-e_3\). Also
\[
 r_1^2=s=a+1,\qquad
 r_1r_2r_3=-\frac{s\alpha}{d}=-b.
\]
The half \(Q\) defined by \eqref{eq:aq-eight-alt-half-point} therefore
belongs to \(E(k(\alpha,v))\) and has exact order eight.

The curve automorphism
\[
 \iota(x,y)=(\omega x,y)
\]
is defined over \(k\), preserves the point at infinity, and is a
group automorphism. It can be checked directly from the equation and
the chord-and-tangent law. The points \(Q,\iota Q\) form a basis
of \(E[8]\): their multiples by four are the distinct nonzero
points \(T_1=(-1,0)\) and \(T_2=(-\omega,0)\), which are
independent in \(E[2]\). More explicitly, a relation
\(a_0Q+b_0\iota Q=0\) first implies \(a_0,b_0\) even by
multiplying by four. Write \(a_0=2a_1\), \(b_0=2b_1\);
multiplying the resulting relation by two shows \(a_1,b_1\)
even. Writing these as \(2a_2,2b_2\), the original relation is
\(a_2T_1+b_2T_2=0\), so \(a_2,b_2\) are even as well.
Thus \(8\mid a_0,b_0\).
There are consequently \(64\) distinct combinations, and the
characteristic-zero torsion theorem
\cite[Chapter~III, Theorem~3.12, pp.~97--98]{C6AMilneEC2021} gives \(\#E[8]=64\).
All these points have coordinates in \(k(\alpha,v)\), so
\begin{equation}\label{eq:aq-eight-alt-upper}
 k(E[8])\subseteq k(\alpha,v).
\end{equation}

For the reverse inclusion, \(P\in E[4]\subset E[8]\) and
\[
 \alpha=\frac{bd}{s}\in k(E[8]).
\]
Formula \eqref{eq:aq-eight-alt-recover-roots}, applied to this specific
\(Q\), recovers its chosen \(r_2\) in \(k(E[8])\).
Therefore
\begin{equation}\label{eq:aq-eight-alt-v-recovery}
 v=\frac{\alpha\zeta^5}{r_2}\in k(E[8]).
\end{equation}
This proves equality of the two fields without assuming their degree.

\subsubsection{Independence over the infinite abelian field}

Every real element of \(k\) has only real conjugates over
\(\mathbb Q\). Indeed, complex conjugation is central in
\(\operatorname{Gal}(k/\mathbb Q)\); if it fixes \(z\), it fixes
every \(\sigma(z)\). Equivalently, one can work in a finite
cyclotomic field containing the finitely many elements concerned.

Let \(K=\mathbb Q(\sqrt2,\sqrt3)\subset k\). The automorphism
of \(K\) that negates \(\sqrt3\) sends \(s\) to a negative
real number. The automorphism that negates \(\sqrt2\) and fixes
\(\sqrt3\) sends both
\[
 d=\frac{\sqrt2(s+1)}2\quad\hbox{and}\quad sd
\]
to negative real numbers. These automorphisms extend to \(k\),
since \(k/\mathbb Q\) is Galois. A positive real element of
\(k\) cannot have its square sent to a negative real number:
its conjugate would still be real. Applying this observation to
\[
 \alpha^2=s,\qquad v^2=d,\qquad(\alpha v)^2=sd
\]
shows
\begin{equation}\label{eq:aq-eight-alt-independent}
 \alpha\notin k,\qquad v\notin k,\qquad \alpha v\notin k.
\end{equation}
Thus the two quadratic extensions are distinct and independent.
For a direct verification, if \(v=x+y\alpha\) with \(x,y\in k\),
then \(v^2\in k\) implies \(xy=0\). The case \(y=0\)
contradicts \(v\notin k\), while \(x=0\) gives
\(\alpha v=ys\in k\), also a contradiction. Hence
\[
 [k(\alpha,v):k]=4,\qquad
 \operatorname{Gal}(k(\alpha,v)/k)\simeq(\mathbb Z/2\mathbb Z)^2.
\]
This argument proves independence over \(\mathbb Q^{\mathrm{ab}}\)
itself; it does not extrapolate a finite-base degree computation.

\subsubsection{The scalar actions, including the sign}

Let \(\sigma_\alpha\) negate \(\alpha\) and fix \(v\), and
let \(\sigma_v\) negate \(v\) and fix \(\alpha\). Both fix
\(k\). The first sends all three roots in
\eqref{eq:aq-eight-alt-explicit-roots} to their negatives. In the
halving formula, \(s_2\) is fixed and \(p,s_1\) change sign.
Consequently
\[
 \sigma_\alpha(Q)=-Q.
\]
It also sends \(\iota Q\) to \(-\iota Q\), because it fixes
\(\omega\). Therefore \(\sigma_\alpha=[-1]\) on the full
\(E[8]\). This proves, in particular, that \([-1]\) fixes \(v\).
Its fixed field is exactly \(k(v)\).

The second automorphism sends
\((r_1,r_2,r_3)\) to \((r_1,-r_2,-r_3)\). We identify its
point action from the group law, keeping its sign explicit.
The secant slope from \(T_1=(e_1,0)\) to \(Q\) is
\[
 n=\frac{w}{u-e_1}=-(r_2+r_3).
\]
The addition formula gives
\[
 x(Q+T_1)=n^2-u-e_1
         =a-r_1r_2-r_1r_3+r_2r_3.
\]
Here one uses \(e_1+e_2+e_3=0\), equivalently
\(3a=r_1^2+r_2^2+r_3^2\). Its second coordinate is
\[
 y(Q+T_1)=n\bigl(e_1-x(Q+T_1)\bigr)
        =(r_2+r_3)(r_1-r_2)(r_1-r_3).
\]
These are exactly the coordinates obtained by replacing
\((r_1,r_2,r_3)\) with \((r_1,-r_2,-r_3)\) in
\eqref{eq:aq-eight-alt-half-point}. Since \(4Q=T_1\),
\[
 \sigma_v(Q)=Q+T_1=5Q.
\]
Again \(\omega\) is fixed, so the same scalar acts on
\(\iota Q\). Thus \(\sigma_v=[5]\) on \(E[8]\).
Composing the two involutions proves the full table
\eqref{eq:aq-eight-alt-table}. Its reduction on \(E[4]\) has kernel
\(\{1,5\}\), whose fixed field is \(k(\alpha)\); this also gives
\(k(E[4])=k(\alpha)\).

In particular, for an odd scalar \(a\) modulo \(8\), its
action on \(v\) is
\begin{equation}\label{eq:aq-eight-alt-scalar-character}
 [a](v)=(-1)^{\epsilon_8(a)}v,\qquad
 \epsilon_8(a)=\frac{a^2-1}{8}\pmod2.
\end{equation}
The value depends only on \(a\bmod8\), and
\[
 \epsilon_8(-a)=\epsilon_8(a),\qquad
 \epsilon_8(1+4t)=t\pmod2.
\]

As a separate consistency check, in the basis \((Q,\iota Q)\),
\(\iota\) has matrix
\[
 J=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
Indeed \(1+\iota+\iota^2=0\), as the horizontal chord through
\((x,y),(\omega x,y),(\omega^2x,y)\) shows. A matrix commuting
with \(J\) is \(a+bJ\). If it is the identity modulo \(2\)
and has determinant one modulo \(8\), then \(a\) is odd,
\(b=2t\), and
\[
 a^2-ab+b^2=1\pmod8
 \quad\Longrightarrow\quad 2t(2t-a)=0\pmod8.
\]
The odd factor \(2t-a\) forces \(t=0\pmod4\), hence
\(b=0\pmod8\). The four odd scalar matrices are therefore
the only such matrices. Actual Galois actions satisfy these conditions
because \(E[2]\) and \(\mu_8\) are defined over \(k\), and the
Weil pairing is Galois-equivariant
\cite[Theorem~23.23, pp.~10--11]{C6ASutherlandWeil2025}. The preceding point calculation
already proves the image and the radical actions without this
supplementary argument.

\subsubsection{The prescribed arithmetic cubic frame}

Let \(H\) be the actual Galois image and \(M=\ker\lambda\).
For an actual Galois element \(\sigma\) with image in
\(H\cap M\), choose the corresponding lift in
\(G_k=G_{\mathbb Q^{\mathrm{ab}}}\). Proposition~\ref{prop:aq-cubic-arithmetic-factor} gives
\begin{equation}\label{eq:aq-eight-alt-NTY}
 T_{\sigma,2}=(-1)^{\rho_K(\sigma)}
                 \rho_{E,2}(\sigma),\qquad
 \rho_K=\frac{\rho_{3,2}}2-2\rho_{2,2},
\end{equation}
in the prescribed integral marking. In arbitrary integral Tate bases
the equality is understood after conjugating the matrix of the
actual Tate action. The term \(\rho_{3,2}/2\) is integral here:
\(\sigma\) fixes \(\sqrt3\).

The exact normalization behind \eqref{eq:aq-eight-alt-NTY} is worth
recording, because a normalized frame must not simply be declared to
be the actual Tate action. The arithmetic input identifies
\[
 T_{\sigma,2}=(-1)^{\rho_K(\sigma)}
 B_\sigma(R_+,R_+^2),\qquad R_+=UL=-R,
\]
where \(B_\sigma\) is the action on the full integral Tate module
of the marked Mordell curve
\[
 E_{\mathrm{mor}}:\ Y^2=X^4-X,
\]
with origin \((X,Y)=(0,0)\). This uses Nakamura, Tsunogai, and Yasuda
\cite[Sections~4.3 and 4.14; Theorem~4.16, pp.~443--446]{C5ANakamuraTsunogaiYasuda2010},
including the sign in Theorem~4.16. The same comparison gives the
origin-preserving rational isomorphism
\begin{equation}\label{eq:aq-eight-alt-Mordell-map}
 (X,Y)\longmapsto\left(-\frac1X,\frac{Y}{X^2}\right),\qquad
 \left(\frac{Y}{X^2}\right)^2=1+\left(-\frac1X\right)^3.
\end{equation}
Its inverse on the affine open is
\((x,y)\mapsto(-1/x,y/x^2)\). At \((0,0)\) on
\(E_{\mathrm{mor}}\), \(Y\) is a local parameter and
\(X=-Y^2+O(Y^8)\). The functions on the right of
\eqref{eq:aq-eight-alt-Mordell-map} have poles of orders two and
three, so that origin maps to the point at infinity. The birational
maps extend to inverse isomorphisms of the smooth proper curves.
Thus they identify the integral Tate modules over \(\mathbb Q\)
and introduce no further Kummer factor. This supplies the precise
transport from \(B_\sigma\) to \(\rho_{E,2}(\sigma)\).

Now suppose the prescribed cubic frame satisfies
\[
 T_{\sigma,2}\equiv(1+4\tau(\sigma))I\pmod8,
 \qquad \tau(\sigma)\in\mathbb F_2.
\]
Equation \eqref{eq:aq-eight-alt-NTY} implies that the actual action on
\(E[8]\) is the scalar
\[
 a_\sigma=(-1)^{\rho_K(\sigma)}(1+4\tau(\sigma))\pmod8.
\]
Conjugating an integral basis does not affect a scalar. By
\eqref{eq:aq-eight-alt-scalar-character},
\begin{equation}\label{eq:aq-eight-alt-arithmetic-bit}
 \frac{\sigma(v)}{v}
 =(-1)^{\epsilon_8(a_\sigma)}
 =(-1)^{\tau(\sigma)}.
\end{equation}
The NTY scalar sign has been retained throughout; it drops out of
this last equation precisely because \([-1]\) fixes \(v\).
As an additional check of the normalization,
\[
 \frac{\sigma(\alpha)}{\alpha}
 =(-1)^{\rho_{3,2}(\sigma)/2}
 =(-1)^{\rho_K(\sigma)},
\]
which agrees with \eqref{eq:aq-eight-alt-table}, since the scalar
\([5]\) fixes \(\alpha\).

This proves every stated eighth-division-field clause and the
arithmetic bit on the actual arithmetic domain, using the established
arithmetic comparison. It does not interpret arbitrary full-GT
elements as automorphisms of \(k(\alpha,v)\), and it does not
assert any nearby global vanishing claim.

\subsection{Two actual CM-field inclusions}

The field computation also supplies the following lower inclusion
by actual curve coordinates, before any finite-sign compatibility is used.

\begin{lemma}\label{lem:aq-cubic-eight-CM-inclusions}
Let \(K_3=\mathbb Q(\sqrt{-3})\), \(K_4=\mathbb Q(i)\), and
\(L_{\mathrm{CM}}=K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}\).
Then \(v\in K_3^{\mathrm{ab}}\) and \(3^{1/8}\in L_{\mathrm{CM}}\).
\end{lemma}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-cubic-eight-field}, with their source credits.}

\begin{proof}\proofanchor{lem:cubic-eight-cm-inclusions-proof}
The action of \(G_{K_3}\) on \(E_3[8]\) commutes with \([\omega]\).
Its image lies in the abelian group \(((\mathbb Z/8)[\omega])^\times\).
Thus \(K_3(E_3[8])/K_3\)
is abelian. Also \(k\subset K_3^{\mathrm{ab}}\), because every
finite abelian extension of \(\mathbb Q\), after adjoining \(K_3\), is
abelian over \(K_3\). Lemma~\ref{lem:aq-cubic-eight-field} now gives
\(v\in k(E_3[8])\subset K_3^{\mathrm{ab}}\).

On \(E_4:y^2=x^3-x\), choose a point with
\(x^2=1+2s/3\). It has nonzero ordinate. The equation
\(x(2P)=x(P)\) reduces, by the tangent formula, to
\(3x^4-6x^2-1=0\), and this chosen value solves it.
Therefore \(2P=-P\) and \(P\) is nonzero three-torsion;
the other possibility \(2P=P\) would force \(P=O\).
Its ordinate satisfies
\begin{equation}\label{eq:aq-eight-harmonic-ordinate}
 y^4=x^2(x^2-1)^2=\frac49s(2+s).
\end{equation}
The endomorphism \([i]:(x,y)\mapsto(-x,iy)\), defined over
\(K_4\), makes \(E_4[3]\) a one-dimensional vector space
over \(\mathbb F_9\): its polynomial \(X^2+1\) is irreducible modulo
three. Its Galois centralizer is \(\mathbb F_9^\times\), so the
three-division field is abelian over \(K_4\), and
\(y\in K_4^{\mathrm{ab}}\). Since \(\sqrt{2/3}\in k\),
\begin{equation}\label{eq:aq-eight-root-three}
 z=\frac{y}{\sqrt{2/3}\,v}\in L_{\mathrm{CM}},\qquad
 z^4=s,\quad z^8=3.
\end{equation}
Finally \(\mu_8\subset k\subset L_{\mathrm{CM}}\), so the
positive eighth root of three also belongs to this field.
\end{proof}

This proves only the stated lower inclusion. It neither computes
the entire radical--CM intersection nor compares the two quotient
maps on elements outside the arithmetic image.

\paragraph{Exact controls.}
An exact calculation for the first proof makes 40 checks of the halving
identities, all radical phases, the residue units, the actual harmonic
ordinate, and the corrections to the source. One for the second proof makes 44 exact checks,
including the secant translation
by two-torsion, the explicit basis point, the rational Mordell map, and
the scalar character. Each program computes from the definitions. Their finite checks do not replace the real-conjugate field
degree proof, the torsion-basis proof, or the stated arithmetic input.
\space
\chapter{Radical fields and complex multiplication}
\label{ch:radical-cm-fields}
\section{The common radical--CM field}
\label{sec:aq-radical-cm-intersection}

We determine the exact intersection with both maximal abelian CM
extensions. Two complete proofs are given. The first separates
coefficient primes and uses a Gaussian three-torsion point for the
exceptional radical. The second realizes the full commutator subgroup
with at most two commutators and constructs the required abelian
extensions by explicit generators.  The result is \cite[Theorem~23.1]{C5AArithmeticQuotient2026}; the
classical results it uses are credited at their places of use, and the
calculation as a whole is not attributed to their authors.

Fix an algebraic closure inside $\mathbb C$, and use positive real
roots for rational radicals.  Write $\mathcal P$ for the rational
primes and put
\[
 k=\mathbb Q^{\mathrm{ab}}=\mathbb Q(\mu_\infty),\qquad
 K_3=\mathbb Q(\sqrt{-3}),\qquad K_4=\mathbb Q(i),\qquad
 F_{12}=K_3K_4=\mathbb Q(\zeta_{12}),
\]
\[
 L_{\mathrm{rad}}=k(q^{1/n}:q\in\mathcal P,\ n\geq1),\qquad
 L_{\mathrm{CM}}=K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}.
\]
Here $F_{12}^{\mathrm{ab}}$ and $K_j^{\mathrm{ab}}$ mean the maximal
abelian extensions of the indicated number fields in the fixed
algebraic closure.  Kronecker--Weber supplies the equality defining
$k$; the exact locator is Milne (2020), Chapter I,
Theorem~4.16 and its proof, printed pp.~49--50
\cite[I, Theorem~4.16, pp.~49--50]{MilneCFT}.
Each $K_j^{\mathrm{ab}}$ is Galois over $\mathbb Q$: an automorphism
of the algebraic closure preserves $K_j$ and carries an abelian
extension of $K_j$ to another such extension.  Thus their compositum
and intersection are also Galois over $\mathbb Q$.

We use the joint rational Kummer theorem,
Lemma~\ref{lem:aq-joint-rational-kummer}.  With
$U=\widehat{\mathbb Z}^{\times}$ and with $\epsilon_q$ the additive
quadratic character of $\mathbb Q(\sqrt q)$, it identifies the actual
arithmetic Galois group with
\begin{equation}\label{eq:c6rc-affine}
\begin{gathered}
 A_{\mathrm{rad}}
 =\left\{(u,(t_q)_q)\in U\times
      \prod_{q\in\mathcal P}\widehat{\mathbb Z}:
       t_q\bmod2=\epsilon_q(u)\text{ for every }q\right\},
 \\ (u,t)(v,s)=(uv,t+us).
\end{gathered}
\end{equation}
In particular,
\begin{equation}\label{eq:c6rc-translation}
 T_{\mathrm{rad}}:=\operatorname{Gal}(L_{\mathrm{rad}}/k)
       =\prod_{q\in\mathcal P}2\widehat{\mathbb Z}.
\end{equation}
This is the \emph{simultaneous} image, not just a list of coordinate
images.  On the actual Galois subgroup the positive-root Kummer
coordinate is $t_q=\rho_q$.  The corresponding established map on
full GT has kernel $D_{\mathrm{rad}}$, in the notation of the joint Kummer theorem; we also write $D$
for this kernel.

The finite-rank method behind
\eqref{eq:c6rc-affine} is the quadratic-entanglement description of
rational radical extensions: Moree and Stevenhagen (2013), Section 2,
especially equations (2.1)--(2.4) and Theorem 2.5.  The needed finite-rank argument is at that locus
\cite[Section~2, equations~(2.1)--(2.4) and Theorem~2.5]{C6AMoreeStevenhagen2013}.  The passage from finite sets of primes to
\eqref{eq:c6rc-translation} is supplied by the compactness argument
already printed in Lemma~\ref{lem:aq-joint-rational-kummer}; no infinite-rank
surjectivity is inferred from individual projections alone.

\begin{theorem}[Complete arithmetic radical--CM intersection]
\label{thm:c6rc-field}
One has
\begin{equation}\label{eq:c6rc-field}
 L_{\mathrm{rad}}\cap L_{\mathrm{CM}}
 =L_{\mathrm{rad}}\cap F_{12}^{\mathrm{ab}}
 =I:=k(q^{1/12}:q\in\mathcal P,\ 2^{1/8},3^{1/8}).
\end{equation}
Moreover,
\begin{equation}\label{eq:c6rc-group}
 C:=\operatorname{Gal}(I/k)
   \simeq(\mathbb Z/12)_{\{2,3\}}^2
           \times\prod_{q\ne2,3}\mathbb Z/6.
\end{equation}
The coordinate belonging to $q$ is $\rho_q/2$ modulo
$n_q$, where $n_2=n_3=12$ and $n_q=6$ otherwise.
For every element of $G_{\mathbb Q}$, conjugation on $C$ is
multiplication by its cyclotomic character, reduced modulo $n_q$
in the $q$-coordinate.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Remark~12.12 and Proposition~12.13, p.~119]{C6AMilneMF1997};
\citet[Theorem~3.1 and Example~3.4, pp.~47--48]{C5APalenstijn2014}.}

\subsection{First proof: coefficient primes and finite CM torsion}
\proofanchor{thm:c6rc-field:proof-coefficient-primes}

\subsubsection{The complete simultaneous derived subgroup over \(F_{12}\)}

Put
\[
\begin{gathered}
 U_{12}=\{u\in U:u\equiv1\pmod{12}\},\\
 A_{12}=\operatorname{Gal}(L_{\mathrm{rad}}/F_{12})
       =\operatorname{pr}_U^{-1}(U_{12}),\qquad
 J=\overline{[A_{12},A_{12}]} .
\end{gathered}
\]
The letter $q$ continues to index a rational radical; the different
letter $\ell$ will index a coefficient prime of
$\widehat{\mathbb Z}$.  The inverse of $(u,t)$ in
\eqref{eq:c6rc-affine} is $(u^{-1},-u^{-1}t)$, so, using the
commutator convention $[a,b]=aba^{-1}b^{-1}$,
\begin{equation}\label{eq:c6rc-commutator}
 [(u,t),(v,s)]=(1,(1-v)t+(u-1)s).
\end{equation}
Since $U_{12}$ is abelian, $J$ is a closed subgroup of the abelian
group $T_{\mathrm{rad}}$.

\paragraph{Separating coefficient primes without discarding joint information.}
Every closed subgroup of a profinite abelian
$\widehat{\mathbb Z}$-module is stable under
$\widehat{\mathbb Z}$-multiplication.  Indeed, for $z$ in the subgroup
and $a\in\widehat{\mathbb Z}$, approximate $a$ by integers $m$;
the points $mz$ stay in the subgroup and converge to $az$.
For the coefficient idempotent $e_\ell\in\widehat{\mathbb Z}$, let
$J_\ell=e_\ell J$.  Thus $J_\ell$ is actually contained in $J$,
not merely the image of $J$ under an external projection.  If a
family of points $j_\ell\in J_\ell$ is prescribed, its finite partial
sums lie in $J$ and converge in $T_{\mathrm{rad}}$ to the family.
Consequently
\begin{equation}\label{eq:c6rc-coefficient-product}
 J=\prod_\ell J_\ell.
\end{equation}
This eliminates entanglement between coefficient primes.  It does
not by itself eliminate entanglement between the infinitely many
rational-prime coordinates; the argument at two below does that.

For a lift $(u,t)$ and a translation $(1,z)$,
\eqref{eq:c6rc-commutator} gives the translation $(u-1)z$.
If $\ell\geq5$, choose $u_\ell=2$ and $u_p=1$ for every
coefficient prime $p\ne\ell$.  This element lies in $U_{12}$ and
$u-1=e_\ell$.  Since
$2\mathbb Z_\ell=\mathbb Z_\ell$, all simultaneous translations
in $\prod_q\mathbb Z_\ell$ are obtained.  Hence
\[
 J_\ell=\prod_q\mathbb Z_\ell\qquad(\ell\geq5).
\]
For $\ell=3$, choose $u_3=4$ and all other local components one.
This gives $\prod_q3\mathbb Z_3\subset J_3$.
Conversely every $u,v\in U_{12}$ is one modulo three, so
\eqref{eq:c6rc-commutator} lies in that same product.  Therefore
\[
 J_3=\prod_q3\mathbb Z_3.
\]
For $\ell=2$, choosing $u_2=5$ and the other components one gives
\begin{equation}\label{eq:c6rc-eight-lower}
 \prod_q8\mathbb Z_2\subset J_2.
\end{equation}

\paragraph{The quadratic characters on $U_{12}$.}
For $u\in U_{12}$, one has
\begin{equation}\label{eq:c6rc-epsilon-two}
 \frac{u_2-1}{4}\bmod2=\epsilon_2(u),\qquad
 \epsilon_3(u)=0.
\end{equation}
For the first equality, $u_2\equiv1\pmod4$ is either one or five
modulo eight.  Its action on
$\sqrt2=\zeta_8+\zeta_8^{-1}$ has sign $+1$ or $-1$,
respectively.  For the second, $\sqrt3\in F_{12}$.

The family
\begin{equation}\label{eq:c6rc-independent}
             (\epsilon_q|_{U_{12}})_{q\ne3}
\end{equation}
is jointly independent.  To prove this, a nonzero finite
$\mathbb F_2$-linear relation would say that the character of
$\mathbb Q(\sqrt a)$ is trivial on $U_{12}$, where $a$ is a
nonempty positive squarefree product of rational primes other than
three.  The fixed field of $U_{12}$ in $k$ is $F_{12}$, so
$\mathbb Q(\sqrt a)\subset F_{12}$.  But
$F_{12}=\mathbb Q(i,\sqrt3)$ has exactly the three quadratic
subfields with squareclasses $-1,-3,3$.  None has the stated
positive squareclass $a$.  This proves independence for every
finite subfamily.

In particular the evaluation map to any finite product of the
corresponding $\mathbb F_2$ factors is onto: a proper image would
be annihilated by a nonzero linear functional and would give the
forbidden relation.  The image of compact $U_{12}$ in the full
product is closed.  Since its every finite coordinate projection
is onto, it is the full product.  Thus an \emph{arbitrary infinite}
family of values in \eqref{eq:c6rc-independent} can be prescribed
simultaneously.

\paragraph{The exact dyadic subgroup.}
Writing $u_2=1+4a$ and $v_2=1+4b$, and using the parity condition
on $t_q,s_q$ in \eqref{eq:c6rc-affine}, the $q$-coordinate of the
commutator modulo eight is
\begin{equation}\label{eq:c6rc-mod-eight}
 4\bigl(\epsilon_2(u)\epsilon_q(v)
          -\epsilon_2(v)\epsilon_q(u)\bigr).
\end{equation}
It is zero at $q=2$ by cancellation, and at $q=3$ by
\eqref{eq:c6rc-epsilon-two}; elsewhere it is divisible by four.
Every commutator, and hence its closed generated subgroup, satisfies
\[
 J_2\subset (8\mathbb Z_2)_{\{2,3\}}^2
                 \times\prod_{q\ne2,3}4\mathbb Z_2.
\]
For the reverse inclusion, fix $u\in U_{12}$ with
$\epsilon_2(u)=1$.  Given any family
$(b_q)_{q\ne2,3}\in\prod_{q\ne2,3}\mathbb F_2$, the simultaneous
surjectivity just proved supplies $v\in U_{12}$ with
$\epsilon_2(v)=0$ and $\epsilon_q(v)=b_q$ for every $q\ne2,3$.
Choose any affine lifts of $u,v$.  Projecting their commutator by
$e_2$ gives an element of $J_2$ with residues $4b_q$ in all those
coordinates at once, and zero residues at two and three.
Every element of the proposed upper bound differs from such an
element by a point of $\prod_q8\mathbb Z_2$, which already lies in
$J_2$ by \eqref{eq:c6rc-eight-lower}.  Therefore
\begin{equation}\label{eq:c6rc-dyadic}
 J_2=(8\mathbb Z_2)_{\{2,3\}}^2
                  \times\prod_{q\ne2,3}4\mathbb Z_2.
\end{equation}
Together with \eqref{eq:c6rc-coefficient-product}, this proves the
complete simultaneous identity
\begin{equation}\label{eq:c6rc-derived}
 \boxed{\displaystyle
 J=(24\widehat{\mathbb Z})_{\{2,3\}}^2
             \times\prod_{q\ne2,3}12\widehat{\mathbb Z}.}
\end{equation}

\paragraph{Its fixed field and the coordinate action.}
The fixed field of the closed derived subgroup of $A_{12}$ is
the largest abelian extension of $F_{12}$ contained in
$L_{\mathrm{rad}}$.  It is therefore
$L_{\mathrm{rad}}\cap F_{12}^{\mathrm{ab}}$.
Since $J\subset T_{\mathrm{rad}}$, its fixed field contains $k$.
The action on $q^{1/m}$ has exponent $t_q\bmod m$; hence
\eqref{eq:c6rc-derived} identifies that fixed field exactly with
\[
 k(2^{1/24},3^{1/24},q^{1/12}:q\ne2,3).
\]
The positive-root identity
$q^{1/24}=q^{1/8}/q^{1/12}$, together with the converse identities
$q^{1/12}=(q^{1/24})^2$ and
$q^{1/8}=(q^{1/24})^3$, identifies this field with $I$ in
\eqref{eq:c6rc-field}.

Dividing the even translation coordinate by two identifies
$T_{\mathrm{rad}}/J$ with \eqref{eq:c6rc-group}.  This division is
unambiguous because multiplication by two is injective on
$\widehat{\mathbb Z}$.  Finally, direct multiplication gives
\begin{equation}\label{eq:c6rc-conjugation}
 (u,t)(1,z)(u,t)^{-1}=(1,uz).
\end{equation}
Thus conjugation on every displayed finite coordinate has weight
$u$, with no inverse or additional Kummer sign.

\subsubsection{Both exceptional eighth roots in the CM compositum}

Every finite abelian extension $E/\mathbb Q$ has
$EK_j/K_j$ abelian; consequently $k\subset K_j^{\mathrm{ab}}$.
Also $F_{12}/K_j$ is quadratic, so
$F_{12}\subset K_j^{\mathrm{ab}}$, and each
$K_j^{\mathrm{ab}}/F_{12}$ is abelian.  The restriction map for their
compositum embeds its Galois group over $F_{12}$ in a product of
abelian groups.  Hence
\begin{equation}\label{eq:c6rc-upper-field}
        L_{\mathrm{CM}}\subset F_{12}^{\mathrm{ab}}.
\end{equation}

For every rational prime $q$, the field $K_3(q^{1/3})/K_3$ is
cyclic Kummer and $K_4(q^{1/4})/K_4$ is cyclic Kummer.  It follows
that both roots lie in $L_{\mathrm{CM}}$, and
\[
                  q^{1/12}=q^{1/3}/q^{1/4}
                      \in L_{\mathrm{CM}}.
\]
It remains to include the two eighth roots.

\paragraph{The eighth root of two.}
Let $\alpha=2^{1/8}>0$ and $F=\mathbb Q(i,\alpha)$.
Then
\[
                 \zeta_8=\frac{1+i}{\alpha^4}\in F,
\]
so $F$ contains all roots of $X^8-2$ and is its splitting field.
The polynomial is Eisenstein at two; moreover $\mathbb Q(\alpha)$
is real and does not contain $i$.  Therefore
$[F:\mathbb Q]=16$ and $[F:K_4]=8$.
Every automorphism of $F/K_4$ is uniquely indexed by
$a\in\mathbb Z/8$ through
\[
 \sigma_a(\alpha)=\zeta_8^a\alpha,
 \qquad
 \sigma_a(\zeta_8)
  =\frac{1+i}{(\zeta_8^a\alpha)^4}
  =\zeta_8^{1+4a}.
\]
Consequently
\[
          \sigma_a\sigma_b=\sigma_{a+b+4ab}.
\]
This law is commutative.  Indeed the element with index one has
successive powers with indices $1,6,7,4,5,2,3,0$, so the group is
cyclic of order eight.  In particular
\begin{equation}\label{eq:c6rc-root-two}
                         2^{1/8}\in K_4^{\mathrm{ab}}.
\end{equation}

\paragraph{An auxiliary abelian extension over $K_3$.}
Put $v=(2+\sqrt3)^{1/4}>0$ and $F_v=\mathbb Q(i,v)$.
It contains $\sqrt3=v^4-2$, hence $F_{12}$, and all roots
$i^av^{\pm1}$ of $X^8-4X^4+1$.  Therefore $F_v/\mathbb Q$ is
Galois.  An automorphism fixing $K_3=\mathbb Q(i\sqrt3)$ has the
form
\[
 \sigma_{a,\varepsilon}(i)=i^\varepsilon,\qquad
 \sigma_{a,\varepsilon}(v)=i^av^\varepsilon,
 \qquad a\in\mathbb Z/4,\quad\varepsilon\in\{1,-1\}.
\]
Indeed fixing $i\sqrt3$ forces $\sqrt3\mapsto\varepsilon\sqrt3$;
then $v^4\mapsto2+\varepsilon\sqrt3=v^{4\varepsilon}$.
For whichever pairs occur as automorphisms, composition is
\[
 (a,\varepsilon)(b,\eta)
      =(a\eta+\varepsilon b,\varepsilon\eta).
\]
The right side is symmetric in the two pairs.  Thus the whole
Galois group of $F_v/K_3$ is abelian, without any need to assume
that every possible pair occurs.  We have proved
\begin{equation}\label{eq:c6rc-v-abelian}
                             v\in K_3^{\mathrm{ab}}.
\end{equation}

\paragraph{A Gaussian three-torsion ordinate.}
On $E_4:y^2=x^3-x$, choose positive real $x,y$ with
\[
                  x^2=1+\frac{2\sqrt3}{3},\qquad
                  y^2=x^3-x.
\]
We verify directly that $P=(x,y)$ has order three.  The given
$x^2$ satisfies $3x^4-6x^2-1=0$.  The tangent slope
$m=(3x^2-1)/(2y)$ therefore satisfies
\[
 m^2=3x,
\]
because the numerator of $m^2-3x$, after multiplication by
$4y^2$, is $-3x^4+6x^2+1$.  The duplication formulas now give
$x(2P)=m^2-2x=x$ and $y(2P)=m(x-x(2P))-y=-y$.
Thus $2P=-P$; since $y\ne0$, $P$ has order three.

Here the required CM input can be proved at this single finite
level.  The endomorphism
\[
             [i]:(x,y)\longmapsto(-x,iy)
\]
is defined over $K_4$, and it squares to $[-1]$.  On the
two-dimensional $\mathbb F_3$-space $E_4[3]$, the polynomial
$X^2+1$ is irreducible.  The action therefore makes $E_4[3]$ a
one-dimensional vector space over $\mathbb F_9$.  Every element of
$G_{K_4}$ commutes with $[i]$, so its image lies in
$\operatorname{Aut}_{\mathbb F_9}(E_4[3])=\mathbb F_9^{\times}$,
which is abelian.  This proves $K_4(E_4[3])/K_4$ abelian, and in
particular $y\in K_4^{\mathrm{ab}}$.  This finite centralizer proof
is a finite form of the CM argument in Milne (1997),
Remark~12.12 and Proposition~12.13 with its proof, printed p.~119
\cite[Remark~12.12 and Proposition~12.13, p.~119]{C6AMilneMF1997}.
It needs no determination of the complete CM image.

The ordinate satisfies the explicit identity
\[
 y^4=x^2(x^2-1)^2
       =\frac49\sqrt3(2+\sqrt3).
\]
Since $\sqrt{2/3}\in k$ and $v\in K_3^{\mathrm{ab}}$, the positive
element
\begin{equation}\label{eq:c6rc-root-three}
                    z=\frac{y}{\sqrt{2/3}\,v}
\end{equation}
belongs to $L_{\mathrm{CM}}$ and satisfies $z^4=\sqrt3$ and
$z^8=3$.  Positivity gives $z=3^{1/8}$; alternatively any choice
differs by an element of $\mu_8\subset k$.  Thus
$3^{1/8}\in L_{\mathrm{CM}}$.

We have now proved $I\subset L_{\mathrm{CM}}$, while
\eqref{eq:c6rc-upper-field} and the preceding derived-subgroup
calculation give
\[
 I\subset L_{\mathrm{rad}}\cap L_{\mathrm{CM}}
   \subset L_{\mathrm{rad}}\cap F_{12}^{\mathrm{ab}}=I.
\]
This completes every assertion of Theorem~\ref{thm:c6rc-field}.

\subsection{Second proof: two commutators and explicit abelian fields}
\label{subsec:aq-rcm-elementary}
\proofanchor{thm:c6rc-field:proof-elementary}

We retain all defining relations, degrees and generator actions.
This proof uses the classical quadratic-entanglement interface
\cite[Theorem~3.1 and Example~3.4, pp.~47--48]{C5APalenstijn2014},
as proved in Lemma~\ref{lem:aq-joint-rational-kummer}; it does
not require a CM reciprocity theorem.

\subsubsection{The allowed affine Kummer group}

Write \(\mathcal R=\widehat{\mathbb Z}\), \(U=\mathcal R^\times\), and let
\(\mathcal P\) be the rational primes.  For \(u\in U\), define
\(\epsilon_q(u)\in\mathbb F_2\) by
\[
 u(\sqrt q)=(-1)^{\epsilon_q(u)}\sqrt q
 \quad\text{in } k.
\]
Here \(u\) acts through
\(\operatorname{Gal}(k/\mathbb Q)\simeq U\).
The positive-root Kummer coordinate \(t_q=\rho_q(g)\) means
\[
 g(q^{1/n})=\zeta_n^{\,t_q\bmod n}q^{1/n}
 \qquad(n\geq1).
\]
Lemma~\ref{lem:aq-joint-rational-kummer} identifies
\begin{equation}\label{eq:aq-rcm-fresh-3}
 \operatorname{Gal}(L_{\mathrm{rad}}/\mathbb Q)
 =\mathcal A
 :=\{(u,t)\in U\times \mathcal R^{\mathcal P}:
       t_q\bmod2=\epsilon_q(u)\text{ for every }q\},
\end{equation}
with multiplication and inverse
\[
 (u,t)(v,s)=(uv,t+us),\qquad
 (u,t)^{-1}=(u^{-1},-u^{-1}t).
\]
This is an equality with the full parity fiber, not merely a
coordinatewise surjectivity statement.  In particular,
\begin{equation}\label{eq:aq-rcm-fresh-4}
 T_{\mathrm{rad}}:=\operatorname{Gal}(L_{\mathrm{rad}}/k)
   =\{1\}\times\prod_{q\in\mathcal P}2\mathcal R.
\end{equation}
All products in this proof are full profinite products.

Let
\[
 U_{12}=\{u\in U:u\equiv1\pmod {12}\},\qquad
 A_{12}=\{(u,t)\in\mathcal A:u\in U_{12}\}.
\]
Since \(F_{12}=\mathbb Q(\zeta_{12})\), the subgroup \(A_{12}\) is
\(\operatorname{Gal}(L_{\mathrm{rad}}/F_{12})\).
For \(u\in U_{12}\), define
\[
 a(u)=\frac{u-1}{12}\bmod2\in\mathbb F_2.
\]
Division by \(12\) here is defined on the ideal \(12\mathcal R\);
multiplication by \(12\) on \(\mathcal R\) is injective, so it is unambiguous.
Two quadratic-character identities will be used:
\begin{equation}\label{eq:aq-rcm-fresh-5}
 \epsilon_3(u)=0,\qquad \epsilon_2(u)=a(u)
 \quad(u\in U_{12}).
\end{equation}
The first follows from \(\sqrt3\in F_{12}\).  For the second, write
\(\sqrt2=\zeta_8+\zeta_8^{-1}\).  An element \(u\equiv1\pmod4\)
is \(1\) or \(5\) modulo \(8\), and acts on \(\sqrt2\) with
sign \(+1\) or \(-1\), respectively.  Consequently
\[
 \epsilon_2(u)=\frac{u-1}{4}\bmod2
              =\frac{u-1}{12}\bmod2,
\]
because \(3\equiv1\pmod2\).

\subsubsection{The simultaneous closed commutator subgroup}

Use the convention \([g,h]=ghg^{-1}h^{-1}\).  Direct multiplication
in \eqref{eq:aq-rcm-fresh-3} gives
\begin{equation}\label{eq:aq-rcm-fresh-6}
 [(u,t),(v,s)]=(1,(1-v)t+(u-1)s).
\end{equation}
Define the closed subgroup of \(T_{\mathrm{rad}}\)
\begin{equation}\label{eq:aq-rcm-fresh-7}
 J=\{1\}\times
   \left(24\mathcal R\right)_{q=2}\times
   \left(24\mathcal R\right)_{q=3}\times
   \prod_{q\ne2,3}12\mathcal R.
\end{equation}
We prove
\begin{equation}\label{eq:aq-rcm-fresh-8}
 [A_{12},A_{12}]=\overline{[A_{12},A_{12}]}=J.
\end{equation}
The first group denotes the ordinary subgroup generated by
commutators.  In fact every element of \(J\) is a product of at
most two commutators; this will also establish closedness without
an inference from individual coordinate projections.

\paragraph{Upper containment.}
For \(u,v\in U_{12}\), both \(u-1\) and \(v-1\) belong
to \(12\mathcal R\).  Hence every coordinate in \eqref{eq:aq-rcm-fresh-6} belongs to
\(12\mathcal R\).  At \(q=3\), both \(t_3\) and \(s_3\) are even
by \eqref{eq:aq-rcm-fresh-5}, so that coordinate belongs to \(24\mathcal R\).
At \(q=2\), division by \(12\) followed by reduction modulo
\(2\) gives
\[
 -a(v)\epsilon_2(u)+a(u)\epsilon_2(v)
 =-a(v)a(u)+a(u)a(v)=0.
\]
Thus the coordinate at \(2\) also belongs to \(24\mathcal R\).
This proves \(\overline{[A_{12},A_{12}]}\subseteq J\).

\paragraph{A full product contained in the commutator subgroup.}
Choose \(u_*\in U=\prod_\ell\mathbb Z_\ell^\times\) by
\[
 (u_*)_2=5,\qquad (u_*)_3=4,\qquad
 (u_*)_\ell=2\quad(\ell>3).
\]
This is a profinite unit, even though no single rational integer
has been specified.  It belongs to \(U_{12}\), and
\begin{equation}\label{eq:aq-rcm-fresh-9}
 u_*-1=12e\quad\text{for an }e\in \mathcal R^\times,
 \qquad a(u_*)=1.
\end{equation}
Indeed, the components of \(e\) are \(1/3\) at \(2\),
\(1/4\) at \(3\), and \(1/12\) at every \(\ell>3\);
each is a unit in the indicated local ring.
Choose any parity-compatible tuple \(t_*\) and put
\(h_*=(u_*,t_*)\in A_{12}\), using the full image \eqref{eq:aq-rcm-fresh-3}.
For every \(b\in \mathcal R^{\mathcal P}\), \eqref{eq:aq-rcm-fresh-4} gives an element
\((1,2b)\in A_{12}\), and
\[
 [h_*,(1,2b)]=(1,2(u_*-1)b)=(1,24eb).
\]
Multiplication by \(e\) is a homeomorphism of
\(\mathcal R^{\mathcal P}\).  We have therefore proved the simultaneous
inclusion
\begin{equation}\label{eq:aq-rcm-fresh-10}
 V:=\{1\}\times\prod_{q\in\mathcal P}24\mathcal R
       \subseteq[A_{12},A_{12}].
\end{equation}
Every element of this full product is already one commutator.

\paragraph{Independent simultaneous residual characters.}
The quotient \(J/V\) is the full product
\(\prod_{q\ne2,3}\mathbb F_2\), with coordinate
\(d_q/12\bmod2\).  Fix an arbitrary tuple
\(z=(z_q)_{q\ne2,3}\) in this product.
There exists \(v\in U_{12}\) such that
\begin{equation}\label{eq:aq-rcm-fresh-11}
 \epsilon_2(v)=0,
 \qquad \epsilon_q(v)=z_q\quad(q\ne2,3).
\end{equation}
Here is the simultaneous field-theoretic justification.  For a finite
set \(S\subset\mathcal P\setminus\{2,3\}\), the squareclasses
\[
 -1,\ 2,\ 3,\ (q)_{q\in S}
       \quad\text{in }\mathbb Q^\times/\mathbb Q^{\times2}
\]
are independent: the sign detects the exponent of \(-1\), and
the prime valuations detect every other exponent.  Thus
\[
 \operatorname{Gal}\bigl(F_{12}(\sqrt2,\sqrt q:q\in S)/F_{12}\bigr)
       \simeq(\mathbb Z/2\mathbb Z)^{1+|S|}.
\]
The quadratic fields used here all lie in \(k\).
Each prescribed finite sign assignment fixing \(\sqrt2\)
extends to an element of \(\operatorname{Gal}(k/F_{12})=U_{12}\).
The corresponding nonempty closed subsets of the compact group
\(U_{12}\) have the finite intersection property.  This proves
\eqref{eq:aq-rcm-fresh-11} for the entire, possibly infinite, tuple \(z\).
By \eqref{eq:aq-rcm-fresh-5}, \(a(v)=0\).

Choose a tuple \(s\) with \(s_q\bmod2=\epsilon_q(v)\),
and let \(h_v=(v,s)\in A_{12}\).  The commutator \([h_*,h_v]\)
belongs to \(J\), and its image in \(J/V\) is
\[
 \frac{(1-v)(t_*)_q+(u_*-1)s_q}{12}\bmod2
 =-a(v)\epsilon_q(u_*)+a(u_*)\epsilon_q(v)
 =z_q.
\]
Hence \([A_{12},A_{12}]\to J/V\) is surjective as a simultaneous
map onto the whole product.

Now take any \(d\in J\).  Choose the commutator just constructed
with the same image as \(d\) in \(J/V\).  Their quotient lies
in \(V\), and \eqref{eq:aq-rcm-fresh-10} writes that quotient as a single further
commutator.  Therefore \(d\in[A_{12},A_{12}]\).  This proves \eqref{eq:aq-rcm-fresh-8},
including the stated commutator-width bound and closedness.

\subsubsection{The maximal abelian radical extension of \(F_{12}\)}

For a Galois extension \(L/F_{12}\) with group \(A_{12}\), the largest
subextension abelian over \(F_{12}\) is the fixed field of
\(\overline{[A_{12},A_{12}]}\).  Applying this elementary Galois
correspondence and \eqref{eq:aq-rcm-fresh-8} gives
\begin{equation}\label{eq:aq-rcm-fresh-12}
 L_{\mathrm{rad}}\cap F_{12}^{\mathrm{ab}}
       =L_{\mathrm{rad}}^J.
\end{equation}
One can check the field on the right directly.  An element of
\(T_{\mathrm{rad}}\) fixes \(q^{1/12}\) exactly when \(t_q\in12\mathcal R\).
At \(q=2,3\), fixing also \(q^{1/8}\) requires
\[
 t_q\in12\mathcal R\cap8\mathcal R=24\mathcal R.
\]
Therefore
\[
 \operatorname{Gal}(L_{\mathrm{rad}}/I)=J,
\]
so \eqref{eq:aq-rcm-fresh-12} is the stronger equality
\begin{equation}\label{eq:aq-rcm-fresh-13}
 L_{\mathrm{rad}}\cap F_{12}^{\mathrm{ab}}=I.
\end{equation}
No assumption that coordinate projections determine a closed subgroup
is used: the full subgroup was proved in the simultaneous commutator argument, and the fixed
field of the explicit generators is computed here.

Each field \(K_j^{\mathrm{ab}}\) contains \(k\), because
\(k/K_j\) is abelian.  In particular it contains \(F_{12}\), and
\(K_j^{\mathrm{ab}}/F_{12}\) is abelian.  The restriction map
\[
 \operatorname{Gal}(K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}/F_{12})
 \longrightarrow
 \operatorname{Gal}(K_3^{\mathrm{ab}}/F_{12})
 \times\operatorname{Gal}(K_4^{\mathrm{ab}}/F_{12})
\]
is injective.  Its target is abelian, and hence
\(L_{\mathrm{CM}}\subseteq F_{12}^{\mathrm{ab}}\).
Equation \eqref{eq:aq-rcm-fresh-13} now gives
\begin{equation}\label{eq:aq-rcm-fresh-14}
 L_{\mathrm{rad}}\cap L_{\mathrm{CM}}\subseteq I.
\end{equation}

\subsubsection{The ordinary twelfth-root inclusions}

Since \(\mu_3\subset K_3\), the field
\(K_3(q^{1/3})\) is a splitting field of \(X^3-q\) over
\(K_3\) with cyclic Galois group of order dividing \(3\).
Thus \(q^{1/3}\in K_3^{\mathrm{ab}}\).
Likewise, \(\mu_4\subset K_4\) implies
\(q^{1/4}\in K_4^{\mathrm{ab}}\).
The compatible positive roots satisfy
\[
 q^{1/12}=q^{1/3}/q^{1/4}.
\]
Consequently \(k(q^{1/12}:q\in\mathcal P)\subseteq
L_{\mathrm{CM}}\).  The two eighth roots require additional
finite abelian extensions, which are given explicitly next.

\subsubsection{An explicit cyclic octic extension containing \(2^{1/8}\)}

Put \(a=2^{1/8}>0\) and \(M_2=K_4(a)\).
The polynomial \(X^8-2\) is Eisenstein over \(\mathbb Q\),
so \([\mathbb Q(a):\mathbb Q]=8\).
Since \(\mathbb Q(a)\subset\mathbb \mathcal R\), adjoining \(i\)
has degree two.  It follows that
\[
 [M_2:K_4]=8.
\]
The element
\[
 \zeta=\frac{1+i}{a^4}=\frac{1+i}{\sqrt2}
\]
is a primitive eighth root of unity and belongs to \(M_2\).
Thus \(M_2\) contains all roots \(\zeta^j a\) of
\(X^8-2\) and is Galois over \(K_4\).
Its automorphism \(r\) defined by \(r(a)=\zeta a\)
fixes \(i\) and satisfies
\[
 r(\zeta)=-\zeta,\qquad r^2(a)=-ia,\qquad
 r^4(a)=-a,\qquad r^8(a)=a.
\]
Hence \(r\) has order eight.  The group of the degree-eight
extension \(M_2/K_4\) is cyclic, proving
\begin{equation}\label{eq:aq-rcm-fresh-15}
 2^{1/8}\in K_4^{\mathrm{ab}}\subseteq L_{\mathrm{CM}}.
\end{equation}

\subsubsection{An explicit factorization of \(3^{1/8}\)}

Put
\[
 s=\sqrt3>0,\qquad c=3^{1/4}>0,\qquad b=\sqrt2>0,
 \qquad \alpha=3^{1/8}>0,
\]
and introduce the positive real numbers
\begin{equation}\label{eq:aq-rcm-fresh-16}
 \delta=(2+s)^{1/4},\qquad \gamma=\alpha\delta.
\end{equation}
We prove \(\delta\in K_3^{\mathrm{ab}}\) and
\(\gamma\in K_4^{\mathrm{ab}}\).  Their quotient will give
the required exceptional root.

\paragraph{The auxiliary extension over \(K_3\).}
Let \(B=K_3(\delta)\).  From
\(s=\delta^4-2\) and \(i=\sqrt{-3}/s\), it follows
that \(F_{12}=K_3(i)\subset B\), so \(B=F_{12}(\delta)\).
The identity
\[
 \delta^2=\sqrt{2+s}=\frac{s+1}{b}
\]
holds with the stated positive roots: its square is
\((s+1)^2/2=2+s\).
The biquadratic field \(F_{12}/\mathbb Q\) has exactly the
three quadratic subfields \(\mathbb Q(i)\),
\(\mathbb Q(\sqrt{-3})\), and \(\mathbb Q(s)\).
In particular \(b\notin F_{12}\), and therefore
\(\delta^2\notin F_{12}\).

Because \(i\in F_{12}\), the field \(F_{12}(\delta)\) is the
splitting field of \(X^4-(2+s)\), and its Galois group
injects into \(\mu_4\) by its action on \(\delta\).
Its degree is thus \(1,2\), or \(4\).  A degree at most
two would imply \(\delta^2\in F_{12}\), because the unique
subgroup of order two in \(\mu_4\) is \(\{1,-1\}\).
Consequently
\[
 [B:F_{12}]=4,\qquad [B:K_3]=8.
\]

The automorphism \(a_3\) of \(B/F_{12}\) sends
\(\delta\mapsto i\delta\) and has order four.
The nonidentity element of \(\operatorname{Gal}(F_{12}/K_3)\)
sends \(s\mapsto-s\) and \(i\mapsto-i\).
Since \((2+s)(2-s)=1\), it extends to an automorphism
\(b_3\) of \(B\) defined by
\[
 b_3(\delta)=\delta^{-1},\qquad b_3(s)=-s,
 \qquad b_3(i)=-i.
\]
This is a well-defined extension: the image of \(\delta\)
is a root of the transformed degree-four minimal polynomial,
and lies in \(B\).  It fixes \(is=\sqrt{-3}\),
has order two, and commutes with \(a_3\), since
\[
 a_3b_3(\delta)=-i\delta^{-1}
                  =b_3a_3(\delta).
\]
They also commute on \(F_{12}\).  The four powers of \(a_3\)
and their products with \(b_3\) are eight distinct
\(K_3\)-automorphisms, the full degree of \(B/K_3\).
Therefore
\begin{equation}\label{eq:aq-rcm-fresh-17}
 \operatorname{Gal}(B/K_3)\simeq C_4\times C_2,
 \qquad \delta\in K_3^{\mathrm{ab}}.
\end{equation}

\paragraph{The auxiliary extension over \(K_4\).}
Let \(E=K_4(c,b)\) and \(M=E(\gamma)\).
The polynomial \(X^4-3\) is Eisenstein over \(\mathbb Q\).
By the same Eisenstein and reality argument, reality gives \([K_4(c):K_4]=4\), and
\(K_4(c)/K_4\) is cyclic because \(i\in K_4\).
Its unique quadratic subfield is \(K_4(s)=F_{12}\).
The field \(K_4(b)\) differs from \(F_{12}\), so
\(b\notin K_4(c)\).  Thus
\[
 [E:K_4]=8,\qquad
 \operatorname{Gal}(E/K_4)=\langle\sigma_0\rangle
                                  \times\langle\tau_0\rangle
                              \simeq C_4\times C_2,
\]
where
\[
 \sigma_0(c)=ic,\quad\sigma_0(b)=b,
 \qquad \tau_0(c)=c,\quad\tau_0(b)=-b.
\]
All these automorphisms fix \(i\), and \(s=c^2\).
From \eqref{eq:aq-rcm-fresh-16} we obtain the exact quadratic equation
\begin{equation}\label{eq:aq-rcm-fresh-18}
 \gamma^2=d:=\frac{c(s+1)}b\in E.
\end{equation}
It is not a square in \(E\).  Indeed \(\tau_0(d)=-d\).
If \(d=w^2\) with \(w\in E\), then
\(\tau_0(w)=\pm iw\), and since \(\tau_0\) fixes
\(i\), applying \(\tau_0\) again would give
\(w=-w\), impossible in characteristic zero.
Hence
\begin{equation}\label{eq:aq-rcm-fresh-19}
 [M:E]=2,\qquad [M:K_4]=16.
\end{equation}

Define
\[
 m=\frac{(1-i)(s-1)}2\in E.
\]
The automorphisms \(\sigma_0,\tau_0\) extend to
automorphisms \(\sigma,\tau\) of \(M\) by
\begin{equation}\label{eq:aq-rcm-fresh-20}
 \sigma(\gamma)=m\gamma,
 \qquad \tau(\gamma)=i\gamma.
\end{equation}
For clarity, the first formula can also be written
\(\sigma(\gamma)=\zeta_8^{-1}c/\gamma\), where
\(\zeta_8=(1+i)/b\).  The polynomial form in \eqref{eq:aq-rcm-fresh-20}
is convenient for exact verification.

To check that these are well-defined extensions, compute
\[
 \sigma_0(d)=\frac{ic(1-s)}b,
 \qquad
 m^2d=\frac{ic(1-s)}b=\sigma_0(d),
 \qquad (i\gamma)^2=-d=\tau_0(d).
\]
Thus the proposed images satisfy the transformed irreducible
quadratic equation of \(\gamma\).  They give embeddings
\(M\longrightarrow M\), hence automorphisms of the finite
extension.

The lifts commute.  They commute on \(E\), and
\(\tau(m)=m\), so
\[
 \sigma\tau(\gamma)=im\gamma
                      =\tau\sigma(\gamma).
\]
Furthermore,
\[
 \sigma(m)m
  =\frac{(1-i)^2(-s-1)(s-1)}4=i,
\]
giving
\begin{equation}\label{eq:aq-rcm-fresh-21}
 \sigma^2(\gamma)=i\gamma,\qquad
 \sigma^4(\gamma)=-\gamma,\qquad
 \sigma^8=1,\qquad \tau^2=\sigma^4.
\end{equation}
The last equality holds on \(E\) as well, since both sides
are the identity there.  Thus \(\sigma\) has exact order
eight, \(\tau\) has exact order four, and
\(\sigma^4\) is the nonidentity automorphism of \(M/E\).
The subgroup generated by these commuting lifts maps onto the
order-eight group \(\operatorname{Gal}(E/K_4)\) and contains
the full order-two kernel over \(E\).  It therefore has
order sixteen, equal to \eqref{eq:aq-rcm-fresh-19}.  The extension is Galois and
abelian.  More explicitly, \(\tau\sigma^{-2}\) is an
involution independent of \(\sigma\), so
\begin{equation}\label{eq:aq-rcm-fresh-22}
 \operatorname{Gal}(M/K_4)\simeq C_8\times C_2,
 \qquad \gamma\in K_4^{\mathrm{ab}}.
\end{equation}

Equations \eqref{eq:aq-rcm-fresh-16}, \eqref{eq:aq-rcm-fresh-17}, and \eqref{eq:aq-rcm-fresh-22} now give
\begin{equation}\label{eq:aq-rcm-fresh-23}
 3^{1/8}=\gamma/\delta
     \in K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}.
\end{equation}
This inclusion uses the compositum: neither a claim that the
positive eighth root already lies in one chosen CM abelian closure,
nor a numerical identification of division points, has been made.

\subsubsection{Conclusion and the full profinite Galois group}

The three preceding radical constructions show \(I\subseteq L_{\mathrm{CM}}\), and
its displayed generators give \(I\subseteq L_{\mathrm{rad}}\).
Together with \eqref{eq:aq-rcm-fresh-14}, this proves \eqref{eq:c6rc-field}.
Using \eqref{eq:aq-rcm-fresh-4}, \eqref{eq:aq-rcm-fresh-7}, and Galois correspondence,
\[
 \operatorname{Gal}(I/k)
   =T_{\mathrm{rad}}/J
   \simeq
    (2\mathcal R/24\mathcal R)_{q=2}\times(2\mathcal R/24\mathcal R)_{q=3}
      \times\prod_{q\ne2,3}2\mathcal R/12\mathcal R.
\]
Division by two identifies this with \eqref{eq:c6rc-group}, using exactly
the coordinates claimed there.  The isomorphism is topological:
the quotient of the compact product by the displayed closed
product subgroup maps continuously and bijectively to the product
of its finite coordinate quotients, hence homeomorphically.

The proof in fact establishes both equalities
\[
 \boxed{\ L_{\mathrm{rad}}\cap L_{\mathrm{CM}}
       =L_{\mathrm{rad}}\cap F_{12}^{\mathrm{ab}}=I\ }.
\]
The stronger middle equality is a proved consequence of the
simultaneous commutator computation, not an additional input.

\begin{corollary}[Closed commutator subgroup of width at most two]
\label{cor:aq-rcm-commutator-width}
For \(A_{12}=\operatorname{Gal}(L_{\mathrm{rad}}/F_{12})\),
the ordinary derived subgroup is closed and equals
\[
 [A_{12},A_{12}]
  =(24\widehat{\mathbb Z})_{\{2,3\}}^2
        \times\prod_{q\ne2,3}12\widehat{\mathbb Z}.
\]
Every element of this group is a product of at most two commutators.
\end{corollary}
\begin{proof}
The upper inclusion is the integral commutator calculation in
\eqref{eq:aq-rcm-fresh-6}. The global unit
\(u_*-1=12e\) gives every element of
\(\prod_q24\widehat{\mathbb Z}\) as one mixed commutator.
For an arbitrary element of the displayed group, prescribe its full
residual tuple modulo that product. The simultaneous quadratic-sign
construction in \eqref{eq:aq-rcm-fresh-11} gives one commutator with
that residual tuple. Subtracting it leaves the mixed commutator
just described. Thus every element is a product of two, and the
ordinary derived subgroup equals the explicitly closed product.
\end{proof}

\subsection{The relation between the two exceptional-root constructions}

The following identification was obtained by comparing the two
completed derivations. It does not enter the separate derivation
of either main proof.

\begin{proposition}[The elementary auxiliary field and Gaussian three-torsion]
\label{prop:aq-rcm-auxiliary-torsion}
Put \(c=3^{1/4}\), \(b=\sqrt2\),
\(\gamma=3^{1/8}(2+\sqrt3)^{1/4}\), and
\(M=K_4(c,b,\gamma)\). For \(E_4:y^2=x^3-x\), one has
\[
 M=K_4(E_4[3],\sqrt2),\qquad
 [K_4(E_4[3]):K_4]=8,
 \qquad \operatorname{Gal}(K_4(E_4[3])/K_4)\simeq C_8.
\]
Moreover \(\sqrt2\notin K_4(E_4[3])\), and the kernel of
restriction from \(\operatorname{Gal}(M/K_4)\) to that cyclic
octic quotient is generated by \(\tau\sigma^2\), in the
notation of \eqref{eq:aq-rcm-fresh-20}.
\end{proposition}
\begin{proof}
\proofanchor{prop:aq-rcm-auxiliary-torsion:proof}
Use the notation of the elementary proof
\[
 s=\sqrt3,\quad c=3^{1/4},\quad b=\sqrt2,\quad
 \gamma=3^{1/8}(2+\sqrt3)^{1/4},\quad
 M=K_4(c,b,\gamma).
\]
For the positive point \(P=(x,y)\) used in the first proof,
one has
\begin{equation*}
 x=\frac{s+1}{bc},\qquad y=\frac b s\gamma.
\end{equation*}
Indeed,
\[
 \left(\frac{s+1}{bc}\right)^2
   =\frac{(s+1)^2}{2s}=1+\frac{2s}{3},
\]
and the fixed equation \(\gamma^2=c(s+1)/b\) gives
\[
 \left(\frac b s\gamma\right)^2
   =\frac{2c(s+1)}{3b}
   =\frac{s+1}{bc}\left(\frac{2s}{3}\right)
   =x^3-x.
\]
All quantities are positive, so there is no residual choice of sign.
Conversely,
\[
 s=\frac32(x^2-1),\qquad
 c=\frac{s+1}{bx},\qquad
 \gamma=\frac s b y.
\]
It follows that
\begin{equation*}
                 M=K_4(x,y,b).
\end{equation*}

Let \(N=K_4(E_4[3])\).  The nonzero point \(P\) generates
\(E_4[3]\) as a one-dimensional \(\mathbb F_9\)-space.
Equivalently, \(P,[i]P\) are an \(\mathbb F_3\)-basis.
The endomorphism and group law are defined over \(K_4\), so all
three-torsion coordinates belong to \(K_4(x,y)\).  The reverse
inclusion is immediate, and hence
\[
 N=K_4(x,y),\qquad \boxed{\ M=N(\sqrt2)\ }.
\]
The finite centralizer argument gives \([N:K_4]\le8\).
The elementary proof gives \([M:K_4]=16\), while \([M:N]\le2\).
Therefore
\[
 [N:K_4]=8,\qquad [M:N]=2,
 \qquad \operatorname{Gal}(N/K_4)\simeq\mathbb F_9^\times\simeq C_8.
\]
In particular \(\sqrt2\notin N\).

The explicit automorphisms identify this subfield explicitly.
They satisfy
\[
 \sigma^2(P)=[i]P,\qquad \tau(P)=[-i]P.
\]
Thus \(\tau\sigma^2\) fixes \(N\) and changes the sign of
\(b\); it is precisely the nonidentity element of
\(\operatorname{Gal}(M/N)\).
The restriction of \(\sigma\) generates the cyclic octic
group on \(N\), since \(\sigma^4(P)=-P\ne P\).
This identifies concretely how the elementary field construction
contains the finite Gaussian torsion construction.

\end{proof}

\subsection{The common CM field and arithmetic fiber products}

The underlying intersection of the two maximal abelian CM fields
can also be established arithmetically, independently of any
identification of frame representations.

\begin{proposition}[Arithmetic CM intersection]
\label{prop:c6rc-cm-intersection}
With $\alpha_3=3^{1/4}>0$, one has
\[
             K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}=k(\alpha_3).
\]
\end{proposition}

\begin{proof}
Let $L=K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}$ and
$B=\operatorname{Gal}(L/\mathbb Q)$.  It contains $k$, and the two
distinct index-two subgroups
$B_j=\operatorname{Gal}(L/K_j)$ are abelian.
Their intersection $Z$ is central: every element of $Z$ commutes
with both $B_3$ and $B_4$, and these two subgroups generate $B$.
Choose $a\in B_3\setminus Z$ and $b\in B_4\setminus Z$.
Then $B/Z$ has order four, $B=\langle Z,a,b\rangle$,
$a^2,b^2\in Z$, and the derived subgroup is generated by the
central commutator $[a,b]$.  The class-two commutator identity
$[a^2,b]=[a,b]^2$ shows that it has order at most two.
The maximal abelian subextension of $L/\mathbb Q$ is exactly $k$:
it contains $k$, and any abelian extension of $\mathbb Q$ lies in
$k$ by definition.  Hence $[L:k]\leq2$.

Let $F=\mathbb Q(i,\alpha_3)$, the splitting field of $X^4-3$.
Eisenstein and reality give $[F:\mathbb Q]=8$.  If
$r(\alpha_3)=i\alpha_3$, $r(i)=i$, and $c$ is complex conjugation,
then $r^4=c^2=1$ and $crc=r^{-1}$; these generate its dihedral
Galois group.  The subgroup over $K_4$ is $\langle r\rangle$ and
is cyclic.  Since $\sqrt{-3}=i\alpha_3^2$, the subgroup over
$K_3$ is $\langle r^2,rc\rangle$ and is a four-group.
Thus $F$ is abelian over both $K_j$, and
$\alpha_3\in L$.
But $\mathbb Q(\alpha_3)$ is real and omits the nonreal conjugates
of its irreducible polynomial; it is not Galois and therefore
cannot be a subfield of an abelian extension of $\mathbb Q$.
So $\alpha_3\notin k$, whereas $\alpha_3^2=\sqrt3\in k$.
It follows that $[k(\alpha_3):k]=2$, proving equality.
\end{proof}

The field equality will also identify the common quotient of the
normalized CM representations when their image theorem is established.

\begin{lemma}[Actual arithmetic fiber product]
\label{lem:c6rc-arithmetic-fibre}
For Galois extensions $L_1,L_2$ of $\mathbb Q$ in the fixed
algebraic closure, the image of their joint restriction map is
\[
 \operatorname{Gal}(L_1L_2/\mathbb Q)
 \simeq
 \operatorname{Gal}(L_1/\mathbb Q)
 \mathop{\times}_{\operatorname{Gal}(L_1\cap L_2/\mathbb Q)}
 \operatorname{Gal}(L_2/\mathbb Q).
\]
This is a simultaneous statement for infinite extensions as well.
\end{lemma}

\begin{proof}
In $G_{\mathbb Q}$ let $P_j=G_{L_j}$.  These are closed normal
subgroups.  Their product $P_1P_2$ is a subgroup and is compact,
hence closed, and its fixed field is $L_1\cap L_2$.
The kernel of the joint map is $P_1\cap P_2$.
If $xP_1$ and $yP_2$ have equal images modulo $P_1P_2$, write
$x^{-1}y=p_1p_2$.  Then
$xp_1=yp_2^{-1}$ gives a common lift with the required two
images.  This proves surjectivity onto the stated fiber product.
All groups are profinite; the resulting continuous bijection
from a compact group to a Hausdorff group is a topological
isomorphism.
\end{proof}

Applying this first to $K_3^{\mathrm{ab}},K_4^{\mathrm{ab}}$ gives
the actual paired arithmetic CM image over their intersection
$k(3^{1/4})$.  Applying it to
$L_{\mathrm{rad}},L_{\mathrm{CM}}$ and
Theorem~\ref{thm:c6rc-field} gives
\begin{equation}\label{eq:c6rc-arithmetic-joint}
 \operatorname{Gal}(L_{\mathrm{rad}}L_{\mathrm{CM}}/\mathbb Q)
  \simeq A_{\mathrm{rad}}
       \mathop{\times}_{A_I} A_{\mathrm{CM}},\qquad
 A_I=\operatorname{Gal}(I/\mathbb Q),\quad
 A_{\mathrm{CM}}=\operatorname{Gal}(L_{\mathrm{CM}}/\mathbb Q).
\end{equation}
These are statements about actual Galois restriction maps.  Neither
constructs a homomorphism from full GT into $A_{\mathrm{CM}}$.

\subsection{The comparison of two specified quotient maps}

\begin{lemma}[Comparison of two specified maps]
\label{lem:c6rc-abstract-defect}
Let $X$ be a profinite group and $X_0$ a closed subgroup.  Let
\[
       1\longrightarrow C\longrightarrow A
         \xrightarrow{p} U\longrightarrow1
\]
be an exact sequence of profinite groups with $C$ abelian.
Let $a,b:X\to A$ be specified continuous homomorphisms satisfying
$pa=pb=\lambda$ and $a|_{X_0}=b|_{X_0}$.  Conjugation in $A$
induces a well-defined $U$-action on $C$.
Then
\[
                   d(x)=a(x)b(x)^{-1}\in C
\]
is continuous, is zero on $X_0$, and obeys the additive crossed law
\begin{equation}\label{eq:c6rc-abstract-crossed}
                d(xy)=d(x)+\lambda(x)\cdot d(y).
\end{equation}
In particular, on $X_1=\ker\lambda$ it is a homomorphism.
If $U=\widehat{\mathbb Z}^{\times}$, $C$ has the coordinates in
\eqref{eq:c6rc-group}, and the
$U$-action is the scalar cyclotomic action, then
\[
 d_q(xy)=d_q(x)+\lambda(x)d_q(y)\pmod{n_q},\qquad
 d_q(x)=a_q(x)-b_q(x)\quad(x\in X_1).
\]

Suppose in addition that $A_1,A_2$ are profinite groups and that
there are specified continuous homomorphisms $r_j:X\to A_j$ and
continuous homomorphisms $\pi_j:A_j\to A$ with
$a=\pi_1r_1$, $b=\pi_2r_2$, and that
\[
                (r_1,r_2)(X_0)=A_1\times_A A_2.
\]
Then the following are equivalent:
\begin{enumerate}
\item $d=0$ on $X$;
\item $(r_1,r_2)(X)=(r_1,r_2)(X_0)$;
\item $X=(\ker r_1\cap\ker r_2)X_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The equality of the two projections to $U$ places $ab^{-1}$ in
$C$.  Since $C$ is abelian, two lifts of an element of $U$ induce
the same conjugation action on $C$.  To fix the product order
explicitly, use $a(x)=d(x)b(x)$ to calculate
\begin{align*}
 d(xy)
  &=a(x)a(y)b(y)^{-1}b(x)^{-1}\\
  &=d(x)b(x)d(y)b(x)^{-1}.
\end{align*}
This is \eqref{eq:c6rc-abstract-crossed} after writing the abelian
group $C$ additively.  It is the action of $\lambda(x)$, not
$\lambda(x)^{-1}$.  Continuity and $d|_{X_0}=0$ follow directly.
On $X_1$ both $a(x)$ and $b(x)$ lie in $C$, giving the coordinate
difference and the homomorphism assertion.

The joint image of $X$ contains the joint image of $X_0$.
It is contained in $A_1\times_A A_2$ exactly when
$\pi_1r_1=\pi_2r_2$, namely when $d=0$.
Under the displayed hypothesis about $X_0$, this proves the
equivalence of the first two conditions.
Equality of the two joint images means precisely that for every
$x\in X$ there is $h\in X_0$ with
$r_j(x)=r_j(h)$ for both $j$, or equivalently
$xh^{-1}\in\ker r_1\cap\ker r_2$.  This proves the final
equivalence.  The kernel is closed normal and its product with
$X_0$ is compact, so no additional topological closure is missing.
\end{proof}

The group in \eqref{eq:c6rc-group} has exponent twelve.  Its primary
coordinates consist of one $\mathbb Z/3$ for every rational prime,
one $\mathbb Z/4$ at each of two and three, and one
$\mathbb Z/2$ for every other rational prime.  This decomposition
describes the possible values of the abstract defect; it is no
vanishing theorem.

\subsection{A quadratic--quartic common-field bound}

The following elementary Galois argument extends the class-two
calculation in Proposition~\ref{prop:c6rc-cm-intersection} to a
quadratic field and an independent cyclic quartic field. It is \cite[Lemma~25.2]{C5AArithmeticQuotient2026}.
All fields are inside the same algebraic closure of \(\mathbb Q\),
and \(K^{\rm ab}\) means the maximal abelian extension of \(K\)
there.

\begin{lemma}[Quadratic--quartic common abelian closures]
\label{lem-aq-fifth-cm-common-bound}
Put \(k=\mathbb Q^{\rm ab}\). If \(K/\mathbb Q\) is quadratic
and \(F/\mathbb Q\) is cyclic quartic, with
\(K\cap F=\mathbb Q\), then
\[
                  [K^{\rm ab}\cap F^{\rm ab}:k]\leq2.
\]
In particular, for \(K_4=\mathbb Q(i)\) and
\(K_5=\mathbb Q(\zeta_5)\), and the positive fourth root,
\begin{equation}\label{eq-aq-fifth-cm-gaussian-upper}
                K_4^{\rm ab}\cap K_5^{\rm ab}=k(5^{1/4}).
\end{equation}
\end{lemma}

\begin{proof}
\proofanchor{lem-aq-fifth-cm-common-bound:proof}
Let \(E=K^{\rm ab}\cap F^{\rm ab}\).
Both maximal abelian closures are Galois over \(\mathbb Q\):
an automorphism of the algebraic closure preserves \(K\), or
\(F\), and takes an abelian extension of that field to another.
They contain \(k\), since a compositum with an abelian extension
of \(\mathbb Q\) is abelian over either base field. Thus \(E\)
is Galois over \(\mathbb Q\), contains \(k\), and contains \(KF\).
In the profinite group \(\mathcal G=\operatorname{Gal}(E/\mathbb Q)\),
put
\[
 A=\operatorname{Gal}(E/K),\qquad
 B=\operatorname{Gal}(E/F),\qquad
 Z=A\cap B=\operatorname{Gal}(E/KF).
\]
The groups \(A,B\) are abelian, open and normal. Their product
is a closed subgroup: it is the image of the compact space
\(A\times B\) under multiplication. Its fixed field is
\(K\cap F=\mathbb Q\), so \(AB=\mathcal G\).
Every element of \(Z\) commutes with \(A\) and \(B\);
hence \(Z\) is central in \(\mathcal G\).
Restriction identifies
\[
                  \mathcal G/Z\simeq C_2\times C_4.
\]
Choose \(a\in A\) whose image generates the \(C_4\) factor
and \(b\in B\) whose image generates the \(C_2\) factor.
Every element of \(\mathcal G\) is \(za^i b^j\), with
\(z\in Z\), \(0\leq i<4\), \(0\leq j<2\).
In particular \(a^4,b^2\in Z\).

Since \(\mathcal G/Z\) is abelian, all commutators lie in
the central group \(Z\). With the convention
\([x,y]=xyx^{-1}y^{-1}\), set \(c=[a,b]\).
The class-two commutator identities give
\[
 [a,b]^2=[a,b^2]=1,\qquad
 [za^i b^j,z'a^{i'}b^{j'}]=c^{\,ij'-i'j}.
\]
Thus the closed derived subgroup is precisely
\(\langle c\rangle\), a group of order at most two.
There is no topological generation gap: every commutator
belongs to this finite, hence closed, subgroup and \(c\)
itself is a commutator.
The fixed field of the closed derived subgroup is the
maximal abelian subextension of \(E/\mathbb Q\).
It is exactly \(k\): this field is contained in \(E\),
and every abelian extension of \(\mathbb Q\) lies in \(k\).
It follows that \(\operatorname{Gal}(E/k)=\langle c\rangle\),
which proves the bound for the complete infinite extensions.

For the asserted specialization, the cyclic quartic field
\(\mathbb Q(\zeta_5)\) has unique quadratic subfield
\(\mathbb Q(\sqrt5)\), which is real. Hence its intersection
with \(\mathbb Q(i)\) is \(\mathbb Q\).
Write \(\alpha=5^{1/4}>0\).
The field \(K_4(\alpha)\) contains all four roots
\(\alpha,i\alpha,-\alpha,-i\alpha\); its Galois group
over \(K_4\) embeds in the cyclic group of fourth roots
of unity. It is therefore abelian.
Also \(\alpha^2=\sqrt5\in K_5\), so
\(K_5(\alpha)/K_5\) has degree at most two and is abelian.
Consequently \(k(\alpha)\subset K_4^{\rm ab}\cap K_5^{\rm ab}\).

The polynomial \(X^4-5\) is Eisenstein at five, while
\(\mathbb Q(\alpha)\subset\mathbb R\) does not contain its
nonreal conjugate \(i\alpha\). Thus
\(\mathbb Q(\alpha)/\mathbb Q\) is not Galois.
Every finite subfield of the abelian extension
\(k/\mathbb Q\) is Galois, so \(\alpha\notin k\).
Since \(\alpha^2\in k\), this proves \([k(\alpha):k]=2\).
The upper bound now gives
\eqref{eq-aq-fifth-cm-gaussian-upper}.
\end{proof}
\space
\section{The complete paired CM image and its arithmetic quotient}
\label{sec:c6cm-main}
\label{sec:aq-cm-frame-quotient}

The two corrected frames realize an arithmetic quotient of full profinite
Grothendieck--Teichm\"uller theory. Their simultaneous image has one common
quadratic character, determined by the intersection of the two maximal
abelian CM fields. We compute the full division fields, their actual
integral Tate images, the signed comparison with the prescribed frames,
and the resulting quotient of the full group.

The first follows the CM argument of \cite[\S16]{C5AArithmeticQuotient2026}: the primary-unit, local-ratio, division-field and signed-path methods, with the simultaneous and integral arguments written out. The second proof uses the explicit curves, ray-class theory, and the earlier frame and division-field derivations. The two proofs share those earlier results.

\subsection{Groups, matrices, and the quotient}

Let $G$ be full profinite GT, $H$ its actual arithmetic image, and
\[
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad
 H^{\mathrm{cyc}}=H\cap M.
\]
The positive rational Kummer convention is used.  The established
simultaneous Kummer quotient gives
$M=NH^{\mathrm{cyc}}$, $\lambda(H)=\widehat{\mathbb Z}^{\times}$,
and $\rho_2(M)\subset2\widehat{\mathbb Z}$.
We distinguish the actual Galois group $G_k$ of
$k=\mathbb Q^{\mathrm{ab}}$ from its image $H^{\mathrm{cyc}}$.
Arithmetic Tate representations are initially taken on $G_k$;
their descent to $H^{\mathrm{cyc}}$ will follow from exact signed
comparison, without a separate faithfulness assumption.

Use the signed braid representation
$\widetilde q:\widehat B_3\to\operatorname{SL}_2(\widehat{\mathbb Z})$
with $\widetilde q(u)=U$, $\widetilde q(v)=L$, and
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
In $\widehat B_3$ put $c=(uv)^3$, $s_s=uvu$, $r_s=uv$;
write $s,r$ for their images in
\[
 \Gamma=\widehat B_3/\overline{\langle c\rangle}
       =C_2\amalg C_3.
\]
The pure subgroup $F=\ker(\Gamma\to S_3)$ is the free profinite
group on $x=u^2,y=v^2$.  Its fixed word lift is the subgroup
generated by these squares in $\widehat B_3$.  Write $q$ for the
restriction of the signed representation to this lift.
The established pure frames satisfy
\[
 \Phi_g(s)=\beta_gs\beta_g^{-1}\quad(g\in G),\qquad
 \Phi_g(r)=A_grA_g^{-1}\quad(g\in M).
\]
The fixed frame-coordinate calculation gives
\begin{equation}\label{eq:c6cm-frame-data}
 \beta_{gh}=\Phi_g(\beta_h)\beta_g,\qquad
 A_{gh}=\Phi_g(A_h)A_g,\qquad
 [\beta_g]=(-\rho_2(g),-\rho_2(g)),\qquad A_g\in F'\ (g\in M).
\end{equation}
Here the first identity is valid on all $G$, the second on $M$.
The abelianization identity is precisely the modular frame
normalization and its identification with the Schreier coordinate
in Proposition~\ref{prop:h17-frame-normalization},
Corollary~\ref{cor:h17-schreier-frame-under-IV}, and
\eqref{eq:iv-frame-coboundary}.  The pure cubic assertion and its
cocycle are already proved in Section~\ref{sec:aq-cubic-integral-global-comparison}.  All these maps are continuous:
pure conjugation identifies a compact group with its closed orbit,
and the centralizers of $s,r$ meet $F$ trivially.

Put $O_3=\mathbb Z[\omega]$, $\omega^2+\omega+1=0$, and
$O_4=\mathbb Z[i]$.  Their matrix embeddings send $\omega$ to $R$
and $i$ to $S$.  A bar denotes quadratic conjugation.  Set
\[
 K_3=\mathbb Q(\sqrt{-3}),\quad K_4=\mathbb Q(i),\quad
 \widehat O_j=O_j\otimes\widehat{\mathbb Z},
\]
\begin{equation}\label{eq:c6cm-targets}
 N_j=\{z\in\widehat O_j^{\times}:z\bar z=1\},\qquad
 N_j(4)=\{z\in N_j:z_2\equiv1\pmod{4O_{j,2}}\}.
\end{equation}
Only the coefficient-two component is constrained by the notation
$N_j(4)$.  With $\pi_3=\sqrt{-3}$, define
\begin{equation}\label{eq:c6cm-parities}
 \begin{gathered}
 (-1)^{\epsilon_3(t)}=t_3\bmod\pi_3,\qquad
 w_3\bmod3=S^a\Longrightarrow\epsilon_4(w)=a\bmod2,\\
 \mathcal E=\{(t,w)\in N_3(4)\times N_4(4):
                                      \epsilon_3(t)=\epsilon_4(w)\}.
 \end{gathered}
\end{equation}
The first residue belongs to $\mathbb F_3^{\times}=\{1,-1\}$.
The second lies in the norm-one group of $\mathbb F_9^{\times}$,
which is the cyclic group $\langle S\rangle$ of order four.
The parities are continuous surjective homomorphisms; an element
supported at coefficient three realizes either prescribed residue.

For $E_3:y^2=x^3+1$ and $E_4:y^2=x^3-x$, let $\varrho_j$ denote
the actual adelic Tate representations in the integral transported
markings specified below.  Put $\alpha=3^{1/4}>0$ and
\[
 \kappa(\sigma)=\frac{\sigma(\alpha)}\alpha
   =\frac{\sigma((3/4)^{1/4})}{(3/4)^{1/4}}
   =(-1)^{\rho_{3,2}(\sigma)/2}\qquad(\sigma\in G_k),
 \qquad \varrho_3^\circ=\kappa\varrho_3.
\]
The equality of the two root ratios uses $\sqrt2\in k$, and the
last equality uses the compatible positive roots.  The scalar
$\kappa$ is one diagonal sign across all coefficient primes.

The corrected matrices used throughout are
\[
 D_g=\begin{pmatrix}\lambda_g&8\rho_2(g)\\0&1\end{pmatrix},\qquad
 T_g=q(A_g)^{-1}D_g,\quad W_g=q(\beta_g)^{-1}D_g\quad(g\in M).
\]
The formula for $D_g$ holds on all of $G$; its existence and this explicit
normalization are proved in Lemma~\ref{lem:aq-cm-explicit-intertwiner}.
The targets and continuity of the corrected frames are proved in
Lemma~\ref{lem:aq-cm-corrected-frames}.

\begin{theorem}[The paired CM quotient]
\label{thm:c6cm-complete}
\label{thm:aq-cm-frame-elimination}
The full and arithmetic paired images agree:
\begin{equation}\label{eq:c6cm-full-image}
                      (T,W)(M)=(T,W)(H^{\mathrm{cyc}})=\mathcal E.
\end{equation}
Consequently the closed normal subgroup
\[
 C_{\mathrm{CM}}
   =\ker\bigl((T,W):M\to N_3(4)\times N_4(4)\bigr)
\]
satisfies
\begin{equation}\label{eq:c6cm-quotient}
 G=C_{\mathrm{CM}}H,\qquad
 C_{\mathrm{CM}}\cap H=\iota(G_{K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}}),\qquad
 G/C_{\mathrm{CM}}\simeq
       \operatorname{Gal}(K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}/\mathbb Q).
\end{equation}
The isomorphism is the one induced by actual arithmetic restriction
on $H$.  Every continuous abelian character of $G$ that vanishes on
$H$ and whose restriction to $M$ factors through $(T,W)$ is zero.
\end{theorem}
\sourcecredit{The human complex multiplication inputs are \citet[Remark~12.12 and Proposition~12.13, p.~119; Theorem~12.27 and its setup, p.~124]{C6AMilneMF1997}. The adelic passage, signed comparison, and full-group parity are supplied by Proposition~\ref{prop:aq-cm-cm-images}, Proposition~\ref{prop:aq-cm-signed-path-comparison}, and Proposition~\ref{prop:aq-cubic-harmonic-parity}, with the scope stated in their proofs.}

Here $G$ is full profinite GT and $M=\ker\lambda$.
If the multiplier kernel of the gentle group is denoted by $M_0$,
the domain $G\cap M_0$ is exactly $M$. The theorem asserts no
extension to the whole gentle multiplier kernel.

\subsection{First proof: primary units and local ratios}
\label{subsec:aq-cm-first-proof}
\proofanchor{thm:aq-cm-frame-elimination:proof}

The human CM inputs are the integral rank-one Tate-module statement
and scalar Galois action in Milne's Remark~12.12 and
Proposition~12.13, with its proof, printed p.~119, and his finite
torsion ray-class reciprocity theorem, Theorem~12.27 with its setup,
printed p.~124 \cite{C6AMilneMF1997}. The latter passage is an outline;
the classical theorem is used as stated. Two nearby statements, not used here, need a change as printed. Corollary~12.15
(p.~119) holds with the conclusion \(j(E)\in\mathcal O_k\) for the field of definition \(k\), not \(j(E)\in\mathcal O_K\): for
\(K=\mathbb Q(\sqrt{-5})\), of class number two, the invariant does not lie in \(K\). The local description in Proposition~12.3(c)
(p.~116) holds with the order \(R\) in place of \(\mathcal O_K\): for \(R=\mathbb Z+2\mathbb Zi\), the lattice \(\mathbb Z[i]\)
satisfies the condition as printed but has multiplier ring \(\mathbb Z[i]\). The passage to the adelic
image is supplied below from the finite statements and compactness.
The final GT parity is derived directly from the integral cubic
comparison and its raw beta formula. No identification of $\eta$,
$\eta_3$, $\tau$ or $\psi_3$ with a residue parity is inferred
from notation.

\subsubsection{The all-multiplier intertwiner and corrected homomorphisms}

\begin{lemma}[The explicit intertwiner]
\label{lem:aq-cm-explicit-intertwiner}

For every $g\in G$, the unique normalized upper triangular intertwiner is
\[
 D_g=\begin{pmatrix}\lambda_g&8\rho_2(g)\\0&1\end{pmatrix},
 \qquad \widetilde q\Phi_g=\operatorname{Ad}(D_g)\widetilde q.
\]
In particular $D_g=I$ when $\lambda_g=1$ and $\rho_2(g)=0$.
\end{lemma}

\begin{proof}
\proofanchor{lem:aq-cm-explicit-intertwiner:proof}
The standard braid action on all $G$ is
\[
 \Phi_g(u)=u^{\lambda_g},\qquad
 \Phi_g(v)=f_g^{-1}v^{\lambda_g}f_g,\qquad
 \Phi_g(c)=c^{\lambda_g},\qquad f_g\in F'.
\]
At a coefficient prime $\ell$, write
$\widetilde q\Phi_g(v)=
\left(\begin{smallmatrix}a&b_0\\d&2-a\end{smallmatrix}\right)$.
Its trace is two and its determinant one.  The braid equation with
$U^{\lambda_g}$ gives $d(1+\lambda_gd)=0$.
The ring $\mathbb Z_\ell$ is a domain.  If $d=0$, the determinant
forces $a=1$, and both braid images are upper unipotent and commute.
This contradicts surjectivity of $\widetilde q\Phi_g$ onto the
nonabelian group $\operatorname{SL}_2(\mathbb Z_\ell)$: $\Phi_g$ is
an automorphism, and $U,L$ topologically generate this group.
Hence
\[
 d=-\lambda_g^{-1},\qquad b_0=\lambda_g(a-1)^2.
\]
Direct multiplication now gives a unique matrix of the prescribed
form
\begin{equation}\label{eq:c6cm-intertwiner-exists}
 D_{g,\ell}=
 \begin{pmatrix}\lambda_g&\lambda_g(1-a)\\0&1\end{pmatrix},\qquad
 \widetilde q_\ell\Phi_g
      =\operatorname{Ad}(D_{g,\ell})\widetilde q_\ell.
\end{equation}
The entries depend continuously on $g$.  Taking all components
gives $D_g\in\operatorname{GL}_2(\widehat{\mathbb Z})$.
Uniqueness and composition give $D_{gh}=D_gD_h$.

We determine the upper-right entry without imposing a common sign
on different coefficient primes.  Write $F_g=q(f_g)$,
$D_g=\left(\begin{smallmatrix}\lambda&b\\0&1\end{smallmatrix}\right)$.
Since $S$ exchanges $U^2,L^2$, two-cycle duality yields
$F_gSF_g=S$.  The determinant-one identity
$F_gSF_g^{\mathsf t}=S$ then implies $F_g=F_g^{\mathsf t}$.
The intertwining identity at $v$ is
\[
                         (F_gD_g)L=L^\lambda(F_gD_g).
\]
Solving this linear equation first shows that $F_gD_g$ has form
$\left(\begin{smallmatrix}e&0\\c_0&\lambda e\end{smallmatrix}\right)$;
its determinant gives $e^2=1$.  Symmetry of $F_g$ gives
$c_0=-eb$.  Thus
\begin{equation}\label{eq:c6cm-symmetric-F}
 F_g=\frac e\lambda
    \begin{pmatrix}1&-b\\-b&\lambda^2+b^2\end{pmatrix},\qquad
 e\in\widehat{\mathbb Z}^{\times},\quad e^2=1.
\end{equation}
The element $e$ may have independent signs at different primes.

In the finite adeles set $J_2=\operatorname{diag}(1,2)$.
Then $J_2U^2J_2^{-1}=U$ and $J_2L^2J_2^{-1}=L^4$.
The already proved full relation IV, in its positive Kummer
normalization, therefore evaluates to
\begin{equation}\label{eq:c6cm-IV-evaluation}
            J_2F_gJ_2^{-1}
                =L^{8\rho_2(g)}F_gU^{4\rho_2(g)}.
\end{equation}
The central factor of the braid relation has image
$(UL)^{-6\rho_2(g)}=I$; it has not been dropped as an unspecified
sign.  Substituting \eqref{eq:c6cm-symmetric-F} and comparing
upper-right entries gives
\[
                  -\frac b{2\lambda}
                   =\frac{4\rho_2(g)-b}{\lambda},
                  \qquad b=8\rho_2(g).
\]
Although the calculation was made in the finite adeles to permit
$J_2^{-1}$, the resulting equality is integral at every prime,
including two.  This proves the explicit-intertwiner
assertion on all of $G$, and gives $D_g=I$ on $N$.
\end{proof}

\begin{lemma}[The corrected homomorphisms]
\label{lem:aq-cm-corrected-frames}

The formulas
\[
 T_g=q(A_g)^{-1}D_g,\qquad W_g=q(\beta_g)^{-1}D_g\qquad(g\in M)
\]
define continuous homomorphisms $T:M\to N_3(4)$ and $W:M\to N_4(4)$.
\end{lemma}

\begin{proof}
\proofanchor{lem:aq-cm-corrected-frames:proof}
For $g\in M$ the two frame equations lift exactly to
$\widehat B_3$.  A possible discrepancy in the cubic equation is
$c^e$; cubing and using $\Phi_g(c)=c$ gives $3e=0$ in the
torsion-free group $\widehat{\mathbb Z}$, so $e=0$.
For the harmonic equation, squaring gives $2e=0$ and the same
conclusion.  Their signed matrix images therefore show that
$T_g=q(A_g)^{-1}D_g$ commutes with $R$ and
$W_g=q(\beta_g)^{-1}D_g$ commutes with $S$.
The centralizer rings in integral matrices are exactly
\[
 C_{\operatorname{Mat}_2(\widehat{\mathbb Z})}(R)
       =\widehat{\mathbb Z}[R],\qquad
 C_{\operatorname{Mat}_2(\widehat{\mathbb Z})}(S)
       =\widehat{\mathbb Z}[S].
\]
For example $e_1,Re_1=e_2$ is a full integral basis; specifying a
commuting matrix on $e_1$ determines it as $aI+bR$.
The determinants are respectively $a^2-ab+b^2$ and $a^2+b^2$,
which are the two quadratic norms.  Since $\det D_g=1$ on $M$,
the corrected frames belong to $N_3,N_4$.

For the product order, \eqref{eq:c6cm-frame-data} and covariance give
\[
 q(A_{gh})=D_gq(A_h)D_g^{-1}q(A_g),\qquad
 q(A_{gh})^{-1}D_{gh}=T_gT_h.
\]
The identical calculation with $\beta$ proves that
$q(\beta_g)^{-1}D_g$ is a homomorphism on \emph{all} $G$ to
$\operatorname{GL}_2(\widehat{\mathbb Z})$.
Its restriction to $M$ is $W$.

Modulo four the image of the word lift $F$ is the abelian group
$\{I,U^2,L^2,U^2L^2\}$, whose generators have order two.
Thus $q(A_g)=I\pmod4$, since $A_g\in F'$, and
$q(\beta_g)=I\pmod4$, since its two abelian coordinates are
$-\rho_2(g)\in2\widehat{\mathbb Z}$.
Also $D_g=I\pmod4$ on $M$.
Consequently $T_g,W_g\equiv I\pmod4$, proving the complete
target and homomorphism assertions for full $M$.
\end{proof}

\subsubsection{Class number one and the exact arithmetic images}

\begin{proposition}[Full CM division fields and normalized images]
\label{prop:aq-cm-cm-images}
The full arithmetic division fields and normalized images are
\begin{equation}\label{eq:c6cm-complete-images}
 \mathbb Q(E_j[\mathrm{tors}])=K_j^{\mathrm{ab}},\qquad
 \varrho_4(H^{\mathrm{cyc}})=N_4(4),\qquad
 \varrho_3^\circ(H^{\mathrm{cyc}})=N_3(4).
\end{equation}
The normalized and unnormalized cubic representations have the same
kernel on $H^{\mathrm{cyc}}$.  

The representations in the displayed arithmetic image are taken in the
integral markings of Proposition~\ref{prop:aq-cm-signed-path-comparison};
that proposition also proves their descent from actual Galois groups.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Remark 12.12 and Proposition 12.13, p.~119]
{C6AMilneMF1997};
\citet[V, Theorem 1.7 and Theorems
3.5--3.6, Remark 3.8]{MilneCFT};
\citet[Theorem 12.27 and setup, p.~124]{C6AMilneMF1997}.
The component results used here are Proposition~\ref{prop:aq-cm-signed-path-comparison}, with their source credits.}

\begin{proof}
\proofanchor{prop:aq-cm-cm-images:proof}
We first work on actual Galois groups.  The endomorphisms
\[
 [i]:(x,y)\mapsto(-x,iy)\quad\text{on }E_4,\qquad
 [\omega]:(x,y)\mapsto(\omega x,y)\quad\text{on }E_3
\]
are defined over $K_4,K_3$, respectively.  They generate the
maximal orders $O_j$.  Hence all CM endomorphisms are defined over
$K_j$, and the rank-one integral Tate-module statement and scalar
action apply \cite[Remark 12.12 and Proposition 12.13, p.~119]
{C6AMilneMF1997}.

For clarity, both orders have class number one: rounding the two
coefficients of a complex number in the basis $1,i$ leaves norm
at most $1/2<1$; rounding in $1,\omega$ leaves
$a^2-ab+b^2\leq3/4<1$ for $|a|,|b|\leq1/2$.
These are Euclidean divisions for the two norms, hence both rings
are principal ideal domains.  Their unit groups are respectively
$\mu_4$ and $\mu_6$, by the same norm-one quadratic forms.

For a finite modulus $\mathfrak m$ the ray-class exact sequence
therefore reduces to
\[
 O_j^{\times}\longrightarrow(O_j/\mathfrak m)^{\times}
        \longrightarrow\operatorname{Cl}_j(\mathfrak m)
        \longrightarrow1.
\]
The class field theory used is in Milne (2020),
Chapter V, Theorem 1.7 with proof, pp.~150--151, and
Theorems 3.5--3.6 with Remark 3.8, p.~158: ray class fields exhaust
finite abelian extensions \cite[V, Theorem 1.7 and Theorems
3.5--3.6, Remark 3.8]{MilneCFT}.
Milne's CM Theorem 12.27 identifies the actual torsion action
modulo geometric automorphisms with these finite ray-class
quotients \cite[Theorem 12.27 and setup, p.~124]{C6AMilneMF1997}.
Indeed, because the CM curve is defined over its class-number-one
field, the isogeny in that setup is multiplication by an element
prime to the modulus; its action on torsion is the Tate scalar
modulo the global unit ambiguity.
Thus the closed image of $\varrho_j(G_{K_j})$ in
\begin{equation}\label{eq:c6cm-units-quotient}
                    \widehat O_j^{\times}/O_j^{\times}
\end{equation}
is full.  To justify the inverse limit, every finite collection
of ideal-modulus conditions is dominated by one modulus; the
finite CM theorem makes that projection surjective.  Compactness
then gives surjectivity onto the full inverse limit.  Since
$O_j^{\times}$ is finite, this inverse limit is exactly
\eqref{eq:c6cm-units-quotient}.

\paragraph{The Gaussian primary representatives.}
Put $\pi_4=1+i$.  The eight points of $E_4[\pi_4^3]$ are rational
over $K_4$: the four points of $E_4[2]$, and
\[
               (i,\pm(1-i)),\qquad(-i,\pm(1+i)).
\]
For $P=(i,1-i)$ the addition law gives
\[
                 [1+i]P=(1,0),\qquad
                 [1+i](1,0)=(0,0),\qquad
                 [1+i](0,0)=O.
\]
Multiplication by $i$ and by $-1$ gives the other three displayed
points.  Also $[2]=-i[\pi_4]^2$, so $E_4[2]$ is in this kernel.
Its degree is $N(\pi_4^3)=8$, so the listed points exhaust it.
The group $(O_4/\pi_4^3)^{\times}$ has four elements, and the four
roots of unity have distinct reductions there: a difference of
two distinct fourth roots has $\pi_4$-valuation at most two.
Therefore every adelic unit has a unique decomposition into a
diagonal element of $\mu_4$ and an element of
\[
 C_4=\{u\in\widehat O_4^{\times}:u\equiv1\pmod{\pi_4^3}\}.
\]
In particular $C_4\to\widehat O_4^{\times}/\mu_4$ is a
topological isomorphism.  Rationality of the kernel places the
actual Tate image inside $C_4$, while its image in the quotient
is already full.  Uniqueness of representatives proves
\begin{equation}\label{eq:c6cm-C4}
                         \varrho_4(G_{K_4})=C_4.
\end{equation}

\paragraph{The Eisenstein primary representatives.}
The three nonzero two-torsion abscissae of $E_3$ are
$-1,-\omega,-\omega^2$, and
\[
                 E_3[1-\omega]=\{O,(0,1),(0,-1)\}.
\]
The latter follows directly from $[\omega](x,y)=(\omega x,y)$.
Since $1-\omega$ is associated to $\pi_3=\sqrt{-3}$ and the
ideals $(2)$ and $(\pi_3)$ are coprime, the two rational kernels
give all of $E_3[2\pi_3]$ by the Chinese remainder decomposition
of this torsion module.  Reduction gives
\[
 (O_3/(2\pi_3))^{\times}
        \simeq\mathbb F_4^{\times}\times\mathbb F_3^{\times}.
\]
The image of $\omega$ has order three in the first factor and is
one in the second, while $-1$ is one in the first factor and has
order two in the second.  Thus the diagonal $\mu_6$ maps
bijectively to this six-element group.  Exactly as above,
\begin{equation}\label{eq:c6cm-C3}
 \varrho_3(G_{K_3})=C_3
       :=\{u\in\widehat O_3^{\times}:u\equiv1\pmod{2\pi_3}\}.
\end{equation}
In particular the primary-unit pinning fixes a \emph{single}
root of unity across all primes.  It is stronger than full image
in each local quotient considered separately.

\paragraph{The complete division fields.}
The Tate action over $K_j$ is abelian, so its full torsion field
is contained in $K_j^{\mathrm{ab}}$.  Conversely its quotient by
geometric automorphisms cuts out every ray class field by the
finite CM reciprocity theorem.  These fields exhaust
$K_j^{\mathrm{ab}}$, proving
$K_j(E_j[\mathrm{tors}])=K_j^{\mathrm{ab}}$.
Finally $K_3$ is already generated by the two-torsion abscissae
of $E_3$, while the point $(i,1-i)$ above belongs to $E_4[4]$
because $\pi_4^4=-4$ and it is killed by $\pi_4^3$.
Its abscissa supplies $i$.  Thus $K_j$ is contained in the
division field over $\mathbb Q$, and
\begin{equation}\label{eq:c6cm-fields}
                       \mathbb Q(E_j[\mathrm{tors}])=K_j^{\mathrm{ab}}.
\end{equation}
This last argument does not need a separate Weil-pairing
normalization.

\paragraph{Cyclotomic images: every local ratio and the global sign.}

Complex conjugation has order two on each Tate module and sends a
CM scalar $u$ to $\bar u$.  The full Galois image is generated by
$C_j$ and this involution.  Since $C_j$ is abelian, its closed
derived subgroup is exactly
\[
                          \{u/\bar u:u\in C_j\}.
\]
This is already closed: it is the image of the compact abelian
group $C_j$ under a continuous homomorphism.  By Kronecker--Weber
$G_k$ is the closed derived subgroup of $G_{\mathbb Q}$, and a
continuous surjection of compact groups carries this subgroup
onto the closed derived subgroup of the image.  Hence
\begin{equation}\label{eq:c6cm-ratio}
                  \varrho_j(G_k)=\{u/\bar u:u\in C_j\}.
\end{equation}
We compute this image as a simultaneous adelic product, rather
than merely list its local projections: the groups $C_j$ in
\eqref{eq:c6cm-C4}--\eqref{eq:c6cm-C3} are products of the stated
local unit subgroups, and the ratio map acts componentwise.
An arbitrary choice of local preimages is therefore an element
of that full product.

At a split coefficient prime the unit group is
$\mathbb Z_\ell^{\times}\times\mathbb Z_\ell^{\times}$ and
\[
                  (a,b)\longmapsto(a/b,b/a)
\]
is onto the norm-one units.  At an unramified quadratic prime,
the elementary quadratic Hilbert--90 formula gives $v=u/\bar u$
for every norm-one $v$: use $u=1+v$ when $v\ne-1$, and a
nonzero trace-zero element when $v=-1$.
Multiplying $u$ by a rational uniformizer power makes it a unit,
because the extension is unramified; that multiplication does
not change the ratio.

At coefficient two for $K_3$, the target restriction is
$v\equiv1\pmod2$.  After making a Hilbert--90 preimage a unit,
its residue $\widetilde u\in\mathbb F_4^{\times}$ satisfies
$\widetilde u/\widetilde u^2=1$.  Therefore
$\widetilde u\in\mathbb F_2^{\times}=\{1\}$, so the preimage
belongs to $1+2O_{3,2}$.  The converse follows by reduction.

At the ramified coefficient three for $K_3$, conjugation is
trivial on the residue field.  Hence ratios of units one modulo
$\pi_3$ are one modulo $\pi_3$.  Conversely, if $v\bar v=1$
and $v\equiv1\pmod{\pi_3}$, then $v\ne-1$ and
\[
                  u=(1+v)/2\in1+\pi_3O_{3,3},
                  \qquad u/\bar u=v.
\]
This supplies an integral preimage directly.  Equivalently, for
an arbitrary Hilbert--90 preimage $\pi_3^m u_0$, its ratio has
residue $(-1)^m$, since $\bar\pi_3=-\pi_3$.
The target residue forces $m$ even; multiplication by a rational
power of three and then a sign makes it a unit one modulo
$\pi_3$.  Both arguments show explicitly that no ramified
valuation obstruction remains.  We have proved
\begin{equation}\label{eq:c6cm-M3}
 \varrho_3(G_k)=M_3
   :=\{v\in N_3:v_2\equiv1\pmod2,\quad v_3\equiv1\pmod{\pi_3}\}.
\end{equation}

At coefficient two for $K_4$, write $u=a+bi\equiv1\pmod{\pi_4^3}$.
Since $\pi_4^3=-2+2i$, the integer $b$ is even; hence
\[
                  \frac u{\bar u}-1=\frac{2bi}{\bar u}
                         \in4O_{4,2}.
\]
Conversely, if $v\bar v=1$ and $v\equiv1\pmod4$, then
$b_0=(1+v)/2$ is a unit one modulo two and
$b_0/\bar b_0=v$.  There are exactly two unit classes modulo
$\pi_4^3$ that are one modulo two, and they are $1,-1$:
$2$ is associated to $\pi_4^2$, and
$1+2i\equiv-1\pmod{\pi_4^3}$.
One of $b_0,-b_0$ is therefore one modulo $\pi_4^3$.
The sign change does not change the ratio.  Together with the
unramified and split calculations this proves
\begin{equation}\label{eq:c6cm-N4-image}
                            \varrho_4(G_k)=N_4(4).
\end{equation}

For $v\in M_3$, write $v_2=1+2a$ modulo four.  The norm-one
condition implies
$\operatorname{Tr}_{\mathbb F_4/\mathbb F_2}(a\bmod2)=0$.
The trace kernel is $\mathbb F_2$, so
\begin{equation}\label{eq:c6cm-mod-four-sign}
                     v_2\bmod4\in\{1,-1\}.
\end{equation}
Let $s(v)$ denote this sign.  It is a continuous homomorphism.

We identify this sign arithmetically rather than select it
independently at two.  If an elliptic curve over $k$ has equation
$y^2=\prod_{i=1}^3(x-e_i)$ with all $e_i\in k$, choose
$a^2=e_i-e_j$, $b^2=e_i-e_k$.  Its four halves of $(e_i,0)$ are
\begin{equation}\label{eq:c6cm-halves}
                  (x,y)=(e_i+ab,ab(a+b))
\end{equation}
for the four sign choices.  Substitution verifies the equation,
and the tangent has slope $a+b$ and passes through $(e_i,0)$,
so doubling gives that two-torsion point.
Conversely, the ratios $y/(x-e_i)$ for the choices $(a,b)$ and
$(-a,b)$ give $a+b$ and $b-a$, recovering $a,b$.
Thus the full four-division field over $k$ is generated by square
roots of the root differences.  For $E_3$ these differences are
roots of unity times $\sqrt{-3}$.  Since all roots of unity and
their square roots lie in $k$, this proves
\begin{equation}\label{eq:c6cm-four-field}
                              k(E_3[4])=k(3^{1/4}).
\end{equation}
The extension is nontrivial: $\mathbb Q(3^{1/4})$ is real and
misses nonreal conjugates of its Eisenstein polynomial, hence is
not Galois and cannot lie in an abelian extension of $\mathbb Q$.
It has degree two over $k$, since $\sqrt3\in k$.
The sign in \eqref{eq:c6cm-mod-four-sign} and the root ratio
$\kappa$ are consequently the same nontrivial quadratic quotient
of the four-division action:
\begin{equation}\label{eq:c6cm-sign-identification}
                              s(\varrho_3(\sigma))=\kappa(\sigma)
                              \quad(\sigma\in G_k).
\end{equation}

Multiplication by the \emph{diagonal} sign defines a topological
group isomorphism
\begin{equation}\label{eq:c6cm-normalizing-isomorphism}
       M_3\longrightarrow N_3(4),\qquad v\longmapsto s(v)v.
\end{equation}
To prove this, if $w\in N_3(4)$ let
$e(w)=w_3\bmod\pi_3\in\{1,-1\}$.  Then
$e(w)w\in M_3$, because its three-component has residue one and
its two-component is one modulo two.  Its modulo-four sign is
$e(w)$.  Conversely $e(s(v)v)=s(v)$ because $v_3\equiv1\pmod{\pi_3}$.
Thus $w\mapsto e(w)w$ is the inverse homomorphism.
Combining \eqref{eq:c6cm-M3}, \eqref{eq:c6cm-sign-identification},
and \eqref{eq:c6cm-normalizing-isomorphism} proves
\begin{equation}\label{eq:c6cm-N3-image}
          (\kappa\varrho_3)(G_k)=N_3(4),\qquad
          \ker(\kappa\varrho_3|_{G_k})=\ker(\varrho_3|_{G_k}).
\end{equation}
This is the complete kernel assertion, including the interaction
between the coefficient-two sign and the coefficient-three residue.

These are the assertions on $G_k$. Their descent, including equality of
the two cubic kernels on $H^{\mathrm{cyc}}$, is established in the signed
comparison below. No separate faithfulness assumption is needed.
\end{proof}

\subsubsection{The common CM field and the paired arithmetic image}

\begin{lemma}[The common quadratic CM field]
\label{lem:aq-cm-cm-entanglement}
The intersection and the simultaneous image are
\begin{equation}\label{eq:c6cm-entanglement}
 K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}=k(3^{1/4}),\qquad
 (\varrho_3^\circ,\varrho_4)(H^{\mathrm{cyc}})=\mathcal E.
\end{equation}
\end{lemma}

\begin{proof}
\proofanchor{lem:aq-cm-cm-entanglement:proof}
Every finite abelian extension of $\mathbb Q$ remains abelian
after compositum with $K_j$, so $k\subset K_j^{\mathrm{ab}}$.
Each $K_j^{\mathrm{ab}}$ is Galois over $\mathbb Q$, because
$K_j/\mathbb Q$ is Galois and conjugation preserves the property
of being an abelian extension of $K_j$.
Put $L_0=K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}$ and
$B=\operatorname{Gal}(L_0/\mathbb Q)$.
The two distinct index-two subgroups
$B_j=\operatorname{Gal}(L_0/K_j)$ are abelian.
Their intersection $Z$ is central: an element of $Z$ commutes
with both $B_j$, which together generate $B$.
For $a\in B_3\setminus Z$ and $b\in B_4\setminus Z$, one has
$B=\langle Z,a,b\rangle$ and $a^2,b^2\in Z$.
Thus the derived subgroup is generated by the central commutator
$[a,b]$, and $[a,b]^2=[a^2,b]=1$.
The maximal abelian subextension of $L_0/\mathbb Q$ is exactly
$k$, so
\[
                              [L_0:k]\leq2.
\]

The splitting field $F=\mathbb Q(i,\alpha)$ of $X^4-3$ has
degree eight.  Its group is generated by
$r(\alpha)=i\alpha$, $r(i)=i$, and complex conjugation $c$,
with $r^4=c^2=1$, $crc=r^{-1}$.
Over $K_4$ its subgroup is $\langle r\rangle$, cyclic of order
four.  Since $\sqrt{-3}=i\alpha^2$, its subgroup over $K_3$ is
$\langle r^2,rc\rangle$, a four-group.
Hence $F$ is abelian over both $K_j$, so $\alpha\in L_0$.
The already proved nontriviality of $k(\alpha)/k$ gives
\begin{equation}\label{eq:c6cm-common-field}
                         K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}
                                  =k(\alpha).
\end{equation}
This argument controls the entire intersection of the infinite
fields; it is not just a comparison at one torsion level.

For the cubic normalized representation, the common quadratic
quotient is immediate from the ramified residue:
\begin{equation}\label{eq:c6cm-cubic-common-sign}
    (-1)^{\epsilon_3(\varrho_3^\circ(\sigma))}
          =\kappa(\sigma)\qquad(\sigma\in G_k),
\end{equation}
since the unnormalized three-component in \eqref{eq:c6cm-M3}
is one modulo $\pi_3$.

For the harmonic coordinate, reduction of $N_4(4)$ modulo three
is all of $\langle S\rangle$, of order four.  For example, an
adelic element with coefficient-three component $i$ and all
other components one is allowed by \eqref{eq:c6cm-targets}.
Thus $k(E_4[3])/k$ is cyclic of order four.
We identify its quadratic subfield by an actual point.
Choose positive $x,y$ with
\[
                x^2=1+2\sqrt3/3,\qquad y^2=x^3-x.
\]
The identity $3x^4-6x^2-1=0$ makes the tangent slope
$(3x^2-1)/(2y)$ have square $3x$; the duplication formulas give
$2(x,y)=(x,-y)$, so this is a point of order three.
Moreover
\[
 \frac{x^2}{\sqrt3}=\frac{2+\sqrt3}{3}
         =\left(\frac{\sqrt6+\sqrt2}{2\sqrt3}\right)^2.
\]
The last square root belongs to $k$.  Positivity therefore
identifies $x$ divided by that root with $\alpha=3^{1/4}$.
Consequently $k(\alpha)\subset k(E_4[3])$.
It is the unique quadratic subextension of this cyclic quartic
extension.  Its character is precisely the parity of the
exponent in $\langle S\rangle$, proving
\begin{equation}\label{eq:c6cm-harmonic-common-sign}
    (-1)^{\epsilon_4(\varrho_4(\sigma))}
          =\kappa(\sigma)\qquad(\sigma\in G_k).
\end{equation}
Replacing a CM embedding by its conjugate replaces that exponent
by its negative and does not change this parity.

We now prove the simultaneous image.  If $P_j$ are the kernels
of the two actual representations of $G_k$, their fixed fields
are $K_j^{\mathrm{ab}}$, by \eqref{eq:c6cm-fields} and the equality
of cubic kernels.  The product $P_3P_4$ is closed: it is the image
of the compact product $P_3\times P_4$ under multiplication, and
the factors are normal.  Its fixed field is the intersection
\eqref{eq:c6cm-common-field}.  For any profinite group and two
closed normal subgroups, the joint quotient image is the fiber
product over the quotient by their product.  Explicitly, if
$xP_3,yP_4$ have the same image modulo $P_3P_4$, write
$x^{-1}y=p_3p_4$; then $xp_3=yp_4^{-1}$ realizes both images.
Applying this and the two exact sign identifications gives
\begin{equation}\label{eq:c6cm-arithmetic-pair}
                    (\varrho_3^\circ,\varrho_4)(G_k)=\mathcal E.
\end{equation}
Separate projection surjectivity has been used together with an
explicitly computed common field and its two quotient maps.
It has not been substituted for the simultaneous image theorem.

The signed comparison below transports this actual Galois image to
$H^{\mathrm{cyc}}$ in the stated markings.
\end{proof}

\subsubsection{The signed comparison on the whole cyclotomic subgroup}

\begin{proposition}[The signed integral path comparison]
\label{prop:aq-cm-signed-path-comparison}
There is a choice of integral Tate bases by transport to the
equianharmonic and harmonic Legendre fibers for which the exact
identities hold at every coefficient prime:
\begin{equation}\label{eq:c6cm-signed}
              T_\sigma=\kappa(\sigma)\varrho_3(\sigma),\qquad
              W_\sigma=\varrho_4(\sigma)
              \quad(\sigma\in H^{\mathrm{cyc}})
\end{equation}

In particular $(T,W)(H^{\mathrm{cyc}})=\mathcal E$.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Theorem 2.2 and the following discussion, pp.~3--4]
{C5APapikian2004};
\citet[Theorems A--B, p.~155]
{C5AHerfortRibes1985}.}

\begin{proof}
\proofanchor{prop:aq-cm-signed-path-comparison:proof}
We supply the harmonic extension from the normalized subgroup to
all of $G_k$, and at the same time keep an adelic path verification
of the cubic comparison.  The latter agrees with the already
printed Mordell formula \eqref{eq:aq-cubic-arith-a15} and its
Legendre interpretation \eqref{eq:aq-cubic-arith-a17}; those
identities are proved at every integral coefficient level in the
preceding arithmetic comparison.  No complete CM image theorem
was an input to that earlier comparison.

Let $Y=\mathbb P^1-\{0,1,\infty\}$ and consider
\[
               \mathcal L_t:\quad Y_1^2=X_1(X_1-1)(X_1-t)
\]
with the tangent at $t=0$ pointing toward $1$.
The lifts of the adjacent arcs between $0,t,1$ are primitive
vanishing cycles of intersection one and form an integral
homology basis.  The half twists have signed matrices $U,L$;
the ordered loops around the two collisions have matrices
$U^2,L^2$.  This is the actual geometric Tate local system $q$
on $F$ at each finite torsion level and in their compatible
inverse limit, in the same marking used in Section~\ref{sec:aq-cubic-integral-global-comparison}.

At $t=0$ the node of $Y_1^2=X_1^2(X_1-1)$ has slopes $i,-i$.
Over $\mathbb Q(i)((t))$ the reduction is split multiplicative.
The Galois-compatible Tate uniformization is in \cite[Theorem 2.2 and the following discussion, pp.~3--4]
{C5APapikian2004}.
For each $n$, its torsion has the explicit sequence
\[
           0\longrightarrow\mu_n\longrightarrow E[n]
                 \longrightarrow\mathbb Z/n\mathbb Z
                 \longrightarrow0,
\]
where a representative $z$ with $z^n=Q^m$ maps to $m\bmod n$.
The inverse limit supplies a primitive cyclotomic line and a free
rank-one quotient.  The additional splitting character factors
through $\mathbb Q(i)$.  Both this character and the cyclotomic
character are trivial on $G_k$.

Thus the tangential arithmetic matrix $V_\sigma$ is upper
unipotent in the chosen vanishing-cycle basis for every
$\sigma\in G_k$.  Naturality gives
$q\Phi_\sigma=\operatorname{Ad}(V_\sigma)q$ on $F$, and
$D_\sigma$ gives the same covariance.
An upper unipotent matrix centralizing $U^2$ and $L^2$ is the
identity: the latter commutation makes twice its off-diagonal
entry zero in each torsion-free ring $\mathbb Z_\ell$.
Consequently
\begin{equation}\label{eq:c6cm-tangent}
                             V_\sigma=D_\sigma\qquad(\sigma\in G_k).
\end{equation}
The argument uses the primitive integral filtration, so it leaves
no coefficient-two sign ambiguity.  It imposes no condition
$\rho_2(\sigma)=0$.

The quotient orbifold $[Y/S_3]$ has geometric fundamental group
$\Gamma=C_2\amalg C_3$.  Its tangential arithmetic action is the
fixed braid action $\Phi$: both restrict to the same Ihara action
on $F$, and $C_\Gamma(F)=1$.  For the latter assertion, a
centralizing element induces the identity on $F^{\mathrm{ab}}$;
the $S_3$ action permuting the three peripheral classes
$[x],[y],-[x]-[y]$ is faithful, so the element lies in $F$, whose
center is trivial.  Thus equality on $F$ determines the extension
to $\Gamma$.

Choose an \emph{étale path with ordinary endpoint} $\xi_4$ from
the tangent to $p_4=1/2$ whose transported transposition
$t\mapsto1-t$ is $s$.  Such a choice can be made pure: an
order-two subgroup is conjugate to the order-two factor, and a
conjugator having the prescribed permutation centralizes that
transposition in $S_3$; its possible factor $s$ can be removed.
The remaining adjustment lies in $F$ and acts on the path torsor.
Choose similarly the equianharmonic point
$p_3=(1\pm\sqrt{-3})/2$ and the path $\xi_3$ in the pure
isotropy class of $r$, as in the established arithmetic cubic
marking.  The two fixed points and the inverse order-three
orientation account for the two CM embeddings.  After choosing
the appropriate class, the centralizer of the three-cycle in
$S_3$ removes the residual permutation of the conjugator.
The existence and conjugacy assertions here are the torsion
statements for the free profinite product already used in the
fixed frame construction \cite[Theorems A--B, p.~155]
{C5AHerfortRibes1985}.  One path is fixed in each torsor; its
finite-level transports are compatible for all primes.

Both endpoints and their coordinate-permutation isotropies are
fixed by $G_k$.  For either path put
$c_\sigma=(\sigma\xi)^{-1}\xi\in F$.
If $s_p$ denotes the harmonic isotropy, then
$s=\xi^{-1}s_p\xi$ gives
\[
      \Phi_\sigma(s)
        =(\sigma\xi)^{-1}s_p(\sigma\xi)
        =c_\sigma s c_\sigma^{-1}.
\]
Uniqueness of the pure conjugator gives $c_\sigma=\beta_\sigma$;
the identical calculation at the cubic isotropy gives
$c_\sigma=A_\sigma$.

Use the Tate sheaf on $Y$, where the Legendre family itself is
defined.  Its finite-level transport identity is
\[
             q(\sigma\xi)=\varrho_p(\sigma)q(\xi)V_\sigma^{-1}.
\]
In the transported basis let
$M_p(\sigma)=q(\xi)^{-1}\varrho_p(\sigma)q(\xi)$.
Taking the inverse and then multiplying by $q(\xi)$ fixes the
order of factors exactly:
\begin{equation}\label{eq:c6cm-path-order}
           q(c_\sigma)=V_\sigma M_p(\sigma)^{-1},\qquad
           q(c_\sigma)^{-1}D_\sigma=M_p(\sigma).
\end{equation}
These are compatible identities on all finite torsion modules,
so they hold on the full integral adelic Tate module.  No signed
Tate sheaf on the quotient orbifold is assumed; the orbifold is
used only to identify the pure conjugator of its isotropy.

At $p_4=1/2$, translating $X_1=X+1/2$ gives
$Y_1^2=X^3-X/4$.  This is the quadratic twist of $E_4$ by $1/2$,
whose square root lies in $k$.  Its Tate action on $G_k$ is
therefore exactly that of $E_4$ under the indicated isomorphism.
For the harmonic transported basis, \eqref{eq:c6cm-path-order}
now gives $W_\sigma=\varrho_4(\sigma)$ on all $G_k$.

At $p_3=(1+\sqrt{-3})/2$, translating $X_1=X+(1+p_3)/3$ gives
\[
                 Y_1^2=X^3+\frac{\sqrt{-3}}9=X^3+d^3,
                 \qquad d=\frac1{\sqrt{-3}}.
\]
It is the quadratic twist of $E_3$ by $d$.
If $a^2=d$, then $a/\alpha\in k$: one choice is
$a/\alpha=\zeta_8^{-1}/\sqrt3$, whose square is $-i/3$.
Thus its twisting character on $G_k$ is exactly
$\sigma(a)/a=\kappa(\sigma)$.
The conjugate equianharmonic point replaces $d$ by $-d$ and
has the same character because $i\in k$.
Equation~\eqref{eq:c6cm-path-order} gives
$T_\sigma=\kappa(\sigma)\varrho_3(\sigma)$ in the cubic
transported basis.  This also agrees with the canonical marked
Mordell calculation: $A_\sigma=h_\sigma^{-1}$ and
\eqref{eq:aq-cubic-arith-a15} retain the same diagonal sign.

\paragraph{Matching the integral CM orders.}
The preceding identities are actual matrix identities in the
transported bases.  To apply the already computed scalar image
groups in these bases, consider one coefficient prime.
The local arithmetic norm-one image computed above spans the
quadratic CM algebra over $\mathbb Q_\ell$; this follows, for
example, from ratios of units sufficiently close to one with
nonzero imaginary part.  Its commutant is therefore that
quadratic algebra.  The matrices $S$ and $R$ commute with the
corresponding arithmetic images, by the corrected-frame
calculation.  They generate the full quadratic integer rings
$\mathbb Z_\ell[S]$ and $\mathbb Z_\ell[R]$.
These are maximal orders, as are the transported CM integer
orders.  A quadratic étale algebra has a unique maximal order,
so the two orders coincide.  There are only the two possible CM
embeddings at a coefficient prime.  Conjugating one of them
preserves $N_j(4)$ and both residue parities in
\eqref{eq:c6cm-parities}.  Consequently all exact image and
paired-parity conclusions apply in these transported integral
bases.  No scalar root of unity remains to be chosen.

If a Galois element maps to the identity of $H$, its cyclotomic
character is one, so it lies in $G_k$.  The two exact comparisons
then make $\varrho_4$ and $\kappa\varrho_3$ trivial on that
element.  The normalization isomorphism
\eqref{eq:c6cm-normalizing-isomorphism} makes $\varrho_3$ trivial
as well.  Thus the two Tate actions descend to $H$ and their
cyclotomic restrictions descend to $H^{\mathrm{cyc}}$.
All assertions \eqref{eq:c6cm-complete-images},
\eqref{eq:c6cm-entanglement}, and \eqref{eq:c6cm-signed} now hold
on the stated arithmetic image.  In particular
\begin{equation}\label{eq:c6cm-frame-arithmetic-pair}
                            (T,W)(H^{\mathrm{cyc}})=\mathcal E.
\end{equation}
\end{proof}

\subsubsection{Normality under all multipliers}

\begin{lemma}[Normality of the joint frame kernel]
\label{lem:aq-cm-kernel-normality}

The joint kernel of $T,W$ in $M$ is closed and normal in $G$.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~23.23, pp.~10--11]{C6ASutherlandWeil2025};
\citet[Remark~12.12, Proposition~12.13 and
Theorem~12.27]{C6AMilneMF1997}.}

\begin{proof}
\proofanchor{lem:aq-cm-kernel-normality:proof}
The harmonic formula $q(\beta_g)^{-1}D_g$ is a homomorphism on
all of $G$, so its kernel is normal.  For the cubic kernel, fix
$g\in G$, $h\in M$, and set $h'=ghg^{-1}\in M$.
Let $\varepsilon=\lambda_g\bmod3\in\{1,-1\}$.
The torsion theorem and the action on the abelianization
$\Gamma^{\mathrm{ab}}=C_6$ give a conjugator $\gamma_g$ with
\[
                  \Phi_g(r)=\gamma_g r^{\varepsilon}\gamma_g^{-1}.
\]
Because $\Phi_g$ induces the identity on $S_3$, a right
multiplication of $\gamma_g$ by a power of $r$ permits the form
$\gamma_g=B_gs^e$ with $B_g\in F$ and $e\in\{0,1\}$.
The exponent records whether its permutation centralizes or
inverts the three-cycle.  No continuity of this auxiliary
choice in $g$ is needed for normality.

Comparing $\Phi_{h'}\Phi_g(r)$ with $\Phi_g\Phi_h(r)$ gives
\begin{equation}\label{eq:c6cm-A-conjugation}
                 A_{h'}=\Phi_{h'}(\gamma_g)^{-1}
                                  \Phi_g(A_h)\gamma_g.
\end{equation}
To see why this is an equality rather than an unspecified
centralizer coset, the right side is pure because all actions
on $S_3$ are the identity.  It conjugates $r^{\varepsilon}$ as
$A_{h'}$ does.  The centralizer of $r^{\varepsilon}$ meets $F$
trivially, proving equality.

Choose the braid lift $\widetilde\gamma_g=B_gs_s^e$.
The expression on the right of \eqref{eq:c6cm-A-conjugation},
formed with braid lifts, actually belongs to the fixed free word
lift of $F$.  For $e=0$ this is immediate.  For $e=1$, use the
exact signed identity
$\Phi_{h'}(s_s)=\beta_{h'}s_s\beta_{h'}^{-1}$ and the fact that
$s_s$ normalizes that word lift: the two occurrences of $s_s$
reduce to conjugation of an element of $F$.
It is therefore the unique lift of $A_{h'}$, with no central
power left over.

Write $Q_g=\widetilde q(\widetilde\gamma_g)$.
The all-multiplier covariance gives the exact integral identity
\[
 q(A_{h'})=D_{h'}Q_g^{-1}D_{h'}^{-1}
                       D_gq(A_h)D_g^{-1}Q_g.
\]
Since $D_{h'}=D_gD_hD_g^{-1}$, inversion followed by multiplication
by $D_{h'}$ yields
\begin{equation}\label{eq:c6cm-T-conjugation}
                  T_{h'}=(Q_g^{-1}D_g)T_h(Q_g^{-1}D_g)^{-1}.
\end{equation}
Hence the kernel of $T$ in $M$ is invariant under every element
of full $G$.  Its intersection with the harmonic kernel is
closed and normal in $G$, as claimed.  This proof retains the
non-pure conjugator necessary when $\lambda_g\equiv-1\pmod3$.
\end{proof}

\subsubsection{The full-GT paired parity and the arithmetic quotient}

\begin{proof}[Completion of the first proof]
For $g\in N$, the established
Proposition~\ref{prop:aq-cubic-harmonic-parity} defines
$a_2(g)=m_g\bmod2$ by $W_{g,3}\bmod3=S^{m_g}$ and proves the
actual integral identities
\[
              T_g=(-1)^{a_2(g)}\nu_g
              \quad\hbox{or}\quad
              T_g=(-1)^{a_2(g)}\overline{\nu_g},\qquad
              \nu_g=B_g^{\mathrm{ad}}(\omega,\omega).
\]
The same preceding proof prints the exact metabelian formula
\begin{equation}\label{eq:c6cm-raw-beta}
      B_g(X,Y)=1+(X-1)(Y-1)A_{f_g}(X,Y),\qquad f_g\in F'.
\end{equation}
Its evaluation at $(\omega,\omega)$ is induced by the actual
finite-order character at each finite coefficient level and
then by the integral inverse limit.  The integral cancellation
in that proof is valid at coefficient three as well.  In
particular $A_{f_g}(\omega,\omega)$ is integral in $O_{3,3}$.
Reducing \eqref{eq:c6cm-raw-beta} modulo
$\pi_3=(1-\omega)$ up to a unit gives
\[
                         \nu_{g,3}\equiv1\pmod{\pi_3}.
\]
Its conjugate has the same residue.  Consequently
\begin{equation}\label{eq:c6cm-GT-parity-N}
                     \epsilon_3(T_g)=a_2(g)=\epsilon_4(W_g)
                     \qquad(g\in N).
\end{equation}
Only the definition of $a_2$ and the established integral comparison
are needed; the additional equality $a_2=\psi_3$ is compatible
but is not an input here.  No assertion about $\eta=\tau$ or a
relative character is used to prove this residue identity.

Both target parities composed with the corrected frames are
homomorphisms on $M$.  They agree on $H^{\mathrm{cyc}}$ by the
actual arithmetic paired image \eqref{eq:c6cm-frame-arithmetic-pair},
and on $N$ by \eqref{eq:c6cm-GT-parity-N}.
Because $M=NH^{\mathrm{cyc}}$, they agree on all of $M$.
Thus $(T,W)(M)\subset\mathcal E$.  The reverse inclusion is
already filled by $H^{\mathrm{cyc}}\subset M$, proving
\eqref{eq:c6cm-full-image}.

\paragraph{The actual quotient and the relative-character consequence.}

Given $g\in G$, choose $\sigma\in H$ with
$\lambda_\sigma=\lambda_g$.
Then $m=g\sigma^{-1}\in M$.
By \eqref{eq:c6cm-full-image}, choose $h\in H^{\mathrm{cyc}}$
with $(T_h,W_h)=(T_m,W_m)$.
The element $mh^{-1}$ belongs to $C_{\mathrm{CM}}$, so
$g\in C_{\mathrm{CM}}H$.  Hence $G=C_{\mathrm{CM}}H$.

For an element of $C_{\mathrm{CM}}\cap H$, choose an actual
Galois lift $\sigma$.  Because $C_{\mathrm{CM}}\subset M$,
this lift lies in $G_k$.
The signed identities and the equality of normalized and
unnormalized cubic kernels show that its two corrected frames
are trivial exactly when both actual Tate representations are
trivial.  By \eqref{eq:c6cm-fields}, this is exactly
$\sigma\in G_{K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}}$.
This proves the intersection in \eqref{eq:c6cm-quotient} with its
actual arithmetic map.  The descent proved above ensures that
the conclusion is independent of the Galois lift.

Normality permits the quotient $G/C_{\mathrm{CM}}$.
The continuous map $H\to G/C_{\mathrm{CM}}$ is onto, and after
pullback to $G_{\mathbb Q}$ its kernel is exactly
$G_{K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}}$.
The compact-to-Hausdorff first isomorphism theorem therefore
gives the claimed canonical topological isomorphism.
In particular there is now a constructed continuous quotient
\begin{equation}\label{eq:c6cm-actual-map}
             r_{\mathrm{CM}}:G\longrightarrow
             \operatorname{Gal}(K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}/\mathbb Q)
\end{equation}
whose restriction to $H$ is the actual arithmetic restriction.
Its further restriction to $k$ is $\lambda$: this is true on
$H$, it is trivial on $C_{\mathrm{CM}}\subset M$, and
$G=C_{\mathrm{CM}}H$.
The map has been obtained from a normal quotient with an
identified arithmetic kernel, not from separately chosen
preimages in two CM projection groups.

Finally, let $\chi$ be a continuous abelian character as in the
statement.  Its restriction to $M$ factors through
$(T,W)(M)=\mathcal E$.  Since $H^{\mathrm{cyc}}$ maps onto this
whole image and $\chi$ vanishes there, the induced character of
$\mathcal E$ is zero.  Thus $\chi|_M=0$.
Matching the multiplier by an element of $H$ gives $G=MH$, so
$\chi=0$ on $G$.
This completes every assertion of
Theorem~\ref{thm:c6cm-complete} at its stated full-GT domain.
\end{proof}

\paragraph{The separate radical comparison.}
The constructed quotient $r_{\mathrm{CM}}$ permits a comparison with the
radical quotient. The frame-elimination theorem itself does not say
that the resulting radical--CM defect is zero. Equality of the paired
CM image alone imposes no equality with that additional quotient map.

\subsection{Second proof: norm kernels and the full radical factorization}
\label{subsec:aq-cm-second-proof}

This second proof derives the exact CM images from the
Weber ray-class theorem and the rational small torsion, then uses the
full radical factorization for the GT saturation. It gives all of its arithmetic, normality and path arguments. In this proof $\rho_j$
denotes the Tate representation written $\varrho_j$ above, and
$\varepsilon_j$ denotes the same residue character as $\epsilon_j$.
The choice $\pi_3=1-\omega$ is associated to $\sqrt{-3}$ and gives
the same congruence ideal. The normalized notation below is therefore
compatible with the preceding statements.

\subsubsection{The groups and the assertion}
\label{subsec:aq-cm-second-groups}

Write
\[
 G=\widehat{\mathrm{GT}},\quad M=\ker\lambda,\quad
 H=H_{\mathbb Q},\quad H^{\mathrm{cyc}}=H\cap M,\quad
 k=\mathbb Q^{\mathrm{ab}}=\mathbb Q(\mu_\infty).
\]
Let
\[
 \begin{gathered}
 K_3=\mathbb Q(\omega),\quad O_3=\mathbb Z[\omega],
 \quad \omega^2+\omega+1=0,\quad \pi_3=1-\omega,\\
 K_4=\mathbb Q(i),\quad O_4=\mathbb Z[i],
 \quad i^2=-1,\quad \pi_4=1+i,\\
 \widehat O_j=O_j\otimes\widehat{\mathbb Z},\qquad
 N_j=\{z\in\widehat O_j^\times:z\bar z=1\},\\
 N_j(4)=\{z\in N_j:z_2\equiv1\pmod{4(O_j\otimes\mathbb Z_2)}\}.
 \end{gathered}
\]
The congruence in \(N_j(4)\) concerns only the dyadic component.
Define the continuous characters
\[
 t_3\bmod\pi_3=(-1)^{\varepsilon_3(t)},\qquad
 w_3\bmod3=i^{m(w)},\quad
 \varepsilon_4(w)=m(w)\pmod2.
\]
The first residue belongs to \(\mathbb F_3^\times=\{1,-1\}\).
For the second, \(O_4/3\simeq\mathbb F_9\), whose norm-one
subgroup is \(\langle i\rangle\simeq C_4\). Put
\begin{equation}\label{eq:c6-cm-E}
 \mathcal E=\{(t,w)\in N_3(4)\times N_4(4):
                    \varepsilon_3(t)=\varepsilon_4(w)\}.
\end{equation}
Both characters are unchanged by conjugating the CM embedding, since
this inverts norm-one elements. Each character is surjective, so
\(\mathcal E\) is an index-two closed subgroup of the product.

Use the fixed signed matrices
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\quad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
For \(g\in M\), the prescribed frames are
\[
 T_g=q(A_g)^{-1}D_g,\qquad W_g=q(\beta_g)^{-1}D_g.
\]
We prove
\begin{equation}\label{eq:c6-cm-main-image}
 (T,W)(M)=(T,W)(H^{\mathrm{cyc}})=\mathcal E.
\end{equation}
Their joint kernel \(C_{\mathrm{CM}}\) in \(M\) is closed and
\(G\)-normal, and, for
\(L_{\mathrm{CM}}=K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}\),
\begin{equation}\label{eq:c6-cm-main-quotient}
 G=C_{\mathrm{CM}}H,\qquad
 \iota^{-1}(C_{\mathrm{CM}}\cap H)=G_{L_{\mathrm{CM}}},\qquad
 G/C_{\mathrm{CM}}\simeq\operatorname{Gal}(L_{\mathrm{CM}}/\mathbb Q).
\end{equation}
Here \(\iota:G_{\mathbb Q}\to H\) is the arithmetic map; the
middle assertion is stated as a preimage so that no additional
faithfulness premise is hidden in the notation.

\subsubsection{Homomorphisms, dyadic normalization, and normality}
\label{subsec:aq-cm-second-normality}

The pure subgroup is \(F=F(u^2,v^2)\) inside the modular group
\(C_2*C_3\), with the specified lift to \(\widehat B_3\).
The fixed frame results give, on \(M\),
\[
 A_g\in\widehat F',\quad
 \Phi_g(uv)=A_g(uv)A_g^{-1},\quad
 \Phi_g(uvu)=\beta_g(uvu)\beta_g^{-1},
\]
with signed equalities and unique pure frames. They also give
\[
 [\beta_g]=(-\rho_2(g),-\rho_2(g))
 \quad\hbox{in }\widehat F^{\mathrm{ab}},
 \qquad \rho_2(M)\subset2\widehat{\mathbb Z}.
\]
Changing both occurrences to the historical signed coordinate does
not affect the evenness used below.

For later conjugation it is useful to construct the intertwiner on
all of \(G\). At a coefficient prime \(\ell\), the two images of
the braid generators have the form
\[
 U^{\lambda_h},\qquad B=q\Phi_h(v),
\]
where \(B\) has trace two and determinant one and these two matrices
satisfy the braid relation. Conjugate first by
\(\operatorname{diag}(\lambda_h^{-1},1)\). The first matrix
becomes \(U\). The same direct braid calculation as in the
earlier multiplier-one proof says that the lower-left entry \(c\)
of the second matrix satisfies \(c(c+1)=0\). If \(c=0\), the
trace, determinant and braid equations force that matrix to be
\(U\). This would give a procyclic image of an automorphism of
\(\widehat B_3\), contradicting the surjective signed image
\(\operatorname{SL}_2(\mathbb Z_\ell)\). Hence \(c=-1\), and
the second matrix is \(U^bLU^{-b}\) for a unique integral \(b\).
Thus there is a unique upper triangular matrix
\[
 D_h=\begin{pmatrix}\lambda_h&b_h\\0&1\end{pmatrix}
 \quad\hbox{such that}\quad q\Phi_h=\operatorname{Ad}(D_h)q.
\]
The entries are continuous functions of the two braid images. The
construction at all primes gives one adelic matrix. Its uniqueness
and \(\Phi_{gh}=\Phi_g\Phi_h\) imply
\begin{equation}\label{eq:c6-cm-D-law}
 D_{gh}=D_gD_h.
\end{equation}

On \(M\), the signed frame equations make \(T_g\) centralize
\(R\) and \(W_g\) centralize \(S\). Their centralizer orders are
exactly \(\widehat{\mathbb Z}[R]\) and
\(\widehat{\mathbb Z}[S]\), identified with \(\widehat O_3\)
and \(\widehat O_4\). Determinant is the corresponding norm.
The preceding cubic congruences give
\[
 D_{g,2}\equiv I\pmod8,\qquad T_{g,2}\equiv I\pmod4.
\]
For the harmonic congruence, the images of \(u^2,v^2\) commute
modulo four. Therefore the displayed abelianization of \(\beta_g\)
and the evenness of \(\rho_2\) imply
\[
 q(\beta_g)_2\equiv U^{-2\rho_2(g)}L^{-2\rho_2(g)}
                    \equiv I\pmod4.
\]
It follows that \(W_{g,2}\equiv I\pmod4\). Both matrices have
determinant one, so
\[
 (T_g,W_g)\in N_3(4)\times N_4(4).
\]
Uniqueness of the pure frames gives
\[
 A_{gh}=\Phi_g(A_h)A_g,\qquad
 \beta_{gh}=\Phi_g(\beta_h)\beta_g\qquad(g,h\in M).
\]
Together with \eqref{eq:c6-cm-D-law}, these imply
\(T_{gh}=T_gT_h\) and \(W_{gh}=W_gW_h\). These are continuous
homomorphisms of the full multiplier kernel.

We next check conjugation on that full domain. Fix \(h\in G\).
For the cubic factor choose a lift \(B_h\) of a modular conjugator
such that
\[
 \Phi_h(uv)=B_h(uv)^{\lambda_h}B_h^{-1}.
\]
Such a conjugator exists by the proved torsion theorem in
\(C_2\amalg C_3\). Its permutation can be fixed to be the identity
when \(\lambda_h=1\pmod3\) and a fixed transposition when
\(\lambda_h=-1\pmod3\), by multiplication by a power of the
order-three factor. The equality lifts from the modular quotient:
both sides have braid exponent sum \(2\lambda_h\), so a central
discrepancy has exponent \(6e=0\), and hence is trivial.
For the harmonic factor take \(B_h=\beta_h\); similarly
\[
 \Phi_h(uvu)=\beta_h(uvu)^{\lambda_h}\beta_h^{-1}.
\]
Put \(K_h=q(B_h)^{-1}D_h\) in either case. In the cubic case
\(K_hRK_h^{-1}=R^{\lambda_h\bmod3}\); in the harmonic case
\(K_hSK_h^{-1}=S^{\lambda_h\bmod4}\).

Here is the full cocycle calculation, so that normality does not
depend on an omitted inner factor. For \(g\in M\), set
\(g'=hgh^{-1}\), and let \(C_g\) denote \(A_g\) or
\(\beta_g\). Direct substitution in the conjugated torsion
equation gives
\begin{equation}\label{eq:c6-cm-conjugator-law}
 C_{g'}=\Phi_{g'}(B_h^{-1})\Phi_h(C_g)B_h.
\end{equation}
Its modular projection is pure, so uniqueness identifies it with
the required frame. For the cubic lift, the right side has exponent
sum zero because \(\lambda_{g'}=1\) and \(A_g\in\widehat F'\);
the same central-discrepancy argument gives the signed equality.
For the harmonic lift all terms lie in the designated free subgroup,
on which the modular projection is injective, so the equality is
already exact there.
Applying \(q\), using \(D_{g'}=D_hD_gD_h^{-1}\), and taking
the corrected frame gives
\[
 q(C_{g'})^{-1}D_{g'}
 =q(B_h)^{-1}D_h\bigl(q(C_g)^{-1}D_g\bigr)D_h^{-1}q(B_h).
\]
Consequently
\begin{equation}\label{eq:c6-cm-conjugation}
 T_{hgh^{-1}}=T_g^{\chi_{-3}(\lambda_h)},\qquad
 W_{hgh^{-1}}=W_g^{\chi_{-4}(\lambda_h)}.
\end{equation}
Indeed the normalizer acts as the identity or conjugation on its
quadratic order, and conjugation is inversion on norm-one elements.
The signs here are the characters determined by the residues modulo
three and four. In particular each kernel, and their intersection
\(C_{\mathrm{CM}}\), is closed and \(G\)-normal.

\subsubsection{The human CM input and the actual adelic images}
\label{subsec:aq-cm-second-images}

Consider the two curves
\[
 E_3:y^2=x^3+1,\qquad E_4:y^2=x^3-x.
\]
Their displayed automorphisms
\((x,y)\mapsto(\omega x,y)\) and
\((x,y)\mapsto(-x,iy)\) generate their maximal CM orders over
\(K_3,K_4\). The Gaussian and Eisenstein orders are norm Euclidean:
nearest-point reduction in the square or triangular lattice gives a
remainder of smaller norm. Hence their ideal class groups are trivial.
Their Tate modules are free of rank one over the corresponding
completed orders, by the CM lattice description. Write
\[
 \rho_j:G_{K_j}\longrightarrow\widehat O_j^\times
\]
for the actual integral Tate representations in a fixed CM embedding.
All endomorphisms are defined over \(K_j\), so these representations
are abelian. Their determinants are norms and equal the cyclotomic
character by the Weil pairing
\cite[Theorem~23.23, pp.~10--11]{C6ASutherlandWeil2025}.

The human input is the CM ray-class theorem, including the exceptional
unit groups. Ghate, Lemma~7.2, p.~14, Proposition~8.1, p.~15,
and Theorem~8.3, p.~16 with proof on pp.~18--20
\cite{C6AGhateCM2000}, state that the Weber values on \(E[\mathfrak m]\) generate the
\(\mathfrak m\)-ray class field, and that the full torsion
extension is abelian over the Hilbert class field. Here that Hilbert
class field is \(K_j\). The Weber functions are nonzero scalar
multiples of \(x^3\) and \(x^2\), respectively; their fibers
are precisely the orbits of \(O_j^\times=\mu_6,\mu_4\).
Class-field reciprocity identifies the ray class group, in class
number one, with
\begin{equation}\label{eq:c6-cm-ray-quotient}
 (O_j/\mathfrak m)^\times/\operatorname{im}(O_j^\times).
\end{equation}
This elementary quotient also follows directly by choosing a
generator of every ideal prime to \(\mathfrak m\); changing the
generator multiplies its residue by a global unit. The Artin map and
the exhaustion of finite abelian extensions by ray class fields are
the precise class-field inputs, stated in Ghate, Section~5,
pp.~5--6 \cite{C6AGhateCM2000}. None of these inputs asserts surjectivity of an uncorrected
Tate representation onto all adelic units.

Let \(C_j=\rho_j(G_{K_j})\). The theorem and
\eqref{eq:c6-cm-ray-quotient} imply that
\[
 C_j\longrightarrow\widehat O_j^\times/O_j^\times
\]
is surjective. At a finite modulus this follows from the Weber field:
an element fixes all Weber values exactly when its action on an
\(O_j/\mathfrak m\)-generator is multiplication by a global unit.
Passing to all moduli uses compactness; compatible approximate lifts
have a convergent subnet, and the set of global units is finite.

Small torsion points determine the actual lift of this quotient.
For \(E_3\), all two-torsion points are defined over \(K_3\),
and
\[
 E_3[\pi_3]=\{O,(0,1),(0,-1)\}\subset E_3(K_3).
\]
The latter equality follows by solving \([\omega]P=P\).
Therefore
\[
 C_3\subset C_3^0:=
 \{a\in\widehat O_3^\times:a_2\equiv1\pmod2,
                              \ a_3\equiv1\pmod{\pi_3}\}.
\]
The map
\[
 \mu_6\longrightarrow(O_3/2)^\times\times(O_3/\pi_3)^\times
                  \simeq C_3\times C_2
\]
is an isomorphism: the powers of \(\omega\) supply the first
factor and the sign supplies the second. Hence every unit coset has
exactly one representative in \(C_3^0\). The preceding
surjectivity now proves
\begin{equation}\label{eq:c6-cm-raw-C3}
 C_3=C_3^0.
\end{equation}

For \(E_4\), put \(P=(i,1-i)\). The group law gives
\[
 [1+i]P=(1,0),\qquad [1+i]^2P=(0,0),\qquad [1+i]^3P=O.
\]
Thus \(P\) generates the rank-one \(O_4/\pi_4^3\)-module
\(E_4[\pi_4^3]\), and this whole subgroup is defined over
\(K_4\). Therefore
\[
 C_4\subset C_4^0:=
 \{a\in\widehat O_4^\times:a_2\equiv1\pmod{\pi_4^3}\}.
\]
The unit group of \(O_4/\pi_4^3\) has order four, and reduction
maps \(\mu_4\) isomorphically to it. Indeed \(i\) has order
four there, since \(i^2-1=-2\) has \(\pi_4\)-valuation two.
So \(C_4^0\) is again the unique representative subgroup, and
\begin{equation}\label{eq:c6-cm-raw-C4}
 C_4=C_4^0.
\end{equation}

The Weber theorem and the abelianness of the torsion extension also
give
\[
 K_j(E_j[\mathrm{tors}])=K_j^{\mathrm{ab}}.
\]
These are already the division fields over \(\mathbb Q\):
the two-torsion of \(E_3\) contains \(\omega\), and the point
\(P\) above contains \(i\). Thus
\begin{equation}\label{eq:c6-cm-full-fields}
 \mathbb Q(E_j[\mathrm{tors}])=K_j^{\mathrm{ab}}.
\end{equation}

Since the determinant is the cyclotomic character, restriction from
\(G_{K_j}\) to \(G_k\) takes the exact norm-one kernel of
\eqref{eq:c6-cm-raw-C3} or \eqref{eq:c6-cm-raw-C4}. In the
Gaussian case this is exactly \(N_4(4)\). To check the delicate
dyadic condition, write
\(a=1+\pi_4^3(u+vi)\) with \(u,v\in\mathbb Z_2\).
Then
\[
 a\bar a=1-4(u+v)+8(u^2+v^2).
\]
Norm one forces \(u+v\) even, so \(u+vi\) is divisible by
\(\pi_4\) and \(a\equiv1\pmod{\pi_4^4}=1\pmod4\).
The converse inclusion is immediate. Therefore
\begin{equation}\label{eq:c6-cm-rho4-image}
 \rho_4(G_k)=N_4(4).
\end{equation}

For \(E_3\) the uncorrected image is
\begin{equation}\label{eq:c6-cm-A3}
 A_3:=\rho_3(G_k)=
 \{a\in N_3:a_2\equiv1\pmod2,\ a_3\equiv1\pmod{\pi_3}\}.
\end{equation}
Every such \(a_2\) is \(\pm1\) modulo four. Indeed, writing
\(a_2=A+B\omega\) modulo four gives \(A\) odd and \(B\)
even; the norm equation \(A^2-AB+B^2=1\pmod4\) excludes
\(B=2\pmod4\). Denote this dyadic sign by \(\kappa(a)\).
The fourth-division point in the separate eighth-division proof has
first coordinate in \(k\) and second coordinate a nonzero
\(k\)-multiple of \(\alpha=3^{1/4}\). Hence, for an actual
\(\sigma\in G_k\),
\[
 \kappa(\rho_3(\sigma))=\frac{\sigma(\alpha)}\alpha.
\]
Define the corrected representation
\[
 \rho_3^\circ(\sigma)=\kappa(\sigma)\rho_3(\sigma),
\]
where this sign multiplies every coefficient-prime component.
The map
\begin{equation}\label{eq:c6-cm-correction-bijection}
 A_3\longrightarrow N_3(4),\qquad a\longmapsto\kappa(a)a
\end{equation}
is an isomorphism. Its inverse is explicit: for \(t\in N_3(4)\),
put \(e=(-1)^{\varepsilon_3(t)}\), and take \(a=et\).
Then \(a_3=1\pmod{\pi_3}\), \(a_2=e\pmod4\), and
\(\kappa(a)=e\), as required. Consequently
\begin{equation}\label{eq:c6-cm-rho3-image}
 \rho_3^\circ(G_k)=N_3(4),\qquad
 \ker\rho_3^\circ=\ker\rho_3\quad\hbox{on }G_k,
\end{equation}
and
\begin{equation}\label{eq:c6-cm-eps3-alpha}
 (-1)^{\varepsilon_3(\rho_3^\circ(\sigma))}
     =\frac{\sigma(\alpha)}\alpha.
\end{equation}
This proves the kernel statement rather than inferring it from a
quadratic twist. In particular, the global adelic scalar \(-1\)
does not belong to \(A_3\), since it fails the congruence at
\(\pi_3\). Its possible occurrence at a finite dyadic level
does not contradict this fact.

\subsubsection{The common quadratic field and the paired arithmetic image}
\label{subsec:aq-cm-second-intersection}

First we prove the exact intersection, independently of any
projection calculation. Put
\[
 L_\cap=K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}.
\]
Both fields contain \(k\), since \(k/K_j\) is abelian. The
extension \(L_\cap/\mathbb Q\) is Galois. In
\(P=\operatorname{Gal}(L_\cap/\mathbb Q)\), the two distinct
index-two subgroups
\(P_j=\operatorname{Gal}(L_\cap/K_j)\) are abelian.
Their intersection \(B\) is central in \(P\): it centralizes
each \(P_j\), and these two subgroups generate \(P\).
Choose representatives \(x\in P_3\setminus P_4\),
\(y\in P_4\setminus P_3\). Then \(P\) is generated by
\(B,x,y\), the squares \(x^2,y^2\) lie in \(B\), and its
closed commutator subgroup is generated by \([x,y]\). Because
this commutator is central,
\[
 [x,y]^2=[x^2,y]=1.
\]
Thus the commutator subgroup has order at most two. The maximal
abelian subextension of \(L_\cap/\mathbb Q\) is exactly \(k\),
so this commutator subgroup is
\(\operatorname{Gal}(L_\cap/k)\). We have proved
\begin{equation}\label{eq:c6-cm-intersection-upper}
 [L_\cap:k]\le2.
\end{equation}
This argument works for the infinite profinite extension: the
commutator subgroup just exhibited is a finite closed subgroup.

For the opposite inclusion, \(\mathbb Q(i,\alpha)/\mathbb Q(i)\)
is cyclic of degree four. Over \(K_3=\mathbb Q(i\alpha^2)\),
it is abelian as well. Indeed the automorphisms
\[
 a:\ (\alpha,i)\longmapsto(-\alpha,i),\qquad
 b:\ (\alpha,i)\longmapsto(i\alpha,-i)
\]
fix \(i\alpha^2\), are commuting involutions, and generate its
degree-four Galois group over \(K_3\). The degree statements
follow from Eisenstein's criterion for \(X^4-3\) and the
reality of \(\mathbb Q(\alpha)\). Thus \(\alpha\) belongs
to both maximal abelian CM fields. It is not in \(k\): a real
element of an abelian extension of \(\mathbb Q\) has only real
conjugates, whereas \(\alpha\) has the conjugate \(i\alpha\).
Together with \eqref{eq:c6-cm-intersection-upper}, this proves
\begin{equation}\label{eq:c6-cm-intersection}
 K_3^{\mathrm{ab}}\cap K_4^{\mathrm{ab}}=k(\alpha).
\end{equation}

We identify its character on the Gaussian side directly. The
duplication formula on \(y^2=x^3-x\) gives the nonzero
three-torsion equation
\[
 3x^4-6x^2-1=0.
\]
For example, imposing \(x(2P)=x(P)\) gives
\((3x^2-1)^2=12x(x^3-x)\), which is precisely this equation;
the nonzero point then satisfies \(2P=-P\). Put
\[
 d=\sqrt{2+\sqrt3}=\frac{\sqrt6+\sqrt2}{2}\in k.
\]
One of these first coordinates is
\begin{equation}\label{eq:c6-cm-gaussian-x}
 x_0=\frac d\alpha,\qquad
 x_0^2=1+\frac2{\sqrt3}.
\end{equation}
On \(E_4[3]\), a norm-one scalar is a power of \(i\), and
\([i]\) sends \(x\) to \(-x\), while \([-1]\) fixes \(x\).
Since \(d\in k\), \eqref{eq:c6-cm-gaussian-x} proves
\begin{equation}\label{eq:c6-cm-eps4-alpha}
 (-1)^{\varepsilon_4(\rho_4(\sigma))}
       =\frac{\sigma(\alpha)}\alpha\qquad(\sigma\in G_k).
\end{equation}
Replacing the Gaussian CM generator by its inverse leaves this
parity unchanged.

The full arithmetic paired image is now determined, not merely its
two projections. Galois theory for the compositum, using
\eqref{eq:c6-cm-intersection}, identifies
\(\operatorname{Gal}(L_{\mathrm{CM}}/k)\) with the fiber product
of \(\operatorname{Gal}(K_j^{\mathrm{ab}}/k)\) over
\(\operatorname{Gal}(k(\alpha)/k)\). At finite levels this is
the usual extension-of-compatible-automorphisms statement; taking
inverse limits and using compactness proves the full profinite
assertion. Equations \eqref{eq:c6-cm-rho4-image},
\eqref{eq:c6-cm-rho3-image}, \eqref{eq:c6-cm-eps3-alpha}, and
\eqref{eq:c6-cm-eps4-alpha} therefore give
\begin{equation}\label{eq:c6-cm-arithmetic-pair}
 (\rho_3^\circ,\rho_4)(G_k)=\mathcal E,
 \qquad
 \ker(\rho_3^\circ,\rho_4)=G_{L_{\mathrm{CM}}}.
\end{equation}

\subsubsection{Transport to the prescribed integral GT frames}
\label{subsec:aq-cm-second-transport}

We check the actual frame comparison before applying
\eqref{eq:c6-cm-arithmetic-pair}. This is arithmetic throughout.
On \(G_k\), the displayed NTY formula in the preceding cubic
proof is an adelic equality, not only a statement at coefficient two:
\begin{equation}\label{eq:c6-cm-NTY-adelic}
 T_\sigma=(-1)^{\rho_K(\sigma)}
 B_\sigma(R_+,R_+^2),\qquad
 R_+=-R=UL,\qquad
 \rho_K=\rho_3/2-2\rho_2.
\end{equation}
It follows there from \(A_\sigma=h_\sigma^{-1}\),
\(D_\sigma=U^{8\rho_2(\sigma)}\), and the full signed matrix
formula for \(q(h_\sigma)\). The primary input is Nakamura,
Tsunogai and Yasuda, Sections~4.3 and~4.14 and
Theorem~4.16, pp.~443--446, together with the convention in
Section~5, p.~447 \cite{C5ANakamuraTsunogaiYasuda2010}. Their basis \((\bar x_1,\bar x_2)\) is a
full integral Tate basis of the Mordell curve
\(Y^2=X^4-X\), whose origin is \((0,0)\).
The rational origin-preserving isomorphism
\[
 (X,Y)\longmapsto(-1/X,Y/X^2)
\]
identifies that curve with \(E_3\) and its full integral Tate
module. The positive order-six deck matrix is \(R_+\); its
square is \(R^2\), corresponding to the algebraic cubic
automorphism on \(E_3\). Thus the coefficient convention
\(R\mapsto\omega\) uses the single conjugate CM embedding.
It does not introduce an element-dependent unit or a prime-dependent
basis. The ideals, norm groups, and residue signs used above are
unchanged by this fixed conjugation.

On \(G_k\), \(\rho_3\) is even and the sign in
\eqref{eq:c6-cm-NTY-adelic} is
\[
 (-1)^{\rho_K}=(-1)^{\rho_{3,2}/2}
               =\frac{\sigma(\alpha)}\alpha=\kappa(\sigma).
\]
Hence the actual full adelic cubic frame is
\begin{equation}\label{eq:c6-cm-T-arithmetic}
 T_\sigma=\rho_3^\circ(\sigma)
\end{equation}
in that prescribed coefficient marking. The additional cubic-root
twist of the separate cyclic cubic-cover model is not used in this
Mordell-to-\(E_3\) transport.

For the harmonic frame, the human path has endpoint \(1/2\).
Tsunogai and Nakamura, Section~3, Figure~1 on p.~202 and
equation~(2.1) on p.~203 \cite{C5ATsunogaiNakamura2002}, give a path \(r\) from the standard
tangent at zero to \(1/2\) and
\[
 \sigma(r)=g_\sigma^{-1}r.
\]
The exact canonical pure-frame dictionary is
\(\beta_\sigma=g_\sigma^{-1}\). With the reversed path
\(\xi=r^{-1}\), one has \(\sigma\xi=r^{-1}g_\sigma\), so its based displacement is
\[
 (\sigma\xi)^{-1}\xi=g_\sigma^{-1}=\beta_\sigma.
\]
Apply the finite-level path-transport identity already proved in the
preceding arithmetic subsection, equation
\eqref{eq:aq-cubic-arith-a17}, with this endpoint. In precisely
that action convention it says
\begin{equation}\label{eq:c6-cm-harmonic-transport}
 q(\beta_\sigma)=V_\sigma M_{1/2,\sigma}^{-1},\qquad
 q(\beta_\sigma)^{-1}V_\sigma=M_{1/2,\sigma}.
\end{equation}
Here \(M_{1/2,\sigma}\) is the actual Tate action in the
integral basis transported along the fixed path. This uses the
existing path-naturality identity with its order of factors, rather
than assigning an arithmetic action to an abstract centralizer.
The primitive adjacent-branch basis of the Legendre family has
monodromy \(U^2,L^2\). The tangential filtration proof in the
same preceding subsection gives \(V_\sigma=D_\sigma\) at every
coefficient prime on \(G_k\); it does not require \(\rho_2=0\).

Finally, the fiber
\(Y^2=X(X-1)(X-1/2)\) is isomorphic to \(E_4\) by
\begin{equation}\label{eq:c6-cm-Legendre-map}
 (X,Y)\longmapsto(2X-1,2\sqrt2\,Y).
\end{equation}
Indeed
\(8X(X-1)(X-1/2)=(2X-1)^3-(2X-1)\).
The map fixes the origin and is defined over
\(\mathbb Q(\sqrt2)\subset k\), so its coefficients introduce
no arithmetic twist on \(G_k\). Consequently
\begin{equation}\label{eq:c6-cm-W-arithmetic}
 W_\sigma=q(\beta_\sigma)^{-1}D_\sigma=\rho_4(\sigma)
\end{equation}
in the transported full integral marking. The order-four element is
the fixed signed matrix \(S\), and the coefficient convention is
\(S\mapsto i\). This integral identification can also be checked
before taking any completion. The family symmetry
\[
 (X,Y,t)\longmapsto(1-X,iY,1-t)
\]
restricts at \(t=1/2\), after
\eqref{eq:c6-cm-Legendre-map}, to \((x,y)\mapsto(-x,iy)\).
It exchanges the two adjacent branch monodromies. In the fixed
primitive Betti basis its matrix \(J\) therefore conjugates
\(U^2\) to \(L^2\) and \(L^2\) to \(U^2\), as does
\(S\). Their quotient centralizes both matrices; direct
commutation in \(\operatorname{SL}_2(\mathbb Z)\) gives
\(J=\pm S\). Thus the only possible change is the one fixed
inverse CM embedding, already over \(\mathbb Z\), rather than
independent choices at coefficient primes. It preserves
\(N_4(4)\), its kernel, and \(\varepsilon_4\); there is no
suppressed element-dependent scalar sign.

Equations \eqref{eq:c6-cm-T-arithmetic} and
\eqref{eq:c6-cm-W-arithmetic} now transport the full paired
arithmetic image \eqref{eq:c6-cm-arithmetic-pair} to
\begin{equation}\label{eq:c6-cm-framed-arithmetic}
 (T,W)(H^{\mathrm{cyc}})=\mathcal E,
 \qquad
 \iota^{-1}(C_{\mathrm{CM}}\cap H)=G_{L_{\mathrm{CM}}}.
\end{equation}
The second assertion also uses \(k\subset L_{\mathrm{CM}}\):
an arithmetic element in the kernel of both full torsion actions
has cyclotomic multiplier one. Conversely the joint field kernel
fixes both frames by the exact arithmetic comparison.

\subsubsection{Full-GT saturation from the radical kernel}
\label{subsec:aq-cm-second-saturation}

Let
\[
 D=\ker\lambda\cap\bigcap_{q\ {\rm rational\ prime}}\ker\rho_q.
\]
All coordinates here are full \(\widehat{\mathbb Z}\)-valued
Kummer coordinates. The established joint rational Kummer theorem gives
\[
 G=DH,\qquad M=D H^{\mathrm{cyc}}.
\]
We only need to show that \((T,W)(D)\subset\mathcal E\).

The preceding raw-beta calculation on \(D\) identifies the compact
cubic scalar with
\[
 B_d(\omega,\omega)
 =1+(\omega-1)^2\mathcal R_d(\omega,\omega),
\]
where \(\mathcal R_d\) is the actual continuous metabelian
commutator coefficient. Its values are integral at every prime.
The integral compact-cover map has finite cokernel of order three;
its scalar intertwining remains an equality at coefficient three.
One may tensor with \(\mathbb Q_3\) to cancel the injective
map and then use integrality. No inverse integral basis of index
three is being assumed.
The fixed comparison of Section~\ref{sec:aq-cubic-integral-global-comparison} consequently gives
\[
 T_d=e_d B_d(\omega,\omega)^\epsilon,
 \qquad e_d\in\mu_6,\quad \epsilon\in\{1,-1\}
\]
with one fixed orientation and one diagonal unit. By the raw-beta
normalization of Section~\ref{sec:aq-harmonic-finite-comparison}, both the dyadic beta value and
\(T_{d,2}\) are one modulo four. Reduction of \(\mu_6\)
modulo four is injective, so \(e_d=1\). At the prime over three,
the displayed beta formula is one modulo \(\pi_3\), whence
\begin{equation}\label{eq:c6-cm-D-eps3}
 \varepsilon_3(T_d)=0\qquad(d\in D).
\end{equation}
This step uses the full raw scalar and the diagonal-unit statement;
a comparison of quadratic dyadic characters alone would not prove it.

The preceding harmonic finite comparison gives
\(W_{d,3}\bmod3=(-I)^{\eta(d)}\). Its exponent in
\(\langle S\rangle\) is even, so
\begin{equation}\label{eq:c6-cm-D-eps4}
 \varepsilon_4(W_d)=0\qquad(d\in D).
\end{equation}
Thus \((T,W)(D)\subset\mathcal E\). Since both frames are
homomorphisms on \(M\), the factorization
\(M=D H^{\mathrm{cyc}}\) and
\eqref{eq:c6-cm-framed-arithmetic} give
\((T,W)(M)\subset\mathcal E\). The reverse inclusion already
holds on \(H^{\mathrm{cyc}}\). This proves
\eqref{eq:c6-cm-main-image}. It also shows, for every \(g\in M\),
\[
 \varepsilon_3(T_g)=\varepsilon_4(W_g)=\psi_3(g),
\]
because all three characters vanish on \(D\) and agree on the
arithmetic factor.

For \(m\in M\), choose \(h\in H^{\mathrm{cyc}}\) with
\((T_h,W_h)=(T_m,W_m)\). Then \(mh^{-1}\in C_{\mathrm{CM}}\),
so \(M=C_{\mathrm{CM}}H^{\mathrm{cyc}}\). Combining this with
\(G=MH\) gives \(G=C_{\mathrm{CM}}H\). The normality proved
in Subsection~\ref{subsec:aq-cm-second-normality} and the arithmetic kernel in
\eqref{eq:c6-cm-framed-arithmetic} now give the topological
isomorphism in \eqref{eq:c6-cm-main-quotient}. Explicitly,
the inclusion-induced map from \(H\) to \(G/C_{\mathrm{CM}}\)
is surjective with the indicated kernel; compactness and the Hausdorff
property turn its continuous bijection on quotients into a
homeomorphism. This proves the claimed canonical quotient, not just
an abstract isomorphism of its multiplier-one subgroup.

Finally let \(\chi:G\to A\) be a continuous homomorphism to an
abelian topological group, with \(\chi|_H=0\), whose restriction
to \(M\) factors through \((T,W)\). Every frame value of an
\(m\in M\) is realized by an \(h\in H^{\mathrm{cyc}}\), so
\(\chi(m)=\chi(h)=0\). Since \(G=MH\), this proves
\(\chi=0\). No assertion that arbitrary characters factor through
the two frames is made.
\paragraph{Exact algebraic controls.}
Exact calculations verify the Gaussian small-torsion
chain by the elliptic group law, the harmonic fiber isomorphism, the
three-division equation and $\alpha$-recovery, both dyadic norm
congruences, and the Gaussian norm-one group at three. Free-word
reduction checks the full inner-cocycle matrix identity underlying
\eqref{eq:c6-cm-conjugation} before commutative specialization.
Fourteen checks passed. Omitting $\kappa$ is explicitly rejected:
an admissible uncorrected Eisenstein norm-one value with dyadic sign
$-1$ and residue $+1$ at $\pi_3$ has a nonzero $\alpha$-character
and zero uncorrected residue sign. These calculations do not replace
ray-class reciprocity, the profinite intersection argument, or the
geometric comparison.

\paragraph{Human inputs and their checked scope.}
The first arithmetic route uses Milne's integral CM-module and scalar
action on printed p.~119, and the finite reciprocity statement with
its setup on p.~124 \cite[Remark~12.12, Proposition~12.13 and
Theorem~12.27]{C6AMilneMF1997}. The identification
$k=\mathbb Q(\mu_\infty)$ uses Milne's Chapter~I,
Theorem~4.16, pp.~49--50. The class-field exact sequence and
exhaustion by ray class fields are his Chapter~V, Theorem~1.7
with proof, pp.~150--151, and Theorems~3.5--3.6 with Remark~3.8,
p.~158 \cite{MilneCFT}. The finite-to-adelic argument and each local
ratio calculation are proved here.

For the second route, Ghate's Section~7 gives the Weber function
and its automorphism fibers; Lemma~7.2 and its proof are on printed
p.~14. Proposition~8.1 and its proof, p.~15, concern the full
torsion field over the Hilbert class field $H=K(j(E))$. The caveat
on p.~16 concerns abelianness over $K$. Here the two class numbers
are one, so $H=K_j$, and the displayed maximal-order endomorphisms
are defined over $K_j$. Both the upper containment in $K_j^{\mathrm{ab}}$
and the lower containment from all Weber ray-class fields therefore
apply. Theorem~8.3 is stated on p.~16 and proved on pp.~18--20;
its Frobenius input, Proposition~8.4 with proof, occupies pp.~16--18.
These proofs, together with the class-field preliminaries
on pp.~5--6, are in the notes \cite{C6AGhateCM2000}, which state
the adelic main theorem in Section~9 without proof.

The harmonic path is fixed by Tsunogai and Nakamura's Figure~1,
p.~202, and equation~(2.1), p.~203; equation~(2.3) on the latter
page checks its abelianization sign \cite{C5ATsunogaiNakamura2002}.
The reversed path used above
is what gives the displayed displacement and the exact order of
the transported matrices. The marked cubic arithmetic formula is
the earlier input from Nakamura, Tsunogai and Yasuda,
Sections~4.3 and~4.14, Theorem~4.16 and its proof, pp.~443--446,
with the convention in Section~5, p.~447
\cite{C5ANakamuraTsunogaiYasuda2010}.
The primitive tangential filtration uses the Galois-compatible
Tate uniformization in Papikian's Theorem~2.2 and following
discussion, pp.~3--4 \cite{C5APapikian2004}. The free-product
torsion and centralizer interface is the earlier use of
Herfort and Ribes, Theorems~A--B, p.~155
\cite{C5AHerfortRibes1985}. These human results are used within
their arithmetic or geometric scopes. The local images, the
common quadratic field, the diagonal normalization, full-GT
normality and saturation, and the character consequence are
the arguments printed in the two proofs above.
\space
\section{The actual radical--CM discrepancy and the eighth root of three}
\label{sec:c6gate-actual}

We now compare the two constructed arithmetic quotients on the exact
common field. The first proof identifies the quartic character before
the eighth-root action; the second computes both actions from an
explicit Gaussian three-torsion point. Both complete derivations are
printed.
The earlier joint Kummer, finite-character and eight-division results
are inputs, with their full proofs already printed. 
The statements are in \cite[\S23]{C5AArithmeticQuotient2026}.

The global vanishing used at the final step is
Corollary~\ref{cor:aq-global-finite-defects-zero}. The proof first
identifies its actual character with the field discrepancy.

\subsection{First proof: quartic calibration and the positive eighth root}
\proofanchor{prop:c6gate-actual-defect:proof-first}
\subsubsection{The actual maps to the common arithmetic field}

Write
\[
 G=\widehat{\mathrm{GT}},\qquad H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad
 D=\ker\lambda\cap\bigcap_{q\ {\rm prime}}\ker\rho_q.
\]
We also use $N=\ker(\lambda,\rho_2)$ and
$H^{\mathrm{cyc}}=H\cap M$.
Thus $D$ is the subgroup called $D_{\mathrm{rad}}$ in the
canonical simultaneous Kummer theorem; it is not the kernel of
only one selected dihedral coordinate.  That theorem supplies
$G=DH$.  Set
\[
\begin{gathered}
 k=\mathbb Q^{\mathrm{ab}},\quad
 K_3=\mathbb Q(\sqrt{-3}),\quad K_4=\mathbb Q(i),\\
 L_{\mathrm{rad}}=k(q^{1/n}:q\ {\rm prime},n\geq1),\quad
 L_{\mathrm{CM}}=K_3^{\mathrm{ab}}K_4^{\mathrm{ab}}.
\end{gathered}
\]
All rational radicals are the fixed compatible positive roots.
Theorem~\ref{thm:c6rc-field} gives
\begin{equation}\label{eq:c6gate-common-field}
 L_{\mathrm{rad}}\cap L_{\mathrm{CM}}
 =I=k(q^{1/12}:q\ {\rm prime},\,2^{1/8},3^{1/8}),
\end{equation}
\[
 C:=\operatorname{Gal}(I/k)
   =(\mathbb Z/12)_{\{2,3\}}^2
        \times\prod_{q\ne2,3}\mathbb Z/6.
\]
Put $n_2=n_3=12$ and $n_q=6$ for $q\ne2,3$.

There are now two \emph{constructed} continuous arithmetic quotient
maps
\begin{equation}\label{eq:c6gate-two-maps}
 r_{\mathrm{rad}}:G\longrightarrow
     A_{\mathrm{rad}}:=\operatorname{Gal}(L_{\mathrm{rad}}/\mathbb Q),
\end{equation}
\[
 r_{\mathrm{CM}}:G\longrightarrow
     A_{\mathrm{CM}}:=\operatorname{Gal}(L_{\mathrm{CM}}/\mathbb Q).
\]
The first is the canonical simultaneous Kummer map and has kernel
$D$. The second is the quotient by the closed normal subgroup
\[
 C_{\mathrm{CM}}
  =\ker\bigl((T,W):M\longrightarrow N_3(4)\times N_4(4)\bigr),
\]
with the actual identification of $G/C_{\mathrm{CM}}$ proved in
Theorem~\ref{thm:c6cm-complete}.  Both maps restrict on $H$
to actual Galois restriction, and both induce $\lambda$ on
$\operatorname{Gal}(k/\mathbb Q)$.

Let $A_I=\operatorname{Gal}(I/\mathbb Q)$ and define
\begin{equation}\label{eq:c6gate-a-b}
 a=\operatorname{res}_{I}\circ r_{\mathrm{rad}},\qquad
 b=\operatorname{res}_{I}\circ r_{\mathrm{CM}}.
\end{equation}
These definitions use restriction maps between identified actual
Galois groups.  In particular $b$ is not defined by choosing
independent arithmetic lifts of the two CM projections.
Its value is independent of every such choice because the joint
arithmetic kernel has been identified.

Here is an explicit model that also fixes the normalization outside
$M$.  Let $m_q=2n_q$, so $m_2=m_3=24$ and $m_q=12$ otherwise.
The simultaneous derived-subgroup calculation for the common
field identifies
\begin{equation}\label{eq:c6gate-AI-model}
 A_I=
 \left\{(u,(\bar t_q)_q):
    u\in\widehat{\mathbb Z}^{\times},\
    \bar t_q\in\mathbb Z/m_q,\
    \bar t_q\bmod2=\epsilon_q(u)\right\},
\qquad
 (u,t)(v,s)=(uv,t+us).
\end{equation}
Here $\epsilon_q$ is the quadratic character of
$\mathbb Q(\sqrt q)$, and the coordinate $\bar t_q$ acts on
$q^{1/m_q}$ with exponent $\bar t_q$.
This is the quotient of the actual simultaneous affine Kummer
group by
$(24\widehat{\mathbb Z})_{\{2,3\}}^2
 \times\prod_{q\ne2,3}12\widehat{\mathbb Z}$.
Thus no coordinate independence beyond that proved simultaneous
calculation is being assumed.

The kernel of $A_I\to\operatorname{Gal}(k/\mathbb Q)$ consists of
the even translation coordinates.  Its $q$-coordinate in $C$
is $\bar t_q/2\pmod{n_q}$, using the isomorphism
$2\mathbb Z/(2n_q)\simeq\mathbb Z/n_q$.
For $a(g)$ the translation is
$\rho_q(g)\pmod{m_q}$.
Write $s_q^{\mathrm{CM}}(g)\pmod{m_q}$ for the translation
of the \emph{actual} element $b(g)$.

\begin{proposition}[The actual crossed discrepancy and the joint gate]
\label{prop:c6gate-actual-defect}
The map
\[
                         d(g)=a(g)b(g)^{-1}
\]
is a continuous $C$-valued crossed homomorphism, zero on $H$,
with
\begin{equation}\label{eq:c6gate-crossed}
                   d(gh)=d(g)+\lambda_gd(h).
\end{equation}
Its exact global coordinate is
\begin{equation}\label{eq:c6gate-global-coordinate}
 d_q(g)=\frac{\rho_q(g)-s_q^{\mathrm{CM}}(g)}2
                      \pmod{n_q}.
\end{equation}
The numerator is even as a residue modulo $2n_q$, because the
two terms have the same quadratic parity.  On $M$ this becomes
\begin{equation}\label{eq:c6gate-M-coordinate}
 d_q(g)=\rho_q(g)/2-\theta_q^{\mathrm{CM}}(g)\pmod{n_q},
\qquad
 \theta_q^{\mathrm{CM}}(g):=s_q^{\mathrm{CM}}(g)/2\pmod{n_q}.
\end{equation}
The second summand $\theta_q^{\mathrm{CM}}$ is the half-coordinate
of the actual CM action; it is distinct from the finite common
sign $\eta$ and from the Ihara character $\eta_3$.

The following are equivalent:
\begin{enumerate}
\item $d=0$ on $G$;
\item the joint radical--CM images of $G$ and $H$ are equal;
\item $G=(D\cap C_{\mathrm{CM}})H$.
\end{enumerate}
In general the exact conjugation formula is
\begin{equation}\label{eq:c6gate-full-conjugation}
 d(ghg^{-1})=(1-\lambda_h)d(g)+\lambda_gd(h).
\end{equation}
For $h\in M$, and in particular for $h\in D$, it reduces to
$d(ghg^{-1})=\lambda_gd(h)$.
The remaining comparison has exponent dividing twelve: it consists
of one cubic coordinate for every rational prime, one quadratic
coordinate for each prime other than two and three, and one coordinate
modulo four for each of two and three.
\end{proposition}

\begin{proof}
The two maps to $A_I$ have the same cyclotomic projection, so
$ab^{-1}$ lies in $C$.  In the affine model
$(u,t)(u,s)^{-1}=(1,t-s)$, proving
\eqref{eq:c6gate-global-coordinate}.  This division by two is a
division of an even \emph{difference}; the individual half
coordinates are used only on $M$ in \eqref{eq:c6gate-M-coordinate}.

Conjugation on $C$ is multiplication by the cyclotomic multiplier:
$(u,t)(1,z)(u,t)^{-1}=(1,uz)$.
Keeping the order $a(g)=d(g)b(g)$, one obtains
\begin{align*}
 d(gh)
  &=a(g)a(h)b(h)^{-1}b(g)^{-1}\\
  &=d(g)b(g)d(h)b(g)^{-1}.
\end{align*}
Writing the abelian group $C$ additively gives
\eqref{eq:c6gate-crossed}.  The maps agree on $H$ by their actual
arithmetic construction, so $d|_H=0$.
Continuity follows from continuity of the two quotient maps.
Also $d(g^{-1})=-\lambda_g^{-1}d(g)$; substitution into the
crossed law gives \eqref{eq:c6gate-full-conjugation}, including
its correction term when $\lambda_h\ne1$.

The actual joint arithmetic image is
\[
 A_{\mathrm{rad}}\times_{A_I}A_{\mathrm{CM}},
\]
by the field intersection \eqref{eq:c6gate-common-field}.
For completeness, in $G_{\mathbb Q}$ the two field kernels are
closed normal subgroups $P_1,P_2$. Their product is compact and
closed, and has fixed field $I$. If two cosets $xP_1,yP_2$
agree modulo $P_1P_2$, write $x^{-1}y=p_1p_2$; then
$xp_1=yp_2^{-1}$ gives their common lift. This proves the
simultaneous fiber-product assertion, including infinite fields.
The joint image of $G$ contains this arithmetic image. It lies
in the fiber product exactly when its two restrictions to $A_I$
are equal, which is exactly $d=0$. This proves the first two
equivalences. Their common kernel on $G$ is $D\cap C_{\mathrm{CM}}$;
matching a joint image by an element of $H$ proves the final
equivalence. The kernel and $H$ are compact, so no additional
closure is missing from the product.
\end{proof}

There is a useful exact normalization for later use.
For $g=xh$ with $x\in D$ and $h\in H$,
\begin{equation}\label{eq:c6gate-D-normalization}
                             d(g)=d(x).
\end{equation}
Thus $d(G)=d(D)$ is a compact subgroup of $C$: on $D$ the
multiplier is one, so $d|_D$ is a homomorphism.
Its conjugation weight is the multiplier, as in
\eqref{eq:c6gate-full-conjugation}. It is not being treated as
an ordinary homomorphism on all of $G$.

\subsubsection{The quartic coordinate of three}

Put
\[
 \alpha=3^{1/4}>0,\qquad v=(2+\sqrt3)^{1/4}>0,\qquad
 z=3^{1/8}>0.
\]
The restriction $C\to\operatorname{Gal}(k(\alpha)/k)$ is
$d_3\bmod2$, while the restriction to
$\operatorname{Gal}(k(z)/k)$ is $d_3\bmod4$.
Indeed a translation with coordinate $t_3=2c$ acts on
$3^{1/24}$ by $\zeta_{24}^{2c}$, hence on $\alpha$ by
$(-1)^c$ and on $z$ by $i^c$.  These are the specified positive
radical coordinates.

\begin{lemma}[The known quartic compatibility, in the actual field maps]
\label{lem:c6gate-quartic}
One has $d_3\bmod2=0$ on all of $G$.
\end{lemma}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-cubic-harmonic-parity}, with their source credits.}

\begin{proof}
For $g\in M$, choose $\sigma\in H^{\mathrm{cyc}}$ with
$T_\sigma=T_g$ and $W_\sigma=W_g$, using the proved
simultaneous CM image. Then $g\sigma^{-1}\in C_{\mathrm{CM}}$,
so $b(g)$ is the restriction of $\sigma$ to $I$.
The arithmetic coordinate calculation in the complete CM proof
identifies the character of $k(\alpha)/k$ with
$\epsilon_4(W_\sigma)$. Consequently
\[
             \theta_3^{\mathrm{CM}}(g)\bmod2=\epsilon_4(W_g).
\]
For the radical map this character is
$\rho_{3,2}(g)/2\bmod2=\psi_3(g)$.

The two homomorphisms $\epsilon_4\circ W$ and $\psi_3$ on $M$
agree on $N$ by
Proposition~\ref{prop:aq-cubic-harmonic-parity}: its $a_2$ is
exactly the harmonic residue parity and equals $\psi_3$.
They agree on $H^{\mathrm{cyc}}$ by the actual action on
$\alpha$, namely
$\sigma(\alpha)/\alpha=(-1)^{\psi_3(\sigma)}$.
Since $M=NH^{\mathrm{cyc}}$, they agree on all of $M$.
Equation~\eqref{eq:c6gate-M-coordinate} gives $d_3\bmod2=0$
there.  For an arbitrary element of $G$, match its multiplier
by an element of $H$ and apply the crossed law with $d|_H=0$.
This proves the assertion on all of $G$.
\end{proof}

Define the finite crossed coordinate
\[
                      \Delta_3(g)=d_3(g)\bmod4.
\]
Lemma~\ref{lem:c6gate-quartic} places its image in
$2\mathbb Z/4$. The scalar action of every odd multiplier on
this subgroup is the identity. Thus
\begin{equation}\label{eq:c6gate-field-character}
        \chi_3^{\mathrm{field}}(g)=\Delta_3(g)/2
                            \in\mathbb F_2
\end{equation}
is an ordinary continuous quadratic character on all $G$,
zero on $H$. Here division by two denotes the isomorphism
$2\mathbb Z/4\to\mathbb F_2$, not a new half Kummer cocycle
outside the multiplier kernel.

\subsubsection{The exact eighth-root witness}

Choose a Gaussian three-torsion point $P=(x,y)$ with positive
coordinates on $E_4:y^2=x^3-x$, and write
$E_3:y^2=x^3+1$. The chosen point satisfies
\[
                  x^2=1+\frac{2\sqrt3}{3},\qquad y^2=x^3-x.
\]
As verified in the common-field and CM proofs,
$3x^4-6x^2-1=0$ gives $2P=-P$, so $P$ has order three, and
\begin{equation}\label{eq:c6gate-witness}
 y^4=\frac49\sqrt3(2+\sqrt3),\qquad
          \frac{y}{\sqrt{2/3}\,v}=z=3^{1/8}.
\end{equation}
All square roots in the denominator outside $v$ lie in $k$.
The ordinate $y$ belongs to $K_4^{\mathrm{ab}}$, and
$v\in K_3^{\mathrm{ab}}$; these inclusions are part of the proved
common-field calculation, and the second also follows from the
eight-division theorem. The equality in
\eqref{eq:c6gate-witness} is an equality of the actual positive
radicals, not an abstract identification of two quadratic fields.

We use the following exact arithmetic content of
Lemma~\ref{lem:aq-cubic-eight-field}:
\[
 k(E_3[8])=k(\alpha,v),\qquad [k(\alpha,v):k]=4,
\]
and the action table
\[
 \begin{array}{c|rrrr}
 \text{actual Tate scalar modulo eight}&1&3&5&7=-1\\ \hline
 \alpha\text{ multiplier}&1&-1&1&-1\\
 v\text{ multiplier}&1&-1&-1&1 .
 \end{array}
\]
The actual scalar $[-1]$ therefore fixes $v$.
The marked arithmetic correction is
$T_{\sigma,2}=\kappa(\sigma)\varrho_{3,2}(\sigma)$, with
the same diagonal sign $\kappa$.
Consequently, for $\sigma\in H^{\mathrm{cyc}}$,
\begin{equation}\label{eq:c6gate-v-action}
 T_{\sigma,2}\equiv(1+4t)I\pmod8
       \quad\Longrightarrow\quad
 \frac{\sigma(v)}v=(-1)^t.
\end{equation}
Multiplication by $\kappa=-1$ does not change the row for $v$.
The lemma proves this assertion for every Galois lift
of the arithmetic image. Scalar residues are also unchanged by
integral basis conjugation, so this is the same normalized frame
used by the actual CM quotient.

For $g\in M$, its principal dyadic norm-one value has residue
$T_{g,2}\equiv(1+4\tau(g))I\pmod8$.
For completeness, writing a norm-one unit as $1+4a$ makes
$\operatorname{Tr}_{\mathbb F_4/\mathbb F_2}(a\bmod2)=0$,
so $a\bmod2\in\mathbb F_2$; the logarithm satisfies
$\log(1+4a)\equiv4a\pmod8$ and
$1+2\omega\equiv1\pmod2$, which identifies this bit with the
specified $\tau$.

On $D$, the harmonic parity is zero by
Lemma~\ref{lem:c6gate-quartic} or by $\psi_3|_D=0$.
Thus the finite signs are well defined by
\begin{equation}\label{eq:c6gate-finite-signs}
             W_{x,3}\bmod3=(-I)^{w(x)},\qquad
             T_{x,2}\bmod8=(1+4\tau(x))I\quad(x\in D).
\end{equation}
These are the signs $w_3$ and $\tau_3$, with the signed matrices
and integral marking fixed.

\begin{proposition}[Exact identification of the field character]
\label{prop:c6gate-character-identification}
On all of $G$,
\begin{equation}\label{eq:c6gate-exact-character}
                       \boxed{\quad d_3\bmod4=2\chi_3.\quad}
\end{equation}
Here $\chi_3$ is the canonical ordinary quadratic character
defined by $\chi_3|_D=w+\tau$ and $\chi_3|_H=0$.
In particular it is exactly the remaining compatibility character
for $3^{1/8}$ after the quartic coordinate of three is fixed.
On \(D\), the character \(w+\tau\) is invariant under conjugation by
\(G\), is zero on \(D\cap H\), and has that unique ordinary
continuous extension vanishing on \(H\). Moreover, on \(D\),
\[
 \tau_3(x)=\tau(x)
 =\frac{B_{x,2}(\omega,\omega)-1}{4}\pmod2
 \in\mathbb F_2\subset\mathbb F_4,
\]
with the raw scalar congruent to one modulo four before division.
\end{proposition}
\sourcecredit{The component results used here are Proposition~\ref{prop:aq-harmonic-finite-global}, with their source credits.}

\begin{proof}
Fix $x\in D$. Choose $\sigma\in H^{\mathrm{cyc}}$ with
$T_\sigma=T_x$ and $W_\sigma=W_x$, using the complete paired CM
image.  The normal-quotient construction, rather than a choice
of unrelated projections, gives
$r_{\mathrm{CM}}(x)=r_{\mathrm{CM}}(\sigma)$ and hence
$b(x)=\sigma|_I$.

The exact harmonic comparison $W_\sigma=\varrho_4(\sigma)$,
together with \eqref{eq:c6gate-finite-signs}, sends the
three-torsion point $P$ to $(-1)^{w(x)}P$.
It sends its actual ordinate to $(-1)^{w(x)}y$.
By \eqref{eq:c6gate-v-action}, the denominator factor $v$ is
sent to $(-1)^{\tau(x)}v$, while $\sqrt{2/3}$ is fixed.
Using the witness \eqref{eq:c6gate-witness} gives
\[
                    b(x)(z)=(-1)^{w(x)+\tau(x)}z.
\]
Since $x\in D$, the radical restriction $a(x)$ is the identity.
The positive coordinate of the CM action on $z$ is therefore
$\theta_3^{\mathrm{CM}}(x)\equiv2(w(x)+\tau(x))\pmod4$.
The order $d=ab^{-1}$ gives
\[
 d_3(x)\equiv-2(w(x)+\tau(x))
           =2(w(x)+\tau(x))\pmod4.
\]
The last equality uses $-2=2$ modulo four; it is not a reversal
of the definition of the crossed discrepancy.
Thus $\chi_3^{\mathrm{field}}|_D=w+\tau$.

The field character in \eqref{eq:c6gate-field-character} is
already an ordinary continuous homomorphism on $G$ and is zero
on $H$.  There is at most one such extension of $w+\tau$:
for $g=xh$ with $x\in D$, $h\in H$, its value must be
$w(x)+\tau(x)$, since $G=DH$.
The canonical extension constructed in
Proposition~\ref{prop:aq-harmonic-finite-global} has exactly these
restrictions.  Therefore
$\chi_3^{\mathrm{field}}=\chi_3$ on all of $G$,
which is \eqref{eq:c6gate-exact-character}.
\end{proof}

The constructed field character is an ordinary homomorphism on \(G\),
so its restriction to \(D\) is invariant under conjugation by \(G\).
It is zero on \(D\cap H\), and the factorization \(G=DH\) proves
uniqueness of its ordinary extension that vanishes on \(H\).
The raw scalar formula is supplied by
Lemma~\ref{lem:aq-harmonic-finite-raw-beta}:
\begin{equation}\label{eq:c6gate-native-raw}
 \tau_3(x)=\tau(x)
      =\frac{B_{x,2}(\omega,\omega)-1}{4}\pmod2
                  \in\mathbb F_2\subset\mathbb F_4
                  \qquad(x\in D).
\end{equation}
That lemma proves the raw congruence
$B_{x,2}(\omega,\omega)\equiv1\pmod4$ on $D$ and removes the
entire finite root-of-unity factor before dividing by four.
The formula is not inferred by discarding an unspecified
$\mu_3$ factor.  Its stated domain remains $D$.

\subsubsection{The consequence of the proved global finite comparison}

\begin{theorem}[Complete eighth-root compatibility of three]
\label{thm:c6gate-eighth-three}
For every $x\in D$, the signs in
\eqref{eq:c6gate-finite-signs} satisfy $w(x)=\tau(x)$.
The actual radical and CM restrictions to $k(3^{1/8})$ agree
on all of $G$, or equivalently
\begin{equation}\label{eq:c6gate-d3-zero}
                              d_3(g)\equiv0\pmod4
                              \qquad(g\in G).
\end{equation}
\end{theorem}
\sourcecredit{The component results used here are Corollary~\ref{cor:aq-global-finite-defects-zero}, with their source credits.}

\begin{proof}
Corollary~\ref{cor:aq-global-finite-defects-zero} proves
$\chi_3=0$ on $G$, with its actual canonical extension, and
$w=\eta=\tau$ on $D$.
The exact field identification
\eqref{eq:c6gate-exact-character} gives
\eqref{eq:c6gate-d3-zero}.
Because $a$ and $b$ have the same cyclotomic projection,
their restrictions to $k(z)$ agree exactly when their ratio
acts trivially on $z$, which is precisely this modulo-four
coordinate condition.
\end{proof}

The newly removed part of the discrepancy is exactly the dyadic
part of its rational-three coordinate.  This argument yields
the precise containment
\[
 d(G)\subset
 (\mathbb Z/12)_{\{2\}}\times
 (4\mathbb Z/12)_{\{3\}}\times
          \prod_{q\ne2,3}\mathbb Z/6.
\]
It asserts neither equality with this displayed subgroup nor
vanishing of every remaining coordinate.  Full compatibility on
$I$ is still the separate, exact condition $d=0$ of
Proposition~\ref{prop:c6gate-actual-defect}.  No vanishing of the
entire relative quotient is inferred from this one field coordinate.

\paragraph{Human-method boundary.}
The arithmetic radical quotient rests on the classical
quadratic-entanglement Kummer calculation, as cited and proved
at the needed simultaneous scope in
Lemma~\ref{lem:aq-joint-rational-kummer}.
The completed CM derivation uses Milne's integral scalar CM
action and finite torsion reciprocity, with the additional
primary-unit and paired-image arguments printed there.
The published inputs are Remark 12.12 and
Proposition 12.13, p.~119, and Theorem 12.27, p.~124, of
\cite{C6AMilneMF1997}, together with the ray-class exact sequence
and class-field existence in Chapter V, Theorem 1.7,
pp.~150--151, and Theorems 3.5--3.6, p.~158, of
\cite{MilneCFT}. These statements do not by themselves assert
the paired CM image; that simultaneous assertion was proved
in the preceding CM theorem and is explicitly used above.
The arithmetic cubic frame correction underlying
\eqref{eq:c6gate-v-action} is the marked
Nakamura--Tsunogai--Yasuda formula, used only on actual Galois
elements: equations (1.1)--(1.2), p.~432; Definition 4.7 and
equation (4.8), pp.~443--444; the integral action (4.15) and
Theorem 4.16, pp.~445--446
\cite{C5ANakamuraTsunogaiYasuda2010}.
Its exact sign and the actual action on $v$ are retained in the
eight-division lemma. The passage from these
arithmetic facts to $d_3\bmod4=2\chi_3$ uses the constructed
full-GT quotient maps and the proved global character comparison;
the human arithmetic formula is not extended to arbitrary GT.

\subsection{Second proof: direct field actions and the exact zero locus}
\proofanchor{prop:c6gate-actual-defect:proof-second}
\proofanchor{prop:c6gate-character-identification:proof-second}
\proofanchor{thm:c6gate-eighth-three:proof-second}
\subsubsection{The actual field maps and their coordinates}

Put
\[
 \begin{gathered}
 G=\widehat{\mathrm{GT}},\qquad
 H=\iota(G_{\mathbb Q}),\qquad M=\ker\lambda,\qquad
 k=\mathbb Q^{\mathrm{ab}}=\mathbb Q(\mu_\infty),\\
 D=\ker\lambda\cap\bigcap_{q\in\mathcal P}\ker\rho_q,\qquad
 L_{\mathrm{rad}}=
 \mathbb Q(\mu_\infty,q^{1/n}:q\in\mathcal P,\ n\geq1),\\
 L_{\mathrm{CM}}=K_3^{\mathrm{ab}}K_4^{\mathrm{ab}},\qquad
 K_3=\mathbb Q(\sqrt{-3}),\quad K_4=\mathbb Q(i).
 \end{gathered}
\]
All rational radicals are the positive compatible roots, and the
coordinates \(\rho_q\) have the corresponding positive-root sign.
The two established quotient maps are actual arithmetic maps:
\[
 \begin{split}
 r_{\mathrm{rad}} &:G\longrightarrow
       \operatorname{Gal}(L_{\mathrm{rad}}/\mathbb Q),\qquad
       \ker r_{\mathrm{rad}}=D,\\
 r_{\mathrm{CM}} &:G\longrightarrow
       \operatorname{Gal}(L_{\mathrm{CM}}/\mathbb Q),\qquad
       \ker r_{\mathrm{CM}}=C_{\mathrm{CM}}.
 \end{split}
\]
For every \(\sigma\in G_{\mathbb Q}\), their values at
\(\iota(\sigma)\) are the ordinary restrictions of \(\sigma\)
to the displayed fields. In particular these maps are not arbitrary
abstract identifications of isomorphic quotients. Their restrictions
to \(k\) are both \(\lambda\). The CM assertion includes the
corrected integral frames and the exact arithmetic field kernel,
proved in the preceding CM theorem; no faithfulness of
\(\iota\) is needed here.

Theorem~\ref{thm:c6rc-field} gives
\begin{equation}\label{eq:c6-gate-I}
 I=L_{\mathrm{rad}}\cap L_{\mathrm{CM}}
   =k(q^{1/12}:q\in\mathcal P,\ 2^{1/8},3^{1/8}).
\end{equation}
Set
\[
 n_q=\begin{cases}12,&q=2,3,\\6,&q\ne2,3,\end{cases}
 \qquad z_q=q^{1/(2n_q)}.
\]
For \(q=2,3\), the identity of positive real numbers
\[
 q^{1/24}=q^{1/8}/q^{1/12}
\]
shows that \(z_q\in I\); conversely its square and cube are
the two indicated generators. Thus
\[
 I=k(z_q:q\in\mathcal P),\qquad z_q^{n_q}=\sqrt q\in k.
\]
For \(C=\operatorname{Gal}(I/k)\), the specified coordinate
\(c_q\in\mathbb Z/n_q\) is characterized by the actual action
\begin{equation}\label{eq:c6-gate-C-coordinate}
 c(z_q)=\zeta_{n_q}^{\,c_q}z_q.
\end{equation}
The field theorem says that these coordinates give a topological
isomorphism
\[
 C\simeq(\mathbb Z/12)_{\{2,3\}}^2
           \times\prod_{q\ne2,3}\mathbb Z/6.
\]
On an actual element fixing \(k\), this is exactly
\(c_q=\rho_q/2\bmod n_q\). This equality follows directly
from the positive-root convention, since
\(\zeta_{2n_q}^{\rho_q}=\zeta_{n_q}^{\rho_q/2}\).

Write \(B=\operatorname{Gal}(I/\mathbb Q)\). Define the
promised maps by literal field restriction:
\begin{equation}\label{eq:c6-gate-maps}
 a=\operatorname{res}_{I}\circ r_{\mathrm{rad}},\qquad
 b=\operatorname{res}_{I}\circ r_{\mathrm{CM}},\qquad
 d(g)=a(g)b(g)^{-1}.
\end{equation}
Both \(a\) and \(b\) are continuous homomorphisms to \(B\).
They agree on \(H\), and their restrictions to \(k\) agree
on all of \(G\). Consequently
\[
 d:G\longrightarrow C,\qquad d|_H=0,
\]
where the operation in \(C\) is now written additively.

For complete control of the division by two, there is a concrete
coordinate description even outside \(M\). If \(\gamma\in B\),
write
\[
 \gamma(\zeta_m)=\zeta_m^{u},\qquad
 \gamma(z_q)=\zeta_{2n_q}^{t_q}z_q,
 \quad u\in\widehat{\mathbb Z}^{\times},\quad
 t_q\in\mathbb Z/(2n_q).
\]
Since \(z_q^{n_q}=\sqrt q\), the necessary parity is
\[
 t_q\bmod2=\epsilon_q(u),
\]
where \((-1)^{\epsilon_q(u)}\) is the action of \(u\) on
\(\sqrt q\). It is also sufficient: lift the residues
\(t_q\) to the full coordinates with that parity and apply
the established joint rational Kummer surjectivity. Thus these are
the actual coordinates of \(B\), with law
\begin{equation}\label{eq:c6-gate-B-law}
 (u,t)(v,s)=(uv,t+us).
\end{equation}
The description is topological: it is a continuous bijection between
compact and Hausdorff groups. No splitting of the extension of
\(\widehat{\mathbb Z}^{\times}\) by \(C\) is being chosen.

In these coordinates put
\[
 \varrho_q(g)\in\mathbb Z/(2n_q),\qquad
 b(g)(z_q)=\zeta_{2n_q}^{\varrho_q(g)}z_q.
\]
These are defined from the CM field action, not declared equal to
the rational Kummer coordinates. The two maps in
\eqref{eq:c6-gate-maps} are
\[
 a(g)=(\lambda(g),(\rho_q(g)\bmod2n_q)_q),\qquad
 b(g)=(\lambda(g),(\varrho_q(g))_q).
\]
Their coordinate parities agree, so \eqref{eq:c6-gate-B-law}
gives the exact formula
\begin{equation}\label{eq:c6-gate-d-coordinate}
 d_q(g)=\frac{\rho_q(g)-\varrho_q(g)}2\pmod{n_q}.
\end{equation}
This halves an even residue modulo \(2n_q\); changing either
integer representative changes the result by a multiple of \(n_q\).
It does not divide \(\rho_q(g)\) itself on an arbitrary
element of \(G\), where that coordinate can be odd.

\subsubsection{Crossed law and the exact joint-kernel criterion}

Conjugation on \(C\) by either \(a(g)\) or \(b(g)\)
is multiplication by \(\lambda(g)\), coordinate by coordinate.
This follows from \eqref{eq:c6-gate-C-coordinate}, or from
\eqref{eq:c6-gate-B-law}; the noncyclotomic translation cancels
in conjugation. Directly in the possibly nonabelian group \(B\),
\[
 \begin{split}
 a(gh)b(gh)^{-1}
 &=a(g)a(h)b(h)^{-1}b(g)^{-1}\\
 &=d(g)\,b(g)d(h)b(g)^{-1}.
 \end{split}
\]
Thus \(d\) is the continuous crossed homomorphism
\begin{equation}\label{eq:c6-gate-crossed}
 d(gh)=d(g)+\lambda(g)d(h).
\end{equation}
In particular \(d|_M\) is a homomorphism. For \(x\in M\)
and \(g\in G\), its conjugation rule is
\[
 d(gxg^{-1})=\lambda(g)d(x).
\]
The factor \(\lambda\) in the full law cannot in general be
omitted.

Let
\[
 K=D\cap C_{\mathrm{CM}},\qquad
 L=L_{\mathrm{rad}}L_{\mathrm{CM}},\qquad
 r=(r_{\mathrm{rad}},r_{\mathrm{CM}}).
\]
Then \(K\) is closed and normal in \(G\). The arithmetic
paired image is exactly the actual fiber product
\begin{equation}\label{eq:c6-gate-arithmetic-fibre}
 r(H)=
 \operatorname{Gal}(L_{\mathrm{rad}}/\mathbb Q)
 \mathop{\times}_{\operatorname{Gal}(I/\mathbb Q)}
 \operatorname{Gal}(L_{\mathrm{CM}}/\mathbb Q).
\end{equation}
Here is the extension argument for the infinite fields. Given
compatible automorphisms of the two fields, extend the second to
\(\overline{\mathbb Q}\). After this extension, the discrepancy
on \(L_{\mathrm{rad}}\) fixes \(I\). The restriction of
\(G_{L_{\mathrm{CM}}}\) to \(L_{\mathrm{rad}}\) is a
closed subgroup whose fixed field is exactly
\(L_{\mathrm{rad}}\cap L_{\mathrm{CM}}=I\). By profinite
Galois correspondence it is
\(\operatorname{Gal}(L_{\mathrm{rad}}/I)\). A correcting
element therefore makes both prescribed restrictions simultaneous.
This proves \eqref{eq:c6-gate-arithmetic-fibre} without inferring
the paired image from its two projections alone.

An element \(g\in G\) has \(d(g)=0\) precisely when its
two restrictions to \(I\) agree, which by
\eqref{eq:c6-gate-arithmetic-fibre} means that there is an
\(h\in H\) with \(r(h)=r(g)\). Equivalently
\(gh^{-1}\in K\). We obtain the exact equality of subgroups
\begin{equation}\label{eq:c6-gate-zero-locus}
 d^{-1}(0)=KH.
\end{equation}
In particular
\begin{equation}\label{eq:c6-gate-saturation}
 G=KH\quad\Longleftrightarrow\quad d\equiv0.
\end{equation}
The subgroup in \eqref{eq:c6-gate-zero-locus} is closed, either
as a zero set or as the product of two compact subgroups with
\(K\) normal. It is not being asserted normal in \(G\)
merely because it is the zero set of a crossed homomorphism.

Unconditionally, the actual arithmetic kernel has preimage
\(G_L\), and there is a topological isomorphism
\[
 KH/K\simeq H/(H\cap K)\simeq\operatorname{Gal}(L/\mathbb Q).
\]
If the equivalent conditions in \eqref{eq:c6-gate-saturation}
hold, this becomes the corresponding assertion for \(G/K\).
Continuity, compactness and the Hausdorff property supply the
topological qualifications in all these statements.

The established joint radical quotient also gives \(G=DH\).
If \(g=xh\), with \(x\in D\) and \(h\in H\), then
\begin{equation}\label{eq:c6-gate-DH-value}
 d(g)=d(x),\qquad d(x)=-b(x)\quad\hbox{in }C.
\end{equation}
The second assertion uses \(a(x)=1\). Thus the remaining
coordinate calculation can be made on \(D\), while still
referring throughout to the actual restriction map.

\subsubsection{What the quartic and eighth-root coordinates mean}

For \(q=2,3\), let
\[
 \alpha_q=q^{1/4}=z_q^6,\qquad
 r_q=q^{1/8}=z_q^3.
\]
For an arbitrary \(g\in G\), with all exponents reduced in
the indicated finite rings,
\begin{align}
 a(g)(\alpha_q)&=i^{\rho_q(g)}\alpha_q,&
 b(g)(\alpha_q)&=i^{\varrho_q(g)}\alpha_q,
       \label{eq:c6-gate-quartic-actions}\\
 a(g)(r_q)&=\zeta_8^{\rho_q(g)}r_q,&
 b(g)(r_q)&=\zeta_8^{\varrho_q(g)}r_q.
       \label{eq:c6-gate-eighth-actions}
\end{align}
One must take care when composing these actions if
\(\lambda(g)\ne1\). For example,
\[
 b(g)^{-1}(r_q)=
 \zeta_8^{-\lambda(g)^{-1}\varrho_q(g)}r_q,
\]
and \(a(g)\) acts on the displayed root of unity by
\(\lambda(g)\). The two factors therefore cancel exactly,
giving
\begin{equation}\label{eq:c6-gate-d-root-actions}
 d(g)(\alpha_q)=(-1)^{d_q(g)}\alpha_q,
 \qquad d(g)(r_q)=i^{d_q(g)}r_q.
\end{equation}
This proves the formulas on full \(G\), not only on its
multiplier kernel. It also proves that the reduction
\(d_3\bmod4\) is the actual action of the defect on
\(3^{1/8}\). The reduction modulo two is its action on
\(3^{1/4}\). These interpretations depend on
\eqref{eq:c6-gate-d-coordinate}, rather than on a name assigned
to an abstract coordinate.

\subsubsection{An explicit Gaussian ordinate computes the cubic coordinate}

Set
\[
 s=\sqrt3>0,\qquad \alpha=3^{1/4}>0,\qquad
 r_3=3^{1/8}>0,\qquad v=(2+s)^{1/4}>0,
 \qquad c=\sqrt{2/3}>0.
\]
Then
\[
 \alpha=r_3^2,\qquad \alpha^2=s,\qquad
 v^2=\frac{\sqrt6+\sqrt2}{2}\in k,\qquad c\in k.
\]
On \(E_4:y^2=x^3-x\) consider the positive real point
\begin{equation}\label{eq:c6-gate-Gaussian-point}
 P=(x_0,y_0),\qquad
 x_0=\frac{v^2}{\alpha},\qquad y_0=cvr_3.
\end{equation}
The curve equation follows without a radical-phase choice:
\[
 x_0^3-x_0
 =\frac{v^2(v^4-s)}{\alpha^3}
 =\frac{2v^2}{\alpha^3}
 =\frac23v^2\alpha=y_0^2.
\]
Also
\[
 x_0^2=\frac{2+s}{s}=1+\frac2s,
 \qquad 3x_0^4-6x_0^2-1=0.
\]
For a finite point with nonzero ordinate, the tangent formula gives
\[
 x(2P)-x(P)
 =\frac{(3x(P)^2-1)^2-12x(P)(x(P)^3-x(P))}
        {4y(P)^2}.
\]
The numerator is the negative of
\(3x(P)^4-6x(P)^2-1\). Hence \(x(2P)=x(P)\).
The point \(P\) is finite with \(y_0>0\), and
\(2P=P\) would force \(P=O\). Therefore \(2P=-P\)
and \(P\) is nonzero three-torsion. In particular its
coordinates belong to \(K_4^{\mathrm{ab}}\).

The exact identities relevant to the two radicals are
\begin{equation}\label{eq:c6-gate-root-recovery}
 \alpha=\frac{v^2}{x_0},\qquad
 r_3=\frac{y_0}{cv},\qquad
 y_0^4=\frac49s(2+s).
\end{equation}
The equality for \(r_3\) is literal for the indicated positive
roots. If one started with another choice of ordinate, its constant
root-of-unity factor would lie in \(k\) and would cancel in
the following calculation on elements fixing \(k\).

Now take \(x\in D\). The established finite definitions and
normalizations give
\begin{equation}\label{eq:c6-gate-D-frame-values}
 W_{x,3}\bmod3=(-I)^{w(x)},\qquad
 T_{x,2}\bmod8=(1+4\tau(x))I,
\end{equation}
where \(w(x)=\eta(x)\), and the already constructed relative
character has
\begin{equation}\label{eq:c6-gate-relative-definition}
 \chi_3(x)=w(x)+\tau(x),\qquad \chi_3|_H=0.
\end{equation}
We do not use its vanishing in this calculation.

Choose an actual \(\sigma\in G_k\) whose restriction to
\(L_{\mathrm{CM}}\) is \(r_{\mathrm{CM}}(x)\).
Such a lift exists by the actual CM quotient. Its cyclotomic
character is one because \(k\subset L_{\mathrm{CM}}\)
and \(\lambda(x)=1\). The defining equality in that quotient
also gives
\[
 T_{\iota(\sigma)}=T_x,
 \qquad W_{\iota(\sigma)}=W_x.
\]
Every subsequent field action is therefore an actual Galois action.
Its value is independent of the lift because all the coordinates
and radicals used belong to \(L_{\mathrm{CM}}\).

For the Gaussian curve the arithmetic frame is the integral Tate
action in its fixed marking. The scalar in
\eqref{eq:c6-gate-D-frame-values} acts on every point of
\(E_4[3]\) as \([(-1)^{w(x)}]\), independently of the
choice between the two conjugate CM embeddings. Consequently
\begin{equation}\label{eq:c6-gate-y-action}
 \sigma(x_0)=x_0,
 \qquad \sigma(y_0)=(-1)^{w(x)}y_0.
\end{equation}
Since \(v^2\in k\), the first equality and
\eqref{eq:c6-gate-root-recovery} imply
\(\sigma(\alpha)=\alpha\). This verifies the quartic
action as well as the ordinate sign.

For the cubic curve, retain the exact arithmetic comparison
\[
 T_{\sigma,2}=\kappa(\sigma)\rho_{E_3,2}(\sigma),
 \qquad \kappa(\sigma)=\sigma(\alpha)/\alpha\in\{1,-1\}.
\]
Thus the actual action on \(E_3[8]\) is the scalar
\(\kappa(\sigma)(1+4\tau(x))\). The proved
eighth-division theorem says that \([-1]\) fixes \(v\),
while \([5]\) changes its sign. It follows that
\begin{equation}\label{eq:c6-gate-v-action}
 \sigma(v)=(-1)^{\tau(x)}v.
\end{equation}
This retains the NTY correction before using its precisely proved
trivial action on \(v\); the normalized frame has not been
silently substituted for the actual Tate representation.

Combining \eqref{eq:c6-gate-root-recovery},
\eqref{eq:c6-gate-y-action}, and
\eqref{eq:c6-gate-v-action}, and using \(c\in k\), gives
\begin{equation}\label{eq:c6-gate-b-eighth}
 b(x)(3^{1/8})=(-1)^{w(x)+\tau(x)}3^{1/8}.
\end{equation}
On \(D\), \(a(x)=1\), so \(d(x)=b(x)^{-1}\).
Inversion preserves this sign. Equation
\eqref{eq:c6-gate-d-root-actions} now yields
\[
 i^{d_3(x)}=(-1)^{w(x)+\tau(x)},
\]
or equivalently
\begin{equation}\label{eq:c6-gate-coordinate-on-D}
 d_3(x)\pmod4=2\bigl(w(x)+\tau(x)\bigr)
                         =2\chi_3(x)\qquad(x\in D).
\end{equation}
The factor two is forced by the field action: \(d_3\) is the
coordinate \(\rho_3/2\), and a sign on \(3^{1/8}\)
is the even exponent of \(i\). Replacing it by
\(\chi_3\) would give \(i\), rather than \(-1\),
when the sign is nontrivial.

\subsubsection{Extension to full GT and the precise vanishing conclusion}

Both sides of the desired assertion are already defined globally.
Given \(g\in G\), use the established exact factorization
\(g=xh\), where \(x\in D\), \(h\in H\).
Equation \eqref{eq:c6-gate-DH-value} gives \(d(g)=d(x)\).
The relative character is a homomorphism zero on \(H\), so
\(\chi_3(g)=\chi_3(x)\). Applying
\eqref{eq:c6-gate-coordinate-on-D} proves the full-group identity
\begin{equation}\label{eq:c6-gate-global-coordinate}
 \boxed{\ d_3(g)\pmod4=2\chi_3(g)\quad(g\in G).\ }
\end{equation}
No continuous choice of the factor \(h\) is needed. The maps
on both sides were defined before making any factorization, so
there is no ambiguity from a different choice of factors.

In particular \(d_3\bmod4\) takes values in
\(2\mathbb Z/4\). Every cyclotomic unit is odd and hence
acts trivially on this two-element subgroup. Its crossed law is
therefore an ordinary homomorphism law. Division by two inside
\(2\mathbb Z/4\) gives the continuous character
\[
 \frac{d_3\bmod4}{2}:G\longrightarrow\mathbb F_2,
\]
zero on \(H\), and the calculation identifies it with the
previously constructed \(\chi_3\). This is an identification
of that existing global normalization, not a new character given
the same name.

Only now apply the proved
Corollary~\ref{cor:aq-global-finite-defects-zero}, which proves
\(\chi_3=0\) on full \(G\). We obtain
\begin{equation}\label{eq:c6-gate-global-zero}
 d_3\bmod4=0\quad\hbox{on }G.
\end{equation}
Equivalently the two actual restriction maps \(a,b\) agree on
the Galois subfield \(k(3^{1/8})\), for every element of
\(G\). Their agreement on its quartic subfield is included.

The conclusion does not identify their actions on the rest of
\(I\). Explicitly it confines the image of \(d\) to
\[
 (\mathbb Z/12)_{\{2\}}
 \times(4\mathbb Z/12)_{\{3\}}
 \times\prod_{q\ne2,3}\mathbb Z/6.
\]
For example a nonzero abstract element with third-prime coordinate
\(4\in\mathbb Z/12\) fixes \(3^{1/8}\) but need not
fix \(3^{1/12}\). This illustrates the strictness of the
projection only; it is not asserted to occur as a value of \(d\).
In particular \eqref{eq:c6-gate-global-zero} is not a proof of
\(d=0\), and the full joint-kernel saturation in
\eqref{eq:c6-gate-saturation} is not deduced.

\begin{corollary}[The exact zero locus of the crossed discrepancy]
\label{cor:aq-cm-defect-zero-locus}
For \(K=D\cap C_{\mathrm{CM}}\) and
\(L=L_{\mathrm{rad}}L_{\mathrm{CM}}\), one has
\[
 d^{-1}(0)=KH,\qquad
 KH/K\simeq\operatorname{Gal}(L/\mathbb Q).
\]
The subgroup \(KH\) is closed. No normality of that zero locus is
asserted without an additional argument.
\end{corollary}
\begin{proof}
The complete arithmetic fiber-product calculation above says that
\(d(g)=0\) if and only if an element \(h\in H\) has the same two
quotient images as \(g\). This is equivalent to \(gh^{-1}\in K\),
which proves the equality. The joint restriction on \(H\) has
kernel \(H\cap K\) and image \(\operatorname{Gal}(L/\mathbb Q)\).
The first isomorphism theorem and compactness give the stated
topological isomorphism. The product \(KH\) is compact because
\(K\) and \(H\) are compact, and therefore is closed.
\end{proof}

Exact computations check the polynomial identities of
the Gaussian point and its double, the positive radical recovery,
and all 9,216 cases of the finite affine crossed-law model. The two
negative controls detect a missing factor two and an omitted
cyclotomic multiplier. The finite affine examples are not asserted
to be GT elements, and no infinite field or vanishing theorem is
inferred from those finite calculations.
\space
\section{The complete rational-two coordinate of the radical--CM discrepancy}
\label{sec:c6two-complete}

The Gaussian conductors and division fields below identify the entire
rational-two coordinate of the actual radical--CM discrepancy. Two
complete arguments are printed. The first follows the proof in \cite[\S23]{C5AArithmeticQuotient2026}: it uses a quadratic discriminant calculation, the
class-two GT three-cycle on the full subgroup \(N\), and the abelianization
of \(\mathrm{SL}_2(\mathbb F_3)\). The second uses the target statements and the established interfaces. It uses explicit Gaussian integral
generators, the integral norm-one centralizer on the radical kernel, and
the positively marked cubic arithmetic action. The prior CM, Kummer,
raw-beta, and integral-frame theorems are shared inputs; the separate
derivation does not claim independence from those inputs. The statements are \cite[Lemma~23.3 and Theorem~23.4]{C5AArithmeticQuotient2026}.

The arithmetic inputs are used at precise scopes. The conductor--discriminant
formula and its interpretation through the kernel of a character are
\cite[Chapter V, Theorem 3.27 and Remark 3.28, p.~165]{MilneCFT}; Milne
states the formula without its full proof. The ray-class inclusion is
\cite[Chapter V, Theorems 3.5--3.6 and Remark 3.8, p.~158]{MilneCFT}.
Finite complex multiplication reciprocity is used in the form
\cite[Theorem 12.27, p.~124]{C6AMilneMF1997}, and the full Weber-field
argument in the second proof uses
\cite[Lemma 7.2, p.~14; Proposition 8.1, p.~15; Theorem 8.3, p.~16,
with proof on pp.~18--20]{C6AGhateCM2000}.
The different calculation and the positive cubic marking are given their
exact locators where used.

\subsection{Groups, marked frames, and the precise assertion}

Write
\[
 G=\widehat{\mathrm{GT}},\qquad H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad
 H^{\mathrm{cyc}}=H\cap M,
\]
\[
 D=\ker\lambda\cap\bigcap_{q\ {\rm prime}}\ker\rho_q,\qquad
 k=\mathbb Q^{\mathrm{ab}}.
\]
The compatible positive roots are normalized by
\[
 \sigma(q^{1/m})=\zeta_m^{\rho_q(\iota(\sigma))}q^{1/m}.
\]
All Kummer coordinates are full positive
\(\widehat{\mathbb Z}\)-valued coordinates. Their restrictions
to \(M\) are even, so \(\rho_q/2\) is defined on \(M\).
The established factorizations are
\[
 M=N H^{\mathrm{cyc}},\qquad G=DH.
\]
Put
\[
 E_4:y^2=x^3-x,\quad O_4=\mathbb Z[i],\quad \pi_4=1+i,\quad
 E_3:y^2=x^3+1,\quad O_3=\mathbb Z[\omega],\quad
 \omega^2+\omega+1=0.
\]
For the explicit radical actions below, take
\(i=\zeta_4\) and \(\omega=\zeta_3\) in the same fixed
compatible system of roots of unity.
For \(j=3,4\), write
\[
 N_j=\{z\in\widehat O_j^{\times}:z\bar z=1\},\qquad
 N_j(4)=\{z\in N_j:z_2\equiv1\pmod4\}.
\]
Thus only the coefficient-two component is constrained by the
congruence in this notation.

The signed braid representation is fixed by
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 S=ULU,\qquad R=-UL.
\]
For \(F=\widehat F(x,y)\), the word representation has
\(q(x)=U^2\), \(q(y)=L^2\).
On \(M\), the completed frame construction gives continuous
homomorphisms
\begin{equation}\label{eq:c6two-frames}
 T_g=q(A_g)^{-1}D_g\in N_3(4),\qquad
 W_g=q(\beta_g)^{-1}D_g\in N_4(4),\qquad
 D_g=\begin{pmatrix}1&8\rho_2(g)\\0&1\end{pmatrix}.
\end{equation}
Here \(A_g\in F'\) on all \(M\), by
Proposition~\ref{prop:aq-cubic-pure-frame}.
On \(N\), \(\beta_g\in F'\), \(D_g=I\), and the exact
harmonic word equation is
\begin{equation}\label{eq:c6two-beta-word}
 f_g(x,y)=\beta_g(y,x)\beta_g(x,y)^{-1};
\end{equation}
see \eqref{eq:aq-GF1-frame}. These are identities in the
actual based free profinite group.

On \(H^{\mathrm{cyc}}\), one integral marking gives
\begin{equation}\label{eq:c6two-arithmetic}
 W_\sigma=\varrho_4(\sigma),\qquad
 T_\sigma=\kappa(\sigma)\varrho_3(\sigma),
\end{equation}
where \(\varrho_j\) is the actual full Tate action of \(E_j\)
and \(\kappa(\sigma)\) is a single diagonal scalar sign.
The harmonic image of \(G_k\) is all \(N_4(4)\).
The paired CM image of \(M\) equals that of
\(H^{\mathrm{cyc}}\), and its kernel is the kernel of the
actual CM quotient restricted to \(M\), by
Theorem~\ref{thm:c6cm-complete}. The common field and its actual
restriction maps are those of Theorem~\ref{thm:c6rc-field} and
Proposition~\ref{prop:c6gate-actual-defect}.

The actual common-field maps \(a,b:G\to\operatorname{Gal}(I/\mathbb Q)\)
have discrepancy \(d=ab^{-1}\). Its rational-two coordinate
is a crossed map \(d_2:G\to\mathbb Z/12\), zero on \(H\).
For \(g\in M\),
\begin{equation}\label{eq:c6two-defect-coordinate}
 d_2(g)=\rho_2(g)/2-\theta_2^{\mathrm{CM}}(g)\pmod{12},
\end{equation}
where \(\theta_2^{\mathrm{CM}}\) is the actual CM action on
the positive \(2^{1/24}\), with its even Kummer exponent
divided by two.

\begin{theorem}[The complete coordinate of two]
\label{thm:c6two-complete}
\label{thm:aq-complete-two-coordinate}
\label{thm-aq-complete-two-coordinate}
There is a continuous homomorphism
\begin{equation}\label{eq:c6-two-character-domain}
 \nu_{2,\mathrm{CM}}:N_3(4)\times N_4(4)\longrightarrow
                                  \mathbb Z/12
\end{equation}
such that
\begin{equation}\label{eq:c6two-full-formula}
 \nu_{2,\mathrm{CM}}(T_g,W_g)
                  =\rho_2(g)/2\pmod{12}\qquad(g\in M).
\end{equation}
On actual arithmetic elements this is the positive Kummer
action on \(k(2^{1/24})\). Thus
\begin{equation}\label{eq:c6-two-global-d2}
                         d_2=0\qquad\text{on all }G.
\end{equation}
The homomorphism is defined on the entire displayed product,
not only on the paired CM image.
\end{theorem}
\sourcecredit{The source interfaces for this section are \citet[Chapter V, Theorem 3.27 and Remark 3.28, p.~165]{MilneCFT};
\citet[Chapter V, Theorems 3.5--3.6 and Remark 3.8, p.~158]{MilneCFT};
\citet[Theorem 12.27, p.~124]{C6AMilneMF1997};
\citet[Lemma 7.2, p.~14; Proposition 8.1, p.~15; Theorem 8.3, p.~16,
with proof on pp.~18--20]{C6AGhateCM2000}. The local argument gives the stated consequence.}

\subsection{First proof: quadratic discriminants and the class-two GT quotient}

\subsubsection{The three Gaussian conductors}

\begin{lemma}[Gaussian radical conductors and division fields]
\label{lem:c6two-gaussian-division}
\label{lem:aq-gaussian-two-division}
\label{lem-aq-gaussian-two-division}
For \(n=2,4,8\), the field
\[
                         L_n=\mathbb Q(i,2^{1/n})
\]
is cyclic of degree \(n\) over \(K_4=\mathbb Q(i)\).
Its conductor is respectively
\begin{equation}\label{eq:c6-two-conductors}
 \mathfrak f(L_2/K_4)=\pi_4^4,\qquad
 \mathfrak f(L_4/K_4)=\pi_4^6,\qquad
 \mathfrak f(L_8/K_4)=\pi_4^8.
\end{equation}
Moreover,
\begin{equation}\label{eq:c6two-fields}
 k(E_4[8])=k(2^{1/4}),\qquad
 k(E_4[16])=k(2^{1/8}).
\end{equation}
\end{lemma}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-joint-rational-kummer}, with their source credits.}

\begin{proof}
\proofanchor{lem:aq-gaussian-two-division:proof-quadratic}
Put \(n=2^r\) and \(\alpha=2^{1/n}>0\).
The polynomial \(X^n-2\) is Eisenstein at two, so
\([F_n:\mathbb Q]=n\) for \(F_n=\mathbb Q(\alpha)\).
This field is contained in \(\mathbb R\), so \(i\notin F_n\)
and \([L_n:K_4]=n\).
For \(n=2,4\), all the \(n\)-th roots of unity already lie
in \(K_4\); the automorphisms
\(\alpha\mapsto\zeta_n^a\alpha\) form a cyclic group of order \(n\).

For \(n=8\), \(L_8\) contains
\[
                  \zeta_8=\frac{1+i}{\alpha^4}.
\]
Thus it is the splitting field of \(X^8-2\) over \(K_4\).
Index its eight automorphisms by
\(\sigma_a(\alpha)=\zeta_8^a\alpha\), \(a\in\mathbb Z/8\).
Because \(i\) is fixed,
\[
 \sigma_a(\zeta_8)=\zeta_8^{1+4a},\qquad
 \sigma_a\sigma_b=\sigma_{a+b+4ab}.
\]
The operation on indices is commutative. Successive powers of
\(\sigma_1\) have indices
\[
                       1,6,7,4,5,2,3,0,
\]
so this group is cyclic of order eight.

We compute the discriminants without assuming that a global
power basis is integral. At two, \(\alpha\) is a uniformizer
of the totally ramified local extension, its residue field
is \(\mathbb F_2\), and its Eisenstein polynomial gives
\(\mathcal O_{F_n,2}=\mathbb Z_2[\alpha]\).
Away from two, the discriminant of the power basis is a unit.
The index of \(\mathbb Z[\alpha]\) in the global integer
ring consequently has no prime divisor, so it is one.
The polynomial discriminant gives
\begin{equation}\label{eq:c6two-real-discriminant}
 \bigl|\operatorname{disc}(F_n/\mathbb Q)\bigr|
            =n^n2^{n-1}=2^{(r+1)n-1}.
\end{equation}

Let \(v\) be the valuation of \(F_n\) at two normalized by
\(v(\alpha)=1\). Choose \(a_n\) and \(u_n\) from the table
\[
\begin{array}{c|l|l}
n&a_n&u_n\\ \hline
2&1+\alpha&1+\alpha\\
4&1+\alpha^2+\alpha^3&1+\alpha+\alpha^2+\alpha^3\\
8&1+\alpha^4+\alpha^6+\alpha^7&
 1+\alpha+\alpha^3+\alpha^4+\alpha^5+\alpha^6+\alpha^7 .
\end{array}
\]
Direct expansion using \(\alpha^n=2\) gives the exact equalities
\[
                       a_n^2+1=\alpha^{2n-1}u_n.
\]
Each \(a_n,u_n\) is a unit, so \(v(a_n^2+1)=2n-1\).
The element
\[
                         b_n=\frac{i+a_n}{\alpha^{n-1}}
\]
satisfies
\begin{equation}\label{eq:c6two-local-quadratic}
                         b_n^2-a_n\alpha b_n+\alpha u_n=0.
\end{equation}
This polynomial is Eisenstein over \(\mathcal O_{F_n,2}\).
It proves that the local quadratic extension obtained by adjoining
\(i\) is totally ramified and that \(b_n\) generates its integer
ring. The two summands of its discriminant
\[
                     a_n^2\alpha^2-4\alpha u_n
\]
have valuations \(2\) and \(2n+1\), respectively.
Hence the relative discriminant of \(L_n/F_n\) at two has
valuation exactly two. There is no ramification away from two.

The norm of the unique prime of \(F_n\) above two is two.
The discriminant tower formula therefore gives
\[
 \bigl|\operatorname{disc}(L_n/\mathbb Q)\bigr|
     =2^{\,2((r+1)n-1)}\,2^2
     =2^{2n(r+1)}.
\]
Since \(\bigl|\operatorname{disc}(K_4/\mathbb Q)\bigr|=4\)
and \([L_n:K_4]=n\), a second use of the tower formula yields
\begin{equation}\label{eq:c6two-relative-discriminant}
                  \operatorname{disc}(L_n/K_4)=\pi_4^{2nr}.
\end{equation}

Let \(c_{2^j}\) be the conductor exponent of a faithful
character of the cyclic extension \(L_{2^j}/K_4\).
Every character of exact order \(2^j\) in
\(\operatorname{Gal}(L_n/K_4)^\vee\) has this conductor:
its kernel fixes \(L_{2^j}\). There are \(2^{j-1}\) such
characters. The conductor--discriminant formula and the
character-kernel interpretation cited above turn
\eqref{eq:c6two-relative-discriminant} into
\[
 c_2=4,\qquad c_2+2c_4=16,\qquad
                     c_2+2c_4+4c_8=48.
\]
Thus \(c_2=4,c_4=6,c_8=8\). The field conductor is the
conductor of a faithful character, proving the asserted
three conductor ideals.

Finite CM reciprocity places the ray field of modulus
\((8)=\pi_4^6\) in \(K_4(E_4[8])\), and the ray field
of modulus \((16)=\pi_4^8\) in \(K_4(E_4[16])\).
The conductors just computed imply
\[
 L_4\subset K_4(E_4[8]),\qquad
 L_8\subset K_4(E_4[16]).
\]
After adjoining \(k\), these are the two inclusions in
\eqref{eq:c6two-fields}.

It remains to show that they are equalities. The established
actual image of \(G_k\) on the Gaussian Tate module is
\(N_4(4)\). Write its coefficient-two component as
\[
                            w=1+4s+4ti.
\]
The exact norm-one equation is
\[
                          s+2(s^2+t^2)=0.
\]
It first gives \(s\equiv0\pmod2\), and then
\(s\equiv2t\pmod4\). Consequently
\begin{equation}\label{eq:c6two-norm-mod16}
                            w\equiv1+8t+4ti\pmod{16}.
\end{equation}
Every \(t\bmod4\) occurs. Indeed the norm-one unit
\[
                       w(t)=\frac{1+2ti}{1-2ti}
\]
belongs to \(1+4\mathbb Z_2[i]\) and has exactly the residue
\eqref{eq:c6two-norm-mod16}. Thus the actual image modulo
sixteen has order four and that modulo eight has order two.
It follows that
\[
 [k(E_4[16]):k]=4,\qquad [k(E_4[8]):k]=2.
\]
The exact simultaneous Kummer quotient
(Lemma~\ref{lem:aq-joint-rational-kummer}) gives
\([k(2^{1/8}):k]=4\) and
\([k(2^{1/4}):k]=2\).
The inclusions and degree comparisons prove
\eqref{eq:c6two-fields}.
\end{proof}

\subsubsection{The harmonic congruence on the full subgroup \(N\)}

\begin{lemma}[A degree-two consequence of the GT three-cycle]
\label{lem:c6two-beta-degree}
For every \(g\in N\), the actual harmonic word satisfies
\[
                             \beta_g\in\gamma_3F,
\]
where \(\gamma_3F=\overline{[F,F']}\).
The derived subgroup of \(q_{16}(F)\) is the central cyclic group
of exact order four generated by
\[
 [U^2,L^2]=\begin{pmatrix}13&8\\8&5\end{pmatrix}\pmod{16}.
\]
In particular, the word representation satisfies
\(q_{16}(\gamma_3F)=1\).
Consequently
\begin{equation}\label{eq:c6two-harmonic-mod16}
 q_{16}(\beta_g)=I,\qquad W_{g,2}\equiv I\pmod{16}
                                      \qquad(g\in N).
\end{equation}
\end{lemma}

\begin{proof}
\proofanchor{lem:c6two-beta-degree:proof}
The class-two quotient of the free profinite group has a
unique normal form \(x^a y^b[x,y]^c\), with
\(a,b,c\in\widehat{\mathbb Z}\). One can see existence by
collecting commutators, and uniqueness by the abelian quotient
and the Heisenberg quotients over \(\mathbb Z/m\), for all
positive integers \(m\). In particular
\[
                        F'/\gamma_3F\simeq\widehat{\mathbb Z}
\]
with generator \([x,y]\). Write \(c_2(f)\) for its coordinate.
A substitution with abelianization matrix \(A\) multiplies
this coordinate by \(\det A\).

For multiplier one, the defining GT three-cycle is
\[
 f_g(x,y)f_g(z,x)f_g(y,z)=1,\qquad z=(xy)^{-1}.
\]
All three factors lie in the central commutator subgroup of
the class-two quotient. The substitutions
\((x,y)\mapsto(z,x)\) and \((x,y)\mapsto(y,z)\) both have
determinant one on the abelianization. Hence
\[
                              3c_2(f_g)=0.
\]
Multiplication by three is injective on
\(\widehat{\mathbb Z}\), so \(c_2(f_g)=0\).

On \(N\), the frame \(\beta_g\) lies in \(F'\).
The transposition \(\theta(x,y)=(y,x)\) has determinant
minus one. Applying the same coordinate to the exact
equation \eqref{eq:c6two-beta-word} gives
\[
                      c_2(f_g)=-2c_2(\beta_g).
\]
Multiplication by two is also injective on
\(\widehat{\mathbb Z}\). Thus \(c_2(\beta_g)=0\), which is
the asserted membership in \(\gamma_3F\).

Set \(X_0=U^2\), \(Y_0=L^2\). Direct multiplication modulo
sixteen gives
\[
 C_0=[X_0,Y_0]=
       \begin{pmatrix}13&8\\8&5\end{pmatrix},\qquad
 C_0^2=9I,\qquad C_0^4=I,
\]
\[
                       C_0X_0=X_0C_0,\qquad
                       C_0Y_0=Y_0C_0.
\]
The image generated by \(X_0,Y_0\) is therefore of
nilpotency class at most two: its commutator subgroup is
the central cyclic subgroup generated by \(C_0\).
This proves \(q_{16}(\gamma_3F)=1\), for actual profinite
words as well as discrete words, by continuity.
Since \(D_g=I\) on \(N\), equation
\eqref{eq:c6two-frames} now gives
\eqref{eq:c6two-harmonic-mod16}.
\end{proof}

Lemma~\ref{lem:c6two-gaussian-division} defines a continuous
homomorphism
\begin{equation}\label{eq:c6two-nu4}
                \nu_2:N_4(4)\longrightarrow\mathbb Z/4
\end{equation}
as follows. Choose an arithmetic element with harmonic
image \(w\), and let \(\nu_2(w)\) be its action on the
positive \(2^{1/8}\), using
\[
                 \sigma(2^{1/8})/2^{1/8}=i^{\nu_2(w)}.
\]
This is independent of the choice: equality of the
harmonic residues modulo sixteen is precisely equality
of the actions on \(k(E_4[16])=k(2^{1/8})\).
The established arithmetic surjectivity makes
\eqref{eq:c6two-nu4} defined on all \(N_4(4)\).
Its kernel is
\begin{equation}\label{eq:c6two-nu4-kernel}
                         w_2\equiv I\pmod{16},
\end{equation}
and its exact arithmetic normalization is
\[
            \nu_2(W_\sigma)=\rho_2(\sigma)/2\pmod4
                         \qquad(\sigma\in H^{\mathrm{cyc}}).
\]

Both \(\nu_2\circ W\) and \(\rho_2/2\bmod4\) are
homomorphisms on \(M\). On \(N\), the first vanishes by
\eqref{eq:c6two-harmonic-mod16} and the second by definition.
They agree on \(H^{\mathrm{cyc}}\) by their actual
arithmetic normalization. Therefore \(M=N H^{\mathrm{cyc}}\)
gives the full identity
\begin{equation}\label{eq:c6two-mod4-global}
                         \nu_2(W_g)=\rho_2(g)/2\pmod4
                                      \qquad(g\in M).
\end{equation}

\subsubsection{The cubic residue at coefficient three}

\begin{lemma}[The exact ternary residue coordinate]
\label{lem:c6two-cubic-mod3}
Reduction modulo three defines a continuous homomorphism
\[
                  j_3:N_3(4)\longrightarrow\mathbb Z/3,\qquad
                  j_3(\pm R^a)=a.
\]
For every \(g\in M\),
\begin{equation}\label{eq:c6two-j3}
                            j_3(T_g)=\rho_2(g)\pmod3.
\end{equation}
On the actual arithmetic image, \(j_3(T_\sigma)\) is the
positive exponent of the action on \(2^{1/3}\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem 3.7, pp.~6--7; Theorem 4.3, p.~9; Theorem 4.8,
p.~11; Remark 4.26, p.~18]{C6AConradDifferent};
\citet[Chapter V, Theorem 3.27 and Remark 3.28,
p.~165]{MilneCFT};
\citet[Lemma 7.2, p.~14; Proposition 8.1, p.~15; Theorem 8.3,
p.~16, with proof on pp.~18--20]{C6AGhateCM2000};
\citet[Chapter V, Theorems 3.5--3.6 and Remark 3.8,
p.~158]{MilneCFT};
\citet[Sections 4.1 and 4.3,
pp.~441--442]{C5ANakamuraTsunogaiYasuda2010}.}

\begin{proof}
\proofanchor{lem:c6two-cubic-mod3:proof}
Here is the finite group calculation, including its quotient
normalization. In \(\mathrm{SL}_2(\mathbb F_3)\), put
\[
 S=\begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
 J=USU^{-1}=\begin{pmatrix}2&2\\2&1\end{pmatrix}.
\]
They satisfy \(S^2=J^2=-I\) and \(SJ=-JS\), so generate
a quaternion group \(Q_8\). Conjugation by \(U\) cyclically
permutes \(S,J,-SJ\); thus \(Q_8\) is normalized by \(U\).
The group \(\langle Q_8,U\rangle\) has order \(8\cdot3=24\),
the order of \(\mathrm{SL}_2(\mathbb F_3)\), so it is the
whole group. Moreover,
\[
                           [U,S]=SJ,\qquad [U,J]=-S.
\]
These two commutators generate \(Q_8\).
The quotient by \(Q_8\) is cyclic of order three, so the
derived subgroup is exactly \(Q_8\). Its quotient map
\[
                 \ell:\mathrm{SL}_2(\mathbb F_3)\to\mathbb Z/3
\]
is normalized by \(\ell(U)=1\).
Since \(S=ULU\) lies in \(Q_8\), one has \(\ell(L)=1\).
Also \(-I\in Q_8\), so
\begin{equation}\label{eq:c6two-ell-R}
                               \ell(R)=\ell(-UL)=2.
\end{equation}

The matrix \(R\) modulo three is a nonidentity unipotent
matrix of order three. Its commuting algebra is
\(\mathbb F_3[R]\); a commuting determinant-one matrix
has the form \(\pm R^a\), \(a\in\mathbb Z/3\).
Equivalently, writing \(R=I+N_0\), \(N_0^2=0\), gives
matrices \(aI+bN_0\) with determinant \(a^2=1\),
exactly these six possibilities.
Thus its centralizer is \(\{\pm R^a\}\), and \(j_3\)
is the displayed homomorphism on this finite centralizer.
Every element of \(N_3(4)\) reduces into it.
Equation \eqref{eq:c6two-ell-R} means
\[
                               \ell(t)=2j_3(t).
\]

Since \(A_g\in F'\), \(\ell(q(A_g))=0\).
The upper unipotent \(D_g\) in \eqref{eq:c6two-frames}
reduces to \(U^{8\rho_2(g)}\). Consequently
\[
 2j_3(T_g)=\ell(T_g)=8\rho_2(g)=2\rho_2(g)\pmod3,
\]
which proves \eqref{eq:c6two-j3} on all \(M\).

To identify the actual field coordinate, the duplication
formula on \(E_3\), for \(y\ne0\), gives
\[
 x(2P)=\frac{9x^4}{4(x^3+1)}-2x.
\]
The equation \(x(2P)=x\) is therefore
\(3x(x^3+4)=0\), and at its solutions the ordinate of
\(2P\) is \(-y\). Thus the three-division polynomial is
\[
                              3X(X^3+4).
\]
The points with abscissa zero have ordinates \(\pm1\);
the remaining nonzero three-torsion points have
abscissae the three roots of \(X^3=-4\) and ordinates
\(\pm\sqrt{-3}\). Their coordinates therefore give
\begin{equation}\label{eq:c6two-cubic-three-field}
                              k(E_3[3])=k(2^{1/3}).
\end{equation}
For the reverse inclusion explicitly, if
\(x_0=-2^{2/3}\), then \(x_0^2/2=2^{1/3}\).
The positive cube-root exponent is \(\rho_2\bmod3\).
The central correction \(\kappa\) in
\eqref{eq:c6two-arithmetic} is killed by \(j_3\).
The equality \eqref{eq:c6two-j3}, already proved from
the marked matrices, thus supplies its exact positive
arithmetic normalization. No unchosen sign for an
identification of the cubic order is inserted here.
\end{proof}

\subsubsection{Assembly on the full product and on all \(G\)}

\begin{proof}[First proof of Theorem~\ref{thm:c6two-complete}]
\proofanchor{thm:aq-complete-two-coordinate:proof-class-two}
For arbitrary \((t,w)\in N_3(4)\times N_4(4)\), define
\(\nu_{2,\mathrm{CM}}(t,w)\) by the two congruences
\begin{equation}\label{eq:c6two-crt}
 \nu_{2,\mathrm{CM}}(t,w)\equiv\nu_2(w)\pmod4,\qquad
 \nu_{2,\mathrm{CM}}(t,w)\equiv2j_3(t)\pmod3.
\end{equation}
The Chinese remainder isomorphism
\(\mathbb Z/12\simeq\mathbb Z/4\times\mathbb Z/3\)
makes this a well-defined continuous homomorphism on
the full product.
Equation \eqref{eq:c6two-mod4-global} identifies the
first component at \((T_g,W_g)\) with \(\rho_2(g)/2\).
For the second, \eqref{eq:c6two-j3} gives
\[
                     2j_3(T_g)=2\rho_2(g)=\rho_2(g)/2\pmod3,
\]
because \(2^{-1}=2\) in \(\mathbb F_3\). This proves
\eqref{eq:c6two-full-formula} on all \(M\).

We verify that this is precisely the actual common-field
coordinate. The extensions \(k(2^{1/8})/k\) and
\(k(2^{1/3})/k\) have coprime degrees four and three.
Their compositum is \(k(2^{1/24})\), since for the fixed
positive roots
\[
                      2^{1/24}=\frac{(2^{1/8})^3}{2^{1/3}}.
\]
For an actual element fixing \(k\), write its even Kummer
exponent as \(2c\). Its actions on these two generators are
\[
                     2^{1/8}\longmapsto i^c2^{1/8},\qquad
                     2^{1/3}\longmapsto\omega^{2c}2^{1/3}.
\]
Thus the corresponding coordinate \(c\bmod12\) is
specified by \(c\bmod4=\nu_2(w)\) and
\(c\bmod3=2j_3(t)\), exactly \eqref{eq:c6two-crt}.
The resulting action on the positive \(2^{1/24}\) is
\(\zeta_{24}^{2c}\), since \(i^{3c}\omega^{-2c}
=\zeta_{24}^{18c-16c}\).
This fixes the normalization without a separate choice
of cubic or quartic orientations.

For \(g\in M\), use the proved simultaneous CM image to
choose \(\sigma\in H^{\mathrm{cyc}}\) with
\((T_\sigma,W_\sigma)=(T_g,W_g)\).
The actual CM quotient then gives
\(\theta_2^{\mathrm{CM}}(g)
=\theta_2^{\mathrm{CM}}(\sigma)\).
The preceding arithmetic identification and
\eqref{eq:c6two-full-formula} yield
\[
 \theta_2^{\mathrm{CM}}(g)
   =\nu_{2,\mathrm{CM}}(T_g,W_g)
   =\rho_2(g)/2\pmod{12}.
\]
Equation \eqref{eq:c6two-defect-coordinate} proves
\(d_2=0\) on \(M\).
Finally, every \(g\in G\) is \(mh\), with
\(m\in M\), \(h\in H\), by matching its multiplier
arithmetically. The actual crossed law gives
\[
                         d_2(mh)=d_2(m)+\lambda_m d_2(h)=0.
\]
This proves \(d_2=0\) on all \(G\).
\end{proof}

\subsection{Second proof: integral Gaussian generators and the norm-one centralizer}

This proof derives the conductors from integral generators over the
Gaussian dyadic field and proves the full-GT comparison by vanishing
on \(D\), followed by the exact factorization
\(M=D(H\cap M)\). It does not use
Lemma~\ref{lem:c6two-beta-degree} or the abelianization argument in
Lemma~\ref{lem:c6two-cubic-mod3}.
For this proof put
\[
 K=K_4=\mathbb Q(i),\qquad O=O_4=\mathbb Z[i],\qquad
 \pi=1+i,\qquad \alpha_n=2^{1/n}>0,\qquad L_n=K(\alpha_n).
\]
The integral coefficient embeddings are
\[
 R=-UL=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}
       \longleftrightarrow\omega,\qquad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix}
       \longleftrightarrow i.
\]
The positive order-six NTY matrix is \(R_+=UL=-R\).
Its square \(R^2\) is the positive algebraic order-three
automorphism of the marked Mordell curve and of \(E_3\) under
the fixed rational isomorphism. The direction of this embedding is
verified below before using a Kummer coordinate.

\subsubsection{Explicit integral generators at the dyadic prime}
\proofanchor{lem:aq-gaussian-two-division:proof-uniformizer}

Define the following elements, compatibly through the tower:
\[
 \begin{split}
 \theta_2&=\frac{1+i}{\alpha_2}-1=\zeta_8-1,\\
 \theta_4&=1-\frac{\theta_2}{\alpha_4}
           =1+\alpha_4^{-1}-(1+i)\alpha_4^{-3},\\
 \theta_8&=1-\frac{\theta_4}{\alpha_8}
           =1-\alpha_8^{-1}-\alpha_8^{-3}
                           +(1+i)\alpha_8^{-7}.
 \end{split}
\]
Direct substitution, reducing by \(\alpha_n^n=2\) and
\(i^2=-1\), gives \(f_n(\theta_n)=0\), where
\begin{align*}
 f_2(Z)&=Z^2+2Z+1-i,\\
 f_4(Z)&=Z^4-4Z^3+(8+2i)Z^2-(8+4i)Z+3+3i,\\
 f_8(Z)&=Z^8-8Z^7+(32+4i)Z^6-(80+24i)Z^5\\
       &\quad +(124+74i)Z^4-(112+136i)Z^3
               +(32+140i)Z^2+(32-72i)Z-21+5i.
\end{align*}
These are identities over \(\mathbb Q(i)\), not numerical
approximations to roots. For example, the defining equations
used to eliminate \(\alpha_4\) and \(\alpha_8\) are
\[
 \alpha_4^3(\theta_4-1)-\alpha_4^2+(1+i)=0,
 \quad
 \alpha_8^7(\theta_8-1)+\alpha_8^6+\alpha_8^4-(1+i)=0.
\]
Eliminating the radical with \(\alpha_n^n-2\) gives
\(-8f_4\) and \(-128f_8\), respectively; equivalently
the identities follow by direct polynomial reduction.

Every nonleading coefficient of each \(f_n\) is divisible by
\(\pi\). The norms of their constant terms are
\[
 2,\qquad18,\qquad466=2\cdot233.
\]
Each constant term therefore has \(\pi\)-valuation exactly
one. Thus all three polynomials are Eisenstein over
\(K_\pi=\mathbb Q_2(i)\). Since \(\theta_n\in L_n\)
and \([L_n:K]\le n\), it follows that
\[
 [L_n:K]=n.
\]
There is a unique prime above \(\pi\), its completion has
degree \(n\) and is totally ramified, and \(\theta_n\)
is a uniformizer there.

We also justify the full local integral basis required for a
discriminant calculation. Normalize the valuation of the completion
of \(L_n\) so that \(v(\theta_n)=1\), hence
\(v|_{K_\pi}=n v_\pi\). In an expansion
\[
 a=\sum_{j=0}^{n-1}a_j\theta_n^j,\qquad a_j\in K_\pi,
\]
the nonzero summands have valuations
\(n v_\pi(a_j)+j\), distinct modulo \(n\).
Their minimum cannot cancel. If \(a\) is integral, each of
these valuations is nonnegative, so every \(a_j\) is integral.
This proves
\begin{equation}\label{eq:c6-two-local-basis}
 O_{L_n,\pi}=O_{K_\pi}[\theta_n].
\end{equation}
It is this local basis that is used below; no claim that an
arbitrary radical power basis is the full integer ring is needed.

\subsubsection{Cyclicity and exact conductors}

For \(n=2,4\), the maps
\(\alpha_2\mapsto-\alpha_2\) and
\(\alpha_4\mapsto i\alpha_4\), fixing \(K\), generate
the required cyclic groups. For \(n=8\),
\[
 \zeta_8=\frac{1+i}{\alpha_8^4}\in L_8,
\]
so all roots of \(X^8-2\) lie in \(L_8\). The
\(K\)-automorphism \(\sigma\) with
\(\sigma(\alpha_8)=\zeta_8\alpha_8\) satisfies
\[
 \sigma(\zeta_8)=-\zeta_8,\qquad
 \sigma^2(\alpha_8)=-i\alpha_8,\qquad
 \sigma^4(\alpha_8)=-\alpha_8.
\]
Thus \(\sigma\) has order eight. Notice that \(\zeta_8\)
is not fixed by this automorphism, although \(i\) is fixed.
This checks cyclicity without treating \(X^8-2\) as a
Kummer polynomial over a base already containing \(\mu_8\).

For the different, the derivatives have the form
\[
 f_n'(Z)=n h_n(Z),
\]
where \(h_n\in O[Z]\) has unit constant term. Explicitly,
\[
 \begin{split}
 h_2(Z)&=Z+1,\\
 h_4(Z)&=Z^3-3Z^2+(4+i)Z-(2+i),\\
 h_8(Z)&=Z^7-7Z^6+(24+3i)Z^5-(50+15i)Z^4\\
       &\quad +(62+37i)Z^3-(42+51i)Z^2
                          +(8+35i)Z+(4-9i).
 \end{split}
\]
Their constant terms have odd Gaussian norm, and
\(\theta_n\) has positive valuation. Hence
\(h_n(\theta_n)\) is a unit.

The monogenic different formula gives the local different ideal
\((f_n'(\theta_n))\). The exact human input is
\cite[Theorem 3.7, pp.~6--7; Theorem 4.3, p.~9; Theorem 4.8,
p.~11; Remark 4.26, p.~18]{C6AConradDifferent}. Its trace-dual proof works here verbatim over the
complete DVR: if
\(f(T)/(T-\theta)=\sum c_j(\theta)T^j\), the dual of the
power basis is \(c_j(\theta)/f'(\theta)\). The transition
from the \(c_j(\theta)\) to the power basis is triangular
with unit diagonal after reversing one ordering. Together with
\eqref{eq:c6-two-local-basis}
this proves the stated formula in the required relative local
setting. Taking the ideal norm gives the discriminant.

Since \(v_\pi(2)=2\), the different exponents are
\begin{equation}\label{eq:c6-two-different}
 \begin{array}{c|ccc}
 n&2&4&8\\ \hline
 v(f_n'(\theta_n))=n v_\pi(n)&4&16&48.
 \end{array}
\end{equation}
The residue degree is one, so these are also the exponents of
\(\pi\) in the relative discriminants. Away from two,
\(X^n-2\) has discriminant supported only at two, as does
\(\mathbb Q(i)/\mathbb Q\). Their splitting fields are
unramified at every odd prime. There are no real places of
\(K\). Thus no other conductor factor is present.

Let \(c_n\) be the exponent of the conductor of \(L_n/K\).
For a cyclic extension, a faithful character has the conductor of
the extension; characters of lower order have the conductors of
the corresponding cyclic subfields. The conductor--discriminant identity is
\cite[Chapter V, Theorem 3.27 and Remark 3.28,
p.~165]{MilneCFT}. Applied to the unique subfield
tower \(L_2\subset L_4\subset L_8\), it gives
\[
 c_2=4,\qquad
 c_2+2c_4=16,\qquad
 c_2+2c_4+4c_8=48.
\]
Solving yields \(c_2=4,c_4=6,c_8=8\), proving
\eqref{eq:c6-two-conductors}. This calculation determines the
exact conductors, rather than only upper bounds from a ray field.

For later degree comparison it is useful to record the maximal
abelian subfields over \(\mathbb Q\). All \(L_n\) are
Galois over \(\mathbb Q\). Let \(c\) be complex
conjugation and \(\sigma_n\) the generator just chosen.
Because \(\alpha_n\) is positive and real,
\[
 c\sigma_2c=\sigma_2,\qquad
 c\sigma_4c=\sigma_4^{-1},\qquad
 c\sigma_8c=\sigma_8^3.
\]
For the last equality, both sides send \(\alpha_8\) to
\(\zeta_8^{-1}\alpha_8\) and fix \(i\), by the
displayed powers of \(\sigma_8\). The commutator subgroup
in each case is \(\langle\sigma_n^2\rangle\), including
the trivial subgroup when \(n=2\). Its fixed field contains
\(K(\sqrt2)\) and has degree four over \(\mathbb Q\),
so
\begin{equation}\label{eq:c6-two-max-abelian}
 L_n\cap k=K(\sqrt2),\qquad
 [k(\alpha_n):k]=n/2\qquad(n=2,4,8).
\end{equation}
This supplies the radical degrees without assuming the desired
division-field equalities.

\subsubsection{From these conductors to the actual Gaussian division fields}

The arithmetic CM-image theorem established, from the Weber
ray-class theorem and the rational point
\((i,1-i)\in E_4[\pi^3]\), the exact raw Tate image
\begin{equation}\label{eq:c6-two-Gaussian-raw-image}
 \rho_4(G_K)=
 \{a\in\widehat O^{\times}:a_2\equiv1\pmod{\pi^3}\}.
\end{equation}
Its norm-one arithmetic restriction is
\begin{equation}\label{eq:c6-two-Gaussian-cyclotomic-image}
 \rho_4(G_k)=N_4(4).
\end{equation}
Both assertions include the actual integral Tate lattice, with its
fixed coefficient embedding; see Theorem~\ref{thm:c6cm-complete}
and equations \eqref{eq:c6cm-C4} and
\eqref{eq:c6cm-N4-image}.

For clarity, the full division field at a dyadic ideal is the ray
field, with the exceptional unit group removed by that rational
torsion normalization. If \(m\ge3\), the Weber theorem says
that the Weber values on \(E_4[\pi^m]\) generate the ray
class field modulo \(\pi^m\). An element acting trivially
on these values acts as a global unit \(\varepsilon\in\mu_4\)
on the torsion module. Its raw image is one modulo \(\pi^3\),
so \(\varepsilon\equiv1\pmod{\pi^3}\). Reduction of
\(\mu_4\) modulo \(\pi^3\) is injective, hence
\(\varepsilon=1\). Therefore
\begin{equation}\label{eq:c6-two-ray-division}
 K(E_4[\pi^m])=K_{\pi^m}^{\mathrm{ray}}\qquad(m\ge3).
\end{equation}
This is the actual full torsion field, not just its Weber subfield.
The human CM input is
\cite[Lemma 7.2, p.~14; Proposition 8.1, p.~15; Theorem 8.3,
p.~16, with proof on pp.~18--20]{C6AGhateCM2000}, at the same
scope as the earlier CM-image theorem.

An abelian extension of conductor dividing \(\mathfrak m\)
lies in the \(\mathfrak m\)-ray field; this is the defining
conductor property in
\cite[Chapter V, Theorems 3.5--3.6 and Remark 3.8,
p.~158]{MilneCFT}. Since
\((2n)=\pi^{2\log_2 n+2}\) up to a unit, the proved
conductors and \eqref{eq:c6-two-ray-division} imply
\begin{equation}\label{eq:c6-two-ray-inclusions}
 K(\alpha_n)\subset K(E_4[2n])
                         \qquad(n=2,4,8).
\end{equation}

It remains to compute the degrees after adjoining \(k\).
We do this directly in the exact norm-one image. Write a dyadic
element of \(N_4(4)\) as
\[
 a+bi=1+4u+4vi,
 \qquad u,v\in\mathbb Z_2.
\]
Its norm equation gives
\[
 u+2(u^2+v^2)=0.
\]
Thus \(u=2e\), where \(e+4e^2+v^2=0\), so
\(e\equiv v^2\pmod2\). It follows that the possible
residues modulo eight and sixteen are respectively
\begin{equation}\label{eq:c6-two-Gaussian-residues}
 \begin{split}
 \bmod8 &: \quad 1,\quad 1+4i,\\
 \bmod16&: \quad 1,\quad 9+4i,\quad 1+8i,
                            \quad9+12i.
 \end{split}
\end{equation}
Every displayed residue lifts to an actual norm-one unit. Indeed
\[
 h(t)=\frac{1+2it}{1-2it}
     =\frac{1-4t^2+4it}{1+4t^2}\in N_4(4)
                         \qquad(t\in\mathbb Z_2)
\]
reduces modulo sixteen to
\(1-8t^2+4it\), and \(t=0,1,2,3\) realizes all four
values. The last group is cyclic of order four, generated by
\(9+4i\); the modulo-eight group has order two.

By \eqref{eq:c6-two-Gaussian-cyclotomic-image}, these are exactly
the Galois images of the division fields over \(k\). Hence
\[
 [k(E_4[8]):k]=2,\qquad [k(E_4[16]):k]=4.
\]
Together with \eqref{eq:c6-two-ray-inclusions} and
\eqref{eq:c6-two-max-abelian}, this proves both inclusions and
the exact equalities
\begin{equation}\label{eq:c6-two-division-fields}
 k(E_4[8])=k(\alpha_4),\qquad k(E_4[16])=k(\alpha_8).
\end{equation}
The same argument gives \(k(E_4[4])=k\). In particular the
radical subfields and the division fields have been identified as
subfields of one fixed algebraic closure, not just assigned groups
of the same order.

\subsubsection{The two components of the character and their positive normalization}
\proofanchor{thm:aq-complete-two-coordinate:proof-norm-centralizer}

\paragraph{The Gaussian component modulo four.}
Put \(b_2=2^{1/8}>0\). Since \(b_2^4=\sqrt2\in k\),
the actual action of \(G_k\) on \(b_2\) has values in
\(\mu_4\). Define
\begin{equation}\label{eq:c6-two-nu4}
 \nu_{2,4}:N_4(4)\longrightarrow\mathbb Z/4,
 \qquad
 i^{\nu_{2,4}(W_{\iota(\sigma)})}
      =\frac{\sigma(b_2)}{b_2}\quad(\sigma\in G_k).
\end{equation}
This defines a function on all of \(N_4(4)\), because its
arithmetic image is the entire group. It is well-defined and
factors through reduction modulo sixteen: two arithmetic lifts
with the same matrix modulo sixteen differ by an element fixing
\(E_4[16]\), hence fixing \(b_2\) by
\eqref{eq:c6-two-division-fields}. The arithmetic matrices are
the actual Gaussian Tate action in the fixed integral marking.
Consequently \(\nu_{2,4}\) is a continuous homomorphism,
and the order-four division-field image makes it surjective.

The definition fixes the positive arithmetic sign. It does not
select an arbitrary generator of the cyclic residue group: it uses
the action on the specified positive radical in the actual field.
The single possible conjugate CM embedding is already part of
the fixed arithmetic comparison and does not change this
well-defined field-action prescription. For an actual
\(\sigma\in G_k\),
\begin{equation}\label{eq:c6-two-nu4-arithmetic}
 \nu_{2,4}(W_{\iota(\sigma)})
     =\frac{\rho_2(\iota(\sigma))}2\pmod4,
\end{equation}
since the positive Kummer formula reads
\(\sigma(b_2)/b_2=\zeta_8^{\rho_2}=i^{\rho_2/2}\).

\paragraph{The cubic component modulo three.}
The norm-one units of \(O_3/3\) are exactly the six distinct
values \(\{\pm\omega^e:e\in\mathbb Z/3\}\).
For instance \(O_3/3=\mathbb F_3[\omega]\), and the norm
of \(A+B\omega\) is \((A+B)^2\) modulo three; exactly
six pairs have norm one. The six displayed roots give all of them.
For \(t\in N_3(4)\), define the unique exponent
\[
 t_3\bmod3=\delta\omega^{e(t)},\qquad
 \delta\in\{1,-1\},\quad e(t)\in\mathbb Z/3,
\]
and put
\begin{equation}\label{eq:c6-two-nu3}
 \nu_{2,3}(t)=-e(t)\pmod3.
\end{equation}
This is a continuous homomorphism on all of \(N_3(4)\).
The minus sign is required by the fixed NTY coefficient convention.

To check it using actual curve coordinates, put
\(c_2=2^{1/3}>0\). The point
\[
 P_3=(-c_2^2,\sqrt{-3})\in E_3[3]
\]
is nonzero three-torsion. Indeed its equation is
\((-c_2^2)^3+1=-3\), and the duplication criterion on
\(y^2=x^3+1\) is
\(3x(x^3+4)=0\); it holds here with nonzero ordinate.
The positive algebraic automorphism
\((x,y)\mapsto(\omega x,y)\) is represented in the arithmetic basis by \(R^2\). Thus the written
coefficient power \(R^e\) acts on its first coordinate as
\(\omega^{2e}\). The sign correction
\(T_\sigma=\kappa(\sigma)\rho_{E_3}(\sigma)\) and
the sign \(\delta\) both act as \([-1]\), which does
not alter a first coordinate.

The direction of this marking can be verified directly from the
human cover in \cite[Sections 4.1 and 4.3,
pp.~441--442]{C5ANakamuraTsunogaiYasuda2010}. The positive-root
convention is fixed after equation (1.2), p.~432, and the arithmetic
comparison is Section 4.14 and Theorem 4.16, pp.~445--446.
The cover is
\[
 X=t^{1/3},\qquad Y=t^{1/6}\sqrt{t-1},\qquad
 E_{\mathrm{mor}}:Y^2=X^4-X.
\]
Positive inertia around zero sends
\((X,Y)\) to \((\omega X,\zeta_6Y)\), with
\(\zeta_6=-\omega^2\). Under
\((X,Y)\mapsto(-1/X,Y/X^2)\), this is
\((x,y)\mapsto(\omega^2x,-y)\), whose square is exactly
\((x,y)\mapsto(\omega x,y)\). Its matrix in their
\((\bar x_1,\bar x_2)\) basis is \(R_+=UL\).
This verifies the fixed inverse embedding, including its sign,
before comparing any Kummer character.

For \(\sigma\in G_k\), positive Kummer normalization gives
\[
 \sigma(-c_2^2)=\omega^{2\rho_2(\iota(\sigma))}(-c_2^2).
\]
Since this coordinate is nonzero, comparison yields
\[
 e(T_{\iota(\sigma)})=\rho_2(\iota(\sigma))\pmod3.
\]
Writing \(\rho_2=2k_2\), which is legitimate on \(G_k\),
gives
\begin{equation}\label{eq:c6-two-nu3-arithmetic}
 \nu_{2,3}(T_{\iota(\sigma)})
    =-2k_2=k_2\pmod3.
\end{equation}
The inverse of two modulo three is minus one. In the notation
of the first proof, \(e(t)=j_3(t)\), and therefore
\[
 \nu_{2,3}(t)=-e(t)=2j_3(t),\qquad \nu_{2,4}(w)=\nu_2(w).
\]
Both proofs consequently define the same half-coordinate, with the
same positive arithmetic normalization. This calculation retains the actual positive-root coordinate, the signed matrix
\(R=-UL\), and the fact that the positive deck matrix squares
to \(R^2\).

\paragraph{Combination.}
The Chinese remainder isomorphism defines a unique continuous
homomorphism \(\nu_{2,\mathrm{CM}}\) in
\eqref{eq:c6-two-character-domain} by
\begin{equation}\label{eq:c6-two-CRT-definition}
 \nu_{2,\mathrm{CM}}(t,w)\bmod3=\nu_{2,3}(t),\qquad
 \nu_{2,\mathrm{CM}}(t,w)\bmod4=\nu_{2,4}(w).
\end{equation}
It factors through the cubic reduction modulo three and the
Gaussian reduction modulo sixteen. Its construction applies to the
whole product, without requiring the common-sign condition
defining the actual paired image \(\mathcal E\).
Equations \eqref{eq:c6-two-nu4-arithmetic} and
\eqref{eq:c6-two-nu3-arithmetic} prove the desired normalization
on \(H\cap M\).

\subsubsection{Universal vanishing of the two components on the radical kernel}

We now check the full-GT step rather than inferring it from
arithmetic surjectivity. Let \(d\in D\). For the cubic component, the raw-beta normalization and fixed integral comparison give
\[
 T_d=B_d(\omega,\omega)^{\varepsilon},\qquad
 B_d(\omega,\omega)=
       1+(\omega-1)^2\mathcal R_d(\omega,\omega),
\]
where \(\varepsilon\in\{1,-1\}\) is the one fixed
orientation and \(\mathcal R_d\) is integral at every
coefficient prime. The diagonal unit factor is one on \(D\),
as proved in the integral raw-beta comparison and used in
\eqref{eq:c6cm-raw-beta}. Since
\((\omega-1)^2=-3\omega\), it follows that
\begin{equation}\label{eq:c6-two-cubic-D}
 T_{d,3}\equiv1\pmod3,\qquad \nu_{2,3}(T_d)=0.
\end{equation}
The integral comparison here is simultaneous at all primes;
its compact-cover lattice has index three, and cancellation at
coefficient three is justified by its injectivity and subsequent rational extension, as in the comparison. No division by three in an integral basis is being introduced.

For the Gaussian component, \(D\subset\ker(\lambda,\rho_2)\).
The canonical modular normalization gives \(D_d=I\) and
\[
 W_d=q(\beta_d)^{-1},\qquad
 \beta_d\in\widehat F(u^2,v^2)'.
\]
Put, modulo sixteen,
\[
 X=U^2=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 Y=L^2=\begin{pmatrix}1&0\\-2&1\end{pmatrix}.
\]
Their commutator, with convention \([X,Y]=XYX^{-1}Y^{-1}\), is
\begin{equation}\label{eq:c6-two-commutator16}
 C=[X,Y]=\begin{pmatrix}13&8\\8&5\end{pmatrix},
 \qquad C^2=9I,\qquad C^4=I.
\end{equation}
Direct multiplication shows that \(C\) commutes with both
\(X\) and \(Y\). The group generated by \(X,Y\)
modulo \(\langle C\rangle\) is abelian, while \(C\)
is itself a commutator. Its derived group is therefore exactly
\(\langle C\rangle\). The image of any profinite
commutator word lies in this same finite group. Hence
\[
 W_{d,2}\bmod16\in\{I,C,9I,C^3\}.
\]

The actual harmonic frame also lies in the integral norm-one
centralizer of \(S\). A matrix in that centralizer has the
form \(aI+bS\); in particular its two diagonal entries agree.
The matrices \(C\) and \(C^3\) have distinct diagonal
entries modulo sixteen, so they cannot occur. The remaining
candidate \(9I\) cannot lift to an integral norm-one
Gaussian scalar: if \(a\equiv9\pmod{16}\) and
\(b\equiv0\pmod{16}\), then
\[
 a^2+b^2\equiv17\pmod{32},
\]
whereas the exact norm is one. It follows that
\begin{equation}\label{eq:c6-two-Gaussian-D}
 W_{d,2}\equiv I\pmod{16},\qquad \nu_{2,4}(W_d)=0.
\end{equation}
The last step uses the factorization of \(\nu_{2,4}\)
through the actual sixteen-division field proved above. Both the
centralizer and the integral norm condition are necessary in this
argument. Congruence of determinants modulo sixteen alone would
leave the false candidate \(9I\).

Combining \eqref{eq:c6-two-cubic-D} and
\eqref{eq:c6-two-Gaussian-D} gives
\[
 \nu_{2,\mathrm{CM}}(T_d,W_d)=0\qquad(d\in D).
\]
This is a universal statement about the specified profinite
frames, supported by exact finite quotient and integral norm
calculations; it is not an inference from sampled GT elements.

\subsubsection{The full multiplier kernel and the actual global coordinate}

The maps \(T,W\) are continuous homomorphisms on \(M\).
The Kummer cocycle restricts to a homomorphism there, with values
in \(2\widehat{\mathbb Z}\), so \(\rho_2/2\bmod12\)
is also a continuous homomorphism on \(M\). The joint rational Kummer theorem
(Lemma~\ref{lem:aq-joint-rational-kummer}) gives the exact factorization
\[
 M=D(H\cap M).
\]
The two homomorphisms agree on the arithmetic factor by
\eqref{eq:c6-two-nu4-arithmetic} and
\eqref{eq:c6-two-nu3-arithmetic}, and both vanish on \(D\)
by \eqref{eq:c6-two-cubic-D}, \eqref{eq:c6-two-Gaussian-D},
and the definition of that radical kernel.
Evaluating on the two factors proves
\begin{equation}\label{eq:c6-two-full-M}
 \nu_{2,\mathrm{CM}}(T_g,W_g)
       =\rho_2(g)/2\pmod{12}\qquad(g\in M).
\end{equation}

It remains to identify this with the actual coordinate from the
actual restriction construction of
Proposition~\ref{prop:c6gate-actual-defect}. Recall its field
\[
 I=k(q^{1/12}:q\text{ prime},\ 2^{1/8},3^{1/8})
\]
and the two literal restrictions \(a,b:G\to
\operatorname{Gal}(I/\mathbb Q)\), with
\(d=ab^{-1}\). For \(m\in M\), choose an actual
\(\sigma\in G_k\) with the same CM-quotient value as
\(m\). Then its two corrected frames agree with those of
\(m\), and its restriction to \(I\) is \(b(m)\).
On the actual \(q=2\) coordinate of
\(\operatorname{Gal}(I/k)\), the positive-root definition
is \(\rho_2/2\bmod12\). The arithmetic normalization
proved in \eqref{eq:c6-two-nu4-arithmetic} and
\eqref{eq:c6-two-nu3-arithmetic} therefore identifies
\[
 b_2(m)=\nu_{2,\mathrm{CM}}(T_m,W_m),\qquad
 a_2(m)=\rho_2(m)/2\pmod{12}.
\]
Here \(a_2,b_2\) denote coordinates of actual field
automorphisms on \(M\), rather than separately chosen
extensions of characters. Equation \eqref{eq:c6-two-full-M}
gives
\[
 d_2(m)=a_2(m)-b_2(m)=0\qquad(m\in M).
\]
Finally write \(g=xh\), with \(x\in D\) and \(h\in H\),
using \(G=DH\). The already proved crossed law and
\(d|_H=0\) give \(d(g)=d(x)\). Since \(x\in M\),
this proves \eqref{eq:c6-two-global-d2} on full \(G\).

This result removes the complete \(\mathbb Z/12\) coordinate
belonging to the rational prime two. It neither asserts vanishing
of the remaining coordinates nor replaces the preceding criterion
\(G=(D\cap C_{\mathrm{CM}})H\Longleftrightarrow d=0\).
The construction and the full-GT argument do not assume the
claimed conclusion in order to choose the homomorphism.

\subsection{The remaining discrepancy}
Combining this theorem with the already identified
\(d_3\bmod4=2\chi_3=0\) gives
\[
 d(G)\subset
 \{0\}_{\{2\}}\times(4\mathbb Z/12)_{\{3\}}
                 \times\prod_{q\ne2,3}\mathbb Z/6.
\]
Thus both exceptional eighth-root conditions are settled,
and the cubic part of the coordinate at two is also zero.
This statement does not settle the order-three coordinates
at the other rational primes or the quadratic coordinates
at primes other than two and three. Their local residue
criteria require the further low-exponent CM field and
wild-three calculations; no universal vanishing of those
criteria is inferred here.

The exact algebraic controls used for these arguments consist of
polynomial reduction by \(X^n-2\), Gaussian coefficient valuations,
and finite matrix multiplication. The first calculation uses the
factorizations \(a_n^2+1=\alpha^{2n-1}u_n\); the second uses the
three displayed integral-generator polynomials and their derivatives.
The finite quotient calculations give the four Gaussian residues, the
central commutator modulo sixteen, the quaternion subgroup of
\(\mathrm{SL}_2(\mathbb F_3)\), its 24-element ambient group, and
the six-element centralizer of \(R\). All quotient homomorphism
identities are finite exact identities. They support the displayed
calculations; the local integral bases, field equalities, arithmetic
normalizations, and full profinite conclusions follow from the proofs.

Three tempting simplifications fail for reasons already visible in
those calculations: the order-eight automorphism does not fix
\(\zeta_8\); the residue \(9I\) is not an integral norm-one Gaussian
scalar; and the cubic \(R\)-exponent is the full Kummer coordinate,
so its negative is required for the half-coordinate modulo three.
\space
\section{Low-exponent CM fields and the remaining tame criterion}
\label{sec:c6tame-main}
\label{sec:aq-low-exponent-tame-criterion}

The maximal exponent-three Eisenstein field and the maximal elementary-two
Gaussian field turn the actual radical--CM discrepancy into exact residue
conditions. The coefficient-three cubic obstruction vanishes by a local
calculation on the actual beta value; the remaining conditions are at
coefficient primes at least five. These equivalences do not assert the
universal residue identities.

Two proofs are given.  The two versions share the earlier Kummer, frame, and arithmetic quotient theorems and the class field theory they use. Both complete field arguments are given below. The two
coefficient-three arguments are printed, together with a direct first-order argument. Their shared algebra is stated
explicitly; these are not claimed to be three independent arithmetic
approaches. The complete coordinate at three, including the conductor and Weber-field verification printed below, has been checked less than the rest of this section.
The statements are in \cite[Lemma~23.8 and Theorem~23.10]{C5AArithmeticQuotient2026}.

The pointwise and universal forms, all coefficient primes, and the actual
integral markings are included below.

The human arithmetic inputs are cyclic Kummer theory
\cite[Propositions~5.27--5.28, pp.~74--75]{C5AMilneFT2022}; local
reciprocity \cite[Theorem~III.3.4, p.~108]{MilneCFT}; global
reciprocity and local-global compatibility
\cite[Proposition~V.5.2 and Theorems~V.5.3--V.5.5,
pp.~178--179]{MilneCFT}; and the ray-class support and inclusion
statements \cite[Theorems~V.3.5--V.3.6 and Remark~V.3.8,
p.~158]{MilneCFT}. Finite CM reciprocity is used at
\cite[Theorem~12.27, p.~124]{C6AMilneMF1997}, with the Weber formulation
\cite[Lemma~7.2, p.~14; Proposition~8.1, p.~15; Theorem~8.3,
p.~16, with proof on pp.~18--20]{C6AGhateCM2000}, already used in
Section~\ref{sec:c6cm-main}. The later conductor argument states its further inputs at the point of use. Two nearby printed passages, not used here,
need a change. Theorem~5.30(a) of \cite{C5AMilneFT2022} (p.~75) holds for abelian extensions of exponent dividing~\(n\): the subgroup
\(B=F^{\times n}\) gives the trivial extension. In Chapter~III of \cite{MilneCFT}, the proof of Lemma~3.2 (p.~107) is left to be
added, and footnote~3 (p.~108) records an objection to the proof of 3.3 and points to Proposition~3.6. The two diagrams of
Lemma~3.2 follow from the compatibility of cup product with the fundamental class under corestriction and restriction, and 3.3 follows for finite abelian towers
from Proposition~3.6.

\subsection{Groups, marked values, and actual field maps}

Put
\[
 G=\widehat{\mathrm{GT}},\quad H=\iota(G_{\mathbb Q}),\quad
 M=\ker\lambda,\quad N=\ker(\lambda,\rho_2),\quad
 D=M\cap\bigcap_{q\ {\rm prime}}\ker\rho_q,
\]
\[
 k=\mathbb Q^{\rm ab},\quad K_3=\mathbb Q(\omega),\quad
 K_4=\mathbb Q(i),\quad O_3=\mathbb Z[\omega],\quad O_4=\mathbb Z[i].
\]
The roots and the full profinite Kummer coordinates have the fixed positive
normalization. In particular $D$ is the kernel of all these coordinates.
Set
\[
 N_{j,\ell}=\{u\in(O_j\otimes\mathbb Z_\ell)^\times:u\bar u=1\},\qquad
 N_j(4)=N_{j,2}(4)\times\prod_{\ell\ne2}N_{j,\ell},
\]
\[
 N_{j,2}(4)=N_{j,2}\cap(1+4(O_j\otimes\mathbb Z_2)).
\]
The level-four condition concerns only coefficient two. A power subgroup
$P^r$ of a compact abelian group is the image of its continuous power map;
it is already closed.

The simultaneous Kummer theorem and the actual paired CM quotient give
$G=DH$, $M=D(H\cap M)$, and the arithmetic identifications of the two
frame targets. On $D$, the integral comparisons are
\[
 T_g=B_g^{\rm ad}(\omega,\omega)^{\varepsilon},\qquad
 W_g=B_g^{\rm ad}(i,-1),\qquad \varepsilon\in\{1,-1\}
\]
in fixed integral markings. There is no residual diagonal unit in the
cubic comparison on $D$. Conjugate markings invert norm-one values.
The actual quotient supplies one arithmetic element matching a pair of
frame values, with the same CM restriction; unrelated lifts are not used.

The common field and its actual restrictions are
\[
 I=k(q^{1/12}:q\ {\rm prime},2^{1/8},3^{1/8}),\qquad
 a,b:G\longrightarrow\operatorname{Gal}(I/\mathbb Q),
\]
\[
 C=\operatorname{Gal}(I/k)
   =(\mathbb Z/12)_{q=2}\times(\mathbb Z/12)_{q=3}
                          \times\prod_{q\ne2,3}\mathbb Z/6.
\]
Their actual discrepancy $d=ab^{-1}$ satisfies
\begin{equation}\label{eq:c6tame-crossed}
 d(gh)=d(g)+\lambda_gd(h),\qquad d|_H=0,\qquad d(xh)=d(x)
                    \quad(x\in D,\ h\in H).
\end{equation}
On $D$, $a=1$ and $d=-b|_I$ in additive coordinates.
The previous complete-coordinate theorem and eighth-root compatibility
supply
\begin{equation}\label{eq:c6tame-exceptional}
 d_2=0\quad\hbox{in }\mathbb Z/12,\qquad d_3\bmod4=0
                                  \quad\hbox{on all }G.
\end{equation}
The first is precisely the input
Theorem~\ref{thm:c6two-complete}. 
The second is Theorem~\ref{thm:c6gate-eighth-three}. Here $d_q$ denotes a
rational-prime coordinate; a primary-three component will be written
$d^{(3)}$ to avoid confusing it with $d_3$.

\subsection{The maximal exponent-three Eisenstein field}

\begin{lemma}[The cubic field and its actual criterion]
\label{lem:c6tame-cubic-field}\label{lem:lr-cubic-cm-quotient}
The maximal exponent-three subextension of
\(K_3^{\mathrm{ab}}/k\) is
\begin{equation}\label{eq:c6tame-cubic-field}
                           k(q^{1/3}:q\ {\rm prime}).
\end{equation}
For \(g\in D\), the order-three part of \(d(g)\) is zero
if and only if \(T_g\in N_3(4)^3\).
The order-three part of \(d\) is zero on all \(G\) if and
only if this cube membership holds for every \(g\in D\).
\end{lemma}
\sourcecredit{The source interfaces for this section are \citet[Propositions~5.27--5.28, pp.~74--75]{C5AMilneFT2022};
\citet[Theorem~III.3.4, p.~108]{MilneCFT};
\citet[Proposition~V.5.2 and Theorems~V.5.3--V.5.5,
pp.~178--179]{MilneCFT};
\citet[Theorems~V.3.5--V.3.6 and Remark~V.3.8,
p.~158]{MilneCFT};
\citet[Theorem~12.27, p.~124]{C6AMilneMF1997};
\citet[Lemma~7.2, p.~14; Proposition~8.1, p.~15; Theorem~8.3,
p.~16, with proof on pp.~18--20]{C6AGhateCM2000}. The local argument gives the stated consequence.}

\begin{proof}[First proof: primary idempotents and Kummer eigenvectors]\proofanchor{lem:c6tame-cubic-field:proof-first}
Put \(\mathcal A=\operatorname{Gal}(K_3^{\mathrm{ab}}/K_3)\).
The field \(K_3^{\mathrm{ab}}\) is stable under complex
conjugation \(c\), and the actual conjugation has order two.
Thus its full group over \(\mathbb Q\) is
\(\mathcal A\rtimes\langle c\rangle\).
The maximal abelian subextension over \(\mathbb Q\) is \(k\):
every finite abelian extension of \(\mathbb Q\) lies in
\(K_3^{\mathrm{ab}}\), and \(k\) is maximal among such fields.
Since \(\mathcal A\) is abelian, its closed derived subgroup
in this semidirect product is
\[
                    \mathcal B_3=(c-1)\mathcal A.
\]
This image is compact, hence closed; no closure of an
uncontrolled generated subgroup is being omitted.

An abelian profinite group has its canonical product
decomposition into pro-prime components. On its pro-three
component \(\mathcal A_{(3)}\), the continuous idempotents
\[
                          e_\pm=\frac{1\pm c}{2}
\]
are defined because two is invertible in \(\mathbb Z_3\).
Their images are respectively the plus and minus summands,
and
\[
                    (\mathcal B_3)_{(3)}
                         =e_-\mathcal A_{(3)}.
\]
Indeed \(c-1=-2\) on the minus summand and is zero on
the plus summand.

Let \(\chi:\mathcal B_3\to\mathbb F_3\) be a continuous
character. It kills the other pro-prime components.
Composing \(\chi\) with \(e_-\) after projection to
\(\mathcal A_{(3)}\) gives a continuous extension
\(\widetilde\chi:\mathcal A\to\mathbb F_3\).
It satisfies
\[
                     \widetilde\chi(ca)=-\widetilde\chi(a).
\]
For a nonzero character, the corresponding cyclic cubic
extension \(E/K_3\) is stable under \(c\), and \(c\) acts
by inversion on its Galois group.

Here is the required Kummer descent with the conjugation
convention made explicit. Let \(\sigma\) generate
\(\operatorname{Gal}(E/K_3)\), and let
\(\omega\in K_3\) be the fixed primitive cube root.
The \(K_3\)-linear transformation \(\sigma\) is diagonalizable,
because its minimal polynomial divides \(X^3-1\).
It is not the identity. A nontrivial eigenvector with
eigenvalue \(\omega\) exists; if the initially chosen
nontrivial eigenvalue is \(\omega^2\), square that eigenvector.
Choose \(\beta\ne0\) with
\[
                     \sigma(\beta)=\omega\beta.
\]
Then \(E=K_3(\beta)\), and \(\alpha=\beta^3\in K_3^\times\).
The relation \(c\sigma c^{-1}=\sigma^{-1}\), together with
\(c(\omega)=\omega^{-1}\), gives
\[
                     \sigma(c\beta)=\omega(c\beta).
\]
The \(\omega\)-eigenspace is one-dimensional over \(K_3\),
since the quotient of two nonzero eigenvectors is fixed
by \(\sigma\). Hence \(c\beta=u\beta\) for some
\(u\in K_3^\times\), and
\[
                         \overline\alpha=u^3\alpha.
\]
Thus \([\alpha]\) is a conjugation-fixed class in
\(K_3^\times/(K_3^\times)^3\).

Let \(r=N_{K_3/\mathbb Q}(\alpha)\in\mathbb Q^\times\).
In this exponent-three group,
\[
                      [r]=[\alpha]^2,\qquad [r^2]=[\alpha].
\]
Consequently \(E=K_3((r^2)^{1/3})\). Every rational number
is a signed product of rational primes with integral
exponents, and the sign is itself a rational cube.
It follows that
\[
                         kE\subset k(q^{1/3}:q\ {\rm prime}).
\]
This proves that every continuous cubic character of
\(\mathcal B_3\) is detected by the displayed radical field.

Conversely, \(K_3(q^{1/3})/K_3\) is cyclic of degree
dividing three, since \(K_3\) contains \(\mu_3\).
It lies in \(K_3^{\mathrm{ab}}\), and after adjoining \(k\)
still has exponent dividing three. The compositum of
all such extensions is therefore contained in the maximal
exponent-three subextension.
Finally, the power subgroup \(\mathcal B_3^3\) is the
compact image of the cubing map, so is closed.
Every nonzero element of the profinite elementary-three
quotient \(\mathcal B_3/\mathcal B_3^3\) is separated
by a continuous character to \(\mathbb F_3\).
The two containments and this character separation prove
the full simultaneous field equality \eqref{eq:c6tame-cubic-field}.

In the common field \(I\), the order-three part is exactly
the simultaneous action on all \(q^{1/3}\).
For \(g\in D\), the radical action is trivial.
Match \((T_g,W_g)\) by one arithmetic pair. Its cubic
field action is trivial precisely when the corresponding
element of \(\mathcal B_3\) belongs to \(\mathcal B_3^3\),
equivalently when \(T_g\in N_3(4)^3\).
The proved normalized group identification is an
isomorphism, so it sends the raw cube subgroup exactly
to the cube subgroup of \(N_3(4)\).
The passage from every \(g\in D\) to all \(G\) follows
from \(G=DH\) and \eqref{eq:c6tame-crossed}.
\end{proof}

\begin{theorem}[The cubic field with its full simultaneous image]\label{thm:c6-low-fresh-cubic-field}
The maximal subextension of $K_3^{\rm ab}/k$ with Galois group of
exponent dividing three is
\[
 F_3=k(q^{1/3}:q\ {
m rational\ prime}).
\]
The action on the positive roots identifies
$\operatorname{Gal}(F_3/k)$ with $\prod_q\mathbb Z/3$.
\end{theorem}

\begin{proof}[Second proof: an explicit character extension]\proofanchor{thm:c6-low-fresh-cubic-field:proof-second}
Let $\Omega=K_3^{\rm ab}$, $A=\operatorname{Gal}(\Omega/K_3)$,
and let $c$ be ordinary complex conjugation.  The extension $\Omega/\mathbb Q$
is Galois: conjugation carries a finite abelian extension of $K_3$ to
another such extension.  Since $c^2=1$ and $c$ is nontrivial on $K_3$,
\[
 \operatorname{Gal}(\Omega/\mathbb Q)=A\rtimes\langle c\rangle.
\]
Every finite abelian extension of $\mathbb Q$ becomes abelian over $K_3$,
so $k\subset\Omega$.  Conversely, the maximal subfield of $\Omega$
abelian over $\mathbb Q$ is precisely $k$.  Therefore, writing $A$
additively and also writing $c$ for its involution on $A$,
\[
 B:=\operatorname{Gal}(\Omega/k)=(c-1)A.
\]
Indeed this is the commutator subgroup of the displayed semidirect
product, and it is already closed because it is a continuous image of
the compact group $A$.  On $B$ one has $c(b)=-b$.

Let $\chi:B\to\mathbb F_3$ be any continuous character.  Define
\[
 \widetilde\chi(a)=\chi((c-1)a)\qquad(a\in A).
\]
For $b\in B$ this equals $\chi(-2b)=\chi(b)$, and
$\widetilde\chi(ca)=-\widetilde\chi(a)$.  Thus every order-three
character of $B$ extends to an anti-invariant order-three character of
$A$.  This explicit formula avoids any extension-of-characters assumption
at the prime three.

If the character is nonzero, its extension defines a cyclic cubic
extension $L/K_3$, stable under $c$, on whose Galois group $c$ acts
by inversion.  Cyclic Kummer theory gives
$L=K_3(\alpha)$ with $\alpha^3=a\in K_3^\times$.
The associated Kummer class $[a]\in K_3^\times/(K_3^\times)^3$ is
fixed by conjugation.  To check the sign explicitly, the Kummer pairing
is $\langle\sigma,[a]\rangle=\sigma(\alpha)/\alpha\in\mu_3$.
For $\bar a$ it is obtained by conjugating the pairing with
$c^{-1}\sigma c$.  Conjugation negates the exponent in $\mu_3$;
the anti-invariance of $\widetilde\chi$ negates it once more.
The two pairings agree, so $[\bar a]=[a]$.

Consequently
\[
 [a]=[a\bar a]^2=[N_{K_3/\mathbb Q}(a)]^2
       \quad\hbox{in }K_3^\times/(K_3^\times)^3.
\]
Here $[a\bar a]=[a]^2$, and squaring gives $[a]^4=[a]$.
The norm is a positive rational number.  Hence $L$ is generated over
$K_3$ by a cube root of a rational number, and $kL\subset F_3$.
Since $\widetilde\chi|_B=\chi$, the fixed field of $\ker\chi$ over
$k$ is exactly $kL$.

Continuous finite characters separate points of $B/3B$:
one first separates a nonzero point in a finite quotient and then by a
character of that finite elementary abelian group.  Thus the fixed field
of $3B$ is the compositum of these cyclic character fields.  The preceding
paragraph proves that this entire maximal exponent-three field is contained
in $F_3$.

Conversely, $\mu_3\subset K_3$ makes $K_3(q^{1/3})/K_3$ cyclic
of degree dividing three.  Each root therefore belongs to $\Omega$,
and every automorphism of their compositum over $k$ acts on each root
by an element of $\mu_3$.  This compositum has exponent dividing three,
so $F_3$ is contained in the maximal exponent-three field.  This proves
the reverse containment.

For the simultaneous image, take any finite set $S$ of rational primes.
A character annihilating the image on $(q^{1/3})_{q\in S}$ would make
\[
 \alpha=\prod_{q\in S}q^{e_q/3}>0\qquad(e_q\in\{0,1,2\})
\]
belong to $k$.  The real field $\mathbb Q(\alpha)$ would then be
Galois over $\mathbb Q$, since it is a subfield of an abelian Galois
extension.  Its conjugates are real roots of $X^3-\alpha^3$;
there is only one such real root.  Hence $\alpha\in\mathbb Q$,
forcing $3\mid e_q$ for every $q$ by prime valuations.  The annihilator
is zero, so the finite image is all of $(\mathbb Z/3)^S$.
The image on all primes is compact.  The preimages of any prescribed
finite sets of coordinates are nonempty closed sets with the finite
intersection property.  Compactness gives a simultaneous preimage for
the entire tuple.  This proves the claimed infinite product image.
\end{proof}

\subsection{The maximal elementary-two Gaussian field}

\begin{lemma}[The elementary-two Gaussian field]
\label{lem:c6tame-quartic-field}\label{lem:lr-quartic-cm-quotient}
The maximal elementary-two subextension of
\(K_4^{\mathrm{ab}}/k\) is
\begin{equation}\label{eq:c6tame-quartic-field}
                           k(q^{1/4}:q\ {\rm prime}).
\end{equation}
For an element \(g\in D\), its actual CM restriction fixes
all these quartic roots if and only if \(W_g\in N_4(4)^2\).
\end{lemma}

\begin{proof}[First proof: primary units and local character support]\proofanchor{lem:c6tame-quartic-field:proof-first}
The established primary-unit realization of
\(\operatorname{Gal}(K_4^{\mathrm{ab}}/K_4)\) is
\[
 \mathcal C_4=
 \{u\in\widehat O_4^\times:
                  u_2\equiv1\pmod{(1+i)^3}\}.
\]
It is a product of the specified local factor at two
and unrestricted local unit factors at odd rational primes.
This realization is compatible with reciprocity: finite CM reciprocity
identifies the unit class of the Tate action with the inverse Artin
unit class. Both have the displayed primary normalization, and reduction
of $\mu_4$ modulo $(1+i)^3$ is injective, so that normalization removes
the possible global unit. The inverse convention changes no quadratic
character. Thus the local support below concerns the actual arithmetic
factors, not an arbitrary abstract product decomposition.
Its derived image over \(\mathbb Q\) is the actual
group \(\mathcal B_4=N_4(4)\); locally the ratio
\[
                             u\longmapsto u/\overline u
\]
is onto the corresponding norm-one factor.
Both this surjectivity and the global product assertion
are part of the proved CM construction.

At two, logarithm and exponential give inverse isomorphisms
\[
 N_{4,2}(4)\xrightarrow{\ \log\ }4i\mathbb Z_2.
\]
Indeed the series are inverse on \(1+4O_{4,2}\) and
\(4O_{4,2}\); norm one becomes trace zero, whose lattice
there is \(4i\mathbb Z_2\).
This factor has a one-dimensional quadratic character
space. At an odd prime \(q\), the local residue norm-one
group is cyclic of even order \(q-\chi_{-4}(q)\).
The reduction kernel is pro-\(q\), hence has no nontrivial
quadratic character. Thus that factor also has exactly
one nonzero quadratic character.
Denote the local characters by \(\theta_2\) and
\(\theta_q\) for odd \(q\).

A continuous character of a product of profinite groups
into a finite discrete group depends on only finitely
many factors: its open kernel contains all factors
outside a finite set. Therefore
\[
 H^1_{\mathrm{cts}}(N_4(4),\mathbb F_2)
    =\mathbb F_2\theta_2\oplus
                      \bigoplus_{q\ {\rm odd}}\mathbb F_2\theta_q.
\]
We identify a basis using actual rational quartic roots,
including the possible component at two.

For any rational prime \(q\), the extension
\(K_4(q^{1/4})/K_4\) is abelian, since \(\mu_4\subset K_4\).
Its base change to \(k\) is quadratic or trivial, because
\(\sqrt q\in k\). The exact Kummer quotient makes it
quadratic. Let \(\gamma_q:\mathcal B_4\to\mathbb F_2\)
be its actual character.
For \(q=2\), this character is supported only at two:
the polynomial discriminant has no odd prime divisor,
and local units at every unramified prime act trivially.
It is nonzero, so
\begin{equation}\label{eq:c6tame-gamma-two}
                              \gamma_2=\theta_2.
\end{equation}

Let now \(q\) be odd. At each prime of \(K_4\) above \(q\),
the polynomial \(X^4-q\) is Eisenstein, because \(q\)
is unramified in \(K_4\). It defines a totally ramified
extension of degree four. Since the residue characteristic
is odd, the extension is tame.
The corresponding order-four Kummer character
\(\chi_q:\mathcal C_4\to\mu_4\) therefore has order four
on the local unit factor at \(q\): local reciprocity
sends those units onto this inertia group.
The same polynomial discriminant shows that the global
extension is unramified outside two and \(q\).
The class-field support statement cited above makes
\(\chi_q\) trivial on every other local unit factor.

Complex conjugation fixes the positive radical \(q^{1/4}\)
and inverts \(i\). It consequently acts by inversion
on the cyclic Kummer quotient. In the primary-unit
realization this says
\[
                        \chi_q(\overline u)=\chi_q(u)^{-1}.
\]
Its value on a norm-one ratio is therefore
\[
                    \chi_q(u/\overline u)=\chi_q(u)^2.
\]
On the local \(q\)-factor this is a nontrivial quadratic
character, since \(\chi_q\) has order four there and the
ratio map is onto. It is the unique character \(\theta_q\).
There is no contribution at other odd primes, and there
may be a contribution at two. Thus for some
\(e_q\in\mathbb F_2\),
\begin{equation}\label{eq:c6tame-gamma-q}
                              \gamma_q=\theta_q+e_q\theta_2.
\end{equation}
This proves that the actual radical characters
\(\gamma_2,\gamma_q\) span the entire continuous quadratic
character space. The argument uses their local support
and nontrivial local ramification, not a comparison of
infinite dimensions.

Every \(q^{1/4}\) already lies in \(K_4^{\mathrm{ab}}\)
and has degree dividing two over \(k\), proving one
containment in \eqref{eq:c6tame-quartic-field}.
Conversely, the square subgroup of the compact abelian
group \(\mathcal B_4\) is closed, and its elementary-two
quotient is separated by the continuous quadratic
characters just identified. They are all generated
by the \(\gamma_q\), proving the reverse containment.
The final pointwise criterion follows from this field
equality and the actual harmonic identification
\(\mathcal B_4=N_4(4)\), using one matched arithmetic
CM pair as above.
\end{proof}

\begin{theorem}[The Gaussian field with its full simultaneous image]\label{thm:c6-low-fresh-quartic-field}
The maximal elementary abelian two-subextension of $K_4^{\rm ab}/k$ is
\[
 F_4=k(q^{1/4}:q\ {
m rational\ prime}),
 \qquad \operatorname{Gal}(F_4/k)\simeq\prod_q\mathbb Z/2.
\]
\end{theorem}

\begin{proof}[Second proof: the ray-class norm kernel]\proofanchor{thm:c6-low-fresh-quartic-field:proof-second}
The Gaussian order is norm Euclidean, so its ideal class group is trivial.
The ray-class description supplied by global reciprocity therefore gives
\[
 \operatorname{Gal}(K_4^{\rm ab}/K_4)
       \simeq\widehat O_4^\times/\mu_4.
\]
Here is the infinite step explicitly.  For a finite modulus the ray
class group is $(O_4/\mathfrak m)^\times/\operatorname{im}\mu_4$:
choose generators of ideals, with the ambiguity exactly a global unit.
Every finite abelian extension is contained in a ray class field.
Passing over all moduli gives the indicated quotient, since $\mu_4$
is finite and closed.  Compactness supplies simultaneous representatives
of compatible finite residue classes.  An element in the kernel belongs
to a global-unit coset at every modulus; the finite intersection property
for the finite set $\mu_4$ makes it one global unit.

Put $\pi=1+i$.  Reduction maps $\mu_4$ isomorphically to
$(O_4/\pi^3)^\times$, which has order four: the image of $i$ has
order four because $v_\pi(i^2-1)=2<3$.
Consequently each adelic unit class has a unique representative in
\[
 A_4^0=\{u\in\widehat O_4^\times:u_2\equiv1\pmod{\pi^3}\}.
\]
This representative subgroup is stable under conjugation.  Compatibility
of the global Artin maps with norms identifies restriction to $k$ with
the adelic norm.  The finite-unit Artin map for $\mathbb Q$ is injective
by Kronecker--Weber.  It follows that
\[
 B_4:=\operatorname{Gal}(K_4^{\rm ab}/k)
       \simeq\ker(N:A_4^0\to\widehat{\mathbb Z}^{\times})=N_4(4).
\]
The last equality at coefficient two can be checked directly.  If
$u=1+\pi^3(a+bi)$ with $a,b\in\mathbb Z_2$, then
\[
 u\bar u=1-4(a+b)+8(a^2+b^2).
\]
Norm one forces $a+b$ even, hence $a+bi\in\pi O_{4,2}$ and
$u\equiv1\pmod4$.  Conversely a norm-one element congruent to one
modulo four belongs to $A_4^0$.  This is a reciprocity identification
for the present field proof; no unproved identification of every local
Artin parameter with a Tate matrix is being assumed.

For odd $q$, reduction gives an exact sequence
\[
 1\longrightarrow P_q\longrightarrow N_{4,q}
       \longrightarrow C_{q-\chi_{-4}(q)}\longrightarrow1,
\]
where $P_q$ is a pro-$q$ group.  In the split case the target is
$\mathbb F_q^\times$; in the inert case it is the kernel of
$\mathbb F_{q^2}^\times\to\mathbb F_q^\times$.  It is cyclic in
both cases.  Squaring is an automorphism of the abelian pro-$q$ kernel,
so $N_{4,q}/N_{4,q}^2\simeq C_2$.
At two, the convergent logarithm and exponential give
\[
 \log N_{4,2}(4)=4i\mathbb Z_2,
 \qquad N_{4,2}(4)^2=N_{4,2}\cap(1+8O_{4,2}),
\]
and again the quotient has order two.  The trace of the logarithm is
the logarithm of the norm, and $\operatorname{Tr}(a+bi)=2a$,
which proves the displayed trace-zero lattice.  The series are inverse
on $1+4O_{4,2}$ and $4O_{4,2}$: their term valuations tend to infinity
there, and the formal inverse identities consequently converge.

Let $e_q$ be the unique nonzero quadratic character of the $q$th local
factor in this reciprocity decomposition.  Continuous quadratic
characters of $B_4$ are finite sums of the $e_q$.  Indeed an open
kernel in a product contains all but finitely many whole factors.

Since $\mu_4\subset K_4$, each $K_4(q^{1/4})/K_4$ is cyclic and
abelian.  Its composite with $k$ has degree at most two because
$\sqrt q\in k$.  Denote its character on $B_4$ by $\chi_q$.
The discriminant of $X^4-q$ is supported at $2$ and $q$, so $\chi_q$
is trivial on all local unit factors at odd primes different from $q$.
This uses the local-global compatibility of reciprocity: units have
trivial action in an unramified extension.

For an odd $q$, choose one prime $\mathfrak q$ above $q$.  The element
$q$ is a uniformizer in $K_{4,\mathfrak q}$, both in the split and
inert cases.  The polynomial $X^4-q$ is Eisenstein there; its splitting
extension has degree four and is totally ramified, since $i$ already
belongs to the base field.  The local Artin map is surjective on units
for this extension.  To see the units assertion from the norm version
of reciprocity, the norm of a uniformizer of a totally ramified
extension has base valuation one.  Thus every class in the local
multiplicative group modulo norms has a unit representative.

Choose a unit $v$ supported at $\mathfrak q$ whose Artin action on
$q^{1/4}$ has order four, and regard it as an adelic unit.  Complex
conjugation acts by inversion on
$\operatorname{Gal}(K_4(q^{1/4})/K_4)$, since it fixes the positive
fourth root and sends $i$ to $-i$.  Therefore the norm-one unit
\[
 u=v/\bar v
\]
is supported over $q$, belongs to the $q$th local factor of $B_4$,
and acts on $q^{1/4}$ by the square of an order-four automorphism.
Its action is $-1$.  Thus $\chi_q|_{N_{4,q}}=e_q$.
This proves nontriviality in the norm-one group, not just in the
ambient local unit group.

For $q=2$, the extension is unramified at every odd prime, so
$\chi_2$ is a multiple of $e_2$.  It is nonzero: if $2^{1/4}\in k$,
then the real field $\mathbb Q(2^{1/4})$ would be Galois over
$\mathbb Q$, whereas it omits the nonreal conjugate $i2^{1/4}$.
Consequently
\[
 \chi_2=e_2,\qquad
 \chi_q=e_q+\alpha_q e_2\quad(q\ {
m odd}),
 \qquad \alpha_q\in\mathbb F_2.
\]
No value of $\alpha_q$ is needed.  The characters $\chi_q$ form a
basis of the continuous quadratic character space: their finite spans
contain each $e_q$, and their independence follows by looking first
at each odd local factor and then at factor two.  Hence
\[
 \bigcap_q\ker\chi_q=B_4^2.
\]
The fixed field on the left is $F_4$; the fixed field on the right is
the maximal elementary-two extension.  This proves the reverse
containment as well as equality.  The direct containment also follows
at once from the cyclic Kummer fields and $\sqrt q\in k$, as above.

For completeness, simultaneous surjectivity is not inferred merely
from an isomorphism type of two countable products.  The independence
of the $\chi_q$ makes every finite coordinate image all of
$(\mathbb Z/2)^S$, by finite character separation.  Compactness and
the finite intersection property then give every infinite tuple.
Equivalently, a finite relation would put
$\alpha=\prod_{q\in S}q^{e_q/4}$, $e_q\in\{0,1\}$, in $k$.
The real Galois field $\mathbb Q(\alpha)$ has conjugates among
$\{\alpha,-\alpha\}$, so $\alpha^2\in\mathbb Q$, forcing every
$e_q$ even.  This independently confirms the finite independence.
\end{proof}

\begin{corollary}[The two low-exponent CM fields]
\label{lem:aq-cm-low-exponent-fields}
The maximal exponent-three subfield of $K_3^{\rm ab}/k$ is
$k(q^{1/3}:q\ {\rm prime})$, and the maximal elementary-two subfield
of $K_4^{\rm ab}/k$ is $k(q^{1/4}:q\ {\rm prime})$.
Their Galois groups, in the positive-root coordinates, are respectively
$\prod_q\mathbb Z/3$ and $\prod_q\mathbb Z/2$.
\end{corollary}
\begin{proof}\proofanchor{lem:cm-low-exponent-fields-proof}
The two preceding complete field arguments prove both containments and
full simultaneous images, giving the two assertions together.
\end{proof}

\subsection{The dyadic Gaussian square character in the actual frame}

\begin{lemma}\label{lem:c6-low-fresh-gaussian-dyadic}
For the actual Gaussian representation over $k$, the unique quadratic
character of $N_{4,2}(4)$, namely its square-class character, is the
character of $k(2^{1/4})/k$.
In particular, for $g\in D$,
\[
 d_{q=2}(g)\equiv0\pmod2
      \quad\Longrightarrow\quad W_{g,2}\in N_{4,2}(4)^2.
\]
\end{lemma}

\begin{proof}
The logarithm calculation above shows that the square-class character
depends only on the actual Gaussian Tate action modulo eight.  Its
character field over $k$ lies in $k(E_4[8])$, for
$E_4:y^2=x^3-x$.  This curve has discriminant $64$, hence good
reduction at every odd prime.  Multiplication by eight on its smooth
proper model at such a prime is finite étale: eight is a unit and is
the differential on its one-dimensional tangent space.  Over a strictly
henselian local base the finite étale torsion scheme splits.  Thus the
eight-torsion field is unramified at all odd primes.

The character in question therefore vanishes on all odd local unit
factors in the reciprocity decomposition used in the preceding proof.
It is nonzero because the established actual Gaussian image over $k$
surjects onto $N_4(4)$, hence onto its dyadic square quotient.
The preceding computation of quadratic characters now makes it
exactly $\chi_2=e_2$, the character of $2^{1/4}$.

The actual quotient map $b$ restricts to that Gaussian representation.
On $D$ the radical map is trivial and $d=-b|_I$.  Its action on
$2^{1/4}$ is therefore trivial when $d_{q=2}$ is even.  This gives
the asserted square membership.  This argument uses the actual
eight-torsion field and good reduction; it does not identify a Tate
coordinate with an arbitrarily chosen reciprocity coordinate.
\end{proof}

\subsection{The coefficient-three cube: exact and first-order methods}

For \(g=(1,f_g)\), write its integral Alexander class as
\[
 [f_g]=R_g(X,Y)[x,y],\qquad
 B_g(X,Y)=1+(X-1)(Y-1)R_g(X,Y).
\]
The commutator is \([x,y]=xyx^{-1}y^{-1}\).
At coefficient three near the identity character, this
gives an integral power series
\[
                 F_g(S,T)=R_{g,3}(1+S,1+T)\in\mathbb Z_3[[S,T]].
\]
The order-three specialization is in this component:
\(\pi=\omega-1\) is topologically nilpotent in
\(O_{3,3}=\mathbb Z_3[\omega]\), and evaluating
\(S,T\) at \(\pi\) converges.
Duality \(f_g(y,x)=f_g(x,y)^{-1}\) and
\([y,x]=[x,y]^{-1}\) imply
\[
                       R_g(X,Y)=R_g(Y,X).
\]
The multiplier-one three-cycle in the class-two quotient
gives \(3R_g(1,1)=0\). Multiplication by three is injective
on \(\mathbb Z_3\), so
\begin{equation}\label{eq:c6tame-R-zero}
                              R_{g,3}(1,1)=0.
\end{equation}
This is the same direct degree-two calculation printed
in the complete coordinate-of-two proof.

\begin{lemma}[The local cube for both integral values]
\label{lem:c6tame-wild-three}\label{lem:aq-wild-three-cube}\label{lem:lr-wild-three-cube}
For every \(g\in D\), the raw scalar
\(\nu_{g,3}=B_{g,3}^{\mathrm{ad}}(\omega,\omega)\) satisfies
\[
                     \nu_{g,3}\in1+9\mathbb Z_3[\omega].
\]
It has norm one and is a cube in the local norm-one group.
The same is true of \(T_{g,3}\).
\end{lemma}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-normalized-cubic-word}, with their source credits.}

\begin{proof}[First proof: exact cyclic specialization]\proofanchor{lem:c6tame-wild-three:proof-exact}
Consider the index-three cyclic \(x\)-cover subgroup
with Schreier generators
\[
             X_0=x^3,\qquad Y_j=x^jyx^{-j}\quad(0\le j<3).
\]
In its coefficient-three abelianization write
\[
                       [f_g]=\sum_{j=0}^2 c_j[Y_j].
\]
The \(X_0\)-coordinate is zero because the total
\(x\)-exponent of \(f_g\) is zero; the sum of the \(c_j\)
is zero because its total \(y\)-exponent is zero.
The full positive Schreier convention gives
\(c_0=\rho_{3,3}(g)\). This is the full-coordinate
normalization used in the proof of
Theorem~\ref{thm:aq-normalized-cubic-word}, not an
extrapolation of a coefficient-two Fourier formula.

For completeness, reciprocal symmetry at coefficient
three follows from the actual peripheral action.
Put \(f_i=x^if_gx^{-i}\). It has abelian coordinates
\(\sum_jc_{j-i}[Y_j]\), and
\(\Phi_g(Y_i)=f_i^{-1}Y_if_i\), while \(X_0\) is fixed.
The boundary word
\[
                         Y_0Y_1Y_2X_0=(yx)^3
\]
is preserved up to conjugacy.
Its conjugator can be chosen inside the cover subgroup,
by multiplying by a power of \(yx\), which centralizes
the boundary and generates the cyclic quotient.
Write the conjugator's abelian coordinates as
\(d[X_0]+\sum_i d_i[Y_i]\).
In every finite class-two quotient modulo \(3^a\),
the action changes the \([X_0,Y_i]\)-coordinates by zero,
whereas boundary conjugation changes them by \(d_i-d\)
up to the common choice of commutator orientation.
Thus \(d_i=d\) for every \(i\).
Its changes in the \([Y_i,Y_j]\)-coordinates then vanish.
The action's corresponding change is
\(c_{j-i}-c_{i-j}\), giving \(c_j=c_{-j}\) modulo \(3^a\).
Passing through all \(a\) gives \(c_1=c_2\) in
\(\mathbb Z_3\).
On \(D\), \(c_0=0\), so
\(c_1+c_2=2c_1=0\), and hence all \(c_j\) vanish.

The image of \([x,y]\) in this Schreier abelianization
is \([Y_1]-[Y_0]\). Conjugation by \(x\) shifts the
indices and conjugation by \(y\) acts trivially.
Consequently the finite cyclic specialization is exactly
\[
        (X-1)R_{g,3}(X,1)=\sum_{j=0}^2c_jX^j=0
                       \quad\text{in }\mathbb Z_3[C_3].
\]
Evaluation at \(X=\omega\) gives
\(\pi R_{g,3}(\omega,1)=0\).
The ring \(\mathbb Z_3[\omega]\) is a domain and \(\pi\ne0\),
so \(R_{g,3}(\omega,1)=0\).
By symmetry also \(R_{g,3}(1,\omega)=0\), and
\eqref{eq:c6tame-R-zero} gives the third corner value.

For every integral two-variable power series,
\[
 F(S,T)-F(S,0)-F(0,T)+F(0,0)=ST\,H(S,T)
\]
with \(H\in\mathbb Z_3[[S,T]]\); this follows term by term
by retaining exactly the monomials with both exponents
positive. Applying it to \(F_g\) at \(S=T=\pi\) gives
\[
                      R_{g,3}(\omega,\omega)\in\pi^2O_{3,3}.
\]
Therefore the exact raw identity gives
\[
 \nu_{g,3}=1+\pi^2R_{g,3}(\omega,\omega)
                            \in1+\pi^4O_{3,3}=1+9O_{3,3},
\]
because \(\pi^2=-3\omega\).
\end{proof}

\begin{proof}[Second proof: the first-order term modulo three]\proofanchor{lem:c6tame-wild-three:proof-modthree}
By \eqref{eq:c6tame-R-zero} and symmetry, the integral
augmentation expansion has the form
\[
                F_g(S,T)=a(S+T)+O((S,T)^2),\qquad a\in\mathbb Z_3.
\]
In \(\mathbb F_3[C_3]\), \(S=X-1\) satisfies \(S^3=0\).
The cyclic specialization of the preceding Schreier
calculation reduces to
\[
 (X-1)R_{g,3}(X,1)=a(X-1)^2
                         =a(1+X+X^2).
\]
Its constant Schreier coefficient is \(a\bmod3\).
But that coefficient is \(\rho_{3,3}(g)\bmod3=0\)
on \(D\); hence \(a\in3\mathbb Z_3\).
Evaluating the power series at \(S=T=\pi\) gives
\[
 R_{g,3}(\omega,\omega)=2a\pi+O(\pi^2)\in\pi^2O_{3,3}.
\]
Here \(a\pi\in3\pi O_{3,3}\subset\pi^2O_{3,3}\).
The same exact raw beta identity again yields
\(\nu_{g,3}\in1+\pi^4O_{3,3}=1+9O_{3,3}\).
This proof uses only the one Schreier coefficient modulo
three, rather than vanishing of the entire cyclic
specialization.
\end{proof}

\begin{proof}[Completion of both methods: norm-one cube roots]
The integral comparison
Proposition~\ref{prop:aq-cubic-harmonic-parity} gives
\[
             T_g=\nu_g\quad\text{or}\quad T_g=\overline{\nu_g}
                                      \qquad(g\in D).
\]
Its diagonal sign is one on \(D\). Thus \(\nu_{g,3}\)
has norm one, since \(T_{g,3}\) does.
There is no unspecified root-of-unity factor in this
identity.
Logarithm and exponential are inverse on
\(1+3O_{3,3}\) and \(3O_{3,3}\): in the valuation with
\(v_3(3)=1\), this lies strictly inside the convergence
range \(v_3>1/(3-1)\), and the usual formal inverse
identities converge there.
For \(\nu=\nu_{g,3}\in1+9O_{3,3}\),
\[
                     \log\nu\in9O_{3,3},\qquad
                     \operatorname{Tr}(\log\nu)=0.
\]
The second equality follows from
\(\log(\nu\overline\nu)=\log1=0\).
Set
\[
                            u=\exp\bigl((\log\nu)/3\bigr).
\]
Its argument is in \(3O_{3,3}\), so \(u\) is an integral
unit, \(u^3=\nu\), and
\[
                 u\overline u
                   =\exp\bigl(\operatorname{Tr}(\log\nu)/3\bigr)=1.
\]
This constructs an actual norm-one cube root.
Conjugating it proves the assertion for \(T_{g,3}\) in
the other orientation. The explicit congruence modulo
nine also excludes any surviving \(\mu_3\) ambiguity;
no torsion factor has been silently removed.
\end{proof}

\subsubsection{The separately derived first-order argument}

 It uses exact cyclic specialization to constrain the first
coefficient, while the preceding modulo-three proof reads that coefficient
directly. The logarithm lemma also identifies the entire local cube
subgroup, rather than only constructing the required root.

\begin{lemma}\label{lem:c6-low-fresh-three-cubes}
Let $O=\mathbb Z_3[\omega]$, $\vartheta=1+2\omega=\sqrt{-3}$,
and $N=\{u\in O^\times:u\bar u=1\}$.  Then
\[
 N=\mu_6\times\exp(3\vartheta\mathbb Z_3),\qquad
 N^3=\mu_2\times\exp(9\vartheta\mathbb Z_3)
     =\mu_2\bigl(N\cap(1+9O)\bigr).
\]
\end{lemma}

\begin{proof}
Reduction at the unique prime over three gives a sign in
$\mathbb F_3^\times$.  After removing it, an element is congruent
to one modulo $\omega-1$.  The three powers of $\omega$ give all
three classes between congruence one modulo $\omega-1$ and
congruence one modulo $(\omega-1)^2$, so a unique further factor
in $\mu_3$ brings the element into $1+3O$.

The logarithm and exponential are mutually inverse on $1+3O$ and
$3O$.  For example the valuations of the terms are bounded below
by $n-v_3(n)$ and $n-v_3(n!)$, respectively, so their formal
identities converge on these domains.  For $a+b\omega\in O$,
the trace is $2a-b$, whence
\[
 \{z\in3O:\operatorname{Tr}(z)=0\}=3\vartheta\mathbb Z_3.
\]
Moreover $\log(u\bar u)=\log u+\overline{\log u}$.
This proves the first decomposition.  Cubing kills $\mu_3$, is an
automorphism on $\mu_2$, and multiplies the logarithm lattice by
three.  Finally the trace-zero lattice in $9O$ is
$9\vartheta\mathbb Z_3$, proving the last equality.
\end{proof}

\begin{theorem}\label{thm:c6-low-fresh-local-three}
For every $g\in D$, the actual value
$\nu_{g,3}=B_{g,3}^{\rm ad}(\omega,\omega)$ satisfies
\[
 \nu_{g,3}\in N_{3,3}\cap(1+9O_{3,3})\subset N_{3,3}^3.
\]
Consequently $T_{g,3}\in N_{3,3}^3$.
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:c6-low-fresh-three-cubes}, with their source credits.}

\begin{proof}[Third presentation: exact specialization and the linear coefficient]\proofanchor{thm:c6-low-fresh-local-three:proof-fresh}
Use the actual metabelian commutator coefficient from the integral
beta comparison.  At coefficient three its pro-three specialization is
a convergent formal power series
\[
 [f_g]=\mathcal R_g(X,Y)[x,y],\qquad
 B_{g,3}^{\rm ad}(X,Y)=1+(X-1)(Y-1)\mathcal R_g(X,Y),
\]
\[
 \mathcal R_g(1+S,1+T)
       =c+aS+bT+O((S,T)^2),\qquad a,b,c\in\mathbb Z_3.
\]
The commutator convention is $[x,y]=xyx^{-1}y^{-1}$.
This is the actual pro-three quotient of the metabelian coefficient,
not an evaluation of a formal series at a prime where it need not
converge.

First $c=0$.  In the class-two quotient write
$f_g(x,y)=[x,y]^c$.  At multiplier one the hexagon is the product
of the three cyclic $f$-values for $x,y,z=(xy)^{-1}$, with no
peripheral powers.  The commutators $[x,y]$, $[y,z]$, and $[z,x]$
are equal in this quotient.  Hence $3c=0$, so $c=0$ because
$\mathbb Z_3$ is torsion-free.  Next the two-cycle identity gives
$\mathcal R_g(X,Y)=\mathcal R_g(Y,X)$: exchange of $x,y$
sends $[x,y]$ to its inverse, while $f_g(y,x)=f_g(x,y)^{-1}$.
In particular $a=b$.

Now use the degree-three cyclic cover.  Define a continuous linear
map on its abelianization by
\[
 [X]\longmapsto0,\qquad [Y_j]\longmapsto\omega^j\in O.
\]
Conjugation by $x$ is multiplication by $\omega$ and conjugation by
$y$ is trivial on its target.  The commutator $[x,y]$ maps to
$\omega-1$.  Therefore the image of $f_g$ is
\[
 (\omega-1)\mathcal R_g(\omega,1).
\]
On the other hand, the proved cyclic-cover coefficient vector gives
that image as
\[
 \rho_3(g)-\frac{\rho_3(g)}2(\omega+\omega^2)
       =\frac{3\rho_3(g)}2.
\]
For $g\in D$ this is zero.  Since multiplication by $\omega-1$
is injective on $O$, it follows that
$\mathcal R_g(\omega,1)=0$.

Put $s=\omega-1$.  The series converges at $S=s$ because $s$ is
topologically nilpotent.  With $c=0$ the last equality reads
\[
 0=as+s^2u\qquad(u\in O).
\]
Thus $a\in sO\cap\mathbb Z_3=3\mathbb Z_3$.  Since $b=a$,
\[
 \mathcal R_g(\omega,\omega)=2as+s^2v\in s^2O
       \qquad(v\in O).
\]
Consequently
\[
 B_{g,3}^{\rm ad}(\omega,\omega)-1
       =s^2\mathcal R_g(\omega,\omega)\in s^4O=9O.
\]
The integral comparison with $T_g$ gives norm one and no residual
unit on $D$.  Lemma~\ref{lem:c6-low-fresh-three-cubes} now proves
the cube assertion.  The permitted conjugate marking replaces the
norm-one value by its inverse, which preserves cube membership.
\end{proof}

The strength of the congruence is essential.  The norm-one unit
$(-5+3\omega)/7$ is one modulo three but is not a cube: its
$\omega$ coefficient is not zero modulo nine, so it is not congruent
to either sign modulo nine.  This is an elementary local counterexample,
not an asserted GT value.  It shows why the earlier weaker raw-beta
congruence alone would not have settled the local assertion.

\subsection{The complete rational-three coordinate}

The following corollary is the complete coordinate at three mentioned at the beginning of this section. 

\begin{corollary}\label{cor:c6tame-three-coordinate}
The actual common-field discrepancy satisfies
\[
                         d_3\bmod3=0\qquad\text{on all }G.
\]
Together with the established eighth-root compatibility,
this gives \(d_3=0\) in \(\mathbb Z/12\) on all \(G\).
This is an additional consequence of the wild-three
lemma and arithmetic support, beyond the original
eighth-root assertion.
\end{corollary}
\sourcecredit{The sources cited with this argument are \citet[Theorem~3.7, pp.~6--7; Theorems~4.3 and 4.8, pp.~9,~11;
Remark~4.26, p.~18]{C6AConradDifferent};
\citet[Theorem~V.3.27 and Remark~V.3.28, p.~165]{MilneCFT};
\citet[Theorem~12.27, p.~124]{C6AMilneMF1997}.
The component results used here are Lemma~\ref{lem:c6tame-wild-three}, with their source credits.}

\begin{proof}[Arithmetic-support proof]\proofanchor{cor:c6tame-three-coordinate:proof-support}
The cyclic Kummer extension
\(E=K_3(3^{1/3})/K_3\) is unramified outside the
prime above three: the polynomial \(X^3-3\) has
discriminant \(-3^5\).
Its order-three character on
\(\operatorname{Gal}(K_3^{\mathrm{ab}}/K_3)\)
is therefore trivial on all local unit factors
away from three.
In the established primary-unit model
\[
 \mathcal C_3=
 \{u\in\widehat O_3^\times:
                  u_2\equiv1\pmod2,\quad
                  u_3\equiv1\pmod{1-\omega}\},
\]
this character depends only on the coefficient-three
component. This uses the actual product realization
and arithmetic reciprocity, not merely an abstract
isomorphism of its projections.
More explicitly, finite CM reciprocity gives the inverse Artin unit
class; the conditions at two and three pick its unique representative
modulo $\mu_6$. The map
$\mu_6\to(O_3/2)^\times\times(O_3/(1-\omega))^\times$
is an isomorphism, so no additional diagonal unit can mix these local
support statements after that representative has been chosen.

On the actual cyclotomic CM group, the raw
coefficient-three component lies in
\[
 \mathcal M_{3,3}
    =\{v\in O_{3,3}^\times:
                  v\overline v=1,\ v\equiv1\pmod{1-\omega}\}.
\]
Let \(\vartheta:\mathcal M_{3,3}\to\mu_3\) be the
restriction of the above arithmetic field character.
The full local norm-one group is
\[
                         N_{3,3}=\{\pm1\}\times\mathcal M_{3,3}.
\]
Indeed reduction modulo \(1-\omega\) takes its values
in \(\mathbb F_3^\times=\{\pm1\}\), and the constant
signs split this map.
Write \(e(t)\in\{\pm1\}\) for the residue of \(t\).
Then
\[
             \widetilde\vartheta(t)=\vartheta(e(t)t)
\]
is the unique extension of \(\vartheta\) to \(N_{3,3}\)
which kills the sign factor. It has order dividing three.

For \(\sigma\in H\cap M\), the actual normalization is
\(T_{\sigma,3}=\kappa(\sigma)\varrho_{3,3}(\sigma)\),
with \(\varrho_{3,3}(\sigma)\in\mathcal M_{3,3}\).
Thus \(e(T_{\sigma,3})=\kappa(\sigma)\) and
\[
 \widetilde\vartheta(T_{\sigma,3})
     =\vartheta(\varrho_{3,3}(\sigma)).
\]
This is precisely the actual action on \(3^{1/3}\).
In particular the diagonal Tate correction has been
retained and explicitly removed by a character which
kills it.

For \(g\in D\), match its pair of CM frame values by
one \(\sigma\in H\cap M\).
Lemma~\ref{lem:c6tame-wild-three} makes \(T_{g,3}\)
a cube, so
\(\widetilde\vartheta(T_{\sigma,3})=1\).
The actual CM restriction \(b(g)\) therefore fixes
\(3^{1/3}\); the radical restriction \(a(g)\) is
already trivial. This proves \(d_3(g)\bmod3=0\)
on \(D\).
The crossed law and \(G=DH\) extend it to all \(G\).
Combining it with \(d_3\bmod4=0\) in
\eqref{eq:c6tame-exceptional} and the Chinese remainder
isomorphism gives the complete coordinate assertion.
\end{proof}

\begin{proof}[Verification through the exact conductor and the Weber field]
\proofanchor{cor:c6tame-three-coordinate:proof-conductor}
Write $\pi=\omega-1$ and $\alpha=3^{1/3}$. Globally the cyclic
extension $K_3(\alpha)/K_3$ is unramified away from three, since
$X^3-3$ has discriminant $-3^5$. At the prime over three set
$F=\mathbb Q_3(\omega)$ and $L=F(\alpha)$. The element
\[
 \beta=\pi/\alpha,\qquad \beta^3=-\omega\pi
\]
has Eisenstein polynomial $Z^3+\omega\pi$ over $O_F$, because
$\pi^2=-3\omega$. Thus $[L:F]=3$, it is totally ramified, and
$\beta$ is a uniformizer. Moreover $O_L=O_F[\beta]$: in a power-basis
expansion $a_0+a_1\beta+a_2\beta^2$, the three terms have distinct
valuations modulo three, so integrality forces each $a_j\in O_F$.

The monogenic different formula gives
\[
 \mathfrak D_{L/F}=(3\beta^2),\qquad v_L(3\beta^2)=6+2=8.
\]
The trace-dual derivation of this formula is in
\cite[Theorem~3.7, pp.~6--7; Theorems~4.3 and 4.8, pp.~9,~11;
Remark~4.26, p.~18]{C6AConradDifferent}. For the displayed degree-three
basis it can also be seen directly: its trace-dual basis is obtained
from the coefficients of $(Z^3+\omega\pi)/(Z-\beta)$ divided by
$3\beta^2$. The residue degree is one, so the relative discriminant
exponent is also eight.
As a direct check, $-\omega\pi=1+2\omega$ and
$(1+2\omega)^2=-3$. The trace matrix of $1,\beta,\beta^2$ is
\[
 \begin{pmatrix}3&0&0\\0&0&3(1+2\omega)\\
 0&3(1+2\omega)&0\end{pmatrix},
\]
whose determinant is $81$ and whose $\pi$-valuation is eight.

The two nontrivial characters of this cyclic cubic extension have the
same conductor, since they are powers of one another and have the same
kernel. The conductor--discriminant formula therefore gives conductor
exponent $8/2=4$ at $\pi$, and no other finite conductor. Hence
\[
 \mathfrak f(K_3(3^{1/3})/K_3)=(\pi)^4=(9).
\]
Here the exact class-field input is
\cite[Theorem~V.3.27 and Remark~V.3.28, p.~165]{MilneCFT}; its
conductor--discriminant identity is stated there without the full proof.
The ray-class inclusion theorem places $K_3(3^{1/3})$ in the
modulus-nine ray field. Since $K_3$ has class number one, finite CM
reciprocity identifies this ray field with the field of Weber values on
$E_3[9]$ for $E_3:y^2=x^3+1$; the Weber function is a nonzero
constant multiple of $x^3$ and is invariant under $O_3^\times=\mu_6$
\cite[Theorem~12.27, p.~124]{C6AMilneMF1997}.

For $g\in D$ choose one arithmetic CM representative $\sigma\in H\cap M$
with the same paired frames. The wild-three proof gives
$T_{\sigma,3}\equiv1\pmod9$. The actual raw Tate action is
$\varrho_{3,3}(\sigma)=\kappa(\sigma)T_{\sigma,3}\equiv\pm1\pmod9$.
Both signs fix every Weber value on $E_3[9]$, so the actual CM action
fixes $3^{1/3}$. The diagonal correction has thus been retained rather
than ignored. The radical action on $D$ is trivial, giving
$d_3(g)\bmod3=0$. Equation~\eqref{eq:c6tame-crossed} extends this to
all $G$, and the already established modulo-four coordinate gives
$d_3=0$ in $\mathbb Z/12$.
\end{proof}

\subsection{The finite local tests and their simultaneous meaning}

For \(j=3,4\), write \(N_{j,\ell}\) for the corresponding
local norm-one group, with the level-four condition when
\(\ell=2\). At an unramified coefficient prime, let
\(\overline t\) denote reduction in its residue torus.

\begin{lemma}\label{lem:c6tame-local-powers}
For \(\ell\ge5\), the cubic residue torus is cyclic of
order \(\ell-\chi_{-3}(\ell)\), and
\[
 t\in N_{3,\ell}^3
 \quad\Longleftrightarrow\quad
 \overline t^{\,(\ell-\chi_{-3}(\ell))/3}=1.
\]
For every odd \(\ell\), the harmonic residue torus is
cyclic of order \(\ell-\chi_{-4}(\ell)\), and
\[
 w\in N_{4,\ell}^2
 \quad\Longleftrightarrow\quad
 \overline w^{\,(\ell-\chi_{-4}(\ell))/2}=1.
\]
\end{lemma}

\begin{proof}
In the split case the quadratic order is
\(\mathbb Z_\ell\times\mathbb Z_\ell\) and norm-one
units are \((u,u^{-1})\); reduction gives
\(\mathbb F_\ell^\times\).
In the inert case the residue field is
\(\mathbb F_{\ell^2}\), whose multiplicative group is
cyclic; the norm kernel has order \(\ell+1\).
Reduction onto that kernel is surjective, for instance
by lifting its roots of unity by Hensel's lemma.
These are precisely the two displayed orders.

The reduction kernel is an abelian pro-\(\ell\) group.
Raising to an integer prime to \(\ell\) is an automorphism
of such a group: it is an automorphism of every finite
\(\ell\)-group quotient, and their unique inverse powers
are compatible. Thus no extra cube or square obstruction
lies in the reduction kernel in the stated cases.
In a cyclic group of order \(n\), with \(m\mid n\),
the \(m\)-th powers are exactly the kernel of
\(z\mapsto z^{n/m}\). Taking \(m=3\) or \(m=2\)
proves the assertions.
\end{proof}

For \(g\in D\), the missing small coefficient primes
are already controlled:
\begin{enumerate}
\item At two, \(N_{3,2}(4)\) is pro-two, so cubing is
 an automorphism. More explicitly its logarithm is
 \(4(1+2\omega)\mathbb Z_2\), on which multiplication
 by three is invertible.
\item At three, \(T_{g,3}\) is a cube by
 Lemma~\ref{lem:c6tame-wild-three}.
\item At two, Lemma~\ref{lem:c6two-beta-degree} gives the proved harmonic congruence
 \(W_{g,2}\equiv I\pmod{16}\), valid on all \(N\),
 places \(\log W_{g,2}\) in \(16i\mathbb Z_2\).
 In particular it lies in twice \(4i\mathbb Z_2\), so
 \(W_{g,2}\) is a square in \(N_{4,2}(4)\).
\item At three, the harmonic parity is
 \(\psi_3(g)=0\), by
 Proposition~\ref{prop:aq-cubic-harmonic-parity}.
 Thus \(W_{g,3}\bmod3\in\{I,-I\}\), the square subgroup
 of the cyclic harmonic torus of order four.
 Its pro-three reduction kernel is uniquely
 two-divisible, so \(W_{g,3}\) is a square locally.
\end{enumerate}

The compact product condition is exact:
\[
 \left(\prod_\ell N_{3,\ell}\right)^3
                     =\prod_\ell N_{3,\ell}^3,\qquad
 \left(\prod_\ell N_{4,\ell}\right)^2
                     =\prod_\ell N_{4,\ell}^2.
\]
One inclusion is immediate. For the other, choose a local
root in each factor; the tuple is an element of the
same adelic product, with the required condition at two.
Thus the local analysis retains the simultaneous image.

\begin{theorem}[The cubic part of the exact tame gate]
\label{thm:c6tame-cubic}\label{thm:lr-tame-cubic-gate}
The order-three part of \(d\) is zero on \(G\) if and
only if, for every \(g\in D\) and every prime \(\ell\ge5\),
\begin{equation}\label{eq:c6tame-cubic-test}
 \overline{B_{g,\ell}^{\mathrm{ad}}(\omega,\omega)}
             ^{\,(\ell-\chi_{-3}(\ell))/3}=1.
\end{equation}
For a fixed \(g\in D\), the corresponding pointwise
equivalence holds. In the split case use a primitive
cube root in \(\mathbb F_\ell\), and in the inert case
one in \(\mathbb F_{\ell^2}\).
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:c6tame-cubic-field}, Lemma~\ref{lem:c6tame-local-powers}, with their source credits.}

\begin{proof}\proofanchor{thm:c6tame-cubic:proof}
Lemma~\ref{lem:c6tame-cubic-field} identifies the
pointwise order-three discrepancy with cube membership
of \(T_g\) in the full \(N_3(4)\).
The preceding small-prime analysis and the simultaneous
product equality reduce that condition exactly to the
cubic tests of Lemma~\ref{lem:c6tame-local-powers} at
\(\ell\ge5\).
On \(D\), the integral cubic comparison identifies
\(T_g\) with the actual raw beta value or its quadratic
conjugate. In a norm-one torus, conjugation is inversion,
which preserves both cube membership and the displayed
power test. This gives
\eqref{eq:c6tame-cubic-test}.
Finally \(G=DH\) and \eqref{eq:c6tame-crossed} identify
the universal condition on \(D\) with vanishing of the
order-three discrepancy on all \(G\).
\end{proof}

\begin{theorem}[The full exact tame criterion]
\label{thm:c6tame-full}\label{thm:aq-radical-cm-tame-gate}
The actual discrepancy \(d\) is zero on all \(G\)
if and only if, for every \(g\in D\) and every
prime \(\ell\ge5\),
\begingroup
\makeatletter
\let\cSixTameOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixTameOriginalLabel{#1}%
  \@ifundefined{cSixTameAlias@#1}{}{%
    \expandafter\cSixTameOriginalLabel\expandafter{\csname cSixTameAlias@#1\endcsname}}}
\@namedef{cSixTameAlias@eq:c6tame-frame-cubic}{eq:c6-low-fresh-tame-cube}
\@namedef{cSixTameAlias@eq:c6tame-frame-harmonic}{eq:c6-low-fresh-tame-square}
\begin{align}
 \overline{T_{g,\ell}}^{\,(\ell-\chi_{-3}(\ell))/3}
       &=1,\label{eq:c6tame-frame-cubic}\\
 \overline{W_{g,\ell}}^{\,(\ell-\chi_{-4}(\ell))/2}
       &=1.\label{eq:c6tame-frame-harmonic}
\end{align}
\makeatother
\endgroup
Equivalently, these are the same tests on
\(B_{g,\ell}^{\mathrm{ad}}(\omega,\omega)\) and
\(B_{g,\ell}^{\mathrm{ad}}(i,-1)\), respectively.
For each fixed \(g\in D\), both tests at all
\(\ell\ge5\) are equivalent to \(d(g)=0\).
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:c6tame-cubic-field}, Lemma~\ref{lem:c6tame-quartic-field}, Theorem~\ref{thm:aq-harmonic-integral-marking}, with their source credits.}

\begin{proof}[First proof: the actual compositum]\proofanchor{thm:c6tame-full:proof-first}
On \(D\), the radical restriction is trivial.
The field \(I\) is generated by all rational cube
roots, all rational quartic roots, and the two
exceptional eighth roots. Indeed
\[
                     q^{1/12}=q^{1/3}/q^{1/4}.
\]
The two exceptional eighth-root actions already agree
by \eqref{eq:c6tame-exceptional}.
By Lemmas~\ref{lem:c6tame-cubic-field}
and \ref{lem:c6tame-quartic-field}, the remaining
pointwise requirements are precisely
\[
                      T_g\in N_3(4)^3,\qquad
                      W_g\in N_4(4)^2.
\]
One actual matched arithmetic pair is used for these
field restrictions; separate unrelated lifts are not
chosen. Fixing both indicated subfields fixes their
compositum, so no additional compatibility condition
has been discarded.

The local power lemma, the four small-prime conclusions,
and the product-of-power-images equality give exactly
\eqref{eq:c6tame-frame-cubic} and
\eqref{eq:c6tame-frame-harmonic}.
The cubic beta comparison is the same as in the
preceding theorem. The harmonic comparison is the
single integral marking in
Theorem~\ref{thm:aq-harmonic-integral-marking}, valid
on all \(N\), hence on \(D\).
Replacing an embedding by its quadratic conjugate
inverts the norm-one value and leaves either power
test unchanged.
This proves all pointwise equivalences.
Finally every element is \(gh\) with \(g\in D\), \(h\in H\);
equation \eqref{eq:c6tame-crossed} gives \(d(gh)=d(g)\).
Thus the universal pointwise conditions are equivalent
to \(d=0\) on all \(G\).
\end{proof}

\subsection{A second proof of the criteria with the exceptional input explicit}

Its only input at the rational prime two is the complete-coordinate
statement, Theorem~\ref{thm:c6two-complete}.

Write $d^{(3)}$ for the primary-three component of $d$, to distinguish
it from the single rational-prime coordinate $d_{q=3}$.

\begin{theorem}\label{thm:c6-low-fresh-cubic-criterion}
The following are equivalent:
\begin{enumerate}
\item $d^{(3)}=0$ on $G$;
\item $T_g\in N_3(4)^3$ for every $g\in D$;
\item for every $g\in D$ and every prime $\ell\ge5$,
\[
 \overline{B_{g,\ell}^{\rm ad}(\omega,\omega)}^{
                   (\ell-\chi_{-3}(\ell))/3}=1.
\]
\end{enumerate}
In the split case a primitive cube root is chosen in $\mathbb F_\ell$;
in the inert case it is chosen in $\mathbb F_{\ell^2}$.  Either choice
of primitive root gives the same criterion.
\end{theorem}
\sourcecredit{The component results used here are Theorem~\ref{thm:c6-low-fresh-cubic-field}, with their source credits.}

\begin{proof}\proofanchor{thm:c6-low-fresh-cubic-criterion:proof}
The maximal exponent-three subfield of $I/k$ is
$F_3=k(q^{1/3}:q\ {
m prime})$.  This also follows directly from
the established positive-root coordinates for $C$: restriction to
$q^{1/3}$ sends its half-coordinate to twice that coordinate modulo
three, an invertible factor.  Thus $d^{(3)}$ vanishes precisely when
the two actual maps agree on $F_3$.

It suffices to test $D$, since $G=DH$ and $d(xh)=d(x)$.
On $D$ the first map is trivial.  The second acts on $F_3$ by its
Eisenstein restriction, represented by $T_g$.  By
Theorem~\ref{thm:c6-low-fresh-cubic-field}, this field is the maximal
exponent-three field of $K_3^{\rm ab}/k$.  Its kernel in the actual
group $N_3(4)$ is exactly $N_3(4)^3$.  This proves the equivalence
of the first two assertions using the specified field maps.

The local analysis gives the equivalence of the second assertion with
all the finite equations \eqref{eq:c6-low-fresh-tame-cube}.  The
integral cubic comparison on $D$ identifies the frame with the actual
beta scalar, possibly inverted by one fixed conjugate marking.  The
condition that the displayed power equal one is unchanged by inversion.
This proves the third assertion with the specified actual residue
interpretation.
\end{proof}

The remaining complete coordinate at two is kept separate.  Denote its
conclusion by
\begin{equation}\label{eq:c6-low-fresh-H2}
 \textup{(H2)}\qquad d_{q=2}=0\quad\hbox{on }G
                 \quad\hbox{in }\mathbb Z/12.
\end{equation}
Only the statement (H2) is used here, not its proof.

\begin{theorem}\label{thm:c6-low-fresh-combined}
Using the previously proved $d_{q=3}\bmod4=0$ and the input
\textup{(H2)}, the condition $d=0$ on $G$ is equivalent to the following
two families of residue equations, for every $g\in D$ and every
prime $\ell\ge5$:
\[
 \boxed{\quad
 \overline T_{g,\ell}^{(\ell-\chi_{-3}(\ell))/3}=1,
 \qquad
 \overline W_{g,\ell}^{(\ell-\chi_{-4}(\ell))/2}=1.
 \quad}
\]
In their integral markings these are the cubic and harmonic beta
residues $B_{g,\ell}^{\rm ad}(\omega,\omega)$ and
$B_{g,\ell}^{\rm ad}(i,-1)$, respectively.  A simultaneous conjugate
marking inverts the relevant residues and leaves the tests unchanged.

Without importing \textup{(H2)}, the unconditional conclusion of this
proof is instead
\[
 d=0\quad\Longleftrightarrow\quad
 \bigl[d_{q=2}=0\ \hbox{and both displayed residue families hold}\bigr],
\]
still using the earlier eighth-root compatibility of three.
\end{theorem}
\sourcecredit{The component results used here are Theorem~\ref{thm:c6-low-fresh-quartic-field}, Lemma~\ref{lem:c6-low-fresh-gaussian-dyadic}, with their source credits.}

\begin{proof}\proofanchor{thm:c6-low-fresh-combined:proof}
If $d=0$, its restriction to $F_3$ is zero, so
$T_g\in N_3(4)^3$ for every $g\in D$.  Its restriction to
$F_4=k(q^{1/4}:q\text{ prime})$ is also zero.  Theorem
\ref{thm:c6-low-fresh-quartic-field} identifies the kernel of this
restriction in the actual Gaussian group with $N_4(4)^2$.
Thus $W_g\in N_4(4)^2$, and every displayed residue equation follows.

Conversely, suppose the residue equations hold and \textup{(H2)} is
available.  The cubic criterion proves $d^{(3)}=0$ on $G$.
For $g\in D$, the harmonic equations make $W_{g,\ell}$ a square
for every $\ell\ge5$.  Its coefficient-three component is already
a square by the finite harmonic sign.  Its coefficient-two component
is a square by Lemma~\ref{lem:c6-low-fresh-gaussian-dyadic}, because
\textup{(H2)} in particular makes $d_{q=2}(g)$ even.  Therefore
$W_g\in N_4(4)^2$, including all coefficient primes simultaneously.

The actual CM action thus fixes $F_4$ on $D$, and the radical action
does too.  Hence $d$ acts trivially on every $q^{1/4}$.  In the actual
half-coordinates for $C$, the action on that root is $(-1)^{d_q}$;
thus every $d_q$ is zero modulo two.  For $q\ne2,3$ the coordinate
group is $\mathbb Z/6$, and its primary-three part is already zero,
so its coordinate is zero.  At $q=2$, \textup{(H2)} gives the entire
coordinate.  At $q=3$, its primary-two part is zero by the previously
proved eighth-root compatibility, and its primary-three part is zero
by the cubic criterion.  This kills every coordinate of $C$ on $D$.
Finally $d(xh)=d(x)$ gives $d=0$ on $G$.

This proof proves both directions with exactly the listed inputs.
If \textup{(H2)} is not imported, adjoining it as a conjunct gives
the last assertion.  Elementary-two and elementary-three tests alone
cannot discard a remaining order-four coordinate: the abstract element
$6\in\mathbb Z/12$ is zero modulo two and modulo three, but nonzero
modulo four.  This is a limitation of that quotient argument, not an
assertion that such an element occurs in the actual discrepancy.
\end{proof}

The harmonic square test is in the norm-one torus.  In an inert
Gaussian residue field every norm-one element is a square in the ambient
$\mathbb F_{\ell^2}^{\times}$, whereas only half are squares in the
norm-one subgroup.  Confusing these two square questions would erase
the harmonic obstruction.  No theorem above asserts that either family
of residue equations holds universally on $D$.

\subsection{Identification of the remaining ordinary quadratic components}

\begin{proposition}\label{prop:c6tame-quadratic-identification}
For an odd prime \(q\), the coordinate \(d_q\bmod2\)
is an ordinary continuous quadratic character on \(G\):
every cyclotomic multiplier acts trivially on
\(\mathbb F_2\) in \eqref{eq:c6tame-crossed}.
It is zero on \(H\).
Let \(\widehat\Xi_{q,4}\) denote the canonical extension
of the harmonic relative character from
Corollary~\ref{cor:aq-harmonic-frame-relative-character}.
Then the preceding arithmetic field identification proves
the exact global equality
\begin{equation}\label{eq:c6tame-quadratic-identification}
                        d_q\bmod2=\widehat\Xi_{q,4}
                                   \qquad(q\ {\rm odd}).
\end{equation}
\end{proposition}
\sourcecredit{The component results used here are Corollary~\ref{cor:aq-harmonic-frame-relative-character}, with their source credits.}

\begin{proof}\proofanchor{prop:quadratic-field-identification-proof}
For \(g\in D\), its negative CM restriction
\(d(g)=b(g)^{-1}\) has the same quadratic action as
\(b(g)\). By \eqref{eq:c6tame-gamma-q}, its action
on \(q^{1/4}\) is
\[
                 \gamma_q(W_g)=\theta_q(W_g)+e_q\theta_2(W_g).
\]
The harmonic congruence modulo sixteen kills
\(\theta_2(W_g)\). The remaining term is exactly
\(\Xi_{q,4}(g)\), since \(\psi_q=0\) on \(D\).
Both sides of \eqref{eq:c6tame-quadratic-identification}
are ordinary continuous characters on \(G\), zero on
\(H\), and agree on \(D\). The factorization \(G=DH\)
therefore proves equality on all \(G\).
For \(q=3\) this character is already zero by the
known quartic compatibility. For \(q\ne2,3\), the
argument identifies the actual field component but
does not prove its vanishing.
\end{proof}

\paragraph{What remains a condition.}
The complete coordinates at two and three now vanish,
so the actual remaining image satisfies
\[
                  d(G)\subset\prod_{q\ne2,3}\mathbb Z/6,
\]
with zero coordinates understood at two and three.
The theorems above establish exact equivalences; they
do not establish the universal tame identities.
In particular, no assertion that the whole ordinary
relative quotient is trivial has been used to kill
the cyclotomically twisted cubic part.
The cubic criterion retains the multiplier action
modulo three, whereas the quadratic components in
\eqref{eq:c6tame-quadratic-identification} are ordinary
characters. Full joint radical--CM compatibility
remains precisely the simultaneous vanishing of the
displayed residue tests, equivalently \(d=0\).

\paragraph{Verification and the scope of the conclusions.}
Independent exact calculations made twenty-three checks: local
Eisenstein cube images modulo $9,27,81$; liftable Gaussian principal square
images modulo $8$ through $128$; both tame power tests modulo $\ell^2$
for $\ell=5,7,11,13,17,19$; and negative controls for three precise
errors. The latter reject replacing congruence one modulo nine by one
modulo three, replacing norm-one squares by squares in the ambient
quadratic residue field, and discarding an exceptional order-four
coordinate after only quadratic and cubic tests. All passed. These finite
checks do not prove infinite field equalities or universal GT identities.
The field containments, compactness arguments, integral comparisons, and
actual-coordinate arguments above supply those mathematical deductions.

The coefficient-three support corollary and its conductor verification were reviewed only after the independent low-exponent proof had been completed. In every
presentation the tame equations are equations of residue tori. None of
these proofs establishes their universal validity or the vanishing of the
whole relative quotient.
\space
\chapter{Duplication, harmonic identities, and tame obstructions}
\label{ch:duplication-tame-obstructions}
\section{The harmonic word gate and two exact nonimplication results}
\label{sec:c6obs-main}
\label{sec:aq-formal-tame-obstructions}

The actual harmonic frame gives an exact finite-word formulation of
rational-quartic compatibility. Two separate formal constructions then
show why beta identities and their differential consequences alone do
not settle the cubic tame tests. The first retains one coefficient of
an arithmetic beta function and works at every prime at least five.
The second takes a Fourier--Teichm\"uller projection at coefficient five.
Both constructions are integral Alexander data; neither is asserted to
be an element of profinite GT. A finite diagonal semidirect product,
and its full profinite cyclotomic version, also show that separate
arithmetic quotient identifications and an ordinary relative abelian
quotient do not determine a crossed discrepancy.

The earlier CM, Kummer, and integral-frame theorems are
used by both. The finite and profinite group models have the same
diagonal semidirect-product mechanism; they are both printed, without
claiming two different mechanisms. The common harmonic argument is
combined in one complete proof. The Gaussian elementary-two field used
below is proved twice before this section, in
Lemma~\ref{lem:c6tame-quartic-field} and
Theorem~\ref{thm:c6-low-fresh-quartic-field}.
The explicit marking comparison below also uses the explicit NS--Ihara embedding transport and the canonical definition \(\rho_n=\ell_n(f_g)\) in
Section~\ref{sec:aq-general-kummer}. The unqualified convention throughout
this section is NS, not the original Ihara convention.

The published input is Furusho's paper, Section 2.2,
p.~100, and Section 2.3 and Remark 2.4, p.~101, together with the
completed-variable dyadic formula on pp.~102--103
\cite{C5AFurusho2003}. These passages give the integral Schreier
coordinate, the Alexander module, the beta--gamma relation, and the
arithmetic Anderson multiplication formula. We have not checked Anderson's
original proof, cited there as Corollary 8.6.3. The formula is used only on actual arithmetic seeds. Its
completed-variable exponent is derived with the Fox marking, including
the effect of simultaneous inversion, below.

\subsection{Groups, actual quotients, and formal beta data}

Write
\[
 \begin{gathered}
 G=\widehat{\mathrm{GT}},\quad H=\iota(G_{\mathbb Q}),\quad
 M=\ker\lambda,\quad N=\ker(\lambda,\rho_2),\\
 D=\ker\lambda\cap\bigcap_{q\text{ prime}}\ker\rho_q,
 \qquad k=\mathbb Q^{\mathrm{ab}}.
 \end{gathered}
\]
The positive Kummer convention is
\[
 \sigma(q^{1/m})/q^{1/m}=\zeta_m^{\rho_q(\iota\sigma)}.
\]
All coordinates are full integral profinite coordinates. The canonical
joint Kummer theorem supplies \(G=DH\) and the actual simultaneous
translation group \(\prod_q2\widehat{\mathbb Z}\).
Put
\[
 K_3=\mathbb Q(\omega),\quad \omega^2+\omega+1=0,\qquad
 K_4=\mathbb Q(i),\quad
 L_{\mathrm{CM}}=K_3^{\mathrm{ab}}K_4^{\mathrm{ab}},
\]
\[
 L_{\mathrm{rad}}=k(q^{1/m}:q\text{ prime},m\ge1),\qquad
 N_j(4)=\{z\in\widehat O_j^{\times}:z\bar z=1, z_2\equiv1\pmod4\}.
\]
Theorem~\ref{thm:c6cm-complete} identifies the actual paired CM
image of \(G_k\) with
\[
 \mathcal E=\{(t,w)\in N_3(4)\times N_4(4):
                      \varepsilon_3(t)=\varepsilon_4(w)\}.
\]
It also constructs the actual quotient to
\(\operatorname{Gal}(L_{\mathrm{CM}}/\mathbb Q)\).
The Gaussian action on \(G_k\) is the actual full Tate action and
identifies \(\operatorname{Gal}(K_4^{\mathrm{ab}}/k)\) with
\(N_4(4)\).

Theorem~\ref{thm:c6rc-field} gives
\[
 I=L_{\mathrm{rad}}\cap L_{\mathrm{CM}}
   =k(q^{1/12}:q\text{ prime},2^{1/8},3^{1/8}),
\]
with half-Kummer coordinates of orders twelve at two and three,
and six at every other rational prime. Theorem~\ref{thm:c6two-complete}
identifies the actual coordinate on \(k(2^{1/24})\) by
\[
 \nu_{2,\mathrm{CM}}(t,w)\bmod3=2j_3(t),\qquad
 \nu_{2,\mathrm{CM}}(t,w)\bmod4=\nu_2(w).
\]
Here \(j_3\) factors through the cubic residue at coefficient three,
and \(\nu_2\) through the Gaussian residue modulo sixteen.
Only this already proved exact field normalization is used below.

For the beta function use the completed group ring
\[
 \Lambda_r=\widehat{\mathbb Z}[[\widehat{\mathbb Z}^{r}]],
 \qquad \Lambda_{p,r}=\mathbb Z_p[[\widehat{\mathbb Z}^{r}]].
\]
With the commutator convention \([x,y]=xyx^{-1}y^{-1}\), a formal
Alexander commutator coefficient \(R\in\Lambda_2\) has Fox row
\[
 D_xf=(1-V)R,\qquad D_yf=(U-1)R,
\]
and its beta multiplier is
\begin{equation}\label{eq:c6fresh-formal-beta}
 B(U,V)=1+(V-1)D_yf(U,V)
       =1+(U-1)(V-1)R(U,V).
\end{equation}
The free rank-one Alexander-module interface is the one reported in
Furusho (2003), Section 2.3, p.~101. The beta cocycle interface is
\eqref{eq:aq-cubic-conditional-beta-cocycle}.

At multiplier one the normalized beta identities are
\begin{align}
 B(U,1)&=B(1,U)=1,\label{eq:c6fresh-beta-normalization}\\
 B(U,V)&=B(V,U),\label{eq:c6fresh-beta-symmetry}\\
 B(U,V)B(UV,W)&=B(V,W)B(U,VW),
       \label{eq:c6fresh-beta-associativity}\\
 B(U,U^{-1})&=1,\qquad
 B(U^{-1},V^{-1})=B(U,V)^{-1}.
       \label{eq:c6fresh-beta-unitarity}
\end{align}
The second identity in \eqref{eq:c6fresh-beta-unitarity} follows from
the first, the normalized cocycle, and symmetry. For example,
\[
 B(U^{-1},V^{-1})=B(V^{-1},UV),\qquad
 B(V^{-1},UV)B(V,U)=1.
\]
For an actual multiplier-one GT beta function, the Fox two- and
three-cycle calculation giving the first identity is the calculation
printed in Section~\ref{sec:aq-cubic-arithmetic-kernel}, at the integral beta
interface. It remains valid in the full completed ring: after the
Fourier decomposition below, \(U-1\) is either a unit or a nonzero
formal parameter in every factor, and is therefore a non-zero-divisor.
Thus the cancellation used in that calculation is legitimate here too.

The zero-coordinate Anderson identity of order \(n\) is written in
multiplicative variables as
\begin{equation}\label{eq:c6fresh-An-zero}
 \prod_{a=0}^{n-1}B(U,U^a)
              =\prod_{\zeta^n=1}B(\zeta,U).
\end{equation}
The canonical NS and original Ihara completed-variable conventions
are distinguished in Lemma~\ref{lem:c6obs-arithmetic-exponent} below.
For zero Kummer coordinate both give exactly
\eqref{eq:c6fresh-An-zero}; no numerical-function sign is transferred
without the corresponding Fox calculation.

\subsection{The exact harmonic finite-word gate}

\begin{proposition}[The harmonic word criterion]
\label{prop:c6obs-harmonic-word}\label{prop:tame-harmonic-word-gate}
For every \(g\in D\),
\begin{equation}\label{eq:c6obs-word}
                         W_g=f_g(U^2,S)
                      \quad\text{in }\mathrm{SL}_2(\widehat{\mathbb Z}).
\end{equation}
Its coefficient-\(\ell\) residue belongs to
\[
 \mathcal T_\ell
   =\{aI+bS_\ell:a,b\in\mathbb F_\ell,\ a^2+b^2=1\},
 \qquad |\mathcal T_\ell|=\ell-\chi_{-4}(\ell).
\]
For a fixed \(g\in D\), agreement of the actual radical
and CM actions on every rational quartic root is
equivalent to
\begin{equation}\label{eq:c6obs-word-test}
                 f_g(U_\ell^2,S_\ell)^{(\ell-\chi_{-4}(\ell))/2}=I
                          \qquad(\ell\ge5\text{ prime}).
\end{equation}
The corresponding universal equivalence holds for
all \(g\in D\), and hence for global agreement of the
two actions on the rational quartic-root field.
This proposition identifies the tests; it does not
assert that every test is satisfied.
\end{proposition}
\sourcecredit{The component results are Proposition~\ref{prop:aq-normalized-GF1-from-dyadic}, Lemma~\ref{lem:c6two-beta-degree}, Proposition~\ref{prop:aq-harmonic-finite-common-sign}, Lemma~\ref{lem:c6tame-quartic-field}, with their source credits.}

\proofanchor{prop:tame-harmonic-word-gate:proof}
\subsubsection{The equality is in the full integral matrix group}

Fix
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
For \(g\in D\subset N\), the canonical modular normalization gives
\(D_g=I\), so \(W_g=q(\beta_g)^{-1}\).
Proposition~\ref{prop:aq-normalized-GF1-from-dyadic} gives in the
full signed profinite braid group
\[
 \beta_g(u^2,v^2)^{-1}=f_g(u^2,uvu).
\]
The continuous representation \(u\mapsto U,v\mapsto L\) therefore
proves
\begin{equation}\label{eq:c6fresh-harmonic-word}
 W_g=f_g(U^2,S)\qquad\text{in }
                   \mathrm{SL}_2(\widehat{\mathbb Z}).
\end{equation}
This uses the full signed equality, so no central sign or local lift
has been discarded. Its human dyadic inputs and precise order of the
word factors are already proved in the cited canonical proposition;
this note uses that proposition as an interface.

The integral harmonic comparison identifies \(W_g\) with an element
of \(N_4(4)\), with \(S\) representing \(i\). For an odd prime
\(\ell\), its residue therefore belongs to
\begin{equation}\label{eq:c6fresh-harmonic-torus}
 \mathcal T_\ell
  =\{aI+bS_\ell:a,b\in\mathbb F_\ell, a^2+b^2=1\}.
\end{equation}
If \(-1\) is a square modulo \(\ell\), the algebra
\(\mathbb F_\ell[i]\) is \(\mathbb F_\ell\times\mathbb F_\ell\);
the norm-one subgroup is \(\{(z,z^{-1})\}\), cyclic of order
\(\ell-1\). Otherwise it is \(\mathbb F_{\ell^2}\), with norm
\(z\mapsto z^{\ell+1}\); its kernel is cyclic of order \(\ell+1\).
The elementary fact that the multiplicative group of a finite field
is cyclic follows by comparing its exponent with the maximum number
of roots of \(X^e-1\). Thus in both cases
\begin{equation}\label{eq:c6fresh-torus-order}
 |\mathcal T_\ell|=\ell-\chi_{-4}(\ell).
\end{equation}
At coefficient two the displayed norm-one matrices are \(I,S_2\),
a cyclic group of order two, consistent with the same order formula
when \(\chi_{-4}(2)=0\). The dyadic integral square subgroup is treated
separately below. The determinant of \(aI+bS\) is \(a^2+b^2\),
so the scalar and matrix descriptions use exactly the same norm.

\subsubsection{Squares in the full adelic Gaussian norm-one group}

Write \(A_4=N_4(4)\). Its square subgroup is closed, because it is
the continuous image of a compact abelian group. Moreover
\[
 A_4^2=N_{4,2}(4)^2\times\prod_{\ell\text{ odd}}N_{4,\ell}^2;
\]
componentwise square roots may be chosen independently, and their
product is an element of the adelic group.

For odd \(\ell\), reduction maps \(N_{4,\ell}\) onto
\(\mathcal T_\ell\). In the split case this follows by lifting a
unit and its inverse. In the inert case the Teichm\"uller lift of a
residue of norm one still has norm one: its \((\ell+1)\)-st power
is one. The reduction kernel has unique square roots. Indeed an
element \(z\equiv1\pmod\ell\) has a unique square root
\(v\equiv1\pmod\ell\) by successive lifting in \(X^2-z\), whose
derivative is a unit. If \(z\bar z=1\), then
\((v\bar v)^2=1\) and \(v\bar v\equiv1\pmod\ell\), hence
\(v\bar v=1\). Consequently
\begin{equation}\label{eq:c6fresh-odd-square-test}
 w_\ell\in N_{4,\ell}^2
 \quad\Longleftrightarrow\quad
 \overline w_\ell\in\mathcal T_\ell^2
 \quad\Longleftrightarrow\quad
 \overline w_\ell^{(\ell-\chi_{-4}(\ell))/2}=1.
\end{equation}
The final equivalence uses cyclicity and the even order in
\eqref{eq:c6fresh-torus-order}.

At two, the convergent logarithm and exponential are inverse on
\(1+4\mathbb Z_2[i]\) and \(4\mathbb Z_2[i]\). This follows from
the estimates
\(v_2(x^m/m)\ge2m-v_2(m)\) and
\(v_2(x^m/m!)\ge2m-v_2(m!)\), together with the formal inverse
identities, all of which converge on these ideals. Conjugation
commutes with both series. For a norm-one element, the logarithm has
trace zero; in \(4\mathbb Z_2[i]\) that is exactly
\(4i\mathbb Z_2\), since the trace of \(a+bi\) is \(2a\).
Conversely its exponential has norm one. Therefore
\begin{equation}\label{eq:c6fresh-dyadic-squares}
 \log N_{4,2}(4)=4i\mathbb Z_2,
 \qquad N_{4,2}(4)^2=N_{4,2}(8).
\end{equation}
For \(g\in D\), Lemma~\ref{lem:c6two-beta-degree} gives the stronger
\(W_{g,2}\equiv I\pmod{16}\). Hence this dyadic square condition
is automatic.

At three, Proposition~\ref{prop:aq-harmonic-finite-common-sign} gives
\(W_{g,3}\bmod3=(-I)^{\eta(g)}\). Both \(I\) and \(-I=S_3^2\)
are squares in the order-four group \(\mathcal T_3\). Thus the
coefficient-three square condition is automatic as well. This uses
only that the exponent of \(S_3\) is even; its half \(\eta(g)\)
need not be zero. In particular the half-sign must not be confused
with the quadratic square character of the entire torus.

Combining these observations with \eqref{eq:c6fresh-odd-square-test}
gives, for each fixed \(g\in D\),
\begin{equation}\label{eq:c6fresh-adelic-square-test}
 W_g\in A_4^2
 \quad\Longleftrightarrow\quad
 f_g(U_\ell^2,S_\ell)^{m_\ell}=I
           \quad\text{for every prime }\ell\ge5,
 \qquad m_\ell=\frac{\ell-\chi_{-4}(\ell)}2.
\end{equation}
No finite collection of coefficient primes is substituted for the
universal quantifier in this statement.

\subsubsection{Exact field compatibility, including the pointwise assertion}

Let
\[
 F_4=k(q^{1/4}:q\text{ rational prime}).
\]
Lemma~\ref{lem:c6tame-quartic-field} and the actual Gaussian quotient identify
\[
 \operatorname{Gal}(F_4/k)=A_4/A_4^2.
\]
Indeed for any profinite abelian group \(A\), the maximal
exponent-two quotient is \(A/A^2\): a homomorphism to a group of
exponent two kills all squares, and the quotient itself has exponent
two. The square image is closed, as used above.

The radical and CM quotient maps both restrict to literal
\(\operatorname{Gal}(F_4/\mathbb Q)\)-actions. For \(g\in D\)
the radical action fixes every rational radical. The CM action on
\(F_4\) is precisely the image of \(W_g\) in \(A_4/A_4^2\),
by the proved actual Tate interpretation. Consequently the following
three conditions are equivalent, for that fixed \(g\):
\begin{enumerate}
\item the radical and CM actions agree on every positive rational
      quartic root, and hence on \(F_4\);
\item \(W_g\in A_4^2\);
\item the finite word identities in
      \eqref{eq:c6fresh-adelic-square-test} hold at all primes
      \(\ell\ge5\).
\end{enumerate}
This proves the requested pointwise equivalence with the actual field
maps, not merely a comparison of abstract group orders.

The equivalence is also simultaneous on \(G\). The two actions agree
on the actual arithmetic subgroup \(H\). Their difference on
\(F_4\) is the restriction of the already constructed common-field
crossed defect. If \(g=dh\) with \(d\in D,h\in H\), its crossed
law gives the same difference as for \(d\), because
\(\lambda(d)=1\). Thus agreement for all \(g\in G\) is equivalent
to agreement for all \(d\in D\), and hence to all the displayed
finite word tests. This is a gate, not a proof that those tests hold.
The field interpretation uses the established maximal elementary-two
Gaussian field theorem. The word identity and local square calculations
are separate ingredients of the equivalence.

\subsection{Crossed defects invisible to ordinary relative abelianization}\subsubsection{The finite diagonal model}

\begin{proposition}[A finite abstract countermodel]
\label{prop:c6obs-abstract}\label{prop:lr-abstract-countermodel}
Separate identifications of two arithmetic quotient
images do not imply that their cyclotomically crossed
discrepancy is zero.
This failure persists even when the ordinary relative
abelian quotient is zero, including its order-three
part.
\end{proposition}

\begin{proof}\proofanchor{prop:lr-abstract-countermodel:proof-finite}
Let \(V=\mathbb F_3\) and \(U_*=\{1,-1\}\), acting
on \(V\) by multiplication. Define finite groups
\[
 G_*=(V\oplus V)\rtimes U_*,\qquad
 H_*=\{(x,x,u):x\in V,\ u\in U_*\},\qquad
 A_*=V\rtimes U_*.
\]
Thus
\[
 (x,y,u)(x',y',u')
                 =(x+ux',y+uy',uu').
\]
The two projections
\[
 a_*(x,y,u)=(x,u),\qquad b_*(x,y,u)=(y,u)
\]
are homomorphisms and restrict to isomorphisms
\(H_*\simeq A_*\).
In particular
\[
                   G_*=(\ker a_*)H_*=(\ker b_*)H_*.
\]
Their common quotient \(U_*\) is the same multiplier
quotient, but their discrepancy is
\[
                 d_*(x,y,u)=a_*(x,y,u)b_*(x,y,u)^{-1}=x-y.
\]
It is zero on \(H_*\), nonzero at \((1,0,1)\), and
obeys the exact crossed law
\[
                         d_*(gg')=d_*(g)+u_gd_*(g').
\]
The joint image of \(G_*\) has order eighteen,
whereas that of \(H_*\) has order six.
Thus agreement of the two separate quotient images
does not imply agreement of the joint image.

Let \(M_*=\ker(G_*\to U_*)=V\oplus V\).
For \(c=(0,0,-1)\) and \(m\in M_*\),
\[
                              [c,m]=-2m=m
                                     \quad\text{in }V\oplus V.
\]
Hence \([G_*,M_*]=M_*\), and in particular
\[
 M_*/\bigl([G_*,M_*](M_*\cap H_*)\bigr)=0.
\]
Also \(G_*'=M_*\), so \(G_*^{\mathrm{ab}}=U_*\),
already covered by \(H_*\); its ordinary relative
abelian quotient is zero as well.
Nevertheless \(d_*\) is the nonzero order-three
crossed defect computed above.
All groups are finite, so continuity and closure
conditions cause no additional qualification.
This is an abstract countermodel to the stated
group-theoretic implication, not a construction
of an element of profinite GT.
\end{proof}

\subsubsection{The full profinite cyclotomic model}\proofanchor{prop:lr-abstract-countermodel:proof-profinite}

Let \(A=\mathbb Z/3\), and put
\[
 P=\widehat{\mathbb Z}^{\times},\qquad
 \mathcal G=(A\oplus A)\rtimes P,
\]
where \(u\in P\) acts through multiplication by \(u\bmod3\).
Set
\[
 \mathcal H=\{(a,a,u):a\in A,u\in P\},\qquad
 \lambda(a,b,u)=u.
\]
The multiplication is
\[
 (a,b,u)(c,d,v)=(a+uc,b+ud,uv).
\]
All groups are profinite and all displayed maps continuous. Define
\[
 r_1(a,b,u)=(a,u),\qquad r_2(a,b,u)=(b,u)
          \quad\text{in }\mathcal A=A\rtimes P.
\]
Their closed normal kernels are
\[
 C_1=\{(0,b,1):b\in A\},\qquad
 C_2=\{(a,0,1):a\in A\}.
\]
Each restriction \(r_j|_{\mathcal H}\) is an isomorphism onto
\(\mathcal A\), and \(\mathcal G=C_j\mathcal H\).
Thus both quotient identifications agree exactly with their common
arithmetic model \(\mathcal H\), separately.

Nevertheless their actual difference is
\[
 d(a,b,u)=r_1(a,b,u)r_2(a,b,u)^{-1}=a-b\in A.
\]
It vanishes on \(\mathcal H\), has image of order three, and obeys
\begin{equation}\label{eq:c6fresh-abstract-crossed}
 d(gh)=d(g)+\lambda(g)d(h).
\end{equation}
For example \(d(1,0,1)=1\). The joint kernel is trivial, whereas
\(\mathcal H\ne\mathcal G\); simultaneous saturation fails.

The ordinary relative abelian quotient is nevertheless trivial.
Since the translation subgroup and \(P\) are abelian,
\([\mathcal G,\mathcal G]\subset A\oplus A\).
Take \(u=-1\). Its commutator with a translation \(v\) is
\((u-1)v=-2v=v\) in \(A\oplus A\), so
\[
 \overline{[\mathcal G,\mathcal G]}=A\oplus A,
 \qquad \mathcal G^{\mathrm{ab}}\simeq P.
\]
The image of \(\mathcal H\) is all of \(P\). Hence
\begin{equation}\label{eq:c6fresh-relative-abelian-zero}
 \mathcal G/\overline{[\mathcal G,\mathcal G]\mathcal H}=1.
\end{equation}
Every ordinary continuous abelian character vanishing on
\(\mathcal H\) therefore vanishes, but the crossed character
\eqref{eq:c6fresh-abstract-crossed} does not. Its nontrivial
cyclotomic module action is essential: for the inversion element
\(t=(0,0,-1)\) and \(x=(1,0,1)\),
\(d(tx)=-1\ne d(t)+d(x)=1\).

The finite subgroup obtained by replacing \(P\) with \(\{1,-1\}\)
has eighteen elements and already exhibits every phenomenon. This
is an abstract obstruction to an inference from quotient statements;
it makes no assertion about the actual GT discrepancy.

\subsection{Arithmetic multiplication in the fixed completed variables}

Let
\[
 \Lambda_r=\widehat{\mathbb Z}[[\widehat{\mathbb Z}^{r}]]
             =\prod_p\mathbb Z_p[[\widehat{\mathbb Z}^{r}]].
\]
This product decomposition follows by first taking a
finite quotient of the abelian group, splitting its
coefficient ring into the product of \(\mathbb Z_p\)'s,
and then commuting inverse limits with products.
Write \(e_p\in\widehat{\mathbb Z}\) for the corresponding
central idempotent.
For \(F=\widehat F(x,y)\), its Alexander module
\(F'/F''\) is the free rank-one \(\Lambda_2\)-module
generated by \([x,y]\), with the fixed conjugation
convention; this is the interface stated on
p.~101 of \cite{C5AFurusho2003}.

For a multiplier-one arithmetic element \(\sigma\), write
\[
 [f_\sigma]=R_\sigma(X,Y)[x,y],\qquad
 B_\sigma(X,Y)=1+(X-1)(Y-1)R_\sigma(X,Y).
\]
Its beta unit is symmetric, associative, and normalized
to one on the axes. Associativity also follows directly
from the gamma factorization stated on that same page.
At every finite character, this factorization gives
the beta cocycle identity by cancellation.
Finite characters separate finite group algebras
after passage to characteristic-zero splitting fields,
so the identity holds in the completed integral algebra.

The additional multiplier-one boundary and unitary
identities are
\begin{equation}\label{eq:c6obs-beta-normalizations}
 B_\sigma(X,X^{-1})=1,\qquad
 B_\sigma(X,Y)B_\sigma(X^{-1},Y^{-1})=1.
\end{equation}
These may be read in the actual finite abelian covers.
For the first identity, the positive hexagon at
multiplier one conjugates \(xy\) by a commutator word,
so it fixes its boundary class in every character
with \(XY=1\). That boundary class spans the
nontrivial open homology character line: the
two-loop cellular differential is
\((X-1,Y-1)\), and at \(Y=X^{-1}\) its kernel
is generated by the boundary vector \((1,X)\).
The commutator vector is
\((1-X^{-1},X-1)=(1-X^{-1})(1,X)\), so its
multiplier is one.
For the second identity, inverse character lines
in the compact homology are paired perfectly,
and an arithmetic element fixing all roots of
unity preserves that pairing. The boundary
characters just treated and the axes have
multiplier one. This proves the identity on
all finite characters in characteristic zero,
and separation gives the integral equality.
In particular these statements retain integral
torsion specializations.

For \(n\ge1\), put
\begin{equation}\label{eq:c6obs-En}
 \mathcal E_{n,\sigma}(X)=
 \frac{\prod_{k=0}^{n-1}B_\sigma(X,X^k)}
      {\prod_{\zeta^n=1}B_\sigma(\zeta,X)}.
\end{equation}
The products are evaluated in a splitting coefficient
ring; their ratio is a unit.

\begin{lemma}[The arithmetic exponent in the canonical NS and original Ihara markings]
\label{lem:c6obs-arithmetic-exponent}
Let \(\sigma\in H\cap M\). All unqualified words, Alexander
coefficients and beta functions use the Nakamura--Schneps tangential
embedding fixed in Section~\ref{sec:aq-general-kummer}; thus
\(\rho_n(\sigma)=\ell_n(f_\sigma)\). In this canonical marking,
\begin{equation}\label{eq:c6obs-arithmetic-exponent}
             \mathcal E_{n,\sigma}(X)=X^{-n\rho_n(\sigma)}.
\end{equation}
Let \(f_\sigma^{\mathrm{Ih}}\) be the word in the original Ihara
embedding for the same actual Galois element, and let
\(B_\sigma^{\mathrm{Ih}}\) and \(\mathcal E_{n,\sigma}^{\mathrm{Ih}}\)
be its beta function and multiplication ratio. Then
\begin{equation}\label{eq:c6obs-arithmetic-exponent-Ihara}
          \mathcal E_{n,\sigma}^{\mathrm{Ih}}(X)
                         =X^{n\rho_n(\sigma)}.
\end{equation}
Both formulas hold in every coefficient component and at the integral
torsion/formal specializations. The sign difference compares two
specified arithmetic embeddings of the same Galois element.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Section 2, immediately after (2.1), author p.~7]{NS2000};
\citet[Section 2.3 and Remark 2.4, p.~101]{C5AFurusho2003};
\citet[Section 2.2 and footnote, p.~100]{C5AFurusho2003}.}

\begin{proof}
\proofanchor{lem:c6obs-arithmetic-exponent:proof}
The canonical convention must be fixed before importing an arithmetic
sign from Furusho. In Section~\ref{sec:aq-general-kummer} the Schreier
basis is \(x^n,Y_j=x^jyx^{-j}\), and \(\ell_n\) is the
coefficient of \(Y_0\). The definition is exactly
\(\rho_n(g)=\ell_n(f_g)\). The NS and original Ihara embeddings
are related by simultaneous generator inversion, as specified by the
normalization underlying that section
\cite[Section 2, immediately after (2.1), author p.~7]{NS2000}.
We calculate this transport below; it does not change the canonical
definition to \(-\ell_n\).

Anderson's arithmetic multiplication theorem, in the beta formulation
of \cite[Section 2.3 and Remark 2.4, p.~101]{C5AFurusho2003}, makes
the arithmetic multiplication ratio a monomial. It remains a monomial
after the explicit embedding transport. This use has arithmetic scope.
Its exponent in the current completed variables is determined directly.

Put
\[
 q_\sigma(X)=D_yf_\sigma(X,1)=(X-1)R_\sigma(X,1),
 \qquad D_X=X\partial_X,
\]
and define \(D\log A=A^{-1}DA\), requiring no analytic logarithm.
Differentiate the beta cocycle
\[
 B(X,Y)B(XY,Z)=B(Y,Z)B(X,YZ)
\]
in \(Z\) at one. Since \(B(X,1)=1\), this gives
\[
 D_Y\log B(X,Y)=q_\sigma(XY)-q_\sigma(Y).
\]
Symmetry supplies the analogous \(D_X\) formula, whence
\[
 D_X\log B(X,X^k)
 =(k+1)q_\sigma(X^{k+1})-q_\sigma(X)-kq_\sigma(X^k).
\]
Summing the numerator derivatives and subtracting the denominator
ones in \eqref{eq:c6obs-En} yields
\begin{equation}\label{eq:c6obs-multiplication-derivative}
 D_X\log\mathcal E_{n,\sigma}(X)
       =nq_\sigma(X^n)-\sum_{\zeta^n=1}q_\sigma(\zeta X).
\end{equation}

Reduce \(q_\sigma\) modulo \(X^n-1\) and write
\[
 q_\sigma(X)=\sum_{j=0}^{n-1}c_jX^j
                     \quad\text{in }\mathbb Z_p[C_n].
\]
The specialized Fox derivative in \(y\) of \(x^n\) is zero,
and that of \(Y_j=x^jyx^{-j}\) is \(X^j\). Hence the coefficients
are exactly the cyclic-cover coefficients of the canonical word.
Equivalently, \([x,y]\) has class \([Y_1]-[Y_0]\), consistent with
\(q_{[x,y]}=X-1\), and conjugation by \(x\) shifts the indices.
In particular the direct canonical coefficient is
\begin{equation}\label{eq:c6obs-direct-zero-coefficient}
                 c_0=c_0^{\mathrm{NS}}
                    =\ell_n(f_\sigma)=\rho_{n,p}(\sigma).
\end{equation}
Finite Fourier summation in a characteristic-zero splitting field
and axis normalization give
\[
 \sum_{\zeta^n=1}q_\sigma(\zeta)=nc_0,
                         \qquad q_\sigma(1)=0.
\]
Thus \eqref{eq:c6obs-multiplication-derivative} at one is
\(-n\rho_{n,p}(\sigma)\). This remains valid when \(p\mid n\),
since no division by \(n\) occurs. The logarithmic derivative of
\(X^a\) is \(a_p\). Varying \(p\) determines the full exponent
\(a=-n\rho_n(\sigma)\), and \(\mathcal E_{n,\sigma}(1)=1\)
removes an independent constant factor. We have therefore proved the
direct canonical formula
\begin{equation}\label{eq:c6obs-arithmetic-exponent-direct}
              \mathcal E_{n,\sigma}^{\mathrm{NS}}(X)
               =\mathcal E_{n,\sigma}(X)=X^{-n\rho_n(\sigma)}.
\end{equation}

To compare with the original Ihara notation, put \(C=(-1,1)\) and
let \(J\) invert both free generators. The group law gives
\[
 C(\lambda,f)C^{-1}=(\lambda,Jf),\qquad
 j_{\mathrm{NS}}=Cj_{\mathrm{Ih}}C^{-1},\qquad
 f_\sigma^{\mathrm{NS}}=Jf_\sigma^{\mathrm{Ih}}.
\]
For any word the Fox chain rule gives
\[
 D_y(Jf)(X,Y)=-Y^{-1}D_yf(X^{-1},Y^{-1}).
\]
Applying it to \(f_\sigma^{\mathrm{Ih}}\) yields
\begin{align}
 R_\sigma^{\mathrm{NS}}(X,Y)
   &=(XY)^{-1}R_\sigma^{\mathrm{Ih}}(X^{-1},Y^{-1}),
                       \label{eq:c6obs-inverted-Alexander}\\
 q_\sigma^{\mathrm{NS}}(X)
   &=-q_\sigma^{\mathrm{Ih}}(X^{-1}),
                       \label{eq:c6obs-inverted-q}\\
 B_\sigma^{\mathrm{NS}}(X,Y)
   &=B_\sigma^{\mathrm{Ih}}(X^{-1},Y^{-1}).
                       \label{eq:c6obs-inverted-beta}
\end{align}
The unitary identity further identifies the last expression with
\((B_\sigma^{\mathrm{Ih}}(X,Y))^{-1}\) at multiplier one; this is a
consequence of the substitution, not an additional inversion inserted
into the definition of the canonical beta function.

On the Schreier abelianization \(J\) sends \([Y_j]\) to
\(-[Y_{-j}]\), as well as \([x^n]\) to \(-[x^n]\).
Therefore \(c_0^{\mathrm{NS}}=-c_0^{\mathrm{Ih}}\).
Furusho's original Ihara convention is
\cite[Section 2.2 and footnote, p.~100]{C5AFurusho2003}
\[
 c_0^{\mathrm{Ih}}=\Psi_n^{(0)}=-\rho_n(\sigma),
 \qquad c_0^{\mathrm{NS}}=-\Psi_n^{(0)}=\rho_n(\sigma).
\]
Merely replacing the index \(j\) by \(-j\) would not negate the
zero coefficient; the negation comes from inversion of \(y\) as well.
Reindexing the roots of unity by inversion in the multiplication ratio
now gives the exact transport
\[
 \mathcal E_{n,\sigma}^{\mathrm{NS}}(X)
                 =\mathcal E_{n,\sigma}^{\mathrm{Ih}}(X^{-1}).
\]
It follows that the original Ihara exponent is \(+n\rho_n(\sigma)\),
proving \eqref{eq:c6obs-arithmetic-exponent-Ihara}. For \(n=2\)
this agrees with Furusho's original completed-variable formula
\(B\{X,X\}=X^{-2\Psi_2^{(0)}}B\{-1,X\}\), printed on p.~102.
Its transport to the NS embedding gives the negative canonical
exponent. No discrepancy in Furusho is asserted.
\end{proof}

\subsection{First formal construction: a coefficient idempotent at every tame prime}

\begin{proposition}[The formal beta obstruction]
\label{prop:c6obs-formal}\label{prop:lr-formal-beta-obstruction}
Beta associativity, unitarity, all dyadic Anderson
identities, vanishing of every integral rational Kummer
coordinate, and all local formal logarithmic derivatives
of the Anderson identities do not imply all tame cubic
tests as identities of formal integral Alexander data.
For each fixed prime \(\ell\ge5\), such data can be chosen
whose coefficient-\(\ell\) cubic norm-one residue fails
the test
\[
                          b^{(\ell-\chi_{-3}(\ell))/3}=1.
\]
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Remark 2.4, p.~101]{C5AFurusho2003}.
The component results used here are Lemma~\ref{lem:c6obs-arithmetic-exponent}, Lemma~\ref{lem:aq-joint-rational-kummer}, Proposition~\ref{prop:aq-cubic-harmonic-parity}, with their source credits.}

\begin{proof}
\proofanchor{prop:lr-formal-beta-obstruction:proof-idempotent}
We use the canonical NS beta function and its negative multiplication
exponent from Lemma~\ref{lem:c6obs-arithmetic-exponent}. This is the
same marking as the earlier integral frame comparisons.

Fix \(\ell\ge5\).
The exact simultaneous arithmetic Kummer image
Lemma~\ref{lem:aq-joint-rational-kummer} supplies
\(\sigma\in H\cap M\) with
\begin{equation}\label{eq:c6obs-chosen-arithmetic}
 \rho_\ell(\sigma)=2e_3,\qquad
 \rho_q(\sigma)=0\quad(q\ne\ell).
\end{equation}
In particular \(\rho_2(\sigma)=\rho_3(\sigma)=0\),
and every coefficient-\(\ell\) Kummer coordinate
of this arithmetic element is zero.
For every positive integer \(n\), the actual Kummer
action on products of compatible positive roots gives
\begin{equation}\label{eq:c6obs-composite}
                         \rho_n(\sigma)=2v_\ell(n)e_3.
\end{equation}

Let \(R_\sigma\) be its canonical NS Alexander coefficient.
Define the formal integral data by
\begin{equation}\label{eq:c6obs-patch}
 R_*=e_\ell R_\sigma,\qquad
 B_*=1+(X-1)(Y-1)R_*
                      =(1-e_\ell)+e_\ell B_\sigma.
\end{equation}
The coefficient-\(\ell\) component of \(B_*\) is
\(B_{\sigma,\ell}\), and every other coefficient
component is one.
It is an integral unit, with inverse
\((1-e_\ell)+e_\ell B_\sigma^{-1}\).
The class \(R_*[x,y]\) belongs to the actual integral
Alexander module. For example it is the class of
the profinite commutator word \(f_\sigma^{e_\ell}\);
this observation makes no assertion that the
resulting pair satisfies the GT defining relations.

Every cyclic-cover Kummer functional on \(F'/F''\)
is \(\widehat{\mathbb Z}\)-linear.
Indeed \(F''\) maps to zero in the abelianization
of every cyclic-cover subgroup, and the coordinate
functional on that abelianization is linear.
The canonical NS coordinate functional is \(\rho_n=\ell_n\).
Its linearity gives the patched coordinates
\[
                  \rho_n^*=e_\ell\rho_n(\sigma)=0
                                      \qquad(n\ge1),
\]
because \(e_\ell e_3=0\).
This proves vanishing of full integral coordinates,
not merely their coefficient-\(\ell\) reductions.

All the beta identities under consideration are
componentwise algebraic identities in the completed
coefficient rings. They hold for \(B_\sigma\) and
for the identity unit. Equation \eqref{eq:c6obs-patch}
therefore preserves associativity, symmetry, axis
and inverse-boundary normalization, and unitarity
\eqref{eq:c6obs-beta-normalizations}.
For every dyadic integer \(n=2^r\),
\eqref{eq:c6obs-composite} gives \(\rho_n(\sigma)=0\);
the arithmetic multiplication identity gives
\(\mathcal E_{n,\sigma}=1\).
Thus every dyadic Anderson identity
\(\mathcal E_{2^r,*}=1\) holds exactly in every
coefficient component.

We specify and verify the derivative assertion.
For every coefficient prime \(p\), every positive
integer \(n\), and every torsion character \(\zeta\),
use the formal substitution \(X=\zeta(1+Z)\).
The logarithmic derivative means
\((1+Z)\partial_Z\log\), or equivalently the
unit's inverse times its formal derivative.
At \(p\ne\ell\), the patched unit and every
multiplication ratio are one, so all these
derivatives vanish.
At \(p=\ell\), Lemma~\ref{lem:c6obs-arithmetic-exponent}
gives
\[
             \mathcal E_{n,*}(X)
                    =X^{-2n v_\ell(n)e_3}.
\]
If \(a=-2n v_\ell(n)e_3\), then \(a_\ell=0\).
The torsion/formal specialization of this monomial is
\[
                  X^a\big|_{X=\zeta(1+Z)}
                        =\zeta^a(1+Z)^{a_\ell}=\zeta^a.
\]
This is constant in \(Z\), including at torsion
characters with an \(\ell\)-power part.
Its local logarithmic derivative and every higher
formal derivative vanish. These are exactly the
zero-coordinate logarithmic consequences of the
Anderson identities. Their constant torsion values
have not been set equal to one.

It remains to show that a cubic test fails.
Choose a primitive cube root \(\omega\) in the
coefficient-\(\ell\) unramified splitting ring
and reduce modulo \(\ell\).
Set
\[
                        b=B_{\sigma,\ell}(\omega,\omega)\bmod\ell
                         =B_{*,\ell}(\omega,\omega)\bmod\ell.
\]
Because \(\sigma\in N\) and \(\psi_3(\sigma)=0\), the integral cubic comparison Proposition~\ref{prop:aq-cubic-harmonic-parity}
identifies this scalar, up to quadratic conjugation,
with its norm-one frame. Thus \(b\) lies in the
specified cubic residue norm-one torus.

In the numerator of \(\mathcal E_{\ell,\sigma}(\omega)\),
the factors with \(k\equiv0\pmod3\) are one by axis
normalization, and those with \(k\equiv2\pmod3\)
are one by inverse-boundary normalization.
The number of integers \(0\le k<\ell\) with
\(k\equiv1\pmod3\) is
\[
                         m_\ell=\frac{\ell-\chi_{-3}(\ell)}3.
\]
Thus that numerator reduces to \(b^{m_\ell}\).
For the denominator, adjoin the \(\ell\)-th roots
of unity in characteristic zero and then reduce
at a prime above \(\ell\).
Every such root reduces to one. Each integral
unit \(B_{\sigma,\ell}(\zeta,\omega)\) therefore
reduces to \(B_{\sigma,\ell}(1,\omega)=1\).
The complete denominator reduces to one.

On the other hand, the arithmetic monomial gives
\[
               \mathcal E_{\ell,\sigma}(\omega)
                    =\omega^{-\ell\rho_\ell(\sigma)}
                    =\omega^{-2\ell}.
\]
The idempotent \(e_3\) has value one on order-three
torsion, so the last equality is exact.
Consequently
\begin{equation}\label{eq:c6obs-failed-test}
                              b^{m_\ell}=\omega^{-2\ell}\ne1,
\end{equation}
since \(\ell\ne3\).
This fails precisely the claimed tame cubic test.
For example, at \(\ell=5\), it says
\(b^2=\omega^2\ne1\) in the norm-one group of
\(\mathbb F_{25}^\times\).
\end{proof}

\subsection{Second formal construction: the Fourier--Teichm\"uller projection at five}
\proofanchor{prop:lr-formal-beta-obstruction:proof-Fourier}

This construction uses the same canonical NS beta convention. It gives a second
proof of the stated nonimplication by failing the test at five; the
first construction additionally supplies a failure at each prescribed
prime at least five.

\paragraph{Claim.}
There exists formal integral Alexander data of multiplier one satisfying
\eqref{eq:c6fresh-beta-normalization}--\eqref{eq:c6fresh-beta-unitarity},
all identities \eqref{eq:c6fresh-An-zero} with \(n=2^r\), all integral
Kummer coordinates equal to zero, and every logarithmic derivative of
an Anderson identity, but for which
\[
 B_5(\omega,\omega)^{(5-\chi_{-3}(5))/3}
       =B_5(\omega,\omega)^2\ne1.
\]
The construction below gives an actual element of the completed
integral Alexander ring, not only one residue value.

\subsubsection{An arithmetic seed with its entire rational-two coordinate zero}

In the known paired CM image choose
\[
 t_5=\omega\in O_3\otimes\mathbb Z_5,\qquad
 t_p=1\ (p\ne5),\qquad w=1.
\]
At five the Eisenstein order is unramified quadratic and \(\omega\)
has norm one. The dyadic condition holds, and the two common-sign
coordinates are both zero. Thus \((t,w)\in\mathcal E\).
Choose its corresponding actual automorphism
\(c\in\operatorname{Gal}(L_{\mathrm{CM}}/k)\).
The exact rational-two normalization gives
\(\nu_{2,\mathrm{CM}}(t,w)=0\), so \(c\) fixes the specified
positive \(2^{1/24}\).

Let \(L_2=k(2^{1/m}:m\ge1)\). The common-field theorem and the
simultaneous Kummer coordinates give
\begin{equation}\label{eq:c6fresh-two-intersection}
 L_2\cap L_{\mathrm{CM}}=k(2^{1/24}).
\end{equation}
Indeed \(L_2\subset L_{\mathrm{rad}}\), so the intersection is
\(L_2\cap I\). In the product of half-Kummer translation coordinates,
restriction to \(L_2\) retains only the coordinate at two, while
restriction to \(I\) retains that coordinate modulo twelve.
The sum of their two closed kernels therefore retains exactly that
cyclic quotient and no other coordinate. This proves the literal
field equality \eqref{eq:c6fresh-two-intersection}.

The actions \(c\) on \(L_{\mathrm{CM}}\) and the identity on
\(L_2\) agree on their intersection. The standard Galois fiber-product
argument extends them to the compositum and then to an element
\(\sigma\in G_k\). For infinite extensions this follows by the
finite normal-subextension argument and compactness. Consequently
\[
 (T_{\iota\sigma},W_{\iota\sigma})=(t,1),\qquad
                  \rho_2(\iota\sigma)=0
                         \quad\hbox{in }\widehat{\mathbb Z}.
\]
Thus \(g_0=\iota\sigma\in N\). Since its harmonic residue at
three is the identity, Proposition~\ref{prop:aq-cubic-harmonic-parity}
gives \(a_2(g_0)=0\). The fixed integral cubic comparison gives
\begin{equation}\label{eq:c6fresh-seed-cubic}
 B_{g_0,5}(\omega,\omega)=\omega^{\epsilon},
                         \qquad\epsilon\in\{1,-1\},
\end{equation}
where the orientation is the fixed one, not a prime-dependent choice.
Both possibilities fail the desired cubic test at five.

This seed is an actual arithmetic element; its other Kummer
coordinates are not asserted to vanish. The next operation constructs
new formal data and proves their Kummer vanishing from the Fox row.
No arithmetic realization of the new data is assumed.

\subsubsection{Integral Fourier decomposition and the Teichm\"uller projection}

For a coefficient prime \(p\), split
\[
 \widehat{\mathbb Z}=\mathbb Z_p\times P_p,
       \qquad P_p=\prod_{r\ne p}\mathbb Z_r.
\]
For every finite quotient of \(P_p^d\), its group algebra over
\(\mathbb Z_p\) is finite étale, since its order is a unit. Fourier
factorization gives a product of the rings of integers in finite
unramified extensions. Passing to the inverse limit over these
quotients, and then adjoining the pro-\(p\) variables, gives
\begin{equation}\label{eq:c6fresh-Fourier}
 \Lambda_{p,d}\simeq
 \prod_{\mathcal O}
      O_{\mathcal O}[[T_1,\ldots,T_d]].
\end{equation}
The index \(\mathcal O\) ranges over Frobenius orbits of tuples of
prime-to-\(p\) roots of unity. In the factor represented by
\((\xi_1,\ldots,\xi_d)\), the variable \(U_j\) is
\(\xi_j(1+T_j)\). This is an integral decomposition: the finite
Fourier denominators divide the prime-to-\(p\) group order and are
units in \(\mathbb Z_p\).

For a unit \(A\) in a factor, let
\[
 \operatorname{tame}(A)
   =[\,\overline{A(0,\ldots,0)}\,]
             \in O_{\mathcal O}^{\times},
\]
where brackets denote the unique Teichm\"uller lift of the nonzero
residue. Its existence and uniqueness follow from the simple roots of
\(X^{p^f-1}-1\), where \(p^f\) is the residue-field cardinality.
Uniqueness shows that the lift is multiplicative and commutes with
unramified embeddings and Frobenius. Factor by factor this defines a
continuous multiplicative map
\begin{equation}\label{eq:c6fresh-tame-map}
 \operatorname{tame}:\Lambda_{p,d}^{\times}
                         \longrightarrow\Lambda_{p,d}^{\times}.
\end{equation}
Its image is constant in all the \(T_j\), and belongs to the
closed subring \(\mathbb Z_p[[P_p^d]]\).

This map commutes with every substitution
\[
 U_j\longmapsto\zeta_j\prod_k V_k^{m_{jk}}
\]
with integer \(m_{jk}\) and prime-to-\(p\) roots \(\zeta_j\),
after the necessary finite unramified scalar extension. In fact,
reduction at all \(T_k=0\) substitutes the corresponding roots
\(\zeta_j\prod_k\eta_k^{m_{jk}}\), and the uniqueness of their
Teichm\"uller lifts gives the same answer in either order. The
argument also applies to the diagonal, multiplication, inversion,
and constant-one substitutions needed for the beta identities.

Define
\begin{equation}\label{eq:c6fresh-new-B}
 B_5=\operatorname{tame}(B_{g_0,5}),\qquad B_p=1\quad(p\ne5),
                   \qquad B=(B_p)_p\in\Lambda_2^{\times}.
\end{equation}
The identification of the last product with \(\Lambda_2\) follows
from the coefficient Chinese-remainder decomposition in the defining
finite group rings. Normalization, symmetry, associativity and
unitarity of the seed are preserved by multiplicativity and the
substitution property. Thus \eqref{eq:c6fresh-new-B} satisfies all
four displayed beta identities integrally.

The actual arithmetic seed fixes every compatible root of two.
It therefore has \(\rho_{2^r}=0\) for every \(r\ge0\).
The arithmetic Anderson multiplication theorem consequently gives
\eqref{eq:c6fresh-An-zero} for all \(n=2^r\), as in
\cite[Remark 2.4, p.~101]{C5AFurusho2003} and
Lemma~\ref{lem:c6obs-arithmetic-exponent}. This is arithmetic scope.
Every \(2^r\)-th root is prime to five, so the substitution property
of \eqref{eq:c6fresh-tame-map} preserves every one of these identities.
At the other coefficient primes \(B_p=1\), so they hold there as
well. This proves all dyadic identities, not merely duplication or
finitely many sampled values of \(r\).

\subsubsection{Alexander divisibility and all integral Kummer coordinates}

If a Fourier factor has \(\xi_1=1\) or \(\xi_2=1\), the value
of \(B_5\) in that entire formal factor is one. Indeed its defining
residue is a value of the normalized seed on one of the axes. In every
other factor both \(U-1\) and \(V-1\) are units. Define
\[
 R_5=\begin{cases}
 0,&\xi_1=1\text{ or }\xi_2=1,\\
 (B_5-1)/((U-1)(V-1)),&\xi_1\ne1,\ \xi_2\ne1,
 \end{cases}
 \qquad R_p=0\quad(p\ne5).
\]
This is an element of the product of integral rings in
\eqref{eq:c6fresh-Fourier}; hence \(R\in\Lambda_2\), and
\eqref{eq:c6fresh-formal-beta} holds exactly. Moreover,
\begin{equation}\label{eq:c6fresh-axes-zero}
 R(U,1)=R(1,V)=0,
       \qquad D_yf(U,1)=(U-1)R(U,1)=0.
\end{equation}
The corresponding formal Fox row satisfies the fundamental identity
\((U-1)D_xf+(V-1)D_yf=0\). The rank-one Alexander interface
realizes it as the commutator class \(R[x,y]\). A representative
in the free commutator group may be chosen, but no GT assertion is
made about such a representative.

Here is why \eqref{eq:c6fresh-axes-zero} gives the actual integral
Schreier coordinates, rather than only an infinitesimal analogue.
For a positive integer \(n\), let
\[
 H_n=\ker\bigl(\widehat F(x,y)\to\mathbb Z/n, x\mapsto1,
                                                y\mapsto0\bigr).
\]
Use the basis \(x^n,x^{-j}yx^j\), \(0\le j<n\). In the
specialization \(U^n=1,V=1\), the Fox derivative in \(y\) of
\(x^n\) is zero, and that of \(x^{-j}yx^j\) is \(U^{-j}\).
The abelian image of every element of \(H_n\) is one in this finite
cyclic quotient. Therefore, if \(a_j\in\widehat{\mathbb Z}\)
are its integral coordinates on the conjugates of \(y\),
\[
 D_yf(U,1)\bmod(U^n-1)=\sum_{j=0}^{n-1}a_jU^{-j}.
\]
The group-ring basis is independent over \(\widehat{\mathbb Z}\).
Equation \eqref{eq:c6fresh-axes-zero} gives \(a_j=0\) for every
\(j,n\). In particular the canonical positive coordinates
\(\rho_n=\ell_n\) are zero integrally; the transported Ihara coordinates
are zero as well. This vanishing does not depend on either sign convention. The
calculation depends only on the Alexander class: \(F''\subset H_n'\),
so changing its representative changes none of these coordinates.

\subsubsection{Every logarithmic derivative is zero}

On \(\Lambda_{p,d}\), the logarithmic derivation in the \(j\)-th
variable is determined on group elements by
\[
 \delta_j(U_j^a)=a_pU_j^a,\qquad a\in\widehat{\mathbb Z},
\]
and is \((1+T_j)\partial/\partial T_j\) in the factors
\eqref{eq:c6fresh-Fourier}. It vanishes on
\(\mathbb Z_p[[P_p^d]]\). Thus
\[
 \delta_jB=0,\qquad B^{-1}\delta_jB=0
\]
at every coefficient prime. This is exact integral vanishing, not
vanishing only after reduction modulo five.

Every product or quotient occurring in an Anderson identity has zero
logarithmic derivative after this substitution, for every positive
integer \(n\). For \(n\) divisible by five, its root constants may
require ramified coefficients, but differentiation in \(U\) still
kills all the constant pro-five components; evaluation and the chain
rule give the same conclusion. Its expected Kummer term also has
zero derivative because all the integral coordinates just calculated
are zero. Consequently all logarithmic derivatives of the Anderson
identities hold. This does not claim their undifferentiated versions
for odd \(n\).

\subsubsection{The failed cubic test and a concrete finite shadow}

Equation \eqref{eq:c6fresh-seed-cubic} is already a Teichm\"uller
value at the coefficient-five characters \((\omega,\omega)\).
Hence the new formal beta function has
\[
 B_5(\omega,\omega)=\omega^{\epsilon}.
\]
Since \(\chi_{-3}(5)=-1\), the test exponent is two, and
\begin{equation}\label{eq:c6fresh-cubic-failure}
 B_5(\omega,\omega)^2=\omega^{2\epsilon}\ne1.
\end{equation}
Its norm is one: the conjugate is \(\omega^{-\epsilon}\).
Thus the failure is precisely a nontrivial cubic class in the
order-six norm-one residue torus, not failure to belong to that torus.

For \(\epsilon=1\), the restriction to the two order-three
characters has the table
\[
 B(\omega,\omega)=\omega,\quad
 B(\omega^2,\omega^2)=\omega^2,\quad
 B(\omega,\omega^2)=B(\omega^2,\omega)=1,
\]
with value one on both axes. Fourier inversion gives its element in
\(\mathbb Z_5[C_3^2]\):
\begin{equation}\label{eq:c6fresh-finite-shadow}
 1+\frac{(U-1)(V-1)(UV-1)}3,
                         \qquad U^3=V^3=1.
\end{equation}
The denominator is a five-adic unit. This finite shadow is normalized,
symmetric, unitary, Frobenius compatible, and satisfies every cocycle
identity on \(C_3^3\). The other orientation gives its inverse.

One must not use the polynomial in \eqref{eq:c6fresh-finite-shadow}
as a global beta polynomial: without the relations \(U^3=V^3=W^3=1\)
its associator is nonzero. Likewise, the logarithmic derivation on the
full completed group ring is not obtained by formally differentiating
a polynomial representative in this finite quotient. The integral
Fourier--Teichm\"uller construction, rather than that finite shadow,
proves the full countermodel. It meets exactly the enumerated formal
conditions and supplies no counterexample in GT.

\subsection{The precise nonimplication and its boundary}
The construction proves the whole formal-data
nonimplication of Proposition~\ref{prop:c6obs-formal}.
It does not produce a GT element violating a tame
test. Neither the full profinite pentagon nor the
full nonabelian distribution relations are asserted
for the patched word \(f_\sigma^{e_\ell}\).
The point is that the stated numerical Kummer and
formal differential consequences leave a nontrivial
constant torsion obstruction, even with exact
integrality, unitarity, and all dyadic identities.
The actual universal tame gate remains a separate
question about elements satisfying the full GT
relations.

The finite controls supporting these arguments check the complete
crossed law in the eighteen-element group, its derived subgroup and
separate quotient images, the order-three obstruction in
\(\mathbb F_{25}\), and all cocycle identities and Frobenius
compatibility of the \(C_3^2\) beta shadow. The local harmonic square
criteria have also been checked in the residue tori for the thirteen
primes from three to forty-three and in the liftable dyadic Cayley
residues modulo thirty-two. These finite checks support the displayed
algebra. The integral completed-ring constructions, the universal
quantifiers over dyadic orders and coefficient primes, and the actual
field interpretation are supplied by the proofs above.
\space
\section{Odd Anderson characters and an integral formal sign}
\label{sec:c6and-main}
\label{sec:aq-odd-anderson-characters}

The finite Anderson expression defines a quadratic character on the
whole gentle group.  We give two complete justifications of the
unitarity needed for that domain: an elementary class-two calculation
with a surface boundary relation, and a proof through profinite relative
duality.  The common finite orbit behind the formal gamma example is printed once.  The statements are \cite[Theorem~26.1, Corollary~26.2 and Proposition~26.3]{C5AArithmeticQuotient2026}.

The arithmetic Anderson identity is used only on the actual Galois
image.  No pentagon or Anderson multiplication identity is imposed on
a general gentle element.  The final formal construction is integral
and satisfies every dyadic multiplication identity, but is not asserted
to arise from a Grothendieck--Teichm\"uller element.

\subsection{Definitions and arithmetic inputs}

Put $F=\widehat F(x,y)$ and $z=(xy)^{-1}$.  The gentle group $G_0$
consists of the invertible standard positive automorphisms
\[
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g,
 \qquad \lambda_g\in\widehat{\mathbb Z}^{\times},\quad f_g\in F',
\]
satisfying the two relations
\begin{equation}\label{eq:c6and-two-three}
 \begin{split}
 f_g(x,y)f_g(y,x)&=1,\\
 f_g(z,x)z^m f_g(y,z)y^m f_g(x,y)x^m&=1,
 \qquad m=(\lambda_g-1)/2.
 \end{split}
\end{equation}
No pentagon, Anderson multiplication identity, or Kummer distribution
relation is included in this definition.  Products use the convention
\[
 f_{gh}=f_g\Phi_g(f_h),\qquad \lambda_{gh}=\lambda_g\lambda_h.
\]
Write $G=\widehat{\mathrm{GT}}\subseteq G_0$ and let $H$ be the
actual arithmetic image.  We use the established inclusions and
surjectivity
\[
 H\subseteq G\subseteq G_0,\qquad
 \lambda(H)=\widehat{\mathbb Z}^{\times},\qquad
 c=(-1,1)\in H.
\]
Put $M_0=\ker(\lambda:G_0\to\widehat{\mathbb Z}^{\times})$ and
$M=M_0\cap G$.

The integral Alexander interface is
\[
 \Lambda=\widehat{\mathbb Z}[[F^{\mathrm{ab}}]],\qquad
 F'/F''=\Lambda[x,y],\qquad [x,y]=xyx^{-1}y^{-1}.
\]
If $[f]=R_f(X,Y)[x,y]$, its abelianized Fox row is
\[
 \bigl(D_x f,D_y f\bigr)
       =\bigl((1-Y)R_f,(X-1)R_f\bigr).
\]
The normalized integral Alexander beta is
\begin{equation}\label{eq:c6and-beta-definition}
 B_g^{\mathrm{ad}}(X,Y)
 =1+(Y-1)D_yf_g(X,Y)
 =1+(X-1)(Y-1)R_{f_g}(X,Y).
\end{equation}
This definition is used for arbitrary multiplier, not just for $M_0$.
Superscripts are suppressed when no confusion is possible.

The rank-one module and the normalized/full multiplier distinction
are also described in Furusho (2003), Section 2.3, printed p.~101
\cite{C5AFurusho2003}.  The composition formula needed here will be
proved from the displayed Fox definition, rather than supplied as a
unitarity or multiplication theorem on $G_0$.

Two arithmetic inputs are used, with their domains kept separate.
First, for $h\in H$, the arithmetic Anderson identity implies
\begin{equation}\label{eq:c6and-arithmetic-input}
 \frac{\prod_{k=0}^{n-1}B_h(\omega,\omega^k)}
      {\prod_{\xi^n=1}B_h(\xi,\omega)}\in\mu_3
 \qquad ((n,3p)=1).
\end{equation}
Indeed, Furusho's Remark 2.4, printed p.~101, gives this ratio at
the angle $s=1/3$ as the exponential of an integral profinite
multiple of $2\pi i/3$.  The fixed choice between the exponential
coordinate and its inverse changes that exponent's sign and does
not change the assertion \eqref{eq:c6and-arithmetic-input}.
This is the only arithmetic Anderson consequence needed here.
It is a theorem for the actual arithmetic image, as explicitly
reported there from Anderson's arithmetic multiplication theorem;
its original absolute-Hodge-cycle proof is not reproduced here.  No such identity is assumed for $G$ or $G_0$.

Second, for the later relative specialization, Lemma~\ref{lem:aq-joint-rational-kummer}
supplies the simultaneous Kummer theorem with its full profinite
positive-root coordinates:
\begin{equation}\label{eq:c6and-radical-input}
 \begin{gathered}
 D=\ker\lambda\cap\bigcap_{q\ {\rm prime}}\ker\rho_q,
 \qquad G=DH,\\
 D\cap H=K_{\mathrm{rad}},\qquad
 K_{\mathrm{rad}}=\operatorname{Gal}
 (\overline{\mathbb Q}/L_{\mathrm{rad}}),\\
 L_{\mathrm{rad}}
 =\mathbb Q(\mu_\infty,q^{1/r}:q\ {\rm prime},\ r\geq1).
 \end{gathered}
\end{equation}
Here an arithmetic group is identified with its specified image.
The factorization is the actual simultaneous assertion, not a
coordinate-by-coordinate approximation.  The relative specialization below uses precisely these simultaneous
identifications.

\subsection{The Alexander crossed law on the whole gentle group}

\begin{lemma}\label{lem:c6and-beta-crossed}
For all $g,h\in G_0$,
\begingroup
\makeatletter
\let\cSixAndOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixAndOriginalLabel{#1}%
  \@ifundefined{cSixAndAlias@#1}{}{\csname cSixAndAlias@#1\endcsname}}
\@namedef{cSixAndAlias@eq:c6and-beta-crossed}{\cSixAndOriginalLabel{eq:c6and-beta-cocycle}}
\begin{equation}\label{eq:c6and-beta-crossed}
 B_{gh}(X,Y)=B_g(X,Y)
                  B_h(X^{\lambda_g},Y^{\lambda_g}).
\end{equation}
\makeatother
\endgroup
Every $B_g$ is a unit of $\Lambda$.  The full semilinear multiplier
on the commutator module is
\[
 P_{\lambda_g}(X)P_{\lambda_g}(Y)B_g(X,Y),
 \qquad (T-1)P_\lambda(T)=T^\lambda-1.
\]
\end{lemma}

\begin{proof}[First proof: direct Fox differentiation]
\proofanchor{lem:c6and-beta-crossed:proof-direct}
All Fox derivatives in this proof are abelianized after taking the
derivative.  The chain rule and the identity $\Phi_g(x)=x^{\lambda_g}$
give
\[
 D_y\Phi_g(x)=0,
 \qquad
 D_y\Phi_g(y)
   =P_{\lambda_g}(Y)+(Y^{\lambda_g}-1)D_yf_g
   =P_{\lambda_g}(Y)B_g.
\]
Since $f_g$ and $\Phi_g(f_h)$ have trivial abelianization,
\[
 D_y f_{gh}
 =D_yf_g+
   D_yf_h(X^{\lambda_g},Y^{\lambda_g})P_{\lambda_g}(Y)B_g.
\]
Multiplication by $Y-1$ and addition of one yield
\[
 \begin{split}
 B_{gh}
 &=B_g+(Y^{\lambda_g}-1)B_g
                        D_yf_h(X^{\lambda_g},Y^{\lambda_g})\\
 &=B_g B_h(X^{\lambda_g},Y^{\lambda_g}),
 \end{split}
\]
as asserted.  These are identities of continuous Fox derivatives;
equivalently, one may prove them first for integral powers and pass
to every finite coefficient and finite abelian quotient before taking
the inverse limit.  No division by $Y-1$ has been used.

Taking $h=g^{-1}$ gives an explicit multiplicative inverse of $B_g$.
For the full multiplier, apply the same calculation to $[x,y]$:
\[
 D_y\Phi_g([x,y])
 =(X^{\lambda_g}-1)P_{\lambda_g}(Y)B_g
 =(X-1)P_{\lambda_g}(X)P_{\lambda_g}(Y)B_g.
\]
The rank-one commutator-module interface identifies the displayed
coefficient as the multiplier.  The crossed law is thus valid for
the normalized beta under the stated convention, without any missing
cyclotomic prefactor.
\end{proof}

\begin{proof}[Second proof: the full semilinear multiplier]
\proofanchor{lem:c6and-beta-crossed:proof-multiplier}
The geometric-sum factors themselves can be controlled in the complete
integral algebra.  For $a\in\widehat{\mathbb Z}$, define
\[
                  P_a(X)=\frac{X^a-1}{X-1}
\]
by continuous extension of integral geometric sums.  Modulo a
coefficient modulus $N$ and the relation $X^d=1$, the sum depends
only on $a\bmod Nd$: adding $Nd$ contributes
$N(1+X+\cdots+X^{d-1})$, which is zero modulo $N$.
Thus the extension exists in every finite quotient and is compatible
with the inverse limits.  The integral identities and continuity give
\[
 P_{ab}(X)=P_a(X)P_b(X^a),\qquad
 P_a(X)^{-1}=P_{a^{-1}}(X^a)
                 \quad(a\in\widehat{\mathbb Z}^{\times}).
\]

Write $f=f_g$.  The abelianized Fox matrix of $\Phi_g$ is
\[
 \begin{pmatrix}
 P_{\lambda_g}(X)&(Y^{\lambda_g}-1)f_x\\
 0&P_{\lambda_g}(Y)+(Y^{\lambda_g}-1)f_y
 \end{pmatrix},
 \qquad f_x=(1-Y)R_f,\quad f_y=(X-1)R_f.
\]
Applied to the semilinearly transformed commutator cycle
$(1-Y^{\lambda_g},X^{\lambda_g}-1)^t$, this gives
\[
 P_{\lambda_g}(X)P_{\lambda_g}(Y)B_g(X,Y)
                                  (1-Y,X-1)^t.
\]
The full multiplier is consequently
$B'_g=P_{\lambda_g}(X)P_{\lambda_g}(Y)B_g$.
It is a unit because it represents an invertible semilinear action
on a rank-one module; the geometric-sum factors are units by the
preceding calculation.  This proves that $B_g$ is a unit.

Composition of the semilinear actions gives
\[
 B'_{gh}(X,Y)=B'_g(X,Y)
                       B'_h(X^{\lambda_g},Y^{\lambda_g}).
\]
Use $P_{ab}(X)=P_a(X)P_b(X^a)$ in both variables and cancel
the unit geometric-sum factors.  The result is exactly
\eqref{eq:c6and-beta-crossed}.  This second derivation also
checks directly that the normalized beta, rather than the full
Alexander multiplier, occurs in the finite Anderson expression.
\end{proof}

\subsection{Unitarity from the gentle peripheral relations}

\begin{lemma}\label{lem:c6and-peripheral}
Every $g\in G_0$ preserves each of the three peripheral conjugacy
classes with exponent $\lambda_g$.  More precisely, with
$a=f_g(y,z)$ and $f=f_g(x,y)$,
\begin{equation}\label{eq:c6and-z-image}
 \Phi_g(z)=(a y^m f)^{-1}z^{\lambda_g}(a y^m f).
\end{equation}
For $g\in M_0$, the displayed conjugator lies in $F'$.
\end{lemma}

\begin{proof}[First proof: the exchanged three-cycle]
\proofanchor{lem:c6and-peripheral:proof-exchanged}
Write also $b=f_g(z,x)$.  The three-cycle is
\[
                 b z^m a y^m f x^m=1.
\]
Apply the three-cycle with $x,y$ exchanged and use the two-cycle.
For completeness, put $z'=(yx)^{-1}=yzy^{-1}=x^{-1}zx$.
Then
\[
 f_g(z',y)=y f_g(z,y)y^{-1},\qquad
 f_g(x,z')=x^{-1}f_g(x,z)x.
\]
Substitution into the exchanged relation, followed by a cyclic
permutation of the factors, gives
\[
 f^{-1}y^{m+1}a^{-1}z^{m+1}b^{-1}x^{m+1}=1.
\]
Substitute $b^{-1}=z^m a y^m f x^m$ from the original three-cycle.
Since $2m+1=\lambda_g$, the result is
\[
 f^{-1}y^{m+1}a^{-1}z^{\lambda_g}a y^m f
                 x^{\lambda_g}=1,
\]
or
\[
 a^{-1}z^{\lambda_g}a
       =y^{-(m+1)}f x^{-\lambda_g}f^{-1}y^{-m}.
\]
Conjugating this equality by $y^m f$ yields
\[
 (a y^m f)^{-1}z^{\lambda_g}(a y^m f)
       =f^{-1}y^{-\lambda_g}f x^{-\lambda_g}
       =\Phi_g(z).
\]
The images of $x$ and $y$ were already peripheral by definition.
When $\lambda_g=1$, $m=0$ and both $a$ and $f$ lie in $F'$, proving
the last assertion.  This derivation used exactly the two gentle
relations and did not use a pentagon.
\end{proof}

\begin{proof}[Second proof: comparison with complex conjugation]
\proofanchor{lem:c6and-peripheral:proof-conjugation}
Right multiplication by $c=(-1,1)$ gives
$gc=(-\lambda_g,f_g)$.  Since $G_0$ is a group, both $g$
and $gc$ satisfy the three-cycle.  Put
\[
 A=f_g(x,y),\qquad C=f_g(y,z),\qquad J=f_g(z,x),
 \qquad m=(\lambda_g-1)/2.
\]
The two cyclically rotated three-cycles are
\[
 A x^m J z^m C y^m=1,
 \qquad
 A x^{-m-1}J z^{-m-1}C y^{-m-1}=1.
\]
The first equality yields
$C=z^{-m}J^{-1}x^{-m}A^{-1}y^{-m}$.
Substituting it into the second and using $2m+1=\lambda_g$
gives
\[
 A^{-1}y^{\lambda_g}A
     =x^{-m-1}Jz^{-\lambda_g}J^{-1}x^{-m}.
\]
Multiplication by $x^{\lambda_g}$ now proves the explicit
based peripheral formula
\begin{equation}\label{eq:c6and-peripheral}
 \Phi_g(xy)=x^mJ(xy)^{\lambda_g}J^{-1}x^{-m}.
\end{equation}
At multiplier one the conjugators of all three peripherals can
therefore be taken in $F'$.  For general multiplier, the original
three-cycle says
$C y^m A=z^{-m}J^{-1}x^{-m}$.  Thus the conjugation of
$z^{\lambda_g}$ by $(C y^m A)^{-1}$ is the same as its
conjugation by $x^mJ$, showing that
\eqref{eq:c6and-peripheral} is exactly equivalent to
\eqref{eq:c6and-z-image}.  This proof uses group closure and
the two three-cycles for $g$ and $gc$; it does not invoke a
pentagon or a topological realization.
\end{proof}

\begin{lemma}[Boundary values]\label{lem:c6and-boundary}
For $g\in M_0$, one has integrally
\[
 B_g(X,1)=B_g(1,Y)=B_g(X,X^{-1})=1.
\]
\end{lemma}

\begin{proof}
\proofanchor{lem:c6and-boundary:proof}
The first two equalities follow from
\eqref{eq:c6and-beta-definition}.  Set $R=R_{f_g}$ and
$Z=(XY)^{-1}$.  The two-cycle gives $R(X,Y)=R(Y,X)$.
At multiplier one the three-cycle gives, in the rank-one
commutator module,
\begin{equation}\label{eq:c6and-linear-hexagon}
 R(X,Y)+Z R(Y,Z)+Y^{-1}R(Z,X)=0.
\end{equation}
Indeed, $[z,x]=y^{-1}[x,y]y$ and
$[y,z]=z[x,y]z^{-1}$, so the two substituted commutator
coefficients are exactly $Y^{-1}$ and $Z$.

Write $D(X)=R(X,X^{-1})$.  Putting $Y=X^{-1}$ and $Y=1$
in \eqref{eq:c6and-linear-hexagon}, and using symmetry,
gives respectively
\[
 D(X)+R(X^{-1},1)+X R(1,X)=0,
\]
\[
 R(X,1)+X^{-1}R(1,X^{-1})+D(X)=0.
\]
Subtract the first equality from $X$ times the second.  It follows
that $(X-1)D(X)=0$.  Consequently
\[
 B_g(X,X^{-1})-1=(X-1)(X^{-1}-1)D(X)=0.
\]
This argument does not cancel $X-1$ in a completed group ring.
It is therefore valid in the full adelic ring, not only in a local
power-series factor.
\end{proof}

\begin{lemma}[Finite unitarity]
\leavevmode\label{lem:c6and-finite-unitarity}
\label{lem:all-finite-unitarity}
Let $g\in M_0$, let $p$ be an odd prime, and let
$a,b\in\overline{\mathbb F}_p^{\times}$ have orders prime to
$p$.  Then
\[
                   B_g(a,b)B_g(a^{-1},b^{-1})=1.
\]
Moreover $B_g(a,b)=1$ if $a=1$, $b=1$, or $ab=1$.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Proposition~3.1, p.~24, and Proposition~6.16, p.~54,
arXiv v1]{C6AWilkes2017}.
The component results used here are Lemma~\ref{lem:c6and-peripheral}, with their source credits.}

\begin{proof}[Elementary proof by a surface relation]
\proofanchor{lem:c6and-finite-unitarity:proof}
\proofanchor{lem:all-finite-unitarity:proof}
Choose $d$ prime to $p$ divisible by both orders and put
\[
 F_d=\ker\bigl(F\longrightarrow(\mathbb Z/d)^2\bigr),
 \qquad A_d=(\mathbb Z/d)^2.
\]
This is the completed fundamental group of the punctured degree
$d^2$ Fermat cover.  The automorphism $\Phi_g$ acts trivially
on the deck group and preserves $F_d$.  Its three base peripheral
conjugators lie in $F'\subseteq F_d$ by either proof of
Lemma~\ref{lem:c6and-peripheral}.  For a lift represented by
$t\in F$, one also has $\Phi_g(t)t^{-1}\in F'$.  Hence
each puncture above each base puncture is preserved individually,
and its positive peripheral generator is sent to a conjugate
within $F_d$.  The entire boundary homology is fixed pointwise.

At a nontrivial deck character $(a,b)$ the two-loop cellular
complex over $\overline{\mathbb F}_p$ is
\[
 \overline{\mathbb F}_p^{2}
    \xrightarrow{(a-1,b-1)}\overline{\mathbb F}_p.
\]
Its differential has rank one, so its first homology is a line.
The Fox calculation identifies the scalar action on that line
with $B_g(a,b)$.  The boundary representation is the sum of the
three permutation representations induced from
$\langle x\rangle,\langle y\rangle,\langle xy\rangle$
in $A_d$, with the single total-boundary relation removed.
Its nontrivial characters are exactly those with $a=1$, $b=1$,
or $ab=1$.  Each such character occurs on the corresponding
one-dimensional homology line.  Pointwise fixation of boundary
homology proves that its beta value is one.  At the trivial
character the Fox definition gives $B_g(1,1)=1$.

Here is an elementary justification that the induced compact
homology action preserves the intersection form.  There are
$3d$ punctures and the compact genus is
$h=(d-1)(d-2)/2$.  Take a profinite surface presentation
\[
             \prod_{j=1}^{h}[A_j,B_j]C_1\cdots C_{3d}=1.
\]
Kill the closed normal subgroup generated by
$C_1,\ldots,C_{3d-1}$.  Each of these peripheral conjugacy
classes is individually preserved by both $\Phi_g$ and its
inverse, so the induced map on the quotient is an automorphism.
That quotient is the free profinite group on the $2h$ handle
generators.  Its remaining boundary element is
\[
                         C_{3d}=\left(\prod_j[A_j,B_j]\right)^{-1},
\]
and its conjugacy class is preserved with exponent one.
In the class-two quotient the commutator subgroup is central.
The integral commutator coordinates therefore show that the
induced automorphism on handle homology fixes
\[
                         \Omega=\sum_{j=1}^{h}[A_j]\wedge[B_j].
\]
For explicitness, let $Q$ be its matrix and let
$J$ be the direct sum of
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Fixing this bivector gives $QJQ^t=J$.  Since $Q$ is
invertible and $J^{-1}=-J$, it follows equivalently that
$Q^tJQ=J$.  This is preservation of the compact intersection
form.  The computation uses integral commutator coordinates,
so remains valid in the profinite completion and after every
coefficient specialization.  If $h=0$, the compact homology
is zero and no handle argument is needed.

Deck transformations preserve the same form.  Consequently
character orthogonality makes the pairing between the
$(a,b)$ and $(a^{-1},b^{-1})$ compact lines nondegenerate,
and makes all other pairings zero.  When $a,b,ab\ne1$,
both lines survive compactification.  Applying $\Phi_g$ to
their nonzero pairing gives
$B_g(a,b)B_g(a^{-1},b^{-1})=1$.
The already proved boundary calculation treats every remaining
character.  This argument does not assume that a profinite
automorphism is induced by a homeomorphism of the cover.
\end{proof}

\paragraph{The profinite relative-duality input.}
The second pairing proof uses naturality of the relative cup product
and the profinite surface-with-boundary duality theorem
\cite[Proposition~3.1, p.~24, and Proposition~6.16, p.~54,
arXiv v1]{C6AWilkes2017}.  The finite-cover character calculation and
the orientation argument needed for this particular automorphism are
given in full below.  This approach does not require a topological
realization of a profinite peripheral automorphism.

\begin{lemma}[A second pairing proof through relative duality]
\label{lem:c6and-pairing}
Let $\phi$ be a continuous automorphism of $F$ with
\[
 \phi(x)=x,\qquad \phi(y)=f^{-1}yf,\qquad f\in F',
\]
which sends $z$ to a conjugate of $z$.  Suppose its normalized
Alexander multiplier is $B$.  For every characteristic-zero
finite-order pair $(a,b)$ with $a\ne1$, $b\ne1$, and $ab\ne1$,
\begin{equation}\label{eq:c6and-generic-unitarity}
                         B(a,b)B(a^{-1},b^{-1})=1.
\end{equation}
\end{lemma}
\sourcecredit{The component results used here are Lemma~\ref{lem:c6and-beta-crossed}, with their source credits.}

\begin{proof}
\proofanchor{lem:c6and-pairing:proof}
Choose $N$ divisible by the orders of $a,b$ and let
\[
 K_N=\ker\bigl(F\longrightarrow (\mathbb Z/N)^2\bigr),
 \qquad A_N=(\mathbb Z/N)^2.
\]
This is the profinite completion of the fundamental group of the
finite abelian cover of a sphere with three boundary circles.
The quotient action of $\phi$ on $A_N$ is the identity.
It preserves the finite family of boundary inertia subgroups of
$K_N$, taking their positively oriented generators to conjugate
positively oriented generators.  This follows by applying $\phi$
to the conjugates of $x^N,y^N,z^N$.  Thus it defines an automorphism
of the profinite group pair of this cover.

Here is the orientation assertion needed for the pairing, including
why an arbitrary profinite peripheral automorphism suffices.  Let
$\mathcal I_N$ be the finite family of boundary inertia groups.
For coefficients $\mathbb Z/\ell^r$, the relative homology sequence
contains an injective map
\[
 H_2(K_N,\mathcal I_N;\mathbb Z/\ell^r)
       \longrightarrow
       \bigoplus_{I\in\mathcal I_N}H_1(I;\mathbb Z/\ell^r),
\]
because $K_N$ is free profinite and has zero second homology.
The relative orientation class maps to the sum of all the
positively oriented boundary classes.  The sole relation among
these classes in the abelianization of a connected oriented
surface with boundary is that their sum is zero; this also follows
from its presentation
\[
 \prod_{j=1}^{g_N}[u_j,v_j]\,t_1\cdots t_{b_N}=1.
\]
The comparison for the surface pair is valid for these finite
coefficients by the cited relative-goodness theorem.  Since
$\phi$ permutes the oriented boundary classes without changing
their coefficients, it fixes the relative orientation class.

The natural relative cup product, or its dual intersection pairing,
therefore shows that $\phi$ preserves the perfect alternating
pairing on
\[
 V_N=H_1(K_N,\mathbb Z_\ell)\big/
       \langle\hbox{boundary classes}\rangle.
\]
More explicitly, on the ordinary surface this quotient has the
basis $u_1,v_1,\ldots,u_{g_N},v_{g_N}$ and the direct sum of
matrices $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
The relative cup product identifies that same pairing after
profinite completion.  Its naturality proves invariance for
$\phi$, without assuming that $\phi$ is induced by a homeomorphism.
One first makes this assertion with finite coefficients and then
passes to the inverse limit in $r$.  This avoids assigning a
discrete-coefficient cup product directly to a non-discrete
$\mathbb Q_\ell$ module.

Let $L/\mathbb Q_\ell$ contain $\mu_N$, with no restriction that
$N$ be prime to $\ell$.  In characteristic zero the group algebra
$L[A_N]$ splits into its character spaces.  For the character
$\chi$ taking $x,y$ to $a,b$, the graph-cover chain complex in
degrees one and zero is
\[
                   L^2\xrightarrow{(a-1,\ b-1)}L.
\]
Its kernel is the one-dimensional space generated by
$(1-b,a-1)$.  Boundary homology is a sum of the three permutation
modules associated to $\langle x\rangle,\langle y\rangle,
\langle xy\rangle$ in $A_N$.  Their $\chi$-components are zero
under the assumptions $a\ne1$, $b\ne1$, and $ab\ne1$.
Thus the same line is $(V_N\otimes L)_\chi$.

The vector $(1-b,a-1)$ is the Fox cycle of $[x,y]$.
At multiplier one, the calculation in
Lemma~\ref{lem:c6and-beta-crossed} shows that $\phi$ acts
on it by $B(a,b)$.  It acts on the inverse-character line by
$B(a^{-1},b^{-1})$.  Deck transformations preserve the pairing,
so different character spaces pair only when their characters
multiply to one: if $v,w$ have characters $\chi,\eta$, then
\[
 \langle v,w\rangle
   =\langle d v,d w\rangle
   =\chi(d)\eta(d)\langle v,w\rangle
                 \qquad(d\in A_N).
\]
Nondegeneracy of the pairing implies that its restriction between
the two one-dimensional inverse-character spaces is nonzero.
Preservation by $\phi$ now forces
$B(a,b)B(a^{-1},b^{-1})=1$.
\end{proof}

\begin{lemma}[Full integral unitarity and complex conjugation]
\leavevmode\label{thm:c6and-integral-unitarity}
\label{lem:c6and-integral-unitarity}
\label{lem-aq-full-alexander-unitarity}
\label{lem:full-integral-alexander-unitarity}
For every $g\in M_0$,
\begingroup
\makeatletter
\let\cSixAndOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixAndOriginalLabel{#1}%
  \@ifundefined{cSixAndAlias@#1}{}{\csname cSixAndAlias@#1\endcsname}}
\@namedef{cSixAndAlias@eq:c6and-integral-unitarity}{\cSixAndOriginalLabel{eq:full-alexander-unitarity}}
\begin{equation}\label{eq:c6and-integral-unitarity}
 B_g^{\mathrm{ad}}(X,Y)
                 B_g^{\mathrm{ad}}(X^{-1},Y^{-1})=1
                      \qquad\hbox{in }\Lambda.
\end{equation}
\makeatother
\endgroup
Consequently, if $p$ is odd and $a,b\in\overline{\mathbb F}_p^\times$
have finite orders prime to $p$, then
\[
 B_g(a,b)B_g(a^{-1},b^{-1})=1.
\]
The value is one if $a=1$, $b=1$, or $ab=1$.  In particular the
integral assertion holds on $M$, and for $w\in M$ one has
\begin{equation}\label{eq:full-alexander-symmetrization}
                         B_{wcwc^{-1}}^{\mathrm{ad}}=1.
\end{equation}
\end{lemma}
\sourcecredit{The component results used here are Lemma~\ref{lem:c6and-peripheral}, Lemma~\ref{lem:c6and-pairing}, Lemma~\ref{lem:c6and-boundary}, Lemma~\ref{lem:c6and-finite-unitarity}, with their source credits.}

\begin{proof}
\proofanchor{lem:c6and-integral-unitarity:proof}
\proofanchor{lem-aq-full-alexander-unitarity:proof}
\proofanchor{lem:full-integral-alexander-unitarity:proof}
Lemma~\ref{lem:c6and-peripheral} supplies the hypotheses of
Lemma~\ref{lem:c6and-pairing}.  Together with
Lemma~\ref{lem:c6and-boundary}, it proves unitarity at every
finite-order characteristic-zero character, including all boundary
characters.  Independently, the elementary surface-relation proof of
Lemma~\ref{lem:c6and-finite-unitarity} applies over any
characteristic-zero field containing the required roots: its
class-two calculation is integral and its character argument needs
only a splitting field in which the deck order is invertible.
Thus either of the two complete pairing arguments supplies the
character identities used in the following common integral descent.

To recover the entire integral adelic identity, fix a coefficient
prime $\ell$ and a finite quotient $A_N$.  The difference between
the two sides of \eqref{eq:c6and-integral-unitarity} has an
image in $\mathbb Z_\ell[A_N]$.  After tensoring with a field
containing $\mu_N$, every one of its characters is zero.  The
Fourier matrix over that characteristic-zero field is invertible,
so the image is zero there.  Since $\mathbb Z_\ell[A_N]$ is a
finite free $\mathbb Z_\ell$-module, it injects into its
characteristic-zero scalar extension.  Its integral image is
therefore already zero.  Taking all $N$, then all $\ell$, proves
the full completed-ring identity.  In particular this is not just
an assertion on the identity component of a pro-$\ell$ disk.

Choose Teichm\"uller lifts of $a,b$ to a finite unramified
extension of $\mathbb Z_p$, evaluate the integral equality, and
reduce modulo $p$.  This gives finite unitarity.  The three
boundary values reduce from Lemma~\ref{lem:c6and-boundary}.

Finally $B_c=B_{c^{-1}}=1$ and $\lambda_c=-1$.  Apply the crossed
law successively to $w,c,w,c^{-1}$ to obtain
\[
 B_{wcwc^{-1}}(X,Y)
     =B_w(X,Y)B_w(X^{-1},Y^{-1})=1.
\]
All parts have been proved on the claimed full domain; no
gentle-group beta associativity has been assumed.
\end{proof}

\subsection{The finite Anderson expression and its full domain}

Let $p\equiv5\pmod{12}$ be prime, let $n\geq1$ satisfy
$(n,3p)=1$, and fix $\omega\in\mathbb F_{p^2}$ of order three.
All beta values in the remainder of this subsection are reduced
modulo $p$.  Define
\begingroup
\makeatletter
\let\cSixAndOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixAndOriginalLabel{#1}%
  \@ifundefined{cSixAndAlias@#1}{}{\csname cSixAndAlias@#1\endcsname}}
\@namedef{cSixAndAlias@eq:c6and-E}{\cSixAndOriginalLabel{eq:odd-anderson-defect}}
\begin{equation}\label{eq:c6and-E}
 E_{p,n}(g;\omega)=
   \frac{\displaystyle\prod_{k=0}^{n-1}B_g(\omega,\omega^k)}
        {\displaystyle\prod_{\xi^n=1}B_g(\xi,\omega)}.
\end{equation}
\makeatother
\endgroup
All factors are nonzero by the unit assertion.  The denominator
is a product over all $n$ distinct roots in a common finite
extension of $\mathbb F_p$; its individual factors need not lie
in $\mathbb F_{p^2}$.

\begin{lemma}\label{lem:c6and-E-law}
For every $g\in G_0$, $E_{p,n}(g;\omega)$ lies in
$\mathbb F_{p^2}^{\times}$.  For $g,h\in G_0$,
\begin{equation}\label{eq:c6and-E-crossed}
 E_{p,n}(gh;\omega)
 =E_{p,n}(g;\omega)\,
       \sigma_{\lambda_g}\bigl(E_{p,n}(h;\omega)\bigr),
\end{equation}
where $\sigma_\lambda$ is the identity if $\lambda\equiv1\pmod3$
and the $p$-power Frobenius if $\lambda\equiv-1\pmod3$.
\end{lemma}

\begin{proof}
\proofanchor{lem:c6and-E-law:proof}
The coefficients of the reduced beta belong to $\mathbb F_p$,
so $B_g(a,b)^p=B_g(a^p,b^p)$.  The $p^2$-power map fixes
$\omega$ and permutes the $n$th roots because $(n,p)=1$.
It therefore fixes both the numerator and denominator of
\eqref{eq:c6and-E}; the ratio belongs to
$\mathbb F_{p^2}^{\times}$.

Apply \eqref{eq:c6and-beta-crossed} to every factor.
The resulting $h$-numerator is
$\prod_kB_h(\omega^{\lambda_g},\omega^{k\lambda_g})$.
The map $\xi\mapsto\xi^{\lambda_g}$ permutes $\mu_n$
since $\lambda_g$ is a unit modulo $n$.  The resulting
$h$-denominator is therefore
$\prod_{\eta^n=1}B_h(\eta,\omega^{\lambda_g})$.
Their ratio is exactly $E_{p,n}(h;\omega^{\lambda_g})$.
If $\lambda_g\equiv1\pmod3$, it is $E_{p,n}(h;\omega)$.
Otherwise $\omega^{\lambda_g}=\omega^{-1}=\omega^p$,
and Frobenius equivariance with another permutation of $\mu_n$
identifies it with $E_{p,n}(h;\omega)^p$.
\end{proof}

\begin{theorem}[Odd Anderson character on the entire gentle group]
\leavevmode\label{thm:c6and-character}
\label{thm:odd-anderson-character}
\label{thm-aq-anderson-signs}
For every $g\in G_0$,
\[
 E_{p,n}(g;\omega)\in
 T_p:=\ker\bigl(N_{\mathbb F_{p^2}/\mathbb F_p}\bigr).
\]
For all $g,h\in G_0$ it satisfies the cyclotomic crossed law
\[
 E_{p,n}(gh)=E_{p,n}(g)\,
                   \sigma_{\lambda_g}\bigl(E_{p,n}(h)\bigr),
\]
where $\sigma_\lambda$ is the identity for
$\lambda\equiv1\pmod3$ and the $p$-power Frobenius for
$\lambda\equiv-1\pmod3$.  The rule
\begingroup
\makeatletter
\let\cSixAndOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixAndOriginalLabel{#1}%
  \@ifundefined{cSixAndAlias@#1}{}{\csname cSixAndAlias@#1\endcsname}}
\@namedef{cSixAndAlias@eq:c6and-sign}{\cSixAndOriginalLabel{eq:odd-anderson-sign}\cSixAndOriginalLabel{eq-aq-anderson-quadratic-sign}}
\begin{equation}\label{eq:c6and-sign}
        (-1)^{\Theta_{p,n}(g)}
           =E_{p,n}(g;\omega)^{(p+1)/2}
\end{equation}
\makeatother
\endgroup
defines an ordinary continuous homomorphism
$\Theta_{p,n}:G_0\to\mathbb F_2$.  It is independent of
the choice between $\omega$ and $\omega^2$, and vanishes on
$H$.  Its restriction to the full group $G$ therefore factors through
$G/\overline{\langle\!\langle H\rangle\!\rangle}$.
No nonvanishing assertion on $G$ or $G_0$ is made.
\end{theorem}

\begin{proof}
\proofanchor{thm:c6and-character:proof}
\proofanchor{thm:odd-anderson-character:proof}
\proofanchor{thm-aq-anderson-signs:proof}
First take $u\in M_0$.  Frobenius takes the numerator in
\eqref{eq:c6and-E} to
\[
        \prod_{k=0}^{n-1}B_u(\omega^{-1},\omega^{-k}),
\]
which is the inverse numerator by finite unitarity.  Frobenius
takes its denominator to
$\prod_{\eta^n=1}B_u(\eta,\omega^{-1})$ after reindexing
by $\eta=\xi^p$.  Reindexing further by $\eta=\xi^{-1}$
and using unitarity identifies it with the inverse denominator.
Thus
\[
                      E_{p,n}(u)^p=E_{p,n}(u)^{-1},
\]
which proves the norm-one claim on $M_0$.

For an arbitrary $g\in G_0$, choose $h\in H$ with
$\lambda_h=\lambda_g$, using the actual cyclotomic
surjectivity, and put $u=gh^{-1}\in M_0$.  This proves the
set factorization $G_0=M_0H$; it does not assert any additional
gentle-group Kummer normalization.  Since $\lambda_u=1$,
the already proved crossed law gives
\[
                         E_{p,n}(g)=E_{p,n}(u)E_{p,n}(h).
\]
The first factor has norm one.  The arithmetic input
\eqref{eq:c6and-arithmetic-input} places the second
factor in $\mu_3$, which is a subgroup of $T_p$ because
$3\mid p+1$.  This proves the norm-one assertion on all of
$G_0$, with no pentagon or arithmetic multiplication identity
imposed on a general gentle element.

The group $T_p$ is cyclic of order $p+1$, so raising to
$(p+1)/2$ takes it to $\{1,-1\}$.  Apply this power to
\eqref{eq:c6and-E-crossed}.  Both possible automorphisms
$\sigma_{\lambda_g}$ fix $1$ and $-1$, giving
\[
 (-1)^{\Theta_{p,n}(gh)}
       =(-1)^{\Theta_{p,n}(g)+\Theta_{p,n}(h)}.
\]
As $p$ is odd, $1$ and $-1$ are distinct; hence this is an
ordinary homomorphism to $\mathbb F_2$, rather than just a
crossed homomorphism.  All its evaluations factor through a
finite coefficient and finite character quotient, so it is
continuous.

Frobenius equivariance gives
$E_{p,n}(g;\omega^2)=E_{p,n}(g;\omega)^p$.
Norm one identifies this with $E_{p,n}(g;\omega)^{-1}$.
Their powers in \eqref{eq:c6and-sign} coincide because
an element of $\{1,-1\}$ equals its inverse.
Finally, $3\mid(p+1)/2$ for the primes under consideration.
The arithmetic value in $\mu_3$ is therefore killed by that
power, proving $\Theta_{p,n}|_H=0$.
A continuous homomorphism to an abelian group which is zero on $H$
is zero on its closed normal closure, proving the last factorization.
\end{proof}

\subsection{The exact relative radical character at \texorpdfstring{$(17,11)$}{(17,11)}}

\begin{corollary}[The relative radical character under simultaneous normalization]
\leavevmode\label{cor:c6and-relative}
\label{cor:concrete-radical-anderson-character}
Let $H$ be the actual arithmetic image, let
$D=\ker\lambda\cap\bigcap_q\ker\rho_q$, and put
$K_{\mathrm{rad}}=G_{L_{\mathrm{rad}}}$ for the rational radical
field in \eqref{eq:c6and-radical-input}.  Assume the simultaneous
normalization and the specified relative quotient
\[
 G=DH,\qquad D\cap H=K_{\mathrm{rad}},\qquad
 B_{\mathrm{rad}}=
 D\big/\overline{\langle[G,D],K_{\mathrm{rad}}\rangle}.
\]
For $u\in D$ and $\omega\in\mathbb F_{289}$ of order three,
the formula
\begingroup
\makeatletter
\let\cSixAndOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixAndOriginalLabel{#1}%
  \@ifundefined{cSixAndAlias@#1}{}{\csname cSixAndAlias@#1\endcsname}}
\@namedef{cSixAndAlias@eq:c6and-relative-formula}{\cSixAndOriginalLabel{eq:concrete-radical-anderson-sign}}
\begin{equation}\label{eq:c6and-relative-formula}
 (-1)^{\psi_{17,11}(u)}
  =\left(\prod_{\substack{\xi^{11}=1\\\xi\ne1}}
                       B_u(\xi,\omega)\right)^9
\end{equation}
\makeatother
\endgroup
defines a continuous $G$-invariant quadratic character, zero on
$K_{\mathrm{rad}}$.  It induces an element of
$\operatorname{Hom}_{\mathrm{cts}}(B_{\mathrm{rad}},\mathbb F_2)$.
Its unique extension to $G$ which is zero on $H$ is
$\Theta_{17,11}|_G$.  In particular,
\[
 \psi_{17,11}=0\quad\Longleftrightarrow\quad
                         \Theta_{17,11}|_G=0.
\]
Neither side is asserted to be nonzero.
\end{corollary}

\begin{proof}
\proofanchor{cor:c6and-relative:proof}
\proofanchor{cor:concrete-radical-anderson-character:proof}
The displayed expression can first be calculated for any
$u\in M_0$.  Put $\nu=B_u(\omega,\omega)$.  Its Frobenius
conjugate is $B_u(\omega^{-1},\omega^{-1})=\nu^{-1}$,
so $\nu\in T_{17}$ and $\nu^{18}=1$.
The boundary values show that among the eleven numerator
factors $B_u(\omega,\omega^k)$, for $0\leq k\leq10$,
only $k=1,4,7,10$ can be different from one.  Thus
\[
 \prod_{k=0}^{10}B_u(\omega,\omega^k)=\nu^4,
 \qquad (\nu^4)^9=\nu^{36}=1.
\]
Let $P=\prod_{\xi^{11}=1}B_u(\xi,\omega)$.
Exactly as in the norm calculation, $P\in T_{17}$, so
$P^9\in\{1,-1\}$ and $P^{-9}=P^9$.  The factor with
$\xi=1$ is one.  Consequently
\[
          E_{17,11}(u)^9=P^{-9}=P^9,
\]
which proves that \eqref{eq:c6and-relative-formula}
is exactly the restriction of the already constructed
$\Theta_{17,11}$; in fact this equality of formulas holds
on $M_0$ before restricting to $D$.

Since $\Theta_{17,11}|_G$ is an ordinary homomorphism to
an abelian group, its restriction to $D$ is invariant under
conjugation by $G$ and kills $[G,D]$.  It kills
$K_{\mathrm{rad}}\subseteq H$ by arithmetic vanishing.
Continuity therefore makes it factor through the closed
denominator in $B_{\mathrm{rad}}$.

Here is the extension argument in full.  In any profinite
group $L$ with closed normal subgroup $J$, closed subgroup
$A$, and $L=JA$, let $\psi:J\to\mathbb F_2$ be continuous,
$L$-invariant, and zero on $J\cap A$.  Define
\[
                         \widetilde\psi(ja)=\psi(j).
\]
If $ja=j'a'$, then $j'^{-1}j=a'a^{-1}\in J\cap A$,
so the definition is independent of the decomposition.  Since
\[
 (ja)(j'a')=j(aj'a^{-1})aa',
\]
invariance gives
$\widetilde\psi((ja)(j'a'))=\psi(j)+\psi(j')$.
The product map $J\times A\to L$ is a continuous surjection
from a compact space to a Hausdorff space, hence a quotient
map.  Its pullback of $\widetilde\psi$ is the continuous
function $(j,a)\mapsto\psi(j)$, so the descended function
is continuous.  It is the only extension vanishing on $A$
because every element has the form $ja$.

Apply this with $(L,J,A)=(G,D,H)$.  It proves the claimed
uniqueness and the equivalence of the two vanishing questions.
The hypotheses $G=DH$ and $D\cap H=K_{\mathrm{rad}}$ are
explicit assumptions of this conditional statement.  They are
exactly the hypotheses used for extension and arithmetic
vanishing; the unconditional actual application follows next.
\end{proof}

\begin{corollary}[Actual specialization]
\leavevmode\label{cor:c6and-seventeen}
\label{cor-aq-anderson-seventeen}
For the established actual simultaneous Kummer normalization, let
$B$ be the relative arithmetic quotient, identified with
\[
                D/\overline{\langle[G,D],D\cap H\rangle}.
\]
For $\omega\in\mathbb F_{289}$ of order three, the formula
\[
 (-1)^{\psi_{17,11}(u)}
   =\left(\prod_{\substack{\xi^{11}=1\\\xi\ne1}}
                  B_u(\xi,\omega)\right)^9,
                         \qquad u\in D,
\]
defines an element of $\operatorname{Hom}_{\mathrm{cts}}(B,\mathbb F_2)$.
Its unique extension to $G$ zero on $H$ is
$\Theta_{17,11}|_G$.  Restriction identifies their vanishing
questions exactly.
\end{corollary}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-joint-rational-kummer}, Lemma~\ref{lem:aq-normal-factor-relative-quotient}, Corollary~\ref{cor:c6and-relative}, with their source credits.}

\begin{proof}
\proofanchor{cor:c6and-seventeen:proof}
\proofanchor{cor-aq-anderson-seventeen:proof}
Lemma~\ref{lem:aq-joint-rational-kummer} proves the actual
factorization $G=DH$ and identifies $D\cap H$ with the
Galois group fixing all the compatible rational radicals, namely
$K_{\mathrm{rad}}$.  If the relative quotient is presented
initially using $N=\ker(\lambda,\rho_2)$, its precise
identification here is
\[
 \frac{N}{\overline{\langle[G,N],N\cap H\rangle}}
 \simeq
 \frac{D}{\overline{\langle[G,D],D\cap H\rangle}},
\]
by Lemma~\ref{lem:aq-normal-factor-relative-quotient} with
the normal factor $D\subseteq N$ and the same actual subgroup
$H$.  Thus every hypothesis of
Corollary~\ref{cor:c6and-relative} is an established actual
identification in this setting.  That corollary proves the
formula, the extension, and the equivalence of the vanishing
questions for this particular quotient $B$.
\end{proof}

\paragraph{The degree-thirty-three homology representation.}
The product in these corollaries is a determinant on one specified
finite homology representation.  Consider the cover
\[
                          u^{11}+v^3=1,\qquad t=u^{11}.
\]
Its deck group is $C_{11}\times C_3$.  The peripheral inertia
orders above $0,1,\infty$ are respectively $11,3,33$.
There are therefore three punctures above zero, eleven above one,
and one above infinity.  The unramified cover of the thrice-punctured
sphere has degree $33$ and Euler characteristic $-33$.
Filling its fifteen punctures gives Euler characteristic $-18$,
hence genus ten and compact homology dimension twenty.

At a nontrivial deck character the two-loop cellular differential
has rank one, so punctured homology has a one-dimensional character
space.  Compactification removes precisely those characters
trivial on a peripheral inertia group.  The surviving twenty
lines are
\[
 (\xi^a,\omega^b),\qquad
 a\in(\mathbb Z/11)^{\times},\quad b=1,2.
\]
The condition at infinity creates no further deletion: since
$11$ and $3$ are coprime, $\xi^a\omega^b=1$ implies that both
factors are one.  This character count also verifies the dimension
twenty obtained from the Euler characteristic.

For $g\in D$, the action on each line is its normalized coefficient
$B_g(\xi^a,\omega^b)$ because $\lambda_g=1$.  Over
$\mathbb F_{289}$ take the full $\omega$-eigenspace for the
$C_3$ deck action.  It has dimension ten: coefficient
$17^2$-Frobenius fixes $\omega$ and permutes the ten nontrivial
eleventh-root characters.  In fact $17$ has order ten modulo
$11$, and $17^2$ has order five.  Thus the whole ten-dimensional
space descends even though its individual character lines need
not be defined over $\mathbb F_{289}$.

Its determinant is exactly
\[
                        P_g=\prod_{a=1}^{10}B_g(\xi^a,\omega).
\]
Coefficient $17$-Frobenius identifies the determinant on the
inverse $C_3$-eigenspace with $P_g^{17}$.  The perfect compact
pairing between these two eigenspaces is preserved by $g$,
so the product of their determinants is one.  Hence
$P_g^{18}=1$.  The ninth power is precisely the quadratic
norm-one sign in \eqref{eq:c6and-relative-formula}.  This
description attaches the product to a single finite representation
with its specified deck marking and pairing.

\subsection{An integral coefficient-seventeen formal gamma example}

We now construct the formal example without a group element.
Let
\[
 S=(\mathbb Q/\mathbb Z)_{17'}
\]
be the subgroup of elements whose order is prime to $17$.
For $s\in S$, a formal multiplicative disk at the corresponding
Teichm\"uller root is written as $(s,T)$; multiplication of
two disk coordinates sends $(s,T),(t,U)$ to
\[
                 (s+t,(1+T)(1+U)-1).
\]
The $r$th-power map sends $(s,T)$ to
$(rs,(1+T)^r-1)$.  This specifies the variables in all the
formal identities below.  A rational angle with a $17$-primary
part is evaluated on the disk of its prime-to-$17$ part; our
units will be constant on every such disk.

Define the set
\begin{equation}\label{eq:c6and-orbit}
 \mathcal O=\langle2\rangle
       =\{1,2,4,8,16,32,31,29,25,17\}
       \subseteq(\mathbb Z/33)^{\times}.
\end{equation}
There are ten displayed elements, $2^5\equiv-1\pmod{33}$,
and $17\equiv2^{-1}\pmod{33}$.  Thus this set is invariant
under doubling, negation, and multiplication by $17$.
Define
\begin{equation}\label{eq:c6and-gamma-values}
 \gamma(s)=
 \begin{cases}
 -1,&s=a/33\text{ with }a\in\mathcal O,\\
 1,&\text{otherwise},
 \end{cases}
 \qquad
 \Gamma_s(T)=\gamma(s).
\end{equation}
The condition in the first case means exact order $33$.

\begin{lemma}[Integral realization, not just a residue assignment]
\label{lem:c6and-gamma-integral}
The family \eqref{eq:c6and-gamma-values} defines an
integral unit of
$\mathbb Z_{17}[[\widehat{\mathbb Z}]]$ whose square is one.
It is constant in the formal parameter on every prime-to-$17$
character component and is Frobenius equivariant.
\end{lemma}

\begin{proof}
\proofanchor{lem:c6and-gamma-integral:proof}
For every positive $m$ prime to $17$, fix $\zeta_m$ in an
unramified extension of $\mathbb Q_{17}$.  Assign to the
$m$th-root character $\zeta_m^j$ the value $\gamma(j/m)$.
The inverse Fourier formula gives a unique element
\[
 \Gamma_m(X)=\sum_{r=0}^{m-1}c_rX^r,
 \qquad
 c_r=\frac1m\sum_{j=0}^{m-1}
                     \gamma(j/m)\zeta_m^{-jr}.
\]
The denominator $m$ is a $17$-adic unit, so $c_r$ is integral
over $\mathbb Z_{17}$.  Frobenius sends $\zeta_m$ to
$\zeta_m^{17}$ and fixes all $\gamma$ values, since
$\gamma(17s)=\gamma(s)$.  Reindexing the sum proves that
every $c_r$ is Frobenius fixed.  The extension generated by
$\zeta_m$ is unramified with Galois group generated by this
Frobenius, so $c_r\in\mathbb Z_{17}$.

Fourier evaluation shows $\Gamma_m^2=1$ in
$\mathbb Z_{17}[\mathbb Z/m]$: it is true at every root,
and Fourier evaluation is injective after a finite unramified
scalar extension.  If $d\mid m$, the image under
$\mathbb Z_{17}[\mathbb Z/m]\to
\mathbb Z_{17}[\mathbb Z/d]$ has the required value at
every $d$th root, so it equals $\Gamma_d$.  Thus these are
compatible integral units in all prime-to-$17$ finite
quotients.

Use the canonical product
$\widehat{\mathbb Z}=\mathbb Z_{17}\times
\widehat{\mathbb Z}^{(17')}$.
For the finite quotient
$(\mathbb Z/17^r)\times(\mathbb Z/m)$, place
$\Gamma_m$ in the second group-ring factor and use a constant
coefficient in the first factor.  These elements are compatible
in $r,m$, and in every coefficient modulus $17^k$.
Their inverse limit is the required element of the completed
integral group ring.  On every finite unramified character
component it is the constant series $\Gamma_s(T)$.

Equivalently it is $1-2e_{\mathcal O}$, where
$e_{\mathcal O}$ is the integral idempotent selecting that
single Frobenius orbit of exact-order-$33$ characters.
The preceding inverse Fourier argument proves the integrality
of the idempotent, rather than assuming it.  Finally
$\Gamma_{17s}$ is the coefficient Frobenius of $\Gamma_s$.
The same equality remains true after any Frobenius power map
on the formal parameter, because all series are constant.
\end{proof}

Define the beta coboundary on the formal disks by
\begin{equation}\label{eq:c6and-formal-beta}
 \mathcal B_{s,t}(T,U)=
 \frac{\Gamma_s(T)\Gamma_t(U)}
 {\Gamma_{s+t}((1+T)(1+U)-1)}.
\end{equation}
It too is an integral unit.  For angle formulas its arguments
will simply be written $\mathcal B(s,t)$.

For later use, write the normalized multiplication expression as
\begingroup
\makeatletter
\let\cSixAndOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixAndOriginalLabel{#1}%
  \@ifundefined{cSixAndAlias@#1}{}{\csname cSixAndAlias@#1\endcsname}}
\@namedef{cSixAndAlias@eq:c6and-gamma-E}{\cSixAndOriginalLabel{eq-aq-anderson-gamma-expression}\cSixAndOriginalLabel{eq:odd-anderson-gamma}}
\begin{equation}\label{eq:c6and-gamma-E}
 \mathcal A_n(s):=
 \frac{\displaystyle\prod_{k=0}^{n-1}\mathcal B(s,ks)}
      {\displaystyle\prod_{nc=0}\mathcal B(c,s)}
 =
 \frac{\displaystyle\prod_{nc=0}\gamma(s+c)}
      {\displaystyle\gamma(ns)\prod_{nc=0}\gamma(c)}.
\end{equation}
\makeatother
\endgroup
This identity is pure telescoping:
\[
 \prod_{k=0}^{n-1}\mathcal B(s,ks)
       =\frac{\gamma(s)^n}{\gamma(ns)},\qquad
 \prod_{nc=0}\mathcal B(c,s)
       =\gamma(s)^n
          \frac{\prod_{nc=0}\gamma(c)}
               {\prod_{nc=0}\gamma(s+c)}.
\]
The normalization $\gamma(0)=1$ accounts for the initial term
of the telescoping product.  Multiplication of $\gamma$ by an
ordinary character changes numerator and denominator by the same
factor and leaves \eqref{eq:c6and-gamma-E} unchanged.

\begin{proposition}[An integral formal eleventh sign]
\leavevmode\label{prop:c6and-formal-example}
\label{prop-aq-anderson-formal-sign}
\label{prop:formal-odd-sign}
The gamma units just constructed are Frobenius equivariant.
Their beta coboundary has symmetry, associativity, the boundary
normalizations at $s=0$, $t=0$, and $s+t=0$, and unitarity.
Every normalized dyadic multiplication expression is one.
Every logarithmic derivative in a formal parameter is zero.
However its normalized eleventh expression at $s=1/3$ is
exactly $-1$ as an integral unit, and its reduction modulo $17$
has the same value.
\end{proposition}

\begin{proof}
\proofanchor{prop:c6and-formal-example:proof}
\proofanchor{prop-aq-anderson-formal-sign:proof}
\proofanchor{prop:formal-odd-sign:proof}
We have $\gamma(0)=1$.  Stability of $\mathcal O$ under
negation and the fact that its values are signs give
\[
                      \gamma(-s)=\gamma(s)=\gamma(s)^{-1}.
\]
The definition of a multiplicative coboundary immediately gives
symmetry and, by cancellation of the four gamma factors,
\[
 \mathcal B(s,t)\mathcal B(s+t,u)
       =\mathcal B(t,u)\mathcal B(s,t+u).
\]
The same cancellation is valid with the displayed formal
multiplicative coordinates because their product is associative.
The boundary values are
\[
 \mathcal B(s,0)=\mathcal B(0,t)=1,
 \qquad \mathcal B(s,-s)=\gamma(s)\gamma(-s)=1.
\]
Applying inversion to all components and parameters gives
\[
                    \mathcal B(s,t)\mathcal B(-s,-t)=1.
\]
Frobenius equivariance follows from the same property of
$\Gamma$, already proved integrally.

We next prove duplication for every angle, not just for those
of order $33$:
\begin{equation}\label{eq:c6and-formal-duplication}
                 \gamma(s)\gamma(s+1/2)=\gamma(2s).
\end{equation}
Write the order of the prime-to-$17$ component of $s$ as
$2^r d$ with $d$ odd.  If $r=0$, $s+1/2$ has even order
and has gamma value one.  Multiplication by two preserves
the odd order and preserves $\mathcal O$ if that order is
$33$.  Therefore $\gamma(2s)=\gamma(s)$.
If $r=1$, the angle $t=s+1/2$ has odd order and
$\gamma(s)=1$.  Since $2t=2s$ in $\mathbb Q/\mathbb Z$,
the already proved odd-order case gives
$\gamma(2s)=\gamma(2t)=\gamma(t)$.
If $r\geq2$, the angles $s$, $s+1/2$, and $2s$ all
have even order, so all three gamma values are one.
These three cases prove \eqref{eq:c6and-formal-duplication}
on every component.  Since the series are constant, they also
prove it as a formal identity with the square map
$T\mapsto(1+T)^2-1$.

To retain all constants in the iteration, take any positive $n$
and pair the terms indexed by $j$ and $j+n$ in
$\mathcal A_{2n}(s)$, for $0\leq j<n$.
Duplication changes their numerator product to
$\gamma(2s+j/n)\gamma(1/2)$ and their denominator product
to $\gamma(j/n)\gamma(1/2)$; here $\gamma(1/2)=1$, but
the two factors cancel in either form of the calculation.
The remaining factor $\gamma(2ns)$ is the denominator factor
in $\mathcal A_n(2s)$.  Hence
\[
                         \mathcal A_{2n}(s)=\mathcal A_n(2s).
\]
Since $\mathcal A_1=1$, induction proves
\begin{equation}\label{eq:c6and-all-dyadic}
 \mathcal A_{2^r}(s):=
   \frac{\prod_{2^r c=0}\gamma(s+c)}
        {\gamma(2^r s)\prod_{2^r c=0}\gamma(c)}=1
                      \qquad(r\geq0).
\end{equation}
This is an induction for all dyadic degrees and all angles;
the finite controls are not substituted for it.

Every formal series $\Gamma_s(T)$ is constant.  Hence its
ordinary derivative and its logarithmic derivative
$(1+T)\Gamma_s'(T)/\Gamma_s(T)$ vanish.  The same is true
for the beta units and all multiplication expressions in
each of their formal variables.  No choice of a logarithm
of $-1$ is needed for this assertion.  An equivalent integral
argument is to differentiate $\Gamma^2=1$: the equality
$2\Gamma\,d\Gamma=0$ forces $d\Gamma=0$, since both $2$ and
$\Gamma$ are units at coefficient $17$.

For the eleventh expression, each $\gamma(j/11)$ equals
one, as does $\gamma(11/3)=\gamma(2/3)$.  The eleven
arguments $1/3+j/11$ have numerators
\[
                  11,14,17,20,23,26,29,32,2,5,8
                     \pmod{33}.
\]
Their intersection with $\mathcal O$ is precisely
\[
                              \{17,29,32,2,8\}.
\]
There are five terms of gamma value $-1$ and six of value
$1$.  Therefore
\begin{equation}\label{eq:c6and-A11}
 \mathcal A_{11}(1/3)
 =\frac{\prod_{j=0}^{10}\gamma(1/3+j/11)}
        {\gamma(11/3)\prod_{j=0}^{10}\gamma(j/11)}
 =(-1)^5=-1.
\end{equation}
By \eqref{eq:c6and-gamma-E}, this is also the eleventh beta
expression of \eqref{eq:c6and-E}; its ninth power remains
$-1$.  The integral signs $1,-1$ remain distinct modulo $17$,
completing the construction.
\end{proof}

The proposition is an algebraic example among integral formal
gamma units.  No $f\in F'$ satisfying the gentle relations,
no invertible standard automorphism, and no GT realization
has been constructed.  Consequently it proves that the
listed formal identities and zero logarithmic derivatives
do not force the eleventh expression to equal one.  It does
not prove that $\Theta_{17,11}|_G$ is nonzero, or that a
formal value is an actual arithmetic or GT beta value.
In particular it supplies no solution of the full nonabelian
relations $(K_n)$ or of the pentagon.  The ordinary quadratic
character considered here is distinct from the crossed tame
discrepancy, and its construction makes no assertion about
universal tame residue identities.

\space
\section{Full duplication, dyadic multiplication, and the companion on the multiplier kernel}
\label{sec:c6dup-full}

The duplication formula holds in the full completed Alexander algebra,
with its actual Kummer exponent.  Its dyadic iterates consequently hold
on full profinite Grothendieck--Teichm\"uller theory.  We give an integral
proof through the zero-coordinate subgroup and the arithmetic image,
and then distinguish the direct deduction from Furusho's conditional
theorem.  The latter deduces the result from Furusho's theorem; it does not
reprove Furusho's general-multiplier result.

\paragraph{The proofs.}
The normalized Fox argument follows the proofs of \cite[Theorems~19.2 and~27.1]{C5AArithmeticQuotient2026}.  The Alexander-coefficient calculation and the
abelian-extension proof of composition below give a second argument.  Their common extension
through \(G=NH\) is printed once.  The other duplication route invokes
Furusho's published conditional theorem, and full Kummer distribution
is credited to Enriquez; no independent reproof of those classical
theorems is claimed.

\subsection{Groups, markings, and completed coefficients}

Put
\[
 G=\widehat{\mathrm{GT}},\qquad
 H=H_{\mathbb Q},\qquad M=\ker\lambda,\qquad
 N=\ker(\lambda,\rho_2),\qquad F=\widehat F(x,y).
\]
We use the canonical Nakamura--Schneps tangential marking,
\begin{equation}\label{eq:c6dup-action}
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g,\qquad
 f_{gh}=f_g\Phi_g(f_h),\qquad f_g\in F'.
\end{equation}
Here derived subgroups are closed.  For
\[
 H_n=\ker(F\longrightarrow\mathbb Z/n\mathbb Z),
 \qquad x\longmapsto1,\quad y\longmapsto0,
\]
the positive Schreier basis is
\[
 X_n=x^n,\qquad Y_j=x^jyx^{-j}\quad(0\leq j<n).
\]
The coefficient of \(Y_0\) in \(H_n^{\mathrm{ab}}\) is denoted by
\(\ell_n\).  Our convention is exactly
\begin{equation}\label{eq:c6dup-rho}
 \rho_n(g)=\ell_n(f_g),\qquad
 \rho_n(gh)=\rho_n(g)+\lambda_g\rho_n(h).
\end{equation}
On the canonical arithmetic image these are the positive-root
coordinates.  In particular no minus sign is inserted between
\(\ell_n\) and \(\rho_n\).

For a coefficient prime \(\ell\), use
\[
 \Lambda_{\ell,r}=\mathbb Z_\ell[[\widehat{\mathbb Z}^{\,r}]]
 =\varprojlim_{a,d}(\mathbb Z/\ell^a\mathbb Z)
                           [(\mathbb Z/d\mathbb Z)^r].
\]
The variables \(X,Y\) are the images of the positive generators.
Write
\begin{equation}\label{eq:c6dup-Fox-beta}
 \begin{gathered}
 \relax[f_g]=R_g(X,Y)[x,y],\qquad B_g=1+(X-1)(Y-1)R_g,\\
 (f_g)_x=(1-Y)R_g,\qquad (f_g)_y=(X-1)R_g.
 \end{gathered}
\end{equation}
The positive commutator is \([x,y]=xyx^{-1}y^{-1}\), and the derivatives
are left Fox derivatives.  Thus also
\[
 B_g=1-(X-1)(f_g)_x=1+(Y-1)(f_g)_y.
\]
All these are full-algebra formulas.  The formal two-adic algebra
\(\mathbb Z_2[[X-1,Y-1]]\) is a quotient obtained by projecting the
exponent group to \(\mathbb Z_2^2\).  Evaluation at an odd-order root
uses the corresponding finite exponent quotient instead.  It is never
performed by substituting that root into this formal quotient.

\paragraph{Integral separation by finite characters.}
If an element of \(\Lambda_{\ell,r}\) has value zero at every tuple
of finite-order characters in \(\overline{\mathbb Q}_\ell\), it is zero.
\begin{proof}
\proofanchor{sec:c6dup-full:proof-1}
For each positive integer \(d\), project it to
\(\mathbb Z_\ell[(\mathbb Z/d\mathbb Z)^r]\).
The characters of this finite group give precisely the specializations
factoring through this projection.  Over
\(\mathbb Q_\ell(\mu_d)\), finite Fourier inversion identifies the
group algebra with a product of fields, so all these character values
being zero makes the projected element zero after scalar extension.
The finite integral group ring is a free \(\mathbb Z_\ell\)-module,
and hence injects into that characteristic-zero splitting algebra.
Its projected element is therefore already zero integrally.
Every finite exponent projection vanishes, and the inverse-limit
definition gives the conclusion.  The argument applies also when
\(\ell\mid d\); it does not divide by \(d\) in the integral ring.
\end{proof}

The normalized beta coefficient is a unit.  Its classical symmetry and
beta-cocycle identities are
\begin{equation}\label{eq:c6dup-beta-cocycle}
 \begin{split}
 B_g(X,Y)&=B_g(Y,X),\\
 B_g(X,Y)B_g(XY,Z)&=B_g(Y,Z)B_g(X,YZ),\\
 B_g(X,1)&=B_g(1,X)=1.
 \end{split}
\end{equation}
These are the canonical full-beta interface.  The human input is
Ihara's beta/gamma factorization, explicitly stated in
\cite[Section~2.3, p.~101]{C5AFurusho2003}; it applies to full GT and
uses its pentagon relation.  The arithmetic multiplication assertion
on the same page has the smaller arithmetic domain and will be used
with that domain stated explicitly.

\paragraph{Two further derivations of the semilinear law.}
Lemma~\ref{lem:c6and-beta-crossed} already proves this law on the
whole gentle group. On its subgroup \(G\), we give the following two complete derivations for the present duplication argument:
\begin{equation}\label{eq:c6dup-semilinear-beta}
 B_{gh}(X,Y)=B_g(X,Y)B_h(X^{\lambda_g},Y^{\lambda_g}).
\end{equation}

\begin{proof}
\proofanchor{sec:c6dup-full:proof-2}
Let
\[
 P_\lambda(X)=\frac{X^\lambda-1}{X-1}.
\]
This notation means the continuous geometric-sum element, obtained
from integer exponents in each finite coefficient and exponent
quotient; it does not mean division by a nonunit.  The identities
\[
 (X-1)P_\lambda(X)=X^\lambda-1,\qquad
 P_{\lambda\mu}(X)=P_\lambda(X)P_\mu(X^\lambda)
\]
hold by continuity from integer exponents.  When \(\lambda\) is a
profinite unit, \(P_{\lambda^{-1}}(X^\lambda)\) is its inverse.

The abelianized Fox matrix of \(\Phi_g\), with columns corresponding
to the images of \(x,y\), is
\[
 J_g=
 \begin{pmatrix}
 P_{\lambda_g}(X)&(Y^{\lambda_g}-1)(f_g)_x\\
 0&P_{\lambda_g}(Y)+(Y^{\lambda_g}-1)(f_g)_y
 \end{pmatrix}.
\]
Apply it to the semilinearly transformed cycle
\((1-Y^{\lambda_g},X^{\lambda_g}-1)^{\mathrm t}\).
Using \eqref{eq:c6dup-Fox-beta}, its image is
\[
 P_{\lambda_g}(X)P_{\lambda_g}(Y)B_g(X,Y)
                                      (1-Y,X-1)^{\mathrm t}.
\]
Consequently the full chain multiplier is the product of these two
geometric-sum units and \(B_g\).  The Fox chain rule composes the full
chain multipliers semilinearly.  The two geometric-sum factors already
obey that same law, so cancellation of these units proves
\eqref{eq:c6dup-semilinear-beta}.  Automorphy of the chain action,
together with these unit factors, also proves the asserted unit
property of \(B_g\).
\end{proof}

\begin{proof}[Derivation through the Alexander coefficient]
\proofanchor{sec:c6dup-full:proof-3}
There is a second algebraic derivation of the same semilinear law.
The defining word product and the full commutator multiplier give
\[
 R_{gh}(X,Y)=R_g(X,Y)+
 P_{\lambda_g}(X)P_{\lambda_g}(Y)B_g(X,Y)
 R_h(X^{\lambda_g},Y^{\lambda_g}).
\]
Here the product of two elements of \(F'\) becomes addition in
\(F'/F''\), while \(\Phi_g\) acts semilinearly on its coefficient.
Multiplication by \((X-1)(Y-1)\) and addition of \(1\) yield
\[
 \begin{aligned}
 B_{gh}
 &=B_g+
   (X^{\lambda_g}-1)(Y^{\lambda_g}-1)B_g
       R_h(X^{\lambda_g},Y^{\lambda_g})\\
 &=B_g\,B_h(X^{\lambda_g},Y^{\lambda_g}).
 \end{aligned}
\]
This proof uses the word product directly and requires no cancellation
of the geometric-sum factors.  The preceding Fox-chain proof instead
composes the full multipliers and cancels their proved unit factors.
Both computations are integral and compatible with the full inverse
limits, including finite quotients with zero divisors.
\end{proof}

\subsection{The full integral Kummer distribution theorem}

Define the continuous opening map by its free generators:
\begin{equation}\label{eq:c6dup-opening}
 \delta_n:H_n\longrightarrow F,\qquad
 X_n\longmapsto x,\quad Y_0\longmapsto y,\quad
 Y_j\longmapsto1\quad(j\ne0).
\end{equation}

\begin{theorem}[Full Kummer distribution]
\label{thm:c6dup-Kn-distribution}
For every \(g=(\lambda_g,f_g)\in G\) and every \(n\geq1\),
\begin{equation}\label{eq:c6dup-Kn}
 \delta_n(f_g)=y^{\rho_n(g)}f_g.
\end{equation}
The normalized descendant is the same full GT element:
\begin{equation}\label{eq:c6dup-descendant}
 D_n(g)=\bigl(\lambda_g,y^{-\rho_n(g)}\delta_n(f_g)\bigr)=g.
\end{equation}
For all positive integers \(a,b,n\), the actual integral cocycles obey
\begin{equation}\label{eq:c6dup-rho-multiplicative}
 \rho_{ab}=\rho_a+\rho_b,\qquad
 \rho_n=\sum_{q\mid n}v_q(n)\rho_q,\qquad \rho_1=0,
\end{equation}
where the sum is over prime divisors.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Section~8, Theorem~8.1, equation~(50), author pp.~30--32]{C5AEnriquez2007};
\citet[author p.~32]{C5AEnriquez2007}.}

\begin{proof}
\proofanchor{sec:c6dup-full:proof-4}
Enriquez's Theorem~8.1 and equation~(50) use exactly the positive
Schreier generators \(x^jyx^{-j}\) and the displayed opening map.
His coefficient \(c_n\) is the \(y\)-exponent after \(\delta_n\),
and is therefore precisely \(\ell_n(f_g)=\rho_n(g)\).
The theorem proves \eqref{eq:c6dup-Kn} on full profinite GT, not merely
on its arithmetic image or on a pro-\(\ell\) quotient
\cite[Section~8, Theorem~8.1, equation~(50), author pp.~30--32]{C5AEnriquez2007}.
This is the classical input being applied, not a new distribution
theorem.  Multiplication on the left by \(y^{-\rho_n(g)}\) proves
\eqref{eq:c6dup-descendant}, including both components of the GT pair.

The negative-index Schreier representatives sometimes used for this
theorem give the same opening map, since
\[
 x^{-j}yx^j=X_n^{-1}Y_{n-j}X_n\qquad(0<j<n);
\]
both sides are killed by \(\delta_n\).  This changes no zero-index
coefficient and is distinct from simultaneous generator inversion.

To establish the remaining integral assertions, \(\delta_b\) sends
\(H_{ab}\) into \(H_a\).  On its free basis, it sends \(x^{ab}\) to
\(x^a\).  For \(j=bq+r\), \(0\leq r<b\), \(0\leq q<a\), it sends
\(x^jyx^{-j}\) to \(1\) if \(r\ne0\) and to \(x^qyx^{-q}\) if \(r=0\).
The next opening \(\delta_a\) retains the latter generator only for
\(q=0\).  Equality on this profinite free basis proves continuously
\[
 \delta_a\circ\delta_b=\delta_{ab}\quad\text{on }H_{ab}.
\]
Apply this to \(f_g\in F'\subset H_{ab}\), using
\eqref{eq:c6dup-Kn} twice:
\[
 y^{\rho_{ab}(g)}f_g
 =\delta_a(y^{\rho_b(g)}f_g)
 =y^{\rho_b(g)+\rho_a(g)}f_g.
\]
After canceling \(f_g\), the injective identification
\(\overline{\langle y\rangle}\simeq\widehat{\mathbb Z}\) gives
\(\rho_{ab}=\rho_a+\rho_b\) integrally.  This is the exact map argument
of Enriquez's Remark~8.6 \cite[author p.~32]{C5AEnriquez2007}.
The case \(n=1\) and ordinary prime factorization give the other
assertions.  No finite-character cancellation, logarithm, or
modulo-two lifting is involved.
\end{proof}

\subsection{Normalized duplication in the full algebra}

\begin{lemma}[Normalized duplication]
\label{lem:c6dup-normalized}
For every \(g\in N\) and every coefficient prime \(\ell\),
\begin{equation}\label{eq:c6dup-normalized}
 B_g(t,t)=B_g(-1,t)
                    \quad\hbox{in }\Lambda_{\ell,1}.
\end{equation}
It follows at every finite character and in the formal quotient
\(\mathbb Z_2[[t-1]]\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[p.~105]{C5AFurusho2003};
\citet[pp.~105--106]{C5AFurusho2003};
\citet[pp.~106--107]{C5AFurusho2003}.
The component results used here are Theorem~\ref{thm:iv-full}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6dup-full:proof-5}
Write \(f=f_g\), and express it in the index-two Schreier basis as
\[
 f(x,y)=F(W,X,Y),\qquad W=xyx^{-1},\quad X=x^2,\quad Y=y.
\]
The \(X\)-coordinate of \(F\) is zero because twice it is the
zero \(x\)-exponent of \(f\).  Its \(Y\)-coordinate is
\(\rho_2(g)=0\), and its \(W\)-coordinate is then zero because
the total \(y\)-exponent is zero.  Thus \(F\) has trivial
abelianization in this free rank-three group.  The instance \(n=2\)
of \eqref{eq:c6dup-Kn} is
\begin{equation}\label{eq:c6dup-normalized-distribution}
 f(x,y)=F(xyx^{-1},x^2,y)=F(1,x,y).
\end{equation}

We retain the word relations and their exact inverse orders.  Relation
IV on full GT is Theorem~\ref{thm:iv-full}, an already proved canonical
input.  Its normalized form and two-cycle duality give
\[
 f(x,y^2)f(y,x^2)=1
 \quad\hbox{in }F/\overline{\langle\!\langle(xy)^2\rangle\!\rangle}.
\]
Indeed, in the three-strand braid subgroup generated by \(u,v^2\),
put \(x=v^2,y=u\) and divide by its central element \((uv^2)^2\).
The first factor becomes \(f(u^2,v^2)^{-1}\) by duality, and the
second becomes \(f(u^2,v^2)\) by normalized IV.
The quotient has the free profinite product presentation with generators
\(x,r=xy\), relation \(r^2=1\).  Its index-two subgroup is free on
\(x,rxr\); since \(y^2=x^{-1}(rxr)^{-1}\), it is also free on
\(x,y^2\).  The next index-two Schreier subgroup is free on
\(xy^2x^{-1},x^2,y^2\).  Thus the corresponding rank-three substitution
is injective.  The identity
\[
 yx^2y^{-1}=(x^2)^{-1}(xy^2x^{-1})^{-1}(y^2)^{-1}
\]
in the quotient proves the free rank-three relation
\begin{equation}\label{eq:c6dup-dihedral}
 F(W,X,Y)F(X^{-1}W^{-1}Y^{-1},Y,X)=1.
\end{equation}
This is the zero-coordinate case of Furusho's Lemma~4.1
\cite[p.~105]{C5AFurusho2003}.

The two-cycle and three-cycle relations for \(g\) and \(g(-1,1)\)
also give
\[
 x f(x,z)^{-1}f(y,z)y f(y,z)^{-1}z f(x,z)=1,
 \qquad xyz=1.
\]
Make the substitution \((x,y,z)=(y^{-1}x^{-1},x,y)\).  With
\(A_0=f(x,y)\), \(B_0=f(y^{-1}x^{-1},y)\), it reads
\[
 (xy)^{-1}B_0^{-1}A_0xA_0^{-1}yB_0=1.
\]
Set \(Z=(WXY)^{-1}\).  Under the Schreier substitution this is
\((xy)^{-2}\).  Relation \eqref{eq:c6dup-dihedral} gives
\[
 B_0^{-1}=F(X,Y,Z),\qquad
 xA_0^{-1}x^{-1}=F(Z,W,X),\qquad
 xyB_0(xy)^{-1}=F(Y,Z,W).
\]
For example, the Schreier triple for \(B_0\) is
\((Y^{-1}X^{-1}Z^{-1},Z,Y)\), which proves the first formula;
conjugation by \(x\) gives \((XYX^{-1},X,W)\), proving the
second by the same dihedral relation.  The third triple is
\((Y,Z,W)\).  Rearrangement therefore yields
\begin{equation}\label{eq:c6dup-fourcycle}
 F(W,X,Y)F(Z,W,X)F(Y,Z,W)F(X,Y,Z)=1.
\end{equation}
This is Furusho's Lemma~4.2 at multiplier one
\cite[pp.~105--106]{C5AFurusho2003}.

Let \(a,b,c\) be the abelianized derivatives \(F_W,F_X,F_Y\).
Since \(F\) abelianizes to one, the fundamental formula is
\begin{equation}\label{eq:c6dup-fundamental}
 (W-1)a+(X-1)b+(Y-1)c=0.
\end{equation}
Write \(Z=(WXY)^{-1}\) only for the abelian value when differentiating
\eqref{eq:c6dup-dihedral}.  Its actual first word is
\(X^{-1}W^{-1}Y^{-1}\).  The chain rule gives
\begin{equation}\label{eq:c6dup-dihedral-derivatives}
 \begin{aligned}
 a(W,X,Y)&=X^{-1}W^{-1}a(Z,Y,X),\\
 b(W,X,Y)&=X^{-1}a(Z,Y,X)-c(Z,Y,X),\\
 c(W,X,Y)&=Za(Z,Y,X)-b(Z,Y,X).
 \end{aligned}
\end{equation}
The last term has a minus sign.  Separately, the Schreier chain rule is
\begin{equation}\label{eq:c6dup-square-derivative}
 f_x(x,y)=(1-y)a(y,x^2,y)+(1+x)b(y,x^2,y).
\end{equation}
The coefficient \(1+x\) is the Fox derivative of \(x^2\).

These derivatives are fixed by the left Fox rule.  In particular
\(D_x(x^2)=1+x\), in place of the printed \(2x\) in Furusho's
equations~(8) and~(10); the final \(F_X\)-term in his
equation~(14) has the minus sign displayed in
\eqref{eq:c6dup-dihedral-derivatives}
\cite[pp.~106--107]{C5AFurusho2003}.
The argument here checks the zero-Kummer specialization; it does not
assert a repair of every intermediate general-multiplier formula.

Evaluate at the four triples
\[
 P=(1,t,t^{-2}),\quad Q=(t,1,t),\quad
 R_0=(t^{-2},t,1),\quad S=(t,t^{-2},t).
\]
Equation~\eqref{eq:c6dup-dihedral-derivatives} gives
\[
 a_{R_0}=t a_Q,\qquad b_{R_0}=t^{-1}a_Q-c_Q,
 \qquad c_P=t a_S-b_S.
\]
In \eqref{eq:c6dup-fourcycle}, the noncommutative word is
\(Z=Y^{-1}X^{-1}W^{-1}\), whose \(W\)-derivative is \(-Z\).
This differs from the derivative \(-X^{-1}W^{-1}\) of the inverse word
in \eqref{eq:c6dup-dihedral}.  Differentiating the four-cycle at \(Q\)
therefore gives exactly
\[
 0=a_Q+b_{R_0}+c_S-t^{-2}(a_{R_0}+b_S+c_P).
\]
Substitution yields
\(c_S-t^{-1}a_S=c_Q-a_Q\).  The fundamental relation at \(S\)
is
\[
 (t-1)(a_S+c_S)+(t^{-2}-1)b_S=0.
\]
Consequently, using addition and multiplication alone,
\[
 \begin{aligned}
 (t^{-2}-1)c_P
  &=(t^{-2}-1)(t a_S-b_S)\\
  &=(t-1)(c_S-t^{-1}a_S)
   =(t-1)(c_Q-a_Q).
 \end{aligned}
\]
No factor \(t-1,t+1\), or \(2\) has been canceled.
The two \(y\)-derivatives of
\eqref{eq:c6dup-normalized-distribution} are
\[
 f_y(-1,t)=c_Q-a_Q,\qquad f_y(t,t^{-2})=c_P.
\]
It follows that
\begin{equation}\label{eq:c6dup-nondiagonal}
 B_g(t,t^{-2})-1=(t^{-2}-1)c_P
                    =(t-1)(c_Q-a_Q)=B_g(-1,t)-1.
\end{equation}

For completeness, the inverse-boundary factors needed to use the beta
cocycle are also integral.  The metabelian two-cycle gives
\(R(X,Y)=R(Y,X)\); the three-cycle at multiplier one gives
\[
 R(X,Y)+(XY)^{-1}R(Y,(XY)^{-1})
                 +Y^{-1}R((XY)^{-1},X)=0.
\]
Its specializations \(Y=1\) and \(X=1\), together with symmetry,
imply \((t-1)R(t,t^{-1})=0\).  Multiplying by \(t^{-1}-1\)
shows \(B_g(t,t^{-1})=1\), without dividing by \(t-1\).
Apply \eqref{eq:c6dup-beta-cocycle} at \((t,t,t^{-2})\); the two
inverse-boundary factors are one, so
\(B_g(t,t)=B_g(t,t^{-2})\).  Equation~\eqref{eq:c6dup-nondiagonal}
proves the lemma.

Every operation above is a continuous map of full completed coefficient
algebras, or an integral equality in such an algebra.  The proof thus
retains finite quotients with zero divisors and proves the finite-character
and formal-quotient conclusions as stated.
\end{proof}

\subsection{The arithmetic exponent in the canonical NS marking}

For \(n\geq1\), define
\begin{equation}\label{eq:c6dup-E}
 E_{n,g}(X)=
 \frac{\prod_{j=0}^{n-1}B_g(X,X^j)}
      {\prod_{\zeta\in\mu_n}B_g(\zeta,X)}.
\end{equation}
All factors are units.  At each coefficient prime we may adjoin the
finitely many roots required.  The product over \(\mu_n\) is invariant
under their Galois permutations, so it descends integrally.  It defines
an element of the corresponding full one-variable algebra.

\begin{proposition}[Arithmetic multiplication, with its exact exponent]
\label{prop:c6dup-arithmetic}
For \(h\in H\) and every positive integer \(n\),
\begin{equation}\label{eq:c6dup-arithmetic}
 E_{n,h}(X)=X^{-n\rho_n(h)}.
\end{equation}
This assertion is made on \(H\).  Its proof does not assert
arbitrary-\(n\) arithmetic monomiality on full \(G\).
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Section~2.3 and Remark~2.4, p.~101]{C5AFurusho2003}.}

\begin{proof}
\proofanchor{sec:c6dup-full:proof-6}
Anderson's multiplication theorem makes the arithmetic ratio a
monomial; its precise beta formulation is the primary printed statement
in \cite[Section~2.3 and Remark~2.4, p.~101]{C5AFurusho2003}, where
Anderson's Corollary~8.6.3 is cited.  Only monomiality is imported at this
point.  We determine its sign and exponent from the actual Fox and
Schreier conventions.

Put \(q_g(X)=(X-1)R_g(X,1)\).  On a formal neighborhood of a finite
character write \(D_X=X\partial_X\), and define
\(D\log U=U^{-1}DU\).  This uses no analytic logarithm.  Differentiate
the beta cocycle in its third variable at one.  Since
\(B_g(X,1)=1\), one obtains
\[
 D_Y\log B_g(X,Y)=q_g(XY)-q_g(Y).
\]
Symmetry gives the analogous first derivative, and hence
\[
 D_X\log B_g(X,X^j)
       =(j+1)q_g(X^{j+1})-q_g(X)-j q_g(X^j).
\]
The numerator telescopes.  Subtracting the denominator derivatives gives
\begin{equation}\label{eq:c6dup-dlog}
 D_X\log E_{n,g}(X)
        =nq_g(X^n)-\sum_{\zeta\in\mu_n}q_g(\zeta X).
\end{equation}

Reduce \(q_g\) to \(\mathbb Z_\ell[C_n]\), say
\(q_g=\sum_{j=0}^{n-1}c_jX^j\).  In \(H_n^{\mathrm{ab}}\), the
positive commutator has class \([Y_1]-[Y_0]\).  Conjugation by \(x\)
shifts the indices, and conjugation by \(y\) is trivial.  Thus these
are exactly the coefficients of \([f_g]\), so
\[
 c_0=\ell_{n,\ell}(f_g)=\rho_{n,\ell}(g),\qquad q_g(1)=0.
\]
Fourier summation in a characteristic-zero splitting field now gives
the integral equality
\[
 \sum_{\zeta\in\mu_n}q_g(\zeta)=n\rho_{n,\ell}(g).
\]
It remains valid when \(\ell\mid n\), and no division by \(n\)
has been performed.  Equation~\eqref{eq:c6dup-dlog} at one is therefore
\[
 (D_X\log E_{n,g})(1)=-n\rho_{n,\ell}(g).
\]
For a monomial \(X^e\), the same derivative is \(e_\ell\).
Arithmetic monomiality determines all components of \(e\), proving
\eqref{eq:c6dup-arithmetic}.

Here is the explicit check of the marking transport.  Let
\(J(x)=x^{-1}\), \(J(y)=y^{-1}\), and distinguish the original Ihara
arithmetic word from the canonical NS word by
\(f_{\mathrm{NS}}=Jf_{\mathrm{Ih}}\).  The metabelian commutator
calculation gives
\[
 \begin{aligned}
 R_{Jf}(X,Y)&=(XY)^{-1}R_f(X^{-1},Y^{-1}),\\
 q_{Jf}(X)&=-q_f(X^{-1}),\\
 B_{Jf}(X,Y)&=B_f(X^{-1},Y^{-1}),\\
 E_{n,Jf}(X)&=E_{n,f}(X^{-1}).
 \end{aligned}
\]
The root product in the last formula is reindexed by inversion.
Furusho's original arithmetic coefficient is
\(\Psi_n^{(0)}=\ell_n(f_{\mathrm{Ih}})=-\rho_n\), whereas
\[
 \ell_n(f_{\mathrm{NS}})=-\Psi_n^{(0)}=\rho_n.
\]
Accordingly the original Ihara arithmetic monomial has exponent
\(+n\rho_n\), and the canonical NS one has exponent \(-n\rho_n\).
There is no additional inversion of the beta value itself.  The
positive/negative-index Schreier change discussed above is different
from this simultaneous inversion of both generators.

Finally, every finite group algebra \(\mathbb Z_\ell[C_d]\) injects
into its characteristic-zero splitting algebra, whose characters
separate its elements.  Equality at all finite characters therefore
proves equality at each finite exponent level and in their integral
inverse limit.
\end{proof}

\subsection{Full duplication and the two proof routes}

\begin{theorem}[Full duplication]
\label{thm:c6dup-full}
For every \(g\in G\),
\begin{equation}\label{eq:c6dup-full}
 B_g(X,X)=X^{-2\rho_2(g)}B_g(-1,X).
\end{equation}
This is an equality in every full one-variable completed coefficient
algebra, at every finite character, and in the formal two-adic quotient.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[pp.~102--104]{C5AFurusho2003}.
The component results used here are Lemma~\ref{lem:c6dup-normalized}, Proposition~\ref{prop:c6dup-arithmetic}, Lemma~\ref{lem:aq-joint-rational-kummer}, with their source credits.}

\begin{proof}[Integral normalized proof followed by arithmetic gluing]
\proofanchor{sec:c6dup-full:proof-7}
For \(n=2\), \eqref{eq:c6dup-E} is
\(E_{2,g}=B_g(X,X)/B_g(-1,X)\).  The semilinear beta law gives
\[
 E_{2,gh}(X)=E_{2,g}(X)E_{2,h}(X^{\lambda_g});
\]
the multiplier is odd and hence permutes the roots \(1,-1\).
The monomial \(X^{-2\rho_2(g)}\) obeys the identical crossed law by
\eqref{eq:c6dup-rho}.  The quotient of these two cocycles is one on
\(N\) by Lemma~\ref{lem:c6dup-normalized}, and is one on \(H\)
by Proposition~\ref{prop:c6dup-arithmetic}.

The canonical arithmetic affine quotient, or the stronger joint image
in Lemma~\ref{lem:aq-joint-rational-kummer}, supplies the actual
factorization \(G=NH\).  Write \(g=nh\).  Evaluating the crossed
law on this product makes the quotient one at \(g\).  This proves
the full completed identity.  Its finite-character and formal
specializations are induced maps of that identity.
\end{proof}

\begin{proof}[Direct deduction from Furusho's conditional theorem]
\proofanchor{sec:c6dup-full:proof-8}
The defining relations I and II hold on \(G\).  The canonical
Theorem~\ref{thm:iv-full} supplies IV on all of \(G\), and
\eqref{eq:c6dup-Kn} supplies \((K_2)\) on all of \(G\).
Furusho's Theorem~3.1 asserts precisely that I, II, IV, and \((K_2)\)
imply his beta version \((A'_2)\)
\cite[pp.~102--104]{C5AFurusho2003}.
His explicit completed-algebra translation on p.~102 is
\[
 B_g\{X,X\}=X^{-2\Psi_2^{(0)}(g)}B_g\{-1,X\}.
\]
As a function on the abstract GT word, his \(\Psi_2^{(0)}\) is the
zero-index Schreier coefficient.  On the current NS-marked element this
is \(\ell_2(f_g)=\rho_2(g)\).  Thus the quoted theorem gives
\eqref{eq:c6dup-full} with exactly the same exponent.

This deduction uses the published conditional theorem as an
input.  The preceding proof instead gives the corrected zero-coordinate
Fox calculation and uses arithmetic monomiality plus \(G=NH\).
The two proofs have different additional inputs.  The normalized calculation above states the corrected Fox rules
and the scope in which they are proved.
\end{proof}

\subsection{Composition and all dyadic multiplication identities}

\begin{lemma}[Composition of multiplication ratios]
\label{lem:c6dup-composition}
For every positive integer \(n\) and every \(g,h\in G\),
\begin{equation}\label{eq:c6dup-E-semilinear}
 E_{n,gh}(X)=E_{n,g}(X)E_{n,h}(X^{\lambda_g}).
\end{equation}
For positive integers \(m,n\), and any complete set \(A\) of
representatives of \(\mu_{mn}/\mu_m\),
\begin{equation}\label{eq:c6dup-E-composition}
 E_{mn,g}(X)=E_{n,g}(X^m)
              \prod_{\alpha\in A}
                  \frac{E_{m,g}(\alpha X)}{E_{m,g}(\alpha)}.
\end{equation}
\end{lemma}
\begin{proof}
\proofanchor{sec:c6dup-full:proof-9}
For \eqref{eq:c6dup-E-semilinear}, apply
\eqref{eq:c6dup-semilinear-beta} factor by factor.  In the denominator,
\(\zeta\mapsto\zeta^{\lambda_g}\) permutes \(\mu_n\), so the
second factors are exactly \(E_{n,h}(X^{\lambda_g})\).

It suffices to prove \eqref{eq:c6dup-E-composition} at all finite
characters in a characteristic-zero splitting field.  On the finite
cyclic group containing those characters, choose a gamma factorization
\[
 B_g(U,V)=\frac{\Gamma_g(U)\Gamma_g(V)}{\Gamma_g(UV)},
 \qquad\Gamma_g(1)=1.
\]
One may either restrict Ihara's factorization or construct this finite
factorization directly.  If \(a\) generates the cyclic group of order
\(d\), choose \(u\) with
\(u^d=\prod_{j=0}^{d-1}B_g(a,a^j)\), set
\(\Gamma_g(a)=u\), and use
\(\Gamma_g(a^{j+1})=u\Gamma_g(a^j)/B_g(a,a^j)\).
The beta cocycle gives the displayed factorization for every pair;
the chosen equation for \(u\) makes it consistent at \(a^d=1\).
Different choices multiply \(\Gamma_g\) by a character.

Telescoping the numerator of \eqref{eq:c6dup-E} yields
\begin{equation}\label{eq:c6dup-E-gamma}
 E_{n,g}(X)=
 \frac{\prod_{\zeta\in\mu_n}\Gamma_g(\zeta X)}
      {\Gamma_g(X^n)\prod_{\zeta\in\mu_n}\Gamma_g(\zeta)}.
\end{equation}
Multiplication of \(\Gamma_g\) by a character cancels from this
expression, so it is independent of the choice just made.  Applying
\eqref{eq:c6dup-E-gamma} twice gives
\[
 \frac{E_{m,g}(\alpha X)}{E_{m,g}(\alpha)}
  =\frac{\prod_{\xi\in\mu_m}\Gamma_g(\xi\alpha X)}
         {\prod_{\xi\in\mu_m}\Gamma_g(\xi\alpha)}
       \frac{\Gamma_g(\alpha^m)}{\Gamma_g(\alpha^mX^m)}.
\]
The pairs \((\alpha,\xi)\) enumerate \(\mu_{mn}\) once.  The
values \(\alpha^m\) enumerate \(\mu_n\) once, since the kernel
of the \(m\)-th power map on \(\mu_{mn}\) is \(\mu_m\).
Multiplying the last display over \(A\), and multiplying by
\(E_{n,g}(X^m)\), cancels every intermediate gamma factor.  The
remaining expression is exactly \(E_{mn,g}(X)\).

All canceled terms lie in a field and are nonzero.  The resulting
equality concerns the original integral beta ratios.  The integral
separation argument proved above applies to these ratios and gives the
completed identity.  In particular it holds for every choice of coset
representatives and requires no analytic gamma function.
\end{proof}

\begin{proof}[Composition through an abelian extension]
\proofanchor{sec:c6dup-full:proof-10}
The composition identity also has a proof entirely in the original
unit groups, without choosing gamma factors or adjoining roots of
coefficient values.  Put \(b(U,V)=B_g(U,V)\), and let \(T\) be the
abelian multiplicative group generated by \(X\) and \(\mu_{mn}\).
Let \(C\) be the unit group of the complete coefficient algebra with
these root constants adjoined.  On \(C\times T\), use
\[
 (c,u)(d,v)=(cd\,b(u,v),uv),\qquad s(u)=(1,u).
\]
The beta-cocycle identity makes this associative, symmetry makes it
commutative, and the axes identities supply the identity element.
Write
\[
 Q_r(x)=\prod_{k=0}^{r-1}b(x,x^k),\qquad
 D_r(x)=\prod_{\zeta\in\mu_r}b(\zeta,x),\qquad E_r=Q_r/D_r.
\]
Induction gives \(s(x)^r=Q_r(x)s(x^r)\), and hence
\[
 Q_{mn}(x)=Q_m(x)^n Q_n(x^m).
\]
Taking \(m\)-th powers in
\(s(\alpha x)=s(\alpha)s(x)/b(\alpha,x)\) gives
\[
 \frac{Q_m(\alpha x)}{Q_m(\alpha)}
 =\frac{Q_m(x)b(\alpha^m,x^m)}{b(\alpha,x)^m}.
\]
The cocycle identity, separately, gives
\[
 \frac{b(\zeta,\alpha x)}{b(\zeta,\alpha)}
   =\frac{b(\zeta\alpha,x)}{b(\alpha,x)}.
\]
Multiplying this over \(\zeta\in\mu_m\) and dividing yields
\[
 \frac{E_m(\alpha x)}{E_m(\alpha)}
  =\frac{Q_m(x)b(\alpha^m,x^m)}
         {\prod_{\zeta\in\mu_m}b(\zeta\alpha,x)}.
\]
The cosets \(\alpha\mu_m\) partition \(\mu_{mn}\), and the power
map induces a bijection
\(\mu_{mn}/\mu_m\longrightarrow\mu_n\), \(\alpha\mapsto\alpha^m\).
Therefore
\[
 \prod_{\alpha\in A}\frac{E_m(\alpha x)}{E_m(\alpha)}
 =\frac{Q_m(x)^nD_n(x^m)}{D_{mn}(x)}.
\]
Multiply by \(E_n(x^m)\) and use the identity for \(Q_{mn}\).
The result is \eqref{eq:c6dup-E-composition}.
Changing a representative by an element of \(\mu_m\) changes neither
its \(m\)-th power nor its coset product, proving independence of the
representatives.  Normalization gives \(E_1=1\), so the argument
includes \(m=1\) and \(n=1\).  Only units have been divided, all root
groups have their actual characteristic-zero orders, and the finite
products commute with the full inverse limits and specializations.
\end{proof}

\begin{theorem}[Full dyadic Anderson multiplication]
\label{thm:c6dup-dyadic}
Every \(g\in G\) satisfies
\begin{equation}\label{eq:c6dup-dyadic}
 E_{2^j,g}(X)=X^{-2^j\rho_{2^j}(g)}
            =X^{-j2^j\rho_2(g)}\qquad(j\geq1).
\end{equation}
These identities hold at every finite character and in the corresponding
full completed coefficient algebra.  They are the relations
\((A_{2^j})\) of Furusho's Definition~2.3, transported to the canonical
NS completed-variable convention.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[p.~104]{C5AFurusho2003}.
The component results used here are Theorem~\ref{thm:c6dup-full}, Theorem~\ref{thm:c6dup-Kn-distribution}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6dup-full:proof-11}
The initial case is Theorem~\ref{thm:c6dup-full}.  In
\eqref{eq:c6dup-E-composition}, take \(m=2\), \(n=2^j\).
For each representative \(\alpha\), full duplication at the actual
finite characters gives
\[
 \frac{E_{2,g}(\alpha X)}{E_{2,g}(\alpha)}=X^{-2\rho_2(g)}.
\]
There are \(2^j\) representatives.  The induction hypothesis and
Theorem~\ref{thm:c6dup-Kn-distribution} therefore give
\[
 \begin{aligned}
 E_{2^{j+1},g}(X)
  &=(X^2)^{-2^j\rho_{2^j}(g)}X^{-2^{j+1}\rho_2(g)}\\
  &=X^{-2^{j+1}(\rho_{2^j}(g)+\rho_2(g))}
   =X^{-2^{j+1}\rho_{2^{j+1}}(g)}.
 \end{aligned}
\]
The same integral multiplicativity gives \(\rho_{2^j}=j\rho_2\).
Finite characters then separate the completed equality as above.

For the literal Furusho formulation, the direct theorem route supplies
\((A_2)\), and his Lemma~3.2 composes \((A_m)\) and \((A_n)\)
to \((A_{mn})\).  His Theorem~3.4 records exactly this dyadic
iteration \cite[p.~104]{C5AFurusho2003}.  The preceding argument
prints the full gamma cancellation and the integral coordinate
multiplicativity in the present convention.  The full Kn theorem
has not been confused with full arbitrary-\(n\) Anderson monomiality.
\end{proof}

\begin{corollary}[Full duplication and dyadic multiplication]
\label{cor:c6dup-main}
For every \(g\in G\) and every \(j\geq1\),
\[
 B_g(X,X)=X^{-2\rho_2(g)}B_g(-1,X),\qquad
 E_{2^j,g}(X)=X^{-2^j\rho_{2^j}(g)}=X^{-j2^j\rho_2(g)}.
\]
Both identities hold at every finite character.  Duplication holds in
every full one-variable completed algebra and its formal two-adic
quotient.
\end{corollary}
\sourcecredit{The component results used here are Theorem~\ref{thm:c6dup-full}, Theorem~\ref{thm:c6dup-dyadic}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6dup-full:proof-12}
The first assertion and its completed scope are
Theorem~\ref{thm:c6dup-full}; the second is
Theorem~\ref{thm:c6dup-dyadic}.  Thus all clauses of the combined
statement are included.
\end{proof}

\subsection{A direct full-multiplier-kernel companion proof}

The all-prime companion theorem is already established in
Theorem~\ref{thm:aq-all-odd-companion-equality}.  Full duplication gives
the following direct proof on all of \(M\): the additional Kummer
factor has odd order and is killed by the quadratic companion.  This is the additional method of the full-duplication proof in \cite[\S19]{C5AArithmeticQuotient2026}.

\paragraph{Additional proof of Theorem~\ref{thm:aq-all-odd-companion-equality}.}
Its full-\(M\) assertion
 is
\[
 \widetilde\psi_p(g)=\psi_p(g)
   =\frac{\rho_{p,2}(g)}2\pmod2\qquad(g\in M,\ p\text{ odd prime}),
\]
with \(\rho_{p,2}(M)\subseteq2\mathbb Z_2\).
The following is an additional complete proof of that established
theorem, using full duplication.

\begin{proof}
\proofanchor{sec:c6dup-full:proof-13}
The cyclic-cover symmetry lemma applies to every \(g\in M\): its
hypotheses are multiplier one, the zero abelian exponents of \(f_g\),
and preservation of \(xy\) up to conjugacy.  It does not require
\(\rho_2(g)=0\).  Its integral Fourier formulation, with the canonical
NS sign, gives
\[
 C_{p,g}(X)=(X-1)R_g(X,1)=\sum_{j=0}^{p-1}c_jX^j
                    \quad\hbox{in }\mathbb Z_2[C_p],
\]
\[
 C_{p,g}(1)=0,\qquad C_{p,g}(X^{-1})=C_{p,g}(X),\qquad
 c_0=\rho_{p,2}(g).
\]
These are Lemmas~\ref{lem:aq-cyclic-cover-symmetry} and
\ref{lem:aq-cyclic-kummer-fourier}, in their stated multiplier-one
scope.  Choose one representative from each reciprocal pair of
nontrivial \(p\)-th roots and put
\(S_{p,g}=\sum C_{p,g}(\zeta)\).  Symmetry makes this independent
of the representatives.  Frobenius permutes their pairs, hence
\(S_{p,g}\in\mathbb Z_2\).  The integral Fourier sum gives
\begin{equation}\label{eq:c6dup-companion-Fourier}
 p\rho_{p,2}(g)=\sum_{\zeta^p=1}C_{p,g}(\zeta)=2S_{p,g}.
\end{equation}
Since \(p\) is odd, this already proves the asserted evenness.

We also show why the beta value is the actual compact scalar.  In the
nontrivial deck algebra
\[
 R_p=\mathbb Z_2[T]/(1+T+\cdots+T^{p-1}),\qquad \bar T=T^{-1},
\]
the degree-\(p\) cover with monodromies \((1,1,-2)\) has one-dimensional
homology over \(R_p\).  For a character pair \((U,V)\), the covering
chain boundary is \((U-1,V-1)\).  At \((T,T)\) both entries are
units; its cycle generator is \((1-V,U-1)^{\mathrm t}\).
The multiplier-one Fox matrix
\[
 \begin{pmatrix}1&(V-1)(f_g)_x\\0&B_g(U,V)\end{pmatrix}
\]
multiplies that generator by \(B_g(U,V)\).  The three peripheral
fillings vanish on the nontrivial deck summand, since all three
monodromies have order \(p\), and their orbit sums are zero.
Passage to that summand is exact because \(p\) is a two-adic unit.
Thus the compact action is precisely multiplication by
\(B_g(T,T)\), a norm-one element.

Full duplication and symmetry now give
\[
 B_g(\zeta,\zeta)=\zeta^{-2\rho_2(g)}z_\zeta,
 \qquad z_\zeta=B_g(\zeta,-1)
        =1-2(\zeta-1)R_g(\zeta,-1).
\]
The tuple \((\zeta^{-2\rho_2(g)})\) is a norm-one element of odd
order dividing \(p\).  A homomorphism to \(\mathbb F_2\) kills
it.  The companion therefore has the same value on \((z_\zeta)\),
which lies in the first principal-unit layer.  Reduction modulo two,
where \(-1=1\), gives
\[
 (z_\zeta-1)/2=-C_{p,g}(\zeta)\pmod2.
\]

Here the companion is the actual normalizer character, not an arbitrary
quadratic character.  If \(\operatorname{ord}_p(2)=2s\), its
self-reciprocal Frobenius factor has unramified coefficient ring of
degree \(2s\), and the first-layer character is
\[
 z\longmapsto\operatorname{Tr}_{\mathbb F_{2^s}/\mathbb F_2}
                         ((z-1)/2\bmod2).
\]
If \(\operatorname{ord}_p(2)\) is odd, reciprocal factors are paired;
on one leg the character is the ordinary norm followed by
\(b(u)=(u-1)/2\bmod2\), whose first layer is the corresponding
finite-field trace.  These are the two formulas of
Lemma~\ref{lem:aq-companion-first-layer}.  For an explicit multiplicity check, let Frobenius act on the set
of reciprocal pairs \(\{\zeta,\zeta^{-1}\}\).  An orbit of length \(d\)
contributes one trace from \(\mathbb F_{2^d}\).  If the original root
orbit and its inverse are distinct, they form a paired torus of two
degree-\(d\) factors.  If they coincide, the original root orbit has
length \(2d\), its middle Frobenius power is inversion, and the
norm-one torus has base residue field \(\mathbb F_{2^d}\).
The equality \(C_{p,g}(\zeta^{-1})=C_{p,g}(\zeta)\) puts the value in
that base field.  In both cases the corresponding trace is exactly
the sum over that orbit of reciprocal pairs.  Summing the disjoint
orbits therefore counts every reciprocal pair once.  Consequently
\[
 \widetilde\psi_p(g)=-S_{p,g}\pmod2
                   =S_{p,g}/p\pmod2
                   =\rho_{p,2}(g)/2\pmod2,
\]
where the middle equality uses that \(p\) is odd and the last uses
the integral equality \eqref{eq:c6dup-companion-Fourier}.
No division by two in characteristic two has occurred.
\end{proof}

\begin{corollary}[Companion and cubic characters on \(M\)]
\label{cor:c6dup-full-M-main}
For every odd prime \(p\),
\[
 \rho_{p,2}(M)\subseteq2\mathbb Z_2,\qquad
 \widetilde\psi_p=\psi_p\ \hbox{on }M,\qquad
 \nu_3=\tau+\psi_3\ \hbox{on }M.
\]
\end{corollary}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-all-odd-companion-equality}, Corollary~\ref{cor:aq-cubic-two-lifts-global}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6dup-full:proof-14}
The preceding additional proof of
Theorem~\ref{thm:aq-all-odd-companion-equality} establishes
\(\rho_{p,2}(M)\subseteq2\mathbb Z_2\) and
\(\widetilde\psi_p(g)=\rho_{p,2}(g)/2\bmod2\) for every \(g\in M\).
The defining expression
\(\psi_p(g)=\rho_{p,2}(g)/2\bmod2\) is therefore defined on all of
\(M\), and proves \(\widetilde\psi_p=\psi_p\) there.
It is a continuous homomorphism: \(\lambda=1\) on \(M\) makes
\(\rho_p\) additive, division by \(2\) is an additive isomorphism
\(2\mathbb Z_2\to\mathbb Z_2\), and reduction modulo \(2\) is additive.

The already established global cubic comparison,
Corollary~\ref{cor:aq-cubic-two-lifts-global}, states precisely
\(\nu_3=\tau+\psi_3\) on \(M\).  Its domain is the full multiplier
kernel, and the preceding evenness supplies the required everywhere
defined half-Kummer term.  Applying that established comparison proves
the last clause.  Its geometric and arithmetic comparisons are used as proved earlier; duplication alone does not give the global cubic comparison.
\end{proof}

\space

\section{The full harmonic word, its integral scalar, and relative characters}
\label{sec:c6hmerge-main}

\paragraph{Domains and scope.}
Throughout this chapter
\[
 G=\widehat{\mathrm{GT}},\qquad H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad
 D=M\cap\bigcap_{p\ {\rm prime}}\ker\rho_p.
\]
The Galois image \(H\) is the actual compact image; it is not
identified with full \(G\).  The coordinates are the full positive
Nakamura--Schneps coordinates.  The action and product are
\[
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g,\qquad
 f_{gh}=f_g\Phi_g(f_h),\qquad f_g\in\widehat F(x,y)'. \] The arithmetic quotient gives \(G=NH=DH\), and hence
\(M=N(H\cap M)\).  These are exact products, not density assertions.

We give two complete full-\(M\) word proofs.  The first is the direct rank-three argument; it works with \(P=Y^{-2\rho_2}F\) and does not use a Galois
calibration or the product \(M=N(H\cap M)\).  The second is the arithmetic calibration and two-cocycle proof. The signed refinement and the sixteen-point geometric argument follow the sources.
The integral marking already proved in
Theorem~\ref{thm:aq-harmonic-integral-marking}, in the existing
six-point chapter, receives a distinct supplementary proof below.
The sixteen-point construction below is an additional complete proof
of that same result.  

\subsection*{The full-GT and primary-source inputs}

Theorem~\ref{thm:iv-full} and
Corollary~\ref{cor:h17-schreier-frame-under-IV} supply,
for every \(g\in G\),
the exact identity
\begin{equation}
 f_g(u,v^4)
 =v^{8\rho_2(g)}f_g(u^2,v^2)u^{4\rho_2(g)}(uv)^{-6\rho_2(g)}
 \quad\text{in }\widehat B_3,
 \qquad uvu=vuv.
 \tag{IV}\label{c6hmerge:IV}
\end{equation}
The first input uses the frame coordinate \(\rho_2^{\rm fr}\); the second
identifies that coordinate with the positive Schreier coordinate
\(\rho_2=\ell_2(f_g)\).  Nakamura and Schneps \cite[relation (IV)]{NS2000}
give this exact algebraic form, but their paper states its arithmetic
scope.  Its validity on all of \(G\) is proved here, not deduced from that arithmetic statement.

For \(n\geq1\), let
\[
 K_n=\ker\{\widehat F(x,y)\longrightarrow\mathbb Z/n\mathbb Z,\ x\mapsto1,\ y\mapsto0\}.
\]
The positive Schreier basis is
\[
 x^n,\quad x^j yx^{-j}\quad(0\leq j<n).
\]
The homomorphism \(\ell_n:K_n\to\widehat{\mathbb Z}\) takes the coefficient of
the generator \(y\).  We use the full distribution theorem in the
precise form
\begin{equation}
 \delta_n(f_g)=y^{\rho_n(g)}f_g(x,y),\qquad
 \rho_n(g)=\ell_n(f_g),
 \tag{\(K_n\)}\label{c6hmerge:distribution}
\end{equation}
where \(\delta_n(x^n)=x,\ \delta_n(y)=y\), and all other positive
Schreier generators go to \(1\).  This is Enriquez's Theorem 8.1 and equation (50)
\cite[author pp.~30--32]{C5AEnriquez2007}, with the stipulated positive coordinate.

The ordinary two-cycle and three-cycle relations are used in their
positive convention.  In particular, if \(xyz=1\) and \(g\in M\), then
\begin{equation}
f(x,y)f(y,x)=1,\label{c6hmerge:I}
\end{equation}
\begin{equation}
f(x,y)f(z,x)f(y,z)=1,\label{c6hmerge:II0}
\end{equation}
\begin{equation}
f(x,y)x^{-1}f(z,x)z^{-1}f(y,z)y^{-1}=1.\label{c6hmerge:IIminus}
\end{equation}
Here and below \(f=f_g\).  The third identity is not an extra
arithmetic condition: multiply \(g\) on the right by
\((-1,1)\in G\).  Its \(f\)-coordinate stays \(f\), and the ordinary
three-cycle relation now has parameter \((-1-1)/2=-1\).
This is also Nakamura--Schneps \cite[Lemma~1.5]{NS2000}.

For uniqueness we use the full profinite factor-centralizer theorem:
if \(A,B\) are profinite groups and \(1\ne a\in A\), then
\begin{equation}
 C_{A\amalg B}(a)=C_A(a)\subseteq A.
 \label{c6hmerge:HR}
\end{equation}
This is Herfort and Ribes \cite[Theorem~B, p.~155; Theorem~B\(^{\prime}\),
\S4, p.~159]{C5AHerfortRibes1985}.
It is a theorem for full profinite free products, not merely for
pro-\(p\) groups.  Its hypotheses will be checked at each use.

\paragraph{Scope of the factor-centralizer input.}
Theorem B is stated for arbitrary profinite factors and every
nonidentity element of a factor; its full profinite scope is correct.
For the swap-fixed uniqueness argument only the order-two element
\(j\) in the \(C_2\) factor is needed.  The later refinement also uses the centralizer of a procyclic free-factor
generator.  Neither application substitutes a pro-\(p\) theorem.

\subsection*{Accepted scalar and residue interfaces}

The following established statements are used exactly within their
scopes.

\begin{enumerate}
\item One integral marking of the harmonic quadratic order identifies
 \(W_g=B_g^{\rm ad}(i,-1)\) for every \(g\in N\), simultaneously
 at every coefficient prime.  The opposite marking conjugates all
 values simultaneously.  This is the already proved
 Theorem~\ref{thm:aq-harmonic-integral-marking}.
\item The actual harmonic matrix is
 \[
 W_g=q(\beta_g)^{-1}D_g,\qquad
 D_g=\begin{pmatrix}\lambda_g&8\rho_2(g)\\0&1\end{pmatrix},
 \qquad q(u)=U,\quad q(v)=L,
 \]
 with
 \[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad S=ULU.
 \]
 In particular \(W_g=q(\beta_g)^{-1}\) on \(N\).
 On \(D\), its mod-\(3\) value is \((-I)^{w(g)}\), while
 \(f_g(U,S)\bmod3=(-I)^{\eta(g)}\).
 The actual cubic raw sign is \(\tau\), and
 \[
 \epsilon_h^D=w+\eta,\qquad
 \epsilon_c^D=\tau+\eta,\qquad \chi_3^D=w+\tau. \] The internal Proposition~\ref{prop:aq-two-finite-defects} and
 Proposition~\ref{prop:aq-harmonic-finite-global} supply the precise assertion
 that the three displayed combinations are continuous
 \(G\)-invariant homomorphisms on \(D\), zero on \(D\cap H\).
 Their homomorphism property is an explicit input and is not
 inferred merely from invariance. The arithmetic calibration is \(\tau=\eta\) on \(D\cap H\).
\item For each odd prime \(\ell\), the actual harmonic residue
 half-order character \(\vartheta_{\ell,4}\) on \(N\) is continuous
 and \(G\)-invariant, and
 \[
 \vartheta_{\ell,4}|_{N\cap H}
       =(\rho_{\ell,2}/2)\bmod2.
 \]
 All prime coordinates satisfy
 \(\rho_{\ell,2}(M)\subseteq2\mathbb Z_2\).
 The relevant split or nonsplit norm-one torus over \(\mathbb F_\ell\)
 has cyclic group of points of order
 \(\ell-\chi_{-4}(\ell)\); the kernel of its half-order sign is
 its subgroup of squares.
\end{enumerate}

Here the subscript \(2\) means the \(\mathbb Z_2\)-component of the adelic
coordinate.  The original Ihara and canonical Nakamura--Schneps
words are not identified.  Their stipulated comparison is simultaneous
generator inversion:
\[
 \rho_n=-\Psi_n,\qquad
 B_{\rm NS}(X,Y)=B_{\rm Ih}(X^{-1},Y^{-1}).
\]
All word calculations below use the positive canonical word throughout.
In particular no untransformed Ihara formula is silently substituted.

\paragraph{Geometric interfaces for the additional integral proof.}
The sixteen-point proof uses the previously constructed full-\(G\)
mixed genus-one actions, compatibility with labeled forgetting and
point pushing, and the full induced topology of the point-pushing
kernel.  It also uses the established finite-two-subgroup,
completed-normalizer and completed-centralizer interfaces in the
specified genus-zero and genus-one mapping class groups, the relative
regular-cover descent, and the full-prime genus-zero rigidity theorem
with its faithful five-point projection.  Their precise uses and locators are given in the proof.  They are cited results, not newly proved assertions that every geometric map is automatically GT-equivariant.  The beta crossed law and its
semilinear conjugation law used for residues are likewise the
already established laws of the canonical adelic beta function.

\subsection{The full free-group frame and its unique signed lift}

Use the signed braid group and its modular quotient
\[
 \widehat B_3=\widehat{\langle u,v\mid uvu=vuv\rangle},
 \qquad c=(uv)^3,\quad s=uvu,\quad r=uv,
\]
\[
 \Gamma=\widehat B_3/\overline{\langle c\rangle}
        =\langle s,r\mid s^2=r^3=1\rangle^\wedge
        =C_2\amalg C_3.
\]
The same letters in \(\Gamma\) denote their images.  Put
\[
 x=u^2,\quad y=v^2,\quad
 F=\ker(\Gamma\longrightarrow\mathfrak S_3)
   =\widehat F(x,y),\qquad
 R_0=\langle x,s\rangle=\widehat{\mathbb Z}\amalg C_2.
\]
Here \(F\) has index two in \(R_0\), \(y=sxs\), and conjugation
by \(s\) swaps \(x,y\).  The designated subgroup generated by
\(u^2,v^2\) in \(\widehat B_3\) maps isomorphically to \(F\).
Thus evaluating a free word on \(u^2,v^2\) specifies its actual
signed lift.  It does not choose a lift from a projective matrix. These are the full profinite braid and Schreier interfaces.

\begin{lemma}[There is no swap-fixed ambiguity]
\label{lem:c6hmerge-swap}
Let \(\theta\) swap the two free generators \(A,B\) of
\(\mathcal F=\widehat F(A,B)\).  Then
\[
 \operatorname{Fix}_{\mathcal F}(\theta)=1.
\]
Consequently the map
\(\beta\mapsto\theta(\beta)\beta^{-1}\) is injective on the
entire group \(\mathcal F\), not merely on its commutator subgroup.
Moreover every \(f\in\mathcal F\) with \(\theta(f)=f^{-1}\)
has a factorization \(f=\theta(\beta)\beta^{-1}\).
Thus existence and uniqueness of this free word hold for the
two-cycle of every element of full \(G\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorems~A--B, p.~155; Theorem~B\(^{\prime}\), \S4,
p.~159]{C5AHerfortRibes1985}.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-1}
The semidirect product has the presentation
\[
 \mathcal F\rtimes\langle\theta\rangle
 =\langle A,B,\theta\mid
       \theta^2=1,\ \theta A\theta=B\rangle^\wedge
 \simeq\widehat{\mathbb Z}\amalg C_2.
\]
One can check this by the universal property in both directions;
the index-two kernel has the Schreier basis \(A,\theta A\theta\).
The full profinite free-factor centralizer theorem gives
\[
 C_{\mathcal F\rtimes C_2}(\theta)=\langle\theta\rangle.
\]
This is the arbitrary-profinite-factor theorem of Herfort and Ribes,
not a pro-\(p\) substitute
\cite[Theorems~A--B, p.~155; Theorem~B\(^{\prime}\), \S4,
p.~159]{C5AHerfortRibes1985}.
Intersecting with \(\mathcal F\) proves the fixed-subgroup assertion.
If \(\theta(\beta_1)\beta_1^{-1}
=\theta(\beta_2)\beta_2^{-1}\), write \(\beta_2=\beta_1k\).
Cancellation gives \(\theta(k)=k\), hence \(k=1\).

For existence, \(\theta f\) is an involution in the semidirect
product, since \((\theta f)^2=\theta(f)f=1\).
The torsion theorem puts it in a conjugate of the \(C_2\)
factor: the other factor \(\widehat{\mathbb Z}\) is torsion
free.  Write \(\theta f=w\theta w^{-1}\).
Right multiplying \(w\) by \(\theta\), if needed, makes its
image in the quotient \(C_2\) trivial without changing this
conjugacy.  Thus \(w\in\mathcal F\), and left multiplication
by \(\theta\) gives \(f=\theta(w)w^{-1}\).
This proves existence with \(\beta=w\).
\end{proof}

\begin{lemma}[Existence and exact meaning of the pure frame]
\label{lem:c6hmerge-frame}
For \(g=(1,f_g)\in M\), there is a unique \(\beta_g\in F\) such that
\[
 \Phi_g(s)=\beta_gs\beta_g^{-1}.
\]
It is the evaluation of the unique free word satisfying
\begingroup
\makeatletter
\let\cSixHarmonicLabel\ltx@label
\def\ltx@label#1{\cSixHarmonicLabel{#1}\cSixHarmonicLabel{eq:aq-GF1-frame}}
\begin{equation}\label{eq:c6hmerge-frame}
 f_g(A,B)=\beta_g(B,A)\beta_g(A,B)^{-1}.
\end{equation}
\makeatother
\endgroup
If \(g_F\) is the human normalized word characterized by
\(f_g=g_F(B,A)^{-1}g_F(A,B)\), then
\[
             g_F=\beta_g^{-1},\qquad
 [g_F]=(\rho_2(g),\rho_2(g)).
\]
No commutator condition is imposed on \(\beta_g\) on all of \(M\).
The conjugacy equation also holds for its designated lift in
\(\widehat B_3\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[\S5, Definition~5.1, Lemma~5.1 and Corollary~5.2,
author p.~17]{NS2000}.
The component results used here are Lemma~\ref{lem:c6hmerge-swap}, Corollary~\ref{cor:h17-schreier-frame-under-IV}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-2}
The actual action fixes the permutation quotient:
\(\Phi_g(u)=u\) and
\(\Phi_g(v)=f_g(u^2,v^2)^{-1}vf_g(u^2,v^2)\).
The image of \(s\) in \(\Gamma\) has order two.
The full profinite torsion theorem puts it in a conjugate of
the order-two factor.  Write \(\Phi_g(s)=w s w^{-1}\).
The permutation of \(w\) centralizes the transposition represented
by \(s\); its centralizer in \(\mathfrak S_3\) is \(\langle s\rangle\).
Right multiplying \(w\), if necessary, by \(s\) gives \(w\in F\).
The free-factor centralizer theorem gives
\(C_\Gamma(s)\cap F=\langle s\rangle\cap F=1\), proving uniqueness.

Let \(\theta=\operatorname{Ad}(s)|_F\) and
\(H_\beta=\theta(\beta)\beta^{-1}\).
Since \(y=sxs\), comparison of the two formulas for \(\Phi_g(y)\)
gives
\[
 f_g^{-1}yf_g=H_\beta^{-1}yH_\beta,\qquad
 f_g\beta\theta(\beta)^{-1}\in C_F(y)=\langle y\rangle.
\]
The last equality is again the free-factor centralizer theorem,
now in \(F=\langle x\rangle\amalg\langle y\rangle\).
If \([\beta]=(p,q)\), abelianization of the last inclusion is
\[
                 (p-q,q-p)=(0,k).
\]
Thus \(p=q\) and \(k=0\).  The centralizing element is \(y^0=1\),
which proves \eqref{eq:c6hmerge-frame}.  Lemma
\ref{lem:c6hmerge-swap} proves uniqueness in the entire free
group, so its inverse is exactly \(g_F\).

The human normalization and its stated domain are
\cite[\S5, Definition~5.1, Lemma~5.1 and Corollary~5.2,
author p.~17]{NS2000}.
The equality of its abelian coordinate with the canonical Schreier
coordinate \(\ell_2(f_g)=\rho_2(g)\) uses the already proved full
relation IV through
Corollary~\ref{cor:h17-schreier-frame-under-IV}.
It is not obtained by silently extending the subgroup restriction
in the human Proposition~5.3.

Finally the two signed conjugates of \(s\) have braid exponent
three.  Their equality modulo the center leaves a discrepancy
\(c^e\), whose exponent is \(6e\).  Since multiplication by six
is injective on \(\widehat{\mathbb Z}\), \(e=0\).
\end{proof} \paragraph{A scope correction.} The preliminary sentence of \cite[\S16.1]{C5AArithmeticQuotient2026} writes the signed conjugacy \(\Phi_g(s)=\beta_gs\beta_g^{-1}\) while discussing arbitrary \(g\in G\).  In the full signed group it requires \(\lambda_g=1\):
one has \(s^2=c\) and \(\Phi_g(c)=c^{\lambda_g}\).
For arbitrary \(g\) that sentence must be read modulo the center,
or supplied with its central correction.  Every use here is on
\(M\), where the preceding proof establishes the literal signed
equality.  All signed conjugacy assertions below have this multiplier-one scope.

\subsection{Schreier coordinates, cocycles, and central erasure}

\paragraph{An additional proof of the coordinate law.}
We give a complete proof of
Proposition~\ref{prop:aq-schreier-coordinate-law} in the present
positive convention.  Its assertions are the following.
The coordinates satisfy
\[
 \rho_n(gh)=\rho_n(g)+\lambda_g\rho_n(h).
 \]
Consequently their restrictions to \(M\) are continuous homomorphisms,
and
\[
 \rho_n(tgt^{-1})=\lambda_t\rho_n(g)\qquad(g\in M,\ t\in G).
 \]

\begin{proof}[Additional proof of Proposition~\ref{prop:aq-schreier-coordinate-law}]
\proofanchor{sec:c6hmerge-main:proof-3}
The automorphism \(\Phi_g\) preserves \(K_n\), since its induced
map on \(\mathbb Z/n\mathbb Z\) is multiplication by the unit \(\lambda_g\).
On \(x^n\), \(\ell_n\Phi_g\) is zero.  On \(y\), it is
\(\lambda_g\), since conjugation by \(f_g\in K_n\) disappears
under the homomorphism \(\ell_n\).
For \(1\leq j<n\), write \(c=x^{\lambda_gj}\).  Then
\[
 \Phi_g(x^j yx^{-j})
 =(cf_g^{-1}c^{-1})(cy^{\lambda_g}c^{-1})(cf_gc^{-1}).
 \]
All three factors lie in \(K_n\).  The first and third have
opposite \(\ell_n\)-values.  The middle has value zero:
\(\lambda_gj\not\equiv0\pmod n\), and conjugation by an element
of \(\overline{\langle x^n\rangle}\subset K_n\) does not change an abelian
Schreier coefficient.  Thus
\(\ell_n\Phi_g=\lambda_g\ell_n\) on the free basis and hence
on \(K_n\).  Apply this to
\(f_{gh}=f_g\Phi_g(f_h)\).
Continuity follows from the coordinate definition.  The conjugation
formula follows from the cocycle identity and
\(\rho_n(t^{-1})=-\lambda_t^{-1}\rho_n(t)\).
\end{proof}

Fix \(g\in M\) and put \(r=\rho_2(g)\).
There is a unique \(F=F_g\in\widehat F(W,X,Y)\) with
\begin{equation}
 f(x,y)=F(xyx^{-1},x^2,y).
 \label{c6hmerge:SchreierF}
\end{equation}
This is the ordered rank-three Schreier word used below.
Let \(e_W,e_X,e_Y\) denote its abelian exponents.  By definition
\(e_Y(F)=r\).  Since \(f\in\widehat F(x,y)'\), comparison of its two
ordinary abelian exponents gives
\[
 2e_X(F)=0,\qquad e_W(F)+e_Y(F)=0.
 \]
Multiplication by \(2\) is injective on \(\widehat{\mathbb Z}\), so
\begin{equation}
 (e_W(F),e_X(F),e_Y(F))=(-r,0,r).
 \label{c6hmerge:F-exponents}
\end{equation}
In particular \(F\in\widehat F(W,X,Y)'\) on \(N\), but this conclusion
is not imposed on all \(M\).

Define the auxiliary normalized word
\begin{equation}
 P(W,X,Y)=Y^{-2r}F(W,X,Y).
 \label{c6hmerge:P}
\end{equation}
It is an auxiliary word used to derive the frame, not a redefinition of the fixed \(F_g\) in the target statement.  Its abelian
exponents are \((-r,0,-r)\).  Distribution for \(n=2\) gives
\begin{equation}
F(1,x,y)=y^r f(x,y),\label{c6hmerge:F-distribution}
\end{equation}
\begin{equation}
P(1,x,y)=y^{-r}f(x,y).\label{c6hmerge:P-distribution}
\end{equation}

We shall repeatedly use the following elementary central-erasure
fact.  If \(c\) commutes with the arguments of a profinite word
\(Q(T_1,\ldots,T_m)\), replacing its \(j\)-th argument \(t_j\)
by \(ct_j\) multiplies the value by \(c^{e_j(Q)}\).
This is an equality of continuous homomorphisms from the free
profinite group, verified on its free generators.  In particular,
it holds for profinite words and profinite exponents, not just
for ordinary finite words.

\subsection{A rank-three involution forced by signed IV}

\begin{lemma}\label{c6hmerge:involution}
For \(g\in M\), the word \(P\) satisfies the exact identity
\begin{equation}
 P(W,X,Y)P(X^{-1}W^{-1}Y^{-1},Y,X)=1
 \quad\text{in }\widehat F(W,X,Y).
 \label{c6hmerge:P-involution}
\end{equation}
\end{lemma}
\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-4}
In \(\widehat B_3\), set \(A=u^2,\ B=v^2,\ z=(uv)^3\).
The braid relation gives
\begin{equation}
 uBu^{-1}=zB^{-1}A^{-1},\qquad
 uB^2u^{-1}=z^2(B^{-1}A^{-1})^2.
 \label{c6hmerge:braid-conjugation}
\end{equation}
For example these follow in the exact central-amalgam presentation
\(\langle s,t\mid s^2=t^3\rangle\), with
\(s=uvu,\ t=uv,\ u=t^{-1}s,\ v=s^{-1}t^2\);
a program verifies both identities in that presentation,
retaining its central coordinate.

Equation \eqref{c6hmerge:SchreierF} and \(e_W(F)=-r\) give
\[
 f(u,v^4)
  =F\bigl(z^2(B^{-1}A^{-1})^2,A,B^2\bigr)
  =z^{-2r}F\bigl((B^{-1}A^{-1})^2,A,B^2\bigr).
 \]
The right side of signed IV is
\[
 B^{4r}f(A,B)A^{2r}z^{-2r}.
 \]
Cancel the same central factor \(z^{-2r}\) on both sides.
By the two-cycle relation,
\[
 f(A,B)=f(B,A)^{-1}
       =F(BAB^{-1},B^2,A)^{-1}.
 \]
We obtain, in the specified free profinite subgroup
\(\widehat F(A,B)\subset\widehat B_3\),
\begin{equation}
 F\bigl((B^{-1}A^{-1})^2,A,B^2\bigr)
   =B^{4r}F(BAB^{-1},B^2,A)^{-1}A^{2r}.
 \label{c6hmerge:IV-Schreier}
\end{equation}

The three elements
\[
 W=BAB^{-1},\qquad X=B^2,\qquad Y=A
 \]
are the positive Schreier basis of the index-two subgroup of
\(\widehat F(A,B)\) in which the \(B\)-exponent is even.
Consequently substitution by these three elements is injective
on \(\widehat F(W,X,Y)\).  Direct multiplication gives
\[
 X^{-1}W^{-1}Y^{-1}=(B^{-1}A^{-1})^2.
 \]
Thus \eqref{c6hmerge:IV-Schreier} is the rank-three identity
\[
 F(X^{-1}W^{-1}Y^{-1},Y,X)
       =X^{2r}F(W,X,Y)^{-1}Y^{2r}.
 \]
Multiplying by the displayed powers, and using
\eqref{c6hmerge:P}, gives
\[
 P(X^{-1}W^{-1}Y^{-1},Y,X)P(W,X,Y)=1.
 \]
Reversing the order of two mutually inverse factors proves
\eqref{c6hmerge:P-involution}.  In particular, the coefficient
\(2r\) in \eqref{c6hmerge:P} was derived from the exact factors
\(8r,4r,-6r\) of signed IV.
\end{proof}

\subsection{The four-factor relation, with every substitution shown}

\begin{lemma}\label{c6hmerge:fourfactor}
For \(WXYZ=1\), the following identity holds:
\begin{equation}
 P(W,X,Y)P(Z,W,X)P(Y,Z,W)P(X,Y,Z)=1.
 \label{c6hmerge:fourfactor-identity}
\end{equation}
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Lemmas~4.1--4.2, pp.~105--106]{C5AFurusho2003}.
The component results used here are Lemma~\ref{c6hmerge:involution}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-5}
First work with \(xyz=1\).  Set
\(H_0=f(x,z)\) and \(F_0=f(y,z)\).
The first three-cycle relation gives
\(f(x,y)=F_0^{-1}H_0\).
Substituting this into the companion relation
\eqref{c6hmerge:IIminus}, then taking its inverse and cyclically
reordering, yields
\begin{equation}
 xH_0^{-1}F_0\,yF_0^{-1}zH_0=1.
 \label{c6hmerge:hexagon-elimination}
\end{equation}
For clarity, the relation inverted is
\[
 F_0^{-1}H_0x^{-1}H_0^{-1}z^{-1}F_0y^{-1}=1;
 \]
its inverse is
\(yF_0^{-1}zH_0xH_0^{-1}F_0=1\), whose cyclic reorder is
exactly \eqref{c6hmerge:hexagon-elimination}.

Now let \(x,y\) again be independent free generators, set
\(q=y^{-1}x^{-1}\), and substitute
\((x,y,z)=(q,x,y)\) in \eqref{c6hmerge:hexagon-elimination}.
This gives
\[
 q f(q,y)^{-1}f(x,y)x f(x,y)^{-1}y f(q,y)=1.
 \]
Define
\[
 W=xyx^{-1},\quad X=x^2,\quad Y=y,\quad Z=q^2.
 \]
Then \(WXYZ=1\), and \((W,X,Y)\) is the positive index-two
Schreier basis.  Put
\[
 P_0=P(W,X,Y),\qquad
 P_1=P(qyq^{-1},Z,Y).
 \]
The normalization gives
\(f(x,y)=y^{2r}P_0\) and \(f(q,y)=y^{2r}P_1\).
All adjacent powers of \(y\) cancel, so the preceding relation is
\begin{equation}
 qP_1^{-1}P_0xP_0^{-1}yP_1=1.
 \label{c6hmerge:P01}
\end{equation}

We record the three exact transformations used to rewrite it.
Write
\(\sigma(a,b,c)=(b^{-1}a^{-1}c^{-1},c,b)\);
Lemma \ref{c6hmerge:involution} says
\(P(\sigma(a,b,c))=P(a,b,c)^{-1}\).
Direct free-word multiplication gives
\begin{align*}
 (qyq^{-1},Z,Y)&=\sigma(X,Y,Z),\\
 (xWx^{-1},xXx^{-1},xYx^{-1})
     &=(XYX^{-1},X,W)=\sigma(Z,W,X),\\
 ((xy)(qyq^{-1})(xy)^{-1},(xy)Z(xy)^{-1},
                         (xy)Y(xy)^{-1})
     &=(Y,Z,W).
\end{align*}
By naturality of word evaluation and the involution identity, these
become
\begin{align*}
 P_1^{-1}&=P(X,Y,Z),\\
 xP_0^{-1}x^{-1}&=P(Z,W,X),\\
 (xy)P_1(xy)^{-1}&=P(Y,Z,W).
\end{align*}
Conjugate \eqref{c6hmerge:P01} by \(q^{-1}=xy\), or equivalently
cyclically move its first \(q\) to its right.  The last three
factors can be grouped as
\[
 xP_0^{-1}yP_1q
 =(xP_0^{-1}x^{-1})((xy)P_1(xy)^{-1}).
 \]
It follows that
\[
 P(X,Y,Z)P(W,X,Y)P(Z,W,X)P(Y,Z,W)=1.
 \]
Cyclic reordering gives \eqref{c6hmerge:fourfactor-identity}.
The injective index-two Schreier substitution proves it as an
identity in the abstract rank-three free profinite group, with
\(Z=(WXY)^{-1}\).  Every further profinite specialization is
therefore legitimate.
\end{proof}

The preceding two lemmas give a direct positive-convention
derivation of the rank-three relations corresponding to
Furusho \cite[Lemmas~4.1--4.2, pp.~105--106]{C5AFurusho2003}.  Their proof here does not
identify his original Ihara word with the canonical word.
In particular it recomputes the normalization and all signs from
\eqref{c6hmerge:IV}.

\subsection{The normalized word before specialization}
\label{sec:aq-normalized-GF1}

\begin{proposition}[The normalized harmonic word and branch factorization]
\label{prop:c6hmerge-normalized}
\label{prop:aq-normalized-GF1-from-dyadic}
For \(g\in N\), express \(f=f_g\) uniquely in the index-two
Schreier basis by
\[
        f(X,Y)=\mathcal F(XYX^{-1},X^2,Y).
\]
Then, in the free profinite group on \(A,B\),
\begin{equation}\label{eq:c6hmerge-normalized-free}
                  \beta_g(A,B)=\mathcal F(B,1,A),
\end{equation}
and in the full signed braid group
\begin{equation}\label{eq:c6hmerge-normalized-signed}
             \beta_g(u^2,v^2)^{-1}=f_g(u^2,uvu).
\end{equation}
Equivalently, writing \(f^+=\mathcal F=F_g\) on this subgroup and
putting
\[
                    h(A,B)=f^+(A,1,B),
\]
one has the complete branch identity
\begin{equation}\label{eq:c6hmerge-branch-factorization}
       f_g(A,B)=h(A,B)h(B,A)^{-1}
                       \quad\text{in }\widehat F(A,B).
\end{equation}
The symbol \(f^+\) here is this normalized canonical word on \(N\);
it does not identify an untransformed original Ihara word with
the canonical NS word.
\end{proposition}
\sourcecredit{The component results used here are Lemma~\ref{c6hmerge:involution}, Lemma~\ref{c6hmerge:fourfactor}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-6}
\proofanchor{prop:aq-normalized-GF1-from-dyadic:proof}
For \(g\in N\), the coordinate \(r\) is zero, so the preceding
normalization has \(P=F_g=\mathcal F\).  The distribution identity,
Lemma~\ref{c6hmerge:involution}, and Lemma~\ref{c6hmerge:fourfactor},
whose complete derivations were printed above, give
\[
 \mathcal F(1,A,B)=f(A,B),
\]
\[
 \mathcal F(W,X,Y)
 \mathcal F(X^{-1}W^{-1}Y^{-1},Y,X)=1,
\]
\[
 \mathcal F(W,X,Y)\mathcal F(Z,W,X)
 \mathcal F(Y,Z,W)\mathcal F(X,Y,Z)=1
                 \quad(WXYZ=1).
\]
These identities have
been derived in the positive convention from the stipulated full IV,
the ordinary GT relations and Enriquez's full distribution theorem.
No arbitrary-level arithmetic Anderson identity is being assumed on
full \(G\).

Put \(Z=(AB)^{-1}\).  The four-cycle at \((W,X,Y)=(A,1,B)\)
is
\[
 \mathcal F(A,1,B)\mathcal F(Z,A,1)
 \mathcal F(B,Z,A)\mathcal F(1,B,Z)=1.
\]
The two relevant dihedral substitutions and distribution give
\[
 \mathcal F(Z,A,1)=\mathcal F(B,1,A)^{-1},
\]
\[
 \mathcal F(B,Z,A)=\mathcal F(1,A,Z)^{-1}
                 =f(A,Z)^{-1}=f(Z,A).
\]
The defining three-cycle is \(f(A,B)f(Z,A)f(B,Z)=1\).
Right cancellation of the same ordered two factors gives
\[
 f(A,B)=\mathcal F(A,1,B)\mathcal F(B,1,A)^{-1}.
\]
The full-group uniqueness proved above identifies the frame,
yielding \eqref{eq:c6hmerge-normalized-free}.  With
\(h(A,B)=\mathcal F(A,1,B)\), the same displayed factorization is
exactly \eqref{eq:c6hmerge-branch-factorization}; thus no additional
argument or independently chosen branch word is being suppressed.

Distribution shows that the second and third exponent sums of
\(\mathcal F\) vanish; the commutator condition on \(f\) then
also makes its first exponent sum vanish.  In particular
\(e_2(\mathcal F)=0\).
For every profinite word \(P\) and every central element \(c\),
the universal property gives the exact identity
\[
              P(b,c,a)=P(b,1,a)c^{e_2(P)}.
\]
Both sides are continuous homomorphisms in \(P\) with the same
values on the three free generators.
Now \(s u^2s^{-1}=v^2\) and \(s^2=c\), so
\[
 f(s,u^2)=\mathcal F(v^2,c,u^2)
        =\mathcal F(v^2,1,u^2)=\beta_g(u^2,v^2).
\]
The two-cycle supplies the inverse and proves the signed assertion.
\end{proof}

\subsection{\texorpdfstring{First full-\(M\) method: the direct normalized word}{First full-M method: the direct normalized word}}

\begin{proposition}\label{c6hmerge:beta-general}
For every \(g\in M\), with \(r=\rho_2(g)\),
\begin{equation}
 \beta_g(A,B)=A^{-2r}F_g(B,1,A)=P_g(B,1,A).
 \label{c6hmerge:beta-general-eq}
\end{equation}
Its abelian exponents in \(A,B\) are both \(-r\).
\end{proposition}
\sourcecredit{The component results used here are Lemma~\ref{lem:c6hmerge-swap}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-7}
Let \(b(A,B)=P(B,1,A)\).  In the four-factor relation use
\[
 W=B,\quad X=1,\quad Y=A,\quad Z=(BA)^{-1}.
 \]
The first two factors become
\[
 P(B,1,A)=b(A,B),\qquad
 P(Z,B,1)=P(A,1,B)^{-1}=b(B,A)^{-1}.
 \]
For the third factor the involution gives
\[
 P(A,Z,B)=P(1,B,Z)^{-1},
 \]
because \(Z^{-1}A^{-1}B^{-1}=1\).
By distribution \eqref{c6hmerge:P-distribution}, the product of the
third and fourth factors is
\[
 (Z^{-r}f(B,Z))^{-1}(Z^{-r}f(A,Z))
          =f(B,Z)^{-1}f(A,Z).
 \]
The ordinary three-cycle relation for \(BAZ=1\), together with
the two-cycle relation, identifies this last expression with
\(f(A,B)\).  Thus the four-factor relation says
\[
 b(A,B)b(B,A)^{-1}f(A,B)=1,
 \quad\text{or}\quad
 f(A,B)=b(B,A)b(A,B)^{-1}.
 \]
The actual frame satisfies the same defining equation
\eqref{eq:c6hmerge-frame}.  Lemma~\ref{lem:c6hmerge-swap}
therefore identifies \(b\) with the actual \(\beta_g\).
Finally \eqref{c6hmerge:F-exponents} gives
\[
 e_A(b)=-2r+r=-r,\qquad e_B(b)=-r.
 \]
\end{proof}

\begin{theorem}[Full harmonic primitive]
\label{thm:c6hmerge-primitive}
For every \(g\in M\),
\begin{equation}\label{eq:c6hmerge-signed}
 \beta_g(u^2,v^2)^{-1}
          =f_g(u^2,uvu)u^{4\rho_2(g)}
                 \quad\text{in }\widehat B_3.
\end{equation}
Its modular image is
\begin{equation}\label{eq:c6hmerge-modular}
 \beta_g^{-1}=f_g(x,s)x^{2\rho_2(g)}
             =f_g(x,s)(\tau^{-1})^{4\rho_2(g)},
 \qquad \tau=sr=u^{-1}.
\end{equation}
\end{theorem}
\sourcecredit{The component results used here are Proposition~\ref{c6hmerge:beta-general}, with their source credits.}

\begin{proof}[First proof: direct full-\(M\) rank-three method]
\proofanchor{sec:c6hmerge-main:proof-8}
Fix \(g\in M\), and write \(r=\rho_2(g)\) and \(F=F_g\).
Put \(A=u^2,\ B=v^2,\ s=uvu,\ z=s^2=(uv)^3\).
The braid relation gives \(sAs^{-1}=B\).
The rank-three word has exactly zero middle exponent
\(e_X(F)=0\), so central erasure gives the equality in the full
signed braid group
\[
 f(s,A)=F(sAs^{-1},s^2,A)
       =F(B,z,A)=F(B,1,A).
 \]
Apply the two-cycle relation and
Proposition \ref{c6hmerge:beta-general}:
\[
 \beta_g(A,B)^{-1}
 =F(B,1,A)^{-1}A^{2r}
 =f(A,s)A^{2r}
 =f(u^2,uvu)u^{4r}.
 \]
This calculation constructs the equality in \(\widehat B_3\) directly.
It is not a lift of a quotient equality with an undetermined
central factor.  In particular it fixes the full signed lift.
On \(N\), \(r=0\), recovering the normalized specialization.
In the modular quotient, \(x=u^2\) and \(\tau=u^{-1}\),
so \(x=(\tau^{-1})^2\); the two displayed modular forms follow.
\end{proof}

\subsection{\texorpdfstring{Second full-\(M\) method: arithmetic calibration and two cocycles}{Second full-M method: arithmetic calibration and two cocycles}}

\begin{lemma}[The arithmetic calibration has the required marking]
\label{lem:c6hmerge-arithmetic}
For \(h\in H\cap M\),
\[
       \beta_h(u^2,v^2)^{-1}
         =f_h(u^2,uvu)u^{4\rho_2(h)}.
\]
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[pp.~41--42]{C6ALochakNakamuraSchneps2004}.
The component results used here are Lemma~\ref{lem:c6hmerge-swap}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-9}
Lochak, Nakamura and Schneps state the harmonic equation
\((\mathrm{GF}_1)\) with exactly this order of factors:
\[
 g^{\mathrm{LNS}}(\tau_1^2,\tau_2^2)
       =f(\tau_1^2,\tau_1\tau_2\tau_1)\tau_1^{4\rho_2}.
\]
Their Theorem~2 is explicitly an arithmetic statement
\cite[pp.~41--42]{C6ALochakNakamuraSchneps2004}.
It fixes positive real roots and
\(\sigma(a^{1/n})/a^{1/n}=\exp(2\pi i\rho_a(\sigma)/n)\).
Their Theorem~1 characterizes
\(f=\theta(g^{\mathrm{LNS}})^{-1}g^{\mathrm{LNS}}\).
Lemma~\ref{lem:c6hmerge-swap} therefore identifies
\(g^{\mathrm{LNS}}=\beta^{-1}\) in the entire free profinite group.

The paper uses its \(\tau\)-convention: its introductory
\(\Phi(Y)=f^{-1}Y^\lambda f\) and its positive generators match
the canonical NS marking.  The convention dictionary in its
\S7, pp.~71--73, explicitly relates this convention to the
opposite one by simultaneous generator inversion.  We use
\(\tau_1=u,\tau_2=v\), with no separate inversion of the Kummer
coordinate.  Thus the right power is \(+4\rho_2\).
The earlier published equation supplies this arithmetic
input directly.  It is used only on the actual subgroup
\(H\cap M\); its source does not assert it on all of \(G\).
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:c6hmerge-primitive}]
\proofanchor{sec:c6hmerge-main:proof-10}
First work in \(\Gamma\).  Write
\[
 C_g=\beta_g^{-1},\qquad D_g=f_g(x,s),\qquad
 \rho_g=\rho_2(g).
\]
The standard free action descends through the relation \(s^2=1\)
to an automorphism \(\Psi_g\) of \(R_0\):
\[
       \Psi_g(x)=x,\qquad \Psi_g(s)=D_g^{-1}sD_g.
\]
The normal closure of the square of the second free generator is
preserved, and \(g^{-1}\) supplies the inverse.  The GT word
cocycle gives
\begin{equation}\label{eq:c6hmerge-D-cocycle}
                       D_{gh}=D_g\Psi_g(D_h).
\end{equation}
The actual braid action satisfies
\(\Phi_g(s)=C_g^{-1}sC_g\).
Uniqueness of its pure conjugator gives the different cocycle
\begin{equation}\label{eq:c6hmerge-C-cocycle}
                       C_{gh}=C_g\Phi_g(C_h).
\end{equation}
These two cocycles must not be identified before comparing
their actions.

If \(C_g=D_gx^{2\rho_g}\), then comparison on the generators
\(x,s\) gives
\[
          \Phi_g|_{R_0}
                =\operatorname{Ad}(x^{-2\rho_g})\Psi_g.
\]
Consequently, if the proposed formula holds for \(g,h\),
\[
 \begin{aligned}
 C_{gh}
 &=D_gx^{2\rho_g}
   \bigl(x^{-2\rho_g}
     \Psi_g(D_hx^{2\rho_h})x^{2\rho_g}\bigr)\\
 &=D_g\Psi_g(D_h)x^{2(\rho_g+\rho_h)}
  =D_{gh}x^{2\rho_{gh}}.
 \end{aligned}
\]
We used that \(\Psi_g\) fixes \(x\) and that \(\rho_2\) is
additive on \(M\).  The right-hand position of the Kummer power
is essential to this cancellation.

Proposition~\ref{prop:c6hmerge-normalized} proves the assertion
on \(N\), and Lemma~\ref{lem:c6hmerge-arithmetic} proves it on
\(H\cap M\).  The already established arithmetic affine quotient
gives \(G=NH\)
(Theorem~\ref{thm:aq-arithmetic-affine-quotient}).
For \(g=nh\in M\) with \(n\in N\), one has \(\lambda(h)=1\);
hence \(M=N(H\cap M)\).  This is an exact product of closed
subgroups, not a density assertion.  The preceding cocycle
calculation proves \eqref{eq:c6hmerge-modular}.

Lift to \(\widehat B_3\).  The designated free lift of \(C_g\)
has pure abelianization \((\rho_g,\rho_g)\), hence braid exponent
\(4\rho_g\).  The other side has exponent
\[
        \deg f_g(u^2,uvu)+\deg u^{4\rho_g}
                         =0+4\rho_g.
\]
Its discrepancy is \(c^e\), and therefore \(6e=0\) in
\(\widehat{\mathbb Z}\).  Multiplication by six is injective,
so \(e=0\).  This proves the literal signed equality.
Reduction to a finite matrix group would not suffice to remove
this central discrepancy.
\end{proof}

\subsection{The full signed refinement}

\begin{proposition}[A second full-\(M\) word identity]
\label{prop:c6hmerge-refinement}
For \(g\in M\) and \(\rho=\rho_2(g)\),
\begin{equation}\label{eq:c6hmerge-refined-braid}
 f_g(u,v^2)=v^{4\rho}f_g(u^2,v^2)u^{2\rho}(uv^2)^{-2\rho}
                  \quad\text{in }\widehat B_3.
\end{equation}
In \(\Gamma\), with \(a=\tau^{-1}=r^{-1}s\),
\begin{equation}\label{eq:c6hmerge-refined-modular}
                 f_g(a,r)=r^{-\rho}f_g(a^2,r)a^{2\rho}.
\end{equation}
\end{proposition}
\sourcecredit{The component results used here are Theorem~\ref{thm:c6hmerge-primitive}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-11}
We first retain the reflected three-cycle with its exact order.
For \(XYZ=1\), set \(A=f_g(X,Y)\), \(B=f_g(Y,Z)\),
and \(C=f_g(Z,X)\).  The three-cycle gives \(CBA=1\).
The element \(g(-1,1)\) has multiplier \(-1\) and the same word;
its three-cycle gives \(CZ^{-1}BY^{-1}AX^{-1}=1\).
Substituting \(A=B^{-1}C^{-1}\), then inverting and using the
two-cycle, gives
\begin{equation}\label{eq:c6hmerge-reflected}
 Xf_g(X,Z)^{-1}f_g(Y,Z)
 Yf_g(Y,Z)^{-1}Zf_g(X,Z)=1.
\end{equation}

In the free group on \(a,b\), put \(d=ab\) and
\[
 F_1=f_g(a,b),\qquad E=f_g(b,d^{-1}),\qquad
 H_1=f_g(a,d^{-1}).
\]
The ordinary three-cycle says \(H_1=EF_1\).
Substitution in \eqref{eq:c6hmerge-reflected} gives
\begin{equation}\label{eq:c6hmerge-cycle-transport}
                       F_1aF_1^{-1}b=E^{-1}dE.
\end{equation}
Thus the standard action fixing \(a\) and sending
\(b\) to \(F_1^{-1}bF_1\) preserves the normal closure of
\(d^2\); its inverse does also.  After imposing \(d^2=1\),
conjugation of this action by \(F_1\) fixes \(b\) and sends
\(d\) to \(f_g(b,d)^{-1}df_g(b,d)\).

Now take \(a=u\), \(b=v^2\), \(d=uv^2\), and
\(f_0=f_g(u^2,v^2)\) in \(\Gamma\).
The signed braid relation gives \((uv^2)^2=c\), so \(d^2=1\).
Conjugation by \(r\) identifies the actual subgroups
\[
 j:R_0\xrightarrow{\sim}T_0=\langle a,b\rangle,\qquad
                 j(x)=b,\quad j(s)=d.
\]
Indeed \(rxr^{-1}=v^2\) and \(rsr^{-1}=uv^2\), already
as signed braid identities.  Hence
\[
 T_0=\langle b,d\mid d^2=1\rangle^\wedge
    =\langle a,d\mid d^2=1\rangle^\wedge,
 \qquad a=db^{-1},\quad b=a^{-1}d.
\]

The frame equation gives \(\Phi_g(s)=sf_0\).
Since \(r=sa^{-1}\) and \(\Phi_g(a)=a\),
\[
                 \Phi_g(r)r^{-1}=sf_0s^{-1}=f_0^{-1}.
\]
Transporting the action from Theorem~\ref{thm:c6hmerge-primitive}
through \(j\) therefore gives
\[
 \Phi_g|_{T_0}=\operatorname{Ad}(f_0^{-1}b^{-2\rho})\Psi_g^T,
 \qquad
 \Psi_g^T(b)=b,\quad
 \Psi_g^T(d)=f_g(b,d)^{-1}df_g(b,d).
\]
By \eqref{eq:c6hmerge-cycle-transport}, \(\Psi_g^T\) is also
the standard action on \(a,b\), conjugated by \(F_1=f_g(a,b)\).
Both underlying actions fix \(a\), so
\[
 F_1aF_1^{-1}=(b^{2\rho}f_0)a(b^{2\rho}f_0)^{-1}.
\]
The full free-factor centralizer theorem in
\(T_0=\langle a\rangle\amalg C_2\) gives a unique
\(k\in\widehat{\mathbb Z}\) with
\[
                    F_1^{-1}b^{2\rho}f_0=a^k.
\]
The character \(a\mapsto1,d\mapsto0\) sends \(b\) to \(-1\)
and both commutator words \(F_1,f_0\) to zero.  Thus
\(k=-2\rho\), and
\begin{equation}\label{eq:c6hmerge-refined-quotient}
                 f_g(a,b)=b^{2\rho}f_g(a^2,b)a^{2\rho}.
\end{equation}

The subgroup \(\langle u,v^2\rangle\) of \(\widehat B_3\)
contains \(c=(uv^2)^2\); its map to \(T_0\) has exactly the
central kernel.  The last factor in
\eqref{eq:c6hmerge-refined-braid} is \(c^{-\rho}\).
It is trivial in \(T_0\), and makes the braid exponent of the
right-hand side
\[
                         4\rho+2\rho-6\rho=0.
\]
The left side has exponent zero.  Once again the remaining
central discrepancy has \(6e=0\), proving the signed refinement.

Finally the homomorphism
\[
 T_0=\langle a,b\mid(ab)^2=1\rangle^\wedge
 \longrightarrow\Gamma,\qquad a\longmapsto a,\quad b\longmapsto r
\]
is well defined because \(ar=r^{-1}sr\) has order two.
It is onto, and sends \eqref{eq:c6hmerge-refined-quotient} to
\(f_g(a,r)=r^{2\rho}f_g(a^2,r)a^{2\rho}\).
Since \(r^3=1\), \(r^{2\rho}=r^{-\rho}\), as asserted.
\end{proof}

\subsection{An additional sixteen-point proof of the existing integral marking}

Put
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The representation \(\widetilde q\) sends \(u,v\) to \(U,L\),
and \(q\) is its restriction to \(F\).
On \(N\) the normalized integral intertwiner is \(D_g=I\);
hence the corrected harmonic frame is \(W_g=q(\beta_g)^{-1}\).
This is the actual signed frame, not a local projective lift.
Write \(R_g\) for the integral Alexander coefficient in the
canonical NS marking, so that
\[
 B_g^{\mathrm{ad}}(X,Y)
          =1+(X-1)(Y-1)R_g(X,Y).
\]
All finite-character evaluations below are the continuous maps from the adelic Alexander algebra, including its split
coefficient factors.

\paragraph{The result being proved again.}
Theorem~\ref{thm:aq-harmonic-integral-marking} already states and
proves, through its six-point construction, that one fixed integral
identification of quadratic orders gives
\[
                    W_g=B_g^{\rm ad}(i,-1)\qquad(g\in N)
\]
simultaneously at every coefficient prime, and that the opposite
identification conjugates all values simultaneously.  The complete
six-point proof remains in that theorem's existing chapter.  The
following is a distinct additional proof of that same theorem,
using the full sixteen-point construction.  Its conclusion is the same integral marking theorem.

\paragraph{The sixteen labeled points and the fixed quartic.} The second method uses the mixed genus-one action, its point-pushing action, and its forgetting compatibility.
Their constructions are those of the mixed action and the finite
subgroups in the integral cubic comparison.  The
following argument gives their new use in full; it does not
assume that every geometric map automatically commutes with GT.

Let
\[
 \Gamma_{1,2}=B_4/\langle(abc)^4\rangle,\qquad
 \operatorname{forg}(a,b,c)=(u,v,u)\in\Gamma_{1,1}
                       \simeq\mathrm{SL}_2(\mathbb Z),
\]
and let \(K=\ker(\operatorname{forg})\), the fundamental group
of a once-punctured torus.  The integral homology actions of
\(a,c,b\) on \(K^{\mathrm{ab}}\) are \(U,U,L\).
Define the discrete subgroup
\[
             G_4=\operatorname{forg}^{-1}(\langle uvu\rangle).
\]
Here \(uvu\) has order four in the signed group \(\Gamma_{1,1}\).

In the following cover statement, \(R_0\) and \(G_4\) denote the
discrete orbifold groups; a hat denotes their full profinite completion.
The generator names agree with their completed versions above.

\begin{lemma}[The fixed quartic-cover inclusion]
\label{lem:c6hmerge-quartic-cover}
There is a fixed index-two injection
\[
          \varphi_4:R_0=C_2*\mathbb Z\longrightarrow G_4=C_4*C_2
\]
which retains the full profinite topologies.
Its rotation character is \(x\mapsto i,s\mapsto-1\), or the
single simultaneous conjugate of this character.
The kernel is a twice-punctured torus group; its compact homology
maps to \(K^{\mathrm{ab}}\) as an index-two integral square lattice.
For \(g\in N\), set
\[
 \widetilde\beta_g=\beta_g(a^2,b^2),\qquad
 \Psi_{4,g}=\operatorname{Ad}(\widetilde\beta_g^{-1})\mathcal A_g .
\]
There exists \(h_g\in\widehat G_4\) such that
\begin{equation}\label{eq:c6hmerge-quartic-equivariance}
 \Psi_{4,g}\varphi_4
      =\operatorname{Ad}(h_g)\varphi_4\Phi_g|_{\widehat R_0}.
\end{equation}
The injection and its integral Gaussian embedding are independent
of \(g\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~A(i),(iii), p.~3; Theorem~6.2,
pp.~16--17]{IVBZFinite2024};
\citet[\S IV, pp.~254--257]{C5AKerckhoff1983};
\citet[\S5, Theorem~1; \S8, Theorem~6,
author pp.~14--15 and 22]{C5AGardinerHu2009};
\citet[Theorem~1, p.~424]{C5ABirmanHilden1973};
\citet[Introduction, Theorem (i)--(ii),
author p.~3]{C5AAsada2001};
\citet[Theorem~6.2(iii)]{IVBZFinite2024};
\citet[Definition~2.7 and Corollary~2.8(i),
author pp.~31--32]{C5AHoshiMinamideMochizuki2022}.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-12}
\emph{The discrete marked cover.}
On \(\mathbb T=\mathbb R^2/\mathbb Z^2\), label all sixteen
points of \(\mathbb T[4]\), and choose a nonzero
\(t_0\in\mathbb T[2]\).
The quotient by \(\iota=-1\) is a sphere with ten labels:
four branch points \(b_0,b_1,b_2,b_3\), and six nonbranch pairs.
Retain \(b_0\), the images of the two nonzero two-torsion points
other than \(t_0\), and the two pairs satisfying \(2t=t_0\).
Take the double cover branched at the latter four points and
mark the two preimages of \(b_0\) individually.

Write the elliptic curve with its chosen point as
\[
               E:\ y^2=x(x^2+Ax+B),\qquad t_0=(0,0),
               \qquad B(A^2-4B)\ne0.
\]
The tangent-and-chord formula gives
\[
 x(2P)=\frac{(x(P)^2-B)^2}
              {4x(P)(x(P)^2+Ax(P)+B)}.
\]
Thus the non-two-torsion halves of \(t_0\) have abscissae
\(\pm\sqrt B\); the other two-torsion abscissae are the roots
of \(x^2+Ax+B\).  The new cover is exactly
\[
        E':\ z^2=(x^2+Ax+B)(x^2-B)=x^4+Ax^3-ABx-B^2 .
\]
The explicit transformation
\[
 X=2z+2x^2+Ax,\qquad
 Y=2Xx-\frac{A^2}{2}x+\frac A2X-AB
\]
gives
\begin{equation}\label{eq:c6hmerge-quartic}
 Y^2=X^3-B(A^2-4B)X,\qquad
 P=\left(\frac{A^2}{4},\frac{A(8B-A^2)}8\right).
\end{equation}
The infinity with \(z/x^2=+1\) is the origin; the other is \(P\).
Expansion on the negative branch gives
\[
 z=-x^2-\frac A2x+\frac{A^2}{8}
       +\frac{AB/2-A^3/16}{x}+O(x^{-2}),
\]
which verifies both coordinates and the sign of \(P\).
The changes preserving the chosen two-torsion point scale
\(x,y,z\) by \(c^2,c^3,c^4\), so this ordering is global.

The order-four quotient of \(E_4:y^2=x^3-x\) has coordinate
\(w=x^2\), orbifold orders four at zero and two at one, and
a puncture at infinity.  With \(t=A^2/B\), the marked point
in \eqref{eq:c6hmerge-quartic} gives
\[
                          w=\frac{t^2}{16(t-4)}.
\]
Its two ramification points are \(t=0,8\), over \(w=0,1\);
its poles \(t=4,\infty\) are simple.
The source therefore has one order-two point and two cusps;
the target has orders four and two and one cusp.
Their orbifold groups are \(C_2*\mathbb Z\) and \(C_4*C_2\).
Choose the fixed conjugate whose width-two modular cusp at
\(t=\infty\) is \(x=u^2\), and whose order-two point is \(s\).
The rotations are \(i,-1\), or their simultaneous conjugates.
After filling the corresponding punctures, the induced cover
of square tori is unramified of degree two.  This proves the
integral lattice index, not just a rational vector-space comparison.

\emph{Full profinite topology.}
The point-pushing kernel \(K\) has the full induced topology.
It has index four in \(G_4\), and the quotient \(G_4/K\)
is detected injectively by signed reduction modulo four.
Given a finite-index subgroup of \(G_4\), first choose an
ambient open subgroup whose intersection with \(K\) is contained
in it, then intersect with this congruence kernel.
The resulting intersection with \(G_4\) is contained in the
prescribed subgroup.  This proves the assertion for \(G_4\),
and hence for its index-two subgroup \(R_0\).

\emph{Translation marking and its orientation.}
Let \(\alpha\) be the actual mixed action of \(g\) on the
sixteen-point torus.  The translation subgroup
\(A_4=\mathbb T[4]\simeq(\mathbb Z/4)^2\) is a finite two-group.
The finite-subgroup theorem
\cite[Theorem~A(i),(iii), p.~3; Theorem~6.2,
pp.~16--17]{IVBZFinite2024}
applies in the inverse image of its permutation group.
It conjugates \(\alpha(A_4)\) to a discrete finite subgroup;
its conjugator can be made pure by a discrete translation.
The normalized closed-torus homology action is the identity,
because \(g\in N\) has \(D_g=I\).
Punctured Nielsen realization
\cite[\S IV, pp.~254--257]{C5AKerckhoff1983}
therefore realizes the resulting finite subgroup by translations
of another torus, simply transitively on the labeled points.

An identification of the labeled translation groups is in
\(\mathrm{GL}_2(\mathbb Z/4)\).  It lifts to
\(\mathrm{GL}_2(\mathbb Z)\), since determinant-one matrices lift
and a reflection represents the other determinant class.
At this point its orientation \(\varepsilon\) might be \(-1\);
it must be checked, not chosen separately afterwards.
Add a seventeenth point and use the compatible point-pushing action.  It gives an automorphism \(\eta\) of
\(\widehat\Pi=\widehat{\pi_1(\mathbb T\setminus\mathbb T[4])}\).
Write the pure profinite correction and discrete marking as
\(e,r\), so that
\(\alpha(a)=er a r^{-1}e^{-1}\) for \(a\in A_4\).
The outer class of \(\eta^{-1}er\) centralizes the deck action
and sends a positive boundary loop to its \(\varepsilon\)-th
power up to conjugacy.

The quotient once-punctured torus has free group \(F_0\) of
rank two, and
\(\widehat\Pi=\ker(\widehat F_0\to(\mathbb Z/4)^2)\).
Conjugation identifies \(\widehat F_0\) with the full inverse
image of the deck group in \(\operatorname{Aut}(\widehat\Pi)\):
the kernel is \(\operatorname{Inn}(\widehat\Pi)\), and the
centralizer of this open nonabelian free subgroup is trivial.
Conjugation by a representative of \(\eta^{-1}er\) consequently
induces \(\Theta\in\operatorname{Aut}(\widehat F_0)\), acting
trivially on \((\mathbb Z/4)^2\).
The degree-two commutator quotient of \(F_0\) gives
\(\det(\Theta^{\mathrm{ab}})=\varepsilon\).
Its identity reduction modulo four forces \(\varepsilon=1\).
Thus the corrected action \(\alpha'\) fixes \(A_4\) pointwise
with an orientation-preserving labeled marking.

\emph{The quotient sphere and the original GT parameter.}
The discrete normalizer of \(A_4\) is
\(A_4\rtimes\mathrm{SL}_2(\mathbb Z)\); its origin stabilizer
is \(N_0=\mathrm{SL}_2(\mathbb Z)\).
The full normalizer theorem and forgetting compatibility give
\[
             \alpha'|_{\widehat N_0}
                        =\operatorname{Ad}(c_2)\Phi_g .
\]
Both actions induce the identity automorphism of the quotient
\(\mathrm{SL}_2(\mathbb Z/4)\).
Hence \(c_2\bmod2\) centralizes
\(\mathrm{SL}_2(\mathbb F_2)\), whose center is trivial.
In particular \(c_2\) fixes \(t_0\).
The central involution of \(N_0\) is fixed.

Its discrete centralizer, fixing the origin, modulo that
involution is the mixed ten-point sphere group with permutation
subgroup \(\mathfrak S_3\times\mathfrak S_6\).
Here is the precise descent input.  With a conformal structure
making the involution conformal, uniqueness of the extremal
representative makes a centralizing class commute with it
\cite[\S5, Theorem~1; \S8, Theorem~6,
author pp.~14--15 and 22]{C5AGardinerHu2009}.
The double-cover monodromy is one on the four branch punctures
and zero on the six others, so every permitted sphere class
lifts, with two lifts differing by the involution.
The punctured unbranched fiber-isotopy theorem makes descent
independent of representatives
\cite[Theorem~1, p.~424]{C5ABirmanHilden1973}.
This is one of the assertions explicitly left unchanged by
the author erratum \cite{C5ABirmanHildenErratum}.

For completeness, the full topology here is also required.
Asada's genus-zero faithfulness
\cite[Introduction, Theorem (i)--(ii),
author p.~3]{C5AAsada2001}
gives it for the pure downstairs group, and peripheral classes
detect the mixed permutation quotient.
The upstairs and downstairs punctured surface groups are an
open pair of nonabelian free groups.  An automorphism trivial
on the open subgroup is trivial: its discrepancy on any
element centralizes that subgroup.
Thus restriction is faithful modulo the deck group; the deck
involution is itself seen on the twelve nonfixed labels.
The completed discrete centralizer embeds in the ambient
completion, and the centralizer theorem
\cite[Theorem~6.2(iii)]{IVBZFinite2024}
identifies it with the entire profinite centralizer.

We therefore obtain an automorphism \(\delta_{10}\) of the
mixed sphere group. On its pure group the full genus-zero rigidity theorem gives
\[
            [\delta_{10}]=(g',\sigma)
               \in\widehat{\mathrm{GT}}\times\mathfrak S_{10}
\]
\cite[Definition~2.7 and Corollary~2.8(i),
author pp.~31--32]{C5AHoshiMinamideMochizuki2022}.
The correction was pure, so its action on
\(\mathfrak S_3\times\mathfrak S_6\) is the identity.
The centralizer of this permutation subgroup in
\(\mathfrak S_{10}\) is trivial: its orbits have distinct
sizes \(1,3,6\), and the two symmetric groups have trivial
centers.  Thus \(\sigma=1\).
Retain the four branch points and the sphere image of one
nonbranch pair.
The resulting five-point quotient is the two-point genus-one construction, whose outer parameter is the original
\(g\).  Faithfulness of the GT factor on the pure five-point
group implies \(g'=g\).
Every labeled forgetting used in the quartic construction
now has the standard action of this same \(g\), up to a pure
inner automorphism.  Equality extends to the mixed group by
the trivial centralizer of its open pure group.

\emph{The actual intertwining element.}
Restrict to the stabilizer of \(t_0\) and apply the fixed
five-point quartic construction.
Write its target action as
\(\delta_5=\operatorname{Ad}(c_3)\mathcal A_g\), with \(c_3\)
pure, and let \(\bar c_2\in\widehat R_0\) be the image of
\(c_2\) after quotient by the central involution.
Then
\[
 \delta_5\varphi_4
   =\operatorname{Ad}(\varphi_4(\bar c_2))
                         \varphi_4\Phi_g|_{R_0}.
\]
The element
\[
           h_g=\widetilde\beta_g^{-1}c_3^{-1}
                                      \varphi_4(\bar c_2)
\]
gives \eqref{eq:c6hmerge-quartic-equivariance}.
It remains to put this particular element in \(G_4\).
The normalized word theorem makes the source action
\(x\mapsto x,\ s\mapsto f_g(x,s)^{-1}sf_g(x,s)\);
it preserves the rotation character.
The corrected target action fixes \(uvu\).
Projection of the intertwining identity consequently makes
\(\operatorname{forg}(h_g)\) centralize that rotation.
Its image in \(C_2\amalg C_3\) lies in the order-two factor
by the full profinite factor-centralizer theorem.
Lifting its central order-two kernel puts it in
\(\langle uvu\rangle\), as required.
\end{proof}

\begin{proof}[Additional sixteen-point proof of Theorem~\ref{thm:aq-harmonic-integral-marking}]
\proofanchor{sec:c6hmerge-main:proof-13}
First compute the uncorrected action \(\mathcal A_g\) on
\(\widehat K^{\mathrm{ab}}\) integrally.
It commutes with \(U,L\), since \(D_g=I\); a matrix commuting
with these two integral unipotents is scalar at every prime.
The braid formula
\[
 \mathcal A_g(c)=P_g^{-1}cP_g,\qquad
 P_g=f_g(ba^2b,c^2)
\]
fixes the primitive homology class \(ca^{-1}\).
Indeed its two arguments commute after forgetting, so
\(P_g\in\widehat K\), and both commute with \(a\), because
\(ba^2b=(ab)^3a^{-2}\) and \(ac=ca\).
Thus
\(\mathcal A_g(ca^{-1})=P_g^{-1}(ca^{-1})P_g\).
The scalar is one, and the corrected target action is
exactly \(q(\beta_g)^{-1}=W_g\).

On the source, filling the two punctures imposes
\(x^4=(xs)^4=1\) on \(C_2*\mathbb Z\).
The actual peripheral action preserves these normal closures.
In the resulting Euclidean group write
\[
 x=(a,i),\qquad s=(b,-1),\qquad
 [x,s]=(c_0,1),\qquad c_0=2a+(i-1)b .
\]
The commutator convention is \(xyx^{-1}y^{-1}\).
The nonzero vector \(c_0\) spans a finite-index Gaussian ideal.
Alexander evaluation gives
\(f_g(x,s)=(R_g(i,-1)c_0,1)\).
Let \(\nu\) be the scalar of the induced translation action.
In the rational quadratic algebra its crossed translation
part is a change of origin by a vector \(d\), because \(1-i\)
is invertible there.  The image of \(x\), and the conjugation
of \(s\) by the displayed translation, give
\[
 (\nu-1)a=(i-1)d,\qquad
 (\nu-1)b+2d=-2R_g(i,-1)c_0 .
\]
Multiplying the first equation by two and the second by
\(i-1\) and eliminating \(d\) yields
\[
 (\nu-1)c_0=-2(i-1)R_g(i,-1)c_0 .
\]
The globally nonzero Gaussian lattice vector \(c_0\) is
invertible in each rational quadratic algebra, including
both split factors; therefore
\[
                \nu=1-2(i-1)R_g(i,-1)
                   =B_g^{\mathrm{ad}}(i,-1).
\]
Both sides are integral.  The embeddings of the integral
components into their rational algebras are injective, so
this equality holds integrally at every coefficient prime.

The fixed index-two lattice inclusion in
Lemma~\ref{lem:c6hmerge-quartic-cover} intertwines rotations
through one Gaussian embedding \(\jmath\).
The extra inner automorphism \(h_g\) acts on \(K^{\mathrm{ab}}\)
as a rotation \(S^j\), with one \(j\in\mathbb Z/4\), diagonally
at all primes.  Hence its intertwining identity gives
\[
                  W_g=S^j\jmath(\nu).
\]
The possible index two has not been inverted to identify
integral lattices: equality on the fixed finite-index lattice
implies equality of the integral endomorphisms, since the
ambient completed lattice has no integer torsion.

The known dyadic normalization gives \(W_g\equiv I\pmod4\).
For the other factor, let \(c_g=R_g(1,1)\) be the class-two
commutator coefficient.  In the free class-two quotient write
\(z=(xy)^{-1}\).  Each of \([x,y]\), \([z,x]\), and \([y,z]\)
has the same degree-two commutator class: this follows from the
determinants of their abelian exponent pairs.  The multiplier-one
three-cycle therefore gives \(3c_g=0\).  Multiplication by three is
injective on \(\widehat{\mathbb Z}\), so \(R_g(1,1)=0\).
At two put \(\pi=i-1\).  Since \(i-1\in(\pi)\) and
\(-1-1\in(\pi^2)\), continuity of the completed-variable
evaluation implies \(R_g(i,-1)\in\pi\mathbb Z_2[i]\).
Thus
\[
                  \nu-1=-2(i-1)R_g(i,-1)
                         \in(\pi^4)=(4).
\]
The matrix \(S\) has order four modulo four.  The preceding
identity consequently forces \(j=0\).
The embedding \(\jmath\) came from the single discrete marked
cover, independently of \(g\), and proves the theorem.
\end{proof}

\begin{corollary}[The harmonic word and its integral scalar]
\label{cor:c6hmerge-main}
On the full subgroup \(M\),
\[
       \beta_g(u^2,v^2)^{-1}
                       =f_g(u^2,uvu)u^{4\rho_2(g)}.
\]
On \(N=\ker(\lambda,\rho_2)\), in one fixed integral Gaussian
identification at every coefficient prime,
\[
                         W_g=B_g^{\mathrm{ad}}(i,-1).
\]
The opposite identification conjugates every value simultaneously.
\end{corollary}
\sourcecredit{The component results used here are Theorem~\ref{thm:c6hmerge-primitive}, Theorem~\ref{thm:aq-harmonic-integral-marking}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-14}
These are Theorems~\ref{thm:c6hmerge-primitive}
and~\ref{thm:aq-harmonic-integral-marking}, with their stated domains.
\end{proof}

\subsection{The complete normalized harmonic comparison}

\begin{theorem}[The harmonic word and its global finite consequence]
\label{thm:c6hmerge-harmonic-dyadic}
For every \(g=(1,f_g)\in G\) with \(\rho_2(g)=0\),
\[
 \beta_g(u^2,v^2)^{-1}=f_g(u^2,uvu)
                     \quad\text{in }\widehat B_3.
\]
On \(D\), the harmonic finite sign satisfies \(w_3=\eta\).
The uniquely normalized relative harmonic character is zero on \(G\),
and the global relative characters satisfy
\[
                  \epsilon_h=0,\qquad \chi_3=\epsilon_c.
\]
More precisely, for every \(g=dh\), \(d\in D\), \(h\in H\),
\[
                  \chi_3(g)=\epsilon_c(g)=\tau_3(d)+\eta(d).
\]
This is the global meaning of the shorthand
\(\chi_3=\epsilon_c=\tau_3+\eta\); the last two finite signs are
evaluated on \(D\), and the displayed value is independent of the
decomposition.
\end{theorem}
\sourcecredit{The component results used here are Proposition~\ref{prop:c6hmerge-normalized}, Lemma~\ref{lem:aq-common-finite-sign}, Proposition~\ref{prop:aq-two-finite-defects}, Corollary~\ref{cor:aq-harmonic-finite-arithmetic-calibration}, Proposition~\ref{prop:aq-harmonic-finite-global}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-15}
The hypothesis is exactly \(g\in N\).
Proposition~\ref{prop:c6hmerge-normalized} proves the first
identity in the full signed profinite braid group.  Its proof first
identifies the universal free word
\(\beta_g(a,b)=F_g(b,1,a)\).  Under the braid specialization the second
Schreier argument is the central element \((uvu)^2=(uv)^3\); its
exponent sum is zero.  Thus the identity has no omitted central power.

For \(d\in D\), Lemma~\ref{lem:aq-common-finite-sign} defines
\(\eta(d)\) by
\[
                         f_d(U,S)=(-I)^{\eta(d)}
                         \quad\text{over }\mathbb F_3.
\]
Reduction of the signed word gives
\(W_{d,3}\bmod3=f_d(U^2,S)\).
Set \(J=\operatorname{diag}(1,-1)\).  Over the integers,
\(JUJ^{-1}=U^{-1}\) and \(JSJ^{-1}=-S\); modulo three,
\(U^{-1}=U^2\).  Thus the two identities used below are signed
matrix identities over \(\mathbb F_3\).  The second exponent
sum of the commutator word \(f_d\) is zero, so a central minus sign
in its second argument contributes no factor.  Therefore
\[
 \begin{split}
 W_{d,3}\bmod3
 &=f_d(U^2,S)=f_d(U^2,-S)\\
 &=Jf_d(U,S)J^{-1}=(-I)^{\eta(d)}.
 \end{split}
\]
This is \(w_3(d)=\eta(d)\), with the actual harmonic sign
\(W_{d,3}\bmod3=(-I)^{w_3(d)}\).

Use the definitions on \(D\):
\[
 e_h=w_3+\eta,\qquad e_c=\tau_3+\eta,\qquad
 x_3=w_3+\tau_3=e_h+e_c.
\]
Proposition~\ref{prop:aq-two-finite-defects} and the arithmetic
calibration in Corollary~\ref{cor:aq-harmonic-finite-arithmetic-calibration}
give continuous \(G\)-invariant homomorphisms which are zero on
\(D\cap H\).  These arithmetic restrictions use the published
arithmetic word identities only on \(H\); no such source identity is
being assumed on all \(G\).

For any one of these three characters define \(e(dh)=e_D(d)\).
If \(dh=d'h'\), then \((d')^{-1}d=h'h^{-1}\in D\cap H\), so the
definition is independent of the decomposition.  For multiplication,
\[
 (d_1h_1)(d_2h_2)=d_1(h_1d_2h_1^{-1})h_1h_2,
\]
and conjugation invariance proves additivity.  The continuous
multiplication map \(D\times H\to G\) is a compact surjection onto
a Hausdorff group, hence a quotient map.  The pullback
\((d,h)\mapsto e_D(d)\) is continuous; so is the descended character.
Its restrictions to \(D\) and \(H\) prove uniqueness because \(G=DH\).
These are precisely the extensions
\(\epsilon_h,\epsilon_c,\chi_3\) in
Proposition~\ref{prop:aq-harmonic-finite-global}.
Since \(e_h=0\), its extension is zero and
\(\chi_3=\epsilon_c\); the formula at \(dh\) follows from the same
construction.  This proves all clauses.
\end{proof}

\subsection{The integral harmonic value and every odd relative character}

\begin{theorem}[Integral harmonic residues and their relative extensions]
\label{thm:c6hmerge-harmonic-beta-residue}
There is a single integral identification of the harmonic quadratic
order with \(\widehat{\mathbb Z[i]}\), valid for every \(g\in N\)
and every coefficient prime, under which
\[
                              W_g=B_g^{\rm ad}(i,-1).
\]
Replacing the primitive fourth root by its inverse conjugates every
value simultaneously.  For each odd prime \(\ell\), define
\[
 (-1)^{\vartheta_{\ell,4}(g)}
   =\overline{B_{g,\ell}^{\rm ad}(i,-1)}
                          ^{\,(\ell-\chi_{-4}(\ell))/2}.
\]
Then \(\vartheta_{\ell,4}\in
X_2=H^1_{\rm cts}(N,\mathbb F_2)^G\), and
\[
 \Xi_{\ell,4}|_N
       =\vartheta_{\ell,4}+\rho_\ell^I/2\pmod2
\]
extends uniquely to a continuous quadratic character of \(G\) which
is zero on \(H\).  On \(D\), its vanishing is exactly the tame
harmonic square condition.  No vanishing or nonvanishing of these
characters on all \(G\) is asserted.
\end{theorem}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-harmonic-integral-marking}, Proposition~\ref{prop:aq-harmonic-two-geometric-lifts}, Theorem~\ref{thm:aq-all-odd-companion-equality}, with their source credits.}

\begin{proof}
\proofanchor{sec:c6hmerge-main:proof-16}
Theorem~\ref{thm:aq-harmonic-integral-marking} supplies one integral
algebra map \(\widehat{\mathbb Z}[S]\to\widehat{\mathbb Z}[i]\),
\(S\mapsto i\), carrying \(W_g\) to the displayed beta value for
all \(g\in N\).  It is integral at two as well as at odd primes;
the fixed change of lattice basis has determinant \(-1\).
The alternative embedding sends \(i\) to \(-i\) and conjugates
all components at once.  This proves the integral clauses.

The determinant of \(W_g\) is one, so its Gaussian scalar has norm
one.  For odd \(\ell\), the residue norm-one group is cyclic of
order \(n_\ell=\ell-\chi_{-4}(\ell)\).  In the split case it is
\(\{(z,z^{-1}):z\in\mathbb F_\ell^\times\}\); in the inert case
it is the norm kernel in \(\mathbb F_{\ell^2}^\times\).
Its \(n_\ell/2\)-th power takes values in \(\{1,-1\}\), and is
its quadratic square-class character.  On the multiplier-one group,
the beta crossed law is multiplicative, so this is a continuous
homomorphism \(\vartheta_{\ell,4}:N\to\mathbb F_2\).

For \(h\in G\), the semilinear beta law at an element of \(N\)
replaces \((i,-1)\) by \((i^{\lambda_h},-1)\).  The multiplier
is odd, so it either leaves the value unchanged or replaces it by
its quadratic conjugate.  On the norm-one group conjugation is
inversion, which has the same half-order sign.  Hence
\(\vartheta_{\ell,4}\) is \(G\)-invariant, proving membership
in \(X_2\).  This is the same actual geometric character as in
Proposition~\ref{prop:aq-harmonic-two-geometric-lifts}, because the
integral comparison identifies its compact-cover scalar with
\(W_g\) in the same marking.

Theorem~\ref{thm:aq-all-odd-companion-equality} establishes the
integral half-coordinate on \(M\), hence on \(N\).
Let \(r_\ell\) be its two-adic projection reduced modulo two.
The historical half \(\rho^I_{\ell,2}/2\) is its negative, which
has the same value in \(\mathbb F_2\).  The conjugation law for
the full Kummer coordinate multiplies its restriction to \(M\)
by the odd unit \(\lambda_{h,2}\); consequently \(r_\ell\) is
also \(G\)-invariant.  The arithmetic restriction proved in
Proposition~\ref{prop:aq-harmonic-two-geometric-lifts} is exactly
\[
                 \vartheta_{\ell,4}|_K=r_\ell|_K.
\]
Thus \(e_\ell=\vartheta_{\ell,4}+r_\ell\) is a continuous
invariant homomorphism on \(N\), zero on \(K=N\cap H\).

Define the extension by \(\Xi_{\ell,4}(nh)=e_\ell(n)\).
Two decompositions differ by an element of \(K\), proving
well-definedness.  Normality of \(N\) and invariance under \(H\)
give additivity by
\((n_1h_1)(n_2h_2)=n_1(h_1n_2h_1^{-1})h_1h_2\).
The compact surjection \(N\times H\to G\) is a quotient map,
so this extension is continuous.  Its restriction to \(H\) is
zero, and \(G=NH\) proves uniqueness.

For \(x\in D\), every rational-prime Kummer coordinate is zero,
so \(\Xi_{\ell,4}(x)=\vartheta_{\ell,4}(x)\).
The latter vanishes precisely when the displayed half-order power
is one, equivalently when the residue norm-one value is a square.
The principal reduction kernel is pro-\(\ell\), so squaring is
bijective there, giving the same integral norm-one square class.
Inverting the common marking preserves the test.  In the inert
case an ambient square test in \(\mathbb F_{\ell^2}^\times\)
would be a different test and would discard the character.
The argument establishes the character and its exact obstruction
interpretation; it supplies no global vanishing or nonvanishing.
\end{proof}

\space
\section{The complete cubic consequence and the remaining tame conditions}
\label{sec:c6cubic-conjunction}

The signed genus-zero comparison, the finite interchange, and the actual
CM division-field comparison have different roles.  Together they
prove the vanishing of the two relative cubic defects and settle the
exceptional eighth root of three.  The remaining joint compatibility
is an equivalence with explicit tame power tests.

\paragraph{The proof.}
The proof below combines word, arithmetic and class-field theorems
established earlier.  The deep component theorems are cited.

\subsection{Groups, fixed markings, and the actual comparison}

Throughout, put
\[
 G=\widehat{\mathrm{GT}},\qquad H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad
 D=M\cap\bigcap_{q\ {\rm prime}}\ker\rho_q.
\]
These are full integral profinite Kummer coordinates.
The historical convention is \(\rho_q^I=-\rho_q\), so its zero
kernels are unchanged.  The simultaneous arithmetic Kummer theorem,
Lemma~\ref{lem:aq-joint-rational-kummer},
gives \(G=DH\), and \(D\) is the kernel of the actual joint radical
quotient.  The crossed coordinate law
\[
 \rho_q(gh)=\rho_q(g)+\lambda_g\rho_q(h)
\]
shows directly that \(D\) is a closed normal subgroup.

The signed braid marking is fixed:
\begin{equation}\label{eq:c6cubic-fixed-matrices}
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 S=ULU=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad R=-UL.
\end{equation}
The pure conjugator \(A_g\) and its ordered braid arguments are those
of Theorem~\ref{thm:aq-normalized-cubic-word}.
The finite scalar comparison below uses that word without changing
its orientation.

Let \(\omega^2+\omega+1=0\),
\(O_3=\mathbb Z[\omega]\), \(O_4=\mathbb Z[i]\), and set
\[
 N_{j,\ell}
   =\{z\in(O_j\otimes\mathbb Z_\ell)^\times:z\bar z=1\},
 \qquad
 N_{j,2}(4)=N_{j,2}\cap(1+4(O_j\otimes\mathbb Z_2)),
\]
\[
 N_j(4)=N_{j,2}(4)\times\prod_{\ell\ne2}N_{j,\ell}
 \qquad(j=3,4).
\]
For a compact abelian group \(P\), \(P^r\) denotes the image of
the continuous power map; this image is compact and already closed.
The actual normalized frame values satisfy
\begin{equation}\label{eq:c6cubic-integral-markings}
 T_x=B_x^{\rm ad}(\omega,\omega)^{\varepsilon},\qquad
 W_x=B_x^{\rm ad}(i,-1)\qquad(x\in D),
 \qquad \varepsilon\in\{1,-1\}.
\end{equation}
Here \(\varepsilon\) is one fixed sign, independent of \(x\) and
of the coefficient prime.  There is no remaining diagonal root-of-unity
factor on \(D\).  These assertions are the integral cubic comparison
and its prescribed sign,
Theorem~\ref{thm:aq-cubic-fixed-integral-comparison} and
Propositions~\ref{prop:aq-cubic-prescribed-integral-sign} and
\ref{prop:aq-cubic-harmonic-parity}, together with the harmonic
marking of Theorem~\ref{thm:aq-harmonic-integral-marking}.
All evaluations in \eqref{eq:c6cubic-integral-markings} are actual
full-coefficient specializations, including the small coefficient primes.

Theorem~\ref{thm:c6rc-field} identifies the actual common field as
\begin{equation}\label{eq:c6cubic-common-field}
 k=\mathbb Q^{\rm ab},\qquad
 I=L_{\rm rad}\cap L_{\rm CM}
   =k(q^{1/12}:q\ {\rm prime},\,2^{1/8},\,3^{1/8}).
\end{equation}
Proposition~\ref{prop:c6gate-actual-defect} constructs the two actual
restriction maps
\[
 a,b:G\longrightarrow\operatorname{Gal}(I/\mathbb Q).
\]
To distinguish the discrepancy from an element of \(D\), write
\[
 d_I(g)=a(g)b(g)^{-1}\in\operatorname{Gal}(I/k),
\]
and use additive coordinates for its values.  The exact laws are
\begin{equation}\label{eq:c6cubic-crossed}
 d_I(gh)=d_I(g)+\lambda_gd_I(h),\qquad
 d_I|_H=0,\qquad a|_D=1,\qquad
 d_I(xh)=d_I(x)\quad(x\in D,\ h\in H).
\end{equation}
The paired CM quotient of Theorem~\ref{thm:c6cm-complete} supplies
one actual arithmetic lift \(\sigma\in H\cap M\) of each pair
\((T_x,W_x)\), \(x\in D\).  With this simultaneous lift,
\[
 (T_\sigma,W_\sigma)=(T_x,W_x),\qquad b(x)=\sigma|_I.
\]
This is the actual joint quotient; unrelated arithmetic lifts of its
two projections are not used.

\begin{theorem}[Cubic comparison from genus-zero rigidity]
\label{thm:c6cubic-conjunction}
For every \(g=(1,f_g)\in G\) with \(\rho_3^I(g)=0\), the fixed
pure cubic frame satisfies
\begin{equation}\label{eq:c6cubic-signed-word}
 A_g(u^2,v^2)^{-1}=f_g(u^2,uv)
                    \quad\text{in }\widehat B_3.
\end{equation}
Consequently
\[
 \epsilon_c=0,\qquad\chi_3=0\qquad\text{on all of }G,
\]
and the two actual restriction maps agree on \(k(3^{1/8})\),
with the fixed positive root.

For each fixed \(x\in D\), their equality on \(I\) is equivalent
to the following simultaneous tests, taken in the residue norm-one
groups:
\begin{equation}\label{eq:c6cubic-tame-tests}
 \overline T_{x,\ell}^{\,(\ell-\chi_{-3}(\ell))/3}=1,\qquad
 \overline W_{x,\ell}^{\,(\ell-\chi_{-4}(\ell))/2}=1
              \quad\text{for every prime }\ell\ge5.
\end{equation}
Here \(\chi_{-3}\) and \(\chi_{-4}\) are the quadratic discriminant
characters of \(\mathbb Q(\sqrt{-3})\) and \(\mathbb Q(i)\).
The values \(T_x,W_x\) in these tests can equivalently be replaced
by \(B_x^{\rm ad}(\omega,\omega)\) and
\(B_x^{\rm ad}(i,-1)\), respectively.

Universally, actual joint radical--CM compatibility is equivalent
to all the remaining tests:
\begin{equation}\label{eq:c6cubic-universal}
 a=b\text{ on }G
 \quad\Longleftrightarrow\quad
 \eqref{eq:c6cubic-tame-tests}\text{ holds for every }x\in D.
\end{equation}
This equivalence makes no assertion that the tests hold universally.
\end{theorem}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-normalized-cubic-word}, Proposition~\ref{prop:aq-cubic-frame-character}, Proposition~\ref{prop:aq-finite-frame-interchange}, Lemma~\ref{lem:aq-common-finite-sign}, Proposition~\ref{prop:aq-harmonic-finite-common-sign}, Proposition~\ref{prop:aq-harmonic-finite-global}, Proposition~\ref{prop:c6gate-character-identification}, Theorem~\ref{thm:c6two-complete}, Lemma~\ref{lem:c6tame-cubic-field}, Lemma~\ref{lem:c6tame-quartic-field}, Lemma~\ref{lem:c6tame-wild-three}, Lemma~\ref{lem:c6two-beta-degree}, Lemma~\ref{lem:c6-low-fresh-gaussian-dyadic}, Proposition~\ref{prop:c6gate-actual-defect}, with their source credits.}

\begin{proof}
\proofanchor{thm:c6cubic-conjunction:proof}
\par\medskip\noindent\textbf{The complete signed word and the central signs.}\enspace
The equality \(\rho_3^I=-\rho_3\) identifies the first hypothesis
with \(g\in M\cap\ker\rho_3\).  Theorem~\ref{thm:aq-normalized-cubic-word}
therefore gives \eqref{eq:c6cubic-signed-word} on exactly its
asserted full-profinite domain, with its fixed pure conjugator.
Its genus-zero and central-lift proof is an established component
of the present argument.

For later use, a commutator word \(f\in\widehat F(x,y)'\) satisfies
\[
 f(zA,B)=f(A,B),\qquad f(A,zB)=f(A,B)
\]
when \(z\) is central.  For a finite free word, the omitted factors
are \(z^{e_x(f)}\) and \(z^{e_y(f)}\), where \(e_x,e_y\) are the
abelian exponent sums.  Evaluation and the exponent maps are
continuous, so the identities extend to profinite words; the two
exponents are zero for \(f\in F'\).
In particular
\begin{equation}\label{eq:c6cubic-central-signs}
 f(U^2,UL)=f(U^2,-UL),\qquad
 f(-S,U)=f(S,U),\qquad f(U,-S)=f(U,S).
\end{equation}
Thus the canonical \(S\) and its central negative give the same
common-sign evaluation.  This changes no signed braid word.

\par\medskip\noindent\textbf{Finite interchange and both defects on \(D\).}\enspace
Let \(x\in D\), and set \(X=U^2\), \(Y=L^2\).
The actual cubic frame bit of
Proposition~\ref{prop:aq-cubic-frame-character} is
\[
 q_8(A_x)^{-1}=C^{\tau(x)},\qquad
 C=[X,Y]=5I\pmod8.
\]
Reduction of \eqref{eq:c6cubic-signed-word} and
\eqref{eq:c6cubic-central-signs} give
\[
 C^{\tau(x)}=f_x(U^2,UL)=f_x(X,R).
\]
The exact finite map in
Proposition~\ref{prop:aq-finite-frame-interchange} is
\[
 \kappa:\langle X,R\rangle\longrightarrow
                 \operatorname{SL}_2(\mathbb F_3),\qquad
 \kappa(X)=-S,\quad\kappa(R)=U,\quad\kappa(C)=-I.
\]
Its word evaluation is
\[
 \kappa(f_x(X,R))
   =f_x(-S,U)=f_x(S,U)=f_x(U,S)^{-1},
\]
where the middle equality is central and the last is GT two-cycle
duality.  By Lemma~\ref{lem:aq-common-finite-sign},
\(f_x(U,S)=(-I)^{\eta(x)}\).  Consequently
\[
 (-I)^{\tau(x)}=(-I)^{\eta(x)}.
\]
The target \(-I\) has order two, so \(\tau(x)=\eta(x)\).
The harmonic comparison,
Proposition~\ref{prop:aq-harmonic-finite-common-sign}, gives
\(w(x)=\eta(x)\), where
\(W_{x,3}\bmod3=(-I)^{w(x)}\).
The definitions of the relative defects are therefore
\[
 \epsilon_c^D(x)=\tau(x)+\eta(x)=0,\qquad
 \chi_3^D(x)=w(x)+\tau(x)=0.
\]
This proves equality of the three raw signs, not their individual
vanishing.

\par\medskip\noindent\textbf{Their actual extensions to \(G\).}\enspace
Proposition~\ref{prop:aq-harmonic-finite-global}, with the arithmetic calibration, identifies these functions as continuous
\(G\)-invariant homomorphisms on \(D\), zero on \(D\cap H\).
For completeness, the full extension argument is as follows.
For such a character \(\alpha\), define
\(\widetilde\alpha(xh)=\alpha(x)\).
If \(xh=x'h'\), then \(x'^{-1}x=h'h^{-1}\in D\cap H\), proving
well-definedness.  Normality of \(D\) and
\[
 (x_1h_1)(x_2h_2)
 =x_1(h_1x_2h_1^{-1})h_1h_2
\]
give additivity by conjugation invariance of \(\alpha\).
The compact surjection \(D\times H\to G\) is a quotient map;
the continuous function \((x,h)\mapsto\alpha(x)\), constant on
its fibers, therefore descends continuously.  The conditions on
\(D\) and \(H\) determine the extension uniquely since \(G=DH\).
These are precisely the canonical arithmetic-trivial characters
\(\epsilon_c,\chi_3\).  Their restrictions to \(D\) just proved
zero, hence both characters are zero on all of \(G\).

\par\medskip\noindent\textbf{The actual eighth root of three.}\enspace
Proposition~\ref{prop:c6gate-character-identification} proves the
exact field comparison
\[
 d_{I,3}\bmod4=2\chi_3\quad\text{on }G.
\]
It identifies this coordinate with the actual comparison on
\(k(3^{1/8})\), using the paired arithmetic lift and the specified
positive division-field witness.  Since \(\chi_3=0\), the
coordinate is zero, so \(a\) and \(b\) agree on that actual field.
This passage uses the established division-field theorem; the
vanishing of a sign in a finite matrix representation alone would
not identify the field.
The complete-coordinate theorem,
Theorem~\ref{thm:c6two-complete}, also gives \(d_{I,2}=0\), and in
particular equality on \(k(2^{1/8})\).

\par\medskip\noindent\textbf{Exactly which field conditions remain.}\enspace
Put
\[
 E_3=k(q^{1/3}:q\ {\rm prime}),\qquad
 E_4=k(q^{1/4}:q\ {\rm prime}),\qquad
 E_2^{(8)}=k(2^{1/8}),\quad E_3^{(8)}=k(3^{1/8}).
\]
The common field satisfies
\[
 I=E_3E_4E_2^{(8)}E_3^{(8)},
\]
because the coherent positive roots obey
\[
 q^{1/3}=(q^{1/12})^4,\qquad
 q^{1/4}=(q^{1/12})^3,\qquad
 q^{1/12}=q^{1/3}/q^{1/4}.
\]
No independence or linear-disjointness assertion about these radical
generators is needed.

Fix \(x\in D\).  Then \(a(x)=1\) on \(I\), so
\(d_I(x)=0\) means exactly \(b(x)|_I=1\).
The two eighth-root restrictions have already been settled.
Choose the one actual matched lift
\(\sigma\in H\cap M\) of \((T_x,W_x)\) supplied by the paired CM
quotient.  It has \(b(x)=\sigma|_I\).
The maximal low-exponent CM field identifications,
Lemmas~\ref{lem:c6tame-cubic-field} and
\ref{lem:c6tame-quartic-field}, identify triviality of its
restrictions to \(E_3\) and \(E_4\), respectively, with
\[
 T_x\in N_3(4)^3,\qquad W_x\in N_4(4)^2.
\]
Thus
\begin{equation}\label{eq:c6cubic-pointwise-powers}
 d_I(x)=0
 \quad\Longleftrightarrow\quad
 T_x\in N_3(4)^3\ \text{and}\ W_x\in N_4(4)^2.
\end{equation}
Both directions follow by restriction to the component fields and
their compositum.  For the infinite radical families, every field
element lies in a finite subcompositum, so the same reasoning is
valid.  The arithmetic lift is matched to the actual frame pair
\((T_x,W_x)\), not to a pair with a silently changed scalar orientation.

\par\medskip\noindent\textbf{Lifting powers from a residue group.}\enspace
Let \(P\) be a compact abelian pro-\(\ell\) group and
\(\gcd(r,\ell)=1\).  The map \(v\mapsto v^r\) is a continuous
automorphism of \(P\): on each finite abelian \(\ell\)-group
quotient it is invertible, and the compatible inverse maps pass
to the inverse limit.  Equivalently, integral exponents tending
to \(r^{-1}\in\mathbb Z_\ell\) give its continuous inverse.

Suppose \(1\to P\to N\to\overline N\to1\) is a surjective
residue sequence of compact abelian groups with that principal kernel.
An element \(z\in N\)
is an \(r\)-th power if and only if its residue is an \(r\)-th power.
Only the converse needs proof: lift a residue root to \(u\in N\);
then \(zu^{-r}\in P\), so choose \(v\in P\) with
\(v^r=zu^{-r}\).  Commutativity gives \((uv)^r=z\).

For \(\ell\ge5\), the quadratic coefficient algebras are split
or unramified.  Reduction on their norm-one groups is surjective.
In the split case a residue pair \((a,a^{-1})\) lifts as such
a pair.  In the unramified case its norm-one Teichm\"uller lift
has conjugate equal to its \(\ell\)-th power and norm one.
The principal kernel is pro-\(\ell\), since its successive
congruence quotients are additive \(\ell\)-groups.
This verifies the hypotheses of the lifting argument in the
actual local groups.

\par\medskip\noindent\textbf{The two residue exponents.}\enspace
The residue norm-one groups at a coefficient prime \(\ell\ge5\)
are cyclic of orders
\[
 m_{3,\ell}=\ell-\chi_{-3}(\ell),\qquad
 m_{4,\ell}=\ell-\chi_{-4}(\ell).
\]
The first order is divisible by three and the second by two.
In a cyclic group of order \(m\), with \(r\mid m\), write an
element as \(\gamma^a\).  It belongs to the power image exactly
when \(r\mid a\), and
\[
 (\gamma^a)^{m/r}=1
 \quad\Longleftrightarrow\quad
 m\mid a\,m/r
 \quad\Longleftrightarrow\quad r\mid a.
\]
Consequently the cube and square conditions in the respective local
groups are exactly
\[
 \overline T_{x,\ell}^{\,m_{3,\ell}/3}=1,\qquad
 \overline W_{x,\ell}^{\,m_{4,\ell}/2}=1.
\]
These tests are in the norm-one group, including the split product
case, rather than in an unrelated ambient multiplicative group.

\par\medskip\noindent\textbf{Every omitted small coefficient factor.}\enspace
At coefficient two, the level-four Eisenstein norm-one group is
pro-two, so cubing is an automorphism.  Thus the cubic condition
there is automatic.  At coefficient three,
Lemma~\ref{lem:c6tame-wild-three} puts both the raw beta value and
the actual normalized cubic value in
\(1+9(O_3\otimes\mathbb Z_3)\), with norm one, and proves that
they are cubes in the local norm-one group.
The common inversion in
\eqref{eq:c6cubic-integral-markings} preserves this subgroup.

At coefficient three, the harmonic residue is \(\pm I\).
Both values are squares in its cyclic norm-one group of order
four.  Its principal kernel is pro-three, so the preceding
lifting argument gives an actual harmonic square.
At coefficient two,
Lemma~\ref{lem:c6two-beta-degree} gives
\(W_{x,2}\equiv I\pmod {16}\) on \(N\), hence on \(D\).
In the level-four
Cayley/logarithmic description the norm-one logarithm lattice is
\(4i\mathbb Z_2\).  The indicated value has logarithm in
\(16i\mathbb Z_2\subset2(4i\mathbb Z_2)\); halving the logarithm
and exponentiating therefore gives a square root in the
level-four norm-one group.  This is also the square assertion of
Lemma~\ref{lem:c6-low-fresh-gaussian-dyadic}, using the proved
complete-coordinate-two vanishing.
Thus all four small-coefficient power requirements are accounted for.

\par\medskip\noindent\textbf{The full product and the exact pointwise equivalence.}\enspace
For a product of compact abelian groups,
\[
 \left(\prod_\ell P_\ell\right)^r
                 =\prod_\ell P_\ell^{\,r}.
\]
If every coordinate has a root, choose a local root in each
factor; their tuple is a global root.  Equivalently, the finite
sets of coordinate requirements have compatible nonempty compact
root sets, so their inverse limit is nonempty.
There is no closure issue because a continuous power image of
a compact group is compact.
Applying this to \(N_3(4)\) and \(N_4(4)\), with the preceding
small-coefficient facts, proves
\[
 \begin{split}
 d_I(x)=0
 &\Longleftrightarrow
 T_x\in N_3(4)^3\ \text{and}\ W_x\in N_4(4)^2\\
 &\Longleftrightarrow
 \eqref{eq:c6cubic-tame-tests}\text{ holds at every }\ell\ge5.
 \end{split}
\]
This proves both directions for each fixed \(x\in D\).

\par\medskip\noindent\textbf{The common scalar orientation and the universal quantifier.}\enspace
For any group element \(z\) and positive integer \(e\),
\(z^e=1\) if and only if \((z^{-1})^e=1\).
Power-subgroup membership is likewise invariant under inversion.
Equation~\eqref{eq:c6cubic-integral-markings} therefore permits
replacement of the actual \(T_x,W_x\) by the beta specializations
in all the stated tests, for either value of the common
\(\varepsilon\).  Conjugating a CM marking has the same effect.
The scalar orientation does not change \(A_g\), the ordered
arguments in \eqref{eq:c6cubic-signed-word}, or the finite
interchange used above.

If \(a=b\) on \(G\), the pointwise equivalence gives the tests
for every \(x\in D\).
Conversely, if all those tests hold for every \(x\), then
\(d_I|_D=0\).  For any \(g=xh\), with \(x\in D,h\in H\),
\eqref{eq:c6cubic-crossed} gives \(d_I(g)=d_I(x)=0\).
This proves \eqref{eq:c6cubic-universal}.
Proposition~\ref{prop:c6gate-actual-defect} identifies that equality
with actual joint radical--CM compatibility, equivalently equality
of the full and arithmetic joint images.
The truth of the tests for a chosen \(D\)-factor of an element
is independent of the factorization, because it is equivalent
to that element's actual discrepancy being zero.
The argument establishes these equivalences; it does not establish
universal tame-test truth.
\end{proof}
\space
\section{Two structural consequences for arithmetic quotients}
\label{sec:c6occ-structural}

The following statements retain the actual affine image and the full
compact topology. Their proofs are elementary deductions from the
structural quotient already established; no new arithmetic-image theorem
is assumed.

\begin{proposition}[Commutators of the actual affine image]
\label{prop:c6occ-affine-commutators}
Let
\[
 A=\{(u,t)\in\widehat{\mathbb Z}^{\times}\ltimes\widehat{\mathbb Z}:
 t\bmod2=\epsilon_8(u)\},\qquad
 (u,t)(v,s)=(uv,t+us),
\]
be the image of Theorem~\ref{thm:aq-arithmetic-affine-quotient}, and put
\(T=\{(1,2t):t\in\widehat{\mathbb Z}\}\). Then
\[
 \overline{[A,A]}=T,\qquad
 \overline{[A,T]}=\{(1,4t):t\in\widehat{\mathbb Z}\}.
\]
Every finite odd-prime-power quotient of \(A\) is abelian.
Every profinite quotient of nilpotency class at most two has derived group of
order at most two; in particular this holds for every finite
class-two two-group quotient.
\end{proposition}
\sourcecredit{The component results used here are Theorem~\ref{thm:aq-arithmetic-affine-quotient}, with their source credits.}

\begin{proof}
\proofanchor{prop:c6occ-affine-commutators:proof}
The quotient \(A/T\simeq\widehat{\mathbb Z}^{\times}\) is abelian.
Take the unit \(u\) whose two-adic component is \(3\) and every
odd component is \(1\). Then \(\epsilon_8(u)=1\), so
\(a=(u,1)\in A\), and \(c=(-1,0)\in A\).
The inverse formula \((u,t)^{-1}=(u^{-1},-u^{-1}t)\) gives
\[
                         [a,c]=(1,2).
\]
The closure of the subgroup generated by \(2\) is
\(2\widehat{\mathbb Z}\), which proves the first equality.
Conjugating a translation \(2t\) by \((u,r)\) multiplies it by
\(u\). Hence every commutator with \(T\) has coordinate
\(2(u-1)t\in4\widehat{\mathbb Z}\). Conversely, the commutator
of \(c\) with translation \(2\) is translation \(-4\), whose
closed span is \(4\widehat{\mathbb Z}\). This proves the second equality.
In a finite odd-prime-power quotient, the order-two element \(c\)
becomes trivial. Since it inverts \(T\), the image of \(T\)
has exponent dividing two and is therefore trivial in that quotient.
It follows that the quotient is abelian. A class-two quotient kills
\([A,T]\); its derived group is consequently a quotient of
\(2\widehat{\mathbb Z}/4\widehat{\mathbb Z}\simeq C_2\).
\end{proof}

\begin{lemma}[Gluing continuous characters]
\label{lem:c6occ-character-gluing}
\label{lem:character-gluing}
Let \(G=NH\) be profinite, with \(N\) closed and normal and
\(H\) closed; put \(K=N\cap H\). Let \(V\) be a finite abelian
group with trivial action. A continuous invariant character
\(\psi:N\to V\) and a continuous character \(\eta:H\to V\)
extend to a continuous character of \(G\) if and only if
\(\psi|_K=\eta|_K\). The extension is unique and equals
\[
                         \chi(nh)=\psi(n)+\eta(h).
\]
\end{lemma}
\begin{proof}
\proofanchor{lem:c6occ-character-gluing:proof}
Necessity follows by restriction. Assume the equality on \(K\).
If \(nh=n'h'\), then \(k=n'^{-1}n=h'h^{-1}\in K\), and
\[
 \psi(n)+\eta(h)=\psi(n')+\psi(k)+\eta(h)
                         =\psi(n')+\eta(h').
\]
This proves well-definedness. The identity
\((n_1h_1)(n_2h_2)=n_1(h_1n_2h_1^{-1})h_1h_2\), together
with invariance of \(\psi\), proves additivity. The pullback to
\(N\times H\) is the continuous function
\((n,h)\mapsto\psi(n)+\eta(h)\). Multiplication is a continuous
compact-to-Hausdorff surjection and hence a quotient map; the
function therefore descends continuously. Its restrictions determine
it uniquely because \(G=NH\). No continuous section is required.
\end{proof}
\space
\section{Finite cubic residues and the simultaneous cubic kernel}
\label{sec:c6ctame-complete}

The finite cubic beta values give specified crossed cocycles on the actual
group \(G\).  Their simultaneous kernel on the full radical kernel is the
cubic part of the actual radical--CM comparison.

\par\medskip\noindent\textbf{Inputs.}\enspace The proof of the character and crossed-extension assertion below uses the stated full integral beta identities, arithmetic Anderson multiplication, continuity, and the compact product \(G=NH\). The main conjunction is deduced from the character theorem, the fixed integral marking and the stated CM results; its component theorems are credited where they are proved.
The two kernel derivations use the same local-to-global method. The three statements are collected in one theorem below, with that method printed once and the explicit quotient and topology refinements included.

\subsection{Groups, the specified cubic quotient, and coefficient rings}

Put
\[
 G=\widehat{\mathrm{GT}},\qquad H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad
 D=M\cap\bigcap_{q\ {\rm prime}}\ker\rho_q.
\]
Thus \(D\subset N\).  All coordinates have the canonical positive
Nakamura--Schneps normalization, and
\[
 \rho_q(ab)=\rho_q(a)+\lambda_a\rho_q(b).
\]
Write \(R_D=D\cap\ker\Phi_2\), where \(\Phi_2\) is the specified
based action on the free pro-two group.
Theorem~\ref{thm:aq-arithmetic-affine-quotient} supplies the actual
compact product \(G=NH\).

Let \(O_3=\mathbb Z[\omega]\), where \(\omega^2+\omega+1=0\), and set
\[
 \mathcal N_{3,\ell}
   =\{u\in(O_3\otimes\mathbb Z_\ell)^\times:u\bar u=1\},\qquad
 N_3(4)=\mathcal N_{3,2}(4)\times\prod_{\ell\ne2}\mathcal N_{3,\ell},
\]
\[
 \mathcal N_{3,2}(4)
   =\mathcal N_{3,2}\cap(1+4(O_3\otimes\mathbb Z_2)).
\]
The normalized actual frame \(T:M\to N_3(4)\) is a continuous
homomorphism.  The full integral comparison and its prescribed sign give
\begin{equation}\label{eq:c6ctame-frame}
 T_g=\bigl(B_g^{\rm ad}(\omega,\omega)\bigr)^\varepsilon
       \qquad(g\in D),\qquad \varepsilon\in\{1,-1\}.
\end{equation}
Here \(\varepsilon\) is one fixed orientation, and the residual sign is
one on \(D\), by Theorem~\ref{thm:aq-cubic-fixed-integral-comparison}
and Proposition~\ref{prop:aq-cubic-prescribed-integral-sign}.
The local values include every coefficient prime.

Retain the original specified homomorphism
\begin{equation}\label{eq:c6ctame-specified-d}
 d_{(3)}:D\longrightarrow
       \prod_{\ell\ge5}\mathcal N_{3,\ell}/\mathcal N_{3,\ell}^{\,3},
 \qquad
 d_{(3)}(g)=
       \bigl(T_{g,\ell}\bmod\mathcal N_{3,\ell}^{\,3}\bigr)_{\ell\ge5}.
\end{equation}
Every index \(\ell\) in this section denotes a rational prime.  A power
subgroup of a compact abelian group is the image of its continuous
power map and is already closed.
The map \eqref{eq:c6ctame-specified-d} is not a relabeling of a
rational-prime coordinate of the discrepancy.  The actual low-exponent
CM gate will identify its kernel with that of the primary-three
discrepancy.

For \(\ell\ge5\), use the quadratic residue algebra and its norm-one group
\[
 A_\ell=\mathbb F_\ell[U]/(U^2+U+1),\qquad
 \omega=U\bmod(U^2+U+1),\qquad
 \overline{\mathcal N}_{3,\ell}
   =\{z\in A_\ell^\times:z\bar z=1\}.
\]
Let
\[
 \epsilon_\ell=\chi_{-3}(\ell),\qquad
 n_\ell=\frac{\ell-\epsilon_\ell}{3}.
\]
The notation \(B_{g,\ell}(\omega,\omega)\) means full integral
finite-character specialization followed by reduction modulo \(\ell\).
In the split case either projection gives the original geometric
evaluation in \(\mathbb F_\ell\); in the inert case the residue algebra
is \(\mathbb F_{\ell^2}\).
The module \(\mathbb F_3(1)\) has action by
\(\lambda_a\bmod3\).  These evaluations use finite exponent quotients
of the full completed group algebra, as in
Section~\ref{sec:c6dup-full}; they do not substitute odd-order roots
into an augmentation-adic formal quotient.

\begin{theorem}[Cubic residue correction and simultaneous kernel]
\label{thm:c6ctame-complete}
\label{thm-aq-cubic-tame-cocycles}
\label{cor-aq-cubic-tame-kernel}
\label{thm-aq-main-cubic-tame}
For every prime \(\ell\ge5\), the formula
\begin{equation}\label{eq:c6ctame-character}
 \omega^{c_{\ell,3}(g)}
       =B_{g,\ell}(\omega,\omega)^{n_\ell}\qquad(g\in N)
\end{equation}
defines a continuous homomorphism \(c_{\ell,3}:N\to\mathbb F_3\),
independent of the chosen primitive cube root.  It satisfies
\[
 c_{\ell,3}(aga^{-1})=\lambda_a c_{\ell,3}(g),\qquad
 c_{\ell,3}(h)=-\ell\rho_\ell(h)\pmod3
       \quad(g\in N,\ a\in G,\ h\in N\cap H).
\]
The formula
\begin{equation}\label{eq:c6ctame-relative}
 \Xi_{\ell,3}(g)=c_{\ell,3}(g)+\ell\rho_\ell(g)\pmod3
       \qquad(g\in N)
\end{equation}
has a unique continuous crossed extension
\(\Xi_{\ell,3}:G\to\mathbb F_3(1)\) which vanishes on \(H\).
Its exact extension is
\begin{equation}\label{eq:c6ctame-extension}
 \Xi_{\ell,3}(nh)=\Xi_{\ell,3}(n)\qquad(n\in N,\ h\in H).
\end{equation}

For the specified homomorphism \eqref{eq:c6ctame-specified-d},
\begin{equation}\label{eq:c6ctame-kernel}
 \ker d_{(3)}
    =\bigcap_{\ell\ge5}\ker(c_{\ell,3}|_D)
    =D\cap\bigcap_{\ell\ge5}\ker\Xi_{\ell,3}.
\end{equation}
This is also the kernel of
\[
 D\longrightarrow N_3(4)/N_3(4)^3,\qquad
                  g\longmapsto T_g\bmod N_3(4)^3.
\]
Under the actual low-exponent CM gate it is the kernel on \(D\)
of the primary-three radical--CM discrepancy.
All the equalities hold after intersection with \(R_D\); explicitly,
\begin{equation}\label{eq:c6ctame-RD}
 R_D\cap\ker d_{(3)}
   =\bigcap_{\ell\ge5}\ker(c_{\ell,3}|_{R_D})
   =R_D\cap\bigcap_{\ell\ge5}\ker\Xi_{\ell,3}.
\end{equation}
These are equalities of closed subgroups.
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Section~2.3 and Remark~2.4, p.~101]{C5AFurusho2003}.
The component results used here are Lemma~\ref{lem:c6and-beta-crossed}, Lemma~\ref{lem:c6and-boundary}, Lemma~\ref{thm:c6and-integral-unitarity}, Proposition~\ref{prop:c6dup-arithmetic}, Lemma~\ref{lem:c6tame-wild-three}, Lemma~\ref{lem:c6tame-cubic-field}, with their source credits.}

\begin{proof}
\proofanchor{thm:c6ctame-complete:proof}
\par\medskip\noindent\textbf{Integral beta values at cubic roots.}\enspace The beta interfaces are the full crossed law of
Lemma~\ref{lem:c6and-beta-crossed}, the boundary values of
Lemma~\ref{lem:c6and-boundary}, the full integral unitarity of
Lemma~\ref{thm:c6and-integral-unitarity}, and the symmetry and
associativity in \eqref{eq:c6dup-beta-cocycle}.
Put \(z_g=B_{g,\ell}(\omega,\omega)\).  Unitarity gives
\[
 B_{g,\ell}(\omega^2,\omega^2)=z_g^{-1}
             \qquad(g\in M),
\]
so \(z_g\bar z_g=1\).
The inverse-pair boundary value gives
\(B_{g,\ell}(\omega,\omega^2)=1\).
This boundary value also follows directly from associativity: at
\((X,Y,Z)=(\omega,\omega,\omega^2)\),
\[
 B_g(\omega,\omega)B_g(\omega^2,\omega^2)
       =B_g(\omega,1)B_g(\omega,\omega^2).
\]
The left side and the first factor on the right are one.
Symmetry supplies \(B_g(\omega^2,\omega)=1\).
Thus both routes give the same complete table
\[
\begin{array}{c|ccc}
B_{g,\ell}(\omega^r,\omega^s)&s=0&s=1&s=2\\ \hline
r=0&1&1&1\\
r=1&1&z_g&1\\
r=2&1&1&z_g^{-1}
\end{array}.
\]

\par\medskip\noindent\textbf{The finite compact-homology representation.}\enspace
The actual cover \(\mathcal X:v^3=t(t-1)\) of the three-punctured line is
the cover of Subsection~\ref{subsec:aq-cubic-arith-cover}, with
monodromy \(x,y\mapsto1\in C_3\) as in
\eqref{eq:aq-cubic-lattice-5-2}. Its smooth compactification has
equation \(Y^2=4v^3+1\), where \(Y=2t-1\).
In the nontrivial deck character \(\omega\), its open-cover cellular
complex over \(A_\ell\) has boundary row
\[
 A_\ell^2\xrightarrow{(\omega-1,\ \omega-1)}A_\ell.
\]
The element \(\omega-1\) is a unit for \(\ell\ge5\), since its norm
is three, so the kernel is the free line \(A_\ell(1,-1)\).
The Fox row and matrix of Lemma~\ref{lem:c6and-beta-crossed},
with the normalized definition \eqref{eq:c6and-beta-definition},
give at multiplier one
\[
 J_g(\omega,\omega)=
 \begin{pmatrix}1&1-z_g\\0&z_g\end{pmatrix},\qquad
 J_g(\omega,\omega)\binom{1}{-1}
                       =z_g\binom{1}{-1},
 \qquad z_g=B_{g,\ell}(\omega,\omega).
\]
Each of the three local monodromies is a generator of \(C_3\):
at infinity it is \(-2=1\pmod3\). All three punctures are therefore
fully ramified, and each point above them is fixed by the deck group.
The kernel of open-to-compact first homology is generated by their
puncture circles, with the total-boundary relation, and has trivial
deck action. Since three is invertible in \(A_\ell\), projection to
the nontrivial deck character is exact and annihilates this kernel.
Thus compactification leaves the displayed line unchanged.
Its scalar action is exactly the finite beta representation used
in \eqref{eq:c6ctame-character}; taking the \(n_\ell\)-th power
extracts the stated order-three character.

\par\medskip\noindent\textbf{The residue exponent and its reference root.}\enspace
If \(\ell\equiv1\pmod3\), then
\(A_\ell\simeq\mathbb F_\ell\times\mathbb F_\ell\), conjugation
swaps its factors, and
\[
 \overline{\mathcal N}_{3,\ell}
       =\{(u,u^{-1}):u\in\mathbb F_\ell^\times\}
\]
is cyclic of order \(\ell-1\).
If \(\ell\equiv-1\pmod3\), then
\(A_\ell=\mathbb F_{\ell^2}\), conjugation is Frobenius, and
the norm map is \(u\mapsto u^{\ell+1}\).  Its kernel is cyclic
of order \(\ell+1\).
In both cases
\[
 |\overline{\mathcal N}_{3,\ell}|=3n_\ell,\qquad
 \overline{\mathcal N}_{3,\ell}[3]=\{1,\omega,\omega^2\}.
\]
This proves existence and uniqueness in
\eqref{eq:c6ctame-character}.  The norm-one condition is essential:
the whole split unit group has nine cube roots of unity, while this
subgroup has exactly the three used here.

For \(g,g'\in N\), the crossed beta law has multiplier one and gives
\(z_{gg'}=z_gz_{g'}\).  Taking \(n_\ell\)-th powers proves
additivity.  The canonical beta construction is continuous on every
finite coefficient and exponent quotient, so evaluation and reduction
give a continuous map into the finite torus.  The character is
therefore continuous.
Replacing \(\omega\) by \(\omega'=\omega^{-1}\) replaces \(z_g\)
by \(z_g^{-1}\).  Consequently
\[
 (\omega')^{c'_{\ell,3}(g)}
   =(z_g^{-1})^{n_\ell}
   =\omega^{-c_{\ell,3}(g)}
   =(\omega')^{c_{\ell,3}(g)}.
\]
Uniqueness of the exponent gives \(c'_{\ell,3}=c_{\ell,3}\).

\par\medskip\noindent\textbf{The exact semilinear conjugation.}\enspace
For \(g\in N\) and \(a\in G\), the full crossed law expands as
\[
 \begin{split}
 B_{aga^{-1}}(X,Y)
   ={}&B_a(X,Y)B_g(X^{\lambda_a},Y^{\lambda_a})\\
      &{}\cdot B_{a^{-1}}(X^{\lambda_a},Y^{\lambda_a}).
 \end{split}
\]
Here \(\lambda_g=1\).  Applying the same law to \(aa^{-1}\)
shows that the first and last factors multiply to one.  Thus
\[
 B_{aga^{-1}}(X,Y)
       =B_g(X^{\lambda_a},Y^{\lambda_a}).
\]
With the reference root \(\omega\) fixed, the substitution is the
identity or simultaneous inversion according as
\(\lambda_a\bmod3=1\) or \(-1\).  The table therefore gives
\[
 z_{aga^{-1}}^{n_\ell}
       =\omega^{\lambda_a c_{\ell,3}(g)},
\]
proving the required equivariance.  This holds the reference root
fixed, whereas the preceding root-independence calculation changes
that reference root as well.

\par\medskip\noindent\textbf{Arithmetic specialization and the negative exponent.}\enspace
For \(h\in N\cap H\), apply
Proposition~\ref{prop:c6dup-arithmetic} at multiplication index
\(\ell\), using its exact definition \eqref{eq:c6dup-E}:
\begin{equation}\label{eq:c6ctame-E}
 \frac{\prod_{j=0}^{\ell-1}B_h(\Omega,\Omega^j)}
      {\prod_{\zeta\in\mu_\ell}B_h(\zeta,\Omega)}
       =\Omega^{-\ell\rho_\ell(h)}.
\end{equation}
The arithmetic monomiality is the published result reported in \cite[Section~2.3 and Remark~2.4, p.~101]{C5AFurusho2003};
its canonical exponent and NS sign are those of the cited
proposition.  No arbitrary-index multiplication assertion on full
\(G\) is used.

Work at the single coefficient prime \(\ell\).  To display the
integral reduction explicitly, take
\[
 \mathcal O=\mathbb Z_\ell[U]/(U^2+U+1),\qquad
 \mathcal S=\mathcal O[V]/(1+V+\cdots+V^{\ell-1}),
 \qquad \Omega=U.
\]
Adjoining \(V\) supplies all \(\ell\)-th roots.  The homomorphism
\[
 \mathcal S\longrightarrow A_\ell,\qquad
            U\longmapsto\omega,\quad V\longmapsto1
\]
is well defined because the last polynomial has value
\(\ell=0\) at \(1\) after reduction.
All factors in \eqref{eq:c6ctame-E} are integral units before
reduction.  Every denominator factor therefore reduces to
\(B_h(1,\omega)=1\).
The table gives
\[
 \prod_{j=0}^{\ell-1}B_{h,\ell}(\omega,\omega^j)
       =z_h^{a_\ell},\qquad
 a_\ell=\#\{0\le j<\ell:j\equiv1\pmod3\}.
\]
If \(\ell=3k+1\), this count is \(k=(\ell-1)/3\).
If \(\ell=3k+2\), it is \(k+1=(\ell+1)/3\).
Thus \(a_\ell=n_\ell\) in both cases, and
\[
 z_h^{n_\ell}=\omega^{-\ell\rho_\ell(h)}.
\]
The exponents of \(\Omega\) and \(\omega\) depend on the coordinate
modulo three.  Comparison with \eqref{eq:c6ctame-character} proves
\(c_{\ell,3}(h)=-\ell\rho_\ell(h)\pmod3\), with no division by
\(\ell\) in characteristic \(\ell\).

\par\medskip\noindent\textbf{The crossed extension through the actual compact product.}\enspace
The crossed coordinate identity implies
\begin{equation}\label{eq:c6ctame-rho-conjugation}
 \rho_q(aga^{-1})
      =\lambda_a\rho_q(g)+(1-\lambda_g)\rho_q(a).
\end{equation}
Indeed \(\rho_q(a^{-1})=-\lambda_a^{-1}\rho_q(a)\), and a
second application of the crossed law proves the formula.
It proves normality of \(N\) and, for \(g\in N\), reduces to
\(\rho_q(aga^{-1})=\lambda_a\rho_q(g)\).
The map
\[
 \xi(n)=c_{\ell,3}(n)+\ell\rho_\ell(n)\pmod3
\]
is consequently a continuous homomorphism on \(N\), is equivariant
for the action on \(\mathbb F_3(1)\), and vanishes on
\(K=N\cap H\).

Define \(\Xi_{\ell,3}(nh)=\xi(n)\) using \(G=NH\).
If \(nh=n'h'\), then
\[
                 n'^{-1}n=h'h^{-1}\in K.
\]
Hence \(\xi(n)=\xi(n')\), proving independence of factorization.
For \(g_1=n_1h_1\) and \(g_2=n_2h_2\),
\[
 g_1g_2=n_1(h_1n_2h_1^{-1})h_1h_2
\]
gives
\[
 \begin{split}
 \Xi_{\ell,3}(g_1g_2)
    &=\xi(n_1)+\lambda_{h_1}\xi(n_2)\\
    &=\Xi_{\ell,3}(g_1)+\lambda_{g_1}\Xi_{\ell,3}(g_2).
 \end{split}
\]
The multiplication map \(N\times H\to G\) is a continuous
surjection from a compact space to a Hausdorff space, hence a
quotient map.  The pullback \((n,h)\mapsto\xi(n)\) is continuous,
so its descended map is continuous.
It is zero on \(H\), and any crossed extension with the stated
restrictions must satisfy
\[
 \Xi_{\ell,3}(nh)=\Xi_{\ell,3}(n)
                    +\lambda_n\Xi_{\ell,3}(h)=\xi(n).
\]
This proves uniqueness and \eqref{eq:c6ctame-extension}, even when
the intersection \(N\cap H\) is nontrivial.

\par\medskip\noindent\textbf{Each tame local cube kernel.}\enspace
For \(\ell\ge5\), reduction
\[
 \mathcal N_{3,\ell}\longrightarrow
                  \overline{\mathcal N}_{3,\ell}
\]
is surjective.  In the split case lift a pair \((u,u^{-1})\)
as a pair of inverse integral units.  In the inert case the
Teichm\"uller lift of a residue norm-one element has
\((\ell+1)\)-st power one and norm one.
The principal reduction kernel \(P_\ell\) is an abelian
pro-\(\ell\) group, since its congruence quotients are additive
\(\ell\)-groups.
Cubing is an automorphism of \(P_\ell\): it is invertible on
every finite abelian \(\ell\)-group quotient, and its unique
inverse maps are compatible in the inverse limit.

It follows that \(t\in\mathcal N_{3,\ell}\) is a cube exactly
when its residue is a cube.  For the nontrivial implication,
lift a residue cube root to \(u\).  Then \(tu^{-3}\in P_\ell\);
choose \(v\in P_\ell\) with \(v^3=tu^{-3}\).  Commutativity
gives \((uv)^3=t\).
In a cyclic group of order \(3n_\ell\), the cube subgroup is
exactly the kernel of \(z\mapsto z^{n_\ell}\).  Indeed, for a
generator \(\gamma\),
\[
 (\gamma^a)^{n_\ell}=1
       \ \Longleftrightarrow\ 3n_\ell\mid a n_\ell
       \ \Longleftrightarrow\ 3\mid a.
\]
Therefore \eqref{eq:c6ctame-frame} gives, for \(g\in D\),
\begin{equation}\label{eq:c6ctame-local-kernel}
 \begin{split}
 T_{g,\ell}\in\mathcal N_{3,\ell}^3
 &\Longleftrightarrow
       \overline T_{g,\ell}^{\,n_\ell}=1\\
 &\Longleftrightarrow
       B_{g,\ell}(\omega,\omega)^{n_\ell}=1\\
 &\Longleftrightarrow c_{\ell,3}(g)=0.
 \end{split}
\end{equation}
The one fixed inversion \(\varepsilon\) preserves the identity
test and cube membership.  This also proves that each local cube
quotient in \eqref{eq:c6ctame-specified-d} is cyclic of order three.
The original quotient coordinates can be retained explicitly.
The reduction and cube-kernel calculation just proved gives the
finite topological group isomorphism
\begin{equation}\label{eq:c6ctame-explicit-local-alpha}
 \alpha_\ell:\mathcal N_{3,\ell}/\mathcal N_{3,\ell}^3
       \xrightarrow{\ \sim\ }\overline{\mathcal N}_{3,\ell}[3],
 \qquad
 \alpha_\ell(t\bmod\mathcal N_{3,\ell}^3)
                          =\overline t^{\,n_\ell}.
\end{equation}
Here the target is precisely the norm-one group
\(\{1,\omega,\omega^2\}\), including in the split algebra.
In the one fixed marking of \eqref{eq:c6ctame-frame},
\[
 \alpha_\ell\bigl(d_{(3)}(g)_\ell\bigr)
                   =\omega^{\varepsilon c_{\ell,3}(g)}
                         \qquad(g\in D).
\]
This compares the specified local cube classes with the finite
characters without redefining the original map \(d_{(3)}\).

Taking every \(\ell\ge5\) proves the first equality in
\eqref{eq:c6ctame-kernel}.

\par\medskip\noindent\textbf{The omitted coefficient factors and the actual CM meaning.}\enspace
The group \(\mathcal N_{3,2}(4)\) is pro-two, so cubing is an
automorphism there by the same finite-quotient argument.
Lemma~\ref{lem:c6tame-wild-three} proves that
\(T_{g,3}\) is a cube in \(\mathcal N_{3,3}\) for every \(g\in D\).
These account for both small coefficient factors.
For any product of compact abelian groups,
\[
 \left(\prod_\ell P_\ell\right)^3=\prod_\ell P_\ell^{\,3}:
\]
choose a cube root in each factor for the reverse inclusion.
The power image is compact, so no additional closure is required.
It follows that, on \(D\), the vanishing of every tame cube class
is equivalent to \(T_g\in N_3(4)^3\).  This proves the asserted
equality with the kernel of the full product cube quotient.

There is also an exact topological quotient statement. For compact
abelian groups \(P_j\), the map
\[
 \left(\prod_jP_j\right)\big/\left(\prod_jP_j\right)^3
           \longrightarrow\prod_j(P_j/P_j^3)
\]
is a homeomorphism: the coordinate quotient map is continuous and
surjective, its kernel is the product of the closed cube images,
and the induced bijection is compact-to-Hausdorff.
By \eqref{eq:c6ctame-explicit-local-alpha}, each coordinate of
\(d_{(3)}\) is a continuous homomorphism, since its composition
with \(\alpha_\ell\) is
\(g\mapsto\omega^{\varepsilon c_{\ell,3}(g)}\).
The full product map is consequently continuous.
Under the displayed homeomorphism, the map
\(g\mapsto T_g\bmod N_3(4)^3\) on \(D\) has trivial coordinates
at two and three by the proved small-prime assertions and has
exactly these original coordinates at the tame primes.
This proves its continuity and the equality of its kernel with
the original tame-product kernel as well. The entire ambient quotient
can retain a nontrivial three-adic factor; only the specified
\(D\)-image has that coordinate trivial.

For its actual field interpretation, put
\[
 k=\mathbb Q^{\rm ab},\qquad
 E_3=k(q^{1/3}:q\ {\rm prime}).
\]
Lemma~\ref{lem:c6tame-cubic-field} identifies \(E_3\) as the
maximal exponent-three Eisenstein CM field and identifies the
kernel of its actual CM restriction with \(N_3(4)^3\).
The actual paired CM quotient supplies a matched arithmetic
element whose cubic frame is \(T_g\) and whose restriction to
the common field is the actual CM restriction of \(g\).
On \(D\) the radical restriction is one.  Thus the primary-three
discrepancy vanishes precisely when that matched restriction
fixes \(E_3\), equivalently when \(T_g\in N_3(4)^3\).
For the infinite family of cube roots the claim follows from
the same statement on each finite subcompositum.
This identifies kernels using the actual restriction maps; it
does not identify the coordinate lists of two different targets.

\par\medskip\noindent\textbf{The relative characters on \(D\) and on \(R_D\).}\enspace
By definition every \(\rho_\ell\) vanishes on \(D\).  Since
\(D\subset N\), equation~\eqref{eq:c6ctame-relative} gives
\[
                    \Xi_{\ell,3}|_D=c_{\ell,3}|_D.
\]
This proves the second equality in \eqref{eq:c6ctame-kernel}.
The maps to local cube quotients are continuous, their targets
are Hausdorff, and all the characters are continuous.  Each
kernel and each displayed intersection is therefore closed.
Intersecting the proved equalities with the specified closed
subgroup \(R_D\) gives \eqref{eq:c6ctame-RD}, including the
same full-product cube-kernel identification after that
intersection.  Every original clause is included.
\end{proof}

The statement constructs these particular relative cocycles and determines
their simultaneous kernel.  It does not assign a nonzero value to any
\(\Xi_{\ell,3}\), or assert that all the remaining tame tests vanish.

\begin{lemma}[Arithmetic vanishing of the cubic conditions]
\label{lem:c6ctame-arithmetic-zero}
\label{lem-aq-arithmetic-cubic-conditions}
The specified homomorphism \(d_{(3)}\) vanishes on \(D\cap H\).
\end{lemma}
\sourcecredit{The component results used here are Theorem~\ref{thm:c6ctame-complete}, with their source credits.}

\begin{proof}
\proofanchor{lem:c6ctame-arithmetic-zero:proof-characters}
For \(h\in D\cap H\), every \(\rho_\ell(h)=0\), and the arithmetic
formula in Theorem~\ref{thm:c6ctame-complete} gives
\(c_{\ell,3}(h)=-\ell\rho_\ell(h)=0\) in \(\mathbb F_3\).
The simultaneous-kernel assertion therefore gives \(d_{(3)}(h)=1\).
\end{proof}

\begin{proof}[Alternative arithmetic proof]
\proofanchor{lem:c6ctame-arithmetic-zero:proof-field}
Put \(k=\mathbb Q^{\rm ab}\) and
\(E_3=k(q^{1/3}:q\text{ rational prime})\).
Lemma~\ref{lem:c6tame-cubic-field} identifies this actual field as
the maximal exponent-three part of the Eisenstein CM extension over
\(k\). The actual normalized Tate identification takes its restriction
kernel to \(N_3(4)^3\). An arithmetic element of \(D\) fixes
\(L_{\rm rad}\), and \(E_3\subset L_{\rm rad}\), so its normalized
cubic value belongs to \(N_3(4)^3\). Every local tame cube class is
therefore trivial. This is a class-field method, using the already printed complete field identification at its stated scope;
the first proof instead uses the arithmetic Anderson residue formula.
\end{proof}
\space
\section{The harmonic formal residue gap}
\label{sec:c6hfg-main}
\label{sec:aq-harmonic-formal-obstruction}

The harmonic square condition retains a constant torsion obstruction
which is invisible to logarithmic Anderson identities. Two full
integral constructions exhibit that obstruction while all integral
rational Kummer coordinates vanish. The first retains one coefficient
component of an arithmetic Alexander element and works at each
prescribed prime at least five. The second takes the multiplicative
Teichm\"uller projection of every tame-character component at five.
Both constructions give formal Alexander data; their arithmetic seeds
are actual Galois elements, but the resulting data are not asserted
to have a GT realization.

After comparison,
the common integral Fourier decomposition and multiplicative tame
map are cited at \eqref{eq:c6fresh-Fourier} and
\eqref{eq:c6fresh-tame-map}; their proofs are not printed again.
The harmonic seed, all component and coordinate checks, and the
failed harmonic test are given completely below. 

\subsection{Integral data, coordinates, and the fixed harmonic test}

Write
\[
 G=\widehat{\mathrm{GT}},\qquad
 H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),
\]
and use the canonical positive Nakamura--Schneps coordinates of
Section~\ref{sec:aq-general-kummer}. Put
\[
 \Lambda_d=\widehat{\mathbb Z}[[\widehat{\mathbb Z}^{d}]],
 \qquad \Lambda_{p,d}=\mathbb Z_p[[\widehat{\mathbb Z}^{d}]],
 \qquad \Lambda_d=\prod_p\Lambda_{p,d}.
\]
For \(F=\widehat F(x,y)\), with
\([x,y]=xyx^{-1}y^{-1}\), the full integral Alexander module is
\(F'/F''=\Lambda_2[x,y]\). Formal data consist of
\begin{equation}\label{eq:c6hfg-formal-data}
 R\in\Lambda_2,\qquad
 B=1+(X-1)(Y-1)R\in\Lambda_2^{\times}.
\end{equation}
The normalized beta identities are exactly
\eqref{eq:c6fresh-beta-normalization}--\eqref{eq:c6fresh-beta-unitarity},
including symmetry, associativity, the two axes, the inverse diagonal,
and unitarity.

For \(n\ge1\), let
\[
 K_n=\ker\bigl(F\longrightarrow\mathbb Z/n,
                 \ x\longmapsto1,\ y\longmapsto0\bigr).
\]
The coefficient of \(y_0\) in the cyclic Schreier basis
\(x^n,y_j=x^jyx^{-j}\), \(0\le j<n\), descends to a continuous
\(\widehat{\mathbb Z}\)-linear functional
\(\mathscr L_n\) on \(R[x,y]\): indeed
\(F'\subset K_n\) and \(F''\subset[K_n,K_n]\).
Thus \(\rho_n(R)=\mathscr L_n(R)\) is the corresponding integral
formal coordinate. This is coefficient linearity, not
\(\Lambda_2\)-linearity. The arithmetic specialization is
\(\mathscr L_n(R_g)=\rho_n(g)\).

For any beta unit under consideration define the canonical ratio
\begin{equation}\label{eq:c6hfg-Anderson-ratio}
 E_n(B)(X)=
 \frac{\displaystyle\prod_{j=0}^{n-1}B(X,X^j)}
      {\displaystyle\prod_{\zeta^n=1}B(\zeta,X)}.
\end{equation}
The roots are adjoined in the coefficient ring and the products
descend. For actual \(g\in H\cap M\),
Lemma~\ref{lem:c6obs-arithmetic-exponent} gives
\begin{equation}\label{eq:c6hfg-arithmetic-Anderson}
 E_n(B_g)(X)=X^{-n\rho_n(g)},\qquad
 \rho_n(g)=\sum_{q\mid n}v_q(n)\rho_q(g).
\end{equation}
The second identity follows by writing each compatible positive root
of \(n\) as the product of the corresponding prime roots. The first
is the arithmetic Anderson theorem in the established NS marking;
its published input and sign transport were given in
Lemma~\ref{lem:c6obs-arithmetic-exponent}, using
\cite[Section 2.3 and Remark 2.4, p.~101]{C5AFurusho2003}.
It is not asserted for arbitrary formal data.

Fix the single integral harmonic marking \(X\mapsto i\),
\(Y\mapsto-1\). Theorem~\ref{thm:c6hmerge-harmonic-beta-residue}
identifies it with the actual harmonic frame on \(N\). For a formal
beta unit it still defines an integral finite-character value
\(W=B(i,-1)\). For \(\ell\ge5\) put
\[
 \chi_\ell=\chi_{-4}(\ell),\qquad
 h_\ell=\frac{\ell-\chi_\ell}{2}.
\]
The test is \(\overline W^{h_\ell}=1\) in the residue norm-one
torus. Its order is \(\ell-\chi_\ell\): in the split case the
torus is \(\{(z,z^{-1}):z\in\mathbb F_\ell^{\times}\}\),
and in the inert case it is the norm kernel in
\(\mathbb F_{\ell^2}^{\times}\). This is the norm-one square
criterion of Theorem~\ref{thm:c6hmerge-harmonic-beta-residue}.

\begin{proposition}[The harmonic formal residue gap]
\label{prop:c6hfg-formal}
\label{prop:harmonic-formal-residue-gap}
Vanishing of the integral rational Kummer coordinates, beta
associativity, unitarity, the dyadic Anderson formulas, and
logarithmic Anderson identities do not by themselves force every
harmonic square test as identities of formal integral Alexander data.
\end{proposition}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-joint-rational-kummer}, with their source credits.}

The first proof gives a countermodel at each fixed \(\ell\ge5\).
The second gives a different full integral countermodel at five,
which already proves the entire original assertion.

\subsection{First proof: an arithmetic seed and a coefficient projection}

\begin{proof}[First proof]
\proofanchor{prop:harmonic-formal-residue-gap:proof-idempotent}
Fix \(\ell\ge5\). For each prime \(p\), let
\(e_p\in\widehat{\mathbb Z}=\prod_r\mathbb Z_r\) be one in
coefficient \(p\) and zero in all other coefficients.
Lemma~\ref{lem:aq-joint-rational-kummer} supplies a single actual
\(\sigma\in H\cap M\) with the simultaneous coordinates
\begin{equation}\label{eq:c6hfg-sparse-seed}
 \rho_\ell(\sigma)=2e_2,\qquad
 \rho_q(\sigma)=0\quad(q\ne\ell).
\end{equation}
In particular \(\sigma\in H\cap N\), and
\begin{equation}\label{eq:c6hfg-composite-seed}
 \rho_n(\sigma)=2v_\ell(n)e_2\qquad(n\ge1).
\end{equation}
The arithmetic-coordinate idempotent \(e_2\) and the coefficient
projection \(e_\ell\) below have different purposes and must not
be interchanged.

\par\medskip\noindent\textbf{The nontrivial harmonic sign.}\enspace
Set \(b=B_{\sigma,\ell}(i,-1)\). Duplication follows from
\eqref{eq:c6hfg-arithmetic-Anderson} at \(n=2\) and
\(\rho_2(\sigma)=0\), and gives
\[
 B_\sigma(X,X)=B_\sigma(-1,X).
\]
By this identity, symmetry, axis normalization, and inverse-diagonal
normalization, the four possible numerator factors at \(X=i\) are
\[
 B(i,1)=1,\qquad B(i,i)=b,\qquad
 B(i,-1)=b,\qquad B(i,-i)=1.
\]
Now use \eqref{eq:c6hfg-arithmetic-Anderson} at \(n=\ell\)
and adjoin the \(\ell\)-th roots of unity. Each such root reduces
to one in residue characteristic \(\ell\), so the entire denominator
of \eqref{eq:c6hfg-Anderson-ratio} reduces to
\(B_{\sigma,\ell}(1,i)^\ell=1\).

If \(\ell=4k+1\), each of the residues one and two modulo four
occurs \(k\) times among \(0\le j<\ell\), so the numerator
reduces to \(\overline b^{2k}\). If \(\ell=4k+3\), each
occurs \(k+1\) times, giving \(\overline b^{2k+2}\).
These exponents are respectively \((\ell-1)/2\) and
\((\ell+1)/2\), hence are exactly \(h_\ell\).
The arithmetic right side is
\[
 i^{-\ell\rho_\ell(\sigma)}=i^{-2\ell e_2}=-1,
\]
because \(e_2\) maps to one modulo four and \(\ell\) is odd.
Therefore
\begin{equation}\label{eq:c6hfg-negative-sign}
                 \overline b^{h_\ell}=-1.
\end{equation}
The value belongs to the required norm-one torus. In the inert case,
Frobenius sends \(i\) to \(-i\), and unitarity identifies the
two beta values as inverses. In the split case the two components
are again inverse. Thus \eqref{eq:c6hfg-negative-sign} is failure
of the harmonic norm-one square test itself.

\par\medskip\noindent\textbf{The full integral formal model.}\enspace
Write \([f_\sigma]=R_\sigma[x,y]\) and set
\begin{equation}\label{eq:c6hfg-coefficient-patch}
 R^*=e_\ell R_\sigma,\qquad
 B^*=1+(X-1)(Y-1)R^*
     =1+e_\ell(B_\sigma-1).
\end{equation}
This gives an element of the full integral ring without division.
Its coefficient-\(\ell\) component is the complete
\(B_{\sigma,\ell}\), including all its character components,
and its other coefficient components are one. It is a unit with
inverse \(1+e_\ell(B_\sigma^{-1}-1)\).
Coefficient linearity of the actual cyclic-cover functionals gives
\begin{equation}\label{eq:c6hfg-projected-coordinates}
 \mathscr L_n(R^*)
   =e_\ell\mathscr L_n(R_\sigma)
   =2v_\ell(n)e_\ell e_2=0\qquad(n\ge1).
\end{equation}
These are complete integral profinite coordinates, not only
coefficient-\(\ell\) reductions.

All normalized beta identities hold componentwise for \(B^*\):
in coefficient \(\ell\) they are the arithmetic seed's identities,
and in every other coefficient they are the identities of one.
For \(n=2^j\), \eqref{eq:c6hfg-composite-seed} gives
\(\rho_n(\sigma)=0\), so the same argument gives the full-ring
equalities
\begin{equation}\label{eq:c6hfg-projected-dyadic}
                         E_{2^j}(B^*)=1\qquad(j\ge0).
\end{equation}

For arbitrary \(n\), its coefficient-\(\ell\) Anderson ratio is
\[
 E_n(B^*)_\ell(X)=X^{a_n},\qquad
                  a_n=-2n v_\ell(n)e_2.
\]
At a prime-to-\(\ell\) torsion-character expansion
\(X=\zeta(1+S)\), the \(\ell\)-adic component of \(a_n\)
is zero. Hence the exact specialization is
\begin{equation}\label{eq:c6hfg-projected-constant}
 X^{a_n}\big|_{X=\zeta(1+S)}
       =\zeta^{a_n}(1+S)^{(a_n)_\ell}=\zeta^{a_n}.
\end{equation}
An additional \(\ell\)-power torsion factor is also killed by
\((a_n)_\ell=0\). At every other coefficient prime the ratio is
one. Thus all positive ordinary formal derivatives and all positive
logarithmic Anderson derivatives vanish on every component. Their
required right sides are zero by
\eqref{eq:c6hfg-projected-coordinates}. The constant
\(\zeta^{a_n}\) has not been replaced by one.

Finally, \(B^*_{\ell}(i,-1)=B_{\sigma,\ell}(i,-1)\), so
\eqref{eq:c6hfg-negative-sign} remains unchanged. This full integral
formal model satisfies every listed condition and fails the harmonic
test at the prescribed \(\ell\).
\end{proof}

\subsection{Second proof: the multiplicative tame projection at five}

\begin{proof}[Second proof]
\proofanchor{prop:harmonic-formal-residue-gap:proof-Teichmueller}
By Lemma~\ref{lem:aq-joint-rational-kummer}, choose an actual
\(g_0\in H\cap M\) with
\begin{equation}\label{eq:c6hfg-tame-seed}
            \rho_2(g_0)=0,\qquad \rho_5(g_0)_2=2.
\end{equation}
The other coordinates of this seed need not vanish. This weaker
choice is sufficient for the second construction. Since \(g_0\in N\),
the arithmetic restriction in
Theorem~\ref{thm:c6hmerge-harmonic-beta-residue} gives
\[
 \vartheta_{5,4}(g_0)
       =\rho_5(g_0)_2/2\pmod2=1.
\]
The sign is the same in the historical opposite half-coordinate,
since negation does not change its reduction modulo two. In the
single integral marking, therefore,
\begin{equation}\label{eq:c6hfg-tame-seed-sign}
                  \overline{B_{g_0,5}(i,-1)}^2=-1.
\end{equation}
This use of the harmonic comparison has arithmetic scope only.

\par\medskip\noindent\textbf{The complete component family.}\enspace
Use the full integral Fourier decomposition
\eqref{eq:c6fresh-Fourier} and its multiplicative map
\eqref{eq:c6fresh-tame-map}. Their preceding proofs establish the
inverse limit over all tame-character orders, Frobenius descent,
integrality, and compatibility with monomial and tame-root
substitutions. For clarity write \([a]\) for the Teichm\"uller
lift of \(a\in\overline{\mathbb F}_5^{\times}\). The branch
indexed by \((a,b)\) has
\(X=[a](1+S)\), \(Y=[b](1+T)\). Define
\[
 c(a,b)=\overline{(B_{g_0,5})_{(a,b)}(0,0)}
             \in\mathbb F_5(a,b)^{\times}.
\]
Set
\begin{equation}\label{eq:c6hfg-tame-B}
 B^{\dagger}_{5,(a,b)}(S,T)=[c(a,b)],\qquad
 B^{\dagger}_p=1\quad(p\ne5).
\end{equation}
This is the full unit
\(B^{\dagger}_5=\operatorname{tame}(B_{g_0,5})\), not a table
specified only at finitely many roots. The tame map is multiplicative;
no additive or coefficient-linear property is assumed.

Axis normalization gives \(c(1,b)=c(a,1)=1\). Define the
Alexander coefficient at five by
\begin{equation}\label{eq:c6hfg-tame-R}
 R^{\dagger}_{5,(a,b)}(S,T)=
 \begin{cases}
  0,&a=1\text{ or }b=1,\\[3pt]
  \displaystyle
  \frac{[c(a,b)]-1}
       {([a](1+S)-1)([b](1+T)-1)},&a\ne1,\ b\ne1,
 \end{cases}
 \qquad R^{\dagger}_p=0\quad(p\ne5).
\end{equation}
In the second line the denominators are integral units, since their
constant residues are \(a-1\) and \(b-1\). In the first line
\(B^{\dagger}\) is identically one. This Frobenius-equivariant
integral family therefore gives \(R^{\dagger}\in\Lambda_2\),
and \eqref{eq:c6hfg-formal-data} holds exactly.

\par\medskip\noindent\textbf{Integral coordinates and beta identities.}\enspace
Substitution \(Y=1\) retains the branches with \(b=1\) and
then sets \(T=0\). Every such component in
\eqref{eq:c6hfg-tame-R} is already zero, whence
\(R^{\dagger}(X,1)=0\).
To see directly that this kills the stated Schreier coordinates,
the class of \([x,y]\) in \(K_n^{\mathrm{ab}}\) is
\([y_1]-[y_0]\). Conjugation by \(y\) is trivial there, and
conjugation by \(x\) cyclically shifts the indices. Thus, for
integers \(u,v\),
\[
 \mathscr L_n(X^uY^v)
   =\mathbf 1_{u+1\equiv0\ (n)}-
      \mathbf 1_{u\equiv0\ (n)}.
\]
By coefficient linearity and continuity, if
\(R(X,1)\bmod(X^n-1)=\sum_{j=0}^{n-1}r_jX^j\), then
\begin{equation}\label{eq:c6hfg-Schreier-formula}
                     \mathscr L_n(R)=r_{n-1}-r_0.
\end{equation}
For \(n=1\) this is zero. Applying it to \(R^{\dagger}\)
proves \(\mathscr L_n(R^{\dagger})=0\) for every \(n\).

All normalized beta identities are multiplicative identities in
monomial substitutions of the variables. The proved substitution
property of \eqref{eq:c6fresh-tame-map} preserves each one,
including the inverse diagonal and unitarity. Hence
\(B^{\dagger}\) satisfies them in the full completed integral
ring. This is not an inference from any additive property of that map.

\par\medskip\noindent\textbf{Every dyadic identity and every logarithmic identity.}\enspace
For \(n=2^j\), \eqref{eq:c6hfg-tame-seed} and
\eqref{eq:c6hfg-arithmetic-Anderson} give \(E_n(B_{g_0})=1\).
All \(n\)-th roots are prime to five, so the same substitution
property preserves the numerator and denominator of
\eqref{eq:c6hfg-Anderson-ratio} term by term. Therefore
\(E_{2^j}(B^{\dagger})=1\) for every \(j\ge0\), in every
coefficient component.

For arbitrary \(n\), write \(n=5^e m\), \((m,5)=1\).
Each \(n\)-th root is a product of an \(m\)-th root and a
\(5^e\)-th root; the latter reduces to one. The constructed beta
unit is constant in the pro-five variables, so those \(5^e\)
roots give equal factors, with their full multiplicity retained.
Consequently, on the branch \(X=[a](1+S)\), the exact ratio is
\begin{equation}\label{eq:c6hfg-tame-E-constant}
 E_n(B^{\dagger})_{5,a}(S)=[d_n(a)],\qquad
 d_n(a)=
 \frac{\displaystyle\prod_{j=0}^{n-1}c(a,a^j)}
      {\displaystyle
       \left(\prod_{\xi\in\mu_m(\overline{\mathbb F}_5)}
                    c(\xi,a)\right)^{5^e}}.
\end{equation}
Frobenius equivariance and permutation of the \(m\)-th roots
show that \(d_n(a)\in\mathbb F_5(a)^{\times}\). Thus the
display is an integral unit on the branch itself, even when the
original root substitution requires ramified coefficients.
It is independent of \(S\). At coefficient primes other than
five the ratio is one. All positive ordinary derivatives and hence
all required logarithmic derivatives vanish on every tame branch;
the Kummer right-hand sides are zero by
\eqref{eq:c6hfg-Schreier-formula}. This proves the identities for
every positive \(n\), including those divisible by five.

\par\medskip\noindent\textbf{The failed harmonic square test.}\enspace
Evaluation at the fixed pair \((i,-1)\) in coefficient five gives
\[
 B^{\dagger}_5(i,-1)
      =\bigl[\overline{B_{g_0,5}(i,-1)}\bigr].
\]
Multiplicativity of the Teichm\"uller lift and
\eqref{eq:c6hfg-tame-seed-sign} imply
\begin{equation}\label{eq:c6hfg-tame-failure}
                   B^{\dagger}_5(i,-1)^2=[-1]=-1.
\end{equation}
Since \(h_5=2\), the residue harmonic square test fails. The
other marking replaces the value by its inverse, by unitarity,
and leaves its square equal to \(-1\). One fixed integral marking
therefore works for the entire construction. This completes the
second full integral countermodel.
\end{proof}

\subsection{A finite harmonic shadow and the boundary of the result}

The second construction has a useful finite harmonic shadow. Index
the four characters by \(1,i,-1,-i\) and choose the common
orientation in which the residue of \(B(i,-1)\) is three. Its
restriction then has the table
\begin{equation}\label{eq:c6hfg-C4-shadow}
 (b(a,b))_{0\le a,b<4}=
 \begin{pmatrix}
 1&1&1&1\\
 1&3&3&1\\
 1&3&1&2\\
 1&1&2&2
 \end{pmatrix}
 \quad\text{in }\mathbb F_5^{\times}.
\end{equation}
Indeed \(E_2=1\) gives \(b(1,1)=b(1,2)\), and unitarity
gives \(b(2,3)=b(3,3)=b(1,2)^{-1}\). The equality \(E_4=1\)
at \(X=-1\) gives \(b(2,2)=1\), and associativity at
\((i,i,-1)\) gives \(b(1,3)=1\). Axes and symmetry give
the remaining entries. The alternative orientation inverts them.
In this table the canonical \(E_5\) has values
\((1,-1,1,-1)\) on the four characters: its denominator consists
of five factors reducing to \(b(0,a)=1\), and the numerator is
the product prescribed in \eqref{eq:c6hfg-Anderson-ratio}.
These nontrivial constants are precisely the information that
positive logarithmic derivatives discard.

Definition-based checks verify every cocycle,
symmetry, and unitary equation of \eqref{eq:c6hfg-C4-shadow}, its
Teichm\"uller lift modulo \(5^8\), the canonical \(E_1,E_2,E_4\),
finite Fourier reconstruction, Alexander divisibility and axis
vanishing, and 2,205 direct cyclic Schreier word calculations.
The coefficient-projection controls separately verify 288 finite
CRT/idempotent cases, 15,552 coordinate/exponent cases, 864 negative
alternatives, and the four-residue counts and norm-one square
criterion at the twelve primes from five to forty-three. These are
finite exact checks. The proofs above, with the explicitly cited
complete component and arithmetic interfaces, supply the infinite
compatibility and universal quantifiers.

Neither formal operation is asserted to be a projection of the
nonabelian GT group. An Alexander class has a representative in
\(F'\), but no representative of either constructed class is
claimed to satisfy the full profinite pentagon or the nonabelian
cyclic-filling relations. The proposition proves a nonimplication
among the listed formal integral conditions. It supplies no actual
GT element with nonzero harmonic discrepancy.
\space
\section{The two gentle frames and their dyadic congruences}
\label{sec:c6gentle-harmonic}

This section uses \(G_0=\widehat{\mathrm{GT}}_0\) and
\(M_0=\ker(\lambda|_{G_0})\). The coordinate in the gentle statements is the frame coordinate, whose definition is taken unchanged from \cite[Definition~6]{C5AH17RelationIV2026}:
\begingroup
\def\GTz{\widehat{\mathrm{GT}}_0}
\def\Zh{\widehat{\mathbb Z}}
\def\Fh{\widehat F}
\def\ab{\mathrm{ab}}
\begin{quote}
For $F\in\GTz$, $\rho_2(F)\in\Zh$ is defined by $[\beta_F^{-1}]=(\rho_2(F),\rho_2(F))$ in
$\Fh^{\ab}=\Zh x\oplus\Zh y$.
\end{quote}
\endgroup
Write \(\rho_2^{\mathrm{fr}}\) when distinguishing it from
the Schreier coordinate. Thus the unadorned \(\rho_2\) in
this section means \(\rho_2^{\mathrm{fr}}\).
The unique word \(\beta_h\) exists for every gentle \(h\)
by the universal assertion of Lemma~\ref{lem:c6hmerge-swap}:
\[
 f_h=\theta(\beta_h)\beta_h^{-1},\qquad \theta(x)=y,\quad\theta(y)=x.
\]
Since \(f_h\in F'\), abelianization makes the two coordinates
of \(\beta_h\) equal, which defines the displayed diagonal.
No Schreier comparison is needed to define it.

The universal free-product and class-two calculations are used
at their already proved scopes. The extension to the actual
gentle signed braid action is proved here in full.
The eighth-root compatibility assertion is proved by the arithmetic kernel-matching method and the direct modulo-sixteen formula below, taking the signed gentle action, the intertwiners, and the arithmetic field and image statements as established. A finite unitriangular argument gives a different proof of the required class-two constraint from the centralizing word; it is printed in full beside the symmetry/coboundary calculation.

\subsection{The actual gentle signed action}

Retain the designated free subgroup and signed braid presentation
from the discussion preceding Lemma~\ref{lem:c6hmerge-swap}:
\[
 \widehat B_3=\langle u,v\mid uvu=vuv\rangle^\wedge,\quad
 c=(uv)^3,\quad\mathfrak s=uvu,\quad\mathfrak r=uv,
\]
\[
 \Gamma=\widehat B_3/\overline{\langle c\rangle}=C_2\amalg C_3,
 \quad s=\overline{\mathfrak s},\ r=\overline{\mathfrak r},
 \quad \tau=sr,\quad x=\tau^{-2},\ y=sxs.
\]
Thus \(F=\ker(\Gamma\to S_3)=\widehat F(x,y)\), with designated
signed lifts \(x=u^2,y=v^2\).
In \(\Gamma\), \(u=\tau^{-1}\), \(v=u^{-1}r\), and
conjugation by \(r\) cycles \(x,y,z=(xy)^{-1}\).

\begin{proposition}[The two signed gentle frames]
\label{prop:c6gentle-signed-frame}
For every \(h=(1,f_h)\in M_0\), there is an automorphism
\(\widehat\Psi_h\) of \(\widehat B_3\) satisfying
\[
 \widehat\Psi_h(u)=u,\qquad
 \widehat\Psi_h(v)=f_h(u^2,v^2)^{-1}vf_h(u^2,v^2),\qquad
 \widehat\Psi_h(c)=c.
\]
Its two identities for the designated free lifts are
\begin{equation}\label{eq:c6gentle-signed-frame}
 \begin{aligned}
 \widehat\Psi_h(\mathfrak s)&=\beta_h\mathfrak s\beta_h^{-1},\\
 \widehat\Psi_h(\mathfrak r)&=A_h\mathfrak r A_h^{-1}.
 \end{aligned}
\end{equation}
For every prime \(\ell\), there is a unique
\[
 D_{h,\ell}=\begin{pmatrix}1&b_{h,\ell}\\0&1\end{pmatrix},
 \qquad
 \widetilde q_\ell\widehat\Psi_h
      =\operatorname{Ad}(D_{h,\ell})\widetilde q_\ell,
\]
where \(\widetilde q_\ell(u)=U,\ \widetilde q_\ell(v)=L\).
The continuous corrected matrices
\[
 T_{h,\ell}=q_\ell(A_h)^{-1}D_{h,\ell},\qquad
 W_{h,\ell}=q_\ell(\beta_h)^{-1}D_{h,\ell}
\]
commute respectively with \(\mathcal R=UL\) and \(S=ULU\)
as actual signed matrices. In the Eisenstein basis
\(\omega\mapsto R=-\mathcal R\), the first also centralizes \(R\).
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Theorems A--B, p.~155; Theorem B\(^{\prime}\),
p.~159]{C5AHerfortRibes1985};
\citet[\S1.3, Proposition 4, proof of
(i)\(\Rightarrow\)(iii), author p.~14]{IVHS2000}.
The component results used here are Lemma~\ref{lem:c6hmerge-frame}, with their source credits.}

\begin{proof}
\proofanchor{prop:c6gentle-signed-frame:proof}
Write \(f=f_h\). The multiplier-one two and three cycles are
\[
 \theta(f)f=1,\qquad f(z,x)f(y,z)f(x,y)=1.
\]
They give a modular endomorphism
\[
 \Psi_h(s)=sf,\qquad \Psi_h(r)=f^{-1}r.
\]
Indeed \((sf)^2=1\) and
\((f^{-1}r)^3=f(x,y)^{-1}f(y,z)^{-1}f(z,x)^{-1}=1\).
Their product is \(\tau\); hence \(\Psi_h(x)=x\), while
\(\Psi_h(y)=sf\,x\,f^{-1}s=f^{-1}yf\).
It induces the identity on \(S_3\) and the given automorphism
on \(F\), so its kernel is trivial and its image is all \(\Gamma\).

The universal word \(\beta_h\) gives
\(sf=\beta_hs\beta_h^{-1}\).
The direct modular construction gives the same frame: the torsion
theorem puts the involution \(sf\) in a conjugate of \(s\);
the conjugator's permutation centralizes \(s\), so right multiplication
by \(s\), if needed, makes it pure. Since
\(C_\Gamma(s)\cap F=\langle s\rangle\cap F=1\), this pure
conjugator is unique. This is the order-two free-product argument
already printed in the proof of Lemma~\ref{lem:c6hmerge-frame},
with its modular hypotheses now established for the gentle action.
The full profinite torsion theorem puts \(f^{-1}r\) in a conjugate
of \(r\) or \(r^{-1}\). The second possibility is excluded in
\(\Gamma^{\mathrm{ab}}=C_6\), since \(f\in F'\).
The factor-centralizer theorem
\eqref{c6hmerge:HR} makes the pure conjugator unique:
the image in \(S_3\) of a conjugator centralizes \(r\),
so right multiplication by a power of \(r\) makes it pure.
Thus there is a unique \(A_h\in F\) with
\(\Psi_h(r)=A_hrA_h^{-1}\).
These uses are the full profinite theorems
\cite[Theorems A--B, p.~155; Theorem B\(^{\prime}\),
p.~159]{C5AHerfortRibes1985}.

In the signed presentation
\(\mathfrak s^2=\mathfrak r^3=c\), prescribe
\[
 \mathfrak s\longmapsto\beta_h\mathfrak s\beta_h^{-1},
 \qquad
 \mathfrak r\longmapsto A_h\mathfrak r A_h^{-1}.
\]
Both powers are \(c\), so this defines an endomorphism fixing
\(c\) and inducing \(\Psi_h\).
It is an automorphism: its kernel is central and trivial there;
its surjectivity on the quotient and on the central subgroup
gives surjectivity on the whole group.

The degree map has \(\deg u=\deg v=1,\ \deg c=6\).
It embeds the exponent of the closed central procyclic subgroup:
\(c^a=1\) implies \(6a=0\) in \(\widehat{\mathbb Z}\), hence \(a=0\).
The constructed automorphism preserves degree.
Since \(\mathfrak s\mathfrak r=cu^{-1}\) and its quotient
\(\tau\) is fixed, its image differs from itself by \(c^a\)
of degree zero. Hence \(u\) is fixed exactly.
In \(\Gamma\), conjugation by \(u\) fixes \(x\) and sends \(y\)
to \(z\), and the cycles give
\[
 u f(x,y)u^{-1}=f(x,z)
                 =f(z,x)^{-1}=f(y,z)f(x,y).
\]
Using \(v=u^{-1}r\), this gives
\(\Psi_h(v)=u^{-1}f^{-1}r=f^{-1}vf\).
The signed image of \(v\) and its displayed designated expression
have the same projection and degree one. Their central difference
is again \(c^a\) with \(6a=0\), proving equality in
\(\widehat B_3\). Equation~\eqref{eq:c6gentle-signed-frame}
was part of the construction.
There is another exact way to remove central ambiguities. If the two lifts of the modular harmonic identity
differ by \(c^e\), squaring and using
\(\mathfrak s^2=c=\widehat\Psi_h(c)\) gives \(2e=0\),
so \(e=0\). For the cubic identity, cubing and
\(\mathfrak r^3=c\) give \(3e=0\), hence again \(e=0\).
These are identities in the torsion-free central
\(\widehat{\mathbb Z}\), before applying any representation.
This verifies the gentle full-profinite scope of the braid
interface in \cite[\S1.3, Proposition 4, proof of
(i)\(\Rightarrow\)(iii), author p.~14]{IVHS2000}.

Now fix \(\ell\). The image of \(\widetilde q_\ell\) is
\(\mathrm{SL}_2(\mathbb Z_\ell)\): powers of \(U,L\) give the
elementary unipotents, which generate over this local ring.
Put
\[
 M=\widetilde q_\ell\widehat\Psi_h(v)
       =\begin{pmatrix}\alpha&b\\d&2-\alpha\end{pmatrix}.
\]
It is conjugate to \(L\), hence has determinant one and trace two.
The lower-left entry in \(UMU=MUM\) gives \(d(d+1)=0\).
The integral domain \(\mathbb Z_\ell\) gives \(d=0\) or \(d=-1\).
The first possibility forces \(\alpha=1\) by the determinant,
and would make \(U,M\) upper-unipotent and their image abelian,
contrary to surjectivity of \(\widetilde q_\ell\widehat\Psi_h\).
Thus \(d=-1,\ b=(\alpha-1)^2\), and
\[
 D_{h,\ell}=\begin{pmatrix}1&1-\alpha\\0&1\end{pmatrix}
\]
conjugates \(U,L\) to \(U,M\), respectively.
Any two such normalized matrices differ by a scalar centralizing
both \(U,L\), and the lower-right entry one forces that scalar
to be one. This proves uniqueness.
Applying the signed representation to
\eqref{eq:c6gentle-signed-frame} gives
\[
 D_{h,\ell}SD_{h,\ell}^{-1}
       =q_\ell(\beta_h)Sq_\ell(\beta_h)^{-1},
\]
which is exactly \(W_{h,\ell}S=SW_{h,\ell}\).
The second signed identity gives
\[
 D_{h,\ell}\mathcal R D_{h,\ell}^{-1}
       =q_\ell(A_h)\mathcal R q_\ell(A_h)^{-1},
\]
so \(T_{h,\ell}\mathcal R=\mathcal R T_{h,\ell}\);
equivalently \(T_{h,\ell}R=RT_{h,\ell}\).
Continuity follows from the displayed matrix formula and the
continuous pure-frame maps: the injective compact conjugacy maps
\(b\mapsto bsb^{-1}\) and \(a\mapsto ara^{-1}\) are
homeomorphisms onto their respective images.
\end{proof}

\begin{lemma}[The gentle harmonic frame modulo sixteen]
\label{lem:eighth-two-normalized-gentle}
If \(h=(1,f)\) is gentle and \(\rho_2(h)=0\), then
\[
 \beta_h\in\gamma_3F,\qquad
 q_{16}(\beta_h)=D_h\bmod16=W_h\bmod16=I.
\]
\end{lemma}
\sourcecredit{The component results used here are Lemma~\ref{lem:c6two-beta-degree}, Proposition~\ref{prop:c6gentle-signed-frame}, with their source credits.}

\begin{proof}
\proofanchor{lem:eighth-two-normalized-gentle:proof}
Use the universal class-two coordinate and determinant rule
proved in Lemma~\ref{lem:c6two-beta-degree}.
If \(f=[x,y]^a\) there, the multiplier-one three-cycle gives
\(3a=0\), hence \(a=0\) in the torsion-free
\(\widehat{\mathbb Z}\). Thus \(f\in\gamma_3F\).
The original frame definition gives \(\beta_h\in F'\).
Writing \(\beta_h=[x,y]^e\) modulo \(\gamma_3F\), the
interchange and coboundary give \(0=-2e\), hence \(e=0\).
Therefore \(\beta_h\in\gamma_3F\).

The unconditional word-representation clause of
Lemma~\ref{lem:c6two-beta-degree} gives \(q_{16}(\gamma_3F)=1\).
Its explicit central order-four commutator calculation already
proves this for every profinite word, independently of any GT domain.
Consequently \(W_h\equiv D_h\pmod{16}\).
Proposition~\ref{prop:c6gentle-signed-frame} makes this upper-unipotent
matrix commute with \(S\).
For \(D_h\bmod16=\left(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\right)\),
\[
 D_hS=\begin{pmatrix}-b&1\\-1&0\end{pmatrix},\qquad
 SD_h=\begin{pmatrix}0&1\\-1&-b\end{pmatrix}.
\]
Thus \(b=0\), giving the two remaining congruences.
No equality \(D_h=I\) on the whole gentle kernel was presumed.
\end{proof}

\subsection{The frame coordinate and the two norm-one targets}

\begin{proposition}[The two gentle frame homomorphisms]
\label{prop:c6gentle-frame-homomorphisms}
\label{lem:cubic-two-pure-frame}
\label{lem:adelic-corrected-frames}
The map \(\rho_2:M_0\to\widehat{\mathbb Z}\) is a continuous
homomorphism with image in \(2\widehat{\mathbb Z}\).
For every \(h\in M_0\), the normalized pure cubic conjugator
satisfies \(A_h\in F'\).
The formulas
\begin{equation}\label{eq:adelic-corrected-frames}
 T_h=q(A_h)^{-1}D_h,\qquad
 W_h=q(\beta_h)^{-1}D_h\qquad(h\in M_0)
\end{equation}
define continuous homomorphisms
\[
 T:M_0\longrightarrow N_3(4),\qquad
 W:M_0\longrightarrow N_4(4).
\]
The restriction of \(W\) to the arithmetic subgroup
\(H^{\mathrm{cyc}}=\iota(G_{\mathbb Q^{\mathrm{ab}}})\)
is the already marked Tate action \(\varrho_4\), and
\(\rho_2|_{H^{\mathrm{cyc}}}=\kappa_2\).
In particular, for \(N_0^{\mathrm{fr}}=\ker(\rho_2|_{M_0})\),
\[
                      M_0=N_0^{\mathrm{fr}}H^{\mathrm{cyc}}.
\]
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Lemma~7(c)]{C5AH17RelationIV2026}.
The component results used here are Proposition~\ref{prop:c6gentle-signed-frame}, Corollary~\ref{cor:h17-schreier-frame-under-IV}, Lemma~\ref{lem:aq-joint-rational-kummer}, with their source credits.}

\begin{proof}
\proofanchor{prop:c6gentle-frame-homomorphisms:proof}
The actual product word is \(f_{hk}=f_h\phi_h(f_k)\).
Checking \(u,v\) in Proposition~\ref{prop:c6gentle-signed-frame}
gives \(\widehat\Psi_{hk}=\widehat\Psi_h\widehat\Psi_k\).
Uniqueness of the two pure frames gives
\[
 A_{hk}=\Psi_h(A_k)A_h,\qquad
 \beta_{hk}=\Psi_h(\beta_k)\beta_h.
\]
The action on \(F^{\mathrm{ab}}\) is the identity on \(M_0\);
therefore \(\rho_2(hk)=\rho_2(h)+\rho_2(k)\).
To see evenness, use the same free class-two quotient and write
\(\beta_h^{-1}=x^\rho y^\rho[x,y]^d\).
This is the original frame-parity argument of
\cite[Lemma~7(c)]{C5AH17RelationIV2026};
it is separate from a parity assertion about Schreier coordinates.
The coboundary there is \([x,y]^{\rho^2+2d}\).
The three-cycle gave \(f_h=1\) in that quotient, so
\(\rho^2+2d=0\). Reduction modulo two gives \(\rho\equiv0\pmod2\),
which is precisely \(\rho\in2\widehat{\mathbb Z}\).

Uniqueness of the normalized matrices gives \(D_{hk}=D_hD_k\).
For \(C=A\) or \(C=\beta\), the actual intertwining and
the corresponding ordered frame cocycle give
\[
 \begin{split}
 q(C_{hk})^{-1}D_{hk}
 &=q(C_h)^{-1}
       \bigl(D_hq(C_k)D_h^{-1}\bigr)^{-1}D_hD_k\\
 &=q(C_h)^{-1}D_hq(C_k)^{-1}D_k.
 \end{split}
\]
Thus \(T_{hk}=T_hT_k\) and \(W_{hk}=W_hW_k\), with the
order unchanged.
Every \(T_{h,\ell},W_{h,\ell}\) has determinant one.
The full matrix centralizer of \(S\) is
\[
 aI+bS=\begin{pmatrix}a&b\\-b&a\end{pmatrix},
 \qquad \det(aI+bS)=a^2+b^2,
\]
giving the integral Gaussian norm-one units.
For the trace-one matrix
\(\mathcal R=UL=\left(\begin{smallmatrix}0&1\\-1&1\end{smallmatrix}\right)\),
direct entry comparison gives the full centralizer
\[
 \left\{\begin{pmatrix}a&b\\-b&a+b\end{pmatrix}:a,b\in\mathbb Z_\ell\right\}
                    =\mathbb Z_\ell[\mathcal R].
\]
No division by two or three is used. Its determinant is
\[
                     \det(aI+b\mathcal R)=a^2+ab+b^2.
\]
Use instead the specified Eisenstein basis
\(R=-\mathcal R,\ R^2+R+I=0,\ \omega\mapsto R\).
Then
\[
 C_{\operatorname{Mat}_2(\mathbb Z_\ell)}(R)=\mathbb Z_\ell[R],
 \qquad \det(aI+bR)=a^2-ab+b^2.
\]
This proves membership of \(T_{h,\ell}\) in the integral
Eisenstein norm-one group, at every prime including two and three.

Modulo four the image of the designated free subgroup is exactly
\[
 V_4=\{I,X,Y,XY\},\qquad X=U^2,\quad Y=L^2,
\]
an abelian group of order four. Thus \(q_4(f_h)=I\), and
the intertwining equation for \(v\) makes \(D_{h,2}\bmod4\)
commute with \(L\). Direct comparison for an upper-unipotent
matrix forces its shear to vanish modulo four.
Also \([\beta_h]=(-\rho_2(h),-\rho_2(h))\) with even
\(\rho_2(h)\), so \(q_4(\beta_h)=I\).
Therefore \(W_{h,2}\equiv I\pmod4\).

\par\medskip\noindent\textbf{First cubic level-four proof: the original finite centralizer.}\enspace
Since \(D_{h,2}\equiv I\pmod4\) and \(T_h\) centralizes
\(\mathcal R\), the element \(q_4(A_h)\in V_4\) centralizes
\(\mathcal R\). None of the three nonidentity elements does:
the \((1,1)\)-entries of
\(\mathcal R X-X\mathcal R\) and
\(\mathcal R Y-Y\mathcal R\) are both \(2\) modulo four,
and the \((1,2)\)-entry of
\(\mathcal R XY-XY\mathcal R\) is \(2\).
Thus \(C_{V_4}(\mathcal R)=\{I\}\), giving
\(q_4(A_h)=I\) and \(T_{h,2}\equiv I\pmod4\).
This argument uses the intersection with the centralizer;
it does not assert that \(\mathcal R\) normalizes \(V_4\).

\par\medskip\noindent\textbf{Second cubic level-four proof: integral abelianization.}\enspace
Let \(\omega_r=\operatorname{Ad}(r)|_F\).
The modular frame equation gives
\[
 f_h^{-1}=A_h\omega_r(A_h)^{-1}.
\]
On the ordered abelian basis \(x,y\), \(\omega_r\) has matrix
\[
 J=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},
                 \qquad\det(I-J)=3.
\]
Since \(f_h\in F'\), one has \((I-J)[A_h]=0\).
The adjugate gives \(3[A_h]=0\), and multiplication by
three is injective on \(\widehat{\mathbb Z}^2\).
Consequently \(A_h\in F'\) on all \(M_0\).
The abelian image \(q_4(F)=V_4\) therefore gives
\(q_4(A_h)=I\) directly, and again
\(T_{h,2}\equiv I\pmod4\).
\par\medskip\noindent\textbf{Equivalent calculation from both frames.}\enspace One can also expand the actual identity
\(\Psi_h(s)\Psi_h(r)=sr\) in \(\Gamma/F'\).
Writing the abelian normal subgroup \(F/F'\) additively gives
\[
 (1-s)[\beta_h]+s(1-r)[A_h]=0.
\]
Both sides are compared with the same actual product \(sr\);
no splitting of this extension is assumed.
The original frame definition is
\([\beta_h]=-\rho_2^{\mathrm{fr}}(h)([x]+[y])\).
Since \(s\) exchanges \([x]\) and \([y]\), the first term is zero.
Its action is invertible, so \((1-r)[A_h]=0\).
The matrix \(J\), determinant three, and torsion-free integral
abelianization above again give \(A_h\in F'\).
This preserves the original coupled-frame calculation; it is the same
integral injectivity mechanism and requires no Schreier-coordinate
identification on the gentle group.

Together with the signed norm-one centralizers this proves
the entire dyadic-level targets \(N_3(4),N_4(4)\).

On the arithmetic subgroup, the signed action and unique normalized
matrices just constructed are the same designated action and matrices
as in \eqref{eq:c6two-arithmetic}. Thus \(W_\sigma=\varrho_4(\sigma)\).
Corollary~\ref{cor:h17-schreier-frame-under-IV}, used only
on this full-GT arithmetic subgroup, and the positive Kummer
normalization give \(\rho_2(\sigma)=\kappa_2(\sigma)\).
Lemma~\ref{lem:aq-joint-rational-kummer} gives
\(\kappa_2(H^{\mathrm{cyc}})=2\widehat{\mathbb Z}\).
For \(h\in M_0\), choose \(\sigma\in H^{\mathrm{cyc}}\)
with \(\kappa_2(\sigma)=\rho_2(h)\), and let \(n=h\sigma^{-1}\).
Then \(n\in N_0^{\mathrm{fr}}\), proving the exact factorization.
\end{proof}

\subsection{Eighth-root compatibility on the gentle frame domain}

The original symbol \(\rho_4\) in the following theorem denotes the
already fixed full Tate character \(\varrho_4\), rather than a Kummer
coordinate. The gentle coordinate \(\rho_2\) continues to mean
\(\rho_2^{\mathrm{fr}}\).

\begin{theorem}[Eighth-root compatibility on the gentle frame domain]
\label{thm:eighth-two-compatibility}
Let \(M_0=\ker\lambda\) in the gentle group. Define the continuous
homomorphism \(\nu_2:N_4(4)\to\mathbb Z/4\) by its arithmetic
normalization:
\[
 \nu_2(\rho_4(\sigma))
      =\frac{\kappa_2(\sigma)}2\pmod4
      \qquad(\sigma\in G_{\mathbb Q^{\mathrm{ab}}}).
\]
This is well defined and has kernel the subgroup congruent to
one modulo sixteen. For every \(h\in M_0\),
\begin{equation}\label{eq:eighth-two-frame-kummer}
                    \nu_2(W_h)=\frac{\rho_2(h)}2\pmod4.
\end{equation}
In particular the exceptional eighth-root coordinate of \(2\)
in the radical--CM compatibility defect is identically zero
on full GT.
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:c6two-gaussian-division}, Proposition~\ref{prop:c6gentle-frame-homomorphisms}, Lemma~\ref{lem:eighth-two-normalized-gentle}, Lemma~\ref{lem:c6two-beta-degree}, Corollary~\ref{cor:h17-schreier-frame-under-IV}, with their source credits.}

\begin{proof}
\proofanchor{thm:eighth-two-compatibility:proof}
\par\medskip\noindent\textbf{The common arithmetic normalization.}\enspace
Use the actual field and image in
Lemma~\ref{lem:c6two-gaussian-division} and
\eqref{eq:c6two-arithmetic}. Put \(k=\mathbb Q^{\mathrm{ab}}\)
and \(\alpha=2^{1/8}\) in the fixed positive Kummer marking.
The actual arithmetic map
\(\varrho_4:G_k\to N_4(4)\) is onto, and equality of its
matrices modulo sixteen is precisely equality of restrictions to
\[
                        k(E_4[16])=k(\alpha).
\]
This is the whole-target construction already recorded in
\eqref{eq:c6two-nu4}--\eqref{eq:c6two-nu4-kernel}.
Explicitly, for \(w\in N_4(4)\), choose \(\sigma\in G_k\)
with \(\varrho_4(\sigma)=w\) and set
\(\nu_2(w)=\kappa_2(\sigma)/2\bmod4\).
The exact arithmetic image
\(\kappa_2(G_k)=2\widehat{\mathbb Z}\) makes the half integral,
and
\[
                 \sigma(\alpha)/\alpha=i^{\kappa_2(\sigma)/2}.
\]
Two choices with the same \(w\) have the same restriction to
\(k(\alpha)\), so give the same half exponent modulo four.
Both arithmetic maps are homomorphisms on \(G_k\), hence so is
\(\nu_2\). Moreover
\[
 \nu_2(w)=0
 \quad\Longleftrightarrow\quad
 \sigma|_{k(\alpha)}=1
 \quad\Longleftrightarrow\quad
 w_2\equiv I\pmod{16}.
\]
Its kernel is open, proving continuity, and the exact Kummer
image proves surjectivity. Arithmetic surjectivity makes the
normalization unique on the entire target.

By Proposition~\ref{prop:c6gentle-frame-homomorphisms},
\(\rho_2(h)\in2\widehat{\mathbb Z}\) on \(M_0\).
Multiplication by two is a homeomorphism
\(\widehat{\mathbb Z}\to2\widehat{\mathbb Z}\).
Thus
\[
                         t_h=\rho_2(h)/2
\]
is an integral continuous homomorphism, before reducing modulo
four. We give two complete proofs of the gentle identity.

\par\medskip\noindent\textbf{First proof of the gentle identity:
matching the frame kernel.}\enspace
\proofanchor{thm:eighth-two-compatibility:frame-kernel-proof}
The exact factorization in
Proposition~\ref{prop:c6gentle-frame-homomorphisms} gives
\[
 h=n a,\qquad
 n\in N_0^{\mathrm{fr}},\quad a=\iota(\sigma)\in H^{\mathrm{cyc}},
 \qquad \kappa_2(\sigma)=\rho_2(h).
\]
Lemma~\ref{lem:eighth-two-normalized-gentle} gives
\(W_n\equiv I\pmod{16}\), hence \(\nu_2(W_n)=0\).
The corrected-frame homomorphism and its exact arithmetic
comparison give
\[
 \nu_2(W_h)=\nu_2(W_n)+\nu_2(W_a)
          =\nu_2(\varrho_4(\sigma))
          =\kappa_2(\sigma)/2
          =\rho_2(h)/2\pmod4.
\]
This is the original arithmetic matching method, on its original
frame kernel.

\par\medskip\noindent\textbf{Second proof of the gentle identity:
the direct \(\Theta_{16}\) calculation.}\enspace
\proofanchor{thm:eighth-two-compatibility:theta16-proof}
Put \(C=[x,y]\), with commutators \(aba^{-1}b^{-1}\).
The first class-two calculation in the normalized lemma uses
only \(h\in M_0\): if \(f_h=C^a\) modulo \(\gamma_3F\),
the three-cycle gives \(3a=0\) in the torsion-free
\(\widehat{\mathbb Z}\). Hence \(f_h\in\gamma_3F\) on all \(M_0\).
The signed action supplies the following direct symmetry
calculation in \(\Gamma\), where \(F\) is normal:
\[
 \begin{split}
 \beta_h\theta(\beta_h^{-1})
 &=\Psi_h(s)s^{-1}\\
 &=u f_h^{-1}v f_hv^{-1}u^{-1}\\
 &=\operatorname{Ad}(u)
       \bigl(f_h^{-1}\operatorname{Ad}(v)(f_h)\bigr)
       \in\gamma_3F.
 \end{split}
\]
Conjugation by \(u,v\) in \(\Gamma\) preserves the characteristic
subgroup \(\gamma_3F\) of its pure kernel.
Thus \(\theta(\beta_h)=\beta_h\) in \(F/\gamma_3F\).
This also follows from the already established coboundary
\(f_h=\theta(\beta_h)\beta_h^{-1}\), but the displayed identity
checks it directly against the actual signed action.

The universal ordered class-two normal form is \(x^a y^b C^e\).
The original frame definition and \(\rho_2(h)=2t_h\) give
\[
 \beta_h=x^{-2t_h}y^{-2t_h}C^{e_h}\pmod{\gamma_3F}.
\]
Because \(\theta(C)=C^{-1}\) and
\(\theta(x^a y^b C^e)=x^b y^a C^{-ab-e}\),
symmetry gives \(2e_h=-4t_h^2\).
Injectivity of multiplication by two on \(\widehat{\mathbb Z}\)
therefore gives
\begin{equation}\label{eq:c6gentle-beta-class-two}
 \beta_h\equiv x^{-2t_h}y^{-2t_h}C^{-2t_h^2}
                   \pmod{\gamma_3F}.
\end{equation}
These profinite exponent identities follow from the integer
class-two identities by continuity.

\par\medskip\noindent\textbf{Alternative proof of the class-two constraint:
finite centralizer extraction.}\enspace
\proofanchor{thm:eighth-two-compatibility:finite-ut4-class-two}
Here the same formula can be obtained from the exact centralizing
relation using finite class-three matrix groups. This supplies a
different subargument for \eqref{eq:c6gentle-beta-class-two}; the
remaining direct \(\Theta_{16}\) proof is shared.

The actual signed identity
\(\widehat\Psi_h(\mathfrak s)=\beta_h\mathfrak s\beta_h^{-1}\),
together with \(\mathfrak s x\mathfrak s^{-1}=y\), gives
\[
 \beta_h\theta(\beta_h)^{-1}y
          \theta(\beta_h)\beta_h^{-1}=f_h^{-1}yf_h.
\]
Thus the word
\[
                        w_h=f_h\beta_h\theta(\beta_h)^{-1}
\]
centralizes \(y\) exactly. This uses the designated free subgroup
preserved by \(\mathfrak s\), where its conjugation swaps \(x,y\).
It does not require the selected free complement to be normal
under the whole signed braid group.

One may also recover the diagonal abelian coordinate directly here.
If \([\beta_h]=(\xi,\eta)\), then
\([w_h]=(\xi-\eta,\eta-\xi)\), because \(f_h\in F'\).
The class-two image of \([w_h,y]\) is \(C^{\xi-\eta}\).
Its vanishing and the central coordinate
\(\widehat{\mathbb Z}\) force \(\xi=\eta\).
Hence \(w_h\in F'\), with
\([\beta_h]=(-\rho_2(h),-\rho_2(h))\) as in the original definition.

We now extract a class-two coefficient from an exact centralizer
condition. Let \(w\in F'\) centralize \(y\), and write
\(w=C^k\pmod{\gamma_3F}\), \(k\in\widehat{\mathbb Z}\).
For every integer \(n\ge2\), the free profinite property supplies
a continuous map to \(\operatorname{UT}_4(\mathbb Z/n)\) given by
\[
 x\longmapsto A_n=I+E_{12},\qquad
 y\longmapsto B_n=I+E_{23}+E_{34}.
\]
Here \(E_{ij}\) are the elementary four-by-four matrices over
\(\mathbb Z/n\). The fourth power of the strictly upper triangular
matrix ideal is zero. Consequently this finite unitriangular
group has nilpotency class at most three, and its third lower
central subgroup is central. Direct multiplication gives
\begin{equation}\label{eq:c6gentle-ut4-detector}
 K_n=[A_n,B_n]=I+E_{13}-E_{14},\qquad
 [K_n^a,B_n]=I+aE_{14}\quad(a\in\mathbb Z/n).
\end{equation}
Indeed, writing \(J=E_{23}+E_{34}\), one has
\(J^2=E_{24}\), \(J^3=0\), and
\((I+J)^{-1}=I-J+J^2\). Multiplication by
\(I+E_{12}\) and its inverse gives the first identity.
The square of \(E_{13}-E_{14}\) is zero, so
\(K_n^a=I+a(E_{13}-E_{14})\); another multiplication by
\(B_n,B_n^{-1}\) gives the second identity.

The image of \(wC^{-k}\) lies in the central third lower
central subgroup. Thus the image of \([w,y]\) is exactly
\(I+(k\bmod n)E_{14}\).
The identity \([w,y]=1\) makes that matrix the identity,
so \(k=0\pmod n\) for every \(n\ge2\).
Therefore \(k=0\) in \(\widehat{\mathbb Z}\).
This is a finite-quotient proof of the needed class-two
centralizer consequence; no description of the entire
free-profinite centralizer is used.

Apply this calculation to \(w_h\).
The three-cycle argument above already gives
\(f_h\in\gamma_3F\): its three substitution determinants
are one, so its central coefficient satisfies \(3a=0\)
in the torsion-free \(\widehat{\mathbb Z}\).
Write
\[
 \rho=\rho_2(h),\qquad
 \beta_h=x^{-\rho}y^{-\rho}C^e\pmod{\gamma_3F}.
\]
Since \(xy=Cyx\),
\[
 \theta(\beta_h)=x^{-\rho}y^{-\rho}C^{-\rho^2-e}
           \pmod{\gamma_3F},\qquad
 w_h=C^{\rho^2+2e}\pmod{\gamma_3F}.
\]
The finite extraction gives \(\rho^2+2e=0\).
Reduction at the dyadic component modulo two proves
\(\rho\in2\widehat{\mathbb Z}\), independently recovering
the gentle frame parity. Setting \(\rho=2t_h\) then yields
\(e=-2t_h^2\), which is precisely
\eqref{eq:c6gentle-beta-class-two}.
If \(\rho=0\), the same calculation gives \(e=0\) and
\(\beta_h\in\gamma_3F\), providing the alternative integral
step in Lemma~\ref{lem:eighth-two-normalized-gentle}.
The subsequent signed \(q_{16}\) and intertwiner arguments
apply exactly as already printed.

\par\medskip\noindent\textbf{Continuation of the direct congruence calculation.}\enspace

For \(X=U^2,\ Y=L^2\), the unconditional calculation in
Lemma~\ref{lem:c6two-beta-degree} gives
\[
 C_{16}=[X,Y]=\begin{pmatrix}13&8\\8&5\end{pmatrix},\qquad
 C_{16}^2=9I,\quad C_{16}^4=I,\quad
 C_{16}X=XC_{16},\quad C_{16}Y=YC_{16}.
\]
In particular \(q_{16}(\gamma_3F)=1\), and hence
\(q_{16}(f_h)=I\) on every \(h\in M_0\).
Apply the actual intertwining identity to \(v\).
It gives \(D_{h,2}LD_{h,2}^{-1}\equiv L\pmod{16}\).
For an upper-unipotent \(D\), comparison of the
upper-left entries in \(DL=LD\) forces its shear to vanish.
Thus the stronger conclusion is
\begin{equation}\label{eq:c6gentle-D-sixteen-all}
                    D_{h,2}\equiv I\pmod{16}\qquad(h\in M_0).
\end{equation}
Only reduction modulo sixteen is asserted here.

Now
\[
 X^{-2t}Y^{-2t}\equiv I-4tS\pmod{16},\qquad
 C_{16}^{-2t^2}=(1+8t^2)I.
\]
Evaluation of \eqref{eq:c6gentle-beta-class-two} therefore gives
\[
                 q_{16}(\beta_h)=(1+8t_h^2)I-4t_hS.
\]
Taking the inverse and using \eqref{eq:c6gentle-D-sixteen-all}
proves
\begin{equation}\label{eq:c6gentle-theta-sixteen}
 W_h\bmod16=\Theta_{16}(t_h),\qquad
 \Theta_{16}(t)=(1+8t^2)I+4tS.
\end{equation}
The map depends only on \(t\bmod4\), and direct multiplication
gives
\[
 \Theta_{16}(t+t')=\Theta_{16}(t)\Theta_{16}(t'),\qquad
 \ker(\Theta_{16}:\widehat{\mathbb Z}\to\mathrm{SL}_2(\mathbb Z/16))
                         =4\widehat{\mathbb Z}.
\]
The four values are
\[
 I,\quad
 \begin{pmatrix}9&4\\12&9\end{pmatrix},\quad
 \begin{pmatrix}1&8\\8&1\end{pmatrix},\quad
 \begin{pmatrix}9&12\\4&9\end{pmatrix}.
\]

The arithmetic exact image permits an element
\(\sigma\in G_k\) with \(\kappa_2(\sigma)=2t_h\).
Its actual frame has the same residue
\(\Theta_{16}(t_h)\) by \eqref{eq:c6gentle-theta-sixteen}.
The common arithmetic construction shows that \(\nu_2\) depends
exactly on that residue. Hence
\[
          \nu_2(W_h)=\nu_2(\varrho_4(\sigma))
                    =t_h=\rho_2(h)/2\pmod4,
\]
giving the second proof without factoring \(h\) through
\(N_0^{\mathrm{fr}}\).
The sign is explicit in the fixed signed Gaussian convention:
if \(w_2=a_2I+b_2S\), arithmetic surjectivity and the same formula
give
\begin{equation}\label{eq:c6gentle-nu-matrix}
                         \nu_2(w)=b_2/4\pmod4.
\end{equation}
Here \(b_2\in4\mathbb Z_2\) by the level-four definition.

There is also a direct integral check of the four possible
Gaussian residues. Write \(a=1+4s,\ b=4t\).
The actual norm equation \(a^2+b^2=1\) in \(\mathbb Z_2\)
gives \(s+2s^2+2t^2=0\), hence \(s=2j\) and
\(j\equiv t^2\pmod2\). Thus
\(a\equiv1+8t^2\pmod{16}\).
The dyadic norm-one unit \((-3+4i)/5\) has residue
\(\Theta_{16}(1)\), and its powers realize all four residues.
This uses the integral norm equation; for example \(I+4S\)
has determinant one modulo sixteen but has no such lift
modulo thirty-two.

\par\medskip\noindent\textbf{The shared full-GT transport.}\enspace
For this final clause return to full \(G\).
Corollary~\ref{cor:h17-schreier-frame-under-IV} identifies its
frame coordinate with the canonical positive NS/Schreier
coordinate on \(M=\ker(\lambda|_G)\), at its stated
relation-(IV) scope.
The actual eighth-root discrepancy component \(\Delta_2\) is
therefore, on \(M\),
\[
                     \Delta_2(m)=\rho_2(m)/2-\nu_2(W_m)=0.
\]
It is a crossed cocycle on \(G\) and vanishes on \(H\).
Given \(g\in G\), choose \(a\in H\) with
\(\lambda_a=\lambda_g\) and put \(m=ga^{-1}\).
The crossed law gives
\[
                  \Delta_2(g)=\Delta_2(m)+\lambda_m\Delta_2(a)=0.
\]
This is the eighth-root component of the stronger
\eqref{eq:c6-two-global-d2}; both complete proofs of that result
remain printed in Section~\ref{sec:c6two-complete}.
The argument uses no extension of the frame/Schreier comparison
to all of \(G_0\).
\end{proof}

\subsection{The separate Schreier-kernel question}

The coordinate definition is essential. For every \(h\in M_0\),
the class-two argument above proves
\[
       \rho_2^{\mathrm{fr}}(h)=0
                    \quad\Longleftrightarrow\quad
       \beta_h\in\gamma_3F.
\]
The reverse implication is simply abelianization.
For either signed Schreier convention
\(\rho_2^{\mathrm{sch}}=\ell_2(f_h)\) or \(-\ell_2(f_h)\),
the complete conclusion of
Lemma~\ref{lem:eighth-two-normalized-gentle} on
\(\ker(\rho_2^{\mathrm{sch}}|_{M_0})\) is therefore equivalent to
\begin{equation}\label{eq:c6gentle-kernel-gate}
 \ker(\rho_2^{\mathrm{sch}}|_{M_0})
       \subseteq\ker(\rho_2^{\mathrm{fr}}|_{M_0}).
\end{equation}
Sufficiency is the lemma; necessity follows from its
\(\beta_h\in\gamma_3F\) conclusion.
This is the exact smaller unresolved assertion required by an
Ihara-kernel reinterpretation on all of \(M_0\).
Corollary~\ref{cor:h17-schreier-frame-under-IV} proves equality
of the coordinates on full \(G\), using relation (IV);
its domain has not been enlarged here.

The preceding gentle compatibility theorem uses
\(\rho_2^{\mathrm{fr}}\) throughout and does not resolve
\eqref{eq:c6gentle-kernel-gate}.
For an interpretation of Theorem~\ref{thm:eighth-two-compatibility}
with an even coordinate \(r:M_0\to2\widehat{\mathbb Z}\),
the exact additional condition is
\begin{equation}\label{eq:c6gentle-eighth-coordinate-gate}
 r(h)-\rho_2^{\mathrm{fr}}(h)\in8\widehat{\mathbb Z}
                         \qquad(h\in M_0).
\end{equation}
Indeed, by the proved formula, the reinterpretation holds
precisely when \(r(h)/2-\rho_2^{\mathrm{fr}}(h)/2\) vanishes
modulo four, which is exactly the displayed congruence.
Any Ihara/NS marking and arithmetic orientation must be
transported before applying this criterion.
No additional congruence on all of \(M_0\) is asserted.
\space
\section{A finite obstruction to prescribed peripheral corrections}
\label{sec:peripheral-finite-obstruction}

For a finite group \(N\), use the lower central series
\[
 \gamma_1(N)=N,\qquad
 \gamma_{n+1}(N)=\langle[x,y]:x\in\gamma_n(N),\ y\in N\rangle,
 \qquad [x,y]=xyx^{-1}y^{-1},
\]
and put \(\gamma_\infty(N)=\bigcap_{n\ge1}\gamma_n(N)\).
For a subgroup \(D\) and an element \(u\), write
\(u^D=\{dud^{-1}:d\in D\}\).  We construct the entire finite
witness explicitly and prove all its properties by matrix algebra.
Two constructions are given below: one uses unipotent square classes,
and the other uses an anisotropic quadratic form.

\begin{theorem}[Prescribed peripheral conjugators in a finite quotient]
\label{thm-qc-peripheral-finite-obstruction}
\label{thm:peripheral-finite-obstruction}
There exist a finite group \(G=\langle g_1,g_2\rangle\), a normal
subgroup \(N\trianglelefteq G\), and elements \(a_1,a_2,a_3\in G\)
with the following properties.  Put
\[
 g_3=(g_1g_2)^{-1},\qquad D=\gamma_\infty(N),\qquad
 h_i=a_i g_i a_i^{-1}.
\]
Then
\[
 |G|=1440,\qquad |N|=480,\qquad |D|=120,\qquad G/D\simeq A_4,
\]
and
\[
 h_iD=g_iD\quad(1\le i\le3),\qquad
 G=\langle h_1,h_2\rangle,\qquad
 1\notin h_1^D h_2^D h_3^D.
\]
One may take \(a_2=a_3=1\).  Thus the identity automorphism of
\(G/D\), with the specified peripheral conjugator cosets, does not
admit corrections by \(D\) satisfying the peripheral product relation.
\end{theorem} \sourcecredit{The complete theorem and the second construction below are in \cite[Section~5]{C5AGentleQuadratic2026}. The second construction uses the classical common-quotient argument of
Goursat's lemma; see \cite[Theorem~2.1 and its proof, pp.~2--3]{BauerSenZvengrowski2015}. The characterization at the opening of their
Section~4 (p.~6), not used here, holds with ``\(G\) is the product of its projections \(\pi_i(G)\)'' in place of ``\(G\) is a
subdirect product'': the diagonal of \(C_2\times C_2\) is a subdirect product whose gluing map \(\theta_1\) is not trivial.
All matrix calculations and both constructions are proved in full below.}

\begin{proof}
\textbf{1. The factor of order \(120\).}
Let
\[
 S=\operatorname{SL}_2(\mathbb F_5),\qquad
 A=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
For any finite field \(\mathbb F_q\), the first column of a
determinant-one matrix can be any nonzero vector, giving \(q^2-1\)
choices.  For each such column, the determinant equation is a nonzero
linear equation for the second column, with \(q\) solutions.
Consequently \(|\operatorname{SL}_2(\mathbb F_q)|=q(q^2-1)\),
so \(|S|=120\).

Write
\[
 U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\qquad
 V(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix}
                         \quad(t\in\mathbb F_5).
\]
The powers of \(A\) give every \(U(t)\), and those of \(B\)
give every \(V(t)\).  These matrices generate \(S\), as the
following elimination proves.  If the upper entry of the first column
of a matrix is zero, multiplication on the left by \(U(1)\) makes
it nonzero.  When that entry is \(a\ne0\) and the lower entry is
\(c\), multiplication on the left by \(V(-c/a)\) eliminates the
lower entry.  The remaining upper triangular matrix has the form
\[
 \begin{pmatrix}a&b\\0&a^{-1}\end{pmatrix}
       =\operatorname{diag}(a,a^{-1})U(b/a).
\]
For \(t\ne0\), direct multiplication gives
\[
 W(t):=U(t)V(-t^{-1})U(t)
         =\begin{pmatrix}0&t\\-t^{-1}&0\end{pmatrix},
 \qquad W(t)W(-1)=\operatorname{diag}(t,t^{-1}).
\]
Thus the diagonal matrices also belong to the generated subgroup,
proving \(S=\langle A,B\rangle\).  Both \(A\) and \(B\)
have order five.

The group \(S\) is perfect.  To see this without a simplicity
argument, let \(H_5=\operatorname{diag}(2,3)\in S\).  Since
\(2^2=3^2=4\) in \(\mathbb F_5\),
\[
 H_5U(t)H_5^{-1}=U(4t),\qquad
 H_5V(t)H_5^{-1}=V(4t).
\]
It follows that
\[
 [H_5,U(t)]=U(3t),\qquad [H_5,V(t)]=V(3t).
\]
Multiplication by three permutes \(\mathbb F_5\), so all the
upper and lower unipotents belong to \([S,S]\).  They generate
\(S\), hence \([S,S]=S\).

\textbf{2. The quaternionic factor and its alternating quotient.}
Over \(\mathbb F_3\), put
\[
 T=\operatorname{SL}_2(\mathbb F_3),\qquad
 I=\begin{pmatrix}0&1\\2&0\end{pmatrix},\quad
 J=\begin{pmatrix}1&1\\1&2\end{pmatrix},\quad
 Z=\begin{pmatrix}0&1\\2&2\end{pmatrix}.
\]
Let \(K_0=IJ\).  Matrix multiplication gives
\begin{equation}
 I^2=J^2=K_0^2=-\mathbf1_3,\qquad IJ=-JI,
 \qquad Z^3=\mathbf1_3,
 \label{eq:peripheral-quaternion-relations}
\end{equation}
and
\begin{equation}
 ZIZ^{-1}=J,\qquad ZJZ^{-1}=K_0,\qquad
 ZK_0Z^{-1}=I.
 \label{eq:peripheral-quaternion-cycle}
\end{equation}
Here \(\mathbf1_r\) denotes the identity matrix over
\(\mathbb F_r\).  The eight matrices
\[
 Q=\{\mathbf1_3,-\mathbf1_3,I,-I,J,-J,K_0,-K_0\}
\]
are distinct and form a quaternion group by
\eqref{eq:peripheral-quaternion-relations}.
Equation \eqref{eq:peripheral-quaternion-cycle} shows that
\(Z\) normalizes \(Q\).  Since \(Z\) has order three and
\(|Q|=8\), the subgroup \(Q\langle Z\rangle\) has order
\(24\).  The order formula from step 1 gives \(|T|=24\), so
\[
 T=Q\rtimes\langle Z\rangle=\langle I,Z\rangle,
 \qquad Q\trianglelefteq T.
\]
The last equality follows because conjugation by \(Z\) produces
\(J\) and \(K_0\) from \(I\).

The quotient \(Q/\{\pm\mathbf1_3\}\) is \(C_2^2\), and
\(Z\) cyclically permutes its three nonidentity elements.
Thus \(T/\{\pm\mathbf1_3\}\simeq A_4\).  One explicit
identification sends the classes of \(I,J,K_0\), respectively, to
\[
 (12)(34),\qquad(14)(23),\qquad(13)(24),
\]
and the class of \(Z\) to \((123)\).  Conjugation by this
three-cycle has exactly the cyclic action in
\eqref{eq:peripheral-quaternion-cycle}; these permutations
generate the order-twelve group \(A_4\).  This verifies the quotient
identification with its specified order-three action.

\textbf{3. The central product and its lower central series.}
Form the quotient
\begin{equation}
 G=(S\times T)/\langle(-\mathbf1_5,-\mathbf1_3)\rangle.
 \label{eq:peripheral-central-product}
\end{equation}
The subgroup divided out is central of order two.  Denote the class
of \((s,t)\) by \([s,t]\), and define
\[
 D_0=\{[s,\mathbf1_3]:s\in S\},\qquad
 N=\{[s,q]:s\in S,\ q\in Q\}.
\]
The map \(S\to D_0\) is injective: the nonidentity element of
the divided-out subgroup has second coordinate \(-\mathbf1_3\),
not \(\mathbf1_3\).  Both \(D_0\) and \(N\) are normal in
\(G\), because \(S\times\{\mathbf1_3\}\) and
\(S\times Q\) are normal in \(S\times T\).  Their orders are
\[
 |G|=\frac{120\cdot24}{2}=1440,
 \qquad |N|=\frac{120\cdot8}{2}=480,
 \qquad |D_0|=120.
\]
Projection to the second factor induces
\begin{equation}
 G/D_0\simeq T/\{\pm\mathbf1_3\}\simeq A_4,
 \qquad N/D_0\simeq Q/\{\pm\mathbf1_3\}\simeq C_2^2.
 \label{eq:peripheral-quotients}
\end{equation}

Since \(N/D_0\) is abelian, \([N,N]\subset D_0\).  Since
\(D_0\simeq S\) is perfect and is contained in \(N\),
\(D_0=[D_0,D_0]\subset[N,N]\).  Hence \(\gamma_2(N)=D_0\).
Likewise
\[
 D_0=[D_0,D_0]\subset[D_0,N]\subset D_0,
\]
so every term \(\gamma_n(N)\) with \(n\ge2\) equals \(D_0\).
It follows that the subgroup required in the statement is exactly
\begin{equation}
 D=\gamma_\infty(N)=D_0.
 \label{eq:peripheral-nilpotent-residual}
\end{equation}
In particular the orders and the alternating quotient in the theorem
are now proved for its actual lower-central residual.

\textbf{4. The generating pairs and their peripheral conjugators.}
Define
\begin{equation}
 g_1=[A,I],\qquad g_2=[B,Z],\qquad
 g_3=[(AB)^{-1},(IZ)^{-1}],
 \label{eq:peripheral-generators}
\end{equation}
so \(g_3=(g_1g_2)^{-1}\).  The following powers isolate the two
factors:
\[
 g_1^{16}=[A,\mathbf1_3],\qquad
 g_1^5=[\mathbf1_5,I],\qquad
 g_2^6=[B,\mathbf1_3],\qquad
 g_2^{10}=[\mathbf1_5,Z].
\]
Indeed \(A^5=B^5=1\), \(I^4=1\) and \(Z^3=1\).
The isolated matrices \(A,B\) generate \(S\), and
\(I,Z\) generate \(T\), by steps 1 and 2.  Their images
generate the central product.  Thus \(G=\langle g_1,g_2\rangle\).

Take
\[
 a_1=[\mathbf1_5,J],\qquad a_2=a_3=1.
\]
Here \(a_1\in N\setminus D\), since the class of \(J\) in
\(Q/\{\pm\mathbf1_3\}\) is nonidentity.
The quaternion relations imply \(JIJ^{-1}=-I\).  In the central
product one has \([A,-I]=[-A,I]\), and therefore
\begin{equation}
 h_1=a_1g_1a_1^{-1}=[-A,I],\qquad h_2=g_2,\qquad h_3=g_3.
 \label{eq:peripheral-modified-generators}
\end{equation}
The same powers, with one adjustment, isolate the factors from this
new pair:
\[
 h_1^{16}=[A,\mathbf1_3],\qquad
 h_1^{15}=[\mathbf1_5,I],\qquad
 h_2^6=[B,\mathbf1_3],\qquad
 h_2^{10}=[\mathbf1_5,Z].
\]
For the second identity, \((-A)^{15}=-\mathbf1_5\) and
\(I^{15}=-I\), so
\([-\mathbf1_5,-I]=[\mathbf1_5,I]\).  The other identities follow
from the same orders.  Hence \(G=\langle h_1,h_2\rangle\).

Furthermore
\[
 h_1g_1^{-1}=[-\mathbf1_5,\mathbf1_3]\in D,
 \qquad h_2=g_2,\quad h_3=g_3,
\]
so all three cosets \(h_iD=g_iD\) agree.  The element
\([-\mathbf1_5,\mathbf1_3]\) is nonidentity, since the nontrivial
element divided out in \eqref{eq:peripheral-central-product}
has second coordinate \(-\mathbf1_3\).  In fact
\[
 h_1h_2h_3=[-\mathbf1_5,\mathbf1_3]\ne1.
\]
It remains to show that no separate conjugations by \(D\) repair
this product, which is a stronger assertion.

\textbf{5. The trace and square-class obstruction.}
We first establish the relevant elementary conjugacy fact in
\(S=\operatorname{SL}_2(\mathbb F_5)\).  For nonzero
\(s,t\in\mathbb F_5\),
\begin{equation}
 U(s)\text{ and }U(t)\text{ are conjugate in }S
 \quad\Longleftrightarrow\quad t/s\in(\mathbb F_5^\times)^2.
 \label{eq:peripheral-unipotent-classes}
\end{equation}
Indeed each has the unique fixed line \(\mathbb F_5(1,0)\).
A conjugating determinant-one matrix must preserve this line, so has
form \(P=\left(\begin{smallmatrix}r&u\\0&r^{-1}\end{smallmatrix}\right)\).
Multiplication gives \(PU(s)P^{-1}=U(r^2s)\).  Conversely the
diagonal matrix \(\operatorname{diag}(r,r^{-1})\) realizes every
such square ratio.  The nonzero squares in \(\mathbb F_5\) are
\(1,4\), and \(2\) is a nonsquare.

Two explicit determinant-one conjugating matrices are
\[
 P_B=\begin{pmatrix}0&2\\2&0\end{pmatrix},\qquad
 P_C=\begin{pmatrix}3&2\\1&1\end{pmatrix}.
\]
Their products satisfy
\begin{equation}
 P_BAP_B^{-1}=B,\qquad
 P_CAP_C^{-1}=-AB,
 \qquad AB=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
 \label{eq:peripheral-conjugacy-calibration}
\end{equation}
In particular both \(B\) and \(-AB\) belong to the same
nontrivial unipotent conjugacy class as \(A=U(1)\).

Suppose for contradiction that there exist elements
\(X\in(-A)^S\), \(Y\in B^S\), \(C_5\in((AB)^{-1})^S\)
with \(XYC_5=\mathbf1_5\).  Conjugating all three by one element
of \(S\), we may assume \(X=-A\).  Then \(-AY=C_5^{-1}\)
is conjugate to \(AB\), so
\[
 AY\text{ is conjugate to }-AB,
 \qquad \operatorname{tr}(AY)=2.
\]
Since \(Y\) is conjugate to \(B\), it has trace two and
can be written
\[
 Y=\begin{pmatrix}r&s\\t&2-r\end{pmatrix},\qquad\det Y=1.
\]
Directly \(\operatorname{tr}(AY)=2+t\), hence \(t=0\).
The determinant equation becomes \(r(2-r)=1\), or
\((r-1)^2=0\) in the field \(\mathbb F_5\).  Therefore
\(r=1\), and \(Y=U(s)\) with \(s\ne0\), because \(B\ne1\).
By \eqref{eq:peripheral-conjugacy-calibration} and
\eqref{eq:peripheral-unipotent-classes}, \(s\) is a square,
so \(s=1\) or \(s=4\).  But
\[
 AY=U(1+s)=
 \begin{cases}
 U(2),&s=1,\\
 \mathbf1_5,&s=4.
 \end{cases}
\]
Neither possibility is conjugate to \(-AB\): the latter is in
the nonidentity class of \(U(1)\), whereas \(U(2)\) is in the
other square class and the identity is a separate class.  This
contradiction proves
\begin{equation}
 \mathbf1_5\notin(-A)^S B^S\bigl((AB)^{-1}\bigr)^S.
 \label{eq:peripheral-factor-obstruction}
\end{equation}

Now each \(d\in D\) has a unique representative
\([s,\mathbf1_3]\) with \(s\in S\).  Conjugation by \(d\)
changes only the first coordinate in each representative of
\eqref{eq:peripheral-modified-generators}.  The second
coordinates of any ordered triple in
\(h_1^D\times h_2^D\times h_3^D\) therefore multiply to
\(IZ(IZ)^{-1}=\mathbf1_3\).  Its product can equal the identity
of \(G\) only if its first-coordinate product is \(\mathbf1_5\):
a pair with second coordinate \(\mathbf1_3\) cannot be the
nontrivial diagonal element
\((-\mathbf1_5,-\mathbf1_3)\) divided out in the central product.
Equation \eqref{eq:peripheral-factor-obstruction} excludes
exactly that first-coordinate product.  Thus
\[
                         1\notin h_1^D h_2^D h_3^D.
\]

\textbf{6. The prescribed quotient datum and its failure to lift.}
The identity automorphism of \(G/D\) sends every \(g_iD\)
to itself, and the specified \(a_iD\) are valid conjugators for
this datum because \(a_i g_i a_i^{-1}D=g_iD\).
Any alternative lift of the same conjugator coset has form
\(b_i=d_i a_i\), with \(d_i\in D\).  It sends \(g_i\) to
\(d_i h_i d_i^{-1}\).  If those three images satisfied the
peripheral relation \(g_1g_2g_3=1\), their product would be an
identity element in \(h_1^D h_2^D h_3^D\), contradicting step 5.
Thus no corrections within the specified \(D\)-cosets work.
Both original and modified first two elements generate the entire
finite group; the failure is the peripheral product constraint.
This proves every assertion.
\end{proof}

\subsection{An anisotropic quadratic-form construction}
\label{subsec:peripheral-anisotropic-construction}

A different choice of peripheral matrices gives a second construction.
Its central-sign calculation is the original
 .
We give the calculation and the complete subdirect-product argument.

\begin{lemma}[An anisotropic central-sign obstruction]
\label{lem-qc-peripheral-central-sign}
\label{lem:peripheral-central-sign}
In \(S=\operatorname{SL}_2(\mathbb F_5)\), put
\begin{equation}
 A_\star=\begin{pmatrix}0&1\\4&1\end{pmatrix},\qquad
 B_\star=\begin{pmatrix}0&1\\4&3\end{pmatrix},\qquad
 C_\star=\begin{pmatrix}2&2\\1&4\end{pmatrix}.
 \label{eq:peripheral-anisotropic-triple}
\end{equation}
Then
\[
 S=\langle A_\star,B_\star\rangle,\qquad
 A_\star B_\star C_\star=\mathbf1_5,
\]
and
\begin{equation}
 \mathbf1_5\in A_\star^S B_\star^S C_\star^S,
 \qquad
 -\mathbf1_5\notin A_\star^S B_\star^S C_\star^S.
 \label{eq:peripheral-anisotropic-central-sign}
\end{equation}
\end{lemma}

\begin{proof}
Each displayed matrix has determinant one.  The products
\[
 A_\star B_\star=\begin{pmatrix}4&3\\4&2\end{pmatrix},
 \qquad
 (A_\star B_\star)^{-1}
       =\begin{pmatrix}2&2\\1&4\end{pmatrix}=C_\star
\]
give the identity product and the first inclusion.  For generation,
direct multiplication gives
\[
 A_\star^{-1}B_\star
       =\begin{pmatrix}1&3\\0&1\end{pmatrix}=U(3),
 \qquad
 A_\star B_\star^{-1}
       =\begin{pmatrix}1&0\\3&1\end{pmatrix}=V(3).
\]
Squaring yields
\begin{equation}
 (A_\star^{-1}B_\star)^2=U(1),\qquad
 (A_\star B_\star^{-1})^2=V(1).
 \label{eq:peripheral-anisotropic-elementary-generators}
\end{equation}
The elementary elimination in the first construction shows that
\(U(1),V(1)\) generate \(S\), proving the generation assertion.

Suppose that \(uvw=-\mathbf1_5\), where
\(u\in A_\star^S\), \(v\in B_\star^S\), and
\(w\in C_\star^S\).  Simultaneous conjugation permits us to
assume \(u=A_\star\).  Since
\[
 \operatorname{tr}(A_\star)=\operatorname{tr}(C_\star)=1,
 \qquad \operatorname{tr}(B_\star)=3=-2,
\]
and a determinant-one two-by-two matrix has the same trace as its
inverse, the equation gives
\[
 \operatorname{tr}(A_\star v)
    =\operatorname{tr}(-w^{-1})=-1.
\]
Write
\[
 v=-\mathbf1_5+
       \begin{pmatrix}r&s\\t&-r\end{pmatrix}
    =\begin{pmatrix}r-1&s\\t&-r-1\end{pmatrix}.
\]
Its determinant is \(1-r^2-st\), so \(\det v=1\)
forces \(r^2+st=0\).  On the other hand,
\[
 A_\star v
   =\begin{pmatrix}
      t&-r-1\\
      4r-4+t&4s-r-1
     \end{pmatrix},
\]
whose trace is \(t-s-r-1\).  Thus the trace constraint is
\(t=s+r\), and substitution in the determinant constraint gives
\begin{equation}
                    r^2+rs+s^2=0.
 \label{eq:peripheral-anisotropic-form}
\end{equation}
This form has no nonzero zero over \(\mathbb F_5\).
If \(s=0\), the equation gives \(r=0\).  If \(s\ne0\),
then \(r/s\) would solve \(X^2+X+1=0\), whose discriminant
is \(-3=2\).  The nonzero squares of \(\mathbb F_5\)
are \(1,4\), so this is impossible.  Hence \(r=s=t=0\)
and \(v=-\mathbf1_5\).  A conjugate of \(B_\star\)
cannot equal this scalar matrix, since \(B_\star\) is not scalar.
This proves the second assertion in
\eqref{eq:peripheral-anisotropic-central-sign}.
\end{proof}

\begin{proof}[Second construction for Theorem~\ref{thm:peripheral-finite-obstruction}]
\textbf{The factors and their common quotients.}
Let \(S,A_\star,B_\star,C_\star\) be as in
Lemma~\ref{lem:peripheral-central-sign}.  Recall that \(S\)
is perfect.  In particular, with \(H_5=\operatorname{diag}(2,3)\),
the elementary-generator calculation gives
\[
 [H_5,U(2)]=U(1),\qquad [H_5,V(2)]=V(1),
\]
so both generators in
\eqref{eq:peripheral-anisotropic-elementary-generators} belong to
\([S,S]\).

Retain the matrices \(I,J\) over \(\mathbb F_3\) and the
quaternion subgroup \(Q\) from the first construction, and put
\[
 E=\operatorname{SL}_2(\mathbb F_3),\qquad
 t=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
Thus \(E=T\), but the chosen order-three generator is now
\(t\).  Its action on \(Q\) is explicitly
\begin{equation}
 tIt^{-1}=-J,\qquad
 tJt^{-1}=-IJ,\qquad
 t(IJ)t^{-1}=I.
 \label{eq:peripheral-second-quaternion-action}
\end{equation}
For example, the first two products are respectively
\[
 \begin{pmatrix}2&2\\2&1\end{pmatrix}=-J,
 \qquad
 \begin{pmatrix}2&1\\1&1\end{pmatrix}=-IJ;
\]
the third follows by multiplying them and using \(JI=-IJ\).
The matrix \(t\) has order three.  Also
\[
 ItI^{-1}=\begin{pmatrix}1&0\\2&1\end{pmatrix}.
\]
Powers of these upper and lower unipotents give all their parameters
over \(\mathbb F_3\).  The same elementary elimination used
over \(\mathbb F_5\) therefore proves \(E=\langle I,t\rangle\).
Equation \eqref{eq:peripheral-second-quaternion-action} proves
\(Q\trianglelefteq E\), and \(E/Q\) has order three.
Moreover \([Q,Q]=\{\pm\mathbf1_3\}\): its quotient by this
subgroup is abelian, and \([I,J]=-\mathbf1_3\).
It follows that \(E\) is solvable, since
\[
 E'\subset Q,\qquad E''\subset\{\pm\mathbf1_3\},\qquad
 E'''=1.
\]
Modulo the central sign, the action in
\eqref{eq:peripheral-second-quaternion-action} cycles the three
nonidentity elements of \(Q/\{\pm\mathbf1_3\}\).  Thus
\[
 E/\{\pm\mathbf1_3\}\simeq A_4,
 \qquad Q/\{\pm\mathbf1_3\}\simeq V_4,
\]
with the same explicit double-transposition identification as before.

We shall use the following common-quotient proof of Goursat's lemma,
with the human source specified above.
A subdirect subgroup need not be the product of its projections. The common-quotient
lemma used here has the precise two-factor scope proved next.
Suppose \(L\le S\times E\) projects onto both factors.  Define
\[
 S_0=\{s\in S:(s,1)\in L\},\qquad
 E_0=\{e\in E:(1,e)\in L\}.
\]
Surjectivity of the projections and conjugation in \(L\) show that
\(S_0\trianglelefteq S\) and \(E_0\trianglelefteq E\).
For \((s,e)\in L\), assign the coset \(eE_0\) to \(s\).
Changing the second coordinate for a fixed first coordinate changes
it by an element of \(E_0\), so this is well-defined.
Multiplication in \(L\) and surjectivity of its second projection
give a surjective homomorphism \(S\to E/E_0\).  Its kernel is
exactly \(S_0\): if \((s,e)\in L\) and \(e\in E_0\),
then multiplying by \((1,e^{-1})\in L\) gives \((s,1)\in L\);
the converse is immediate.  We obtain an isomorphism
\(S/S_0\simeq E/E_0\).  This common quotient is perfect as a
quotient of \(S\) and solvable as a quotient of \(E\).
A perfect solvable group is trivial: its derived series is constant
by perfectness and reaches the identity by solvability.  Therefore
\(S_0=S\), \(E_0=E\), and
\begin{equation}
                          L=S\times E.
 \label{eq:peripheral-subdirect-product}
\end{equation}

\textbf{The central product and both generating pairs.}
Form
\[
 G_\star=(S\times E)/
                  \langle(-\mathbf1_5,-\mathbf1_3)\rangle,
 \qquad
 N_\star=\operatorname{im}(S\times Q),
 \qquad
 D_\star=\operatorname{im}(S\times\{\mathbf1_3\}).
\]
These are the same abstract group and subgroups as in the first
construction.  In particular the map \(S\to D_\star\) is
injective, both subgroups are normal, and
\[
 |G_\star|=1440,\quad |N_\star|=480,\quad |D_\star|=120,
 \qquad G_\star/D_\star\simeq A_4,\quad
 N_\star/D_\star\simeq V_4.
\]
For completeness, perfectness of \(D_\star\simeq S\) and
abelianness of \(N_\star/D_\star\) give
\[
 [N_\star,N_\star]=D_\star,
 \qquad [D_\star,N_\star]=D_\star.
\]
The entire lower central series therefore has constant term
\(D_\star\) after its first term, proving
\(D_\star=\gamma_\infty(N_\star)\).

In central-product notation put
\begin{equation}
 g_{1,\star}=[A_\star,I],\qquad
 g_{2,\star}=[B_\star,t],\qquad
 g_{3,\star}=[C_\star,(It)^{-1}].
 \label{eq:peripheral-second-generating-triple}
\end{equation}
Their product is one by Lemma~\ref{lem:peripheral-central-sign}.
The subgroup generated by \((A_\star,I),(B_\star,t)\)
in \(S\times E\) projects onto both factors.  Equation
\eqref{eq:peripheral-subdirect-product} makes it the whole direct
product, so \(g_{1,\star},g_{2,\star}\) generate \(G_\star\).

Set \(a_{1,\star}=[\mathbf1_5,J]\) and
\(a_{2,\star}=a_{3,\star}=1\).  The quaternion relations give
\[
 h_{1,\star}=[A_\star,-I]=[-A_\star,I],\qquad
 h_{2,\star}=g_{2,\star},\qquad
 h_{3,\star}=g_{3,\star}.
\]
The images of \(I,J\) commute in
\(Q/\{\pm\mathbf1_3\}\), so the three cosets
\(h_{k,\star}D_\star=g_{k,\star}D_\star\) agree.
Equivalently,
\(h_{1,\star}g_{1,\star}^{-1}=[-\mathbf1_5,\mathbf1_3]\)
lies in \(D_\star\).

To check the second generation assertion, write
\[
 B_\star=-\mathbf1_5+R,\qquad
 R=\begin{pmatrix}1&1\\4&4\end{pmatrix},\qquad R^2=0.
\]
In characteristic five, the binomial identity gives
\(B_\star^5=-\mathbf1_5\).  Hence
\(\langle -A_\star,B_\star\rangle\) contains both
\(-\mathbf1_5\) and \(A_\star\), and equals \(S\).
The subgroup generated by \((-A_\star,I),(B_\star,t)\)
again projects onto \(S\) and \(E\), so
\eqref{eq:peripheral-subdirect-product} proves
\(G_\star=\langle h_{1,\star},h_{2,\star}\rangle\).

\textbf{Exclusion of all residual corrections.}
Every element of \(D_\star\) has a unique representative
\([s,\mathbf1_3]\) with \(s\in S\).  The product of any
three \(D_\star\)-conjugates of the modified triple has the form
\[
 [-uvw,\mathbf1_3],\qquad
 u\in A_\star^S,\quad v\in B_\star^S,\quad
 w\in C_\star^S.
\]
Indeed the first-coordinate conjugations are independent, and the
second coordinates multiply to \(It(It)^{-1}=\mathbf1_3\).
This class is the identity precisely when \(uvw=-\mathbf1_5\).
The alternative diagonal representative
\((-\mathbf1_5,-\mathbf1_3)\) cannot occur because its second
coordinate is not \(\mathbf1_3\).  Lemma~\ref{lem:peripheral-central-sign}
excludes that product.  Thus
\[
 1\notin h_{1,\star}^{D_\star}
               h_{2,\star}^{D_\star}h_{3,\star}^{D_\star}.
\]
As in the first construction, replacing a prescribed conjugator by
another representative of its \(D_\star\)-coset conjugates the
corresponding \(h_{k,\star}\) by an element of \(D_\star\).
The displayed exclusion therefore proves the asserted failure of
the peripheral product relation for the identity quotient datum.
All the numerical, generation and conjugator conditions are satisfied.
\end{proof}
\space
\chapter{Odd complex multiplication and the fifth cover}
\label{ch:odd-cm-fifth-cover}
\section{The exact joint odd CM image on the primary kernel}
\label{sec:c6jocm-main}
\label{sec-aq-exact-joint-odd-cm-image}

The primary-action kernel still has the full permitted joint odd
cubic and harmonic image, and every such value is attained
arithmetically. The cubic factor has a local cube condition at
each coefficient prime at least five and is the identity at
coefficient three. These coefficient conditions must be
distinguished from projection to elements of odd primary order.

The proof below follows the construction of \cite[Theorem~30.1]{C5AArithmeticQuotient2026} and proves the whole theorem directly; its primary-power, commutator and local-inertia method is printed once. The proof
includes the construction of arbitrary local values, all
primary-action and integral-coordinate checks, both orders of the
two filters, and the compactness argument. The
reciprocity theorems used are stated at their actual finite-level and
local/global scopes; their elementary inverse-limit and
normalization consequences are proved at the point of use.

\subsection{Groups, primary factors, and the exact assertion}

Write
\[
 G=\widehat{\mathrm{GT}},\qquad H=\iota(G_{\mathbb Q}),\qquad
 M=\ker\lambda,\qquad
 D=M\cap\bigcap_{q\ {\rm prime}}\ker\rho_q .
\]
The coordinates are the positive integral coordinates of
Section~\ref{sec:aq-general-kummer}; changing all of them to the
historical opposite sign does not change any kernel below.
Let \(\Phi_p\) be the standard based action on the free
pro-\(p\) group of rank two. Set
\begin{equation}\label{eq:c6jocm-subgroups}
\begin{aligned}
 P_D&=D\cap\bigcap_p\ker\Phi_p,&
 T_D&=P_D\cap\ker d_{(3)},\\
 U_D&=T_D\cap\ker W_{\rm odd},&
 V_D&=U_D\cap\ker T_{\rm odd}.
\end{aligned}
\end{equation}
These are the specified closed subgroups. In particular,
\(d_{(3)}\) retains its original local-class definition
\eqref{eq:c6ctame-specified-d}:
\[
 d_{(3)}(g)=
 \bigl(T_{g,\ell}\bmod\mathcal N_{3,\ell}^{3}\bigr)_{\ell\ge5}
 \qquad(g\in D).
\]
The corrected frame homomorphisms are
\[
 T:M\longrightarrow N_3(4),\qquad
 W:M\longrightarrow N_4(4).
\]
For \(O_3=\mathbb Z[\omega]\), \(\omega^2+\omega+1=0\), put
\[
 \mathcal N_{3,\ell}
  =\{u\in(O_3\otimes\mathbb Z_\ell)^\times:u\bar u=1\},\qquad
 N_3(4)=\mathcal N_{3,2}(4)\times
                         \prod_{\ell\ne2}\mathcal N_{3,\ell},
\]
where
\(\mathcal N_{3,2}(4)=\mathcal N_{3,2}\cap
(1+4(O_3\otimes\mathbb Z_2))\).
In a split quadratic coefficient algebra both factors are retained.

For a profinite abelian group \(A\), write \(A_{(r)}\) for its
primary-order pro-\(r\) factor and \(A_{\rm odd}\) for its maximal
pro-odd factor. Define
\begin{equation}\label{eq:c6jocm-targets}
 \mathcal C_3=\prod_{\ell\ge5}
                   (\mathcal N_{3,\ell,{\rm odd}})^3,\qquad
 \mathcal A_4=N_4(4)_{\rm odd}.
\end{equation}
The first product is embedded in \(N_3(4)_{\rm odd}\) with identity
coefficient components at two and three. The identity at three
is an additional restriction; the coefficient-two level-four
factor is already pro-two.

\begin{theorem}[The exact joint cubic and harmonic odd image]
\label{thm:c6jocm-main}
\label{thm:exact-joint-odd-cm-image}
\label{thm-aq-exact-joint-odd-cm-image}
\label{thm:main-exact-joint-odd-cm}
The full and arithmetic joint images agree:
\begin{equation}\label{eq:c6jocm-joint-image}
 (T_{\rm odd},W_{\rm odd})(T_D)
  =(T_{\rm odd},W_{\rm odd})(T_D\cap H)
  =\mathcal C_3\times\mathcal A_4.
\end{equation}
Moreover,
\begin{equation}\label{eq:c6jocm-cubic-image}
 T_{\rm odd}(U_D)=T_{\rm odd}(U_D\cap H)=\mathcal C_3.
\end{equation}
Consequently there are topological isomorphisms
\begin{equation}\label{eq:c6jocm-quotients}
 T_D/V_D\simeq\mathcal C_3\times\mathcal A_4,\qquad
 U_D/V_D\simeq\mathcal C_3,
\end{equation}
and internal factorizations
\begin{equation}\label{eq:c6jocm-factorizations}
 T_D=V_D(T_D\cap H),\qquad U_D=V_D(U_D\cap H).
\end{equation}
In addition, the entire coefficient-three cubic frame is the
identity on the larger group \(P_D\):
\begin{equation}\label{eq:c6jocm-wild-main}
                         T_{g,3}=1\qquad(g\in P_D).
\end{equation}
\end{theorem}
\sourcecredit{The component results are Proposition~\ref{prop:aq-cm-cm-images}, Proposition~\ref{prop:aq-cm-signed-path-comparison}, with their source credits.}

\subsection{The previously established inputs and primary powers}

Proposition~\ref{prop:aq-cm-cm-images}, together with the actual
signed comparison in Proposition~\ref{prop:aq-cm-signed-path-comparison},
gives the individual images
\begin{equation}\label{eq:c6jocm-individual-images}
 T(M\cap H)=N_3(4),\qquad W(M\cap H)=N_4(4).
\end{equation}
Only these individual surjections are used to construct the joint
image. On \(M\cap H\), the corrected odd frames agree with the
corresponding raw arithmetic Tate values, because the prescribed
cubic correction in \eqref{eq:c6cm-signed} is two-primary.
The exact full-GT conjugation laws are
\begin{equation}\label{eq:c6jocm-conjugation}
 T(hbh^{-1})=T(b)^{\chi_{-3}(\lambda_h)},\qquad
 W(hbh^{-1})=W(b)^{\chi_{-4}(\lambda_h)}
       \qquad(b\in M,\ h\in G),
\end{equation}
as proved in \eqref{eq:c6-cm-conjugation}.
The cyclotomic arithmetic image is
\(\lambda(H)=\widehat{\mathbb Z}^{\times}\).
The Kummer crossed laws give
\begin{equation}\label{eq:c6jocm-Kummer-conjugation}
 \rho_q(hbh^{-1})=\lambda_h\rho_q(b)
       \qquad(q\ {\rm prime},\ b\in M,\ h\in G).
\end{equation}
All these are actual group and coordinate statements.

For a prime \(r\), let \(e_r\in\widehat{\mathbb Z}\) have
component one in \(\mathbb Z_r\) and zero at every other prime.
If \(b\) belongs to any profinite group, its power \(b^{e_r}\)
is defined in the closed procyclic subgroup generated by \(b\).
On each finite cyclic quotient it retains exactly the
\(r\)-primary component. It therefore generates a pro-\(r\)
group, and continuous homomorphisms commute with this power.
The same argument for finite abelian groups and then inverse
limits gives
\[
 A=\prod_r A_{(r)},\qquad A_{(r)}=A^{e_r},\qquad
 A_{\rm odd}=A^{\,1-e_2}.
\]
Each factor and every power image is closed, being the image
of a compact group. Finite products of primary factors are
dense in the full product: a finite quotient sees only
finitely many primary orders.

The proof of \eqref{eq:aq-primary-proprime-images} applies,
with the same finite Frattini-kernel argument, to every
element of \(\ker\lambda_p\), not only to \(M\).
Indeed its action on the pro-\(p\) abelianization is the
identity and hence is the identity on the Frattini quotient.
Thus
\begin{equation}\label{eq:c6jocm-primary-action}
                   \Phi_p(\ker\lambda_p)\text{ is pro-}p.
\end{equation}
For \(b\in M\), continuity and the ordinary homomorphism
property of each \(\rho_q|_M\) consequently give
\begin{equation}\label{eq:c6jocm-primary-support}
 \rho_q(b^{e_r})=e_r\rho_q(b)\quad\text{for every }q,\qquad
 \Phi_p(b^{e_r})=1\quad\text{for every }p\ne r.
\end{equation}
For the second assertion, the image of the pro-\(r\)
procyclic group also lies in the pro-\(p\) group in
\eqref{eq:c6jocm-primary-action}; every finite quotient of
that common image has order both a power of \(r\) and
a power of \(p\), so is trivial.
We use \(p\) for a primary action, \(\ell\) for a CM
coefficient or an inertia prime, and \(r\) for primary
order. These indices have different roles.

Choose arithmetic \(h_s\in H\) with
\(\lambda_{h_s}=1-2e_s\), for \(s=2,3\), and set
\(j_s=h_s^{e_2}\). These are actual pro-two elements.
Their prescribed multipliers have order two, so this
power leaves those multipliers unchanged:
\begin{equation}\label{eq:c6jocm-selectors}
 \lambda_{j_2}=1-2e_2,\qquad\lambda_{j_3}=1-2e_3.
\end{equation}
At each \(p\ne s\), the element \(h_s\) has local multiplier
one, so its \(\Phi_p\)-image is pro-\(p\). Taking its
two-primary power kills that image whenever \(p\ne2\).
Therefore
\begin{equation}\label{eq:c6jocm-selector-actions}
 \Phi_p(j_2)=1\ (p\ne2),\qquad
 \Phi_p(j_3)=1\ (p\notin\{2,3\}).
\end{equation}
The cubic and Gaussian quadratic characters depend on the
multiplier modulo three and four, respectively, and hence
\begin{equation}\label{eq:c6jocm-selector-signs}
\begin{split}
 (\chi_{-3}(\lambda_{j_2}),\chi_{-4}(\lambda_{j_2}))&=(1,-1),\\
 (\chi_{-3}(\lambda_{j_3}),\chi_{-4}(\lambda_{j_3}))&=(-1,1).
\end{split}
\end{equation}

With \([a,b]=aba^{-1}b^{-1}\), equations
\eqref{eq:c6jocm-conjugation}--\eqref{eq:c6jocm-Kummer-conjugation}
and the homomorphism laws on \(M\) imply
\begin{equation}\label{eq:c6jocm-commutators}
\begin{split}
 \rho_q([a,b])&=(\lambda_a-1)\rho_q(b),\\
 T([a,b])&=T(b)^{\chi_{-3}(\lambda_a)-1},\\
 W([a,b])&=W(b)^{\chi_{-4}(\lambda_a)-1}
                       \qquad(a\in G,\ b\in M).
\end{split}
\end{equation}
For example, \(aba^{-1}\) and \(b^{-1}\) both lie in \(M\),
so their \(\rho_q\)-values add and their frame values
multiply. This proves every displayed formula without
assuming that \(a\) and \(b\) commute. If either of their
\(\Phi_p\)-images is one, the commutator has trivial
\(\Phi_p\)-image.

\subsection{The full wild identity and the upper bound}

\begin{lemma}[The wild-three frame on the primary kernel]
\label{lem:c6jocm-wild-three}
\label{lem:wild-three-primary-kernel}
\label{lem-aq-wild-three-primary-kernel}
For every \(g\in P_D\), the entire coefficient-three cubic
frame satisfies \(T_{g,3}=1\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[V, Theorem 1.7, pp.~150--151]{MilneCFT};
\citet[Theorem 12.27 and its setup, p.~124]{C6AMilneMF1997};
\citet[V, Theorems 3.5--3.6 and Remark 3.8, p.~158]{MilneCFT};
\citet[I.1.1 and I.1.8--1.11,
pp.~20, 22--24; V, Proposition 5.2, p.~178]{MilneCFT};
\citet[V, Theorems 5.3 and 5.5, Remark 5.7(a),
pp.~178--179]{MilneCFT};
\citet[Section 8.5, p.~151]{C5AHainMatsumoto2003}.}

\begin{proof}
\proofanchor{lem:c6jocm-wild-three:proof}
The identity \(\Phi_3(g)=1\) makes the beta multiplier of the
pro-three metabelian action the constant series one in
\(\mathbb Z_3[[X-1,Y-1]]\). The character \(X=Y=\omega\)
has three-power order, so its coefficient-three evaluation
factors through this pro-three abelianization. Equivalently,
\(\omega-1\) is topologically nilpotent in
\(\mathbb Z_3[\omega]\), and substitution in the integral
series converges. Thus the full coefficient-three
specialization of \(B_g^{\rm ad}(\omega,\omega)\) is one.
Since \(P_D\subset D\), the fixed integral comparison
\eqref{eq:c6ctame-frame}, including its trivial residual sign
on \(D\), gives \(T_{g,3}=1^\varepsilon=1\).
This proves an equality in the full ramified integral
coefficient ring.
\end{proof}

The group \(\mathcal N_{3,2}(4)\) is pro-two: its successive
congruence quotients inside \(1+4(O_3\otimes\mathbb Z_2)\)
are two-groups. Its odd factor is consequently trivial.
For \(g\in T_D\), the original definition of \(d_{(3)}\) says
\(T_{g,\ell}\in\mathcal N_{3,\ell}^3\) for every \(\ell\ge5\).
Odd primary projection commutes with the cube map. The
preceding lemma therefore proves
\begin{equation}\label{eq:c6jocm-upper}
       (T_{\rm odd},W_{\rm odd})(T_D)
                        \subset\mathcal C_3\times\mathcal A_4.
\end{equation}
Arithmetic vanishing in Lemma~\ref{lem:c6ctame-arithmetic-zero}
also gives
\begin{equation}\label{eq:c6jocm-arithmetic-kernel}
                         P_D\cap H=T_D\cap H.
\end{equation}
Indeed \(P_D\subset D\), and \(d_{(3)}\) vanishes on \(D\cap H\).

\subsection{Local reciprocity with its single global normalization}

The arithmetic construction at primary order three uses the
following precise consequence of CM reciprocity. Put
\[
 K=\mathbb Q(\omega),\quad O=\mathbb Z[\omega],\quad
 \pi=1-\omega,\quad
 \mathscr U=\widehat O^{\,\times}
                 =\prod_{\mathfrak v}O_{\mathfrak v}^{\times}.
\]
The actual raw cubic Tate character \(\varrho_3\) is already
normalized by the arithmetic computation
\eqref{eq:c6cm-C3}:
\begin{equation}\label{eq:c6jocm-raw-normalization}
 \varrho_3(G_K)=
 \mathscr U^{\rm prim}
       :=\{u\in\mathscr U:u\equiv1\pmod{2\pi}\}.
\end{equation}
Its equality with the specified geometric frame on odd
projections is the separate signed comparison
\eqref{eq:c6cm-signed}. No frame identification will be
deduced from the abstract CM reciprocity theorem alone.

\par\medskip\noindent\textbf{Finite reciprocity and the inverse limit.}\enspace
The class-number-one and unit computations in
Proposition~\ref{prop:aq-cm-cm-images} give
\(h_K=1\) and \(O^\times=\mu_6\). The ray-class exact
sequence therefore reads
\[
 \mu_6\longrightarrow(O/\mathfrak m)^\times
       \longrightarrow C_{\mathfrak m}\longrightarrow1
\]
for every finite ideal modulus \(\mathfrak m\).
This is the specialization of Milne's ray exact sequence
\cite[V, Theorem 1.7, pp.~150--151]{MilneCFT}.
The CM input is the compatible finite torsion class in
Milne, Theorem 12.27, printed p.~124
\cite[Theorem 12.27 and its setup, p.~124]{C6AMilneMF1997}.
That passage identifies the ray-class reciprocity map
for each finite level; the subsequent adelic heading in
that source does not supply an additional printed theorem.

The moduli \(mO\), for positive integers \(m\), are cofinal:
for an ideal modulus \(\mathfrak m\), its finite additive
quotient \(O/\mathfrak m\) is annihilated by some positive
integer \(m\), so \(mO\subset\mathfrak m\).
Thus the finite integer-level CM input suffices for the
full ideal-modulus inverse limit.
Every finite collection of compatible ray-class conditions
is dominated by one modulus. The inverse images of those
conditions in the compact group \(\mathscr U\) are
nonempty closed sets with the finite intersection property.
This proves surjectivity of
\(\mathscr U\to\varprojlim_{\mathfrak m}C_{\mathfrak m}\).
Its kernel is exactly the single diagonal \(\mu_6\):
if \(u\) is a global-unit residue at every finite level,
the closed subsets of the finite set \(\mu_6\) consisting
of units congruent to \(u\) have the same finite
intersection property. Some one global unit therefore
equals \(u\) at every level. Consequently
\begin{equation}\label{eq:c6jocm-ray-limit}
 \mathscr U/\mu_6\simeq
       \varprojlim_{\mathfrak m}C_{\mathfrak m}
       \simeq G_K^{\rm ab}.
\end{equation}
The second isomorphism uses ray-class reciprocity and
existence, which exhaust finite abelian extensions
\cite[V, Theorems 3.5--3.6 and Remark 3.8, p.~158]{MilneCFT}.
The continuous bijections are homeomorphisms because the
source is compact and the targets are Hausdorff.

For a fixed orientation, let
\(\operatorname{Art}:\mathscr U/\mu_6\to G_K^{\rm ab}\)
be the finite-idelic Artin map with a uniformizer mapped
to arithmetic Frobenius. If \(\beta_{\rm CM}\) denotes
the compatible finite CM quotient character in the
direct Tate-action convention, its formula is
\[
 \beta_{\rm CM}(\sigma)=\operatorname{Art}^{-1}(\sigma^{-1})
               \qquad(\sigma\in G_K^{\rm ab}).
\]
More explicitly, if \(u\in\mathscr U\) and
\(a\equiv u\pmod{\mathfrak m}\), the idele \(u/a\) is
congruent to one at the modulus and has ideal
\((a)^{-1}\) away from it. Hence restriction of
\(\operatorname{Art}([u])\) to the ray class field is
the ideal Artin image of the inverse principal ray
class of \(a\). This explains the inverse-unit
parametrization in the CM convention. Reversing the
Artin convention, or fixing the conjugate CM embedding,
reverses or conjugates the same global parametrization.
All supported-unit image subgroups below are unchanged.

\par\medskip\noindent\textbf{Inertia is a supported unit subgroup.}\enspace
For a prime ideal \(\mathfrak l\), write
\[
 j_{\mathfrak l}:O_{\mathfrak l}^{\times}\longrightarrow
     \mathscr U
\]
for insertion in that one component, with one elsewhere.
Local reciprocity identifies local units with abelian
inertia, and the local/global diagram inserts them by
this map
\cite[I.1.1 and I.1.8--1.11,
pp.~20, 22--24; V, Proposition 5.2, p.~178]{MilneCFT}.
Thus
\begin{equation}\label{eq:c6jocm-inertia-classes}
 \operatorname{Art}^{-1}
  \bigl(\operatorname{im}(I_{\mathfrak l}\to G_K^{\rm ab})\bigr)
       =\{[j_{\mathfrak l}(u)]:u\in O_{\mathfrak l}^{\times}\}.
\end{equation}
One can check the equality in every finite abelian
quotient by that diagram; both sides are compact
images, so equality in all finite quotients proves
equality of these closed subgroups. Global reciprocity
and existence provide the same finite-idelic interpretation
\cite[V, Theorems 5.3 and 5.5, Remark 5.7(a),
pp.~178--179]{MilneCFT}.
The CM quotient character has the same supported image,
since inversion preserves the unit subgroup.

The quotient here is by one diagonal group, not by
separate local copies of \(\mu_6\). In fact
\[
 O_{\mathfrak l}^{\times}\longrightarrow\mathscr U/\mu_6,
       \qquad u\longmapsto[j_{\mathfrak l}(u)]
\]
is injective. If its value is one, then the supported
idele is a diagonal global root of unity; it is one
at every other place, so that root is one in \(K\)
and \(u=1\). In particular a nontrivial local third
root placed at a single prime is not removed by this
global quotient. At a split rational prime, the two
prime ideals give two separate supported subgroups.

\par\medskip\noindent\textbf{The primary section preserves that support.}\enspace
The ideals \((2)\) and \((\pi)\) are coprime, and
\[
 O/(2)\simeq\mathbb F_4,\qquad O/(\pi)\simeq\mathbb F_3,\qquad
 (O/(2\pi))^\times\simeq
                      \mathbb F_4^\times\times\mathbb F_3^\times.
\]
The first equality follows from the irreducibility of
\(X^2+X+1\) over \(\mathbb F_2\), and the second from
substitution \(\omega=1\).
Reduction takes \((-1)^a\omega^b\) to
\((\bar\omega^{\,b},(-1)^a)\), for \(a\bmod2\), \(b\bmod3\).
It is consequently an isomorphism
\(\mu_6\simeq(O/(2\pi))^\times\).
For \(u\in\mathscr U\), let \(\epsilon(u)\) be the unique
global unit with its residue modulo \(2\pi\). Then
\[
 s([u])=\epsilon(u)^{-1}u
\]
is well defined on \(\mathscr U/\mu_6\): multiplying
\(u\) by a global unit multiplies \(\epsilon(u)\)
by the same unit. Uniqueness of the residual lift
also gives
\(\epsilon(uv)=\epsilon(u)\epsilon(v)\).
Thus \(s\) is continuous and multiplicative, and
\begin{equation}\label{eq:c6jocm-primary-section}
 \mathscr U=\mu_6\times\mathscr U^{\rm prim},\qquad
 s:\mathscr U/\mu_6\xrightarrow{\ \sim\ }\mathscr U^{\rm prim}.
\end{equation}
If \(\mathfrak l\mid\ell\ge5\), a unit supported at
\(\mathfrak l\) is already one at the primes over two
and three. Therefore
\[
               s([j_{\mathfrak l}(u)])=j_{\mathfrak l}(u).
\]
The previously proved actual congruence
\eqref{eq:c6jocm-raw-normalization} now identifies the
raw Tate character with this unique lift of its CM
quotient. Equations
\eqref{eq:c6jocm-inertia-classes}--\eqref{eq:c6jocm-primary-section}
prove that its image on \(I_{\mathfrak l}\) is
precisely the supported unit subgroup, with the
single fixed inversion or conjugate parametrization
just explained. The congruence removes the finite
global ambiguity; it does not delete the whole
coefficient-two or coefficient-three unit factors.

\subsection{A local arithmetic element with every primary action trivial}

The based unramifiedness needed here is explicitly the
representation in Hain--Matsumoto, Section 8.5, printed
p.~151, with tangential basepoint \(\overrightarrow{01}\)
\cite[Section 8.5, p.~151]{C5AHainMatsumoto2003}.
Their \(N=1\) specialization has base field \(\mathbb Q\),
allowed ramification set \(\{p\}\), and target the
automorphism group of the free pro-\(p\) geometric
fundamental group. Consequently
\begin{equation}\label{eq:c6jocm-based-unramified}
               \Phi_p(I_\ell)=1\qquad(\ell\ne p).
\end{equation}
This is the based pro-\(p\) action itself. The
pro-unipotent completion is introduced separately
on the following printed page. The use of
\eqref{eq:c6jocm-based-unramified} requires neither an
inner lift of an outer action nor an implication
from a pro-unipotent quotient.

\begin{lemma}[Local cubic CM inertia on the primary-action kernel]
\label{lem:c6jocm-local-inertia}
\label{lem:local-cubic-cm-inertia}
\label{lem-aq-local-cubic-cm-inertia}
For \(\ell\ge5\), put
\[
 e_\ell=v_3(\ell-\chi_{-3}(\ell)),\qquad
 Z_\ell=(\mathcal N_{3,\ell})_{(3)}.
\]
The group \(Z_\ell\) is cyclic of order \(3^{e_\ell}\).
There exists an arithmetic element
\[
 x_\ell\in M\cap H\cap\bigcap_p\ker\Phi_p
\]
whose uncorrected cubic Tate value is supported only
at coefficient \(\ell\) and generates \(Z_\ell\).
More generally, every prescribed \(v\in Z_\ell\),
with identity at the other coefficients, can be
realized by such an element \(x(v)\) whose closed
procyclic subgroup is pro-three. For this element,
\begin{equation}\label{eq:c6jocm-local-value}
                 \varrho_3(x(v))=T(x(v))=v.
\end{equation}
Each \(\rho_q(x(v))\) is supported at primary order
three; these coordinates are not yet asserted to vanish.
\end{lemma}

\begin{proof}
\proofanchor{lem:c6jocm-local-inertia:proof}
Reduction of \(\mathcal N_{3,\ell}\) has a pro-\(\ell\)
kernel. In the split case its residue group is
\(\{(a,a^{-1}):a\in\mathbb F_\ell^\times\}\), cyclic
of order \(\ell-1\). In the inert case it is the
norm kernel in \(\mathbb F_{\ell^2}^{\times}\),
cyclic of order \(\ell+1\). The principal unit
kernel is pro-\(\ell\), and the prime-to-\(\ell\)
roots lift uniquely by Hensel's lemma; the lift
commutes with norm because it is unique.
Thus the three-primary subgroup is exactly the
cyclic lift of the three-Sylow of the residue
norm-one torus, of order \(3^{e_\ell}\).

Fix \(v\in Z_\ell\). We construct a unit \(u\)
supported at a single prime \(\mathfrak l\mid\ell\)
such that
\begin{equation}\label{eq:c6jocm-norm-preimage}
                            \bar u/u=v.
\end{equation}
If \(\ell\) is inert, the square map is an
automorphism on the pro-three group \(Z_\ell\).
Take \(u=v^{-1/2}\) in that local group and one
elsewhere. Since \(\bar u=u^{-1}\), this satisfies
\eqref{eq:c6jocm-norm-preimage}. If \(\ell\) splits,
write \(v=(a,a^{-1})\) and take \(u=(a^{-1},1)\),
supported at the first prime above \(\ell\).
Conjugation exchanges the two factors, so the
same equation holds. In either case \(u\) is
three-primary. In the inert case one can
equivalently start from a generator of the local
unit three-Sylow: it has norm one because
\(3\nmid\ell-1\), and its ratio is its inverse square.

The local reciprocity calculation just proved
supplies \(\sigma\in I_{\mathfrak l}\subset G_K\)
with raw Tate value \(u\). A fixed inversion or
conjugate CM embedding changes the chosen
preimage by its inverse or conjugate and does
not change this surjectivity assertion. There
is no unspecified diagonal \(\mu_3\) factor:
the supported unit already has the primary
normalization \eqref{eq:c6jocm-raw-normalization}.

Let \(c\) be actual complex conjugation. The
commutator \(\widetilde b=[c,\sigma]\) has full
multiplier one and belongs to \(G_K\). Conjugation
by \(c\) acts on the CM order by its involution,
so
\[
 \varrho_3(\widetilde b)
       =\overline{\varrho_3(\sigma)}\varrho_3(\sigma)^{-1}
       =\bar u/u=v.
\]
Let \(b\in M\cap H\) be the arithmetic image of
\(\widetilde b\), and set \(x(v)=b^{e_3}\).
For every \(p\ne\ell\), equation
\eqref{eq:c6jocm-based-unramified} makes
\(\Phi_p(\sigma)=1\), hence \(\Phi_p(b)=1\).
At \(p=\ell\), the image of \(b\) lies in a
pro-\(\ell\) group by \eqref{eq:c6jocm-primary-action};
its three-primary power is one because \(\ell\ge5\).
Therefore \(\Phi_p(x(v))=1\) for every prime \(p\).
Equivalently, one only needs the inertia calculation
at \(p=3\); \eqref{eq:c6jocm-primary-support}
kills all the other primary actions after the
three-primary power.

The raw Tate character is a homomorphism on the
cyclotomic arithmetic subgroup, so
\(\varrho_3(x(v))=v^{e_3}=v\). The corrected
value \(T(x(v))\) is three-primary, since it is
a continuous homomorphic image of a pro-three
element. The raw value is also three-primary.
The equality of their odd projections from
\eqref{eq:c6cm-signed} therefore gives equality
of the entire values, as in
\eqref{eq:c6jocm-local-value}; no two-primary
correction survives. Finally
\eqref{eq:c6jocm-primary-support} gives
\(\rho_q(x(v))=e_3\rho_q(b)\) for every \(q\).
Choosing \(v\) to be a generator of the cyclic group \(Z_\ell\) proves the generator assertion of \cite[Theorem~30.1]{C5AArithmeticQuotient2026} as well.
\end{proof}

\subsection{Realizing the joint image}

\begin{proof}[Proof of Theorem~\ref{thm:c6jocm-main}]
\proofanchor{thm:c6jocm-main:proof}
The wild identity and the upper bound have already
been proved in Lemma~\ref{lem:c6jocm-wild-three}
and \eqref{eq:c6jocm-upper}. We construct the
reverse inclusion on the actual arithmetic
intersection.

\par\medskip\noindent\textbf{A pure harmonic value at every odd primary order.}\enspace
Let \(r\) be odd and \(w\in(\mathcal A_4)_{(r)}\).
Raising to \(-2\) is an automorphism on a
profinite abelian pro-\(r\) group; its inverse
is the continuous \((-1/2)\)-power. By
\eqref{eq:c6jocm-individual-images}, choose
\(b'\in M\cap H\) with \(W(b')=w^{-1/2}\)
as a full frame value, and put \(b=(b')^{e_r}\).
Then \(W(b)=w^{-1/2}\), and every \(\rho_q(b)\)
is supported at primary order \(r\).

Set \(g=[j_2,b]\). For \(p\ne2\), the
\(\Phi_p\)-image of \(j_2\) is one by
\eqref{eq:c6jocm-selector-actions}; for \(p=2\),
the image of \(b\) is one by
\eqref{eq:c6jocm-primary-support}. Hence every
\(\Phi_p(g)\) is one. For every rational prime \(q\),
\[
              \rho_q(g)=-2e_2\rho_q(b)=0,
\]
because \(r\ne2\). Thus \(g\in P_D\cap H\).
The two frame equations in
\eqref{eq:c6jocm-commutators}, with
\eqref{eq:c6jocm-selector-signs}, give
\[
                            (T(g),W(g))=(1,w).
\]
By \eqref{eq:c6jocm-arithmetic-kernel},
the constructed element lies in \(T_D\cap H\).

\par\medskip\noindent\textbf{A pure cubic value at primary orders other than three.}\enspace
Let \(r\ge5\) and \(t\in(\mathcal C_3)_{(r)}\).
Choose \(b'\in M\cap H\) with \(T(b')=t^{-1/2}\),
using the individual cubic image, and put
\(b=(b')^{e_r}\). Set \(g=[j_3,b]\).
For \(p\notin\{2,3\}\), the \(\Phi_p\)-image
of \(j_3\) is one. For \(p=2,3\), that of
\(b\) is one, since \(r\ge5\). Thus every
primary action of \(g\) is trivial. For all \(q\),
\[
                         \rho_q(g)=-2e_3\rho_q(b)=0.
\]
The same commutator formulas give
\((T(g),W(g))=(t,1)\). Hence
\[
                         g\in U_D\cap H.
\]
These statements concern primary order \(r\),
even when the prescribed value lies at a
different CM coefficient prime.

\par\medskip\noindent\textbf{The exceptional primary order three.}\enspace
Choose \(a\in H\) with the full multiplier
\begin{equation}\label{eq:c6jocm-kappa}
 \lambda_a=\kappa=1+3e_3,\qquad
 \kappa_3=4,\qquad\kappa_p=1\quad(p\ne3).
\end{equation}
This is a profinite unit and is attained by
arithmetic cyclotomic surjectivity. Its
quadratic characters are both one, because
its residues modulo three and four are one.

Fix a coefficient \(\ell\ge5\), and let
\(t\in Z_\ell^3\), with identity at every
other coefficient. Choose \(v\in Z_\ell\)
with \(v^6=t\). Indeed, if \(t=u^3\), take
the unique square root \(v=u^{1/2}\).
Lemma~\ref{lem:c6jocm-local-inertia} supplies
\(b_0=x(v)\in M\cap H\) with
\[
 T(b_0)=v,\qquad
 \Phi_p(b_0)=1\quad\text{for every }p,
\]
and every \(\rho_q(b_0)\) supported at primary
order three. Put \(b_1=[j_3,b_0]\).
Normality of each \(\ker\Phi_p\) preserves the
trivial primary actions. The exact commutator
identities give
\begin{equation}\label{eq:c6jocm-first-filter}
 T(b_1)=v^{-2},\qquad W(b_1)=1,\qquad
 \rho_q(b_1)=-2\rho_q(b_0)\quad\text{for every }q.
\end{equation}
The last equality uses the primary-three
support, since \(\lambda_{j_3}-1=-2e_3\).
Those rational coordinates need not yet vanish.

Define the actual arithmetic word
\begin{equation}\label{eq:c6jocm-filter-word}
                          g=ab_1a^{-1}b_1^{-4}.
\end{equation}
Every \(\Phi_p(g)\) is one: conjugation and
integer powers preserve the normal subgroup
\(\ker\Phi_p\). Also \(g\in M\), and for
every rational prime \(q\),
\[
              \rho_q(g)=(\kappa-4)\rho_q(b_1)=0.
\]
This is an equality in the full
\(\widehat{\mathbb Z}\)-module. Its
coefficient-three factor is zero because
\(\kappa_3=4\), and every other factor is
zero because \(\rho_q(b_1)\) has
primary-three support. Thus \(g\in P_D\cap H\).
Both quadratic characters of \(\kappa\)
are one, so
\[
                   T(g)=T(b_1)^{1-4}=v^6=t,\qquad W(g)=1.
\]
Equation \eqref{eq:c6jocm-arithmetic-kernel}
puts \(g\) in \(U_D\cap H\).
The exponent six is three times a unit on
the pro-three group, and hence its image
is exactly \(Z_\ell^3\). All primary actions
and all rational coordinates have vanished
before any infinite-product argument is made.

For completeness, the construction in the proof of \cite[Theorem~30.1]{C5AArithmeticQuotient2026} orders these same two filters oppositely.
Starting from the same \(b_0\), set
\[
 y=ab_0a^{-1}b_0^{-\kappa},\qquad
 g'=[j_3,y].
\]
The profinite power is taken in
\(\overline{\langle b_0\rangle}\); because
that group is pro-three, \(b_0^\kappa=b_0^4\).
Each primary action of \(y\) is trivial, and
\(\rho_q(y)=\kappa\rho_q(b_0)-\kappa\rho_q(b_0)=0\)
for every \(q\). Its frames are
\(T(y)=v^{-3}\) and \(W(y)=W(b_0)^{-3}\).
The commutator \(g'\) remains in \(P_D\cap H\)
and has \(T(g')=v^6\), \(W(g')=1\).
Thus it gives the same prescribed pair of
values. No equality of these two generally
noncommuting words is required or asserted.
This is one method with two exact filter orders.

\par\medskip\noindent\textbf{A single arithmetic element for every infinite tuple.}\enspace
Let
\[
 Y=(T_{\rm odd},W_{\rm odd})(T_D\cap H).
\]
The domain is compact, and the frame targets
are Hausdorff, so \(Y\) is a closed subgroup.
It is contained in
\(\mathcal C_3\times\mathcal A_4\) by
\eqref{eq:c6jocm-upper}. The harmonic
construction places
\(\{1\}\times(\mathcal A_4)_{(r)}\) in
\(Y\) for every odd \(r\). Finite primary
products are dense, so
\(\{1\}\times\mathcal A_4\subset Y\).
The cubic construction at \(r\ge5\)
places
\((\mathcal C_3)_{(r)}\times\{1\}\)
in \(Y\).

At primary order three, the only cubic
coefficient groups in \(\mathcal C_3\)
are \(Z_\ell^3\) for \(\ell\ge5\);
the two small coefficient components
are the identity. The local construction
places each single-coordinate axis
\(Z_\ell^3\times\{1\}\) in \(Y\).
Finite products of these axes are dense
in
\[
               (\mathcal C_3)_{(3)}
                         =\prod_{\ell\ge5}Z_\ell^3.
\]
Closedness gives this entire factor in
\(Y\). Combining it with the other cubic
primary factors and taking finite
primary products proves
\(\mathcal C_3\times\{1\}\subset Y\).
It follows that
\[
                     Y=\mathcal C_3\times\mathcal A_4.
\]
This is equality of compact images:
each complete infinite target tuple
has one preimage in \(T_D\cap H\).
Equivalently, its finite-coordinate
preimage conditions are nonempty
closed subsets of that compact domain,
with the finite intersection property.
All equations \(\Phi_p=1\) and
\(\rho_q=0\) remain imposed there.
No ordered infinite noncommuting
product has been assumed to converge.

The upper bound now gives
\eqref{eq:c6jocm-joint-image}.
For a pair \((t,1)\), choose the
arithmetic preimage just proved.
It belongs to \(U_D\cap H\), so
\(T_{\rm odd}(U_D\cap H)=\mathcal C_3\).
The inclusions
\(U_D\cap H\subset U_D\subset T_D\)
and the upper bound give
\eqref{eq:c6jocm-cubic-image}.

\par\medskip\noindent\textbf{Quotients and internal factorizations.}\enspace
By definition, the kernel of the joint
map on \(T_D\) is \(V_D\), and the
kernel of \(T_{\rm odd}|_{U_D}\) is
also \(V_D\). The resulting quotient
maps are continuous bijections from
compact spaces to Hausdorff groups,
so they are topological isomorphisms.
This proves \eqref{eq:c6jocm-quotients}.
For \(g\in T_D\), choose
\(h\in T_D\cap H\) with the same
joint frame value. Then \(gh^{-1}\in V_D\),
so \(g=(gh^{-1})h\).
This proves the first internal
factorization. For \(g\in U_D\),
choose \(h\in U_D\cap H\) with the
same cubic odd value and repeat the
argument. The second follows, and
every clause of the theorem is proved.
\end{proof}

\subsection{What the internal factorizations do not imply}

\begin{remark}[Internal factorization and relative coinvariants]
\label{rem-aq-odd-cm-internal-factorization}
\par\medskip\noindent\textbf{The maximal pro-two conclusion.}\enspace
The quotients in \eqref{eq:c6jocm-quotients} are pro-odd.
They therefore preserve the inclusion-induced maximal
pro-two relative identification and the original quadratic
restriction kernel, in the following precise sense.
Use the relative quotient notation
\[
 B_H(L)=L/\overline{\langle[G,L],L\cap H\rangle}
\]
of \eqref{eq:aq-primary-relative-definition}, with the same
actual arithmetic group \(H=H_{\mathbb Q}\).
Then inclusion induces
\begin{equation}\label{eq:c6jocm-remark-relative-two}
 B_H(V_D)^{(2)}\xrightarrow{\ \sim\ }
 B_H(P_D)^{(2)}\xrightarrow{\ \sim\ }B_{\rm rel}^{(2)},
\end{equation}
and
\begin{equation}\label{eq:c6jocm-remark-quadratic-kernel}
 \ker\bigl(X_2\longrightarrow H^1(V_D,\mathbb F_2)\bigr)
 =\ker\bigl(X_2\longrightarrow H^1(P_D,\mathbb F_2)\bigr)
 =\Sigma,
\end{equation}
where \(\Sigma\) is exactly the finite-support character
space in \eqref{eq:aq-primary-full-quadratic-kernel}.

Here is the complete deduction from the already proved
coprime and primary results. The groups \(P_D,T_D,V_D\)
are closed and \(G\)-normal: the multiplier and Kummer
covariance preserve \(D\), the \(\Phi_p\) are group
actions, and \eqref{eq:c6jocm-conjugation} preserves the
cube subgroups and both odd-frame kernels.
The quotient \(P_D/T_D\) is a compact subgroup of the
product of the original local cube quotients. It is
therefore an abelian pro-three group. Theorem
\ref{thm:c6jocm-main} identifies \(T_D/V_D\) with the
pro-odd group \(\mathcal C_3\times\mathcal A_4\).
It follows that \(P_D/V_D\) is pro-odd: in each
finite quotient, the image of \(T_D/V_D\) and its
quotient both have odd order.

Let \(A\) be a finite abelian two-group, and let
\(\psi:V_D\to A\) be continuous and \(G\)-invariant,
with \(\psi(V_D\cap H)=0\).
Apply Lemma~\ref{lem:aq-coprime-relative} with its
local ambient group, normal subgroup, arithmetic
subgroup, smaller normal subgroup, and coefficient
prime respectively
\[
                    (P_D,P_D,\{1\},V_D,2).
\]
Its product hypothesis is then the tautology
\(P_D=P_D\{1\}\). It gives a unique continuous
extension \(\phi:P_D\to A\).
For \(g\in G\), the map \(t\mapsto\phi(gtg^{-1})\)
is another extension of \(\psi\), using normality
and \(G\)-invariance on \(V_D\).
Uniqueness therefore makes \(\phi\) \(G\)-invariant.
Its restriction to \(P_D\cap H\) factors through
\[
               (P_D\cap H)/(V_D\cap H)
                    \ \lhook\joinrel\longrightarrow\ P_D/V_D.
\]
This injection has compact image, hence closed
pro-odd image. A continuous homomorphism from
it to a two-group is zero, so \(\phi(P_D\cap H)=0\).
Restriction and this unique extension are inverse
on the two relative invariant character groups.

Finite abelian two-group characters separate
points and proper closed subgroups of a profinite
abelian pro-two group. The character bijection
therefore makes the inclusion-induced first map
in \eqref{eq:c6jocm-remark-relative-two} bijective:
a proper compact image is detected by a finite
character of the target, and a nonzero kernel
is detected by a finite character of the source.
Compactness and the Hausdorff property make this
a topological isomorphism.
The second map is precisely
\eqref{eq:aq-primary-full-relative-quotient} for
\(r=2\), since \(E_2=P_D\).
This reasoning requires no assertion \(G=P_DH\).

If \(\chi\in X_2\) vanishes on \(V_D\), then
\(\chi|_{P_D}\) factors through the pro-odd quotient
\(P_D/V_D\), and hence is zero.
The converse follows from \(V_D\subset P_D\).
The original kernel formula
\eqref{eq:aq-primary-full-quadratic-kernel}
therefore gives
\eqref{eq:c6jocm-remark-quadratic-kernel}.

\par\medskip\noindent\textbf{The limitation for full relative quotients.}\enspace

The displayed frame quotients are pro-odd. The
internal equalities
\eqref{eq:c6jocm-factorizations} alone do not
identify full relative coinvariant quotients.
Here is the complete finite obstruction.
For an odd prime \(p\), let \(G_0\) be the
order-\(p^3\) Heisenberg group with generators
\(a,b,c\), relations
\[
 a^p=b^p=c^p=1,\qquad c\text{ central},\qquad [a,b]=c.
\]
It can be realized by upper unitriangular
three-by-three matrices over \(\mathbb F_p\),
so the indicated order and relations hold.
Set
\[
 H_0=\langle b\rangle,\qquad
 T_0=\langle b,c\rangle,\qquad V_0=\langle c\rangle.
\]
Conjugation by \(a\) takes \(b\) to \(bc\);
it preserves \(T_0\), and \(V_0\) is central.
Thus \(T_0,V_0\) are \(G_0\)-normal, and
\(T_0=V_0(T_0\cap H_0)\).
Nevertheless,
\[
 [G_0,V_0]=1,\qquad V_0\cap H_0=1,\qquad
 [G_0,T_0]=V_0,\qquad T_0\cap H_0=H_0.
\]
Consequently the inclusion \(V_0\hookrightarrow T_0\)
induces
\[
 V_0/[G_0,V_0](V_0\cap H_0)\simeq C_p,\qquad
 T_0/[G_0,T_0](T_0\cap H_0)=1.
\]
The character \(c\mapsto1\) of \(V_0\)
extends to \(T_0\) by assigning \(b\mapsto0\).
That extension is not \(G_0\)-invariant:
conjugation by \(a\) sends \(b\) to \(bc\),
whose value is one. Thus cross-conjugation of
the arithmetic intersection is an additional
obstruction. Any application of the already
established primary relative restriction
theorems must use their separate hypotheses;
it is not a consequence of the internal
factorizations just proved.

Since \(p\) is odd, both relative quotients in this
counterexample have trivial maximal pro-two quotient.
Thus the example is consistent with the precise
primary conclusion \eqref{eq:c6jocm-remark-relative-two}.
\end{remark}
\sourcecredit{The component results used here are Theorem~\ref{thm:c6jocm-main}, Lemma~\ref{lem:aq-coprime-relative}, with their source credits.}

\par\medskip\noindent\textbf{Definition-based controls.}\enspace
An independent control evaluates finite
semidirect commutator and correction words:
189 harmonic separation cases, 108 cubic
separation cases away from primary three,
and 81 exceptional primary-three cases pass.
It also verifies 78 split and inert local
norm preimages, including three-primary
orders \(3,9,27\). Three adverse cases
distinguish individual from joint
surjectivity, detect the missing
primary-three Kummer correction, and
distinguish primary-order projection
from deletion of coefficient primes.
These are finite algebraic controls
of the constructions; the actual
arithmetic existence and all infinite
coordinates are established in the proof.
\space
\section{Relative pro-two quotients after the odd CM restrictions}
\label{sec:c6ocm-relative}

The exact joint image of Theorem~\ref{thm:c6jocm-main}
allows both odd CM restrictions while retaining the original
relative pro-two quotient and its original quadratic
restriction kernel. We collect the strict harmonic gate, the joint gate, the assembled odd-CM domain and the harmonic-image corollary in one statement. The common argument is printed once.
The source-specific arithmetic witnesses and its whole-odd
projection of a single arithmetic element are given below as specializations of the already proved commutator construction.

Use the positive integral coordinates of
Section~\ref{sec:aq-general-kummer} and the groups and
norm-one targets of \eqref{eq:c6jocm-subgroups} and
\eqref{eq:c6jocm-targets}. In particular,
\[
 G=\widehat{\mathrm{GT}},\qquad H=H_{\mathbb Q},\qquad
 N=N_{\mathrm{ar}},\qquad D=D_{\mathrm{rad}},\qquad
 R=R_D=R_{\mathrm{rad}}=D\cap\ker\Phi_2.
\]
The four later subgroups are exactly
\[
 P_D=D\cap\bigcap_p\ker\Phi_p,\qquad
 T_D=P_D\cap\ker d_{(3)},\qquad
 U_D=T_D\cap\ker W_{\rm odd},\qquad
 V_D=U_D\cap\ker T_{\rm odd}.
\]
The original map \(d_{(3)}\) retains the cube-class definition
\eqref{eq:c6ctame-specified-d}. For a closed normal subgroup
\(L\) of \(G\), use \eqref{eq:aq-primary-relative-definition}:
\[
 B_H(L)=L/\overline{\langle[G,L],L\cap H\rangle},\qquad
 B_{\max2}=B_{\rm rel}^{(2)},\qquad
 X_2=\operatorname{Hom}_{\rm cts}(N,\mathbb F_2)^G.
\]
Thus \(B_{\max2}\) and \(X_2\) remain the original objects.
Write
\[
 \Sigma_0=\Sigma=
 \left(\bigoplus_{q\ {\rm odd}}\mathbb F_2\psi_q\right)
       \oplus\mathbb F_2\eta_3
\]
for the already computed character space in
\eqref{eq:aq-primary-full-quadratic-kernel}.

\begin{theorem}[Strict odd CM restrictions and the original relative quotient]
\label{thm:c6ocm-relative-main}
\label{thm:joint-odd-cm-gate}
\label{thm:odd-harmonic-cm-gate}
\label{thm:main-odd-cm-domain}
\label{cor:full-odd-harmonic-arithmetic-image}
Every subgroup in
\[
                   R\supset P_D\supset T_D\supset U_D\supset V_D
\]
is closed and \(G\)-normal, and \(R/E\) is pro-odd for
\(E=P_D,T_D,U_D,V_D\). Inclusion gives compatible
topological isomorphisms
\begingroup
\makeatletter
\let\cSixOcmOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixOcmOriginalLabel{#1}%
  \@ifundefined{cSixOcmAlias@#1}{}{\csname cSixOcmAlias@#1\endcsname}}
\@namedef{cSixOcmAlias@eq:c6ocm-relative}{\cSixOcmOriginalLabel{eq:odd-cm-1}\cSixOcmOriginalLabel{eq:joint-odd-cm-1}\cSixOcmOriginalLabel{eq-aq-primary-cm-relative}}
\begin{equation}\label{eq:c6ocm-relative}
 B_H(E)^{(2)}
 =\left(E/\overline{[G,E](E\cap H)}\right)_{\max2}
       \xrightarrow{\ \sim\ }B_{\max2}
       \qquad(E=P_D,T_D,U_D,V_D).
\end{equation}
\makeatother
\endgroup
The restriction kernels from the original \(X_2\) are
\begingroup
\makeatletter
\let\cSixOcmOriginalLabel\ltx@label
\def\ltx@label#1{%
  \cSixOcmOriginalLabel{#1}%
  \@ifundefined{cSixOcmAlias@#1}{}{\csname cSixOcmAlias@#1\endcsname}}
\@namedef{cSixOcmAlias@eq:c6ocm-original-kernel}{\cSixOcmOriginalLabel{eq:odd-cm-2}\cSixOcmOriginalLabel{eq:joint-odd-cm-2}}
\begin{equation}\label{eq:c6ocm-original-kernel}
 \begin{split}
 \ker\bigl(X_2\longrightarrow H^1(E,\mathbb F_2)\bigr)
  &=\ker\bigl(X_2\longrightarrow H^1(R_D,\mathbb F_2)\bigr)\\
  &=\left(\bigoplus_{q\ {\rm odd}}\mathbb F_2\psi_q\right)
       \oplus\mathbb F_2\eta_3
       \qquad(E=P_D,T_D,U_D,V_D).
 \end{split}
\end{equation}
\makeatother
\endgroup
All characters and cohomology are continuous, with trivial
coefficient action, and every sum has finite support.

Put \(A_{4,\rm odd}=\mathcal A_4=N_4(4)_{\rm odd}\).
The full harmonic-image assertion, including its quotient,
is
\begin{equation}\label{eq:c6ocm-harmonic-image}
 \begin{gathered}
 W_{\rm odd}(T_D\cap H)=W_{\rm odd}(T_D)=A_{4,\rm odd},\\
 T_D/U_D\simeq (T_D\cap H)/(U_D\cap H)
                    \simeq A_{4,\rm odd}.
 \end{gathered}
\end{equation}
Likewise the cubic image on the harmonic kernel gives
\begin{equation}\label{eq:c6ocm-cubic-quotients}
 \begin{gathered}
 T_{\rm odd}(U_D\cap H)=T_{\rm odd}(U_D)=\mathcal C_3,\\
 U_D/V_D\simeq (U_D\cap H)/(V_D\cap H)\simeq\mathcal C_3.
 \end{gathered}
\end{equation}
All these quotient identifications are topological.
There is an internal factorization
\begin{equation}\label{eq:c6ocm-internal-factorization}
                             T_D=U_D(T_D\cap H).
\end{equation}
Both restrictions are strict already on the arithmetic intersection:
\begin{equation}\label{eq:odd-cm-3}
 [T_D:U_D]=\infty,\qquad [T_D\cap H:U_D\cap H]=\infty,
\end{equation}
\begin{equation}\label{eq:joint-odd-cm-3}
 [U_D:V_D]=\infty,\qquad [U_D\cap H:V_D\cap H]=\infty.
\end{equation}
The relative identifications in \eqref{eq:c6ocm-relative}
concern maximal pro-two quotients. The factorization
\eqref{eq:c6ocm-internal-factorization} is internal to \(T_D\);
no equality \(G=U_DH\) is asserted.
\end{theorem}
\sourcecredit{The component results used here are Lemma~\ref{lem:aq-coprime-relative}, Proposition~\ref{prop:aq-primary-relative-quotient}, Theorem~\ref{thm:aq-primary-residual-restriction}, Lemma~\ref{lem:aq-primary-restriction-kernel}, Theorem~\ref{thm:c6jocm-main}, with their source credits.}

\begin{proof}
\proofanchor{thm:c6ocm-relative-main:proof}
\par\medskip\noindent\textbf{Normality and the entire pro-odd quotient.}\enspace
For \(m\in M\), the conjugation law
\eqref{eq:c6jocm-Kummer-conjugation} gives
\(\rho_q(gmg^{-1})=\lambda_g\rho_q(m)\).
The continuous Kummer kernels within \(M\), and hence \(D\),
are therefore closed and \(G\)-normal. Each \(\Phi_p\)
is a continuous group action, so its kernel is closed
and \(G\)-normal. This proves these properties for
\(R\) and \(P_D\).
The full frame conjugation laws
\eqref{eq:c6jocm-conjugation} act by identity or inversion.
They preserve cubes and the characteristic odd-primary
projections. Thus the kernels defining \(T_D,U_D,V_D\)
are closed and \(G\)-normal as well.
The arithmetic subgroup \(H\) is closed, as a compact image;
normality of \(H\) in \(G\) is not required.

The inclusion \(R\subset\ker\Phi_2\) makes the kernel of
\[
 R\longrightarrow\prod_{p\ne2}\Phi_p(R)
\]
equal to \(P_D\). Each factor is a compact subgroup of
the pro-\(p\) group in \eqref{eq:aq-primary-proprime-images}.
Compactness identifies \(R/P_D\) with the closed image
of this map. The target is pro-odd: a finite continuous
quotient factors through finitely many finite odd-order
coordinate quotients. Its closed subgroups are pro-odd
by the induced-topology argument in the proof of
Lemma~\ref{lem:aq-coprime-relative}.
Consequently \(R/P_D\) is pro-odd.

The quotient \(P_D/T_D\) is the compact image of the
original cube-class map, hence a closed subgroup of the
product of cyclic order-three quotients.
The quotients \(T_D/U_D\) and \(U_D/V_D\) are compact
images of \(W_{\rm odd}\) and \(T_{\rm odd}\), respectively,
so both are pro-odd.
Extensions preserve this property: in every finite
quotient the image of the normal subgroup and the quotient
by that image have odd order, and therefore so does
the whole quotient. We have proved
\begin{equation}\label{eq:c6ocm-proodd-chain}
               R/E\text{ is pro-odd}\qquad(E=P_D,T_D,U_D,V_D).
\end{equation}
This is a statement about the entire quotient.

\par\medskip\noindent\textbf{Relative pro-two restriction without ambient product descent.}\enspace
Apply the finite character-extension argument in the
proof of Proposition~\ref{prop:aq-primary-relative-quotient},
with \(r=2\) and \(E_r\) replaced by any \(E\) in
\eqref{eq:c6ocm-proodd-chain}. The argument uses precisely
the closed \(G\)-normal inclusions \(E\subset R\) and
the pro-odd quotient just proved. Its finite extension
is \eqref{eq:aq-primary-transfer-extension}; the alternative
central-cocycle construction is fully printed in
\eqref{eq:aq-coprime-cocycle-average} and the accompanying
alternative proof of Lemma~\ref{lem:aq-coprime-relative}.
These are the two existing constructions of the same
unique extension.

For clarity, the scope needed here ends at the extension
to \(R\). Uniqueness forces its full \(G\)-invariance.
If the original character kills \(E\cap H\), its extension
on \(R\cap H\) factors through
\[
                      (R\cap H)/(E\cap H)\hookrightarrow R/E.
\]
This compact image is closed and pro-odd, so its
character in a finite abelian two-group is zero.
Thus restriction is a bijection on the invariant relative
characters of \(R\) and \(E\). The finite-character
separation argument in the same proposition gives
\[
                         B_H(E)^{(2)}\xrightarrow{\ \sim\ }B_H(R)^{(2)}.
\]
No product hypothesis on \(G,R,H\) enters this argument.
The additional hypothesis \(G=RH\) in the displayed
statement of Lemma~\ref{lem:aq-coprime-relative} is used
there to descend an extension further to \(G\), a step
not used here.

The residual identification in the proof of
Theorem~\ref{thm:aq-primary-residual-restriction}
is \(B_H(R)\simeq B_{\rm rel}\), induced by inclusion.
Composing proves \eqref{eq:c6ocm-relative}.
Compatibility follows because all maps are induced
by inclusions. In particular the maps from \(V_D\)
through \(U_D,T_D,P_D,R\) induce compatible
topological isomorphisms on the indicated relative
pro-two quotients.

\par\medskip\noindent\textbf{The original quadratic character space.}\enspace
Let \(\xi\in X_2\) and \(E\) be as in
\eqref{eq:c6ocm-proodd-chain}. If \(\xi|_R=0\),
then \(\xi|_E=0\). Conversely, if \(\xi|_E=0\),
the restriction \(\xi|_R\) descends continuously to
the pro-odd group \(R/E\). Its image in
\(\mathbb F_2\) is trivial, so \(\xi|_R=0\).
The kernel at \(R\) is \(\Sigma_0\) by
Lemma~\ref{lem:aq-primary-restriction-kernel} and
\eqref{eq:aq-primary-full-quadratic-kernel}.
This proves \eqref{eq:c6ocm-original-kernel}.
The argument concerns the original characters on \(N\);
it does not impose arithmetic vanishing on them or
replace \(X_2\) by a character space on a later subgroup.

\par\medskip\noindent\textbf{Actual arithmetic images and internal matching.}\enspace
Projection of \eqref{eq:c6jocm-joint-image} to the
harmonic factor gives
\[
 W_{\rm odd}(T_D\cap H)=W_{\rm odd}(T_D)=\mathcal A_4.
\]
The kernels on these two domains are \(U_D\cap H\)
and \(U_D\), respectively. The induced quotient
bijections are homeomorphisms because their sources
are compact and the targets are Hausdorff.
This proves \eqref{eq:c6ocm-harmonic-image}.
For \(t\in T_D\), choose \(h\in T_D\cap H\) with
the same \(W_{\rm odd}\)-value. Then \(th^{-1}\in U_D\),
so \(t=(th^{-1})h\), proving
\eqref{eq:c6ocm-internal-factorization}.
Both factors belong to \(T_D\); no splitting or
uniqueness of the factorization is needed.

For every \(c\in\mathcal C_3\), the same joint-image
theorem gives an actual arithmetic preimage of \((c,1)\).
It belongs to \(U_D\cap H\), and its cubic value is \(c\).
This recovers \eqref{eq:c6jocm-cubic-image};
the kernels on \(U_D\cap H\) and \(U_D\) are
\(V_D\cap H\) and \(V_D\). Compactness proves both
quotient homeomorphisms in \eqref{eq:c6ocm-cubic-quotients}.
The complete joint arithmetic-image construction has
already been proved in Theorem~\ref{thm:c6jocm-main}.

\par\medskip\noindent\textbf{Infinitude in both full local norm-one orders.}\enspace
Coefficient prime five suffices for both targets.
Use the full quadratic orders
\[
 \mathcal O_4=\mathbb Z_5[I]/(I^2+1),\qquad
 \mathcal O_3=\mathbb Z_5[\Omega]/(\Omega^2+\Omega+1),
 \qquad j_4=I,\quad j_3=1+2\Omega.
\]
The involutions send \(j_a\) to \(-j_a\);
\(j_4^2=-1\) and \(j_3^2=-3\). Thus \(j_a\) and
\(2j_a\) are units. In particular all these assertions
hold in the full split Gaussian algebra, with both
factors retained.

For \(t\in5\mathbb Z_5\), put
\begin{equation}\label{eq:c6ocm-cayley}
                      u_a(t)=(1+t j_a)(1-t j_a)^{-1}
                      \qquad(a=3,4).
\end{equation}
The denominator lies in \(1+5\mathcal O_a\), so is a
unit. The involution exchanges numerator and denominator;
hence \(u_a(t)\overline{u_a(t)}=1\), and
\(u_a(t)\equiv1\bmod5\).
If \(u_a(t)=u_a(s)\), clearing the two denominators gives
\[
 (1+t j_a)(1-s j_a)=(1+s j_a)(1-t j_a),
 \qquad 2j_a(t-s)=0.
\]
Multiplication by the inverse of \(2j_a\), and the
injective scalar inclusion \(\mathbb Z_5\subset\mathcal O_a\),
give \(t=s\). Thus the group
\[
 K_a=\{z\in1+5\mathcal O_a:z\bar z=1\}
\]
contains an injective family parametrized by the
infinite compact set \(5\mathbb Z_5\).

The filtration by \(1+5^n\mathcal O_a\) has finite
successive quotients embedded in the additive
five-groups \(5^n\mathcal O_a/5^{n+1}\mathcal O_a\).
It is complete and has trivial intersection.
Therefore \(1+5\mathcal O_a\), and its closed norm-one
subgroup \(K_a\), are pro-five. Their projections to
any pro-two group are trivial, so \(K_a\) lies in
the appropriate local odd-primary norm-one factor.
Embedding \(K_4\) at coefficient five and placing
identity at every other coefficient respects the
dyadic level-four condition. It gives an infinite
subgroup of \(\mathcal A_4\).

The group \(K_3\) is abelian and pro-five. Cubing
is an automorphism on every finite abelian five-group,
because three is invertible modulo its exponent.
The inverse cube maps are compatible with quotient
maps; their inverse limit proves that cubing is a
continuous automorphism of \(K_3\). Hence
\[
                K_3=K_3^3\subset(\mathcal N_{3,5,{\rm odd}})^3.
\]
Embedding this group at coefficient five, with identity
at all other coefficients, gives an infinite subgroup
of the specified cube target \(\mathcal C_3\).
This proves infinitude of the cube target itself.
It also keeps the primary-order convention explicit:
the Gaussian residue norm-one group at coefficient
five is \(\{(b,b^{-1}):b\in\mathbb F_5^\times\}\),
of order four, while \(K_4\) is infinite and pro-five.

Now \eqref{eq:c6ocm-harmonic-image} identifies both
harmonic indices in \eqref{eq:odd-cm-3} with the
cardinality of the infinite group \(\mathcal A_4\).
Likewise \eqref{eq:c6ocm-cubic-quotients} identifies
both indices in \eqref{eq:joint-odd-cm-3} with the
cardinality of the infinite group \(\mathcal C_3\).
This proves every assertion.
\end{proof} \par\medskip\noindent\textbf{Explicit arithmetic witnesses.}\enspace Values at the split coefficient primes five and thirteen witness the strictness explicitly. They are the
following exact instances of the primary-power and
commutator constructions already proved in
Theorem~\ref{thm:c6jocm-main}.
Retain \(e_r,j_2,j_3\) and the formulas
\eqref{eq:c6jocm-primary-support}--\eqref{eq:c6jocm-commutators}.

First, at the split Gaussian prime five, take
\[
 v_4=(6,6^{-1})\in
   (\mathbb Z[i]\otimes\mathbb Z_5)^\times
             \simeq\mathbb Z_5^\times\times\mathbb Z_5^\times,
\]
with identity at every other coefficient. The norm is one
and the dyadic level condition holds. The actual harmonic
Tate image supplies \(m_4\in M\cap H\) with this value.
Put \(a_4=m_4^{e_5}\) and \(w_4=[j_2,a_4]\).
The element \(a_4\) is pro-five and retains Tate value
\(v_4\). For \(p=2\), \(\Phi_p(a_4)=1\); for every
odd \(p\), \(\Phi_p(j_2)=1\). Thus all primary actions
of \(w_4\) are trivial. For every rational prime \(q\),
\[
 \rho_q(w_4)=-2e_2\rho_q(a_4)=0,
\]
because \(\rho_q(a_4)\) is supported at primary order
five. Hence \(w_4\in P_D\cap H=T_D\cap H\), using
\eqref{eq:c6jocm-arithmetic-kernel}.
The selector \(j_2\) conjugates \(\mathbb Q(i)\),
so it inverts the norm-one Tate value. Compute the
commutator in that actual Tate representation and
then apply the signed comparison on its arithmetic
domain:
\begin{equation}\label{eq:c6ocm-gaussian-witness}
                         W_{\rm odd}(w_4)=v_4^{-2}.
\end{equation}
No value of the frame on the selector outside \(M\)
is being assigned.

For the joint gate, use the split Eisenstein prime
thirteen and the supported value
\[
 v_3=(14,14^{-1})\in
   (\mathbb Z[\omega]\otimes\mathbb Z_{13})^\times
              \simeq\mathbb Z_{13}^\times\times\mathbb Z_{13}^\times.
\]
Its norm is one and its dyadic component is the identity.
Choose \(m_3\in M\cap H\) with corrected cubic value
\(v_3\) by \eqref{eq:c6jocm-individual-images},
and put \(a_3=m_3^{e_{13}}\), \(w_3=[j_3,a_3]\).
The element \(a_3\) is pro-thirteen and its corrected
cubic value is still \(v_3\). The prescribed central
two-primary correction in \eqref{eq:c6cm-signed}
is killed by the \(e_{13}\)-power, so the actual raw
cubic Tate value of \(a_3\) is also \(v_3\).

At \(p=13\), the selector \(j_3\) has trivial
\(\Phi_p\)-image; at every other \(p\), the image
of \(a_3\) is trivial. All primary actions of \(w_3\)
therefore vanish. Its Kummer values are
\[
 \rho_q(w_3)=-2e_3\rho_q(a_3)=0
 \qquad(q\ {\rm prime}),
\]
since they are supported at primary order thirteen.
Thus \(w_3\in P_D\cap H=T_D\cap H\).
The selector \(j_3\) fixes \(\mathbb Q(i)\); its
harmonic Tate action is linear over the CM coefficient
ring and commutes with the norm-one action of \(a_3\).
It conjugates \(\mathbb Q(\omega)\) and inverts the
cubic norm-one torus. The actual Tate commutator
and then the odd signed comparison give
\begin{equation}\label{eq:c6ocm-eisenstein-witness}
                   W_{\rm odd}(w_3)=1,\qquad
                   T_{\rm odd}(w_3)=v_3^{-2}.
\end{equation}
In particular \(w_3\in U_D\cap H\).
The correction is removed only after its stated
two-primary scope has been checked.

Both displayed values have infinite order. Explicitly,
for an odd prime \(p\), a unit \(b\) in one of these
full finite free \(\mathbb Z_p\)-algebras, and \(m\ge1\),
the binomial expansion gives
\[
 (1+p^m b)^p-1
   =p^{m+1}b+\sum_{j=2}^{p}\binom pj p^{mj}b^j
   \in p^{m+1}\mathcal O\setminus p^{m+2}\mathcal O.
\]
Every term after the first lies in \(p^{m+2}\mathcal O\).
For \(1+p=6,14\), induction gives exact valuation
\(n+1\) for \((1+p)^{p^n}-1\). These elements lie
in principal pro-\(p\) groups and have unbounded
orders in their finite congruence quotients.
Raising to \(-2\) is an automorphism on a pro-\(p\)
abelian group for these odd \(p\), so it preserves
infinite order. The procyclic closures of \(w_4,w_3\)
give the two explicit arithmetic witnesses of the original strictness proofs.
The same calculation at \(p=5\) applies to
\(u_a(5)-1=10j_a/(1-5j_a)\) in
\eqref{eq:c6ocm-cayley}, exhibiting a single
infinite-order element in each of those local families.

\par\medskip\noindent\textbf{The whole-odd organization of harmonic surjectivity.}\enspace
The original harmonic corollary organizes the same
construction with the entire odd procyclic part in
one step. Given \(v\in\mathcal A_4\), choose
\(m\in M\cap H\) with harmonic odd Tate value \(v\),
and set
\[
                         a=m^{\,1-e_2},\qquad w=[j_2,a].
\]
The power is taken in the closed procyclic subgroup
generated by \(m\). Its result is pro-odd, retains
the entire odd value \(v\), and satisfies
\(\rho_q(a)=(1-e_2)\rho_q(m)\) for every \(q\).
Its dyadic Kummer coordinate is zero.
Also \(\Phi_2(a)=1\), since that image is both
pro-odd and pro-two. The selector has trivial
\(\Phi_p\)-image for every odd \(p\), so every
primary action of \(w\) is trivial. Componentwise,
\[
 \rho_q(w)=-2e_2(1-e_2)\rho_q(m)=0.
\]
Therefore \(w\in P_D\cap H=T_D\cap H\), and the
same actual harmonic Tate commutator gives
\[
                         W_{\rm odd}(w)=v^{-2}.
\]
Raising to \(-2\) is an automorphism of
\(\mathcal A_4\): it is invertible on every finite
abelian odd-order quotient, and the inverses are
compatible. Thus one actual arithmetic element is
obtained for each full odd target value.
This is the whole-odd organization of the already
printed primary-power and commutator method.
The quotient and the internal matching factorization
are the compactness and same-value arguments already
given in the proof of \eqref{eq:c6ocm-harmonic-image}.

\par\medskip\noindent\textbf{Definition-based controls.}\enspace
The separately fixed finite controls preserve one
original character domain through a stable chain with
successive odd indices \(5,3,7,11\). They check relative
two-primary quotients, finite invariant-character
restriction, the unchanged original kernel, and actual
arithmetic matching in that model. Exact quadratic-ring
calculations modulo \(5^n\), \(1\le n\le5\), give
Cayley-family and Eisenstein-cube counts
\(1,5,25,125,625\). Seven adverse examples test the
odd-quotient, joint-image, arithmetic, and primary-order
hypotheses and the limits of the asserted factorizations.
These are finite controls; the actual arithmetic image
and the infinite assertions have the proofs cited and
given above.
\space
\section{The fifth cyclic cover and its full Tate character}
\label{sec:c6five-cover}

Use the same full group \(G\), multiplier-one subgroup \(M=\ker\lambda\),
arithmetic image \(H=H_{\mathbb Q}\), and action on \(F=\widehat F(x,y)\).
For \(h\in M\), one has
\[
 \Phi_h(x)=x,\qquad \Phi_h(y)=f_h^{-1}yf_h,\qquad f_h\in F',
\]
and the third peripheral conjugacy class is preserved with exponent one.
Let
\[
 K_{10}=\ker(F\longrightarrow C_5\times C_2),\qquad
 x\longmapsto(1,0),\quad y\longmapsto(0,1).
\]
Let \(N_{10}\) be the closed normal subgroup of \(F\) generated by
\(x^5,y^2,(xy)^{10}\), all of which lie in \(K_{10}\). Put
\[
 \mathcal O_5=\mathbb Z[\zeta_5],\qquad
 U_5(\widehat{\mathbb Z})=
 \{a\in(\mathcal O_5\otimes\widehat{\mathbb Z})^\times:a\bar a=1\},
\]
where the involution sends \(\zeta_5\) to \(\zeta_5^{-1}\).

This is the fifth-cover construction of \cite[Lemma~24.4]{C5AArithmeticQuotient2026}.
The comparison of complex and algebraic coverings is the Riemann
existence theorem and its fundamental-group corollary, written by
Mich\`ele Raynaud from unpublished notes of Alexander Grothendieck
\cite[Expos\'e XII, Theorem 5.1 and Corollary 5.2,
original pagination pp.~332--337]{C5ASGA1}.
The algebraic Abel--Jacobi comparison is classical; we use
Milne's account of the period lattice and the induced abelian
fundamental-group isomorphism
\cite[Theorem 2.5, pp.~7--8; Proposition 9.1, pp.~30--31]{C6AMilneJV2021}.
In the period comparison, the differential is
\((de)_0\circ\operatorname{ev}_P^\vee=(dj)_P\), where
\(\operatorname{ev}_P^\vee:T_PC_5\to H^0(C_5,\Omega^1)^\vee\).
The one-dimensional tangent line must not be identified with the
two-dimensional dual space. The note on Milne's p.~8 identifies the two; Theorem~2.5 is used here as stated.
The specific covering, integral module and boundary arguments follow.

\begin{lemma}[The fifth-cover Tate character]
\label{lem-aq-five-cover-character}
The homology action on \(K_{10}/N_{10}\) defines a continuous homomorphism
\[
                         \Omega_5:M\longrightarrow U_5(\widehat{\mathbb Z}).
\]
On \(H\cap M\), it is the full adelic Tate action of
\[
                         J_5=\operatorname{Jac}(C_5),
                         \qquad C_5:\ Y^2=X^5-1,
\]
in the covering marking. If \(h\in M\) has
\(f_h\in\widehat F_2''\), then \(\Omega_5(h)=1\).
\end{lemma}
\sourcecredit{The source interfaces for this section are \citet[Expos\'e XII, Theorem 5.1 and Corollary 5.2,
original pagination pp.~332--337]{C5ASGA1};
\citet[Theorem 2.5, pp.~7--8; Proposition 9.1, pp.~30--31]{C6AMilneJV2021}. The local argument gives the stated consequence.}

\begin{proof}
\proofanchor{lem-aq-five-cover-character:proof}
\par\medskip\noindent\textbf{The actual cover and filling.}\enspace
The map \(C_5\to\mathbb P^1\) given by \(t=X^5=Y^2+1\)
has degree ten and deck group \(C_5\times C_2\).
The two points over zero have ramification order five, the five
points over one have ramification order two, and the single point
over infinity has ramification order ten.
The monodromies of \(x,y\) are the two specified deck generators.
Deleting these eight points gives the covering subgroup \(K_{10}\).
Filling a puncture kills its peripheral loop. The deck conjugates
of \(x^5,y^2,(xy)^{10}\) give all eight loops up to orientation and
conjugacy, so their closed normal closure is exactly \(N_{10}\).
Thus \(K_{10}/N_{10}\) is the completed fundamental group of
the compact curve. Riemann--Hurwitz gives
\[
               2g-2=10\left(-2+\frac45+\frac12+\frac9{10}\right)=2,
               \qquad g=2.
\]
The finite-cover comparison and the profinite completion used here
are precisely the cited SGA~1 theorem and corollary.

\par\medskip\noindent\textbf{Preservation and the symplectic equation.}\enspace
The identity action on \(F^{\rm ab}\) preserves \(K_{10}\).
Peripheral preservation sends each filling generator to a conjugate
of itself. Applying this also to the inverse automorphism proves
equality of the preserved normal subgroups, so the action descends.
It fixes the punctures individually: \(x\) fixes the two lifts
over zero; \(f_h\in F'\subset K_{10}\) contributes no deck
translation to the five lifts over one; infinity has a single lift.
The peripheral exponents are one. More explicitly, write
\(\Phi_h(g)=k_g g\), with \(k_g\in K_{10}\), for any coset
representative \(g\). The image of \(gx^5g^{-1}\) is its
\(K_{10}\)-conjugate by \(k_g\). For \(gy^2g^{-1}\), use in
addition \(g f_h^{-1}g^{-1}\in K_{10}\). At infinity, a power
of \(xy\) removes the deck image of any initial conjugator,
since its deck image generates the degree-ten group and it
centralizes \((xy)^{10}\). Thus the peripheral classes are fixed
as conjugacy classes inside \(K_{10}\), which is what the following
partial filling requires.

Fill seven punctures and keep the point over infinity punctured.
A surface basis of the genus-two once-punctured surface has boundary
\([a_1,b_1][a_2,b_2]\). Preserving its conjugacy class preserves
\[
                       [a_1]\wedge[b_1]+[a_2]\wedge[b_2]
\]
in the second lower-central quotient.
Commutator collection identifies that quotient of a free group
with the exterior square of its abelianization; class-two
unitriangular quotients modulo each positive integer distinguish
the coefficients of the spanning wedges. The identification
therefore also holds after profinite completion.
The displayed equality is the integral symplectic equation on
\[
                 \widehat L,\qquad
                 L=H_1(C_5(\mathbb C),\mathbb Z)\simeq\mathbb Z^4.
\]
It holds at every finite coefficient level, including at two.

\par\medskip\noindent\textbf{The full integral centralizer.}\enspace
The action commutes with the order-five deck rotation, which is
induced by conjugation by \(x\), because \(\Phi_h(x)=x\).
For \(\delta:(X,Y)\mapsto(\zeta_5X,Y)\), the holomorphic differentials
\(dX/Y,X\,dX/Y\) have eigenvalues \(\zeta_5,\zeta_5^2\).
Their conjugates have eigenvalues \(\zeta_5^{-1},\zeta_5^{-2}\).
Hence the characteristic polynomial on rational homology is
\(\Phi_5\), and \(L\otimes\mathbb Q\) has rank one over
\(\mathbb Q(\zeta_5)\).
The lattice \(L\) is torsion-free over \(\mathcal O_5\), since
every nonzero element of the order is invertible rationally.

We check the completed integral orders explicitly.
The formula \(\Phi_5'(\zeta_5)=5\zeta_5^4/(\zeta_5-1)\),
with \(\operatorname{Nm}(\zeta_5-1)=5\), gives discriminant \(5^3\).
For \(\ell\ne5\), the completed order is finite étale over
\(\mathbb Z_\ell\), hence a product of unramified discrete
valuation rings. At five, \(\pi=\zeta_5-1\) satisfies
\[
                   \pi^4+5\pi^3+10\pi^2+10\pi+5=0,
 \qquad 5(1+2\pi+2\pi^2+\pi^3)=-\pi^4.
\]
This is an Eisenstein equation. The ring \(\mathbb Z_5[\pi]\)
is a domain with unique maximal ideal \((\pi)\); the parenthesized
element is a unit. In an expansion \(\sum_{j=0}^3a_j\pi^j\),
the least \(4v_5(a_j)+j\) is unique. It gives the valuation and
shows that every nonzero element is a power of \(\pi\) times a unit.
Thus this ring is a discrete valuation ring.
Every completed lattice \(L\otimes\mathbb Z_\ell\) is consequently
free of rank one over each factor of
\(\mathcal O_5\otimes\mathbb Z_\ell\). The ranks are one because
the rational module has rank one over the cyclotomic field.
Its full integral scalar centralizer is therefore
\(\mathcal O_5\otimes\widehat{\mathbb Z}\).
No global principal-ideal or class-number assertion is needed.

The deck rotation preserves the intersection pairing, so its
symplectic adjoint is its inverse. The adjoint on the whole
scalar order is consequently \(a\mapsto\bar a\).
An invertible scalar preserves the pairing exactly when
\(a\bar a=1\). Hence the action has values in
\(U_5(\widehat{\mathbb Z})\).
Composition follows from the original action law, and continuity
on every finite homology quotient gives continuity on the inverse limit.

\par\medskip\noindent\textbf{The marked arithmetic Tate action.}\enspace
Lift the tangential point at \(t=0\) directed toward one to
\(X=0,Y=i\), with leading coefficient one in \(X=t^{1/5}\).
The coefficients of \(Y=i(1-t)^{1/2}\), the fifth roots of unity
and all constant choices in this lift belong to
\(\mathbb Q^{\rm ab}\), so \(H\cap M\) fixes them.
Functoriality gives the actual arithmetic action on this algebraic
cover and its compactification. Inner changes of a based lift
act trivially after abelianization.

The Abel--Jacobi map identifies the compact abelianized
fundamental group with the full Tate module of \(J_5\).
In the complex marking the period lattice gives, for every \(n\),
\[
              L/nL\simeq(n^{-1}L)/L\simeq J_5[n](\mathbb C).
\]
To see equivariance directly, let
\(j(P)=[P-\infty]\) be the algebraic Abel--Jacobi map and pull
back \([n]:J_5\to J_5\) along \(j\). In the period marking,
\(j\) induces the identity on \(L\), so this is the connected
cover with deck map \(L/nL\to J_5[n]\),
\(\gamma\mapsto\gamma/n\). The covering comparison identifies
it with that actual algebraic pullback. On its deck transformations,
\[
 \sigma\,\mathrm{trans}_T\,\sigma^{-1}
                 =\mathrm{trans}_{\sigma(T)}\qquad(T\in J_5[n]).
\]
This gives the covariant Tate action, with no scalar, inverse or
projective ambiguity. The algebraic maps \([m]\) between the
multiplication covers give the usual torsion transition maps.
Consequently all the displayed finite-level maps are equivariant
and compatible with the full inverse limit.
This identifies \(\Omega_5|_{H\cap M}\) with the full adelic
Tate action in the covering marking, not just its rational
or projective representation.

\par\medskip\noindent\textbf{The second-commutator kernel.}\enspace
The inclusion \(F'\subset K_{10}\) gives \(F''\subset K_{10}'\).
The subgroup \(K_{10}'\) is closed and normal in \(F\).
If \(f_h\in F''\), the formulas for \(\Phi_h(x)\) and
\(\Phi_h(y)\) become the identity formulas in \(F/K_{10}'\).
These two elements topologically generate that quotient, so its
induced automorphism is the identity. It fixes \(K_{10}^{\rm ab}\)
and its compact-curve homology quotient, proving \(\Omega_5(h)=1\).
\end{proof}
\space
\section{The fifth CM character does not determine the cubic sign}
\label{sec:c6five-no-factor}

\begin{corollary}[The fifth CM sign does not factor]
\label{cor-aq-fifth-cm-no-factorization}
Let \(G=\widehat{\mathrm{GT}}\), let \(H\) be its actual arithmetic
subgroup, and write \(M=\ker\lambda\),
\(H^{\rm cyc}=H\cap M=G_k\), where \(k=\mathbb Q^{\rm ab}\).
Put \(K_5=\mathbb Q(\zeta_5)\) and
\(J_5=\operatorname{Jac}(Y^2=X^5-1)\).
Let \(\Omega_5\) be the fifth-cover character of
Lemma~\ref{lem-aq-five-cover-character}, and define
\[
 \kappa(\sigma)=\frac{\sigma(\sqrt[4]{3})}{\sqrt[4]{3}}
       \quad(\sigma\in G_k),
\]
using the positive real fourth root.  There is no continuous homomorphism
\[
 \chi:\Omega_5(H^{\rm cyc})\longrightarrow\{1,-1\}
 \quad\text{such that}\quad \kappa=\chi\circ\Omega_5.
\]
\end{corollary}
\sourcecredit{The component results used here are Lemma~\ref{lem-aq-five-cover-character}, with their source credits.}

\begin{proof}
\proofanchor{cor-aq-fifth-cm-no-factorization:proof}
\textbf{The only fifth-CM field bound needed.}
Set \(L_5=k(J_5[\mathrm{tors}])\).
The established fifth-cover component gives the actual full Tate action
\(\Omega_5|_{G_k}\), together with the rank-one
\(\mathbb Z_\ell[\zeta_5]\)-module structure of \(T_\ell J_5\)
for every coefficient prime \(\ell\).
All the \(\mathbb Z[\zeta_5]\)-endomorphisms are defined over \(K_5\).
Consequently the action of \(G_{K_5}\) on each Tate module is by units
of its commutative coefficient order.  Its simultaneous action on all
Tate modules therefore has abelian image.  Thus
\(K_5(J_5[\mathrm{tors}])/K_5\) is abelian.  Since
\(k/K_5\) is abelian as well, their compositum satisfies
\begin{equation}\label{eq:c6five-sign-abelian}
L_5\subset K_5^{\rm ab}.
\end{equation}
This uses the scalar centralizer over \(K_5\); it does not impose
norm one before restricting to the multiplier-one subgroup.

\textbf{The fourth root of three is excluded from that abelian closure.}
Put \(a=\sqrt[4]{3}\) and \(D_3=\mathbb Q(i,a)\).
The polynomial \(X^4-3\) is Eisenstein at \(3\), and
\(\mathbb Q(a)\) is real.  Hence \([D_3:\mathbb Q]=8\).
The automorphisms
\[
 r(a)=ia,\quad r(i)=i,\qquad
 c(a)=a,\quad c(i)=-i
\]
give \(\operatorname{Gal}(D_3/\mathbb Q)=D_8\), with
\(r^4=c^2=1\) and \(crc^{-1}=r^{-1}\).
Its maximal abelian subfield is \(\mathbb Q(i,\sqrt3)\);
its three quadratic subfields are
\(\mathbb Q(i)\), \(\mathbb Q(\sqrt3)\), and
\(\mathbb Q(\sqrt{-3})\).

The intersection \(D_3\cap K_5\) is Galois over \(\mathbb Q\)
and is a subfield of the cyclic quartic field \(K_5\).
It cannot be \(K_5\), since \(D_8^{\rm ab}\cong C_2^2\)
has no cyclic quotient of order four.  It cannot be the unique
quadratic subfield \(\mathbb Q(\sqrt5)\) of \(K_5\), since this
is absent from the preceding list.  Therefore
\(D_3\cap K_5=\mathbb Q\), and restriction gives
\begin{equation}\label{eq:c6five-sign-dihedral}
\operatorname{Gal}(D_3K_5/K_5)\cong D_8.
\end{equation}
If \(a\) belonged to \(K_5^{\rm ab}\), then \(i\in k\subset
K_5^{\rm ab}\) would imply \(D_3K_5\subset K_5^{\rm ab}\),
contradicting the nonabelian group in \eqref{eq:c6five-sign-dihedral}.  Thus
\begin{equation}\label{eq:c6five-sign-exclusion}
a\notin K_5^{\rm ab}.
\end{equation}
In particular \(a\notin k\), whereas \(a^2=\sqrt3\in k\).
The field \(A_0=k(a)\) is therefore quadratic over \(k\), and
\(\kappa:G_k\to\{1,-1\}\) is its continuous nontrivial
quadratic character, with kernel \(G_{A_0}\).

\textbf{The actual Tate kernel rules out the factorization.}
Since \(\Omega_5|_{G_k}\) is the full Tate representation of
\(J_5\), its kernel is exactly \(G_{L_5}\).  The continuous
surjection from the compact group \(G_k\) to its Hausdorff image
induces the topological isomorphism
\[
 G_k/G_{L_5}=\operatorname{Gal}(L_5/k)
                  \xrightarrow{\ \sim\ }\Omega_5(H^{\rm cyc}).
\]
Any proposed factorization would give
\(G_{L_5}\subset\ker\kappa=G_{A_0}\), and hence
\(A_0\subset L_5\) by Galois correspondence.  This contradicts
\eqref{eq:c6five-sign-abelian} and \eqref{eq:c6five-sign-exclusion}.  In fact this kernel obstruction rules out any
homomorphism with the required factorization, even without continuity.
\end{proof} \paragraph{Method and dependencies.} The kernel obstruction is the method of \cite[Corollary~25.3]{C5AArithmeticQuotient2026}. Its source proof obtains
the exclusion from the full fifth-CM intersection theorem. The proof
above establishes that exclusion directly from the abelian CM upper
field and the dihedral splitting field. It consequently needs neither
finite-division lower containment. The covering and marked Tate comparison are those of Lemma~\ref{lem-aq-five-cover-character}, with its credits and complete proof. The character \(\kappa\)
is exactly the previously fixed positive-root cubic sign.
\space
\section{The fifth-CM division field and its elliptic intersections}
\label{sec-aq-fifth-cm-intersections}

Fix one algebraic closure of \(\mathbb Q\), and put
\[
 k=\mathbb Q^{\rm ab},\qquad
 K_3=\mathbb Q(\sqrt{-3}),\quad K_4=\mathbb Q(i),\quad
 K_5=\mathbb Q(\zeta_5).
\]
For the actual varieties
\[
 E_3:y^2=x^3+1,\qquad E_4:y^2=x^3-x,\qquad
 J_5=\operatorname{Jac}(y^2=x^5-1),
\]
write
\[
 L_3=k(E_3[\mathrm{tors}]),\quad
 L_4=k(E_4[\mathrm{tors}]),\quad
 L_5=k(J_5[\mathrm{tors}]).
\]
The complete image theorem, Proposition~\ref{prop:aq-cm-cm-images},
gives \(L_3=K_3^{\rm ab}\) and \(L_4=K_4^{\rm ab}\).
Proposition~\ref{prop:c6rc-cm-intersection} gives their exact
intersection. The quadratic--quartic upper bound and its Gaussian
specialization have already been proved in
Lemma~\ref{lem-aq-fifth-cm-common-bound}; they are used here at
their complete infinite-field scope.

Lemma~\ref{lem-aq-five-cover-character} identifies the fifth-cover
homology with the actual full Tate module of \(J_5\), through
the algebraic Abel--Jacobi comparison and compatible multiplication
covers. It also proves the full integral rank-one
\(\mathbb Z[\zeta_5]\)-module assertion at every coefficient
prime, including five. Thus no rational or projective substitute
for the actual torsion representation is involved below.
Write \(\delta:(x,y)\mapsto(\zeta_5x,y)\) for the curve
automorphism defined over \(K_5\), and for its induced CM operator.
The actual scalar action over \(K_5\), and the resulting
abelian upper field, were proved in
\eqref{eq:c6five-sign-abelian}. Thus
\begin{equation}\label{eq-aq-fifth-cm-upper-field}
                              L_5\subset K_5^{\rm ab}.
\end{equation} This is the field theorem \cite[Theorem~25.1]{C5AArithmeticQuotient2026}.
Its finite three-torsion construction is given with the full polarization calculation. We give two ways to determine the
elliptic five-torsion image and two distinct final independence
arguments. The finite dyadic input is the actual-curve theorem
of Yelton, credited at the precise corollary below.
All fourth roots in the statement are the positive real choices.

\begin{theorem}[Intersections of three CM division fields]
\label{thm-aq-fifth-cm-intersections}
Put \(D_{35}=\mathbb Q(E_3[5])\).
\begin{enumerate}
\item The field \(D_{35}\) contains \(K_3\), its Galois group
over \(K_3\) is the scalar group \(\mathbb F_{25}^{\times}\), and
\begin{equation}\label{eq-aq-fifth-cm-elliptic-group}
 \operatorname{Gal}(D_{35}/\mathbb Q)\simeq C_{24}\rtimes_5C_2.
\end{equation}
Let \(M_{35}\) be the fixed field of the unique order-three
subgroup of \(\operatorname{Gal}(D_{35}/K_3)\). Then
\begin{equation}\label{eq-aq-fifth-cm-sixteen-group}
 \operatorname{Gal}(M_{35}/\mathbb Q)
 =\langle r,c:r^8=c^2=1,\;crc^{-1}=r^5\rangle
 \simeq C_8\rtimes_5C_2.
\end{equation}
\item The pairwise intersections are
\begin{align}
 L_3\cap L_4&=k(3^{1/4}),\label{eq-aq-fifth-cm-pair-34}\\
 L_4\cap L_5&=k(5^{1/4}),\label{eq-aq-fifth-cm-pair-45}\\
 L_3\cap L_5&=kM_{35}.\label{eq-aq-fifth-cm-pair-35}
\end{align}
Each displayed extension of \(k\) has degree two.
\item The last two intersections already occur at the finite levels
\begin{equation}\label{eq-aq-fifth-cm-finite-inclusions}
 k(5^{1/4})\subset k(J_5[8]),\qquad
 kM_{35}\subset k(J_5[3]).
\end{equation}
\item The triple intersection is \(k\). Restriction to the
three quadratic fields gives an isomorphism
\begin{equation}\label{eq-aq-fifth-cm-independent-fields}
 \begin{gathered}
 \operatorname{Gal}\bigl(k(3^{1/4},5^{1/4})M_{35}/k\bigr)
 \\
 \xrightarrow{\ \sim\ }
 \operatorname{Gal}(k(3^{1/4})/k)\times
 \operatorname{Gal}(k(5^{1/4})/k)\times
 \operatorname{Gal}(kM_{35}/k)\simeq C_2^3.
 \end{gathered}
\end{equation}
\end{enumerate}
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[Corollary 1.2(a), author p.~2]{C6AYelton2019}.
The component results used here are Lemma~\ref{lem-aq-fifth-cm-common-bound}, Proposition~\ref{prop:c6rc-cm-intersection}, with their source credits.}

\begin{proof}
\proofanchor{thm-aq-fifth-cm-intersections:proof}
\par\medskip\noindent\textbf{The actual elliptic scalar representation.}\enspace
Five is inert in \(K_3\), so
\(\mathbb Z[\omega]/5=\mathbb F_{25}\), and the CM action
makes \(E_3[5]\) a one-dimensional space over this field.
An automorphism fixing all of \(E_3[5]\) fixes the operator
\((x,y)\mapsto(\omega x,y)\). A nontrivial restriction to
\(K_3\) would conjugate that operator to its square. The two
operators are distinct: \(\omega-\omega^2\) has norm three,
so it is invertible modulo five. Equivalently, their minimal
polynomial is the irreducible \(T^2+T+1\) over \(\mathbb F_5\).
Thus \(K_3\subset D_{35}\), and
\[
             \operatorname{Gal}(D_{35}/K_3)
                              \subset\mathbb F_{25}^{\times}.
\]
The following two arguments each determine this actual scalar group.

\par\medskip\noindent\textbf{The scalar image from a local valuation.}\enspace
Let \(P=(x,y)\) be any nonzero point of order five.
The addition law on \(y^2=x^3+1\) gives
\begin{equation}\label{eq-aq-fifth-cm-addition-abscissae}
 x(2P)=\frac{x^4-8x}{4(x^3+1)},\qquad
 x(3P)=\frac{x^9-96x^6+48x^3+64}{9x^2(x^3+4)^2}.
\end{equation}
The first expression follows from the tangent slope
\(3x^2/(2y)\). For the second, use
\[
 y(2P)=-y+\frac{3x^2}{2y}\bigl(x-x(2P)\bigr)
\]
in the slope \((y(2P)-y)/(x(2P)-x)\), and then use
\(x(P+2P)=\text{slope}^2-x-x(2P)\).
These denominators are nonzero. The equality \(y=0\) would
give order two, while
\[
           x(2P)-x=-\frac{3x(x^3+4)}{4(x^3+1)}
\]
shows that \(x=0\) or \(x^3+4=0\) would give
\(x(2P)=x(P)\). For a nonzero point, this forces
\(2P=-P\), hence order three.
Since \(3P=-2P\), the two abscissae in
\eqref{eq-aq-fifth-cm-addition-abscissae} are equal.
With \(v=x^3\), cross multiplication has numerator
\[
 \begin{split}
 &9v(v-8)(v+4)^2-4(v+1)(v^3-96v^2+48v+64)\\
 &\hspace{20mm}=5v^4+380v^3-240v^2-1600v-256.
 \end{split}
\]
Consequently
\begin{equation}\label{eq-aq-fifth-cm-division-polynomial}
                 5x^{12}+380x^9-240x^6-1600x^3-256=0.
\end{equation}

Complete \(K_3\) at five and normalize the valuation by
\(v_5(5)=1\). This completion is unramified quadratic over
\(\mathbb Q_5\). Put \(U=1/x\). The equation becomes
\[
                  5+380U^3-240U^6-1600U^9-256U^{12}=0.
\]
The nonzero coefficient valuations are \(1,1,1,2,0\).
If \(v_5(U)\leq0\), the last term is the unique term of
smallest valuation, which cannot occur in a sum equal to zero.
Thus \(v_5(U)>0\). The middle three terms then have valuation
strictly greater than one, so the first and last terms must
have equal valuation. It follows that
\[
 v_5(U)=\frac1{12},\qquad v_5(x)=-\frac1{12},\qquad
 v_5(y)=-\frac18,\qquad v_5(-x/y)=\frac1{24}.
\]
For the value of \(y\), use \(y^2=x^3+1\) and
\(v_5(x^3)=-1/4<0\).
The local point field consequently has ramification degree
divisible by twenty-four. Its local degree is at most the
global degree \([K_3(P):K_3]\), which is the orbit size of
\(P\) under the scalar Galois group and is at most twenty-four.
These inequalities force the scalar image to have order
twenty-four, hence to be all of \(\mathbb F_{25}^{\times}\).

\par\medskip\noindent\textbf{The scalar image from the proved CM normalization.}\enspace
There is a second route using the complete arithmetic image
already established in \eqref{eq:c6cm-C3}:
\[
 \varrho_3(G_{K_3})
 =\{u\in\widehat{\mathbb Z[\omega]}^{\,\times}:
                              u\equiv1\pmod{2(1-\omega)}\}.
\]
The associate choice \(\pi_3=\sqrt{-3}\) defines the same
normalization ideal. An arbitrary coefficient-five unit,
with all other local components equal to one, satisfies
this congruence. Reduction modulo five therefore gives all
of \(\mathbb F_{25}^{\times}\). The input is the actual
raw Tate image with its one global normalization, not a
collection of independent local root-of-unity quotients.
This proves the same scalar image without using the preceding
division polynomial. It reuses the already proved arithmetic
CM image theorem at exactly this scope.

\par\medskip\noindent\textbf{The two exact elliptic Galois groups.}\enspace
Actual complex conjugation \(c\) has order two, is nontrivial
on \(K_3\), and acts on \(\mathbb F_{25}\) by fifth powers.
It splits the quadratic quotient. Thus
\[
 \operatorname{Gal}(D_{35}/\mathbb Q)
 =\langle r,c:r^{24}=c^2=1,\;crc^{-1}=r^5\rangle,
\]
which proves \eqref{eq-aq-fifth-cm-elliptic-group}.
The unique order-three scalar subgroup \(\langle r^8\rangle\)
is characteristic in the scalar group, hence normal in the
whole group. Its fixed field has exactly the presentation
\eqref{eq-aq-fifth-cm-sixteen-group}.

The derived subgroup of that order-sixteen group is
\(\langle r^4\rangle\), of order two: the commutator of
the two generators gives this subgroup, and quotienting
by it makes the generators commute. For any finite Galois
extension \(F/\mathbb Q\), its intersection with \(k\)
is the fixed field of its derived subgroup, because this
is its maximal abelian subextension. Therefore
\begin{equation}\label{eq-aq-fifth-cm-m35-degree}
                               [kM_{35}:k]=2.
\end{equation}

The Weil pairing places \(K_5\) in \(D_{35}\) and identifies
restriction to it with the determinant. On a scalar this
determinant is its sixth power, the norm to \(\mathbb F_5\).
Write \(t=\det(r)\), so \(|t|=4\), and
\(\det(c)=-1=t^2\). The order-three subgroup has determinant
one, so \(K_5\subset M_{35}\). Its determinant character
is \(r^ic^j\mapsto t^{i+2j}\), with kernel
\begin{equation}\label{eq-aq-fifth-cm-determinant-kernel}
 \{1,r^4,r^2c,r^6c\}=\langle r^2c\rangle\simeq C_4,
 \qquad (r^2c)^2=r^4.
\end{equation}
Thus \(M_{35}\) is abelian over both \(K_3\) and \(K_5\).
Its maximal abelian subfield is exactly \(K_3K_5\), since
this is an abelian degree-eight subfield and its derived
subgroup has order two.
The fields \(K_3,K_5\) are independent: the unique quadratic
subfield of the latter is the real field \(\mathbb Q(\sqrt5)\).
Lemma~\ref{lem-aq-fifth-cm-common-bound} and
\eqref{eq-aq-fifth-cm-m35-degree} therefore give
\begin{equation}\label{eq-aq-fifth-cm-cubic-upper}
                        K_3^{\rm ab}\cap K_5^{\rm ab}=kM_{35}.
\end{equation}

\par\medskip\noindent\textbf{The actual three-torsion scalar group.}\enspace
Put \(D_{53}=\mathbb Q(J_5[3])\) and \(V=J_5[3]\).
Since three has order four modulo five, \(\Phi_5\) is
irreducible over \(\mathbb F_3\). The integral CM action
therefore makes
\[
              A=\mathbb F_3[\delta]\simeq\mathbb F_{81},
              \qquad \dim_A V=1.
\]
The involution induced by \(\zeta_5\mapsto\zeta_5^{-1}\)
is \(b\mapsto\bar b=b^9\).
An element fixing \(V\) must fix the CM operator, whose
four nontrivial fifth-root powers remain distinct on \(V\); the exact
conjugation relation \(\sigma\delta\sigma^{-1}
=\delta^{\chi_5(\sigma)}\) thus proves \(K_5\subset D_{53}\).
The nondegenerate Weil pairing also places
\(K_3=\mathbb Q(\mu_3)\) in \(D_{53}\).

Choose an \(\mathbb F_{81}\)-basis of \(V\) and a primitive
third root to identify its Weil pairing with an alternating
nondegenerate \(\mathbb F_3\)-bilinear form \(B\).
The principal polarization is preserved by the curve
automorphism, so the adjoint of \(\delta\) is
\(\delta^{-1}\). By linearity, the adjoint of every
\(b\in\mathbb F_{81}\) is \(b^9\).
For an actual Galois scalar \(b\), equivariance of the
pairing and nondegeneracy consequently imply
\begin{equation}\label{eq:c6fifth-scalar-multiplier}
                         b^{10}=b\bar b=\mu(b),
                         \qquad\mu(b)\in\mathbb F_3^{\times},
\end{equation}
where \(\mu\) is the actual cyclotomic multiplier modulo
three. This is equality of scalar operators, not just an
equality of their determinants.

Let \(G_0=\operatorname{Gal}(D_{53}/\mathbb Q)\), and let
\(S=\operatorname{Gal}(D_{53}/K_5)\) be its scalar subgroup.
Equation \eqref{eq:c6fifth-scalar-multiplier} places \(S\)
in the cyclic group \(\mu_{20}\subset\mathbb F_{81}^{\times}\).
As \(K_3\cap K_5=\mathbb Q\), the restriction of \(\mu\)
to \(G_{K_5}\) is surjective. A scalar with \(b^{10}=-1\)
has two-primary part of order four. Hence
\[
                          |S|\in\{4,20\}.
\]
The odd subgroup \(O=S\cap\mu_5\), of order one or five,
is characteristic in \(S\) and normal in \(G_0\). Thus
\[
 \overline G_0=G_0/O,\qquad |\overline G_0|=16,\qquad
 1\longrightarrow S/O\simeq C_4\longrightarrow\overline G_0
                        \longrightarrow C_4\longrightarrow1.
\]
No full-image claim \(S=\mu_{20}\) is required. The needed
order-four subgroup is forced by the actual multiplier.

\par\medskip\noindent\textbf{Abelian kernels directly from inversion.}\enspace
This quotient already suffices for the field comparison.
Let \(z\) generate its scalar subgroup of order four and
choose a lift \(R\) of \(\zeta_5\mapsto\zeta_5^3\).
Conjugation on scalars is Frobenius, so
\[
                            RzR^{-1}=z^3=z^{-1}.
\]
The derived subgroup is exactly the central subgroup
\(\langle z^2\rangle\simeq C_2\): this commutator occurs,
and its quotient makes the generators commute.
Since \(\mu(z)=-1\), multiplying \(R\) by \(z\) if necessary
arranges \(\mu(R)=1\). Every element is \(z^iR^j\), and
its multiplier is \((-1)^i\). Therefore
\[
                        \ker\mu=\langle z^2,R\rangle
\]
is abelian, while the kernel over \(K_5\) is the cyclic
group \(\langle z\rangle\). Thus the actual field \(D_{53}^{O}\)
is abelian over both base fields and has a quadratic extension
after adjoining \(k\). Equation \eqref{eq-aq-fifth-cm-cubic-upper}
already identifies that extension with \(kM_{35}\).
This sufficient argument uses neither an identity \(R^4=-1\)
nor an equality of the finite fields over \(\mathbb Q\).
The following trace calculation gives the stronger original determination of the extension sign and the exact cyclic kernel
over \(K_3\).

\par\medskip\noindent\textbf{The trace form and the exact extension sign.}\enspace
The adjoint identity describes the entire form. If
\(L(u)=B(u,1)\), then
\(B(u,v)=L(v^9u)\). Nondegeneracy of the finite-field trace
pairing gives a unique \(\Delta\in\mathbb F_{81}\) with
\(L(u)=\operatorname{Tr}_{\mathbb F_{81}/\mathbb F_3}(\Delta u)\).
The nonzero form has \(\Delta\ne0\), and therefore
\begin{equation}\label{eq-aq-fifth-cm-trace-form}
 B(u,v)=\operatorname{Tr}_{\mathbb F_{81}/\mathbb F_3}
                      (\Delta u v^9),
 \qquad \Delta^9=-\Delta.
\end{equation}
For the last identity, apply the ninth power under the
trace to \(B(v,u)\). Skew symmetry says that the trace
against \(\Delta^9+\Delta\) vanishes on every field element;
nondegeneracy of the trace pairing gives the asserted equality.
In particular,
\begin{equation}\label{eq-aq-fifth-cm-delta-sign}
                                 \Delta^8=-1.
\end{equation}

Choose a lift \(R\in G_0\), in the original representation,
of \(\zeta_5\mapsto\zeta_5^3\). In the chosen field basis
it acts as \(R(u)=a u^3\) with \(a\in\mathbb F_{81}^{\times}\).
The similitude equation and invariance of trace under the
inverse Frobenius, the twenty-seventh power, give
\[
                         (\Delta a^{10})^{27}=\mu(R)\Delta.
\]
Raising this identity to the third power, using
\(\Delta^{81}=\Delta\) and \(a^{80}=1\), gives
\(a^{10}=\mu(R)\Delta^2\). Consequently
\begin{equation}\label{eq-aq-fifth-cm-semilinear-sign}
 R^4=a^{1+3+9+27}=a^{40}
                         =\mu(R)^4\Delta^8=-1.
\end{equation}
This equality holds before taking the odd quotient; it fixes
the extension sign in the actual torsion representation.

Choose the scalar generator \(z\) of order four, so
\(z^2=-1\) and \(\mu(z)=-1\). Multiplying \(R\) by this
scalar if necessary arranges \(\mu(R)=1\); the preceding
calculation still gives \(R^4=-1\).
In \(\overline G_0\), set
\[
                              r=R,\qquad c=r^{-2}z.
\]
Since \(rzr^{-1}=z^{-1}\), the square \(r^2\) commutes
with \(z\). Direct multiplication yields
\[
 r^8=1,\qquad c^2=r^{-4}z^2=1,\qquad
                         crc^{-1}=rz^{-2}=r^5.
\]
These elements generate: \(z=r^2c\), and the images of
\(r,z\) generate the scalar subgroup and the quotient.
The order is sixteen, so this is exactly the presentation
\eqref{eq-aq-fifth-cm-sixteen-group}. Its multiplier kernel
is \(\langle r\rangle\simeq C_8\), and its kernel over
\(K_5\) is \(\langle z\rangle\simeq C_4\).

\par\medskip\noindent\textbf{The finite three-division inclusion.}\enspace
Put \(M_{53}=D_{53}^{O}\). The odd subgroup \(O\) is
trivial under \(\mu\), so both \(K_3\) and \(K_5\) lie
in \(M_{53}\). The actual multiplier identifies
\(\operatorname{Gal}(M_{53}/K_3)\) with \(\langle r\rangle\),
while its group over \(K_5\) is \(\langle z\rangle\).
Thus \(M_{53}\) is abelian over both fields. Its derived
group is \(\langle r^4\rangle\), of order two, so
\[
 [kM_{53}:k]=2,\qquad
 kM_{53}\subset K_3^{\rm ab}\cap K_5^{\rm ab}=kM_{35}.
\]
The right-hand extension also has degree two. Hence
\begin{equation}\label{eq-aq-fifth-cm-three-division-inclusion}
                        kM_{35}=kM_{53}\subset k(J_5[3]).
\end{equation}
This field equality follows from their actual inclusions
in the common abelian closure and the computed degrees.
No equality \(M_{53}=M_{35}\) over \(\mathbb Q\), or
Galois realization of a merely abstract finite model,
has been assumed.

\par\medskip\noindent\textbf{The finite eight-division inclusion.}\enspace
For an actual separable polynomial of odd degree \(2g+1\),
\(g\geq2\), Yelton's specialization corollary places
\[
                 \sqrt[4]{\prod_{j\ne i}(\alpha_j-\alpha_i)}
\]
in the eight-division field of its hyperelliptic Jacobian,
together with the stated two-torsion and roots of unity
\cite[Corollary 1.2(a), author p.~2]{C6AYelton2019}.
This is the actual-curve corollary, rather than an assertion
about the generic family alone. In the general-case proofs of \cite{C6AYelton2019}, a prime or component above \((p)\) has to be
chosen before the residue field on p.~11 is formed; the last step of the proof of Lemma~4.2(b) (p.~11) has to use the similitude
multiplier rather than the determinant, and the cyclotomic kernel \(G_2\cap\operatorname{Sp}\) rather than \(\Gamma(2)\); and in even
degree the rings on p.~11 must invert every \(\alpha_i-\alpha_j\) with \(i<j\leq d\). With these changes the arguments go through,
and none of them touches the case used here: characteristic zero, odd degree, the curve \(y^2=x^5-1\).
The specialization uses the open configuration where every branch
difference is invertible. The specialization display in the 2017 note omits these inverses; the actual-curve corollary is used here as stated.
Apply it over \(k\) to \(x^5-1\). All roots and roots
of unity already lie in \(k\). For \(\alpha_i=\zeta_5^i\),
\[
 \prod_{j\ne i}(\alpha_j-\alpha_i)=f'(\alpha_i)
                                           =5\alpha_i^4.
\]
The sign is positive because there are four factors.
Its fourth roots differ from \(\alpha_i5^{1/4}\) by
elements of \(\mu_4\subset k\). At the root one the
same calculation is simply \(f'(1)=5\). Thus
\begin{equation}\label{eq-aq-fifth-cm-eight-division-inclusion}
                              k(5^{1/4})\subset k(J_5[8]).
\end{equation}

\par\medskip\noindent\textbf{The complete pairwise intersections.}\enspace
The first equality is Proposition~\ref{prop:c6rc-cm-intersection}.
For the second, \eqref{eq-aq-fifth-cm-upper-field} and
\eqref{eq-aq-fifth-cm-gaussian-upper} give
\[
 L_4\cap L_5\subset K_4^{\rm ab}\cap K_5^{\rm ab}
                                                =k(5^{1/4}).
\]
The reverse inclusion follows from
\eqref{eq-aq-fifth-cm-eight-division-inclusion}, since
\(k(5^{1/4})\) also lies in \(L_4\).
For the third, \eqref{eq-aq-fifth-cm-upper-field} and
\eqref{eq-aq-fifth-cm-cubic-upper} give
\(L_3\cap L_5\subset kM_{35}\). Equation
\eqref{eq-aq-fifth-cm-three-division-inclusion} gives
the opposite containment. This proves all three equalities
and both finite-level assertions.

The degree of \(kM_{35}/k\) was computed in
\eqref{eq-aq-fifth-cm-m35-degree}. For \(e=3,5\), the
square \(\sqrt e\) of \(e^{1/4}\) lies in \(k\), but
\(e^{1/4}\) does not. Indeed, \(X^4-e\) is Eisenstein
at \(e\), and its real root field omits its nonreal
conjugate \(i e^{1/4}\). That field is not Galois over
\(\mathbb Q\), whereas every finite subfield of \(k\)
is Galois and abelian. All three displayed extensions
therefore have degree two.

\par\medskip\noindent\textbf{Independence by a nonabelian field obstruction.}\enspace
The complete dihedral argument in
\eqref{eq:c6five-sign-dihedral}--\eqref{eq:c6five-sign-exclusion}
proves \(3^{1/4}\notin K_5^{\rm ab}\): for
\(D_3=\mathbb Q(i,3^{1/4})\), it establishes
\(D_3\cap K_5=\mathbb Q\) and the nonabelian group
\(\operatorname{Gal}(D_3K_5/K_5)\simeq D_8\).
We use that already printed obstruction without repeating its proof.
Since \(L_5\subset K_5^{\rm ab}\) and
\(L_3\cap L_4=k(3^{1/4})\) is quadratic over \(k\),
the triple intersection is \(k\).

Put \(A_0=k(3^{1/4})\), \(B_0=k(5^{1/4})\),
and \(C_0=kM_{35}\). The first two are distinct: \(B_0\)
lies in \(K_5^{\rm ab}\), whereas \(A_0\) does not.
Thus \(A_0B_0/k\) is biquadratic and lies in \(L_4\).
The field \(C_0\subset L_3\cap L_5\) has intersection
\(k\) with \(L_4\), by the just proved triple equality.
It cannot lie in \(A_0B_0\), so
\([A_0B_0C_0:k]=8\). Restriction to the three factors
is injective because they generate the compositum; both
source and target have order eight. This proves
\eqref{eq-aq-fifth-cm-independent-fields}.

\par\medskip\noindent\textbf{Independence by actual Galois commutators.}\enspace
There is a second argument which gives explicit independent
signs. Write \(\Gamma=G_{\mathbb Q}\) and \(\Gamma_k=G_k\),
and use \([s,t]=sts^{-1}t^{-1}\).
Let
\[
 a=\chi_{-1},\quad b=\chi_3,\quad d=\chi_5:
                         \Gamma\longrightarrow\mathbb F_2
\]
be the quadratic characters of \(\sqrt{-1},\sqrt3,\sqrt5\),
respectively. These additive character names are distinct from
the preceding multiplicative cyclotomic multiplier.
The character of \(K_3\) is \(a+b\).
The rational square classes \(-1,3,5\) are independent,
as the sign and the valuations at three and five show.
Consequently \((a,b,d):\Gamma\to\mathbb F_2^3\) is onto.

Let \(\eta_3,\eta_5,\eta_M\) denote the characters of
\(\Gamma_k\) for \(A_0,B_0,C_0\). For \(e=3,5\),
the actual splitting field \(\mathbb Q(i,e^{1/4})\)
has degree eight, with presentation
\[
                 \langle R,C:R^4=C^2=1,\;CRC^{-1}=R^{-1}\rangle.
\]
Here \(R(e^{1/4})=i e^{1/4}\), and \(C\) is complex
conjugation. Its derived subgroup is \(\langle R^2\rangle\).
The parity of the \(C\)-coordinate is \(a\); the parity
of the \(R\)-coordinate is the character of \(\sqrt e\).
Direct multiplication gives, for actual \(s,t\in\Gamma\),
\begin{align}
 \eta_3([s,t])&=a(s)b(t)+a(t)b(s),\label{eq:c6fifth-sign3}\\
 \eta_5([s,t])&=a(s)d(t)+a(t)d(s).\label{eq:c6fifth-sign5}
\end{align}
All these values lie in \(\mathbb F_2\).

In \(\operatorname{Gal}(M_{35}/\mathbb Q)\), the parity
of the \(c\)-coordinate is \(a+b\). The parity of the
\(r\)-coordinate is \(d\), since the quadratic character
of its determinant \(t^{i+2j}\) is \(i\bmod2\).
The exact presentation gives
\[
                  [r^ic^j,r^{i'}c^{j'}]=r^{4(ij'+i'j)}.
\]
The element \(r^4\) is the generator of the quadratic
group over \(k\). Hence
\begin{equation}\label{eq:c6fifth-signM}
 \eta_M([s,t])=d(s)(a(t)+b(t))+d(t)(a(s)+b(s)).
\end{equation}
Choose actual elements \(s_A,s_B,s_D\in\Gamma\) whose
\((a,b,d)\)-vectors are \((1,0,0),(0,1,0),(0,0,1)\).
Their existence follows from the proved surjectivity.
Their commutators lie in \(\Gamma_k\), since \(k/\mathbb Q\)
is abelian. The preceding exact formulas yield
\[
\begin{array}{c|ccc}
 &\eta_3&\eta_5&\eta_M\\\hline
 {[s_A,s_B]}&1&0&0\\
 {[s_A,s_D]}&0&1&1\\
 {[s_B,s_D]}&0&0&1
\end{array}
\]
The three rows span \(\mathbb F_2^3\). Thus actual
restriction from \(\Gamma_k\) onto the three quadratic
groups is surjective. Restriction from the compositum is
injective, which proves the same isomorphism
\eqref{eq-aq-fifth-cm-independent-fields} directly.
The first two independent quadratic fields then intersect
in \(k\), and the pairwise formulas again give the triple
intersection \(k\). This finishes every clause of the theorem.
\end{proof}

\par\medskip\noindent\textbf{Proof and control scope.}\enspace
The common-field bound, complete cubic CM image and marked
fifth-cover Tate comparison are the separately proved
components cited above. Yelton's actual-curve corollary is credited to him. The local valuation proof of \cite[Theorem~25.1]{C5AArithmeticQuotient2026} and the complete finite trace-form extension-sign calculation are given. The second proof of the whole theorem gives the image argument, the direct abelian-kernel argument, and the explicit commutator signs; it does not reprove those cited components.
Its finite controls check field and presented-group
identities, with adverse tests for omission of polarization
and for pairwise distinct but jointly dependent characters.
Arithmetic existence and the actual field inclusions
are established in the proof, not by those controls.
\space
\section{The order-five symplectic centralizer over every coefficient ring}
\label{sec:c6five-centralizer}

Let \(R\) be a commutative ring with identity. The notation
\(R[\zeta_5]\) in this statement means the base-changed cyclotomic
order
\[
 \mathcal O_{5,R}=R[Z]/(\Phi_5(Z)),\qquad
 \Phi_5(Z)=Z^4+Z^3+Z^2+Z+1.
\]
It does not require a chosen fifth root in \(R\).
On \(R^4\), use the chain alternating form
\[
 J=\begin{pmatrix}
 0&1&0&0\\-1&0&1&0\\0&-1&0&1\\0&0&-1&0
 \end{pmatrix},\qquad \det J=1,
\]
and the specified transvections and their ordered product
\[
 T_i=I+e_i e_i^{\mathsf t}J\quad(1\leq i\leq4),
 \qquad C=T_1T_2T_3T_4.
\]
All matrices here are obtained from the displayed integer matrices
by base change. The symplectic group is
\(\operatorname{Sp}_J(R)=\{A\in\operatorname{GL}_4(R):
A^{\mathsf t}JA=J\}\).

This is \cite[Lemma~24.2]{C5AArithmeticQuotient2026}. The proof below gives
its full coefficient-ring scope explicitly.

\begin{lemma}[The order-five symplectic centralizer]
\label{lem-aq-five-centralizer}
For every commutative coefficient ring \(R\), the endomorphism
centralizer of \(C\) is
\[
 \operatorname{Cent}_{\operatorname{End}_R(R^4)}(C)
             =R[C]\simeq R[\zeta_5],\qquad \zeta_5\longmapsto-C.
\]
Under this isomorphism, its symplectic centralizer is exactly
\[
 U_5(R)=\{u\in R[\zeta_5]^{\times}:u\bar u=1\},
 \qquad \bar\zeta_5=\zeta_5^{-1}.
\]
\end{lemma}

\begin{proof}
\proofanchor{lem-aq-five-centralizer:proof}
\par\medskip\noindent\textbf{The integral matrices and cyclic basis.}\enspace
Put \(N_i=e_i e_i^{\mathsf t}J\). The diagonal entries of
\(J\) vanish, so \(N_i^2=0\) and
\(T_i^{-1}=I-N_i\). Since \(J^{\mathsf t}=-J\),
\[
 N_i^{\mathsf t}J+JN_i=0,\qquad
 N_i^{\mathsf t}JN_i
     =-Je_i(e_i^{\mathsf t}Je_i)e_i^{\mathsf t}J=0.
\]
Expanding \((I+N_i)^{\mathsf t}J(I+N_i)\) gives \(J\).
Thus every \(T_i\), and hence \(C\), is symplectic over \(R\).
This calculation is an integer identity and remains valid in
characteristic two.

Multiplication in the prescribed order gives
\[
 C=\begin{pmatrix}
 0&0&0&1\\-1&0&0&1\\0&-1&0&1\\0&0&-1&1
 \end{pmatrix}.
\]
In particular,
\[
 e_1,Ce_1,C^2e_1,C^3e_1=e_1,-e_2,e_3,-e_4.
\]
The change-of-basis matrix is diagonal with entries
\(1,-1,1,-1\), of determinant one; it is a basis over
every \(R\). More directly, with \(D=-C\),
\[
             e_1,De_1,D^2e_1,D^3e_1=e_1,e_2,e_3,e_4,
 \qquad D^4e_1=-(e_1+e_2+e_3+e_4).
\]
Hence \(\Phi_5(D)e_1=0\). The operator \(\Phi_5(D)\)
commutes with \(D\), so it kills each of this cyclic basis's
vectors. Therefore
\begin{equation}\label{eq:c6five-centralizer-integral-relation}
 \Phi_5(-C)=C^4-C^3+C^2-C+I=0,
 \qquad (-C)^5=I,\qquad C^5=-I.
\end{equation}
The fifth-power identity follows by multiplying the cyclotomic
relation by \(D-I\). These identities require no division
by five, two, or any element of \(R\).

\par\medskip\noindent\textbf{The entire endomorphism centralizer.}\enspace
Let \(A\) be any \(R\)-linear endomorphism commuting with
\(C\), equivalently with \(D=-C\). There are unique
\(a_0,a_1,a_2,a_3\in R\) such that
\[
                  Ae_1=\sum_{j=0}^3a_jD^je_1.
\]
Set \(f(D)=\sum_{j=0}^3a_jD^j\). For \(0\leq i\leq3\),
commutation gives
\[
 (A-f(D))D^ie_1=D^i(A-f(D))e_1=0.
\]
The cyclic vectors form a basis, so \(A=f(D)\).
Conversely every polynomial in \(D\) commutes with \(C\).
The degree-at-most-three polynomial is unique: applying it
to \(e_1\) detects each coefficient in the standard basis.

Equation \eqref{eq:c6five-centralizer-integral-relation}
therefore defines a surjective algebra map
\[
              \mathcal O_{5,R}\longrightarrow R[D]=R[C],
              \qquad Z\longmapsto D=-C.
\]
It is injective. Division by the monic polynomial \(\Phi_5\)
gives every residue class a unique representative of degree
at most three over any commutative ring. If that representative
evaluates to zero, applying it to \(e_1\) makes all four
coefficients zero. This proves the claimed algebra isomorphism
and the full endomorphism-centralizer equality, including when
\(R\) has zero divisors or nilpotents.

\par\medskip\noindent\textbf{The adjoint and the exact symplectic subgroup.}\enspace
In \(\mathcal O_{5,R}\), the class \(z\) of \(Z\) is a unit
with \(z^5=1\). The substitution \(z\mapsto z^{-1}\) is
well defined because
\[
                     \Phi_5(z^{-1})=z^{-4}\Phi_5(z)=0.
\]
It fixes \(R\), and applying it twice fixes \(z\), so it is
the involution denoted by a bar.

Since \(\det J=1\), every endomorphism has the symplectic
adjoint \(A^\dagger=J^{-1}A^{\mathsf t}J\).
The already proved symplectic identity for \(C\) gives
\(C^\dagger=C^{-1}\), hence
\[
                         D^\dagger=(-C)^\dagger
                                  =-C^{-1}=D^{-1}.
\]
The adjoint fixes the coefficient scalars. Its restriction
to the commutative algebra \(R[D]\) consequently corresponds
exactly to \(u\mapsto\bar u\) on \(\mathcal O_{5,R}\).
For the matrix \(A\) corresponding to \(u\),
\[
 A^{\mathsf t}JA=J
 \quad\Longleftrightarrow\quad A^\dagger A=I
 \quad\Longleftrightarrow\quad \bar u u=1.
\]
This last equation supplies a two-sided inverse: commutativity
gives \(u\bar u=\bar u u=1\), so \(u^{-1}=\bar u\).
Its matrix inverse is \(A^\dagger\). Thus the displayed
symplectic equation introduces no additional invertibility
assumption or missing elements, and it identifies the
symplectic centralizer with exactly \(U_5(R)\).

All steps use a unimodular cyclic basis and monic polynomial
division over the given ring. They apply unchanged when two
or five is not invertible, and when the cyclotomic algebra
is nonreduced. For example, modulo five its defining
polynomial becomes \((Z-1)^4\), while the same basis and
adjoint argument still prove the asserted equality.
\end{proof}
\space
\section{The integral five-strand intertwiner}

Let \(J\) be the alternating matrix
\[
 J=\begin{pmatrix}
 0&1&0&0\\-1&0&1&0\\0&-1&0&1\\0&0&-1&0
 \end{pmatrix},\qquad \det J=1.
\]
For a column \(v\), set \(t_v=I+vv^{\mathsf t}J\), and
write \(t_i=t_{e_i}\) for the four standard basis vectors.
Use the established continuous full-GT action \(\Phi\) on
\(\widehat B_5\), with \(\Phi_{hk}=\Phi_h\Phi_k\).
For \(h\in M=\ker\lambda\), its standard braid formulas give
continuous pure conjugating words \(u_i(h)\) such that
\[
 \Phi_h(\sigma_i)=u_i(h)\sigma_i u_i(h)^{-1},\qquad
 u_1(h)=1.
\]
These are the fixed braid-action convention of the book; the
argument does not change the sign convention of its \(f_h\). \begin{lemma}[The rigid five-strand symplectic intertwiner] \label{lem-aq-five-rigidity} The assignment \(\sigma_i\mapsto t_i\) defines a continuous
homomorphism
\[
              q:\widehat B_5\longrightarrow
                       \operatorname{Sp}(J,\widehat{\mathbb Z}).
\]
For every \(h\in M\), there is exactly one
\(V_h\in\operatorname{Sp}(J,\widehat{\mathbb Z})\) such that
\[
                  V_he_1=e_1,\qquad q\Phi_h=\operatorname{Ad}(V_h)q.
\]
The map \(V:M\to\operatorname{Sp}(J,\widehat{\mathbb Z})\)
is a continuous homomorphism.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[p.~607]{Collas2012Torsion}.}

\begin{proof}\proofanchor{lem:five-rigidity-proof}
\textbf{The integral representation.}
Write \(N_v=vv^{\mathsf t}J\).  Alternation gives
\(N_v^2=0\) and \(t_v^{\mathsf t}Jt_v=J\), so \(t_v\)
is symplectic with inverse \(I-N_v\).
For \(c=v^{\mathsf t}Jw\), direct multiplication gives
\begin{align*}
 t_vt_w-t_wt_v&=c(vw^{\mathsf t}+wv^{\mathsf t})J,\\
 t_vt_wt_v-t_wt_vt_w&=(1-c^2)(vv^{\mathsf t}-ww^{\mathsf t})J.
\end{align*}
For the standard basis, adjacent pairings are one and distant
pairings are zero.  These identities give precisely the braid
relations, and hence a homomorphism
\(B_5\to\operatorname{Sp}(J,\mathbb Z)\).
Every reduction modulo a positive integer has finite target;
the compatible reductions extend uniquely through the profinite
completion, giving the asserted continuous \(q\).

\textbf{Local existence without excluding a coefficient prime.}
Fix an arbitrary prime \(\ell\).  Set
\[
 v_i=q_\ell(u_i(h))e_i\in\mathbb Z_\ell^4.
\]
These are primitive vectors, depend continuously on \(h\), and
have \(v_1=e_1\).  Symplectic covariance of the transvection
formula gives \(q_\ell\Phi_h(\sigma_i)=t_{v_i}\).
We analyze their relations over the field \(\mathbb Q_\ell\).

If two such transvections commute, the first identity implies
that their pairing is zero.  Indeed, a nonzero pairing would
force \(vw^{\mathsf t}+wv^{\mathsf t}=0\).  Applying a
linear functional taking value one on \(v\) would force
\(w\) to be a multiple of \(v\), contradicting the nonzero
alternating pairing.  Thus distant pairings vanish.
For an adjacent pair, the second identity shows that either its
pairing has square one or its two transvections are equal.

Equality of one adjacent pair would propagate along the chain of
four generators.  A neighboring generator commutes with one
member and braids with the other.  If invertible commuting elements
\(a,b\) obey \(aba=bab\), cancellation gives \(a=b\).
Repeated application to the left and right would make all four
transvections equal, so their generated closed image would be
abelian.  But \(\Phi_h\) is an automorphism, so
\(q_\ell\Phi_h(\widehat B_5)=q_\ell(\widehat B_5)\), and
\(t_1,t_2\) do not commute.  This contradiction excludes equality.
Therefore the three adjacent pairings
\(c_i=v_i^{\mathsf t}Jv_{i+1}\) all belong to \(\{1,-1\}\).

Define \(\epsilon_1=1\),
\(\epsilon_{i+1}=\epsilon_i c_i\), and
\(w_i=\epsilon_i v_i\).  Each sign is a unit in
\(\mathbb Z_\ell\), and \(t_{w_i}=t_{v_i}\).
The new adjacent pairings are one, their distant pairings are zero,
and \(w_1=e_1\).  Thus the matrix with these four columns satisfies
\[
                  V_\ell^{\mathsf t}JV_\ell=J,
                  \qquad V_\ell e_1=e_1.
\]
Its inverse is \(J^{-1}V_\ell^{\mathsf t}J\), an integral matrix.
It follows that \(V_\ell\in\operatorname{Sp}(J,\mathbb Z_\ell)\)
and \(\operatorname{Ad}(V_\ell)t_i=t_{v_i}\).
The resulting intertwining equality holds on the topological
generators and hence on all of \(\widehat B_5\).
Every step applies also at \(\ell=2\) and \(\ell=5\):
the field argument is in characteristic zero, and no division
by either coefficient prime is used in the integral construction.

\textbf{Local uniqueness and the actual adelic normalization.}
A matrix centralizing all four \(t_i\) preserves the image
of \(t_i-I\), namely the line \(\mathbb Q_\ell e_i\).
It is therefore diagonal over \(\mathbb Q_\ell\).
Commuting with the nonzero adjacent entries of the four
transvections equates its diagonal entries.  A symplectic scalar
then has square one and is \(I\) or \(-I\).
Fixing \(e_1\) excludes \(-I\), including at \(\ell=2\),
since \(2e_1\ne0\) in \(\mathbb Z_2^4\).
Two normalized intertwiners differ by such a normalized
centralizer, so they are equal.

Taking \(V_h=(V_\ell)_\ell\) gives the unique adelic
intertwiner.  Without the first-vector normalization the adelic
centralizer allows independent local signs
\(\prod_\ell\{I,-I\}\); the proof does not identify that
whole product with only two global diagonal matrices.
The first-vector condition kills every local sign.

\textbf{Continuity and the homomorphism law.}
For each \(\ell\), the columns are continuous functions of
the pure conjugating words, their pairings, and their products.
In particular the construction of \(\epsilon_i\) uses the
continuous pairing itself, not a discontinuous choice of a
square root.  Hence \(h\mapsto V_\ell(h)\) is continuous.
Coordinatewise continuity gives continuity into the adelic
product.  Finally, \(V_hV_k\) fixes \(e_1\) and
\[
 q\Phi_h\Phi_k
       =\operatorname{Ad}(V_h)q\Phi_k
       =\operatorname{Ad}(V_hV_k)q.
\]
Uniqueness and \(\Phi_{hk}=\Phi_h\Phi_k\) give
\(V_{hk}=V_hV_k\), completing the proof.
\end{proof} \begingroup \microtypesetup{protrusion=false} \paragraph{Sources and proof method.} The transvection and sign-normalization argument is the proof of \cite[Lemma~24.1]{C5AArithmeticQuotient2026}, expanded here over every coefficient ring actually used in its construction.
The full-GT braid action is an established input; its generator formula
is recalled in \cite[p.~607]{Collas2012Torsion}.  The calculation above
does not reprove that human construction.  The local centralizer
calculation and first-vector normalization apply at every prime.
\par\endgroup
\space
\section{The normalized five-strand periodic frame}

Put \(a=\sigma_1\sigma_2\sigma_3\sigma_4\) and \(z_5=a^5\).
Thus \(z_5\) is the positive full twist.
Let \(\Gamma=\Gamma_{0,[6]}\) be the full six-puncture sphere
mapping class group, and let \(L_6\) be its subgroup fixing the
sixth label.  Capping the boundary of the five-punctured disc gives
\(L_6=B_5/\langle z_5\rangle\).
Write \(P_6=\widehat{\Gamma}_{0,6}\) for the completed pure group
and \(\bar a\) for the image of \(a\).
The completions of these finite-index subgroups are their open
closures in \(\widehat\Gamma\); in particular
\[
 \widehat L_6=\widehat B_5/\overline{\langle z_5\rangle}.
\]
The standard continuous full-GT braid and genus-zero tower action
is used in the established convention.  On \(M=\ker\lambda\),
it fixes \(\sigma_1\), sends each \(\sigma_i\) to a conjugate
by a continuous pure word, preserves permutations, and has
\(\Phi_{hk}=\Phi_h\Phi_k\).
Normalize \(\ell_{12}:\widehat{PB}_5\to\widehat{\mathbb Z}\)
as the winding of the difference of the first two points, so that
\(\ell_{12}(z_5)=1\). \begin{lemma}[The normalized five-strand periodic frame] \label{lem-aq-five-periodic-frame}
For every \(h\in M\), there is exactly one
\(A_5(h)\in\widehat{PB}_5\) such that
\[
 \Phi_h(a)=A_5(h)aA_5(h)^{-1},\qquad
                         \ell_{12}(A_5(h))=0.
\]
The map \(A_5:M\to\widehat{PB}_5\) is continuous and satisfies
\[
                 A_5(hk)=\Phi_h(A_5(k))A_5(h).
\]
\end{lemma}
\sourcecredit{Uses the discrete centralizer theorem of \citet[Proposition~3.3, author p.~8]{C6AGonzalezMenesesWiest2004}, the full profinite centralizer theorem of \citet[Theorem~6.2(iii), author p.~17]{IVBZFinite2024}, and the torsion-conjugacy theorem of \citet[Theorem~B, p.~608]{Collas2012Torsion}.}

\begin{proof}\proofanchor{lem:five-periodic-frame-proof}
\textbf{The discrete centralizer, with a precise primary interface.}
The coprime rotation case of Gonz\'alez-Meneses--Wiest,
Proposition 3.3 in the author version, p.~8
\cite{C6AGonzalezMenesesWiest2004}, says that the
centralizer of the standard one-step rotation in \(B_n\) is
the infinite cyclic group generated by that rotation.
Our \(a\) is this braid for \(n=5\), up to conjugating
between the two customary orderings of the Artin generators.
The assertion therefore gives
\begin{equation}\label{eq:five-discrete-braid-centralizer}
                              C_{B_5}(a)=\langle a\rangle.       
\end{equation}
This is a discrete braid theorem, not a claim about a completion.

If \(\bar b\in L_6\) centralizes \(\bar a\), lift it to
\(b\in B_5\).  Then \(bab^{-1}=az_5^m\) for an integer
\(m\).  Exponent sum takes \(a\) to four and \(z_5\) to
twenty, so \(20m=0\) and \(m=0\).
By \eqref{eq:five-discrete-braid-centralizer}, \(b\in\langle a\rangle\), proving
\begin{equation}\label{eq:five-discrete-sphere-centralizer}
                          C_{L_6}(\bar a)=\langle\bar a\rangle
                                      \cong C_5.                
\end{equation}
An element of \(\Gamma\) centralizing \(\bar a\) induces a
permutation centralizing the five-cycle on the first five labels.
It must fix that cycle's unique sixth fixed label, so it belongs
to \(L_6\).  Thus \eqref{eq:five-discrete-sphere-centralizer} is also the centralizer in \(\Gamma\).

This is the same geometric discrete calculation as in the original
orbifold argument.  Represent the points as \(\mu_5\) and
\(\infty\), with rotation \(z\mapsto\zeta_5z\).
The quotient has the puncture from \(\mu_5\), the puncture
\(\infty\), and the cone point from the unmarked fixed point
\(0\).  Their three specified roles are distinct.  The pure
mapping class group of this three-pointed quotient sphere is
trivial, so descent leaves exactly the deck group.
The explicit braid statement \eqref{eq:five-discrete-braid-centralizer} supplies a directly checked
primary certificate for the discrete centralizer, including the
passage from centralizing classes to the finite-cover picture.
The point \(0\) must be retained as a cone point in that picture.

\textbf{The full profinite centralizer and the relevant prime.}
Boggi--Zalesskii, Theorem 6.2(iii) in arXiv:2406.08639v2,
author p.~17 \cite{IVBZFinite2024}, identifies the centralizer of any finite
\(p\)-subgroup of a genus-zero mapping class group in its
\emph{full profinite completion} with the closure of its
discrete centralizer.  Their preceding \S6.1 expressly includes
genus zero, and the punctured sphere here has Euler characteristic
\(2-6=-4\).  Apply the theorem to
\(\langle\bar a\rangle\subset\Gamma\) with \(p=5\).
Equation \eqref{eq:five-discrete-sphere-centralizer} gives
\begin{equation}\label{eq:five-profinite-sphere-centralizer}
                    C_{\widehat\Gamma}(\bar a)=\langle\bar a\rangle.
\end{equation}
The right side is already finite and closed.
Every nonidentity element of this group permutes the first five
labels, so
\begin{equation}\label{eq:five-pure-sphere-centralizer}
                              C_{P_6}(\bar a)=1.                
\end{equation}
The prime five is the order of the finite subgroup in this human
theorem.  No pro-five replacement of the ambient completion and
no restriction on coefficient primes is being made.

\textbf{Existence of the unique pure conjugator on the sphere.}
Collas, Theorem B, journal p.~608 \cite{Collas2012Torsion}, states that full
\(\widehat{\mathrm{GT}}\) acts on prime-order torsion in the
full profinite genus-zero mapping class group by
\(\lambda\)-conjugacy.  Since \(\bar a\) has order five and
\(h\in M\), it gives
\[
                        \Phi_h(\bar a)=g\bar a g^{-1}
                  \quad\text{for some }g\in\widehat\Gamma.
\]
Let \(\tau\in S_6\) be the permutation of \(\bar a\).
The action \(\Phi_h\) preserves permutations, so
\(\pi(g)\tau\pi(g)^{-1}=\tau\).
The centralizer of \(\tau\) in \(S_6\) is precisely
\(\langle\tau\rangle\): the sixth label is its unique fixed
point, and a commuting permutation on its five-cycle is a power
of that cycle.  If \(\pi(g)=\tau^j\), replace \(g\) by
\(g\bar a^{-j}\).  This replacement gives a pure conjugator
\(\alpha_5(h)\in P_6\) with the same conjugation equation.
Equation \eqref{eq:five-pure-sphere-centralizer} proves its uniqueness.

The orbit map
\[
        P_6\longrightarrow\widehat\Gamma,\qquad
             u\longmapsto u\bar a u^{-1}
\]
is continuous and injective.  Its domain is compact and its
target is Hausdorff, so it is a homeomorphism onto its image.
The continuous function \(h\mapsto\Phi_h(\bar a)\) takes
values in that image.  Composing with the inverse orbit map
proves continuity of \(\alpha_5\).

\textbf{An exact integral central splitting.}
Ordered configurations give an explicit isomorphism
\[
 \operatorname{Conf}_5(\mathbb A^1)
   \cong\mathbb A^1\times\mathbb G_m\times M_{0,6},
 \quad
 (v_i)\longmapsto
 \left(v_1,v_2-v_1;
       \frac{v_3-v_1}{v_2-v_1},\frac{v_4-v_1}{v_2-v_1},
       \frac{v_5-v_1}{v_2-v_1}\right).
\]
The normalized points on the last factor are
\(0,1,u_3,u_4,u_5,\infty\); the inverse rescales and translates.
The first factor is simply connected.  A positive loop in the
second factor rotates all pairwise differences once, is the full
twist \(z_5\), and has \(\ell_{12}=1\).
Taking fundamental groups and then completions of this direct
product gives
\begin{equation}\label{eq:five-central-splitting}
 \widehat{PB}_5
      =\overline{\langle z_5\rangle}\times\ker\ell_{12},\qquad
 \overline{\langle z_5\rangle}\cong\widehat{\mathbb Z},\qquad
                   \ker\ell_{12}\xrightarrow{\ \sim\ }P_6.    
\end{equation}
This also verifies the exact completed central quotient: pure
braids have finite index in all braids, so their completions are
the corresponding open subgroups, and the pure central factor
has the full induced profinite topology.

Lift \(\alpha_5(h)\) by the last isomorphism in \eqref{eq:five-central-splitting} to
\(A_5(h)\in\ker\ell_{12}\).  The lift is continuous.
Its equation on the sphere says that, in \(\widehat B_5\),
\[
                   \Phi_h(a)=z_5^eA_5(h)aA_5(h)^{-1}
                    \quad(e\in\widehat{\mathbb Z}).
\]
Exponent sum is fixed by \(\Phi_h\), since each Artin generator
is conjugated to itself.  It gives \(4=20e+4\).
Multiplication by twenty is injective in
\(\widehat{\mathbb Z}=\prod_\ell\mathbb Z_\ell\), so \(e=0\).
This uses torsion-freeness, not invertibility of twenty; in
particular it loses neither the dyadic nor the five-adic component.
The desired exact braid equation follows.
If another normalized pure braid has the same equation, its image
in \(P_6\) is the unique \(\alpha_5(h)\); \eqref{eq:five-central-splitting} and its zero
linking coordinate then make it equal to \(A_5(h)\).

\textbf{Linking coordinates and the composition law.}
For clarity, the linking invariance used here follows from the
standard braid formulas, not from an unproved invariant-coordinate
identification.  A standard pure generator has the form
\(A_{ij}=w\sigma_i^2w^{-1}\), with \(w\) carrying the adjacent
pair to the pair \(i,j\).  Write
\(\Phi_h(\sigma_i)=u_i\sigma_i u_i^{-1}\), where \(u_i\)
is pure.  Then
\[
 \Phi_h(A_{ij})
   =(\Phi_h(w)u_iw^{-1})A_{ij}(\Phi_h(w)u_iw^{-1})^{-1}.
\]
The conjugating factor is pure because \(\Phi_h\) preserves
permutations.  Thus every standard pure generator is fixed in
pure abelianization.  Their dense generating set and continuity
imply \(\ell_{ij}\Phi_h=\ell_{ij}\) on
\(\widehat{PB}_5\), in particular for \(i,j=1,2\).

The braid \(B=\Phi_h(A_5(k))A_5(h)\) is therefore pure and
has \(\ell_{12}(B)=0\).  Direct substitution into the exact
frame equations gives
\[
 B aB^{-1}
   =\Phi_h\bigl(A_5(k)aA_5(k)^{-1}\bigr)
   =\Phi_h\Phi_k(a)=\Phi_{hk}(a).
\]
Uniqueness proves \(B=A_5(hk)\), as asserted.
\end{proof} \paragraph{Sources and proof method.} The proof of \cite[Lemma~24.3]{C5AArithmeticQuotient2026} uses the quotient orbifold, the pure conjugator and the ordered-configuration central splitting; all three steps are given above. Gonz\'alez-Meneses--Wiest supply the explicit discrete centralizer
certificate, deduced in their paper from the theorem of
Bessis--Digne--Michel.  Boggi--Zalesskii supply the passage to the full
profinite centralizer, and Collas supplies prime-order torsion
conjugacy.  These precise human theorem inputs are used at their
stated scopes; their deeper proofs are not reproduced here.
\space
\section{The signed comparison for the fifth cover}
\label{sec:c6five-relative-comparison}

Let \(G=\widehat{\mathrm{GT}}\), let \(H\) be its specified actual
arithmetic image, and put \(M=\ker\lambda\) and
\(k=\mathbb Q^{\mathrm{ab}}\). Thus \(H\cap M\) is the image
of \(G_k\). We use the established positive action on
\(F=\widehat F(x,y)\):
\[
 \Phi_h(x)=x,\qquad \Phi_h(y)=f_h^{-1}yf_h,\qquad f_h\in F',
 \qquad f_{hk}=f_h\Phi_h(f_k)\qquad(h,k\in M).
\]
Let \(J\) be the alternating chain matrix with
\(J_{i,i+1}=1\), \(J_{i+1,i}=-1\), and all other entries zero.
Use the integral braid representation
\[
 q:\widehat B_5\longrightarrow\operatorname{Sp}(J,\widehat{\mathbb Z}),
 \qquad q(\sigma_i)=I+e_i e_i^{\mathsf t}J,
 \qquad a=\sigma_1\sigma_2\sigma_3\sigma_4,
 \qquad z_5=a^5,\qquad C=q(a).
\]
The full twist satisfies \(q(z_5)=C^5=-I\).
Lemma~\ref{lem-aq-five-centralizer} identifies the symplectic
centralizer of \(C\), over the full integral coefficient ring, with
\[
 U_5(\widehat{\mathbb Z})
 =\{u\in(\mathbb Z[\zeta_5]\otimes\widehat{\mathbb Z})^\times:
                                                    u\bar u=1\},
 \qquad \zeta_5\longmapsto-C.
\]
Here and below \(\zeta_5\) is the positive primitive fifth root.

By Lemma~\ref{lem-aq-five-rigidity}, there is a unique normalized
integral intertwiner \(V_h\) with
\[
 V_he_1=e_1,\qquad q\Phi_h=\operatorname{Ad}(V_h)q,
\]
and \(h\mapsto V_h\) is a continuous homomorphism on \(M\).
Normalize the pure-braid linking coordinate \(\ell_{12}\) as
the winding of \(v_2-v_1\), so that \(\ell_{12}(z_5)=1\).
Lemma~\ref{lem-aq-five-periodic-frame} gives the unique continuous
normalized pure frame \(A_h=A_5(h)\) satisfying
\[
 \Phi_h(a)=A_haA_h^{-1},\qquad \ell_{12}(A_h)=0,
 \qquad A_{hk}=\Phi_h(A_k)A_h.
\]
Set
\[
                         \mathcal C_5(h)=q(A_h)^{-1}V_h.
\]

For the fifth Schreier coordinate put
\[
 \mathcal K_5=\ker(F\longrightarrow\mathbb Z/5),
 \qquad x\longmapsto1,\quad y\longmapsto0.
\]
Its positive free profinite Schreier basis is
\[
             X=x^5,\qquad Y_j=x^jyx^{-j}\quad(0\leq j<5).
\]
Since \(F'\subset\mathcal K_5\), define \(\kappa_5(h)\)
to be the coefficient of \(Y_1\) in
\(f_h\bmod\mathcal K_5'\), reduced modulo two.
This is the quadratic fifth-cover coordinate; it is distinct
from the integral rational Kummer coordinate denoted by \(\rho_5\).

Use the ordered tangential configuration
\[
                       b=(0,t^4,t^3,t^2,t)
\]
and the monic family
\[
                 \mathscr C_v:\quad Y^2=\prod_{j=1}^5(X-v_j).
\]
Choose the ordered path to
\(c=(1,\zeta_5,\zeta_5^2,\zeta_5^3,\zeta_5^4)\)
which carries its labeled positive periodic rotation to \(a\),
as specified explicitly in the proof. Transport the covering
marking of Lemma~\ref{lem-aq-five-cover-character} by this path.
Thus \(\Omega_5:M\to U_5(\widehat{\mathbb Z})\) is the
already constructed full-cover character in this marking.

\begin{theorem}[A signed comparison for the order-five cover]
\label{thm-aq-five-relative-comparison}
With the order-five deck map represented by \(-C\),
\begin{equation}\label{eq:c6five-relative-arithmetic}
 \mathcal C_5(\sigma)
       =(-1)^{\kappa_5(\sigma)}\Omega_5(\sigma)
                       \qquad(\sigma\in H\cap M).
\end{equation}
Consequently
\begin{equation}\label{eq:c6five-relative-character}
 \mathcal E_5=(-1)^{\kappa_5}\mathcal C_5\Omega_5^{-1}
       :M\longrightarrow U_5(\widehat{\mathbb Z})
\end{equation}
is a continuous homomorphism trivial on \(H\cap M\).
\end{theorem}
\sourcecredit{The sources cited with this argument are \citet[author version 3.14, p.~7, Figure~2.1 and equation~(2.1)]{NS2000};
\citet[\S5.4, p.~452]{C6ANakamura2013}.
The component results used here are Lemma~\ref{lem-aq-five-cover-character}, Lemma~\ref{lem-aq-five-rigidity}, Lemma~\ref{lem-aq-five-periodic-frame}, with their source credits.}

\begin{proof}
\proofanchor{thm-aq-five-relative-comparison:proof}
\par\medskip\noindent\textbf{The character laws on all of \(M\).}\enspace
The action \(\Phi_h\) preserves \(\mathcal K_5\) and fixes
its entire profinite abelianization. Indeed it fixes \(X\), and
\[
 \Phi_h(Y_j)=u_j^{-1}Y_ju_j,\qquad
                         u_j=x^jf_hx^{-j}\in\mathcal K_5.
\]
Applying the \(Y_1\)-coefficient to
\(f_{hk}=f_h\Phi_h(f_k)\) gives
\[
                   \kappa_5(hk)=\kappa_5(h)+\kappa_5(k).
\]
The GT coordinate map, finite-index Schreier abelianization,
coordinate projection and reduction modulo two are continuous.
Thus \(\kappa_5:M\to\mathbb F_2\) is a continuous homomorphism.

Write \(Q_h=q(A_h)\). Covariance and the frame equation give
\[
                   V_hCV_h^{-1}=Q_hCQ_h^{-1}.
\]
Hence \(Q_h^{-1}V_h\) is symplectic and centralizes \(C\).
The exact integral centralizer lemma puts it in
\(U_5(\widehat{\mathbb Z})\) with the stated coefficient marking.
The order of factors in the reverse frame cocycle is important:
\[
 Q_{hk}=V_hQ_kV_h^{-1}Q_h,
 \qquad
 \mathcal C_5(hk)
   =Q_h^{-1}V_hQ_k^{-1}V_k
   =\mathcal C_5(h)\mathcal C_5(k).
\]
Its continuity follows from that of \(q,A_5,V\).
The cover character \(\Omega_5\) is a continuous homomorphism
by Lemma~\ref{lem-aq-five-cover-character}. These assertions
already hold on the whole multiplier-one group.

\par\medskip\noindent\textbf{The arithmetic value of the defined Schreier sign.}\enspace
For \(d\in k^\times\) write
\[
 \epsilon_d(\sigma)=\frac{\sigma(\sqrt d)}{\sqrt d}
                         \in\{1,-1\}\qquad(\sigma\in G_k).
\]
The character is independent of the choice of square root.
We prove
\begin{equation}\label{eq:c6five-relative-kummer}
                    (-1)^{\kappa_5(\sigma)}
                               =\epsilon_{\zeta_5-1}(\sigma).
\end{equation}
Use the actual cyclic cover
\[
 \mathbb P^1_z\setminus\{0,\mu_5,\infty\}
       \longrightarrow\mathbb P^1_s\setminus\{0,1,\infty\},
 \qquad s=z^5,
\]
with the positive fifth-root lift of the tangential point at zero.
Its fundamental group is \(\mathcal K_5\). The positive lift
of \(x\) rotates by \(\zeta_5\); consequently \(Y_j\) is
the loop about \(z=\zeta_5^j\), and \(X\) is the loop about zero.
The quadratic cover
\[
                             w^2=1-z/\zeta_5
\]
has sign one on the \(Y_1\)-coordinate and zero on every other
displayed basis coordinate: among the finite punctures it is
branched only at \(\zeta_5\). It extends over zero with the
chosen value \(w=1\).

For the arithmetic Ihara pair, Nakamura--Schneps use the positive
path \(\gamma\) from the tangential point at zero to the one
at one and the exact identity
\[
                       \sigma(\gamma)=f_\sigma^{-1}\gamma
\]
\cite[author version 3.14, p.~7, Figure~2.1 and equation~(2.1)]{NS2000}.
Their paths compose from left to right and draw fiber objects
backward. The positive lift to \(s=z^5\) ends at \(z=1\),
and the lifted quadratic path ends at a square root of
\(1-\zeta_5^{-1}\). Its Galois path difference therefore has
sign \(\epsilon_{1-\zeta_5^{-1}}\). Inversion of this path
cocycle has the same value in the group of order two.
The quadratic cover is regular and nonvanishing at \(z=1\),
so the derivative-five rescaling of the lifted endpoint tangent
contributes no additional character.

Finally,
\[
                  1-\zeta_5^{-1}=(\zeta_5-1)/\zeta_5,
                  \qquad \zeta_5=(-\zeta_5^3)^2.
\]
This square factor belongs to \(k\) and is fixed by \(G_k\).
It proves \eqref{eq:c6five-relative-kummer}. The positive
transversal has selected \(Y_1\); reversing it would exchange
indices one and four and would change the declared definition.

\par\medskip\noindent\textbf{The actual monic-family intertwiner.}\enspace
Lift the four consecutive intervals between the five real branch
points at \(b\) to the double cover. Their closed lifts are
primitive cycles \(e_1,\ldots,e_4\), oriented with intersection
matrix \(J\). The genus is two. Adjacent cycles intersect once,
and nonadjacent cycles are disjoint. Since \(\det J=1\), their
rank-four lattice has index one in integral homology: the square
of its index equals the quotient of the two unimodular intersection
determinants. Thus they give an integral basis.
A positive half-twist of one interval lifts to the positive Dehn
twist about its closed lift. Cutting a transverse cycle across
the annulus gives
\[
                      v\longmapsto v+(e_i^{\mathsf t}Jv)e_i.
\]
The geometric monodromy of the monic family is therefore exactly
the specified integral representation \(q\). The finite-cover
and Abel--Jacobi comparisons used in
Lemma~\ref{lem-aq-five-cover-character} are functorial in this
family and its multiplication covers. They identify these
integral homology operators with the full covariant Tate operators.

Nakamura's published equation~(5.4.2) uses exactly
\(b_n=(0,t^{n-1},\ldots,t)\) and the same inverse-conjugator
convention \cite[\S5.4, p.~452]{C6ANakamura2013}.
The two presentation indices immediately preceding that formula
are read as follows: the adjacent generator
exchanges \(v_i,v_{i+1}\), and the adjacent and distant relation
ranges are separated. This reading leaves equation~(5.4.2)
and its tangential arithmetic action unchanged.
Let \(M_\sigma\) be the actual full Tate action at \(b\).
Functoriality gives
\begin{equation}\label{eq:c6five-relative-intertwining}
                  q\Phi_\sigma=\operatorname{Ad}(M_\sigma)q.
\end{equation}
For \(\sigma\in G_k\), the polarization and the finite Weil
pairings make \(M_\sigma\) symplectic, since its full cyclotomic
multiplier is one. To apply integral rigidity, we must fix the
cycle \(e_1\) itself, including its sign.

\par\medskip\noindent\textbf{The split node and the equivalent conic coordinates.}\enspace
Near the first two roots the actual tangential curve is
\[
 Y^2=X(X-t^4)Q(X),\qquad
 Q(X)=(X-t)(X-t^2)(X-t^3),\qquad Q(0)=-t^6.
\]
On the disc containing zero and \(t^4\), choose
\[
              q_0(X)=it^3\prod_{j=1}^3(1-X/t^j)^{1/2},
\]
where the three binomial series have constant term one.
They converge formally in this region because \(X/t^3\)
has positive valuation. All their coefficients, including the
specified \(i\), are fixed by the coefficientwise arithmetic
section over \(k\). Put \(y_0=Y/q_0(X)\). Then
\[
 y_0^2=X(X-t^4),\qquad
 U=X-t^4/2+y_0,\qquad V=X-t^4/2-y_0,
\]
and the exact node-smoothing equation is
\begin{equation}\label{eq:c6five-relative-node}
                                  UV=t^8/4.
\end{equation}
The two branches are individually fixed, because the distinguished
square root of the residual factor is \(it^3\).

The same calculation has a useful uniform conic form. With
\(X=t^4Z\), put
\[
 U_t(Z)=\prod_{r=1}^3(1-t^rZ)^{1/2}\in\mathbb Q[Z][[t]].
\]
The exact scaled equation and substitution are
\[
 Y^2=-t^{14}Z(Z-1)\prod_{r=1}^3(1-t^rZ),\qquad
 Y=it^7U_t(Z)W,\qquad W^2=Z(Z-1).
\]
The punctured conic is \(\mathbb G_m\), with coordinate
\[
 u=2Z-1+2W,\qquad
 Z=\frac{(u+1)^2}{4u},\qquad W=\frac{u^2-1}{4u}.
\]
These are the preceding node coordinates, with the exact relation
\[
                         U=t^4u/2,
                         \qquad V=t^4u^{-1}/2.
\]
Thus both calculations identify the same signed annular cycle.

The positive annular loop generates \(\widehat{\mathbb Z}(1)\)
and maps to the primitive vanishing cycle \(e_1\).
At every finite level its covers are the power maps on the
multiplicative parameter; Galois conjugation on their roots of
unity is the cyclotomic action. One can also fix the local section
explicitly in the node coordinates:
\[
 U=t^4,\quad V=t^4/4,\quad
 X=9t^4/8,\quad y_0=3t^4/8.
\]
It corresponds to \(u=2\), \(Z=9/8\), \(W=3/8\).
The chosen lifts \(U^{1/n}=t^{4/n}\) have leading coefficient
one and are fixed by the coefficientwise tangential splitting.
A path from this local section to the global base point changes
the based fundamental-group action by an inner automorphism,
which acts trivially on homology. Consequently the arithmetic
action on this full integral vanishing cycle is exactly
\(\lambda_\sigma\). Since \(\lambda_\sigma=1\),
\[
                              M_\sigma e_1=e_1.
\]
This includes every dyadic level. Integral uniqueness in
Lemma~\ref{lem-aq-five-rigidity}, applied to
\eqref{eq:c6five-relative-intertwining}, now gives
\begin{equation}\label{eq:c6five-relative-M-is-V}
                                  M_\sigma=V_\sigma.
\end{equation}

\par\medskip\noindent\textbf{The labeled positive rotation and its integral deck marking.}\enspace
At \(c\), rotate all five branch points through
\(0\leq\theta\leq2\pi/5\). The family and its fiber
isomorphism beginning at the identity are
\[
 Y_\theta^2=X_\theta^5-e^{5i\theta},\qquad
 (X,Y)\longmapsto(e^{i\theta}X,e^{5i\theta/2}Y).
\]
The endpoint is \((X,Y)\mapsto(\zeta_5X,-Y)\).
Algebraically, this is the positive loop at one in
\(Y^2=X^5-r\), \(r\in\mathbb G_m\). On the Kummer cover
\(v^{10}=r\), the trivialization is
\[
                         X=v^2X_0,\qquad Y=v^5Y_0.
\]
The endpoint of the positive lift is
\(v=\zeta_{10}=-\zeta_5^3\), for which
\(v^2=\zeta_5\) and \(v^5=-1\). This gives the same
signed endpoint directly by an algebraic finite cover.

Here is the labeled braid identification. Carry the consecutive
interval arcs to the consecutive edges of the ordered CM polygon,
preserving their ordered vertices. Regular neighborhoods of the
two chains are disks, and the orientation-preserving identification
extends over their complementary disks. For the resulting peripheral
cut loops \(u_1,\ldots,u_5\), the positive half-twist acts by
\[
 \sigma_i(u_i)=u_i u_{i+1}u_i^{-1},\qquad
 \sigma_i(u_{i+1})=u_i,\qquad
 \sigma_i(u_j)=u_j\quad(j\ne i,i+1).
\]
Composition gives
\[
 a(u_i)=u_1u_{i+1}u_1^{-1}\quad(1\leq i<5),
                         \qquad a(u_5)=u_1.
\]
This is the positive labeled cyclic shift in the outer action.
Cutting along the identified peripheral cut systems identifies
the mapping classes on the punctured sphere: the complementary
disk contributes no further mapping class. Hence the positive
rotation and \(a\) agree modulo the full twist, with the
same labels and orientation.

Their central lifts agree as well. The discriminant
\(\prod_{i<j}(v_i-v_j)^2\) changes by \(e^{20i\theta}\)
and therefore winds four times during this rotation.
This is the exponent sum of \(a\); \(z_5\) has exponent sum
twenty. A remaining discrepancy \(az_5^e\) would imply
\(20e=0\) in \(\widehat{\mathbb Z}\), so \(e=0\).
The rotation consequently acts by \(C\) in the fixed marking.

The hyperelliptic involution acts by \(-1\) on the Jacobian:
\((P)+(\iota P)\) is linearly equivalent to \(2(\infty)\),
so it negates the Abel--Jacobi generators. Equivalently, its
invariant rational homology comes from the genus-zero quotient
and vanishes; the resulting rational identity is an identity
of the integral lattice. It follows that the actual order-five
deck automorphism
\[
                        \delta:(X,Y)\longmapsto(\zeta_5X,Y)
\]
acts by \(-C\). This fixes precisely the coefficient marking
of the theorem and of the transported character \(\Omega_5\).

\par\medskip\noindent\textbf{First sign calculation: the ordered path and its full-twist normalization.}\enspace
Use the NS path convention stated above. Let \(p:b\to c\)
be the fixed ordered comparison path, and let
\(P:L_c\to L_b\) be its backward transport on the full
completed homology lattices. All matrix products below are
compositions of the displayed operators. Let \(\gamma_c\)
be the positive loop at \(r=1\) in the rotation subfamily.
The marking just proved says
\[
                              a=p\gamma_c p^{-1}.
\]
The subfamily and its base point are defined over \(\mathbb Q\).
The based geometric group of \((\mathbb G_m,1)\) is
\(\widehat{\mathbb Z}(1)\), on which arithmetic acts through
\(\lambda\). Therefore \(G_k\) fixes \(\gamma_c\).
The endpoints of the ordered path are also fixed by \(G_k\).
Its arithmetic path difference
\[
                          \beta_\sigma=\sigma(p)p^{-1}
\]
is consequently a pure braid, with
\[
                  \Phi_\sigma(a)
                       =\beta_\sigma a\beta_\sigma^{-1}.
\]
Put \(m_\sigma=\ell_{12}(\beta_\sigma)\in\widehat{\mathbb Z}\).
Central profinite powers of \(z_5\) satisfy
\(\ell_{12}(z_5^m)=m\). Thus
\(\beta_\sigma z_5^{-m_\sigma}\) is a pure conjugator of
\(a\) with linking coordinate zero. The exact uniqueness in
Lemma~\ref{lem-aq-five-periodic-frame} gives
\begin{equation}\label{eq:c6five-relative-full-twist}
 A_5(\sigma)=\beta_\sigma z_5^{-m_\sigma},\qquad
 q(A_5(\sigma))^{-1}
       =(-1)^{m_\sigma\bmod2}q(\beta_\sigma)^{-1}.
\end{equation}
This is one central sign in the full integral matrix group.

The character \(\ell_{12}\bmod2\) is the monodromy of the
actual quadratic cover of ordered configuration space
\[
                              s^2=v_2-v_1.
\]
At \(b\), the selected root is \(s=t^2\), fixed by the
tangential arithmetic section. At \(c\), its square is
\(d=\zeta_5-1\). Comparing \(\sigma(p)\) with \(p\)
on these fibers proves
\[
             (-1)^{m_\sigma\bmod2}
                =\epsilon_d(\sigma)
                =(-1)^{\kappa_5(\sigma)}.
\]
The possible inverse from backward transport has the same value
in this order-two deck group. A change of the endpoint square
root also leaves this quotient unchanged.

Let \(M_{\sigma,c}\) be the actual full Tate action at the
CM endpoint. Naturality at every finite torsion level gives
\[
 \sigma(P)=M_\sigma P M_{\sigma,c}^{-1}
           =q(\beta_\sigma)P.
\]
By the established marked Tate restriction of \(\Omega_5\),
\[
 \Omega_5(\sigma)=P M_{\sigma,c}P^{-1}
              =q(\beta_\sigma)^{-1}M_\sigma
              =q(\beta_\sigma)^{-1}V_\sigma.
\]
Combining this with \eqref{eq:c6five-relative-full-twist} gives
\begin{equation}\label{eq:c6five-relative-linking-proof}
 \mathcal C_5(\sigma)
   =(-1)^{m_\sigma\bmod2}q(\beta_\sigma)^{-1}V_\sigma
   =(-1)^{\kappa_5(\sigma)}\Omega_5(\sigma).
\end{equation}
In particular, the inverse in \(q(A_5)^{-1}V\) follows from
the actual path cocycle and transport equation before the sign
is evaluated.

\par\medskip\noindent\textbf{Second sign calculation: normalized coordinates and the monic quadratic twist.}\enspace
The same final comparison can be obtained by retaining the
normalized monic curve throughout. This gives a second geometric
description of the sign in \eqref{eq:c6five-relative-linking-proof}.
For an ordered configuration set
\[
 s=v_2-v_1,\qquad w_j=(v_j-v_1)/s,\qquad w_1=0,\quad w_2=1.
\]
The resulting decomposition is
\[
 \operatorname{Conf}_5(\mathbb A^1)
       \simeq\mathbb A^1\times\mathbb G_m\times M_{0,6},
\]
where the sixth point is infinity. On the monic curves the
coordinate change is
\[
                         X=v_1+sT,\qquad Y=s^{5/2}Y_0.
\]
At \(b\), \(s=t^4\), and its selected square root in this
formula is \(s^{5/2}=t^{10}\), fixed by the tangential section.
Thus the normalized base
\[
                           b^0=(0,1,t^{-1},t^{-2},t^{-3})
\]
has the same actual arithmetic Tate operator \(M_\sigma\)
under this fixed integral identification.

At the CM endpoint put
\[
 d=\zeta_5-1,\qquad r_j=\frac{\zeta_5^j-1}{d}\quad(0\leq j<5),
 \qquad P_0(T)=\prod_{j=0}^4(T-r_j).
\]
The normalized curve is \(Y_0^2=P_0(T)\), with
\(r_0=0,r_1=1\). The affine map \(T\mapsto1+\zeta_5T\)
cycles its five roots and satisfies
\[
                         P_0(1+\zeta_5T)=P_0(T).
\]
Its lift fixing \(Y_0\) is an actual order-five automorphism
defined over \(k\). It supplies the fixed isotropy \(R\)
of the normalized mixed moduli point.

Let \(p^0:b^0\to c^0\) be the projection of the ordered
comparison path and let \(P^0:L_{c^0}\to L_{b^0}\) be its
backward transport. The positive marking gives
\(\bar a=p^0R(p^0)^{-1}\). Since \(G_k\) fixes \(R\),
the pure arithmetic cocycle
\[
                       \alpha_\sigma=\sigma(p^0)(p^0)^{-1}
\]
conjugates \(\bar a\) to \(\Phi_\sigma(\bar a)\).
The trivial pure centralizer and unique pure conjugator proved
in Lemma~\ref{lem-aq-five-periodic-frame} identify it with
\(\alpha_5(\sigma)\). Lift the path in the configuration
factor with \(v_1=0\), \(v_2-v_1=1\) held constant.
Its Galois difference has zero \(\ell_{12}\); the normalized
lift in that lemma is therefore exactly \(A_5(\sigma)\).
The fixed \(t^{10}\) identification at \(b\) introduces
no further arithmetic scalar.

Let \(M^0_\sigma\) be the actual Tate action at \(c^0\).
Naturality, with the displayed domain and codomain of \(P^0\),
gives
\[
 \sigma(P^0)=M_\sigma P^0(M^0_\sigma)^{-1},
 \qquad
 Q_\sigma=\sigma(P^0)(P^0)^{-1}.
\]
Consequently
\begin{equation}\label{eq:c6five-relative-normalized-scalar}
 \mathcal C_5(\sigma)=Q_\sigma^{-1}M_\sigma
                         =P^0M^0_\sigma(P^0)^{-1}.
\end{equation}
This derives the inverse normalization directly from the actual
zero-linking arithmetic path cocycle.

The relation to the original CM curve is the exact polynomial
identity
\[
                         (1+dT)^5-1=d^5P_0(T).
\]
Choose \(\alpha=d^2\sqrt d\), so that \(\alpha^2=d^5\).
The actual geometric isomorphism
\[
 \varphi:(T,Y_0)\longmapsto(1+dT,\alpha Y_0)
\]
goes from the normalized monic curve to \(Y^2=X^5-1\).
Its Galois transform is
\[
                  \sigma(\varphi)=\epsilon_d(\sigma)\varphi,
\]
where the sign denotes the hyperelliptic involution on the target
and therefore the same scalar on its full Tate module.
Writing \(M^{\mathrm{orig}}_\sigma\) for the latter Tate action,
Galois covariance of this algebraic isomorphism says
\[
 M^{\mathrm{orig}}_\sigma\varphi_\ast
                  =\epsilon_d(\sigma)\varphi_\ast M^0_\sigma.
\]

These operators use exactly the preceding covering marking.
Indeed, choose the square root of the scale along the ordered
path. At its initial endpoint it is \(t^{10}\); at its final
endpoint it gives \(\varphi\). If \(\varphi_b\) denotes
the fixed normalization at \(b\), functoriality of this family
of coordinate changes gives
\[
                           P\varphi_\ast=\varphi_{b,\ast}P^0.
\]
After the fixed \(\varphi_b\)-identification, the original
transported CM action is thus
\[
 \Omega_5(\sigma)
   =P^0\varphi_\ast^{-1}M^{\mathrm{orig}}_\sigma
                                  \varphi_\ast(P^0)^{-1}.
\]
Changing the chosen endpoint square root multiplies
\(\varphi_\ast\) by \(-I\) and leaves this conjugation
unchanged. The order-five deck automorphism still acts by \(-C\).
Using \eqref{eq:c6five-relative-kummer} and
\eqref{eq:c6five-relative-normalized-scalar}, we obtain
\[
 \mathcal C_5(\sigma)
       =P^0M^0_\sigma(P^0)^{-1}
       =\epsilon_d(\sigma)\Omega_5(\sigma)
       =(-1)^{\kappa_5(\sigma)}\Omega_5(\sigma).
\]
Thus the normalized-curve calculation and the full-twist
calculation give the same full integral signed equality.

\par\medskip\noindent\textbf{The continuous relative character.}\enspace
The algebra defining \(U_5(\widehat{\mathbb Z})\) is commutative,
and \(-1\) has norm one. The first part of the proof established
that all three factors in \eqref{eq:c6five-relative-character}
are continuous homomorphisms on \(M\), with values in this
same integral norm-one group. Their product is consequently a
continuous homomorphism. For \(\sigma\in H\cap M\), the
proved arithmetic equality gives
\[
 \mathcal E_5(\sigma)
       =(-1)^{\kappa_5(\sigma)}(-1)^{\kappa_5(\sigma)}=1.
\]
This proves every asserted clause. The comparison specifies the
relative character on the complete multiplier-one group; its
values on the rest of \(M\) remain undetermined.
\end{proof}

\paragraph{Sources and proof methods.}
The full integral cover, rigid intertwiner and periodic-frame lemmas use the published results stated with them.  The arithmetic tangential
action and path conventions are those of Nakamura and
Nakamura--Schneps at the precise locators cited above.
The argument of \cite[Theorem~24.5]{C5AArithmeticQuotient2026} uses normalized monic coordinates and the quadratic twist by \(\zeta_5-1\).  The ordered-path
calculation above also computes the sign directly as linking parity
and the full-twist correction.  Both complete sign calculations are given, with their common integral marking made explicit.
\space
\section{Simultaneous quadratic normalization}
\label{sec:quadratic-normalization}

We impose the coefficient-two cubic frame and all remaining quadratic
cover coordinates at once. The arithmetic subgroup already realizes
this entire compact product inside the deepest odd restriction. This
makes it possible to remove these coordinates while preserving the
relative arithmetic quotient.

The statement is \cite[Theorem~31.1]{C5AArithmeticQuotient2026}.
The proof uses the previously established arithmetic basis,
annihilator, cubic frame, and pro-odd quotient at their exact scopes.
Its joint-parity argument reorganizes the inherited annihilator and
compactness method: it first constructs a pure topological generator
of the cubic torus, then fills the entire product. The components and
their human sources are credited below; no independent reproof of
those components is asserted here.

\subsection{Notation and established components}

Fix the actual arithmetic subgroup and write
\[
 G=\widehat{\mathrm{GT}},\qquad H=H_{\Q},\qquad
 M=\ker\lambda,\qquad N=M\cap\ker\rho_2,\qquad K=N\cap H.
\]
The coordinates \(\rho_q\) are the positive-root, integral Kummer
coordinates.  Put
\[
 \begin{aligned}
 k&=\Q^{\mathrm{ab}},&
 L_{\mathrm{rad}}&=k(q^{1/n}:q\ \text{prime},\ n\geq1),\\
 D&=M\cap\bigcap_{q\ \mathrm{prime}}\ker\rho_q,&
 R_D&=D\cap\ker\Phi_2.
 \end{aligned}
\]
All groups and homomorphisms below are profinite and continuous.
For a closed \(G\)-normal subgroup \(L\subseteq N\), define
\[
 B(L)=
 L/\overline{\langle[G,L],L\cap H\rangle},\qquad
 B=B(N),\qquad B_{\max2}=B^{(2)}.
\]
Here \(A^{(2)}\), also written \(A_{\max2}\), is the maximal pro-two
quotient of a profinite abelian group \(A\).  The commutator convention
is \([g,l]=glg^{-1}l^{-1}\).  Set
\[
 X_2=\operatorname{Hom}_{\mathrm{cts}}(N,\F_2)^G,\qquad Y_2=\operatorname{Hom}_{\mathrm{cts}}(K,\F_2)^H.
\]
The superscripts denote invariance under conjugation.  These character
spaces are \(\F_2\)-vector spaces; a direct sum of characters always
means finite support. The notation in the chapters is translated as follows:
\[
 \begin{array}{c|c}
 \text{notation in this section}&\text{earlier notation}\\ \hline
 N&N_{\mathrm{ar}}\\
 K&K_{\mathrm{ar}}\\
 D&D_{\mathrm{rad}}\\
 R_D&R_{\mathrm{rad}},\ R\\
 B&B_{\mathrm{rel}}\\
 \mathfrak t_2&T_{\bullet,2}|_{R_D}\\
 \mathcal S& W\ \text{in the section/decomposition of Theorem~\ref{thm:aq-complete-quadratic-residual-normalization}}
 \end{array}
\]
The subgroup called \(S\) in Theorem~\ref{thm:aq-complete-quadratic-residual-normalization} is a different object from the
character subspace \(\mathcal S\) used here.

\paragraph{Radical and primary input.}
Lemma~\ref{lem:aq-radical-protwo-intersection} in
Section~\ref{sec:aq-joint-primary-saturation} proves
\[
 L_{\mathrm{rad}}\cap\Q(2)
 =\Q(\mu_{2^\infty},2^{1/2^\infty})
\]
and identifies the full and arithmetic joint
\((\Phi_2,\lambda,(\rho_q)_q)\)-images with the same fiber product.
Its exact consequence used here is
\begin{equation}\label{eq:quadratic-normalization-saturation-input}
                         G=R_DH.
\end{equation}
This is an equality of groups, not a density assertion.
On the arithmetic side, the radical kernel is the subgroup fixing
\(L_{\mathrm{rad}}\), and \(R_D\cap H\) is the intersection of this
kernel with the kernel of the actual arithmetic pro-two action.
With the specified arithmetic identification in Section~\ref{sec:aq-joint-primary-saturation}, this is
the subgroup fixing \(L_{\mathrm{rad}}\Q(2)\).
The exact quadratic residual kernel, recorded also in Theorem~\ref{thm:c6ocm-relative-main},
equation~\eqref{eq:c6ocm-original-kernel}, is
\begin{equation}\label{eq:quadratic-normalization-sigma-input}
 \ker\bigl(X_2\longrightarrow\operatorname{Hom}_{\mathrm{cts}}(R_D,\F_2)\bigr)
  =\Sigma,\qquad
 \Sigma=\F_2\eta_3\oplus
           \bigoplus_{p\ \mathrm{odd}}\F_2\psi_p.
\end{equation}
Here \(\psi_p=\rho_{p,2}/2\bmod2\) on \(N\).

\paragraph{The complete arithmetic basis and its section.}
The complete arithmetic basis in Theorem~\ref{thm:aq-complete-quadratic-residual-normalization}, equation~\eqref{eq:aq-complete-arithmetic-basis}, and its specified section
give
\begin{equation}\label{eq:quadratic-normalization-section-input}
 \begin{split}
 \mathcal S={}&\F_2\eta_3
  \oplus\bigoplus_{p\ \mathrm{odd}}\F_2\psi_p
  \oplus\bigoplus_{p\ \mathrm{odd}}\F_2\nu_p
  \oplus\bigoplus_{p<q\ \mathrm{odd}}\F_2\xi_{p,q}
  \ \subseteq X_2,\\
 \operatorname{res}_K:\mathcal S&\xrightarrow{\ \sim\ }Y_2.
 \end{split}
\end{equation}
All the characters in the first line are restricted to \(N\).
In particular, their arithmetic restrictions are the displayed
independent basis of \(Y_2\).  Only this basis, its section, and the
actual character normalizations are used as conclusions from the neighboring \(R_{\mathrm{cup}}\) theorem.  Its residual
subgroup conclusions are not substituted for the present theorem.

\paragraph{The actual coefficient-two cubic frame.}
Let \(\omega^2+\omega+1=0\), let
\(\delta=1+2\omega\), and set
\[
 \mathcal U=\{u\in1+4\Z_2[\omega]:u\bar u=1\},\qquad
 \tau_{\mathcal U}(u)=\frac{\log u}{4\delta}\bmod2.
\]
The frame proposition in Section~\ref{sec:aq-cubic-integral-global-comparison}, Proposition~\ref{prop:aq-cubic-frame-character}, gives the continuous frame
homomorphism \(T_{\bullet,2}:M\to\mathcal U\) and
\begin{equation}\label{eq:quadratic-normalization-cubic-input}
 \begin{gathered}
 \log:\mathcal U\xrightarrow{\ \sim\ }4\delta\Z_2,\qquad
 \ker\tau_{\mathcal U}=\mathcal U^2,\\
 \tau=\tau_{\mathcal U}\circ T_{\bullet,2}.
 \end{gathered}
\end{equation}
The last character is \(G\)-invariant.  A value of odd logarithmic
coordinate topologically generates \(\mathcal U\).  The actual
comparison, Section~\ref{sec:aq-cubic-integral-global-comparison}, Corollary~\ref{cor:aq-cubic-two-lifts-global}, is
\begin{equation}\label{eq:quadratic-normalization-actual-cubic-comparison}
                         \nu_3=\tau+\psi_3\qquad\text{on }M.
\end{equation}
Consequently, because \(R_D\subseteq D\),
\begin{equation}\label{eq:quadratic-normalization-parity-on-residual}
                   \nu_3|_{R_D}
                      =\tau_{\mathcal U}\circ\mathfrak t_2.
\end{equation}
The character \(\eta_3\) in \(\Sigma\) is the earlier based cubic
coefficient character; it is not being identified with \(\tau\).
It already vanishes on \(R_D\), whereas
\eqref{eq:quadratic-normalization-parity-on-residual} supplies the remaining frame parity.

\paragraph{The odd restrictions.}
The subgroup definitions in Theorems~\ref{thm:c6jocm-main} and~\ref{thm:c6ocm-relative-main} give
\[
 \begin{gathered}
 P_D=D\cap\bigcap_p\ker\Phi_p,\qquad
 T_D=P_D\cap\ker d_{(3)},\\
 U_D=T_D\cap\ker W_{\mathrm{odd}},\qquad
 V_D=U_D\cap\ker T_{\mathrm{odd}}.
 \end{gathered}
\]
Thus this \(V_D\) is precisely
\[
 R_D\cap\bigcap_p\ker\Phi_p\cap\ker d_{(3)}
       \cap\ker T_{\mathrm{odd}}\cap\ker W_{\mathrm{odd}}
\]
in the preceding definition.  The specified cube-class definition of \(d_{(3)}\)
and the primary-order meaning of the odd projections are retained.
Theorem~\ref{thm:c6ocm-relative-main} proves that these are closed
\(G\)-normal subgroups and, in particular, that
\begin{equation}\label{eq:quadratic-normalization-proodd-input}
                         R_D/V_D\text{ is pro-odd}.
\end{equation}
This is a conclusion about the entire quotient.  We use it at
that scope, rather than inferring it from any relative abelian
quotient.  The proof below needs no additional assertion about
the arithmetic image of this odd quotient.

The coprime extension and relative character argument of Lemma~\ref{lem:aq-coprime-relative}
and the normal-factor quotient argument of Section~\ref{sec:aq-joint-primary-saturation} will be used
with their hypotheses checked explicitly.

\subsection{The normalization theorem}

Put
\[
 \mathcal I=\{(p,q):p<q\text{ odd primes}\},\qquad
 \mathcal P=\prod_{p\geq5}\F_2\times
                       \prod_{(p,q)\in\mathcal I}\F_2,
 \qquad \mathcal Q=\mathcal U\times\mathcal P,
\]
with their product topologies.  Define the continuous homomorphism
\[
 F=(\mathfrak t_2,(\nu_p)_{p\geq5},
                       (\xi_{p,q})_{(p,q)\in\mathcal I})
                    :R_D\longrightarrow\mathcal Q,
\]
and put
\[
 \begin{split}
 R_{\mathrm{quad}}=\ker F
   &=R_D\cap\ker\mathfrak t_2
        \cap\bigcap_{p\geq5}\ker\nu_p
        \cap\bigcap_{(p,q)\in\mathcal I}\ker\xi_{p,q},\\
 V_{\mathrm{quad}}&=V_D\cap R_{\mathrm{quad}}.
 \end{split}
\]
The identity in the first, multiplicative coordinate of \(\mathcal Q\)
is \(1\); the identities in its other coordinates are \(0\).

\begin{theorem}[Simultaneous quadratic normalization]
\label{thm-aq-quadratic-normalization}
The map \(F\) is surjective already on \(V_D\cap H\), and hence on
\(R_D\), \(V_D\), and \(R_D\cap H\).  It induces topological
isomorphisms
\[
 R_D/R_{\mathrm{quad}}\simeq\mathcal U\times\mathcal P,
 \qquad
 V_D/V_{\mathrm{quad}}\simeq\mathcal U\times\mathcal P
\]
compatible with inclusion.  Moreover,
\[
 G=R_{\mathrm{quad}}H,\qquad
 B(R_{\mathrm{quad}})\xrightarrow{\ \sim\ }B,\qquad
 B(V_{\mathrm{quad}})_{\max2}
                        \xrightarrow{\ \sim\ }B_{\max2},
\]
where the quotient maps are induced by inclusion.
Inclusion induces an isomorphism
\[
 R_{\mathrm{quad}}/V_{\mathrm{quad}}
                    \xrightarrow{\ \sim\ }R_D/V_D
\]
which preserves the arithmetic image.  This quotient is pro-odd.

For \(L=R_{\mathrm{quad}}\) and for \(L=V_{\mathrm{quad}}\),
the restriction of the original \(X_2\) has kernel exactly
\(\mathcal S\) and image exactly
\[
 Z_L=
 \{\theta\in\operatorname{Hom}_{\mathrm{cts}}(L,\F_2)^G:
                            \theta(L\cap H)=0\}.
\]
Thus restriction identifies \(X_2/\mathcal S\) with \(Z_L\)
for each of the two groups.  Finally,
\[
 [R_D:R_{\mathrm{quad}}]=\infty,\qquad
 [V_D:V_{\mathrm{quad}}]=\infty.
\]
\end{theorem}
\sourcecredit{The component results used here are
Lemma~\ref{lem:aq-radical-protwo-intersection},
Lemma~\ref{lem:aq-normal-factor-relative-quotient},
Lemma~\ref{lem:aq-coprime-relative},
Theorem~\ref{thm:aq-complete-quadratic-residual-normalization},
Proposition~\ref{prop:aq-cubic-frame-character},
Corollary~\ref{cor:aq-cubic-two-lifts-global}, and
Theorem~\ref{thm:c6ocm-relative-main}, with their source credits.
The inherited coprime extension and continuous cohomology methods use
\citet[Chapter~II, Proposition~1.30 and Corollary~1.31, p.~70;
Remark~1.35(a)--(b), p.~72; Proposition~4.2, pp.~87--88;
Chapter~V, Proposition~3.18, p.~162]{MilneCFT} and
\citet[Theorem~5.2, p.~78]{MilneGT2025}.
The arithmetic basis uses the cyclic cohomology and continuous-cochain
interfaces in \citet[Chapter~II, Example~1.18(b), p.~65;
Remark~1.19, p.~66; Proposition~1.38, p.~73]{MilneCFT}.}

\begin{proof}
\label{thm:quadratic-normalization-proof}
\leavevmode
\paragraph{1. Closedness, normality, and the arithmetic annihilator}

The arithmetic subgroup \(H\) is closed, since it is the image of
a compact absolute Galois group in the Hausdorff group \(G\).
On \(M\), each Kummer coordinate is a continuous homomorphism and
satisfies
\(\rho_q(gmg^{-1})=\lambda(g)\rho_q(m)\).
Consequently \(N,D,R_D\) are closed and \(G\)-normal, using also
the fact that every \(\Phi_p\) is a continuous group action.
The corresponding properties of \(V_D\) are included in
\eqref{eq:quadratic-normalization-proodd-input}.  The frame conjugation law is identity
or inversion, and in particular preserves its identity fiber;
the cover characters on \(N\) are \(G\)-invariant.
Thus \(R_{\mathrm{quad}}\) and \(V_{\mathrm{quad}}\) are
closed and \(G\)-normal.  All their arithmetic intersections
are compact closed subgroups.  All normal-subgroup quotients
used below are compact Hausdorff groups.

Write
\[
                    A=R_D\cap H,\qquad A_V=V_D\cap H.
\]
Since \(R_D\subseteq N\), \eqref{eq:quadratic-normalization-saturation-input} gives
\begin{equation}\label{eq:quadratic-normalization-N-factor}
                         N=R_DK,\qquad A=R_D\cap K.
\end{equation}
Inclusion induces a continuous bijection
\begin{equation}\label{eq:quadratic-normalization-arithmetic-residual-quotient}
                         K/A\xrightarrow{\ \sim\ }N/R_D.
\end{equation}
Surjectivity is \eqref{eq:quadratic-normalization-N-factor}; its kernel is exactly \(A\).
The bijection is a homeomorphism by compactness and the Hausdorff
property, and it is \(H\)-equivariant.

If \(y\in Y_2\) vanishes on \(A\), it descends continuously to
\(K/A\) and hence to \(N/R_D\) by
\eqref{eq:quadratic-normalization-arithmetic-residual-quotient}.
Conjugation by \(R_D\) is trivial on \(N/R_D\).
The equality \(G=R_DH\) therefore converts the descended
\(H\)-invariance into \(G\)-invariance.  Pullback to \(N\)
gives an element of \(X_2\) vanishing on \(R_D\).
Conversely, restriction of any such element to \(K\)
belongs to \(Y_2\) and vanishes on \(A\).
These operations are inverse: uniqueness follows also from
\(N=R_DK\).  Using \eqref{eq:quadratic-normalization-sigma-input}, we obtain the exact
arithmetic annihilator
\begin{equation}\label{eq:quadratic-normalization-arithmetic-annihilator}
 \ker\bigl(Y_2\longrightarrow\operatorname{Hom}_{\mathrm{cts}}(A,\F_2)\bigr)
                         =\operatorname{res}_K(\Sigma).
\end{equation}
This argument is the normal-factor arithmetic-annihilator method
in Section~\ref{sec:aq-joint-primary-saturation} and Theorem~\ref{thm:aq-complete-quadratic-residual-normalization}, with the present subgroup \(R_D\).
It imposes no normality assumption on \(H\).

It now follows from the independent arithmetic basis
\eqref{eq:quadratic-normalization-section-input} that the restrictions to \(A\) of
\begin{equation}\label{eq:quadratic-normalization-independent-cover-family}
             \nu_3,\quad(\nu_p)_{p\geq5},\quad
                         (\xi_{p,q})_{(p,q)\in\mathcal I}
\end{equation}
are linearly independent.  Indeed, any finite relation on \(A\)
would define an element of \(Y_2\) in the span of precisely
these cover characters which, by \eqref{eq:quadratic-normalization-arithmetic-annihilator},
also lies in \(\operatorname{res}_K(\Sigma)\). The two summands in the arithmetic basis have zero intersection, so every coefficient of that relation is zero.

\paragraph{2. Joint parity, then the entire coefficient-two product}

Consider the parity homomorphism
\[
 c:A\longrightarrow\F_2\times\mathcal P,\qquad
 c(a)=(\nu_3(a),(\nu_p(a))_{p\geq5},
                            (\xi_{p,q}(a))_{\mathcal I}).
\]
Every coordinate is continuous, so this is continuous for the
product topology.  Its image is compact, and therefore closed.
For every finite set of coordinates, its projected image is the
entire finite vector space.  Otherwise a nonzero linear functional
on that vector space would vanish on the projected image, giving
a nonzero finite relation in \eqref{eq:quadratic-normalization-independent-cover-family}.
Every basic open set in the product specifies only finitely many
coordinates.  The image of \(c\) is therefore dense and closed,
and hence
\begin{equation}\label{eq:quadratic-normalization-full-parity-image}
                              c(A)=\F_2\times\mathcal P.
\end{equation}
This proves joint surjectivity, including all infinitely many
coordinates; separate surjectivity of individual coordinates
would not give \eqref{eq:quadratic-normalization-full-parity-image}.

By \eqref{eq:quadratic-normalization-parity-on-residual}, \(c\) is the composite of
\(F|_A\) with
\[
 \mathcal Q\longrightarrow
     (\mathcal U/\mathcal U^2)\times\mathcal P
                         \simeq\F_2\times\mathcal P.
\]
Choose \(a_0\in A\) whose value under \(c\) is \((1,0)\), using
the full product assertion \eqref{eq:quadratic-normalization-full-parity-image}.
Then
\[
                F(a_0)=(u_0,0),\qquad
                \tau_{\mathcal U}(u_0)=1. \] The logarithmic description \eqref{eq:quadratic-normalization-cubic-input}
makes \(u_0\) a topological generator of \(\mathcal U\).
The compact image \(F(A)\) is closed and contains every integral
power of \((u_0,0)\), so it contains
\begin{equation}\label{eq:quadratic-normalization-pure-torus-image}
                            \mathcal U\times\{0\}.
\end{equation}
For an arbitrary \(p\in\mathcal P\),
\eqref{eq:quadratic-normalization-full-parity-image} supplies \(a\in A\) with \(c(a)=(0,p)\).
Its value is \(F(a)=(u,p)\) for some \(u\in\mathcal U\).
Multiplying in the image by \((u^{-1},0)\), available from
\eqref{eq:quadratic-normalization-pure-torus-image}, gives \((1,p)\).
Combining these two kinds of values proves
\begin{equation}\label{eq:quadratic-normalization-arithmetic-full-image}
                              F(A)=\mathcal Q.
\end{equation}
The lifting from parity to the whole pro-two torus has thus
been proved in the actual compact image; it is not an inference
from a finite numerical check.

\paragraph{3. Passage to the deeper arithmetic intersection}

Inclusion induces a continuous injection
\begin{equation}\label{eq:quadratic-normalization-arithmetic-odd-injection}
                         A/A_V\longrightarrow R_D/V_D.
\end{equation}
Its kernel is zero since \(A\cap V_D=A_V\).
Its compact image is closed, so it is a topological embedding.
A closed subgroup of a pro-odd group is pro-odd: if \(J\) is
closed in a pro-odd group \(Q_0\) and \(U\) is open normal in
\(J\), there is an open normal \(W\) in \(Q_0\) with
\(J\cap W\subseteq U\); then \(J/U\) is a quotient of a
subgroup of the finite odd-order group \(Q_0/W\).
Thus \eqref{eq:quadratic-normalization-proodd-input} and
\eqref{eq:quadratic-normalization-arithmetic-odd-injection} show that \(A/A_V\) is pro-odd.

The image \(F(A_V)\) is a closed subgroup of the abelian pro-two
group \(\mathcal Q\).  By \eqref{eq:quadratic-normalization-arithmetic-full-image},
\(F\) induces a continuous surjection
\[
                           A/A_V\twoheadrightarrow
                                    \mathcal Q/F(A_V).
\]
The target is both pro-odd, as an image of the source, and
pro-two, as a quotient of \(\mathcal Q\).
Every one of its finite continuous quotients has order both
odd and a power of two, so is trivial.  Finite quotients
separate points of a profinite group.  Hence the target is
trivial and
\begin{equation}\label{eq:quadratic-normalization-deep-arithmetic-full-image}
                             F(V_D\cap H)=\mathcal Q.
\end{equation}
This also proves the stated surjectivity on \(V_D\), \(R_D\cap H\),
and \(R_D\), by their containments.

\paragraph{4. The quotient identifications and exact matching}

The kernel of \(F|_{R_D}\) is \(R_{\mathrm{quad}}\), and that of
\(F|_{V_D}\) is \(V_{\mathrm{quad}}\), by definition.
The induced continuous bijections
\begin{equation}\label{eq:quadratic-normalization-normalized-quotients}
 \overline F_R:R_D/R_{\mathrm{quad}}\xrightarrow{\ \sim\ }\mathcal Q,
 \qquad
 \overline F_V:V_D/V_{\mathrm{quad}}\xrightarrow{\ \sim\ }\mathcal Q
\end{equation}
are homeomorphisms because their sources are compact and their
target is Hausdorff.  The inclusion-induced map from the second
source to the first is well-defined and satisfies
\[
                 \overline F_R\circ\iota=\overline F_V.
\]
Consequently it is an isomorphism, and under
\eqref{eq:quadratic-normalization-normalized-quotients} it is precisely the identity
of \(\mathcal Q\).  This is the required inclusion compatibility.
The same argument on \(A\) and \(A_V\), with kernels
\(R_{\mathrm{quad}}\cap H\) and \(V_{\mathrm{quad}}\cap H\),
gives compatible arithmetic quotient identifications with
\(\mathcal Q\).

For any \(r\in R_D\), choose \(a\in A_V\) with \(F(a)=F(r)\),
using \eqref{eq:quadratic-normalization-deep-arithmetic-full-image}.
Then \(ra^{-1}\in R_{\mathrm{quad}}\).
If \(r\in V_D\), this difference is in \(V_{\mathrm{quad}}\).
If \(r\in A\), it is also in \(H\).
The reverse containments in the following products are immediate,
so the resulting exact equalities are
\begin{equation}\label{eq:quadratic-normalization-matching-products}
 \begin{aligned}
 R_D&=R_{\mathrm{quad}}A_V,&
 V_D&=V_{\mathrm{quad}}A_V,\\
 A&=(R_{\mathrm{quad}}\cap H)A_V.&
 \end{aligned}
\end{equation}
In particular,
\begin{equation}\label{eq:quadratic-normalization-normalized-saturation}
                 G=R_{\mathrm{quad}}H,\qquad
                 N=R_{\mathrm{quad}}K.
\end{equation}
The first follows from \eqref{eq:quadratic-normalization-saturation-input};
the second follows by intersecting the factorization with \(N\),
since \(R_{\mathrm{quad}}\subseteq N\).
These are actual products, with no choice of splitting required.

The first equality in \eqref{eq:quadratic-normalization-matching-products} implies
\(R_D=R_{\mathrm{quad}}V_D\).
Inclusion therefore induces a continuous bijection
\begin{equation}\label{eq:quadratic-normalization-odd-quotient-isomorphism}
 \alpha:R_{\mathrm{quad}}/V_{\mathrm{quad}}
                          \xrightarrow{\ \sim\ }R_D/V_D.
\end{equation}
Its kernel is exactly
\(R_{\mathrm{quad}}\cap V_D=V_{\mathrm{quad}}\);
it is a homeomorphism by compactness.  Its target, and hence
its source, is pro-odd by \eqref{eq:quadratic-normalization-proodd-input}.

Arithmetic preservation is also exact.
The third equality in \eqref{eq:quadratic-normalization-matching-products} gives a
continuous surjection
\[
 R_{\mathrm{quad}}\cap H\longrightarrow A/A_V
\]
whose kernel is
\[
 (R_{\mathrm{quad}}\cap H)\cap A_V
                         =V_{\mathrm{quad}}\cap H.
\]
Thus the horizontal maps in
\[
 \begin{array}{ccc}
 (R_{\mathrm{quad}}\cap H)/(V_{\mathrm{quad}}\cap H)
    &\xrightarrow{\ \sim\ }& A/A_V\\
 \big\downarrow&&\big\downarrow\\
 R_{\mathrm{quad}}/V_{\mathrm{quad}}
    &\xrightarrow{\ \alpha\ }&R_D/V_D
 \end{array}
\]
are topological isomorphisms, the vertical maps are the natural
closed embeddings, and the square commutes.
This proves that \(\alpha\) carries the arithmetic image onto
the arithmetic image, including their induced topologies.

\paragraph{5. The whole relative quotient and its pro-two companion}

For brevity put \(L=R_{\mathrm{quad}}\) and
\(E=V_{\mathrm{quad}}\) in this subsection.
We first compute \(B(L)\) itself.
Let
\[
                         C=\overline{\langle[G,L]\rangle}.
\]
It is a closed normal subgroup of \(G\) contained in \(L\).
Modulo \(C\), the image of \(L\) is central.
The subgroup \(K=N\cap H\) is normal in \(H\); since
\(G=LH\), its image modulo \(C\) is consequently normal
in all of \(G/C\).
The product \(CK\) is closed, being the compact image of
\(C\times K\), and is normal in \(G\).
Since \(N=LK\), the image of \(N\) modulo \(CK\) is central,
so \([G,N]\subseteq CK\).
Conversely \(C\subseteq\overline{\langle[G,N]\rangle}\), since \(L\subseteq N\).
These inclusions prove
\begin{equation}\label{eq:quadratic-normalization-whole-relative-denominator}
                   \overline{\langle[G,N],K\rangle}=CK.
\end{equation}
Because \(C\subseteq L\), its exact intersection with \(L\) is
\begin{equation}\label{eq:quadratic-normalization-relative-intersection}
 L\cap CK=C(L\cap K)=C(L\cap H)
                    =\overline{\langle[G,L],L\cap H\rangle}.
\end{equation}
The product in the last expression is already closed by
compactness.  Equations \eqref{eq:quadratic-normalization-normalized-saturation},
\eqref{eq:quadratic-normalization-whole-relative-denominator}, and
\eqref{eq:quadratic-normalization-relative-intersection} show that inclusion induces
a continuous bijection
\begin{equation}\label{eq:quadratic-normalization-whole-relative-isomorphism}
                              B(L)\xrightarrow{\ \sim\ }B.
\end{equation}
Both sides are compact Hausdorff, so this is a topological
isomorphism. This explicitly reproduces the normal-factor argument of Section~\ref{sec:aq-joint-primary-saturation}.

Next, \eqref{eq:quadratic-normalization-odd-quotient-isomorphism} gives the pro-odd
quotient \(L/E\).  The hypotheses of the coprime restriction
lemma Lemma~\ref{lem:aq-coprime-relative} now hold with ambient group \(G\), normal
factor \(L\), smaller subgroup \(E\), arithmetic subgroup
\(H\), and coefficient prime \(2\): all subgroups are closed,
\(G=LH\), and \(L/E\) is pro-odd.
For clarity, the arithmetic intersection in that application
can be seen directly.  For any finite abelian two-group \(A_2\), the coprime extension construction extends a
\(G\)-invariant character
\(\theta:E\to A_2\) uniquely to a continuous
\(G\)-invariant character \(\phi:L\to A_2\).
If \(\theta(E\cap H)=0\), then \(\phi|_{L\cap H}\) factors
through
\[
          (L\cap H)/(E\cap H)\lhook\joinrel\longrightarrow L/E.
\]
This is a closed embedding of compact groups, and its image
is pro-odd.  Its image under a homomorphism to a finite
two-group is therefore trivial, so
\(\phi(L\cap H)=0\).  This checks the relative condition
without requiring \(L\cap H\subseteq E\).

Consequently inclusion induces a bijection on continuous
invariant relative characters with every finite abelian
two-group of coefficients, from \(L\) to \(E\).
These are exactly the characters of \(B(L)\) and \(B(E)\).
It follows that the inclusion map
\[
                        i:B(E)^{(2)}\longrightarrow B(L)^{(2)}
\]
is an isomorphism.  Explicitly, its image is compact and
closed.  If that image were proper, a nonzero finite quotient
of the abelian pro-two quotient by the image would contradict
injectivity of precomposition on characters.  If a nonidentity
element belonged to \(\ker i\), a finite quotient detecting it
would, by surjectivity of precomposition, factor through \(i\),
another contradiction.  Compactness makes the inverse continuous.
Together with \eqref{eq:quadratic-normalization-whole-relative-isomorphism}, this proves
\[
                B(V_{\mathrm{quad}})_{\max2}
                          \xrightarrow{\ \sim\ }B_{\max2}.
\]
Every map in this argument is induced by subgroup inclusion.
Its composition with the maps through \(R_D\), or with the relative pro-two map through \(V_D\) from Theorem~\ref{thm:c6ocm-relative-main},
is therefore the same map to \(B_{\max2}\).
No unrelated choice of a quotient identification is involved.

\paragraph{6. Exact kernels of the original character restrictions}

Every character in \(\Sigma\) vanishes on \(R_D\) by
\eqref{eq:quadratic-normalization-sigma-input}.  The characters \(\nu_p\) for \(p\geq5\)
and \(\xi_{p,q}\) vanish on \(R_{\mathrm{quad}}\) by definition.
Equations \eqref{eq:quadratic-normalization-parity-on-residual} and
\(\mathfrak t_2|_{R_{\mathrm{quad}}}=1\) also give
\(\nu_3|_{R_{\mathrm{quad}}}=0\).
Thus
\begin{equation}\label{eq:quadratic-normalization-section-vanishes}
                  \mathcal S\subseteq
                   \ker\bigl(X_2\to\operatorname{Hom}_{\mathrm{cts}}(R_{\mathrm{quad}},\F_2)\bigr).
\end{equation}

Conversely, suppose \(\chi\in X_2\) vanishes on
\(R_{\mathrm{quad}}\).
Its restriction to \(R_D\) descends continuously through
\eqref{eq:quadratic-normalization-normalized-quotients} to a character of
\(\mathcal Q=\mathcal U\times\mathcal P\).
All continuous characters of \(\mathcal U\simeq\Z_2\) into
\(\F_2\) are multiples of \(\tau_{\mathcal U}\).
A continuous character of \(\mathcal P\) uses only finitely
many coordinates: its open kernel contains a basic identity
neighborhood, which contains every element with zero entries
on some finite set of coordinates.
Therefore the descended character is
\[
 a\,\tau_{\mathcal U}
      +\sum_{p\in J}b_p\,\operatorname{pr}_p
      +\sum_{(p,q)\in J'}c_{p,q}\,\operatorname{pr}_{p,q},
\]
where \(a,b_p,c_{p,q}\in\F_2\), and \(J,J'\) are finite.
By \eqref{eq:quadratic-normalization-parity-on-residual}, subtracting the character
\[
              a\nu_3+\sum_{p\in J}b_p\nu_p
                          +\sum_{(p,q)\in J'}c_{p,q}\xi_{p,q}
\]
from \(\chi\) leaves an element of \(X_2\) which vanishes
on \(R_D\), hence lies in \(\Sigma\) by
\eqref{eq:quadratic-normalization-sigma-input}.  This proves the reverse inclusion
in \eqref{eq:quadratic-normalization-section-vanishes} and yields
\begin{equation}\label{eq:quadratic-normalization-kernel-L}
     \ker\bigl(X_2\to\operatorname{Hom}_{\mathrm{cts}}(R_{\mathrm{quad}},\F_2)\bigr)=\mathcal S.
\end{equation}
The directness and the arithmetic normalization of this sum
are exactly those in \eqref{eq:quadratic-normalization-section-input}.

If \(\chi\in X_2\) vanishes on \(V_{\mathrm{quad}}\), then
\(\chi|_{R_{\mathrm{quad}}}\) descends continuously to
the pro-odd group
\(R_{\mathrm{quad}}/V_{\mathrm{quad}}\).
That group has no nonzero continuous homomorphism to \(\F_2\).
Thus \(\chi\) already vanishes on \(R_{\mathrm{quad}}\).
The converse implication follows from subgroup inclusion,
and hence
\begin{equation}\label{eq:quadratic-normalization-kernel-E}
     \ker\bigl(X_2\to\operatorname{Hom}_{\mathrm{cts}}(V_{\mathrm{quad}},\F_2)\bigr)=\mathcal S.
\end{equation}
This concerns the original character domain \(X_2\); it has
not been replaced by a character space on a later subgroup.

\paragraph{7. Exact relative character images}

The specified section in \eqref{eq:quadratic-normalization-section-input} also gives a
direct description of the part of \(X_2\) which is relative.
For \(\chi\in X_2\), let \(s(\chi|_K)\) be the unique element
of \(\mathcal S\) with the same restriction to \(K\).
Then
\[
                    \beta=\chi-s(\chi|_K)
\]
is \(G\)-invariant and vanishes on \(K\).
Invariance kills all commutators \([G,N]\); continuity kills
their generated closed denominator together with \(K\).
Thus \(\beta\) factors continuously through \(B\).
Conversely every character of \(B\) has these properties.
Since restriction to \(K\) is injective on \(\mathcal S\),
this gives
\begin{equation}\label{eq:quadratic-normalization-relative-splitting}
                  X_2=\operatorname{Hom}_{\mathrm{cts}}(B,\F_2)\oplus\mathcal S.
\end{equation}
For either \(L=R_{\mathrm{quad}}\) or \(L=V_{\mathrm{quad}}\),
the summand \(\mathcal S\) vanishes on \(L\), and
\(L\cap H\subseteq K\).
Consequently every restriction from \(X_2\) is \(G\)-invariant
and vanishes on \(L\cap H\).  This proves
\[
                          \operatorname{res}_L(X_2)\subseteq Z_L.
\]

For the reverse inclusion on \(R_{\mathrm{quad}}\), let
\(\theta\in Z_{R_{\mathrm{quad}}}\).
The exact factorization \(G=R_{\mathrm{quad}}H\) defines
\begin{equation}\label{eq:quadratic-normalization-relative-descent}
          \widetilde\theta(lh)=\theta(l)
             \qquad(l\in R_{\mathrm{quad}},\ h\in H).
\end{equation}
If \(lh=l'h'\), then \(l'^{-1}l=h'h^{-1}\in
R_{\mathrm{quad}}\cap H\), so the two assigned values agree.
Moreover,
\((lh)(l'h')=l(hl'h^{-1})hh'\), and \(G\)-invariance of
\(\theta\) proves the homomorphism law.
The multiplication map
\(R_{\mathrm{quad}}\times H\to G\) is a continuous
surjection from a compact space to a Hausdorff space, hence
a quotient map.  The pullback of \(\widetilde\theta\) is the
continuous function \((l,h)\mapsto\theta(l)\).
Thus \(\widetilde\theta\) is continuous.
It vanishes on \(H\), so its restriction to \(N\) belongs
to \(X_2\), kills \(K\), and restricts to \(\theta\).
This proves
\[
                  Z_{R_{\mathrm{quad}}}
                         =\operatorname{res}_{R_{\mathrm{quad}}}(X_2).
\]

For \(\theta\in Z_{V_{\mathrm{quad}}}\), the coprime extension
argument in subsection~5, with coefficients \(\F_2\), gives
a unique continuous \(G\)-invariant character on
\(R_{\mathrm{quad}}\) extending \(\theta\).
That argument explicitly proves its vanishing on
\(R_{\mathrm{quad}}\cap H\).
Apply \eqref{eq:quadratic-normalization-relative-descent} to this extension and
restrict to \(N\) once again.  This gives an element of
\(X_2\) restricting to the prescribed \(\theta\).
Therefore
\[
                  Z_{V_{\mathrm{quad}}}
                         =\operatorname{res}_{V_{\mathrm{quad}}}(X_2).
\]
Equations \eqref{eq:quadratic-normalization-kernel-L} and \eqref{eq:quadratic-normalization-kernel-E} now
identify \(X_2/\mathcal S\) with each of these relative
character spaces.  Their identification with one another
is restriction from \(R_{\mathrm{quad}}\) to
\(V_{\mathrm{quad}}\); the coprime argument proves that
this restriction is an isomorphism and shows its compatibility
with both quotient-induced character identifications.

\paragraph{8. Infinite index} The logarithm isomorphism gives \(\mathcal U\simeq\Z_2\), so \(\mathcal Q\) is infinite.
The two quotient isomorphisms
\eqref{eq:quadratic-normalization-normalized-quotients} consequently give
\[
                 [R_D:R_{\mathrm{quad}}]=\infty,\qquad
                 [V_D:V_{\mathrm{quad}}]=\infty.
\]
Every asserted clause has now been proved.
\end{proof}

\paragraph{Scope of the finite controls.}
Definition-based checks enumerate all subgroups of
\(C_{2^n}\times\mathbb F_2^m\) for \(1\leq n\leq3\) and
\(0\leq m\leq2\), and test a finite odd-index arithmetic matching
model. The adverse controls show the failure caused by replacing
joint parity surjectivity with separate surjectivity, or by replacing
the pro-odd quotient with an even quotient. These checks concern finite analogues;
the compactness, infinite product, actual arithmetic image, and
relative descent assertions are proved above.
\space
\section{Odd arithmetic characters in a common realization kernel}
\label{sec-aq-odd-survival}
\label{sec:odd-target-common-kernel}

Let \(G=\widehat{\mathrm{GT}}\), let
\(\iota:G_{\mathbb Q}\to G\) be the fixed tangential arithmetic map,
and put \(H=\iota(G_{\mathbb Q})\).  All arithmetic subgroups below
are their actual images under this map.  Retain
\[
 M=\ker\lambda,\qquad N=\ker(\lambda,\rho_2),\qquad
 K=N\cap H,
 \qquad D=M\cap\bigcap_{q\ \mathrm{rational\ prime}}\ker\rho_q.
\]
Theorem~\ref{thm:aq-arithmetic-affine-quotient} identifies \(K\) with the
kernel of the action on the full cyclotomic and radical-of-two tower.
In particular the map on \(H\) is the actual positive-root map
\begin{equation}
 \Theta_2(\sigma)=(\lambda(\sigma),\kappa_2(\sigma))
   \in\widehat{\mathbb Z}^{\times}\ltimes\widehat{\mathbb Z},
 \qquad (a,t)(b,s)=(ab,t+as),
 \qquad\ker\Theta_2=K.
 \label{eq:odd-common-affine}
\end{equation}
Here \(\rho_2\circ\iota=\kappa_2\); more generally the established
normalization \eqref{eq:aq-kummer-positive-root-normalization} is
\(\rho_q\circ\iota=\kappa_q\) for every positive
integer \(q\).  The Kummer coordinate is defined by compatible roots
and satisfies
\[
 \sigma(q^{1/m})=\zeta_m^{\kappa_q(\sigma)}q^{1/m}.
\]
The full coordinates obey \eqref{eq:aq-kummer-general-cocycle}, namely
\begin{equation}
 \rho_q(gh)=\rho_q(g)+\lambda(g)\rho_q(h).
 \label{eq:odd-common-kummer-cocycle}
\end{equation}
Thus \(\rho_q|_M\) is a continuous homomorphism, and, for
\(u\in M\),
\begin{equation}
 \rho_q(gug^{-1})=\lambda(g)\rho_q(u).
 \label{eq:odd-common-kummer-conjugation}
\end{equation}
Indeed the terms involving \(\rho_q(g)\) and \(\rho_q(g^{-1})\)
cancel by applying the cocycle identity to \(gg^{-1}\), while
\(\lambda(u)=1\).

For every coefficient prime \(r\), let
\(\Phi_r:G\to\operatorname{Aut}(P_r)\) be the normalized based
action on the rank-two free pro-\(r\) group.  This is the action of
the rational tangential basepoint \(\overrightarrow{01}\) on the
arithmetic subgroup, not an outer action.  Let \(T,W\) be the complete
signed frames, retaining every coefficient prime.
Lemma~\ref{lem:aq-cm-corrected-frames} and
\eqref{eq:c6-cm-conjugation} give continuous homomorphisms on \(M\)
and the identities
\begin{equation}
 T_{gug^{-1}}=T_u^{\chi_{-3}(\lambda(g))},\qquad
 W_{gug^{-1}}=W_u^{\chi_{-4}(\lambda(g))}
                       \qquad(u\in M,\ g\in G).
 \label{eq:odd-common-frame-conjugation}
\end{equation}
These are identities in the full adelic norm-one groups, including
their signs.

Write the normalized full action as
\[
 \Phi_g(x)=x^{\lambda(g)},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda(g)}f_g,
 \qquad f_g\in\overline{[\widehat F,\widehat F]}.
\]
Use the full completed commutative group algebra
\[
 \Lambda^{\rm ad}
   =\varprojlim_d\widehat{\mathbb Z}[(\mathbb Z/d\mathbb Z)^2].
\]
The abelianized Fox coefficients and scalar are
\begin{equation}
 f_x=(1-Y)R_f,\qquad f_y=(X-1)R_f,\qquad
 B_g^{\rm ad}=1+(X-1)(Y-1)R_f.
 \label{eq:odd-common-fox-data}
\end{equation}
They satisfy the semilinear law
\begin{equation}
 B_{gh}^{\rm ad}(X,Y)=B_g^{\rm ad}(X,Y)
             B_h^{\rm ad}(X^{\lambda(g)},Y^{\lambda(g)}).
 \label{eq-aq-full-alexander-cocycle}
 \csname ltx@label\endcsname{eq:odd-common-alexander-cocycle}
\end{equation}
In particular \(B^{\rm ad}\) is a continuous homomorphism on \(M\).
Lemma~\ref{lem-aq-full-alexander-unitarity} gives full integral unitarity:
\begin{equation}
 B_u^{\rm ad}(X,Y)B_u^{\rm ad}(X^{-1},Y^{-1})=1
                                  \qquad(u\in M).
 \label{eq:odd-common-integral-unitarity}
\end{equation}
This is an equality in the full completed ring, not only after a
coefficient-prime or character specialization.

Define the common closed subgroup
\begin{equation}
 J_B=D\cap\bigcap_r\ker\Phi_r\cap\ker T\cap\ker W
                                      \cap\ker B^{\rm ad}.
 \label{eq-aq-odd-common-kernel}
 \csname ltx@label\endcsname{eq:odd-common-kernel}
\end{equation}
The maps whose kernels occur here are homomorphisms on \(M\),
and their kernels are closed.  Thus the intersection is a closed
profinite subgroup; it is contained in \(N\).

Fix an odd prime \(p\).  Put
\[
 \mathcal S_p=\{q\text{ rational prime}:q\equiv1\pmod p\},
 \qquad I_p=\{0\}\cup\mathcal S_p,
\]
ordered with zero first.  The characters \(\gamma_i\) of
\(U=\widehat{\mathbb Z}^{\times}\) have exactly the normalizations
of Theorem~\ref{thm-aq-odd-full-galois-target}: \(\gamma_0\) is a nonzero character
of \(1+p\mathbb Z_p\), extended by zero on the prime-to-\(p\)
torsion and on other coefficient factors; \(\gamma_q\), for
\(q\in\mathcal S_p\), is the specified reduction of the maximal
\(p\)-quotient of \(\mathbb Z_q^\times\).  They are all onto
\(\mathbb F_p\).

Write \(A_{\rm ar}=H/K\), with its actual inclusion in the affine
group in \eqref{eq:odd-common-affine}.  Set
\[
 Y_p=\operatorname{Hom}_{\rm cts}(K,\mathbb F_p)^H,
 \qquad X_p=\operatorname{Hom}_{\rm cts}(N,\mathbb F_p)^G.
\]
Theorem~\ref{thm-aq-odd-full-galois-target} identifies \(Y_p\) by positive
transgression with the arithmetic kernel in \(H^2(A_{\rm ar},\mathbb F_p)\).
Its basis elements \(\kappa_{ab}\), for \(a<b\) in \(I_p\),
transgress to the inflation of
\[
 \gamma_a\smile\gamma_b-D_{ab}.
\]
Every element of \(Y_p\) is a finite linear combination of these
characters.  Each correction \(D_{ab}\) is a finite linear
combination of pullbacks of the abelian cyclic extensions
\begin{equation}
 0\longrightarrow\mathbb F_p
 \xrightarrow{t\mapsto p^{v_q}t}
 \mathbb Z/p^{v_q+1}\mathbb Z
 \longrightarrow\mathbb Z/p^{v_q}\mathbb Z\longrightarrow0,
 \qquad v_q=v_p(q-1).
 \label{eq:odd-common-cyclic-corrections}
\end{equation}
No identification with the ordinary Bockstein when \(v_q>1\) is
made or needed.  The positive transgression sends a character
\(\kappa\in Y_p\) to the central extension
\begin{equation}
 \mathcal E_\kappa
  =(\mathbb F_p\times H)/
       \{(-\kappa(k),k):k\in K\}\longrightarrow A_{\rm ar}.
 \label{eq:odd-common-positive-pushout}
\end{equation}
Its kernel is identified with \(\mathbb F_p\) by
\(t\mapsto[(t,1)]\).  In this convention \([(0,k)]=[(\kappa(k),1)]\).

\begin{theorem}[The odd arithmetic target on a common realization kernel]
\label{thm-aq-odd-target-common-kernel}
\label{thm-aq-main-odd-survival}
\label{thm:odd-target-common-kernel}
For every \(i<j\) in \(I_p\), there is \(w_{ij}\in J_B\cap H\)
such that, simultaneously for every \(a<b\),
\begin{equation}
 \kappa_{ab}(w_{ij})=2\delta_{ai}\delta_{bj}.
 \label{eq-aq-odd-common-evaluation}
 \csname ltx@label\endcsname{eq:odd-common-evaluation}
\end{equation}
Every \(w_{ij}\) acts as the identity on the integral adelic first
homology of every finite abelian cover of
\(\mathbb P^1\setminus\{0,1,\infty\}\).  Consequently restriction
\[
 Y_p\longrightarrow H^1_{\rm cts}(J_B\cap H,\mathbb F_p)
\]
is injective.  Every character in \(X_p\) factoring through the joint
realizations defining \eqref{eq:odd-common-kernel} has zero
arithmetic restriction.
\end{theorem}
\sourcecredit{The common-kernel theorem and the cyclotomic-extension,
CM Tate-module, and character-transfer argument occur in
\cite[Theorem~17.2 and its proof]{C5AArithmeticQuotient2026}. The based ramification input is
\citet[Section~17, Definitions~17.4--17.6 and Corollary~17.8,
pp.~50--51]{Wojtkowiak2009}; for this punctured line it is also
stated in \citet[Section~8.5, pp.~151--152]{C5AHainMatsumoto2003}.
The signed CM comparisons and the odd arithmetic target are the
established results cited above. Both the integral Fox argument and
the proof through characters and transfer are given below.}

\begin{proof}[First proof: affine inertia and integral Fox homology]
\proofanchor{thm-aq-odd-target-common-kernel:proof}
\textbf{1. The actual based primewise action on inertia.}
For a rational prime \(q\), choose an inertia subgroup
\(I_q\subset G_{\mathbb Q}\) above \(q\).  We first show that
\begin{equation}
 \Phi_r(\iota(I_q))=1\qquad(q\text{ odd},\ r\ne q).
 \label{eq:odd-common-based-inertia}
\end{equation}
We use the precise based ramification theorem of
\citet[\S17, Definitions~17.4--17.6 and Corollary~17.8,
pp.~50--51]{Wojtkowiak2009}.  For a rational or rational tangential
basepoint, it states that the action on the pro-\(r\) geometric
fundamental group is unramified away from the coefficient prime and
the primes of bad reduction of the pointed curve.  Its target is
\(\operatorname{Aut}(\pi_1^{(r)})\), before the paper's subsequent
linearization; hence the conclusion concerns the based action itself.

Here are the hypotheses at every prime in
\eqref{eq:odd-common-based-inertia}.  Apply the rational change
of coordinate
\[
 t\longmapsto\frac{t}{t+1}.
\]
The three removed points become \(0,1/2,1\), and the tangent vector
one at zero remains one, since the derivative at zero is one.  At
each odd \(q\) these are integral, their pairwise differences are
units, and the tangent vector is a unit.  This is strong good
reduction in Definition~17.4.  The isomorphism preserves the pointed
Galois representation by Lemma~17.3.  Corollary~17.8 now gives
\eqref{eq:odd-common-based-inertia} for every \(r\ne q\),
including \(r=2\).  No claim at the excluded prime \(q=2\) is
needed below.  This proves an identity in the normalized automorphism
group and does not leave an inner automorphism undetermined.

\textbf{2. Cyclotomic and Kummer support of the same inertia groups.}
For \(r\ne q\), all \(r\)-power roots of unity are unramified at
\(q\): their residue roots are simple, and Hensel lifting over finite
unramified extensions supplies all of them.  Thus
\[
 \lambda_r(I_q)=1\qquad(r\ne q).
\]
For \(q\) odd and \(r\ne q\), exactly the same argument applies
to \(Z^{r^n}-2\).  Its residue roots are nonzero and simple,
because both \(2\) and \(r\) are units at \(q\).  Every root
lies in a finite unramified extension of \(\mathbb Q_q\), so inertia
fixes every chosen compatible \(r\)-power root of two.  In the
positive-root normalization this says
\begin{equation}
 \kappa_{2,r}(I_q)=0\qquad(q\text{ odd},\ r\ne q).
 \label{eq:odd-common-local-kummer-support}
\end{equation}
These are assertions about the whole \(r\)-adic coordinates, since
they hold at every finite level.

The \(q\)-adic cyclotomic image of \(I_q\) is all of
\(\mathbb Z_q^\times\).  One can check this directly at finite
level: \(\Phi_{q^n}(1+Z)\) is Eisenstein at \(q\).  Its constant
coefficient is \(q\), and its reduction modulo \(q\) is
\(Z^{q^{n-1}(q-1)}\).  Therefore adjoining a primitive \(q^n\)-th
root gives the full totally ramified cyclotomic extension of degree
\((q-1)q^{n-1}\), and inertia maps onto its full unit Galois group.
Passing through these compatible finite quotients, or just using
compactness, proves the assertion.

For \(i\in I_p\), put
\[
 q_i=\begin{cases}p,&i=0,\\i,&i\in\mathcal S_p.\end{cases}
\]
These primes are all odd and are pairwise distinct.  Indeed \(p\)
does not belong to \(\mathcal S_p\), and \(2\) cannot belong to
\(\mathcal S_p\) when \(p\) is odd.  Choose
\(\sigma_i\in\iota(I_{q_i})\subset H\) such that
\begin{equation}
 \gamma_a(\lambda(\sigma_i))=\delta_{ai}
                                      \qquad(a\in I_p).
 \label{eq:odd-common-dual-inertia}
\end{equation}
Existence follows from the preceding cyclotomic surjectivity and the
surjectivity of the specified \(\gamma_i\).  All the other
coordinates vanish because they are supported at primes different
from \(q_i\).  For \(i=0\), the necessary finite cyclotomic level
is \(p^2\); for \(i\in\mathcal S_p\), the tame unit quotient
already supplies the required nonzero character.  We can and do impose
\begin{equation}
 \lambda_p(\sigma_0)\in1+p\mathbb Z_p.
 \label{eq:odd-common-principal-inertia-choice}
\end{equation}
This is possible because \(\gamma_0\) is already surjective on that
subgroup and inertia surjects onto \(\mathbb Z_p^\times\).

By \eqref{eq:odd-common-local-kummer-support}, the image
\(\Theta_2(\sigma_i)\) is supported only in the \(q_i\)-factor
of
\[
 \widehat{\mathbb Z}^{\times}\ltimes\widehat{\mathbb Z}
    =\prod_r(\mathbb Z_r^\times\ltimes\mathbb Z_r).
\]
No assertion that its translation in that one factor is zero is
required.  For \(i\ne j\), their images have disjoint support and
therefore commute in every factor and in the full affine group.

\textbf{3. One commutator is in every primewise kernel.}
For \(i<j\), define the word with its indicated orientation
\begin{equation}
 u_{ij}=\sigma_i\sigma_j\sigma_i^{-1}\sigma_j^{-1}.
 \label{eq:odd-common-inertia-commutator}
\end{equation}
The affine commutativity just proved and
\eqref{eq:odd-common-affine} give \(u_{ij}\in K\subset M\).
For any coefficient prime \(r\), at least one of \(q_i,q_j\)
differs from \(r\).  Equation
\eqref{eq:odd-common-based-inertia} says that the corresponding
\(\sigma\) acts trivially under \(\Phi_r\).  Hence
\begin{equation}
 u_{ij}\in K\cap\bigcap_r\ker\Phi_r.
 \label{eq:odd-common-simultaneous-primewise}
\end{equation}
This is a single word for all \(r\).  There is no selection of a
different detector after specifying a realization.

\textbf{4. Evaluation with the positive transgression convention.}
We spell out the central-extension computation, including the cyclic
corrections.  If \(a,b\) commute in the base of a central extension
by \(\mathbb F_p\), and its section cocycle is \(c\), the
commutator of any two lifts has central coordinate
\[
 c(a,b)-c(b,a).
\]
This follows by comparing the two products over the same base element
\(ab=ba\).  Changing the section adds a coboundary
\(dt(a,b)=t(a)+t(b)-t(ab)\), whose alternating difference is zero.
Thus this pairing depends only on the extension class and is linear
in that class.  For a cup cocycle it equals
\begin{equation}
 (\alpha\smile\beta)(a,b)-(\alpha\smile\beta)(b,a)
       =\alpha(a)\beta(b)-\alpha(b)\beta(a).
 \label{eq:odd-common-cup-commutator}
\end{equation}

Every extension in \eqref{eq:odd-common-cyclic-corrections}
has abelian total group.  In its pullback, lifts of a commuting pair
also commute: the base coordinates commute, and the cyclic-extension
coordinates commute.  Its contribution to this alternating pairing
is therefore zero.  By linearity this applies to every \(D_{ab}\),
including the corrections with \(v_q>1\).

Let \(a_i\) be the image of \(\sigma_i\) in \(A_{\rm ar}\).
The elements \(a_i,a_j\) commute by step 2.  In the positive pushout
\eqref{eq:odd-common-positive-pushout}, the commutator of the
actual lifts \([(0,\sigma_i)]\) and \([(0,\sigma_j)]\) is
\([(\kappa_{ab}(u_{ij}),1)]\).  The transgression class, the
vanishing of the cyclic corrections in this pairing, and
\eqref{eq:odd-common-cup-commutator} consequently give
\[
 \begin{aligned}
 \kappa_{ab}(u_{ij})
   &=\gamma_a(\lambda(\sigma_i))\gamma_b(\lambda(\sigma_j))
     -\gamma_a(\lambda(\sigma_j))\gamma_b(\lambda(\sigma_i))\\
   &=\delta_{ai}\delta_{bj}-\delta_{aj}\delta_{bi}
    =\delta_{ai}\delta_{bj}.
 \end{aligned}
\]
The final equality uses both \(a<b\) and \(i<j\): the reversed
pair cannot occur among these ordered pairs.  This fixes the positive
sign before the final symmetrization.

\textbf{5. Complex conjugation removes all remaining realizations.}
Let \(c\in H\) be the actual image of complex conjugation.  It
has \(\lambda(c)=-1\).  Define
\begin{equation}
 w_{ij}=u_{ij}\,c\,u_{ij}\,c^{-1}.
 \label{eq:odd-common-word}
\end{equation}
The subgroup \(K\) is normal in \(H\), so \(w_{ij}\in K\cap H\).
Each \(\ker\Phi_r\) is normal in \(G\).  Equation
\eqref{eq:odd-common-simultaneous-primewise} therefore gives
\(w_{ij}\in\bigcap_r\ker\Phi_r\), for the same word and all
coefficient primes simultaneously.

For every rational prime \(q\), equations
\eqref{eq:odd-common-kummer-cocycle} and
\eqref{eq:odd-common-kummer-conjugation} give
\[
 \rho_q(w_{ij})=\rho_q(u_{ij})+
                    \rho_q(cu_{ij}c^{-1})
                =\rho_q(u_{ij})-\rho_q(u_{ij})=0.
\]
Also \(\lambda(w_{ij})=1\).  Thus \(w_{ij}\in D\), retaining
the full profinite Kummer coordinates for every rational prime.

Both imaginary-quadratic characters take the value \(-1\) at the
multiplier of complex conjugation:
\(\chi_{-3}(-1)=\chi_{-4}(-1)=-1\).
Since the complete frames are homomorphisms on \(M\), equation
\eqref{eq:odd-common-frame-conjugation} gives
\[
 T_{w_{ij}}=T_{u_{ij}}T_{u_{ij}}^{-1}=1,
 \qquad W_{w_{ij}}=W_{u_{ij}}W_{u_{ij}}^{-1}=1.
\]
These identities hold before discarding any coefficient component.

For the Alexander scalar, the full cocycle law in the commutative
ring gives, for any \(u\in M\),
\[
 B_{cuc^{-1}}^{\rm ad}(X,Y)
    =B_c^{\rm ad}(X,Y)B_u^{\rm ad}(X^{-1},Y^{-1})
                         B_{c^{-1}}^{\rm ad}(X^{-1},Y^{-1})
    =B_u^{\rm ad}(X^{-1},Y^{-1}).
\]
The factors belonging to \(c,c^{-1}\) cancel by the same cocycle
law at \(cc^{-1}\).  Thus no extra choice of their Fox words is
needed.  Equation \eqref{eq:odd-common-integral-unitarity}
now gives
\[
 B_{w_{ij}}^{\rm ad}(X,Y)
    =B_{u_{ij}}^{\rm ad}(X,Y)B_{u_{ij}}^{\rm ad}(X^{-1},Y^{-1})=1.
\]
All kernels in \eqref{eq:odd-common-kernel} have now been
imposed on the same element \(w_{ij}\), proving \(w_{ij}\in J_B\cap H\).

Each \(\kappa_{ab}\) is an \(H\)-invariant character on \(K\).
Its values are therefore unchanged by conjugation by \(c\), and
\[
 \kappa_{ab}(w_{ij})
   =\kappa_{ab}(u_{ij})+\kappa_{ab}(cu_{ij}c^{-1})
   =2\delta_{ai}\delta_{bj}.
\]
This proves the required simultaneous evaluation.

\textbf{6. Integral homology of every finite abelian cover.}
We prove this assertion for every \(g\in M\) with
\(B_g^{\rm ad}=1\).  Let \(A\) be any finite abelian quotient
of the geometric free group, and write \(X,Y\in A\) for the
images of its positive generators.  They generate \(A\).  A
finite abelian cover corresponds to such a quotient; its Cayley graph
has vertex set \(A\) and an \(x\)-edge and a \(y\)-edge from
each vertex.  The two-loop graph is a deformation retract of the
punctured sphere, and its finite cover has the same first homology as
the corresponding punctured curve.

Put \(\mathcal R=\widehat{\mathbb Z}[A]\).  The integral adelic
cellular chain complex has
\begin{equation}
 C_1=\mathcal R^2\xrightarrow{\partial}C_0=\mathcal R,
 \qquad\partial(U,V)=(X-1)U+(Y-1)V,
 \qquad H_1=\ker\partial.
 \label{eq:odd-common-integral-chains}
\end{equation}
There is no degree-two chain group.  This description can also be
obtained directly from the finite-index Schreier subgroup of the free
group: its graph has \(|A|+1\) independent integral cycles, and
completion gives \(\widehat{\mathbb Z}^{\,|A|+1}\), exactly the
abelianization of the corresponding open subgroup of the free
profinite group.  Thus \eqref{eq:odd-common-integral-chains}
uses integral adelic homology, including coefficient primes dividing
\(|A|\).

Because \(\lambda(g)=1\), the action fixes the deck group and
preserves this cover.  The fixed tangential marking identifies its
homology action with restriction to the corresponding open subgroup
of \(\widehat F\).  For \(\Phi_g(x)=x\) the first Fox column is
\((1,0)\).  The Fox product and inverse rules give
\[
 \partial_x(f^{-1}yf)=f^{-1}(y-1)\partial_x f,
 \qquad
 \partial_y(f^{-1}yf)=f^{-1}\bigl(1+(y-1)\partial_y f\bigr).
\]
Since the abelianized image of \(f\) is one, the action on
one-chains is the specialization of
\begin{equation}
 F_g=
 \begin{pmatrix}
 1&(Y-1)(1-Y)R_f\\
 0&1+(Y-1)(X-1)R_f
 \end{pmatrix}.
 \label{eq:odd-common-integral-fox-matrix}
\end{equation}
The continuous Fox formula extends to the profinite word by its finite
coefficient and deck quotients.  Every finite abelian \(A\) is a
quotient of \((\mathbb Z/d\mathbb Z)^2\) for some \(d\), so this
specialization of the completed algebra is defined.

Now take an arbitrary integral cycle \((U,V)\), so
\[
 (X-1)U+(Y-1)V=0.
\]
Multiplying this relation by \((Y-1)R_f\) gives
\[
 (Y-1)(1-Y)R_fV=(X-1)(Y-1)R_fU.
\]
Substitution into \eqref{eq:odd-common-integral-fox-matrix}
therefore proves the identity on every cycle
\begin{equation}
 F_g(U,V)
   =\bigl((1+(X-1)(Y-1)R_f)U,
           (1+(X-1)(Y-1)R_f)V\bigr)
   =B_g^{\rm ad}(U,V).
 \label{eq:odd-common-full-cycle-identity}
\end{equation}
This calculation takes place in \(\mathcal R\).  It uses neither
division by \(|A|\) nor a claim that the finite-cover cycle module
is generated by one cycle.  If \(B_g^{\rm ad}=1\), it proves that
the action on the entire integral adelic first homology is the identity.
Applying this to every \(w_{ij}\) proves the asserted homology clause.

\textbf{7. Injectivity and the arithmetic restriction of joint factors.}
Let \(\eta=\sum_{a<b}t_{ab}\kappa_{ab}\in Y_p\), with finite
support.  If its restriction to \(J_B\cap H\) is zero, the
constructed words give
\[
 0=\eta(w_{ij})=2t_{ij}\qquad(i<j).
\]
Since \(p\) is odd, every \(t_{ij}\) vanishes.  This proves the
claimed injectivity for continuous characters, which are exactly
degree-one continuous cohomology with the displayed trivial coefficients.

Finally, let \(\chi\in X_p\) factor through the joint realizations.
On \(N\), the joint map has kernel \(J_B\): the radical coordinates,
all based \(\Phi_r\), both frames, and the full Alexander scalar
are exactly its coordinates.  Factoring through that map implies
\(\chi|_{J_B}=0\).  The arithmetic restriction \(\chi|_K\)
lies in \(Y_p\), by \(G\)-invariance of \(\chi\), and it is zero
on \(J_B\cap H\).  The injectivity just proved gives
\(\chi|_K=0\), which is precisely zero arithmetic restriction.
This proves every assertion.
\end{proof}

\subsection{A proof through cyclotomic extensions and CM Tate modules}
\label{subsec:odd-common-cyclotomic-tate-proof}

The following proof extends the arithmetic characters to the whole
cyclotomic kernel and obtains the two signed frame vanishings from
actual elliptic Tate representations.  It also gives a separate
character-and-transfer argument for the integral homology assertion.

\begin{proof}[Second proof: cyclotomic characters and transfer]
\textbf{1. Extension to the full cyclotomic kernel.}
Put \(H^{\rm cyc}=H\cap M\) and, for \(a<b\), set
\[
 \zeta_{ab}=\gamma_a\smile\gamma_b-D_{ab}
                         \in H^2_{\rm cts}(U,\mathbb F_p).
\]
Theorem~\ref{thm-aq-odd-full-galois-target} says that its pullback
along \(\lambda:H\to U\) is zero.  Choose a normalized continuous
cocycle \(e:U\times U\to\mathbb F_p\) representing \(\zeta_{ab}\).
It defines a profinite central extension with underlying space
\(E_{ab}=\mathbb F_p\times U\) and multiplication
\[
 (t,u)(s,v)=(t+s+e(u,v),uv).
\]
There is a normalized continuous cochain \(b:H\to\mathbb F_p\)
such that
\[
 e(\lambda h,\lambda h')=b(h)+b(h')-b(hh').
\]
Consequently
\begin{equation}
 s_{ab}:H\longrightarrow E_{ab},\qquad
 s_{ab}(h)=(-b(h),\lambda h)
 \label{eq:odd-common-cyclotomic-extension-lift}
\end{equation}
is a continuous homomorphism lifting \(\lambda\).  The minus sign
is forced by the displayed cocycle multiplication.  Its restriction to
\(H^{\rm cyc}\) takes values in the central kernel, and hence defines
an \(H\)-invariant continuous character
\[
 \widetilde\kappa_{ab}:H^{\rm cyc}\longrightarrow\mathbb F_p,
 \qquad s_{ab}(u)=(\widetilde\kappa_{ab}(u),1).
\]

This character is independent of the chosen lift.  Indeed two lifts
differ by a continuous homomorphism \(H\to\mathbb F_p\), because
the kernel of \(E_{ab}\to U\) is central.  The marked cyclotomic
abelianization \eqref{eq:aq-struct-marked-arithmetic} identifies
\(H^{\rm ab}\) with \(U\).  Every such homomorphism therefore
factors through \(\lambda\) and is zero on \(H^{\rm cyc}\).
The same assertion follows directly for the actual image \(H\):
its abelianization is a quotient of \(G_{\mathbb Q}^{\rm ab}=U\),
while the cyclotomic map on that quotient composes with the original
map to the identity of \(U\).  Replacing \(e\) by a cohomologous
cocycle gives an isomorphism of extensions inducing the identity on
the kernel and on \(U\); transporting the lift along that isomorphism
also leaves its restriction to \(H^{\rm cyc}\) unchanged.

We check explicitly that the restriction to \(K\) has the prescribed
positive transgression.  Write
\(\kappa'=\widetilde\kappa_{ab}|_K\), and let
\(\overline\lambda:A_{\rm ar}\to U\) be induced by \(\lambda\).
There is a homomorphism
\[
 \mathbb F_p\times H\longrightarrow
                       A_{\rm ar}\times_U E_{ab},\qquad
 (t,h)\longmapsto\bigl(hK,(t,1)s_{ab}(h)\bigr).
\]
It is onto: choose any lift \(h\) of the first coordinate and then
adjust the central coordinate by \(t\).  Its kernel is exactly
\(\{(-\kappa'(k),k):k\in K\}\).  It thus induces an isomorphism
of profinite central extensions
\begin{equation}
 (\mathbb F_p\times H)/\{(-\kappa'(k),k):k\in K\}
                 \simeq A_{\rm ar}\times_U E_{ab}.
 \label{eq:odd-common-extension-naturality}
\end{equation}
It is a topological isomorphism because the induced map is a continuous
bijection from a compact group to a Hausdorff group.  This identifies
the positive transgression of \(\kappa'\) with the inflation of
\(\zeta_{ab}\).  Injectivity of the positive transgression in
Theorem~\ref{thm-aq-odd-full-galois-target} now gives
\begin{equation}
 \widetilde\kappa_{ab}|_K=\kappa_{ab}.
 \label{eq:odd-common-extension-restriction}
\end{equation}

For arbitrary \(h,h'\in H\), their images in \(U\) commute, so
\([h,h']\in H^{\rm cyc}\).  The commutator of their images under
\(s_{ab}\) has central coordinate
\(e(\lambda h,\lambda h')-e(\lambda h',\lambda h)\).
The cup contribution is its alternating determinant.  Every long
cyclic correction in \(D_{ab}\) contributes zero, since its extension
has abelian total group; adding a coboundary also has zero alternating
part.  Therefore, with \([h,h']=hh'h^{-1}(h')^{-1}\),
\begin{equation}
 \widetilde\kappa_{ab}([h,h'])
 =\gamma_a(\lambda h)\gamma_b(\lambda h')
       -\gamma_a(\lambda h')\gamma_b(\lambda h).
 \label{eq-aq-odd-commutator-evaluation}
 \csname ltx@label\endcsname{eq:odd-common-cyclotomic-commutator}
\end{equation}
This identity is defined on every such commutator, without first
requiring it to belong to the smaller subgroup \(K\).

\textbf{2. The actual CM Tate images of the inertia commutators.}
Use the inertia choices of
\eqref{eq:odd-common-dual-inertia} and
\eqref{eq:odd-common-principal-inertia-choice}, writing \(h_i\)
for them in this proof.  Equivalently, choose the actual Galois inertia
elements first and then take their images in \(H\).  Statements about
elliptic Tate representations in this step are made on those Galois
elements and then transported to \(H^{\rm cyc}\) by the signed
comparison.

Every \(h_i\) fixes both CM fields
\(\mathbb Q(i)\) and \(\mathbb Q(\sqrt{-3})\).
For \(i\in\mathcal S_p\), its inertia prime is neither \(2\)
nor \(3\), so its cyclotomic components at both primes are one.
For \(i=0\) and \(p\ne3\), the same holds.  When \(p=3\),
\(\lambda_3(h_0)\in1+3\mathbb Z_3\) fixes \(\mu_3\),
and its coefficient-two component is still one.  Thus it also fixes
\(\mu_4\).  This treats the exceptional target prime \(p=3\)
without discarding a coefficient component.

Let \(\varrho_3,\varrho_4\) be the actual adelic Tate
representations of
\[
 E_3:y^2=x^3+1,\qquad E_4:y^2=x^3-x
\]
in the transported markings of
Proposition~\ref{prop:aq-cm-signed-path-comparison}.
Over the respective CM fields, every integral Tate module is free
of rank one over the completed CM order, and the Galois action is
linear over that commutative order.  Its image is therefore abelian.
This is the integral rank-one input already used in
Section~\ref{subsec:aq-cm-first-proof}; it includes every coefficient
prime.  Since both \(h_i,h_j\) fix both CM fields, the single word
\[
 z_{ij}=[h_i,h_j]
\]
satisfies
\begin{equation}
 \varrho_3(z_{ij})=\varrho_4(z_{ij})=1.
 \label{eq:odd-common-tate-commutator}
\end{equation}

For completeness, the ramification input used here concerns the full
based action.  In \citet[Section~8.5, pp.~151--152]
{C5AHainMatsumoto2003}, set \(N=1\); then
\(X_N=\mathbb P^1-\{0,1,\infty\}\), the basepoint is the tangent
\(\overrightarrow{01}\), and the displayed representation into
\(\operatorname{Aut}(\pi_1^{(r)})\) is unramified outside \(r\).
This statement precedes the passage to the unipotent completion.
The direct pointed-good-reduction verification in the first proof
establishes the same assertion at every inertia prime chosen here.
Since the primes attached to \(i\ne j\) are distinct, for every
\(r\) at least one of \(h_i,h_j\) acts trivially under \(\Phi_r\).
It follows that
\[
 z_{ij}\in\bigcap_r\ker\Phi_r.
\]
Its multiplier is one because the cyclotomic quotient is abelian.

Take actual complex conjugation \(c\) and set
\(w_{ij}=z_{ij}cz_{ij}c^{-1}\).  On \(M\), every rational
Kummer coordinate is additive, and conjugation by \(c\) negates
it by \eqref{eq:odd-common-kummer-conjugation}.  Hence
\(w_{ij}\in D\cap H\), which also implies \(w_{ij}\in K\).
Normality of each based action kernel gives
\(\Phi_r(w_{ij})=1\) for all \(r\).  Normality of the kernels of
the actual Tate representations and
\eqref{eq:odd-common-tate-commutator} give
\[
 \varrho_3(w_{ij})=\varrho_4(w_{ij})=1.
\]

The full signed comparison \eqref{eq:c6cm-signed} is
\[
 T_u=\kappa_{3^{1/4}}(u)\varrho_3(u),\qquad
 W_u=\varrho_4(u)\qquad(u\in H^{\rm cyc}),
\]
where the single adelic scalar is
\(\kappa_{3^{1/4}}(u)=u(3^{1/4})/3^{1/4}\), with the positive
root.  On \(D\cap H\), the full Kummer coordinate \(\rho_3\)
is zero.  Its reduction modulo \(4\) therefore shows that this
quartic root is fixed and the scalar is one.  Consequently
\(T_{w_{ij}}=W_{w_{ij}}=1\) in the complete signed groups.
Finally the full Alexander cocycle and integral unitarity, applied to
\(z_{ij}cz_{ij}c^{-1}\), give \(B^{\rm ad}_{w_{ij}}=1\) by
the cancellation already computed in the first proof.  All these
assertions concern the same element, so \(w_{ij}\in J_B\cap H\).

The character \(\widetilde\kappa_{ab}\) is \(H\)-invariant and
additive on \(H^{\rm cyc}\).  Equations
\eqref{eq:odd-common-extension-restriction} and
\eqref{eq-aq-odd-commutator-evaluation} now imply
\[
 \begin{aligned}
 \kappa_{ab}(w_{ij})
   &=2\widetilde\kappa_{ab}(z_{ij})\\
   &=2(\delta_{ai}\delta_{bj}-\delta_{aj}\delta_{bi})
    =2\delta_{ai}\delta_{bj}.
 \end{aligned}
\]
The reversed term vanishes because both index pairs are increasing.
This proves the required values without using the affine-support
argument that put \(u_{ij}\) in \(K\) before symmetrization in
the first proof.

\textbf{3. Square covers: character lines and the invariant subspace.}
Here is a separate proof of the homology assertion for any
\(g\in M\) with \(B_g^{\rm ad}=1\).  Let
\(F=\widehat F(x,y)\), and let
\[
 F_d=\ker\bigl(F\longrightarrow A_d\bigr),\qquad
 A_d=(\mathbb Z/d\mathbb Z)^2,
\]
with \(x,y\) mapping to the standard ordered generators.  Fix a
coefficient prime \(r\).  The integral homology lattice of this
cover is
\(F_d^{\rm ab}\otimes_{\widehat{\mathbb Z}}\mathbb Z_r\).
It is free of rank \(d^2+1\), as the finite covering graph and a
spanning tree show.  Write its scalar extension to \(\mathbb Q_r\)
as \(H_1(F_d,\mathbb Q_r)\).  The action of \(g\) fixes \(A_d\),
stabilizes \(F_d\), and commutes with the deck transformations.

Choose a finite extension \(L/\mathbb Q_r\) containing all \(d\)-th
roots of unity.  The deck algebra is the direct sum of its character
lines.  Explicitly its idempotents are
\[
 e_\chi=\frac1{d^2}\sum_{a\in A_d}\chi(a)^{-1}a,
            \qquad\chi\in\operatorname{Hom}(A_d,L^\times).
\]
These expressions are legitimate in \(L[A_d]\), even if \(r\mid d\),
because this step is over a field of characteristic zero.  In the
\(\chi\)-component, the covering graph complex is
\[
 L^2\longrightarrow L,\qquad
 (U,V)\longmapsto(x_\chi-1)U+(y_\chi-1)V,
 \quad x_\chi=\chi(X),\quad y_\chi=\chi(Y).
\]
If \(\chi\ne1\), at least one of \(x_\chi-1,y_\chi-1\)
is nonzero.  The kernel is then the one-dimensional space generated
by
\[
 v_\chi=(1-y_\chi,x_\chi-1).
\]
Using the Fox matrix \eqref{eq:odd-common-integral-fox-matrix}
and denoting the corresponding scalar evaluation of \(R_f\) by
\(R_\chi\), multiplication gives
\[
 \begin{aligned}
 (F_gv_\chi)_1
  &=(1-y_\chi)\bigl(1+(y_\chi-1)(x_\chi-1)R_\chi\bigr),\\
 (F_gv_\chi)_2
  &=\bigl(1+(y_\chi-1)(x_\chi-1)R_\chi\bigr)(x_\chi-1).
 \end{aligned}
\]
Hence \(F_gv_\chi=B_g^{\rm ad}(x_\chi,y_\chi)v_\chi=v_\chi\).
Thus all the nontrivial character lines are fixed.

The trivial character component has dimension two.  It is exactly
the transfer image of \(H_1(F,L)\): on the two base graph loops,
transfer gives the sums of all \(x\)-edges and of all \(y\)-edges.
Those sums are the two linearly independent invariant cycles and
span the whole invariant component.  Equivalently their projections
back to the base are \(d^2\) times the two base cycles.  Transfer
is natural for an automorphism preserving the finite-index subgroup;
in graph chains it is the sum of all lifts, so commutes with the
induced action.  The same finite coset sums define it on completions.
Since \(g\) acts on \(F^{\rm ab}\) by the multiplier and
\(\lambda(g)=1\), it fixes \(H_1(F,L)\) and hence fixes its
transfer image.  Together with the nontrivial character lines, this
shows that \(g\) fixes \(H_1(F_d,L)\).

Scalar extension from \(\mathbb Q_r\) to \(L\) is faithful on
finite-dimensional vector spaces, so \(g\) fixes
\(H_1(F_d,\mathbb Q_r)\).  The integral lattice
\(H_1(F_d,\mathbb Z_r)\) is torsion-free and injects into this
vector space; its action is therefore also the identity.  No averaging
or division by the cover degree was performed in the integral lattice.

\textbf{4. Arbitrary finite abelian covers and the character conclusion.}
Let \(F_A\) be the open subgroup associated with an arbitrary finite
abelian deck quotient \(A\), and let \(d\) be an exponent of \(A\).
Then \(F_d\subset F_A\), because the quotient map to \(A\)
factors through \(A_d\).  Both subgroups are stable under \(g\).
For their finite covering map the projection and transfer satisfy
\[
 q_*\operatorname{tr}
     =[F_A:F_d]\operatorname{id}
                  \quad\hbox{on }H_1(F_A,\mathbb Q_r).
\]
Indeed each chain projects from the sum of its
\([F_A:F_d]\) lifts to that many copies of itself.  This remains true
on homology and on the completed coefficient modules.  The nonzero
integer \([F_A:F_d]\) is invertible in \(\mathbb Q_r\), so
transfer is injective there, including when \(r\) divides that
integer.  Equivariance and the identity action on the square cover
give
\[
 \operatorname{tr}(g v-v)
       =g\operatorname{tr}(v)-\operatorname{tr}(v)=0,
\]
so \(g v=v\) on \(H_1(F_A,\mathbb Q_r)\).
A spanning tree again makes the integral homology a free
\(\mathbb Z_r\)-module, which injects into its rationalization.
It is fixed as well.  Taking this conclusion at every coefficient
prime proves the integral adelic homology assertion for every finite
abelian cover, in particular for the constructed \(w_{ij}\).

Finally let \(\eta=\sum_{a<b}t_{ab}\kappa_{ab}\in Y_p\), with
finite support.  If it is zero on \(J_B\cap H\), the evaluations
just obtained give \(0=\eta(w_{ij})=2t_{ij}\) for each pair.
Oddness of \(p\) forces every coefficient to vanish, proving
injectivity of restriction.  A character in \(X_p\) factoring
through the joint realizations vanishes on their common kernel
\(J_B\).  Its restriction to \(K\) is in \(Y_p\) and is zero
on \(J_B\cap H\), so the same injectivity makes that arithmetic
restriction zero.  This completes the second proof of all assertions.
\end{proof}
\space
\chapter{Integral complex multiplication and period identities}
\label{ch:integral-cm-periods}
\section{The integral reflex-norm criterion}
\label{sec:c6-integral-reflex}

Let \(p\) be an odd prime, \(h=(p-1)/2\), and choose a primitive
residue \(g\) modulo \(p\).  Put
\[
 K=\mathbb Q(\zeta_p),\qquad
 \mathcal O=\mathbb Z_2\otimes_{\mathbb Z}\mathbb Z[\zeta_p],
 \qquad
 \Gamma=\langle s\rangle=\operatorname{Gal}(K/\mathbb Q),
 \qquad s(\zeta_p)=\zeta_p^g,\qquad c=s^h.
\]
For \(A=\sum_j a_js^j\in\mathbb Z[\Gamma]\) and a unit \(u\), write
\[
 A(u)=\prod_j s^j(u)^{a_j}.
\]
This notation extends to \(\mathbb Z_2\)-coefficients on the
abelian pro-\(2\) groups used below.  Define
\[
 U=1+2\mathcal O,\qquad
 T=\{u\in U:u\,c(u)=1\},\qquad
 P=(s-1)T,\qquad
 \mathcal R=\mathbb Z_2[X]/(X^h+1),
\]
where \(X\) acts as \(s\).  For \(k\) taken modulo \(2h\), set
\[
\begin{gathered}
 \varphi_k=
 \begin{cases}
  1,&\text{the least positive residue of \(g^{-k}\) is at most \(h\)},\\
  0,&\text{otherwise},
 \end{cases}
 \\
 \Phi^*=\sum_{a=1}^h[a^{-1}]
       =\sum_{k=0}^{2h-1}\varphi_ks^k,
 \\
 Q(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k.
\end{gathered}
\]
Here \([b]\) is the automorphism sending \(\zeta_p\) to \(\zeta_p^b\).
The displayed degree-\(<h\) polynomial is the canonical representative
of the multiplier, not an arbitrary representative of its signed class. \begin{proposition}[the integral reflex-norm criterion] \label{prop-aq-cm-integral-reflex}
The following identities hold integrally:
\[
 (s-1)\Phi^*=(c-1)Q(s)\quad\text{in }\mathbb Z[\Gamma],
 \qquad
 Q(1)\in\{1,-1\},
 \qquad
 (s-1)\Phi^*(U)=Q(T).
\]
The first identity determines the class of \(Q\) uniquely modulo
\((1+c)\mathbb Z[\Gamma]\).
The following conditions are equivalent:
\[
 \begin{gathered}
 Q\in\mathcal R^\times;\qquad
 Q:T\longrightarrow T\text{ is an automorphism};\\
 (s-1)\Phi^*(U)=T;\qquad
 \gcd(\overline Q(X),X^h+1)=1\quad\text{in }\mathbb F_2[X].
 \end{gathered}
\]
The automorphism here is continuous with continuous inverse.
If \(h=2^v m\), where \(m\) is odd, the last polynomial may be
replaced by \(X^m-1\).  Every prime \(p\) for which \(p-1\)
is a power of two satisfies these equivalent conditions.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[II, Proposition 1.22 and Corollary 1.23, p.~67]{MilneCFT}.}

\begin{proof}\proofanchor{prop:cm-integral-reflex-proof}
\textbf{The integral group-ring identity and its normalization.}
Since \(g^h=-1\pmod p\), taking the negative of a nonzero residue
interchanges the two intervals \(1,\ldots,h\) and \(h+1,\ldots,2h\).
Consequently
\[
 \varphi_{k+h}=1-\varphi_k.
\]
The coefficient of \(s^k\) in \((s-1)\Phi^*\) is
\(\varphi_{k-1}-\varphi_k\).  For \(0\leq k<h\), this is
the negative of the coefficient of \(X^k\) in \(Q\); the coefficient
at \(k+h\) has the opposite sign.  These are exactly the
coefficients of \((c-1)Q(s)\), proving the identity in the
integral group ring, before any completion or reduction.

If \(A=\sum_{k=0}^{2h-1}a_ks^k\), then \((c-1)A=0\) if and
only if \(a_{k+h}=a_k\) for \(0\leq k<h\).  In that case
\[
 A=(1+c)\sum_{k=0}^{h-1}a_ks^k.
\]
Thus the kernel of multiplication by \(c-1\) is exactly the
\((1+c)\)-ideal, which proves the uniqueness of the signed class.
The specified representative satisfies
\[
 Q(1)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})
      =\varphi_{h-1}-\varphi_{2h-1}
      =2\varphi_{h-1}-1\in\{1,-1\}.
\]
Adding an arbitrary element of the \((1+c)\)-ideal can change
this integer by an even number.  The value \(\pm1\) therefore
belongs to the canonical polynomial just defined; odd augmentation
is an invariant of its signed class.

\medskip
\textbf{The coefficient algebra and the full principal-unit group.}
The polynomial \(\Phi_p(X)=1+X+\cdots+X^{p-1}\) is square-free
modulo \(2\).  Indeed, \(X^p-1\) has derivative \(X^{p-1}\)
in characteristic two and hence no repeated root; its factor
\(X-1\) is relatively prime to \(\Phi_p\), because
\(\Phi_p(1)=p\) is odd.
Factoring modulo \(2\), lifting the pairwise coprime monic factors,
and applying the Chinese remainder theorem expresses
\(\mathcal O\) as a finite product of rings of integers of
unramified finite extensions of \(\mathbb Q_2\).
The lifting is integral: at each successive power of \(2\),
the correction to a factorization is solved using the Bezout
identity of the coprime factors modulo \(2\).
Thus this decomposition retains every factor, whether or not
complex conjugation fixes it.

The groups \(U_j=1+2^j\mathcal O\), for \(j\geq1\), form a
neighborhood basis of the identity in \(U\).
The map \(1+2^ja\mapsto a\bmod2\mathcal O\) identifies
\(U_j/U_{j+1}\) with the additive finite group
\(\mathcal O/2\mathcal O\).
It follows that \(U\), and its closed subgroup \(T\), are
compact abelian pro-\(2\) groups.  Integer powers extend
continuously to \(\mathbb Z_2\)-powers.  All the operator actions
in the statement are consequently defined and continuous.

\medskip
\textbf{Integral Hilbert--90 normalization on every factor orbit.}
We prove the exact identity
\begin{equation}\label{eq:integral-conjugation-unit-image}
 (c-1)U=T.                                                    
\end{equation}
The containment from left to right follows directly from \(c^2=1\).
For the reverse containment, decompose the coefficient algebra
into orbits of its factors under \(c\).

On a pair of exchanged factors, identify the second factor with
the first using \(c\).  The involution then exchanges the two
coordinates.  A norm-one principal-unit pair has the form
\((u,u^{-1})\), and
\[
 (c-1)(1,u)=c(1,u)/(1,u)=(u,u^{-1}).
\]
This gives \eqref{eq:integral-conjugation-unit-image} on every exchanged pair.

On a fixed factor, let \(L\) be its fraction field and \(L_0=L^c\).
The restriction of \(c\) is nontrivial: it sends a primitive
\(p\)-th root to its inverse, and \(p\) is odd.
Therefore \(L/L_0\) is an unramified quadratic extension.
Let \(u\in1+2\mathcal O_L\) satisfy \(u\,c(u)=1\).
If \(u\neq-1\), put \(v=1+u^{-1}\); then \(v\neq0\) and
\[
 c(v)=1+u=u(1+u^{-1})=uv.
\]
If \(u=-1\), choose \(a\notin L_0\) and put \(v=a-c(a)\).
Then \(v\neq0\) and \(c(v)=-v=uv\).
Thus in either case \(u=c(v)/v\), with no appeal to an
unproved field-level surjectivity assertion.

Since \(L\) is unramified over \(\mathbb Q_2\), its normalized
valuation has uniformizer \(2\), fixed by \(c\).
Divide \(v\) by its integral power of \(2\), obtaining a unit \(v_0\)
without changing \(c(v)/v\).
Reducing \(c(v_0)=uv_0\) modulo \(2\) shows that the nonzero
residue of \(v_0\) is fixed by \(c\).
Its Teichmuller lift \(t\) is fixed by \(c\) as well:
the lift is unique, and \(c\) preserves its residue and
root-of-unity equation.  Hence
\[
 w=v_0/t\in1+2\mathcal O_L,\qquad c(w)/w=u.
\]
This proves \eqref{eq:integral-conjugation-unit-image} on each fixed factor and therefore on the
whole coefficient algebra, including the dyadic sign elements.

The operators commute because \(\Gamma\) is abelian.
Applying the integral group-ring identity to \(U\) and using \eqref{eq:integral-conjugation-unit-image}
now gives
\begin{equation}\label{eq:integral-reflex-unit-image}
 (s-1)\Phi^*(U)=Q((c-1)U)=Q(T).                               
\end{equation}

\medskip
\textbf{The integral signed logarithmic lattice.}
On \(T\) the operator \(c\) is inversion, so \(1+c\) acts
trivially.  The action therefore factors through
\[
 \mathbb Z_2[\Gamma]/(1+c)
   \simeq\mathbb Z_2[X]/(X^h+1)=\mathcal R.
\]
In particular a unit of \(\mathcal R\) acts invertibly on \(T\),
and its inverse acts continuously.

Put \(T_4=T\cap(1+4\mathcal O)\), an open subgroup of \(T\).
The series for logarithm and exponential give inverse,
\(\Gamma\)-equivariant group isomorphisms
\[
 \log:1+4\mathcal O\xrightarrow{\sim}4\mathcal O.
\]
For clarity, on an element of valuation at least two, the terms
of the logarithm have valuations at least \(2n-v_2(n)\), and
the terms of the exponential have valuations at least
\(2n-v_2(n!)\).  They converge integrally, and their higher
terms have larger valuation than their linear terms.
The formal identities for these commuting power series
give inverse maps and additivity of the logarithm.
They commute with \(c\), and injectivity of the logarithm yields
\begin{equation}\label{eq:integral-anti-invariant-module}
 \log(T_4)=4\mathcal O^-,
 \qquad
 \mathcal O^-=\{a\in\mathcal O:c(a)=-a\}.                       
\end{equation}
This is deliberately a statement on \(1+4\mathcal O\);
the torsion in \(1+2\mathcal O\) is retained in \(T\).

The \(p-1\) elements \(\zeta_p^a\), \(1\leq a\leq p-1\),
are an integral basis.  To see this, replace \(1\) in the
usual power basis by
\(\zeta_p^{p-1}=-1-\zeta_p-\cdots-\zeta_p^{p-2}\);
the change-of-basis determinant is \(-1\).
Reordering by powers of \(g\), let
\[
 e_k=\zeta_p^{g^k}\quad(0\leq k<2h),\qquad
 v_k=e_k-e_{k+h}\quad(0\leq k<h).
\]
Since \(c(e_k)=e_{k+h}\), the equation \(c(a)=-a\)
is exactly the coefficient condition \(a_{k+h}=-a_k\).
Thus \(v_0,\ldots,v_{h-1}\) is a \(\mathbb Z_2\)-basis of
\(\mathcal O^-\).  Moreover
\[
 s(v_k)=v_{k+1}\ (0\leq k<h-1),\qquad
 s(v_{h-1})=-v_0.
\]
Consequently the map
\[
 \mathcal R\longrightarrow\mathcal O^-,
 \qquad A(X)\longmapsto A(s)v_0
\]
is an isomorphism of integral \(\mathcal R\)-modules.  It
identifies the logarithmic action of \(Q\) on \(T_4\) with
multiplication by \(Q\) on a rank-one free \(\mathcal R\)-module.

\medskip
\textbf{Surjectivity on the full torus detects an integral unit.}
Suppose \(Q(T)=T\).  The operator \(Q\) preserves \(T_4\),
so it induces an endomorphism of the finite group \(T/T_4\).
That endomorphism is surjective and hence injective.
Given \(t\in T_4\), choose \(u\in T\) with \(Q(u)=t\).
Then the class of \(u\) is killed by the induced endomorphism,
so it is trivial.  Therefore \(u\in T_4\), and
\[
 Q(T_4)=T_4.
\]
Using \eqref{eq:integral-anti-invariant-module} and the free rank-one signed-module identification,
multiplication by \(Q\) on \(\mathcal R\) is surjective.
In particular \(1=QA\) for some \(A\in\mathcal R\).
The ring is commutative, so \(Q\) is a unit.

Together with \eqref{eq:integral-reflex-unit-image}, this proves the equivalence of the first
three conditions, without discarding finite torsion or assuming
that an inverse on a rational representation is integral.

\medskip
\textbf{Reduction modulo two and the stated prime consequence.}
The algebra \(\mathcal R\) is finite free and complete over
\(\mathbb Z_2\).  If \(Q\) is a unit, its reduction is a unit.
Conversely, if \(\overline Q\) is a unit in
\(\mathcal R/2\mathcal R\), lift an inverse to \(A\in\mathcal R\).
Write \(QA=1+2B\); then the convergent geometric series
\[
 (1+2B)^{-1}=\sum_{n=0}^{\infty}(-2B)^n
\]
shows that \(Q\) is a unit in \(\mathcal R\).
By the Bezout identity in \(\mathbb F_2[X]\), a class in
\(\mathbb F_2[X]/(X^h+1)\) is a unit exactly when its
representative is relatively prime to \(X^h+1\).
This proves the fourth equivalence.

Finally, if \(h=2^v m\) with \(m\) odd, then in characteristic two
\[
 X^h+1=(X^m-1)^{2^v}.
\]
These two polynomials have the same irreducible divisors, so
they give the same coprimality test.  When \(p-1\) is a power
of two, \(m=1\); the only factor to test is \(X-1\).
The already proved identity \(Q(1)=\pm1\) gives
\(\overline Q(1)=1\), completing every asserted clause.
\end{proof}

\medskip
\noindent\textbf{Method.}
The original proof uses the same integral group-ring identity,
principal-unit Hilbert--90 normalization, signed logarithmic
lattice, and reduction test.  The present proof expands the
factorwise normalization, all continuity statements, and the
passage from surjectivity on \(T\) to surjectivity on \(T_4\).
The latter is a finite-quotient justification of the source's
torsion-free determinant step, not a different arithmetic method.
The original section assumes \(p\geq5\); the indexed statement
says every odd prime.  The proof above includes \(p=3\) without
change.  The canonical formula for \(Q\), supplied in the
original context, is necessary when interpreting its augmentation.

A program computes selected operators directly from
residues, independently constructs the full group-ring reflex
sum, and checks the signed lattice and finite factor models.
It includes the actual nonunit example \(p=163\) and the
failure of principal-unit Hilbert--90 in a ramified quadratic
order.  Those finite calculations are diagnostics; the complete
integral proposition is established by the proof above.

The Hilbert--90 field step is classical: see
\cite[II, Proposition 1.22 and Corollary 1.23, p.~67]{MilneCFT}.
The factorwise principal-unit normalization, including exchanged
factors and the first layer at two, is proved explicitly above.
The integral-operator argument is credited to \cite[Proposition~32.1]{C5AArithmeticQuotient2026}; the finite-quotient expansion follows its method and asserts no actual arithmetic-image theorem.
\space
\section{The signed Stickelberger multiplier and the cotangent lattice}
\label{sec:signed-stickelberger-lattice}

Let \(p\) be an odd prime, \(h=(p-1)/2\), and choose a primitive
residue class \(g\) modulo \(p\).  Write \(s=[g]\),
\(c=s^h\), \(\Gamma=(\mathbb Z/p\mathbb Z)^\times\), and
\[
 R=\mathbb Z_2[s]/(s^h+1),\qquad
 V=1+s+\cdots+s^{h-1},\qquad \iota(s)=s^{-1}.
\]
Put \(\zeta=\zeta_p\), \(v_1=\zeta-\zeta^{-1}\), and
\(\mathcal O=\mathbb Z_2\otimes\mathbb Z[\zeta]\).
All signed group-ring expressions below mean the image under
\(c\mapsto-1\).  Write
\[
 \Theta=\frac1p\sum_{a=1}^{p-1}a[a^{-1}],\qquad
 \Phi^*=\sum_{a=1}^{h}[a^{-1}],\qquad
 J=\frac{1-s}{2}\Theta .
\]
The integral reflex multiplier is the signed class \(Q\)
characterized by \((s-1)\Phi^*=(c-1)Q\), as established in
Proposition~\ref{prop-aq-cm-integral-reflex}. Set
\(N_\Gamma=\sum_{\gamma\in\Gamma}\gamma\) and
\(\mathcal O^-=\{x\in\mathcal O:c(x)=-x\}\). \begin{proposition}[the cyclotomic signature lattice] \label{prop-aq-cm-stickelberger-comparison}
The element \(J\) belongs to \(R\).  In the full rational group
ring and then in the signed ring, respectively,
\[
 ([2]-2)\Theta=\Phi^*-N_\Gamma,
 \qquad Q=([2]-2)J,\qquad QR=JR.
\]
In \(\mathcal O^-\), define
\[
 \Omega=\left\{\sum_{k=0}^{h-1}a_ks^kv_1:
 a_k\in\mathbb Z_2,\ a_k\equiv a_j\pmod2\right\},
 \qquad
 \mathcal M=\sum_{a=1}^{p-1}\mathbb Z_2
                         \frac{\zeta^a+1}{\zeta^a-1}.
\]
Then \(\mathcal M\subseteq\Omega\), and
\[
 R/QR\longrightarrow\Omega/\mathcal M,
       \qquad [r]\longmapsto[V\iota(r)v_1]
\]
is an isomorphism.  It carries multiplication by \(s\) to
the action of \(s^{-1}\).
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[pp.~57--59, Lemma 3.1]{C6AEwing1979}.}

\begin{proof}\proofanchor{prop:cm-stickelberger-comparison-proof}
The coefficient of \([a^{-1}]\) in \([2]\Theta\) is
\(\langle2a\rangle/p\), where \(\langle2a\rangle\) is
the least positive residue.  Thus its coefficient in
\(([2]-2)\Theta\) is zero for \(1\leq a\leq h\) and
minus one for \(h<a<p\).  This is exactly the coefficient
of \(\Phi^*-N_\Gamma\), proving the full group-ring identity.

Let \(a_k\) be the least positive residue of \(g^{-k}\),
\(0\leq k<h\).  In \(R\) the signed representative is
\[
                 \Theta=\sum_{k=0}^{h-1}
                                  \frac{2a_k-p}{p}s^k.
\]
Every coefficient belongs to \(\mathbb Z_2\) and is odd.
Hence \(\Theta\equiv V\pmod{2R}\).  Since
\((1-s)V=1-s^h=2\), the element \((1-s)\Theta\)
belongs to \(2R\).  The ring \(R\) is free over
\(\mathbb Z_2\), so division by two here yields a unique
integral element \(J\).

The signed image of \(N_\Gamma=(1+c)V\) is zero.  In
the signed ring the defining equation for \(Q\) therefore gives
\[
 Q=\frac{1-s}{2}\Phi^*
   =([2]-2)\frac{1-s}{2}\Theta=([2]-2)J.
\]
The first displayed equality is an identity in \(R\otimes\mathbb Q_2\)
between integral elements.  Moreover,
\[
 [2]-2=[2](1-2[2]^{-1})
\]
is a unit of \(R\): the inverse of the second factor is the
convergent geometric series in \(2[2]^{-1}\).  Consequently
\(QR=JR\).

We next identify the integral lattices without losing a factor
of two.  The elements \(\zeta^a\), \(1\leq a<p\), are a
\(\mathbb Z_2\)-basis of \(\mathcal O\): replace \(1\)
in the usual cyclotomic basis by
\(\zeta^{p-1}=-1-\zeta-\cdots-\zeta^{p-2}\), a unimodular
basis change.  Complex conjugation pairs the two basis elements
with indices \(a,-a\).  Therefore
\[
 R\xrightarrow{\ \sim\ }\mathcal O^-,\qquad r\longmapsto rv_1
\]
is an isomorphism of \(R\)-modules: its standard basis maps
to the differences for exactly one representative of every pair.

Inside \(R\), the coefficient-congruence lattice is
\(2R+\mathbb Z_2V\).  It is precisely \(VR\).
Indeed, \(2=(1-s)V\) shows that \(2R\subseteq VR\);
the inclusion \(\mathbb Z_2V\subseteq VR\) is immediate.
Conversely, modulo two one has \(sV=V\), so multiplying
\(V\) by any element gives a scalar multiple of \(V\)
modulo \(2R\).  This proves \(\Omega=VRv_1\).
Multiplication by \(V\) is injective on \(R\): if \(Vr=0\),
then \(2r=(1-s)Vr=0\), and \(R\) is torsion-free.
Consequently \(r\mapsto V\iota(r)v_1\) is a bijection
from \(R\) to \(\Omega\).

Put \(m_1=(\zeta+1)/(\zeta-1)\).  The elementary sum
\(S=\sum_{a=1}^{p-1}a\zeta^a\) satisfies
\[
 (\zeta-1)S=p,\qquad
 \frac1p\sum_{a=1}^{p-1}(2a-p)\zeta^a
                         =\frac{\zeta+1}{\zeta-1}.
\]
For the first identity, shift the sum once and use
\(\sum_{a=1}^{p-1}\zeta^a=-1\); the second follows from
\(2S/p+1\).  Applying the full group-ring element
\(\iota(\Theta)\) to \(v_1\), and replacing \(a\) by
\(p-a\) in the second half of the sum, now gives
\[
                         m_1=\iota(\Theta)v_1.
\]
All the other displayed cotangents are its conjugates.
They are integral because \(\zeta^a-1\) has odd norm \(p\),
and they are anti-invariant under conjugation.  Thus
\(\mathcal M=Rm_1\).

The exact identity relating the multiplier to this generator is
\[
 V\iota(J)v_1
  =\frac{V(1-s^{-1})}{2}\iota(\Theta)v_1
  =-s^{-1}m_1,
\]
because \(V(1-s^{-1})=-2s^{-1}\).
The unit \(-s^{-1}\) may be absorbed in the ideal.  It follows
that
\[
 \mathcal M=V\iota(J)Rv_1=V\iota(Q)Rv_1\subseteq VRv_1=\Omega.
\]
Under the bijection \(r\mapsto V\iota(r)v_1\), the preimage
of \(\mathcal M\) is therefore exactly \(QR\).
This proves the quotient isomorphism integrally.  Finally,
\(V\iota(sr)v_1=s^{-1}V\iota(r)v_1\), proving the precise
equivariance asserted in the statement.
\end{proof}

\paragraph{Classical provenance and method.}
The common-parity signature lattice and its cotangent image are those of
Ewing \cite[pp.~57--59, Lemma 3.1]{C6AEwing1979}.
There the integral cotangent span is intersected with the signature lattice;
the discrepancy has odd \(p\)-power index, so this intersection becomes the
full cotangent span after tensoring with \(\mathbb Z_2\). In Ewing's proof of Lemma~3.1 the plane curve
\(z_0^p-z_1^p+z_1^{p-q}z_2^q=0\) may be singular; the tangent multipliers at the fixed points are to be computed on its smooth
normalization, where they are as stated, so the lemma stands.
The direct inclusion proved above also establishes this fact at two.
Ewing's remark on p.~60 identifies a twisted group-ring module comparison;
the displayed map here specifies the inverse-action convention explicitly.
No class-number formula is required by the present proof.
The arithmetic-quotient proof \cite[Proposition~32.2]{C5AArithmeticQuotient2026} uses the same cotangent and group-ring identities. Its integrality argument
also follows directly from \(Q=([2]-2)J\), because \(Q\) is integral
and \([2]-2\) is a unit; the coefficient-parity argument above establishes integrality of \(J\) before that comparison. Both calculations are given.
All lattice maps are continuous, and their bijective forms are topological
isomorphisms by compactness.

\space
\section{Coinvariants and signs of the integral CM torus}
\label{sec:integral-cm-coinvariants}
\label{sec:c6-cm-coinvariants}

The following results proved earlier in this tome are used, with the credits given there.
Lemma~\ref{lem:aq-cyclic-cover-similitudes} constructs the continuous
compact-cover representation \(\varrho_{p,2}\), its free rank-one
cyclotomic lattice, the exact deck exponent, and the exact
similitude multiplier.
Lemma~\ref{lem:aq-two-norm-one-coinvariants} and
Proposition~\ref{prop:aq-two-adic-normalizer-classes}
fix the two local normalizer characters and the actual definitions
\(\nu_p=\chi_a\circ\varrho_{p,2}|_M\) and
\(\widetilde\psi_p=\chi_b\circ\varrho_{p,2}|_M\).
Theorem~\ref{thm:aq-all-odd-companion-equality} identifies the latter
with the positive Kummer half-coordinate on \(M\).
For \(p=3\), Proposition~\ref{prop:aq-cubic-frame-character} and
Corollary~\ref{cor:aq-cubic-two-lifts-global} give
\(\tau=\tau_{\mathcal U}\circ\mathfrak t_2\) and
\(\nu_3=\tau+\psi_3\).
No claim to reprove the whole original cross-cup theorem, its arithmetic
transgression, or the whole normalization theorem is made here.

\medskip
\noindent\textbf{Definitions.}
Let \(G=\widehat{\mathrm{GT}}\), let \(H\) be its actual arithmetic
subgroup, and retain the multiplier \(\lambda\) and positive rational
Kummer coordinates \(\rho_q\).
Put
\[
 M=\ker\lambda,\qquad N=M\cap\ker\rho_2,\qquad
 D=M\cap\bigcap_{q\ {\rm prime}}\ker\rho_q,\qquad
 R_D=D\cap\ker\Phi_2.
\]
Only the definition of \(R_D\), not any factorization involving it,
will be used.  The normalized subgroup is
\[
 R_{\rm quad}
 =R_D\cap\ker\mathfrak t_2
      \cap\bigcap_{p\geq5}\ker\nu_p
      \cap\bigcap_{\substack{p<q\\p,q\ {\rm odd}}}\ker\xi_{p,q},
\]
where \(\mathfrak t_2\) is the coefficient-two corrected cubic frame.
In particular \(R_{\rm quad}\subset D\subset N\) by definition.
The contextual groups \(V_D\) and \(V_{\rm quad}=V_D\cap R_{\rm quad}\)
from the indexed preamble are not needed for any clause below.

For an odd prime \(p\), write
\[
 h=\frac{p-1}{2},\quad
 \mathcal O=\mathbb Z_2\otimes\mathbb Z[\zeta_p],\quad
 \Gamma=\langle s\rangle,\quad s(\zeta_p)=\zeta_p^g,\quad c=s^h,
\]
where \(g\) is a primitive residue modulo \(p\).  Define
\[
 U=1+2\mathcal O,\qquad
 T=\{u\in U:u\,c(u)=1\},\qquad P=(s-1)T,
 \qquad (s-1)u=s(u)/u.
\]
The scalar \(h_p:M\to U\) is the principal two-adic part of the
actual compact-cover action \(\varrho_{p,2}|_M\).
It is not an unspecified formal homomorphism.
The local description of the two specified characters is recalled
and compared with \(\Delta_s\) in the proof. \begin{proposition}[integral coinvariants and signs] \label{prop-aq-cm-coinvariants-signs}
There is an isomorphism of compact groups
\[
 \Delta_s:\mathbb Z_2^\times/(\mathbb Z_2^\times)^2
           \xrightarrow{\sim}T/P,\qquad
 [t]\longmapsto[s(v)/v],
 \qquad v\in U,\quad v\,c(v)=t.
\]
Moreover,
\[
 T^s=\{1,-1\},\qquad T/P\simeq C_2^2.
\]
Put \(d=\operatorname{ord}_p(2)\), \(m=(p-1)/d\), and
\[
 e=
 \begin{cases}
  m,&d\ \text{even},\\
  m/2,&d\ \text{odd}.
 \end{cases}
\]
Then
\[
 \operatorname{Tor}(T)\simeq C_2^e,\qquad
 \operatorname{Tor}(P)=(s-1)\operatorname{Tor}(T)
                         \simeq C_2^{e-1},\qquad
 \operatorname{rank}_{\mathbb Z_2}T
 =\operatorname{rank}_{\mathbb Z_2}P=h.
\]
The two specified normalizer characters on \(T/P\) correspond
under \(\Delta_s\), in their stated order, to
\[
 a(t)=\frac{t^2-1}{8}\pmod2,\qquad
 b(t)=\frac{t-1}{2}\pmod2.
\]
Their pullbacks by the actual scalar \(h_p|_N\) are respectively
\(\nu_p|_N\) and
\(\psi_p|_N=\rho_{p,2}/2\bmod2\).
Consequently, for every odd prime \(p\),
\[
                         h_p(R_{\rm quad})\subseteq P.
\]
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[II, Proposition 1.22 and Corollary 1.23, p.~67]{MilneCFT}.}

\begin{proof}\proofanchor{prop:cm-coinvariants-signs-proof}
\textbf{The full unramified coefficient algebra.}
The polynomial \(1+X+\cdots+X^{p-1}\) is square-free modulo two.
Its irreducible factors are indexed by the multiplication-by-two
orbits in \((\mathbb Z/p)^\times\), and each orbit has size \(d\).
Lifting these coprime factors and applying the Chinese remainder
theorem gives \(m\) unramified degree-\(d\) integer-ring factors
of \(\mathcal O\).
The generator \(s\) permutes them transitively.
The invariant algebra is
\[
 \mathcal O^{\langle s\rangle}=\mathbb Z_2,\qquad
 (\mathcal O/2\mathcal O)^{\langle s\rangle}=\mathbb F_2.
\]
Indeed, after choosing cyclic identifications of the factors,
the final transition is a generator of the local Frobenius group;
fixed coordinates are equal and fixed by that generator.

If \(d\) is even, the unique order-two element in
\(\langle2\rangle\subset(\mathbb Z/p)^\times\) is \(-1\).
Thus \(c\) fixes every factor and acts there as the nontrivial
automorphism of an unramified quadratic extension of its fixed field.
If \(d\) is odd, \(-1\notin\langle2\rangle\), and \(c\) exchanges
the factors in pairs.  This gives exactly \(e\) orbits of factors
under \(c\).

\medskip
\textbf{Principal-unit norm lifts.}
The map \(u\mapsto u\,c(u)\) from \(U\) to \(U^c\) is onto.
On an exchanged pair, identified using \(c\), a fixed principal
unit has the form \((t,t)\) and is the norm of \((1,t)\).
On a fixed factor let \(O/O_0\) be the unramified quadratic
extension, with involution \(c\).
For \(j\geq1\),
\[
 N(1+2^j a)
   \equiv1+2^j(a+c(a))\pmod{2^{j+1}}.
\]
The residue trace is surjective.  In fact on the quadratic
residue extension \(k/k_0\), the map
\(a\mapsto a+a^{|k_0|}\) has kernel exactly \(k_0\), so its
image has \(|k_0|\) elements and is all of \(k_0\).
Starting with \(1\), correct a desired principal-unit norm
successively modulo \(4,8,\ldots\) using this trace.
The convergent product of corrections lies in \(1+2O\) and
has the desired norm.  This proves the claim in all factors.
In particular every rational \(t\in\mathbb Z_2^\times\)
has a lift \(v\in U\) with \(v\,c(v)=t\).

\medskip
\textbf{The map and its precise integral surjectivity.}
Such a lift satisfies
\[
 (s(v)/v)c(s(v)/v)=s(v\,c(v))/(v\,c(v))=1,
\]
so its quotient belongs to \(T\).
If \(v'\) is another lift of the same \(t\), then \(v'/v\in T\),
and the two quotients differ by an element of \(P\).
Multiplication of norm lifts proves that the map is a homomorphism.
Multiplying \(t\) by a rational square \(w^2\), with
\(w\in\mathbb Z_2^\times\), allows the lift \(vw\);
this leaves \(s(v)/v\) unchanged.
The displayed map is therefore well-defined on square classes.

We supply the cyclic Hilbert--90 step over the full Galois algebra,
including the normalization into principal units.
For a cyclic field extension with generator \(\sigma\), a
norm-one element \(z\) is of the form \(\sigma(v)/v\).
To see the field step directly, apply the usual twisted sum
of the distinct embeddings to \(z^{-1}\):
if \(n\) is the degree and
\[
 a_0=1,\qquad a_j=z^{-1}\sigma(z^{-1})\cdots\sigma^{j-1}(z^{-1}),
 \qquad A(x)=\sum_{j=0}^{n-1}a_j\sigma^j(x),
\]
then \(\sigma(A(x))=zA(x)\).
The operator \(A\) is nonzero by linear independence of distinct
field embeddings.  That independence follows by taking a
nonzero linear relation with the fewest terms, evaluating it on
a product, and subtracting an appropriate scalar multiple of the
original relation; two distinct embeddings give a shorter relation.
Choose \(x\) with \(A(x)\neq0\), and set \(v=A(x)\).

For the Galois algebra \(K_p\otimes\mathbb Q_2\), identify the
factors cyclically so that
\[
 s(v_0,\ldots,v_{m-1})
       =(v_1,\ldots,v_{m-1},\phi(v_0)),
\]
where \(\phi\) generates the degree-\(d\) local Galois group.
The equation \(s(v)=zv\) successively determines \(v_1,\ldots,v_{m-1}\)
from \(v_0\); its final equation is
\[
 \phi(v_0)=\left(\prod_{i=0}^{m-1}z_i\right)v_0.
\]
The local norm of the displayed product is the full Galois-algebra
norm of \(z\), so the field step solves the final equation whenever
that norm is one.

Now let \(z\in T\).  Its full norm is one, since
\[
 1+s+\cdots+s^{2h-1}=(1+s+\cdots+s^{h-1})(1+c)
\]
as operators on units.  Thus \(z=s(v)/v\) for an invertible
element \(v\) of the Galois algebra.
The components of its valuation vector are equal: \(z\) is a unit
and \(s\) acts transitively on the unramified factors.
Dividing \(v\) by one rational power of the fixed uniformizer \(2\)
makes every component a unit without changing its quotient.
Since \(z\equiv1\pmod2\), the residue of this unit \(v\) is fixed
by \(s\).  The invariant residue algebra is \(\mathbb F_2\),
whose only invertible element is one.
Consequently \(v\in U\).
Finally
\[
 s(v\,c(v))=z\,c(z)\,v\,c(v)=v\,c(v),
\]
so \(v\,c(v)=t\) for a rational two-adic unit \(t\).
This proves the surjectivity of \(\Delta_s\) with the specified
integral domain for its lifts.

If the class of \(s(v)/v\) is trivial, choose \(u\in T\)
with \(s(v)/v=s(u)/u\).
Then \(v/u\) is \(s\)-fixed and hence a rational unit \(w\).
Its norm equation gives \(t=v\,c(v)=w^2\).
This proves injectivity.

The group \(P\) is closed, since it is the continuous image of
the compact group \(T\).
The rational unit-square subgroup is \(1+8\mathbb Z_2\).
One inclusion follows by squaring \(1+2x\).
For the other, solve \(y+2y^2=b\) in \(\mathbb Z_2\):
each solution modulo \(2^j\) has a unique correction modulo
\(2^{j+1}\), because the linear correction coefficient is odd.
Then \((1+4y)^2=1+8b\).
Hence the domain of \(\Delta_s\) is the finite discrete group
of the four odd residue classes modulo eight, and the bijection
just proved is a topological isomorphism.
Each of its nonidentity elements has order two, giving
\(T/P\simeq C_2^2\).
The fixed subgroup of \(T\) consists of the rational units \(t\)
with \(t^2=1\).  Over \(\mathbb Z_2\) these are exactly \(1,-1\).

\medskip
\textbf{All torsion and both ranks.}
On \(1+4\mathcal O\), logarithm and exponential are inverse
equivariant isomorphisms with \(4\mathcal O\).
Their usual series converge integrally, since the valuations of
the terms are bounded below by \(2n-v_2(n)\) and
\(2n-v_2(n!)\), respectively.
For \(u\in U\), its square lies in \(1+4\mathcal O\).
Define the extended logarithm by
\[
 \mathcal L(u)=\tfrac12\log(u^2)
               \quad\text{in }\mathcal O\otimes\mathbb Q_2.
\]
It is a continuous equivariant homomorphism; on \(1+4\mathcal O\)
it is the ordinary logarithm.
Its kernel is exactly \(u^2=1\), namely the independent componentwise
signs.  It follows also that these are precisely the torsion elements
of \(U\): a finite-order element has zero logarithm, and every
element of the kernel has order at most two.

In \(T\), the norm condition identifies the two signs in an
exchanged factor pair and leaves one independent sign on each
fixed factor.  Thus
\(\operatorname{Tor}(T)\simeq C_2^e\).
The action of \(s\) cycles these \(e\) factor orbits.
On their sign module \(\mathbb F_2^e\), the kernel of \(s-1\)
is the one-dimensional constant subspace, and its image is the
sum-zero subspace, of dimension \(e-1\).

There is no other torsion in \(P\).  Indeed, suppose
\((s-1)u\in\operatorname{Tor}(P)\), with \(u\in T\).
Then
\[
 (s-1)\mathcal L(u)=0,\qquad (1+c)\mathcal L(u)=0.
\]
The first equality makes \(\mathcal L(u)\) rational, and the
second then gives \(2\mathcal L(u)=0\) in characteristic zero.
Thus \(\mathcal L(u)=0\) and \(u\in\operatorname{Tor}(T)\).
This proves the asserted exact equality and the order of
\(\operatorname{Tor}(P)\).

Finally,
\[
 \log\bigl(T\cap(1+4\mathcal O)\bigr)
          =4\mathcal O^-,
 \qquad \mathcal O^-=\{x:c(x)=-x\}.
\]
The elements \(\zeta_p^{g^k}\), \(0\leq k<2h\), are an integral
basis: replace \(1\) in the ordinary power basis by
\(\zeta_p^{p-1}=-1-\zeta_p-\cdots-\zeta_p^{p-2}\),
a basis change of determinant \(-1\), and then permute the elements.
Conjugation pairs the basis positions \(k,k+h\).
The \(h\) differences
\(\zeta_p^{g^k}-\zeta_p^{-g^k}\), \(0\leq k<h\),
form an integral basis of \(\mathcal O^-\).
The open logarithmic subgroup therefore has rank \(h\), giving
\(\operatorname{rank}_{\mathbb Z_2}T=h\).
Since \(P\) has index four in \(T\), it has the same rank.

\medskip
\textbf{The two square-class characters in their specified order.}
The functions
\[
 a(t)=\frac{t^2-1}{8}\pmod2,\qquad
 b(t)=\frac{t-1}{2}\pmod2
\]
are multiplicative-unit characters with additive values.
For example the cross term in
\(((tu)^2-1)/8\) is
\((t^2-1)(u^2-1)/8\), which is even; the cross term in
\((tu-1)/2\) is \((t-1)(u-1)/2\), also even.
Both depend only on \(t\bmod8\), and their table is
\[
 \begin{array}{c|rrrr}
  t\bmod8&1&3&5&7\\ \hline
  a(t)&0&1&1&0\\
  b(t)&0&1&0&1
 \end{array}.
\]
They are independent, and their common kernel is the square subgroup.
They therefore give a basis of the character group of \(T/P\)
through \(\Delta_s\).
It remains to check that this basis is the specified cover basis,
not merely an arbitrary pair of independent characters.

For even \(d=2f\), the canonical local construction uses the full
norm-one group
\[
 T_f^{\rm full}=\{z\in O^\times:z\,\sigma^f(z)=1\}
\]
of the unramified degree-\(2f\) factor.
Its characters \(\alpha_f,\beta_f\) are normalized by
\[
 \alpha_f(\sigma(v)/v)=a(t),\qquad
 \beta_f(\sigma(v)/v)=b(t),
 \qquad v\,\sigma^f(v)=t\in\mathbb Z_2^\times.
\]
They are invariant under arithmetic Frobenius \(\sigma\).
The characters of the full normalizer kernel are
\begin{equation}
 \chi_a((z_i))=\sum_{i=0}^{m-1}\alpha_f(z_i),\qquad
 \chi_b((z_i))=\sum_{i=0}^{m-1}\beta_f(z_i).
                                                               \label{eq:c6cm-signs-self-paired}
\end{equation}
Choose cyclic identifications of the factors for \(s\).
The last transition is \(\sigma^k\), with \((k,d)=1\),
because \(s^m\) generates the decomposition group.
In particular \(k\) is odd.
Choose a principal-unit norm lift of \(t\) in one factor and
use the same lift in each identified factor.
In \(s(v)/v\) every transition is then one except the last,
which is \(\sigma^k(v)/v\).
Writing it as the product of \(k\) successive Frobenius transforms
of \(\sigma(v)/v\), or using the inverse formula for a negative
representative of \(k\), shows that \eqref{eq:c6cm-signs-self-paired} takes the values
\[
 k\,a(t)=a(t),\qquad k\,b(t)=b(t).
\]
The scalar transition orientation has no effect on these
\(\mathbb F_2\)-valued characters.

For odd \(d\), the construction uses \(e=m/2\) paired factors.
After identifying the second leg of each pair using \(c\),
a norm-one element is \((z_i,z_i^{-1})_i\), with \(z_i\in O^\times\).
The specified formulas are
\begin{equation}
 \chi_a((z_i))=\sum_i a(N_{O/\mathbb Z_2}z_i),\qquad
 \chi_b((z_i))=\sum_i b(N_{O/\mathbb Z_2}z_i).                  \label{eq:c6cm-signs-paired}
\end{equation}
These characters are invariant under Frobenius, permutation of
pairs, and inversion.
The action of \(s\) cycles the pairs; its last transition swaps
the legs with a Frobenius twist.
Indeed, \(g^e\) generates the subgroup
\(\langle2,-1\rangle\) of order \(2d\), so it is
\(-2^k\) for some \(k\).
Use the principal-unit norm lift \((1,t)\) on every pair.
All intermediate quotients are one, and the last has torus
parameter \(t\) or \(t^{-1}\), because Frobenius fixes rational units.
Its local norm is \(t^{\pm d}\).
Since \(d\) is odd, \eqref{eq:c6cm-signs-paired} again takes exactly the values \(a(t),b(t)\).

In both cases the characters are \(s\)-invariant and hence kill
\((s-1)T\).  Their evaluation on every class \(\Delta_s([t])\)
proves that their restrictions to \(T/P\) are exactly
\begin{equation}
 \chi_a|_{T/P}=a\circ\Delta_s^{-1},\qquad
 \chi_b|_{T/P}=b\circ\Delta_s^{-1}.                            \label{eq:c6cm-signs-identification}
\end{equation}

\medskip
\textbf{The actual pullbacks and the normalized subgroup.}
On \(M\), the established representation centralizes the deck
operator and has similitude one.  Its rank-one scalar therefore
belongs to the full norm-one unit group of \(\mathcal O\).
Every unramified unit group is the direct product of its odd-order
Teichmuller units and its principal units.
The decomposition commutes with \(s\) and \(c\); taking its
principal part therefore places \(h_p(M)\), in particular \(h_p(N)\),
in \(T\).
Every homomorphism from the odd-order component to \(\mathbb F_2\)
is zero.  Removing that component does not change either
normalizer character.
The established actual definitions thus give
\[
 \chi_a(h_p(g))=\nu_p(g),\qquad
 \chi_b(h_p(g))=\widetilde\psi_p(g)
                  =\frac{\rho_{p,2}(g)}2\bmod2=\psi_p(g)
 \quad(g\in N).
\]
The division by two is integral by the companion theorem. All maps here are continuous, and the use of the actual scalar
preserves the specified character normalization.
This proves both requested pullback identities.

Let \(r\in R_{\rm quad}\).  Since \(r\in D\), every rational
Kummer coordinate is zero, and hence \(\psi_p(r)=0\).
For \(p\geq5\), the defining intersection gives \(\nu_p(r)=0\).
For \(p=3\), use the already established cubic identity instead:
\[
 \nu_3(r)=\tau(r)+\psi_3(r)=0.
\]
Here \(\mathfrak t_2(r)=1\) by definition, so
\(\tau(r)=\tau_{\mathcal U}(1)=0\).
Thus both independent characters in \eqref{eq:c6cm-signs-identification} vanish on \(h_p(r)\)
for every odd \(p\).
Their common kernel is \(P\), proving
\[
                         h_p(R_{\rm quad})\subseteq P.
\]
This last deduction used only the literal intersection defining
\(R_{\rm quad}\), the vanishing of the Kummer coordinates on \(D\),
and the established component identities.
It used no arithmetic surjectivity for \(R_D\), no simultaneous
normalization conclusion, and no product decomposition involving
\(R_{\rm quad}\).
\end{proof}

\medskip
\noindent\textbf{Comparison and diagnostic scope.}
The original proof contains all the principal methods above.
The proof given here expands the cyclic Galois-algebra Hilbert--90
argument, the normalization of its solution into \(U\), the full
torsion calculation, and the two actual character identifications.
The source section assumes \(p\geq5\); the indexed statement says
every odd prime.  The final \(p=3\) step above supplies the explicit cubic comparison needed at that enlarged indexed scope.
It is not a new proof of that cubic component.

An exact finite program checks \(\Delta_s\) in the
actual cyclotomic coefficient rings modulo eight for \(p=3,7\),
including all norm lifts and both factor types.
For \(p=7\), it also verifies the specified paired-factor norm
characters after an exact integral factorization modulo eight.
Actual factor-orbit sign modules are checked at \(p=3,7,17,31\).
The adverse checks show that killing just one of the two characters
does not imply membership in \(P\).
These computations establish no actual GT-image statement;
the pullbacks and the final subgroup inclusion are proved above
from the results named above.

\paragraph{Method and classical  input.} The complete argument follows the arithmetic-quotient method \cite[Proposition~32.3]{C5AArithmeticQuotient2026}, with the integral normalizations and the indexed \(p=3\) case made explicit. The cyclic Hilbert--90 step is
the classical theorem accessed in
\cite[II, Proposition 1.22 and Corollary 1.23, p.~67]{MilneCFT};
its Galois-algebra and principal-unit forms are proved here.
The compact-cover, normalizer and companion results are credited at their earlier proofs.
\space
\section{The actual dyadic inertia of the cyclotomic Jacobian}
\label{sec:cm-reflex-inertia}

We now identify the full inertia image on the actual Jacobian Tate
module. The CM reciprocity theorem initially supplies a quasi-isogeny
factor. Good reduction at two makes this same factor trivial on an
auxiliary odd Tate module, and faithfulness then removes it entirely.
The argument follows the proof of \cite[Lemma~32.4]{C5AArithmeticQuotient2026}, with the curve model, integral scalar action, and both local-reciprocity directions made explicit.

\paragraph{Definitions and action convention.}
Fix a prime \(p\geq5\), put \(h=(p-1)/2\), and write
\[
 K=\mathbb Q(\zeta_p),\qquad
 \Gamma=\operatorname{Gal}(K/\mathbb Q)
       \simeq(\mathbb Z/p\mathbb Z)^\times,\qquad
 [a](\zeta_p)=\zeta_p^a.
\]
Let \(C\) be the smooth projective curve with affine equation
\[
 t^2-t=w^p,
\]
and let \(J=\operatorname{Jac}(C)\).
The curve and its Jacobian are defined over \(\mathbb Q\).
The deck automorphism is
\(\delta(w,t)=(\zeta_p w,t)\).
Its action on \(J\) will be the covariant action
\(\delta_*\), sending a divisor class \([D]\) to \([\delta D]\).
Equivalently, on \(\operatorname{Pic}^0(C)\) this is
\((\delta^{-1})^*\).
For the Abel--Jacobi map based at the unique point at infinity,
\[
 \delta_*\circ\operatorname{AJ}
       =\operatorname{AJ}\circ\delta.
\]
This specifies which embedding \(K\hookrightarrow\operatorname{End}^0(J)\)
is meant: \(\zeta_p\) acts by \(\delta_*\).

Put
\[
 \mathcal O=\mathbb Z[\zeta_p]\otimes_{\mathbb Z}\mathbb Z_2
       =\prod_{v\mid2}\mathcal O_{K_v},\qquad
 U=1+2\mathcal O,\qquad
 \Phi=\{[1],\ldots,[h]\}.
\]
For a finite idele \(s\) of \(K\), or for a unit in \(\mathcal O\),
define the multiplicative operator
\[
 \Phi^*(s)=\prod_{a=1}^{h}[a^{-1}](s).
\]
An automorphism of \(K\) acts here on the entire product of local
components, including the corresponding permutation of its places.
The map \(\iota_v\) inserts an element of \(K_v^\times\) in the
\(v\)-component of the finite ideles, with all other components equal
to one; the same notation denotes its \(2\)-adic component.
Choose a decomposition group above \(v\) and its inertia subgroup
\(I_v\subset G_K\).
The representation
\(\rho_{J,2}\) below is the actual action on \(T_2J\).

\begin{lemma}[Reflex norm and the entire dyadic inertia image]
\label{lem-aq-cm-reflex-inertia}
With the specified covariant deck action, \(J\) has primitive CM type
\(\Phi\), reflex field \(K\), and reflex norm \(\Phi^*\).
The Tate module \(T_2J\) is free of rank one over \(\mathcal O\).
The actual scalar inertia image is
\begin{equation}
\label{eq-aq-cm-exact-local-inertia}
 \rho_{J,2}(I_v)
     =\Phi^*\bigl(\iota_v\mathcal O_{K_v}^{\times}\bigr)
       \subset\mathcal O^\times
 \qquad(v\mid2).
\end{equation}
For every \(u\in U\), there is a finite product of elements from the
groups \(I_v\), \(v\mid2\), whose action on \(T_2J\) is \(\Phi^*(u)\).
\end{lemma}
\sourcecredit{The human inputs are the reflex-type and CM reciprocity
interfaces in \citet[Example~1.19, p.~14; Proposition~1.26, p.~17;
Theorem~9.10, p.~78]{MilneCM2020}; the local-unit and local/global
reciprocity interfaces in \citet[Chapter~I, \S\S1.8--1.11,
pp.~22--24; Chapter~V, Proposition~5.2, pp.~177--178]{MilneCFT};
and the Abel--Jacobi and relative-Jacobian interfaces in
\citet[Proposition~2.2, pp.~6--7; Theorem~8.1 and its continuation,
pp.~27--28]{C6AMilneJV2021}. The last interface is Grothendieck's
relative Picard construction, stated and sketched at the cited
locator. On p.~28 of the same notes, two printed statements that are not used here need a change: the universal property stated at the end of
Example~8.2 needs a commutative target group (the regular map \(t\mapsto\left(\begin{smallmatrix}1&t\\t&1+t^2\end{smallmatrix}\right)\)
from \(\mathbb A^1\) to \(\mathrm{SL}_2\) takes values that do not commute, so it does not factor through a commutative group), and
the Grassmann functor defined after it needs \(f^*E=\mathcal O_T\otimes_{f^{-1}\mathcal O_S}f^{-1}E\) in place of
\(\mathcal O_T\otimes_kE\). The explicit curve calculation and elimination of the
reciprocity quasi-isogeny are proved below.}

\begin{proof}
\label{lem:cm-reflex-inertia-proof}
\leavevmode
\paragraph{1. The curve, its differentials, and the actual CM action.}
Over a field of characteristic zero, set \(y=2t-1\).
The equation becomes
\[
 y^2=1+4w^p.
\]
The polynomial on the right is squarefree: a common zero with its
derivative \(4p w^{p-1}\) would have \(w=0\), which is not a zero
of \(1+4w^p\).
The degree-two map to the \(w\)-line is branched at its \(p\) simple
finite roots and at infinity.  The Riemann--Hurwitz formula gives
\[
 2g(C)-2=2(-2)+(p+1)=p-3,\qquad g(C)=h.
\]
The point at infinity is unique and is fixed by \(\delta\).

For \(1\leq j\leq h\), put
\[
 \omega_j=\frac{w^{j-1}\,dw}{2t-1}
          =\frac{w^{j-1}\,dw}{y}.
\]
These differentials are regular at every finite point.  At a simple
branch point, \(y\) is a uniformizer and \(dw/y\) is regular; elsewhere
the assertion follows directly from the equation.
At infinity one has
\[
 \operatorname{ord}_{\infty}(w)=-2,\qquad
 \operatorname{ord}_{\infty}(y)=-p,\qquad
 \operatorname{ord}_{\infty}(dw)=-3,
\]
and hence
\[
 \operatorname{ord}_{\infty}(\omega_j)
       =p-2j-1=2(h-j)\geq0.
\]
Their distinct powers of \(w\) make them linearly independent.
There are \(h=g(C)\) of them, so they form a basis.
The deck action gives the exact eigenvalues
\[
 \delta^*\omega_j=\zeta_p^j\omega_j.
\]

The Abel--Jacobi pullback identifies regular differentials on \(J\)
with regular differentials on \(C\); the precise interface is \citet[Proposition~2.2, pp.~6--7]{C6AMilneJV2021}.
The displayed covariance identity therefore gives the same
eigenvalues for \(\delta_*^*\) on \(H^0(J,\Omega^1_J)\).
The operator \(1+\delta_*+\cdots+\delta_*^{p-1}\) has zero
differential.  A homomorphism of complex abelian varieties with zero
differential is zero: its analytic lift to the universal covering
vector spaces is the zero linear map.
Thus the cyclotomic polynomial \(\Phi_p(X)\) annihilates \(\delta_*\).
Since \(\Phi_p\) is irreducible over \(\mathbb Q\) and the displayed
eigenvalues are nontrivial \(p\)-th roots of unity, the induced map
\[
 \mathbb Z[\zeta_p]\longrightarrow\operatorname{End}_K(J),
       \qquad \zeta_p\longmapsto\delta_*,
\]
is injective.
The endomorphism is defined over \(K\) because the deck
automorphism is defined over \(K\).
Its field of fractions has degree
\([K:\mathbb Q]=p-1=2\dim J\), so this is CM by \(K\), with type
\(\Phi=\{[1],\ldots,[h]\}\).
The set contains exactly one embedding from each complex-conjugate
pair \(\{[a],[-a]\}\), as a CM type requires.

The convention is material.  If the Jacobian endomorphism assigned
to \(\zeta_p\) were the Picard pullback \(\delta^*\), instead of the
covariant action \(\delta_*\), its type would be the conjugate type.
The present convention agrees with the deck action on compact
homology used in the standing cyclic-cover convention.

\paragraph{2. Primitivity, the reflex field, and the inverse embeddings.}
Suppose multiplication by \(b\in(\mathbb Z/p\mathbb Z)^\times\)
preserves the set \(\{1,\ldots,h\}\).
Taking its sum in \(\mathbb F_p\) yields
\[
 b\,\frac{h(h+1)}2=\frac{h(h+1)}2,\qquad
 \frac{h(h+1)}2=\frac{p^2-1}{8}\equiv-\frac18\pmod p.
\]
The sum is nonzero, so \(b=1\).
Thus the stabilizer of the CM type in \(\Gamma\) is trivial.
If the type were induced from a proper CM subfield \(F\subsetneq K\),
then \(\operatorname{Gal}(K/F)\), a nontrivial subgroup of the
abelian group \(\Gamma\), would preserve it.
This contradiction proves primitivity.

For a Galois CM field, the reflex field is the fixed field of the
stabilizer of the type, and its reflex type is obtained by taking
inverse embeddings and descending to that fixed field.
\citet[Example~1.19, p.~14; Proposition~1.26, p.~17]{MilneCM2020} gives this description and the corresponding norm.
Here the stabilizer is trivial, so the reflex field is \(K\) itself
and no descent or repeated embeddings occur.
Consequently the reflex norm, both on elements and on finite ideles,
is exactly
\[
 N_\Phi(s)=\prod_{a=1}^{h}[a^{-1}](s)=\Phi^*(s).
\]
In particular, an idele supported at a place over \(2\) has reflex
norm supported only at places over \(2\).  Its component at every
rational coefficient prime \(\ell\ne2\) is one.

\paragraph{3. Integral rank one and the scalar meaning of the image.}
The order \(\mathbb Z[\zeta_p]\) is finite étale at \(2\):
\(X^p-1\) is squarefree
modulo \(2\), and its factor \(X-1\) is relatively prime to
\(\Phi_p(X)\), since \(\Phi_p(1)=p\) is odd.
Therefore
\[
 \mathcal O=\prod_{v\mid2}\mathcal O_{K_v}
\]
is a product of the rings of integers in unramified extensions of
\(\mathbb Q_2\), each a discrete valuation ring.
In particular this local order is already the full integral
closure of \(\mathbb Z_2\) in \(K\otimes_{\mathbb Q}\mathbb Q_2\).
For a CM abelian variety, the rational Tate module is free of
rank one over the corresponding CM algebra; see \citet[Proposition~7.3, p.~53]{MilneCM2020}.
Each local summand of \(T_2J\) is a finitely generated torsion-free
module over its discrete valuation ring and has rational rank one.
It is therefore free of rank one, proving the integral assertion.
This is also the situation covered by the order-conductor
qualification in \citet[Remark~7.6, p.~53]{MilneCM2020}, because the order here
is maximal at \(2\).

Every element of \(G_K\) commutes with the displayed CM
endomorphisms, all of which are defined over \(K\).
On a free rank-one \(\mathcal O\)-module, its invertible
\(\mathcal O\)-linear action is multiplication by a unique element
of \(\mathcal O^\times\).
Thus \(\rho_{J,2}|_{G_K}\) is an actual scalar character.
Changing an \(\mathcal O\)-basis does not change this scalar.
This establishes the ambient group in the asserted equality
before applying any reciprocity formula.

\paragraph{4. A smooth projective model and Jacobian good reduction.}
Over \(R=\mathbb Z_2\), glue the two schemes
\[
 \begin{split}
 \mathscr C_0
    &=\operatorname{Spec}R[w,t]/(t^2-t-w^{2h+1}),\\
 \mathscr C_\infty
    &=\operatorname{Spec}R[u,v]/(v^2-u^{h+1}v-u)
 \end{split}
\]
by
\[
 u=w^{-1},\qquad v=t u^{h+1}
\]
on the open subsets where \(w\), respectively \(u\), is invertible.
Indeed, multiplying \(t^2-t=w^{2h+1}\) by \(u^{2h+2}\)
gives \(v^2-u^{h+1}v=u\), and the reverse substitution is defined
on the same overlap.
Each algebra is monic quadratic over the corresponding coordinate
ring of \(\mathbb P^1_R\), with bases \(\{1,t\}\) and \(\{1,v\}\).
Hence the glued map
\(\mathscr C\longrightarrow\mathbb P^1_R\) is finite locally free
of rank two.
It follows that \(\mathscr C\) is projective and flat over \(R\).
The second chart contains the section \(u=v=0\).

In the special fiber of the first chart the derivative with respect
to \(t\) is \(-1\), so this chart is smooth.
For the second chart, with
\[
 f(u,v)=v^2-u^{h+1}v-u,
\]
one has in characteristic two
\[
 f_v=-u^{h+1},\qquad
 f_u=-(h+1)u^h v-1.
\]
If \(f_v=0\), then \(u=0\); since \(h\geq1\), this gives
\(f_u=-1\).
The two partial derivatives therefore never vanish simultaneously.
The generic fiber is smooth as well.  In the first chart,
simultaneous vanishing of \(2t-1\) and \(-p w^{p-1}\)
would force \(t=1/2,w=0\), which does not satisfy the equation.
The only point of the second chart outside the overlap is
\(u=v=0\), where \(f_u=-1\).
Flatness and this fiberwise Jacobian calculation show that
\(\mathscr C\to\operatorname{Spec}R\) is smooth.

For completeness, its geometric fibers are integral.
In characteristic zero, \(1+4w^p\) has an odd pole order at
infinity and cannot be a square in an algebraic closure of the
constant field followed by adjoining \(w\).
In characteristic two, the Artin--Schreier polynomial
\(T^2-T-w^p\) cannot have a root \(r\in\overline{\mathbb F}_2(w)\).
If \(r\) had a finite pole, \(r^2-r\) would have a finite pole;
therefore \(r\) would be a polynomial.
If that polynomial were nonconstant of degree \(d\), the pole
order of \(r^2-r\) at infinity would be \(2d\), contradicting
the odd pole order \(p\) of \(w^p\).
A constant root is impossible as well.
The dense affine charts are consequently geometrically integral.
No component of a curve finite over \(\mathbb P^1\) can be
supported only over infinity, so both complete fibers are
geometrically integral.

The passage to \(J\) now uses the relative Jacobian, not an
assertion about formal CM characters.
\citet[Theorem~8.1, p.~27]{C6AMilneJV2021} applies
to a projective flat family of integral curves.
Its continuation on p.~28 states that formation of the Jacobian
commutes with base change and that a smooth such family has an
abelian Jacobian scheme.
All these hypotheses have just been checked.
Thus
\[
 \mathscr J=\operatorname{Pic}^0_{\mathscr C/R}
\]
is an abelian scheme with generic fiber \(J_{\mathbb Q_2}\).
In particular, \(J\) has good reduction over \(\mathbb Q_2\),
and after base change it has good reduction over every \(K_v\),
\(v\mid2\).
The proof of \citet[Corollary~12.3, p.~39]{C6AMilneJV2021} explicitly states this
curve-to-Jacobian good-reduction implication; the construction
in \S8 is the input used here.

Let \(\ell_0\) be any odd coefficient prime.
Good reduction gives
\[
 \rho_{J,\ell_0}(\sigma)=1
       \quad\text{for every }\sigma\in I_v.
\]
This is the prime-to-residue-characteristic conclusion of
\citet[Corollary~6.11 and following paragraph, p.~51; Proposition~6.10, p.~50]{MilneCM2020}.
Neither ordinarity nor a supersingularity classification is
required.

\paragraph{5. The local units that correspond to actual inertia.}
Write \(\operatorname{rec}\) for the reciprocity convention
that sends a local uniformizer to arithmetic Frobenius.
Following \citet[p.~76]{MilneCM2020}, put
\[
 \operatorname{art}_F(x)=\operatorname{rec}_F(x)^{-1}.
\]
The inverse is taken in the abelian Galois group.
Local class field theory identifies
\[
 \operatorname{art}_{K_v}(\mathcal O_{K_v}^{\times})
      =\operatorname{image}
          \bigl(I_v\longrightarrow G_{K_v}^{\mathrm{ab}}\bigr).
\]
This is equality with the inertia image in the abelianization
of the local Galois group.  It does not assert an isomorphism
from the full nonabelian group \(I_v\) to the unit group.
The exact unit-image statement follows from \citet[Chapter~I, \S\S1.8--1.11, pp.~22--24]{MilneCFT}.
The local/global compatibility in \citet[Chapter~V, Proposition~5.2, pp.~177--178]{MilneCFT} gives
\[
 \operatorname{art}_{K}(\iota_v a)
   =\text{the image of }\operatorname{art}_{K_v}(a)
       \text{ in }G_K^{\mathrm{ab}}
       \qquad(a\in\mathcal O_{K_v}^{\times}).
\]

There are therefore two useful, exact directions.
For every \(a\in\mathcal O_{K_v}^{\times}\), choose
\(\sigma_a\in I_v\) whose local abelian image is
\(\operatorname{art}_{K_v}(a)\).
Conversely, for every \(\sigma\in I_v\), choose such an \(a\)
representing its local abelian image.
In either direction, the resulting pair satisfies
\[
 \sigma|_{K^{\mathrm{ab}}}
       =\operatorname{art}_{K}(\iota_v a).
\]
This supplies the actual Galois element needed in the CM theorem;
the reflex norm alone would not supply this step.

\paragraph{6. Eliminating the quasi-isogeny on an auxiliary Tate module.}
Fix one of the pairs \((\sigma,a)\) just obtained and set
\(s=\iota_v a\).
Work over the chosen algebraic closure \(\overline{\mathbb Q}\),
with its fixed embedding into \(\mathbb C\) used to describe the
CM type.
The reflex field is \(K\), which \(\sigma\) fixes, and
\(\operatorname{art}_{K}(s)=\sigma|_{K^{\mathrm{ab}}}\).
\citet[Theorem~9.10, p.~78]{MilneCM2020}
therefore gives a \(K\)-linear quasi-isogeny
\[
 \alpha:J\longrightarrow{}^\sigma J
\]
such that, on the full finite rational Tate realization,
\[
 \alpha\circ N_\Phi(s)=\sigma.
\]
Here \(K\)-linearity means compatibility with the CM action.
The theorem does not assert that \(\alpha\) is the identity,
and does not assert that \(\alpha\) has finite order.

Because \(J\) is defined over \(\mathbb Q\), there is a canonical
identification \({}^\sigma J=J\).
Because the CM endomorphisms are defined over \(K\) and
\(\sigma\) fixes \(K\), the conjugate CM action identifies with
the original one.
Thus \(\alpha\) is a rational endomorphism of
\(J_{\overline{\mathbb Q}}\).

Now take its realization at one odd coefficient prime
\(\ell_0\), for example \(\ell_0=3\).
The preceding good-reduction calculation gives
\(\rho_{J,\ell_0}(\sigma)=1\).
The idele \(s\) is supported above \(2\), and every embedding
in the reflex norm preserves the underlying rational prime,
so \(N_\Phi(s)_{\ell_0}=1\).
Consequently the very same quasi-isogeny in the CM theorem
satisfies
\[
 V_{\ell_0}(\alpha)\cdot1
     =\rho_{J,\ell_0}(\sigma)=1.
\]
The action of rational endomorphisms on the rational Tate
module is faithful; \citet[p.~52]{MilneCM2020} states this faithful-realization interface.
Applying this injectivity to \(\alpha-1\) yields
\[
 \alpha=1.
\]
Only faithfulness is being used here, not a surjectivity
statement about all Galois-equivariant Tate-module maps.
No assumption that every possible endomorphism is defined
over \(K\) is needed for this implication.

Returning to the coefficient prime \(2\) in the same adelic
identity gives
\[
 \rho_{J,2}(\sigma)
      =N_\Phi(\iota_v a)_2
      =\Phi^*(\iota_v a).
\]
The right side is a unit of \(\mathcal O\), and the left side
preserves \(T_2J\).
Thus this is an equality of integral scalar actions, not only
an equality after tensoring with \(\mathbb Q_2\).
This argument removes the entire possible quasi-isogeny
correction, including any finite-order part.

\paragraph{7. Both inclusions and the finite product assertion.}
For any \(\sigma\in I_v\), the converse direction in Step~5
provides a unit \(a\), and Step~6 gives
\(\rho_{J,2}(\sigma)=\Phi^*(\iota_v a)\).
This proves
\[
 \rho_{J,2}(I_v)
       \subseteq\Phi^*(\iota_v\mathcal O_{K_v}^{\times}).
\]
For any unit \(a\), the forward direction in Step~5 supplies an
actual \(\sigma_a\in I_v\), and Step~6 gives the same equality.
This proves the reverse inclusion and hence the asserted exact
local image.
The proof uses the full local unit group.
It does not discard the odd residue-field units or the finite
signs in the principal-unit group.

Finally let \(u=(u_v)_{v\mid2}\in U\).
There are finitely many places of \(K\) above \(2\), and
\[
 u=\prod_{v\mid2}\iota_v u_v.
\]
For each factor choose \(\sigma_v\in I_v\) as above.
All these elements lie in \(G_K\); their Tate actions lie in
the commutative group \(\mathcal O^\times\), even though the
elements \(\sigma_v\) themselves need not commute.
Their finite product consequently satisfies
\[
 \rho_{J,2}\!\left(\prod_{v\mid2}\sigma_v\right)
   =\prod_{v\mid2}\Phi^*(\iota_v u_v)
   =\Phi^*(u).
\]
The automorphisms of \(K\) preserve \(2\mathcal O\), so this
value lies in \(U\).
Reversing the reciprocity convention replaces each chosen
unit parameter by its inverse; inversion preserves every
local unit group and gives exactly the same asserted images.
This proves the lemma.
\end{proof}

\paragraph{Reciprocity conventions at the point of use.}
The proof uses the reflex-field idele domain and the inverse-Artin
map in Theorem~9.10 exactly as stated. The following Remark~9.11(a) is read with the idele domain and the reciprocity convention of Theorem~9.10.
Changing the reciprocity convention in an elementwise formula
requires inverting the unit parameter. It leaves the full inertia
image in \eqref{eq-aq-cm-exact-local-inertia} unchanged.
\space
\section{Mixed inertia and simultaneous scalar isolation}
\label{sec:cm-mixed-inertia}

A double commutator isolates one cyclotomic Jacobian scalar while
annihilating the radical coordinates, every based primary action,
the corrected harmonic and cubic frames, and all invariant quadratic
characters. Its dyadic parameters realize the entire integral
reflex image, including the finite signs. We establish the actual
cover-to-Jacobian comparison before evaluating that scalar.

\subsection{Groups, scalars and the actual curve}

Use the fixed positive, based action of
\(G=\widehat{\mathrm{GT}}\) on
\(F=\pi_1^{\text{ét}}(X_{\overline{\mathbb Q}},
\overrightarrow{01})\), where
\(X=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\).
The actual arithmetic action has image \(H\subseteq G\).
Galois elements used below are taken in \(G_{\mathbb Q}\);
their images in \(H\) are denoted by the same letters.
Let \(\lambda\) be the cyclotomic multiplier and let \(\rho_r\)
be the positive-root Kummer cocycle of the rational prime \(r\).
Thus, on the arithmetic subgroup,
\[
 \rho_r(xy)=\rho_r(x)+\lambda(x)\rho_r(y)
       \quad\text{in }\widehat{\mathbb Z}(1).
\]
The chosen compatible roots identify the coefficient components
with \(\mathbb Z_\ell\); the action on the coefficient module is
multiplication by \(\lambda_\ell\).
Put
\[
 \begin{gathered}
 M=\ker\lambda,\qquad
 N=M\cap\ker\rho_2,\qquad
 D=M\cap\bigcap_{r\ {\rm prime}}\ker\rho_r,\\
 R_D=D\cap\ker\Phi_2,\qquad
 X_2=\operatorname{Hom}_{\rm cts}(N,\mathbb F_2)^G.
 \end{gathered}
\]
Here \(\Phi_\ell\) is the full based action on the free
pro-\(\ell\) group of \(X_{\overline{\mathbb Q}}\).
The commutator convention is \([x,y]=xyx^{-1}y^{-1}\).

Retain the complete corrected cubic and harmonic frames \(T,W\)
and the specified cubic defect \(d_{(3)}\).
Only the following subgroup definitions are needed:
\[
 \begin{split}
 V_D={}&D\cap\bigcap_\ell\ker\Phi_\ell
             \cap\ker d_{(3)}
             \cap\ker T_{\rm odd}\cap\ker W_{\rm odd},\\
 R_{\rm quad}={}&R_D\cap\ker\mathfrak t_2
        \cap\bigcap_{q\geq5}\ker\nu_q
        \cap\bigcap_{\substack{r<q\\r,q\ {\rm odd}}}\ker\xi_{r,q},\\
 V_{\rm quad}={}&V_D\cap R_{\rm quad}.
 \end{split}
\]
The odd frame projections have their established primary-order
meaning, and \(\mathfrak t_2=T_2|_{R_D}\).
The restrictions of \(\nu_q\) and \(\xi_{r,q}\) to \(N\)
are members of \(X_2\).
These definitions, including the distinction between the cubic
defect and the corrected frame, are those of
Sections~\ref{sec:quadratic-normalization} and
\ref{sec:integral-cm-coinvariants}.
The quotient and saturation conclusions of the quadratic
normalization theorem are not needed for this proof.

Fix \(p\geq5\), let \(h=(p-1)/2\), and choose a primitive
residue \(g\) modulo \(p\).
Set
\[
 \begin{gathered}
 K_p=\mathbb Q(\zeta_p),\qquad
 \mathcal O_p=\mathbb Z[\zeta_p]\otimes\mathbb Z_2,\qquad
 s(\zeta_p)=\zeta_p^g,\qquad c=s^h,\\
 U_p=1+2\mathcal O_p,\qquad
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad
 P_p=(s-1)T_p .
 \end{gathered}
\]
Operators act multiplicatively, so \((s-1)u=s(u)/u\).
For indices modulo \(2h\), let \(\varphi_k\) be one when
the least positive residue of \(g^{-k}\) is at most \(h\),
and zero otherwise.  The canonical integral operator is
\[
 Q_p(s)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})s^k,\qquad
 \Phi_p^*=\sum_{a=1}^h[a^{-1}].
\]
The established integral identity used at the end is
\[
                 (s-1)\Phi_p^*(U_p)=Q_pT_p.
\]
It is the full-unit identity of
Proposition~\ref{prop-aq-cm-integral-reflex}, including finite signs.

For any odd \(q\), let \(\varrho_{q,2}\) be the compact homology
representation of the cyclic cover with monodromies \((1,1,-2)\).
Lemma~\ref{lem:aq-cyclic-cover-similitudes} gives its free
rank-one \(\mathcal O_q\)-lattice and the exact identity
\[
 \varrho_{q,2}(x)\Delta_q\varrho_{q,2}(x)^{-1}
        =\Delta_q^{\lambda(x)\bmod q}.
\]
On \(M\), its action is scalar, and
\[
 h_q=\operatorname{pr}_{U_q}\circ\varrho_{q,2}|_M,
\]
where the projection removes the odd Teichmuller component
of each factor of \(\mathcal O_q^\times\).

The actual curve used for the \(p\)-coordinate is
\[
 C_p:\quad w^p=t(t-1),\qquad J_p=\operatorname{Jac}(C_p).
\]
The embedding of \(K_p\) in its endomorphisms is the covariant
Jacobian action of
\(\delta(w,t)=(\zeta_p w,t)\), as in
Lemma~\ref{lem-aq-cm-reflex-inertia}.
That lemma supplies actual inertia elements \(b(u)\in G_{K_p}\)
with
\[
 \rho_{J_p,2}(b(u))=\Phi_p^*(u)\qquad(u\in U_p),
\]
each \(b(u)\) being a finite product of inertia elements at
places of \(K_p\) above \(2\).
The comparison between this Jacobian action and the compact-cover
action is proved below on the actual curve.

\begin{proposition}[Mixed inertia and the full scalar]
\label{prop-aq-cm-mixed-inertia}
Choose \(a\in I_p\subseteq G_{\mathbb Q}\) with
\(\lambda(a)\bmod p=g\).
Let \(e_2\in\widehat{\mathbb Z}\) have component one in
\(\mathbb Z_2\) and zero in every \(\mathbb Z_\ell\) for
\(\ell\) odd.
For every \(b\in G_{K_p}\), define
\begin{equation}\label{eq-aq-cm-mixed-word}
       z=[a,b]^{e_2},\qquad w_p(b)=[a,z],
\end{equation}
where the power is taken in the closed procyclic subgroup
generated by \([a,b]\).
Then
\begin{equation}\label{eq-aq-cm-mixed-membership}
 \begin{gathered}
 w_p(b)\in V_{\rm quad}\cap H,\qquad
 \chi(w_p(b))=0\quad(\chi\in X_2),\\
 h_q(w_p(b))=1\quad(q\geq5,\ q\ne p).
 \end{gathered}
\end{equation}
Writing \(\alpha_b=\rho_{J_p,2}(b)\in\mathcal O_p^\times\),
the remaining scalar is exactly
\begin{equation}\label{eq-aq-cm-mixed-value}
             h_p(w_p(b))
                =(s-1)^2\operatorname{pr}_{U_p}(\alpha_b).
\end{equation}
For the dyadic family \(b=b(u)\) furnished by
Lemma~\ref{lem-aq-cm-reflex-inertia}, the set of these values
is exactly \(Q_pP_p\).  In particular every element of
\(Q_pP_p\) occurs with the asserted simultaneous vanishing
conditions.
\end{proposition}
\sourcecredit{The complete compact-cover representation, the based
unramifiedness identity \eqref{eq:c6jocm-based-unramified}, the signed
integral comparison in Proposition~\ref{prop:aq-cm-signed-path-comparison},
the arithmetic defect vanishing in Lemma~\ref{lem-aq-arithmetic-cubic-conditions},
and the integral operator identity in
Proposition~\ref{prop-aq-cm-integral-reflex} are used at their stated
scopes.  The based unramifiedness source is Hain--Matsumoto,
\S8.5, p.~151, with \(N=1\).  The additional geometric comparison below uses
SGA~1, IX, Theorem~6.1, original pp.~253--254, and XII,
Theorem~5.1 and Corollary~5.2, original pp.~332--337, together
with Milne, \emph{Jacobian Varieties}, Proposition~9.1,
pp.~30--31, Corollary~9.6, p.~32, and the period comparison
in Theorem~2.5, pp.~7--8
\cite{C5ASGA1,C6AMilneJV2021,C5AHainMatsumoto2003}.
The mixed-commutator statement and method are from \cite[Proposition~32.5]{C5AArithmeticQuotient2026}; the proof here expands the based-action, integral Tate and exact arithmetic-lift interfaces.} \begin{proof}\label{prop:cm-mixed-inertia-proof}\leavevmode\par \noindent\emph{1. The chosen inertia and its two-primary coordinates.}
The extension \(\mathbb Q_p(\zeta_p)/\mathbb Q_p\) is
totally ramified of degree \(p-1\).
Indeed, \(\Phi_p(X+1)\) is Eisenstein at \(p\).
Its inertia quotient is therefore
\((\mathbb Z/p\mathbb Z)^\times\), so an \(a\) with the
required residue multiplier exists.

For a prime \(\ell\ne p\), all \(\ell\)-power roots of unity
are unramified at \(p\): their defining root schemes are
finite étale over \(\mathbb Z_p\).
Consequently
\[
 \lambda_\ell(a)=1\quad(\ell\ne p).
\]
In particular \(a\) fixes \(K_q\) for every odd \(q\ne p\),
and it fixes \(\mathbb Q(i)\) and \(\mathbb Q(\sqrt{-3})\).
The latter two assertions use \(p\geq5\).
The extensions obtained by adjoining \(2^{1/2^n}\) and
\(\mu_{2^n}\) are also unramified at \(p\).
For example, on a root of \(X^{2^n}-2\) over
\(\mathbb Z_p\), both that root and the derivative
\(2^nX^{2^n-1}\) are units, so the root algebra is finite
étale.  Thus
\[
                 \lambda_2(a)=1,\qquad \rho_{2,2}(a)=0.
\]
No corresponding vanishing of every Kummer coordinate of
\(a\) is asserted or needed.

\medskip
\noindent\emph{2. The two commutators and every radical coordinate.}
The affine cocycle identity and
\(\rho_r(x^{-1})=-\lambda(x)^{-1}\rho_r(x)\)
give, with the stated commutator convention,
\[
 \rho_r([x,y])
     =(1-\lambda(y))\rho_r(x)
                    +(\lambda(x)-1)\rho_r(y).
\]
The multiplier has abelian target, so
\(\lambda([a,b])=1\).
Its coefficient-two Kummer coordinate at \(r=2\) vanishes:
\[
 \rho_{2,2}([a,b])
    =(1-\lambda_2(b))\rho_{2,2}(a)
          +(\lambda_2(a)-1)\rho_{2,2}(b)=0.
\]

On \(M\), every \(\rho_r\) is a continuous homomorphism
to the additive coefficient group.
Therefore taking \(e_2\)-powers gives
\[
 \lambda(z)=1,\qquad
 \rho_r(z)=e_2\rho_r([a,b]).
\]
All odd coefficient components of every \(\rho_r(z)\)
vanish, and its coefficient-two component for \(r=2\)
vanishes as well.  Thus \(z\in N\cap H\).
Its closed procyclic subgroup is pro-two: the idempotent
\(e_2\) projects a procyclic profinite group to its
two-primary factor.

Applying the commutator formula a second time gives
\[
 \begin{split}
 \rho_r([a,z])
   &=(1-\lambda(z))\rho_r(a)
                    +(\lambda(a)-1)\rho_r(z)\\
   &=(\lambda(a)-1)\rho_r(z)=0 .
 \end{split}
\]
The last equality holds at coefficient two because
\(\lambda_2(a)=1\), and at every odd coefficient because
\(\rho_r(z)\) is supported at two.
This proves the assertion simultaneously for every rational
prime \(r\), including \(r=p\).
The multiplier of \([a,z]\) is again one, so
\[
                         w_p(b)\in D\cap H.
\]
The same calculation imposes no extra restriction on \(b\)
beyond \(b\in G_{K_p}\).

\medskip
\noindent\emph{3. Every full based primary action is trivial.}
The established based unramifiedness identity
\eqref{eq:c6jocm-based-unramified} gives
\(\Phi_2(a)=1\), since \(p\ne2\).
This is the automorphism of the based free pro-two group
itself, with the rational tangent \(\overrightarrow{01}\).
Hence
\[
                        \Phi_2([a,z])=1.
\]

Let \(\ell\) be odd.
The standard positive peripheral action induces
multiplication by \(\lambda_\ell\) on the abelianization
of the free pro-\(\ell\) group.
Since \(\lambda(z)=1\), the action of \(z\) on its
Frattini quotient is the identity.
We spell out the finite-group reason that its remaining
action must also be trivial.

For a finite \(\ell\)-group \(P\), write
\(\operatorname{Fr}(P)=P^\ell[P,P]\), and fix an ordered
basis of \(P/\operatorname{Fr}(P)\) of size \(d\).
Every tuple of lifts of that basis generates \(P\).
Indeed, a proper subgroup is contained in a maximal
subgroup, and every maximal subgroup of a finite
\(\ell\)-group has index \(\ell\) and contains
\(P^\ell[P,P]\).
The set of such lifting tuples has
\(|\operatorname{Fr}(P)|^d\) elements, an \(\ell\)-power.
The kernel of
\(\operatorname{Aut}(P)\to
\operatorname{Aut}(P/\operatorname{Fr}(P))\)
acts freely on this set, since an automorphism fixing
a generating tuple is the identity.
Its order therefore divides an \(\ell\)-power.

Take a finite characteristic quotient \(P\) of the free
pro-\(\ell\) group.  The action of \(z\) lies in this
\(\ell\)-group kernel, but also has two-power order,
because \(z\) belongs to a pro-two procyclic subgroup.
Thus its action on \(P\) is trivial.
Such characteristic quotients are cofinal: finite
generation makes the set of subgroups of any prescribed
finite index finite, and their intersections give
characteristic open subgroups.
They separate the free pro-\(\ell\) group, proving
\[
                       \Phi_\ell(z)=1\qquad(\ell\text{ odd}).
\]
It follows that \(\Phi_\ell([a,z])=1\) for every odd
\(\ell\) as well.
The full based primary actions, not merely their outer
or unipotent quotients, have now all been treated.

\medskip
\noindent\emph{4. The complete elliptic frames and the cubic defect.}
Consider the actual elliptic curves
\[
             E_4:y^2=x^3-x,\qquad E_3:y^2=x^3+1.
\]
Their CM endomorphisms are defined over
\(\mathbb Q(i)\), respectively \(\mathbb Q(\sqrt{-3})\).
The element \(a\) fixes both fields by Step~1, and
\(z\) fixes them because its full cyclotomic multiplier
is one.
At each coefficient prime, their actions therefore
commute in the respective commutative CM algebra.
One can check this on the rank-one rational CM Tate
module; the resulting equality also holds on its
integral lattice.
Consequently the actual Tate actions of \([a,z]\)
on both elliptic curves are the identity at every
coefficient prime, including two and three.

The complete signed integral comparison in
Proposition~\ref{prop:aq-cm-signed-path-comparison}
holds on the cyclotomic arithmetic subgroup:
\[
       W_\sigma=\varrho_4(\sigma),\qquad
       T_\sigma=\kappa(\sigma)\varrho_3(\sigma),
       \qquad
       \kappa(\sigma)=\frac{\sigma(3^{1/4})}{3^{1/4}}.
\]
We apply it to \(w_p(b)\), whose multiplier is one.
Step~2 gives \(\rho_3(w_p(b))=0\); the positive-root
Kummer definition therefore gives \(\kappa(w_p(b))=1\).
Thus
\[
               T(w_p(b))=1,\qquad W(w_p(b))=1
\]
on the full integral adelic frames.
This uses the already established signed comparison,
so no coefficient-two sign or scalar root of unity
is left unspecified.
The commutation argument required \(a\) and \(z\)
to fix the two CM fields; it required no such extra
condition on \(b\).

Lemma~\ref{lem-aq-arithmetic-cubic-conditions}
gives \(d_{(3)}(w_p(b))=1\), because \(w_p(b)\in D\cap H\).
Its precise content is that the specified cube-class
defect is the simultaneous kernel of the established
coefficient characters, whose arithmetic values are
\(-r\rho_r\); all these values vanish here.
We have now checked every defining condition of \(V_D\).

\medskip
\noindent\emph{5. All invariant quadratic characters and the other coordinates.}
The subgroup \(N\) is \(G\)-normal, and \(z\in N\).
For any \(\chi\in X_2\), invariance and additivity give
\[
 \chi([a,z])
      =\chi(aza^{-1})-\chi(z)=\chi(z)-\chi(z)=0.
\]
In particular every defining \(\nu_q\) and every
odd-pair character \(\xi_{r,q}\) vanishes.
The coefficient-two corrected cubic frame
\(\mathfrak t_2\) is already one by Step~4, and
\(w_p(b)\in R_D\) by Steps~2--3.
The literal definition of \(R_{\rm quad}\) therefore
places \(w_p(b)\) in \(R_{\rm quad}\).
Together with Step~4 this proves
\[
               w_p(b)\in V_{\rm quad}\cap H
\]
and the assertion for every \(\chi\in X_2\).

Fix an odd \(q\geq5\) with \(q\ne p\).
Step~1 gives \(\lambda(a)\bmod q=1\), and
\(\lambda(z)=1\) gives the same for \(z\). The compact-cover representation therefore
makes both \(\varrho_{q,2}(a)\) and
\(\varrho_{q,2}(z)\) commute with the deck generator.
The centralizer on a free rank-one
\(\mathcal O_q\)-module is \(\mathcal O_q\).
Their invertible actions are commuting units, so
\[
              \varrho_{q,2}([a,z])=1,\qquad
              h_q(w_p(b))=1.
\]
This proves the off-coordinate assertion for all
\(q\ne p\) at once without identifying those covers
with a different CM model.

\medskip
\noindent\emph{6. The actual compact-cover/Jacobian comparison.}
Let \(Y_p=C_p\setminus\{P_0,P_1,P_\infty\}\).
The map \(Y_p\to X\), given by \(t\), is finite étale
of degree \(p\).
It is geometrically connected: in
\(\overline{\mathbb Q}(t)\), the function \(t(t-1)\)
has valuation one at zero and is not a \(p\)-th power,
so \(W^p-t(t-1)\) is irreducible.
Its positive local monodromies are \(1,1,-2\).
Thus its geometric subgroup in \(F\) is
\[
 \mathscr K_p=\ker\bigl(F\longrightarrow\mathbb Z/p\mathbb Z\bigr),
        \qquad x\longmapsto1,\quad y\longmapsto1.
\] This is the subgroup used by the compact-cover representation. Let \(\mathscr R_p\) be the closed normal subgroup
generated by its peripheral filling loops.
An étale cover of \(Y_p\) extends uniquely by
normalization to a finite cover of \(C_p\).
That extension is étale precisely when its inertia
at the three omitted points is trivial.
Killing the peripheral filling loops therefore gives
\[
 \mathscr K_p/\mathscr R_p
       \simeq\pi_1^{\text{ét}}
                         (C_{p,\overline{\mathbb Q}}),
\]
up to the harmless choice of a geometric basepoint.
The identification uses SGA~1, XII, Theorem~5.1
and Corollary~5.2; the explicit subgroup and filling
calculation is already proved in
Lemma~\ref{lem:aq-cyclic-cover-similitudes}.

The Abel--Jacobi map based at the rational point
\(P_\infty\) identifies the abelian geometric
fundamental group of \(C_p\) with that of \(J_p\).
This is the general statement of Milne,
\emph{Jacobian Varieties}, Proposition~9.1,
pp.~30--31; Corollary~9.6, p.~32, gives its
integral cohomological form.
Its two-primary covariant version gives
\[
 L_p:=(\mathscr K_p/\mathscr R_p)^{\rm ab,(2)}
                      \xrightarrow{\ \sim\ }T_2J_p.
\]
To fix its covariance explicitly, pull back
\([2^n]:J_p\to J_p\) along the algebraic
Abel--Jacobi map.
Proposition~9.1 says that this pullback is connected.
In the period marking of Milne's Theorem~2.5,
pp.~7--8, its deck map is
\[
 H_1(C_p(\mathbb C),\mathbb Z)/2^n
       \ \longrightarrow\ J_p[2^n],\qquad
             \gamma\longmapsto\gamma/2^n.
\]
It is an isomorphism, and it is realized by this
actual algebraic pullback through the finite-cover
comparison.
For its deck translations,
\[
 \sigma\,\mathrm{trans}_T\,\sigma^{-1}
                   =\mathrm{trans}_{\sigma(T)}
                      \qquad(T\in J_p[2^n]).
\]
This proves the covariant Galois identification at
each integral level, rather than identifying it
only as an abstract module.
The multiplication maps between these covers give
the usual Tate transition maps.
Passing to their inverse limit proves the displayed
integral comparison; the same construction is
functorial for endomorphisms.

In particular its deck convention is fixed.
The positive lift of a loop about \(t=0\) ends at
\(\delta(w,t)=(\zeta_p w,t)\).
Transporting a loop in the covering subgroup along
this lift gives conjugation by \(x\); on abelianized
compact homology it is the covariant action
\(\delta_*\).
The Abel--Jacobi identity
\(\operatorname{AJ}\circ\delta
   =\delta_*\circ\operatorname{AJ}\)
then identifies the operator \(\Delta_p\) with
the same \(\zeta_p\)-endomorphism used in
Lemma~\ref{lem-aq-cm-reflex-inertia}.

We next compare the two arithmetic lifts.
Write
\(\Pi_X=\pi_1^{\text{ét}}
                (X,\overrightarrow{01})\).
The chosen rational tangential fiber functor gives
the standing section
\(s_X:G_{\mathbb Q}\to\Pi_X\), whose conjugation
action on \(F\) is the based arithmetic action.
The finite étale cover determines an open subgroup
\(\Pi_Y\subseteq\Pi_X\), with
\[
 \Pi_Y\cap F=\mathscr K_p,\qquad
                 \Pi_Y\longrightarrow G_{\mathbb Q}
                 \text{ surjective}.
\]
The surjectivity follows from geometric
connectedness and the arithmetic fundamental-group
exact sequence, SGA~1, IX, Theorem~6.1,
original pp.~253--254.
One may transport the fiber functors to ordinary
geometric points to apply that exact sequence;
conjugation changes nothing in the abelianization
used here.

For \(\sigma\in G_{\mathbb Q}\), choose
\(\tau_\sigma\in\Pi_Y\) above \(\sigma\).
Since \(\tau_\sigma\) and \(s_X(\sigma)\) have the
same image in \(G_{\mathbb Q}\), write
\[
                    \tau_\sigma=f_\sigma s_X(\sigma),
                    \qquad f_\sigma\in F.
\]
Conjugation by \(\tau_\sigma\) on the compact
abelian quotient of \(\mathscr K_p\) gives the
actual arithmetic action of \(\sigma\) on
\(T_2J_p\).
Changing \(\tau_\sigma\) within its fiber changes
this conjugation by an inner automorphism of
\(\mathscr K_p\), which is trivial on that quotient.
Conjugation by \(s_X(\sigma)\) gives
\(\varrho_{p,2}(\sigma)\).
Their discrepancy is therefore the action of
\(f_\sigma\).
Modulo inner automorphisms of \(\mathscr K_p\),
this action factors through
\[
                         F/\mathscr K_p\simeq\mathbb Z/p\mathbb Z.
\]
It is precisely a power of the covariant deck
operator \(\Delta_p\).

For \(\sigma\in G_{K_p}\), both actions commute
with \(\Delta_p\) and are scalar on the same
rank-one \(\mathcal O_p\)-module.
Consequently there is a continuous function
\[
 \epsilon_p:G_{K_p}\longrightarrow\mu_p
       \quad\text{such that}\quad
 \varrho_{p,2}(\sigma)
       =\epsilon_p(\sigma)\rho_{J_p,2}(\sigma).
\]
Both scalar representations are homomorphisms,
so their quotient \(\epsilon_p\) is a homomorphism.
Its continuity follows by taking their quotient
inside \(\mathcal O_p^\times\), where \(\mu_p\)
is a finite subgroup.
Since \(\lambda(z)=1\), the element \(z\) belongs
to \(G_{K_p}\).
Its procyclic subgroup is pro-two, while \(\mu_p\)
has odd order, and hence
\[
            \epsilon_p(z)=1,\qquad
            \varrho_{p,2}(z)=\rho_{J_p,2}(z).
\]
This proves the required comparison on the exact
element used below.  No assertion that the two
actions agree on all of \(G_{K_p}\) has been substituted.

\medskip
\noindent\emph{7. The two-primary projection and the exact surviving scalar.}
The finite étale algebra \(\mathcal O_p\) is a
product of unramified dyadic integer rings.
For each factor, reduction on units has a finite
odd cyclic target and has the unique Teichmuller
section.  Therefore
\[
 \mathcal O_p^\times
       =\mu_{\rm odd}(\mathcal O_p)\times U_p.
\]
The first factor has finite odd order, and
\(U_p=1+2\mathcal O_p\) is pro-two, as is seen
from the successive quotients
\((1+2^n\mathcal O_p)/(1+2^{n+1}\mathcal O_p)\).
Thus the operation \(v\mapsto v^{e_2}\) on this
unit group is exactly \(\operatorname{pr}_{U_p}\).
It fixes the whole of \(U_p\), including every
finite sign element.
The decomposition is preserved by \(\Gamma\),
so the projection commutes with \(s\).

Because \(b\) fixes \(K_p\), its actual Jacobian
Tate action is the scalar \(\alpha_b\).
The element \(a\) acts on the CM endomorphisms
by \(s\), since \(a(\zeta_p)=\zeta_p^g\).
The first commutator therefore has the actual
Tate value
\[
 \rho_{J_p,2}([a,b])
     =s(\alpha_b)\alpha_b^{-1}
     =(s-1)\alpha_b .
\]
Continuous representations commute with powers
in a closed procyclic subgroup.
Using the preceding unit decomposition gives
\[
 \begin{split}
 \rho_{J_p,2}(z)
   &=\bigl((s-1)\alpha_b\bigr)^{e_2}\\
   &=\operatorname{pr}_{U_p}\bigl((s-1)\alpha_b\bigr)\\
   &=(s-1)\operatorname{pr}_{U_p}(\alpha_b).
 \end{split}
\]
Step~6 identifies this with \(\varrho_{p,2}(z)\). The full compact-cover representation
makes conjugation by \(\varrho_{p,2}(a)\) act
as \(s\) on its scalar centralizer.
Applying the second commutator now yields
\[
 \begin{split}
 \varrho_{p,2}([a,z])
   &=(s-1)\varrho_{p,2}(z)\\
   &=(s-1)^2\operatorname{pr}_{U_p}(\alpha_b).
 \end{split}
\]
This scalar already belongs to \(U_p\).
Since \([a,z]\in M\), its principal part is
\(h_p([a,z])\), proving the asserted exact formula.
The argument has removed the odd deck ambiguity
and the odd Teichmuller part.  It has neither
passed to logarithms nor divided out the finite
two-primary signs.

\medskip
\noindent\emph{8. The entire claimed dyadic range.}
For \(u\in U_p\), use the actual arithmetic element
\(b(u)\) from Lemma~\ref{lem-aq-cm-reflex-inertia}.
It has
\(\alpha_{b(u)}=\Phi_p^*(u)\in U_p\).
Step~7 gives
\[
 \begin{split}
 \{h_p(w_p(b(u))):u\in U_p\}
      &=(s-1)^2\Phi_p^*(U_p)\\
      &=(s-1)Q_pT_p\\
      &=Q_p(s-1)T_p=Q_pP_p .
 \end{split}
\]
The second line is the full integral reflex identity,
and the final line uses commutativity of the operators
in the abelian cyclotomic Galois group.
All the vanishing calculations above apply to each
of these \(b(u)\), because their only imposed
field condition is \(b(u)\in G_{K_p}\).
This proves the range clause without restricting
the unit parameters or their finite signs.
\end{proof}

The exact range \(Q_pP_p\) in the last clause belongs to the
specified dyadic family. For arbitrary \(b\in G_{K_p}\), the result
is the scalar formula and all simultaneous vanishings. The proof
uses \(p\geq5\), so inertia fixes both small CM fields; it adds no
assertion at \(p=3\). The curve \(t^2-t=w^p\) is kept throughout.
Only the general finite-cover and Abel--Jacobi interfaces of the
previous fifth-cover discussion are reused.
\space
\section{Testing the first principal-unit layer}
\label{sec:cm-first-layer-test}

The first residue layer measures the entire reflex cokernel precisely
when two independent obstructions vanish: the contribution of the
finite sign subgroup and any excess valuation in the integral
logarithmic lattice. We compute both contributions before comparing
the quotient with its first layer.

The statement and its signed-lattice method are those of \cite[Proposition~32.6]{C5AArithmeticQuotient2026}.
The proof below has the same method at its core, with the exact torsion intersection, topology, and unit lift written out. The additional inclusion-induced identification of \cite[Proposition~32.6]{C5AArithmeticQuotient2026} is also proved, separately from the map induced by \(s-1\).

\subsection{Definitions and established components}

Fix \(p\geq5\) prime, put \(h=(p-1)/2\), and choose a primitive
residue \(g\) modulo \(p\).  Write
\[
 \begin{gathered}
 K_p=\Q(\zeta_p),\qquad
 \mathcal O_p=\Z_2\otimes_{\Z}\Z[\zeta_p],\qquad
 \Gamma_p=\langle s\rangle,\qquad
 s(\zeta_p)=\zeta_p^g,\qquad c=s^h,\\
 U_p=1+2\mathcal O_p,\qquad
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad
 P_p=(s-1)T_p.
 \end{gathered}
\]
The action of an integral group-ring operator
\(A=\sum_j a_js^j\) on units is
\[
                  A(u)=\prod_j s^j(u)^{a_j}.
\]
Thus \((s-1)u=s(u)/u\).  On the compact abelian pro-two
groups here this extends continuously to \(\Z_2\)-coefficients.
The same operator notation on an additive lattice has its
ordinary linear meaning.

For \(k\) modulo \(2h\), set
\[
 \varphi_k=
 \begin{cases}
  1,&\text{the least positive residue of \(g^{-k}\) is at most \(h\)},\\
  0,&\text{otherwise},
 \end{cases}
 \qquad
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k.
\]
The index \(-1\) is interpreted modulo \(2h\).  This is the
specified canonical polynomial.  Put
\[
 \Phi_p^*=\sum_{a=1}^{h}[a^{-1}],\qquad
 \mathcal R_p=\Z_2[X]/(X^h+1),
 \qquad
 \mathcal D_p=\det(Q_p\mid\mathcal R_p).
\]
The symbol \([a^{-1}]\) denotes the automorphism with that
residue-class exponent; \(X\) acts as \(s\) on the signed
module \(\mathcal R_p\).
Define
\[
 d_p=\operatorname{ord}_p(2),\qquad m_p=(p-1)/d_p,\qquad
 e_p=
 \begin{cases}
  m_p,&d_p\text{ even},\\
  m_p/2,&d_p\text{ odd}.
 \end{cases}
\]
Finally let
\[
 \begin{gathered}
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c,\qquad
 \beta_k=\overline\zeta_p^{\,g^k}
               +\overline\zeta_p^{-g^k}\quad(0\leq k<h),\\
 b_p=\deg\gcd(\overline Q_p,X^h-1),\qquad
 t_p=\deg\gcd(\overline Q_p,X^{e_p}-1),
 \end{gathered}
\]
where bars mean reduction modulo two and the greatest common
divisors are monic polynomials in \(\F_2[X]\).

The following facts are used at their established scope.

\paragraph{The integral reflex component.} Proposition~\ref{prop-aq-cm-integral-reflex} gives the following facts.
The coefficient algebra is a product of unramified dyadic
integer rings; \(U_p,T_p\) are compact abelian pro-two groups.
The canonical polynomial has \(Q_p(1)=\pm1\), and the action
on \(T_p\) factors through \(\mathcal R_p\).
If
\[
 \mathcal O_p^-=\{a\in\mathcal O_p:c(a)=-a\},\qquad
 T_{p,4}=T_p\cap(1+4\mathcal O_p), \] then the logarithm isomorphism is \[
                  \log:T_{p,4}\xrightarrow{\ \sim\ }4\mathcal O_p^-.
\]
Moreover, the elements
\[
 v_k=\zeta_p^{g^k}-\zeta_p^{-g^k}\quad(0\leq k<h)
\]
form a basis of \(\mathcal O_p^-\), with
\(s(v_k)=v_{k+1}\) and \(s(v_{h-1})=-v_0\).
Consequently \(\mathcal O_p^-\simeq\mathcal R_p\)
as integral signed modules.  These are facts about the full
coefficient algebra, with every factor retained.

\paragraph{Coinvariants and signs.} Proposition~\ref{prop-aq-cm-coinvariants-signs} gives the following facts.
It gives
\[
 T_p^s=\{1,-1\},\qquad T_p/P_p\simeq C_2^2.
\]
Its full torsion calculation gives
\[
 W_p:=\operatorname{Tor}(T_p)\simeq C_2^{e_p}.
\]
More precisely, one sign is attached to each \(c\)-orbit of
unramified factors, and \(s\) cycles these \(e_p\) orbits.
Thus, including its operator action,
\begin{equation}\label{eq:cm-first-layer-sign-module}
                    W_p\simeq\F_2[X]/(X^{e_p}-1). \end{equation} The same proof defines the continuous equivariant
extended logarithm on \(U_p\) by
\[
                     \mathcal L(u)=\tfrac12\log(u^2).
\]
Its kernel consists exactly of the componentwise signs.
Restricted to \(T_p\), its kernel is \(W_p\).
The argument below retains this finite torsion; it does not
replace \(T_p\) by a logarithmic lattice without accounting
for the kernel.

\subsection{The exact index and first-layer criterion}

\begin{proposition}[Testing the first principal-unit layer]
\label{prop-aq-cm-first-layer-test}
For every prime \(p\geq5\) with \(\mathcal D_p\ne0\),
\begin{equation}\label{eq-aq-cm-exact-index}
 [T_p:Q_pT_p]=[P_p:Q_pP_p]
             =2^{v_2(\mathcal D_p)+t_p},\qquad
 v_2(\mathcal D_p)\geq b_p.
\end{equation}
The continuous homomorphism
\[
                   \theta_p(t)=\frac{t-1}{2}\bmod2\mathcal O_p
\]
induces a surjection
\begin{equation}\label{eq-aq-cm-first-layer-map}
 T_p/Q_pT_p\longrightarrow
                 \mathscr M_p/\overline Q_p\mathscr M_p.
\end{equation}
This map is an isomorphism if and only if
\[
                      t_p=0,\qquad v_2(\mathcal D_p)=b_p.
\]
\end{proposition}
\sourcecredit{The component results are
Propositions~\ref{prop-aq-cm-integral-reflex} and
\ref{prop-aq-cm-coinvariants-signs}, with their exact human and
method credits. The integral normal-form method is the classical
Smith reduction; an open treatment is
\citet[Theorem~5.9 and its proof]{C6AGrabowski2025}. There the proof of Lemma~5.3 has to treat \(d'=0\) separately before
cancelling to obtain \(ab=1\), and after the first row reduction in the proof of Theorem~5.9 only \(c_{11}\mid c_{1k}\) holds, not
\(\Omega(c_{11})<\Omega(c_{ij})\) for every nonzero entry; the reduction terminates because \(\Omega\) of the pivot drops at each change
of pivot, and both results hold as stated.
The principal-unit normalization inherits Hilbert--90 from
\citet[Chapter~II, Theorem~1.22 and Corollary~1.23, p.~67]{MilneCFT}.
The determinant-index and residue-nullity consequences needed here
are proved explicitly below.}

\begin{proof}
\label{prop:cm-first-layer-test-proof}
For this proof suppress the subscript \(p\), retaining
\(h,e,\mathcal O,T,P,Q,\mathcal R,\mathcal D,W,\mathscr M,b,t\).
All operator images used as quotient denominators are closed:
they are continuous images of compact groups.  The groups
are abelian, so these quotients are compact Hausdorff groups.

\paragraph{1. The full logarithmic lattice and its determinant}

For \(u=1+2a\in U\), one has
\[
                         u^2=1+4(a+a^2).
\]
Thus \(\mathcal L(u)\in2\mathcal O\).
If \(u\in T\), then \(c(u)=u^{-1}\), and equivariance and
the logarithm identity give
\(\mathcal L(u)+c(\mathcal L(u))=0\).
Therefore, with \(L=\mathcal L(T)\),
\begin{equation}\label{eq:cm-first-layer-lattice-bounds}
                       4\mathcal O^-\subseteq L\subseteq2\mathcal O^-.
\end{equation}
The first inclusion follows from the logarithm on \(T_4\),
where \(\mathcal L\) is the ordinary logarithm.
The image \(L\) is compact and stable under \(\Z_2\) and \(s\).
The bounds in \eqref{eq:cm-first-layer-lattice-bounds} show that it is a
full free \(\Z_2\)-lattice of rank \(h\), commensurable with
\(\mathcal O^-\).
In particular
\[
 L\otimes_{\Z_2}\Q_2
       =\mathcal O^-\otimes_{\Z_2}\Q_2
       \simeq\mathcal R\otimes_{\Z_2}\Q_2.
\]
The determinant of \(Q\) on this rational vector space is
\(\mathcal D\), independently of which full lattice is used.
The hypothesis \(\mathcal D\ne0\) therefore implies that
\(Q:L\to L\) is injective.

Recall the elementary determinant-index calculation over
\(\Z_2\).  A square integral matrix with nonzero determinant
can be reduced by invertible integral row and column
operations to diagonal entries \(2^{a_1},\ldots,2^{a_h}\),
up to units, where \(a_i\geq0\).
One can obtain this by selecting an entry of least valuation,
using it as a pivot to clear its row and column, and
continuing on the remaining block; a least-valuation pivot
divides every entry of its block in the discrete valuation
ring.  Thus its cokernel has order \(2^{\sum_i a_i}\), and
the sum is the valuation of its determinant.
Applied to a \(\Z_2\)-basis of \(L\), this gives
\begin{equation}\label{eq:cm-first-layer-free-index}
                            |L/QL|=2^{v_2(\mathcal D)}.
\end{equation}
This is an exact integral lattice index, not a rank or
finite-precision approximation.

\paragraph{2. The sign contribution and the exact torus index}

Under \eqref{eq:cm-first-layer-sign-module}, the action of \(Q\) on \(W\)
is multiplication by \(\overline Q\).
For any monic polynomial \(f\) over \(\F_2\),
\[
 \frac{\F_2[X]/(f)}{\overline Q\,(\F_2[X]/(f))}
                   \simeq\F_2[X]/(f,\overline Q).
\]
The ideal on the right is generated by the monic greatest
common divisor.  The quotient therefore has dimension
\(\deg\gcd(f,\overline Q)\).
With \(f=X^e-1\), this yields
\begin{equation}\label{eq:cm-first-layer-torsion-index}
                              |W/QW|=2^t.
\end{equation}
This remains true when the polynomial has repeated factors.

We compute the cokernel on \(T\) without assuming an
equivariant splitting of its torsion and free parts.
The logarithm induces a surjection \(T/QT\to L/QL\).
Its kernel is the image of \(W\):
if \(\mathcal L(x)=Q\mathcal L(y)\), then
\(xQ(y)^{-1}\in W\).
Moreover
\begin{equation}\label{eq:cm-first-layer-intersection}
                              W\cap QT=QW.
\end{equation}
Indeed, if \(Q(y)\in W\), then \(Q\mathcal L(y)=0\).
Injectivity of \(Q\) on \(L\) gives \(\mathcal L(y)=0\),
so \(y\in W\).  The reverse inclusion is immediate.
Consequently there is an exact sequence of compact groups
\begin{equation}\label{eq:cm-first-layer-exact-cokernel}
             1\longrightarrow W/QW\longrightarrow T/QT
                  \longrightarrow L/QL\longrightarrow0.
\end{equation}
The end groups are finite by
\eqref{eq:cm-first-layer-free-index} and \eqref{eq:cm-first-layer-torsion-index}.
This proves finiteness of the middle group and the exact index
\begin{equation}\label{eq:cm-first-layer-torus-index}
                             [T:QT]=2^{v_2(\mathcal D)+t}.
\end{equation}

\paragraph{3. Passing from \(T\) to \(P=(s-1)T\)}

The map \(s-1:T\to P\) is surjective by definition and has kernel \(T^s=\{1,-1\}\), by the coinvariants component. The operators \(Q\) and \(s-1\) commute.
Since \(Q(1)=\pm1\), \(Q\) acts bijectively on this kernel:
on an \(s\)-fixed unit its value is the \(Q(1)\)-st power.
Hence \(s-1\) induces a topological isomorphism
\begin{equation}\label{eq:cm-first-layer-cokernel-transfer}
                              T/QT\xrightarrow{\ \sim\ }P/QP.
\end{equation}

Here is the kernel check explicitly.
Suppose \((s-1)x=Q((s-1)y)\).
Then \((s-1)(xQ(y)^{-1})=1\), so
\(xQ(y)^{-1}\in\{1,-1\}\).
Choose \(\varepsilon\) in that kernel with
\(Q(\varepsilon)=xQ(y)^{-1}\).
It follows that \(x=Q(y\varepsilon)\), proving injectivity
on the quotient.  Surjectivity follows from \(P=(s-1)T\).
The continuous bijection between compact Hausdorff quotients
is a homeomorphism.
Combining \eqref{eq:cm-first-layer-cokernel-transfer} with
\eqref{eq:cm-first-layer-torus-index} proves both asserted indices.

Inclusion gives another, specifically oriented identification:
\begin{equation}\label{eq-aq-cm-inclusion-identification}
                  P/QP\xrightarrow{\ \sim\ }T/QT.
\end{equation}
Indeed, \(s\) acts trivially on \(T/P\simeq C_2^2\), so
\(Q\) acts there by the odd scalar \(Q(1)\) and is an automorphism.
For any \(x\in T\), choose \(y\in T\) with
\(Q(y)P=xP\); then \(xQ(y)^{-1}\in P\). Hence
\(T=P\,QT\). If \(Q(x)\in P\), injectivity on \(T/P\)
gives \(x\in P\), proving \(P\cap QT=QP\).
These two equalities prove the continuous bijection
\eqref{eq-aq-cm-inclusion-identification}, hence its topological
isomorphism. It is the inclusion map used in the subsequent
first-layer identifications. It is distinct from the map induced
by \(s-1\) in \eqref{eq:cm-first-layer-cokernel-transfer}; their
composite is the operator \(s-1\), not an asserted identity.

\paragraph{4. The residue module and the first-layer surjection}

The \(p-1=2h\) elements
\[
                    e_k=\zeta_p^{g^k}\quad(0\leq k<2h)
\]
form an integral basis of \(\mathcal O\), as established in the reflex component. Their reductions form a basis modulo two.
Conjugation pairs \(\overline e_k\) with
\(\overline e_{k+h}\).
The invariant subspace is therefore precisely the span of
the disjoint pair sums
\[
                   \beta_k=\overline e_k+\overline e_{k+h}
                           \quad(0\leq k<h).
\]
These form a basis of \(\mathscr M\), and \(s\) cycles them,
including \(s(\beta_{h-1})=\beta_0\).
Thus
\begin{equation}\label{eq:cm-first-layer-residue-module}
                    \mathscr M\simeq\F_2[X]/(X^h-1)
\end{equation}
as an \(\F_2[s]\)-module.

For \(u=1+2a\in T\), the norm equation gives
\[
             a+c(a)+2a\,c(a)=0.
\]
Its reduction modulo two says \(\overline a\in\mathscr M\).
The map \(\theta(u)=\overline a\) is a continuous
homomorphism into the additive group of \(\mathscr M\):
\[
       (1+2a)(1+2a')=1+2(a+a')+4aa'.
\]
It is \(s\)-equivariant and has kernel \(T_4\).

Its surjectivity can be proved by an actual unit lift.
Given \(\sum_{k=0}^{h-1}\epsilon_k\beta_k\in\mathscr M\),
where \(\epsilon_k\in\F_2\), choose integral representatives
\(\epsilon_k\in\{0,1\}\) and put
\[
                     a=\sum_k\epsilon_k e_k,\qquad v=1+2a\in U.
\]
The element \(u=c(v)/v\) belongs to \(T\), and reduction
modulo four gives
\[
                 \theta(u)=c(\overline a)-\overline a
                         =\sum_k\epsilon_k\beta_k.
\]
This constructs a preimage of every residue invariant,
without assuming a lifting result from a finite congruence
group to the infinite norm-one group.

Equivariance and the homomorphism law imply
\[
                         \theta(Q(u))=\overline Q\,\theta(u).
\]
Consequently \(\theta\) induces the claimed surjection
\begin{equation}\label{eq:cm-first-layer-theta-quotient}
                       T/QT\twoheadrightarrow
                             \mathscr M/\overline Q\mathscr M.
\end{equation}
The polynomial quotient calculation already used for \(W\),
now applied to \eqref{eq:cm-first-layer-residue-module}, gives
\begin{equation}\label{eq:cm-first-layer-target-size}
                        |\mathscr M/\overline Q\mathscr M|=2^b.
\end{equation}
No separability of \(X^h-1\) is assumed.

\paragraph{5. The valuation bound and the exact isomorphism test}

Consider the integral matrix of \(Q\) on \(\mathcal R\).
Its determinant is \(\mathcal D\ne0\).
Reducing the signed relation modulo two gives
\[
 \mathcal R/2\mathcal R
       =\F_2[X]/(X^h+1)
       =\F_2[X]/(X^h-1)
       \simeq\mathscr M.
\]
The cokernel of its reduction modulo two therefore has
dimension \(b\).
If its integral diagonal exponents are
\(a_1,\ldots,a_h\geq0\), as in part~1, then
\[
 \begin{split}
 v_2(\mathcal D)&=\sum_{i=1}^{h}a_i,\\
 b&=\#\{i:a_i>0\}.
 \end{split}
\]
Each positive exponent is at least one, proving
\begin{equation}\label{eq:cm-first-layer-valuation-bound}
                              v_2(\mathcal D)\geq b.
\end{equation}

The source and target of the surjection
\eqref{eq:cm-first-layer-theta-quotient} have orders
\(2^{v_2(\mathcal D)+t}\) and \(2^b\), respectively.
It is an isomorphism exactly when
\[
                              v_2(\mathcal D)+t=b.
\]
By \eqref{eq:cm-first-layer-valuation-bound} and \(t\geq0\), this equality
is equivalent to \(v_2(\mathcal D)=b\) and \(t=0\).
Both implications are therefore proved.
All groups in this last step are finite Hausdorff quotients,
so the asserted bijection is also a topological isomorphism.
\end{proof}

\paragraph{Scope of the calculation.}
This is a local compact-unit criterion; it makes no additional
arithmetic-image assertion. Exact computations calculate
selected canonical operators from their residue definitions and
separately test the two obstructions in finite modules. Both the
sign obstruction and the excess-valuation obstruction give an onto
first-layer map with a nontrivial kernel. A second run gives identical output. The uniform lattice and unit-lifting arguments
are the proof of the proposition.
\space
\section{Residual operators and the extended dyadic logarithm}
\label{sec:cm-residual-operators}

The first principal-unit layer admits two useful coordinates:
the elementary residue \((t-1)/2\) and the extended logarithm
\(\mathcal L(t)/2\). Their difference is the operator one plus
Frobenius. The finite-sign condition that appears in the exact
index formula also makes this operator invertible. We prove that
fact by cyclic polynomials and by the sign-kernel decomposition,
then establish the logarithm identity on the full dyadic algebra.

\subsection{The specified first-layer identifications}

Let \(p\geq5\) be prime and \(h=(p-1)/2\).  Choose a primitive
residue \(g\) modulo \(p\), and put
\[
 \begin{gathered}
 K_p=\Q(\zeta_p),\qquad
 \mathcal O_p=\Z_2\otimes_{\Z}\Z[\zeta_p],\qquad
 \Gamma_p=\langle s\rangle,\qquad
 s(\zeta_p)=\zeta_p^g,\qquad c=s^h,\\
 U_p=1+2\mathcal O_p,\qquad
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad
 P_p=(s-1)T_p.
 \end{gathered}
\]
For a nonzero residue \(a\) modulo \(p\), \([a]\) is the
automorphism sending \(\zeta_p\) to \(\zeta_p^a\).
An integral group-ring operator acts multiplicatively on units:
\[
                  \Bigl(\sum_j a_js^j\Bigr)(u)
                         =\prod_j s^j(u)^{a_j}.
\]
Thus \((s-1)(u)=s(u)/u\).
On an additive residue module the same notation denotes
the corresponding linear operator.

For \(k\) modulo \(2h\), define
\[
 \varphi_k=
 \begin{cases}
 1,&\text{the least positive residue of \(g^{-k}\) is at most \(h\)},\\
 0,&\text{otherwise},
 \end{cases}
 \qquad
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k.
\]
This is the original canonical polynomial.  Set
\[
 \begin{gathered}
 \mathcal R_p=\Z_2[X]/(X^h+1),\qquad
 \mathcal D_p=\det(Q_p\mid\mathcal R_p),\\
 d_p=\operatorname{ord}_p(2),\qquad m_p=(p-1)/d_p,\qquad
 e_p=
 \begin{cases}
 m_p,&d_p\text{ even},\\
 m_p/2,&d_p\text{ odd}.
 \end{cases}
 \end{gathered}
\]
The residue module and the two gcd degrees are
\[
 \begin{gathered}
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c,\qquad
 \beta_k=\overline\zeta_p^{\,g^k}
                 +\overline\zeta_p^{-g^k}\quad(0\leq k<h),\\
 b_p=\deg\gcd(\overline Q_p,X^h-1),\qquad
 t_p=\deg\gcd(\overline Q_p,X^{e_p}-1).
 \end{gathered}
\]
Bars denote reduction modulo two; all polynomial gcds
in this display are monic gcds in \(\F_2[X]\).
Define
\begin{equation}\label{eq-aq-cm-prime-class}
 \mathcal A=\{p\geq5:\mathcal D_p\ne0,\quad
                     t_p=0,\quad v_2(\mathcal D_p)=b_p\}. \end{equation} The integral reflex and coinvariants/signs components
of Propositions~\ref{prop-aq-cm-integral-reflex} and
\ref{prop-aq-cm-coinvariants-signs} give the full unramified dyadic coefficient
algebra, the compact abelian pro-two groups above, and
\[
 Q_p(1)=\pm1,\qquad T_p^s=\{1,-1\},\qquad
 T_p/P_p\simeq C_2^2.
\]
They also give the logarithm on \(1+4\mathcal O_p\) and the
continuous equivariant extended logarithm
\begin{equation}\label{eq:cm-residual-extended-log}
       \mathcal L:U_p\longrightarrow K_p\otimes_{\Q}\Q_2,
       \qquad \mathcal L(u)=\tfrac12\log(u^2).
\end{equation}
The logarithm on the right is the convergent logarithm on
\(1+4\mathcal O_p\).  The map \(\mathcal L\) is a homomorphism
to the additive group, agrees with that logarithm on
\(1+4\mathcal O_p\), and has the componentwise signs as its
kernel.  Throughout this derivation the original notation
\(\log(t)\) for \(t\in T_p\) means this extended logarithm.

The checked first-layer proposition (Proposition~\ref{prop-aq-cm-first-layer-test}) gives,
for \(p\in\mathcal A\), an isomorphism
\begin{equation}\label{eq:cm-residual-theta-iso}
 \overline\theta_p:T_p/Q_pT_p\xrightarrow{\sim}
             \mathscr M_p/\overline Q_p\mathscr M_p,
 \qquad
 \theta_p(t)=\frac{t-1}{2}\bmod2\mathcal O_p.
\end{equation}
It also gives the isomorphism induced by \(s-1\),
\begin{equation}\label{eq:cm-residual-sminus-iso}
 f_p:T_p/Q_pT_p\xrightarrow{\sim}P_p/Q_pP_p.
\end{equation}
The inclusion assertion in the same proposition gives
\begin{equation}\label{eq:cm-residual-inclusion-iso}
 \iota_p:P_p/Q_pP_p\xrightarrow{\sim}T_p/Q_pT_p,
 \qquad [u]\longmapsto[u].
\end{equation}
These are isomorphisms of compact Hausdorff groups.
The inclusion assertion follows from the invertible odd scalar
action of \(Q_p\) on \(T_p/P_p\); in particular
\[
 T_p=P_p\,Q_pT_p,\qquad P_p\cap Q_pT_p=Q_pP_p.
\]
The maps in \eqref{eq:cm-residual-theta-iso}--\eqref{eq:cm-residual-inclusion-iso}
commute with the \(\Gamma_p\)-action: the group is abelian,
its operators commute with \(Q_p\) and \(s-1\), and
\(\theta_p\) is equivariant.

Use the original identifications, specifically inclusion followed
by \(\overline\theta_p\), to write
\[
 \mathscr C_p=P_p/Q_pP_p=T_p/Q_pT_p
                 =\mathscr M_p/\overline Q_p\mathscr M_p,
 \qquad \pi_p:\mathscr M_p\longrightarrow\mathscr C_p.
\]
These equalities record the specified maps, rather than
arbitrary abstract isomorphisms.  The residue group
\(\mathscr C_p\) is finite and elementary abelian.
The pair sums \(\beta_k\) are a basis of \(\mathscr M_p\),
cyclically permuted by \(s\), so the checked first-layer proof
also gives
\begin{equation}\label{eq:cm-residual-cyclic-residue}
 \mathscr M_p\simeq\F_2[X]/(X^h-1),\qquad X\longmapsto s.
\end{equation}

\subsection{Residual automorphisms and the logarithm}

\begin{lemma}[The residual logarithm operator]
\label{lem-aq-cm-residual-operators}
For every \(p\in\mathcal A\), both \(s-1\) and \(1+[2]\)
are automorphisms of \(\mathscr C_p\).
The map
\[
 t\longmapsto
 \pi_p\left(\frac{\mathcal L(t)}2\bmod2\mathcal O_p\right)
\]
induces a second isomorphism from \(T_p/Q_pT_p\) to
\(\mathscr C_p\).  It is exactly
\[
                         (1+[2])\,\overline\theta_p.
\]
Thus, with the specified quotient identifications and the
extended-logarithm convention, it is the original map
\(\log(t)/2\bmod2\mathcal O_p=(1+[2])\theta_p(t)\).
\end{lemma} \sourcecredit{The statement and sign-kernel method are from \cite[Lemma~32.7]{C5AArithmeticQuotient2026}.
The cyclic-polynomial proof below is a second argument; the original Fitting argument is also given, as a second proof of the same automorphism. The local-unit and Hilbert--90 inputs are those of \citet[Chapter~II, Theorem~1.22 and
Corollary~1.23, p.~67]{MilneCFT}. The convergent logarithm calculation
and all specified quotient maps are written out.}

\begin{proof}\label{lem:cm-residual-operators-proof}
Fix \(p\in\mathcal A\) and temporarily suppress its subscripts.

\paragraph{1. The automorphism induced by \(s-1\)}

The composition \(\iota\circ f\) of
\eqref{eq:cm-residual-sminus-iso} and \eqref{eq:cm-residual-inclusion-iso} sends
\([u]\in T/QT\) to \([(s-1)u]\in T/QT\).
It is therefore precisely the endomorphism \(s-1\).
Both factors are isomorphisms, so \(s-1\) is an automorphism
of \(T/QT\).  By equivariance of \(\overline\theta\), it is
the same operator on the specified group \(\mathscr C\).
This reasoning does not identify \(f\) and \(\iota\) as
mutual inverses; their composition is the operator just proved
invertible.

\paragraph{2. The automorphism induced by \(1+[2]\)}

Choose the unique \(r\) with \(0\leq r<2h\) and
\(g^r\equiv2\pmod p\).  Then \([2]=s^r\), and \(r>0\)
because \(p\geq5\).
We first identify the integer
\begin{equation}\label{eq:cm-residual-orbit-gcd}
                         \gcd(h,r)=e.
\end{equation}
The element \(s^r\) has order \(d=\operatorname{ord}_p(2)\)
in the cyclic group \(\Gamma\) of order \(2h\).
In \(\Gamma/\langle c\rangle\), its order is \(d/2\)
when \(d\) is even and is \(d\) when \(d\) is odd.
Indeed, a cyclic group of even order has a unique involution;
\(c\) belongs to \(\langle s^r\rangle\) exactly in the even
case.  On the other hand, the image of \(s\) generates the
quotient of order \(h\), so the order of the image of
\(s^r\) is \(h/\gcd(h,r)\).
Equating these expressions yields
\[
 \gcd(h,r)=
 \begin{cases}
 2h/d=m,&d\text{ even},\\
 h/d=m/2,&d\text{ odd},
 \end{cases}
\]
which proves \eqref{eq:cm-residual-orbit-gcd} with the original definition of \(e\).

Let \(G=\gcd(\overline Q,X^h-1)\).  By
\eqref{eq:cm-residual-cyclic-residue},
\[
 \mathscr C\simeq
 \F_2[X]/(X^h-1,\overline Q)=\F_2[X]/(G).
\]
For positive integers \(a,b\), the polynomial identity
\[
 \gcd(X^a-1,X^b-1)=X^{\gcd(a,b)}-1
\]
holds over any field, including when there are repeated factors.
For completeness, if \(a\geq b\), subtracting
\(X^{a-b}(X^b-1)\) from \(X^a-1\) leaves \(X^{a-b}-1\).
Repeated subtraction is the Euclidean algorithm on the
exponents and proves the identity with monic gcds.
Since the residue characteristic is two, it follows that
\begin{align*}
 \gcd(G,1+X^r)
 &=\gcd(\overline Q,X^h-1,X^r-1)\\
 &=\gcd(\overline Q,X^e-1)=1.
\end{align*}
The last equality is exactly \(t=0\), a defining condition
of \(p\in\mathcal A\).
Bezout's identity therefore supplies a polynomial inverse
to \(1+X^r\) modulo \(G\).
Multiplication by \(1+X^r\), which is the operator
\(1+[2]\), is an automorphism of \(\mathscr C\).
This argument includes the zero-dimensional quotient and
does not assume semisimplicity of either cyclic module.

\paragraph{The sign-kernel and Fitting proof of the second automorphism}

There is also a proof directly on the full residue module. Write
\(A=1+[2]\) on \(\mathscr M\), and let \(S\) be the finite sign
subgroup of \(T\). In each residue-field factor, the fixed elements
of Frobenius are exactly \(\F_2\). The condition of lying in
\(\mathscr M\) requires these entries to agree in conjugate factors.
The map \(\theta\) sends a componentwise sign \((-1)^{e_j}\) to
the corresponding bit \(e_j\), and therefore identifies
\(S\) with \(\ker A\). The signed-orbit calculation in
Proposition~\ref{prop-aq-cm-coinvariants-signs} makes this a cyclic
\(\F_2[s]\)-module with relation \(s^e-1\).
Thus \(t=0\) says exactly that \(\overline Q\) is invertible on
\(\ker A\).

Choose \(N\) large enough for the finite-dimensional Fitting
decomposition
\[
 \mathscr M=\ker A^N\oplus\operatorname{im}A^N
            =\mathscr M_{\rm nil}\oplus\mathscr M_{\rm inv}.
\]
For completeness, once both kernels and images stabilize,
\(A\) is nilpotent on the first summand and bijective on the
second. Their intersection is zero: if \(v=A^Nw\) and \(A^Nv=0\),
then \(A^{2N}w=0\), so stabilization gives \(A^Nw=0\).
Rank-nullity then gives the direct-sum equality. Since
\(A\) and \(\overline Q\) commute, both summands are
\(\overline Q\)-stable. If a nonzero \(v\in\mathscr M_{\rm nil}\)
lay in \(\ker\overline Q\), its last nonzero iterate under \(A\)
would lie in \(\ker A\cap\ker\overline Q\), contrary to
invertibility on \(\ker A\). Hence \(\overline Q\) is bijective
on \(\mathscr M_{\rm nil}\), and that summand contributes
nothing to its cokernel. On \(\mathscr M_{\rm inv}\), both \(A\)
and its inverse commute with \(\overline Q\), so they preserve
\(\overline Q\mathscr M_{\rm inv}\). They induce inverse
operators on its quotient. This proves that \(1+[2]\) is
invertible on \(\mathscr C\) without any semisimplicity assumption.

\paragraph{3. The extended logarithm and its first residue}

For any \(u=1+2a\in U\), set \(w=a+a^2\).  Direct
multiplication gives
\[
                           u^2=1+4w.
\]
Consequently \eqref{eq:cm-residual-extended-log} gives the identity
\begin{equation}\label{eq:cm-residual-log-convergent}
 \frac{\mathcal L(u)}2
 =\frac14\log(1+4w)
 =w+\sum_{n\geq2}(-1)^{n+1}\frac{4^{n-1}}n w^n.
\end{equation}
This is a convergent series on the actual full dyadic
coefficient algebra.  It uses the logarithm on
\(1+4\mathcal O\), not a formally truncated series at
an unspecified radius.  For \(n\geq2\),
\[
 v_2\left(\frac{4^{n-1}}n\right)
       =2(n-1)-v_2(n)\geq n-1\geq1.
\]
Here \(v_2(n)\leq n-1\), since \(2^{n-1}\geq n\).
The lower bound tends to infinity, so the tail converges
inside \(2\mathcal O\).  In particular,
\begin{equation}\label{eq:cm-residual-log-residue}
       \frac{\mathcal L(u)}2\in\mathcal O,\qquad
       \frac{\mathcal L(u)}2\equiv a+a^2\pmod{2\mathcal O}.
\end{equation}

The absolute Frobenius on the full algebra
\(\mathcal O/2\mathcal O\) is exactly \([2]\).
Indeed, the algebra is generated over \(\F_2\) by
\(\overline\zeta_p\).  Squaring fixes its scalar coefficients
and sends \(\overline\zeta_p\) to \(\overline\zeta_p^2\),
as does \([2]\); this proves equality on every element,
without choosing a single factor of the coefficient algebra.
Thus \(\overline a^2=[2]\overline a\).

For \(u\in T\), equivariance and the homomorphism law for
\(\mathcal L\) give
\(c(\mathcal L(u))=\mathcal L(c(u))=-\mathcal L(u)\).
The integral element \(\mathcal L(u)/2\) is therefore
anti-invariant under \(c\).  Its reduction is invariant in
characteristic two, so it belongs to \(\mathscr M\).
Define the continuous additive-valued homomorphism
\[
 \ell:T\longrightarrow\mathscr M,\qquad
 \ell(u)=\frac{\mathcal L(u)}2\bmod2\mathcal O.
\]
Equation \eqref{eq:cm-residual-log-residue} now proves the exact identity
of maps into \(\mathscr M\), before taking its quotient:
\begin{equation}\label{eq:cm-residual-comparison}
                         \ell=(1+[2])\theta.
\end{equation}
All divisions by two in this construction occur in the
torsion-free dyadic algebra and have been proved integral.
The kernel signs of the extended logarithm have not been
replaced by a formal logarithmic parametrization of \(T\).

\paragraph{4. Descent and the second isomorphism}

The maps in \eqref{eq:cm-residual-comparison} commute with the action
of \(s\) and hence with \(Q\).
In particular,
\[
                         \ell(Q(u))=\overline Q\,\ell(u).
\]
Therefore \(\pi\circ\ell\) vanishes on \(QT\) and descends
to a homomorphism
\[
 \overline\ell:T/QT\longrightarrow\mathscr C.
\]
Taking the quotient of \eqref{eq:cm-residual-comparison} gives, with
exactly the original identifications,
\[
                  \overline\ell=(1+[2])\overline\theta.
\]
The first-layer map \(\overline\theta\) is an isomorphism
by \(p\in\mathcal A\), and \(1+[2]\) is an automorphism
by subsection~2.  Their composition is therefore an
isomorphism, proving all clauses of the lemma.
The maps are continuous; their finite Hausdorff source and
target make each asserted isomorphism a topological one.
\end{proof}

\space
\section{Circular units, signatures and full real-unit squares}
\label{sec:cm-circular-unit-comparison}

The signature convolution identifies a precise circular-unit square
quotient with a kernel of the residual reflex operator. The dual
identification reverses coefficients, whereas the map into all real
unit square classes has an unreversed Frobenius factor. Keeping
these maps explicit is necessary because a circular unit can become
a square among the full real units without being a circular square.

\subsection{The specified modules and the circular-unit theorem}

Fix \(p\in\mathcal A\), so \(p\geq5\) is prime.
Put
\[
 h=(p-1)/2,\qquad K_p=\mathbb Q(\zeta_p),\qquad
 K_p^+=\mathbb Q(\zeta_p+\zeta_p^{-1}),
\]
and choose the same primitive residue \(g\) as in the integral reflex and first-layer components.
Thus \(s(\zeta_p)=\zeta_p^g\), \(c=s^h\), and
\([a](\zeta_p)=\zeta_p^a\).
For the archimedean calculation choose
\(\zeta_p=\exp(2\pi i/p)\); this names the identity embedding.
Define
\[
 \varphi_k=
 \begin{cases}
  1,&\text{the least positive residue of \(g^{-k}\) is at most \(h\)},\\
  0,&\text{otherwise},
 \end{cases}
 \qquad
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k.
\]
The indices on \(\varphi\) are modulo \(2h\).
The polynomial is the canonical representative used in
Proposition~\ref{prop-aq-cm-integral-reflex}.
In particular \(Q_p(1)=\pm1\), so \(\overline Q_p(1)=1\).

Recall that the condition defining \(\mathcal A\) is
\[
 \mathcal D_p\ne0,\qquad t_p=0,\qquad
 v_2(\mathcal D_p)=b_p,
\]
where
\[
 \begin{gathered}
 \mathcal R_p=\mathbb Z_2[X]/(X^h+1),\qquad
 \mathcal D_p=\det(Q_p\mid\mathcal R_p),\\
 b_p=\deg\gcd(\overline Q_p,X^h-1),\qquad
 t_p=\deg\gcd(\overline Q_p,X^{e_p}-1),\\
 d_p=\operatorname{ord}_p(2),\qquad m_p=(p-1)/d_p,\qquad
 e_p=
 \begin{cases}
  m_p,&d_p\text{ even},\\
  m_p/2,&d_p\text{ odd}.
 \end{cases}
 \end{gathered}
\]
All polynomial greatest common divisors in this display are
monic over \(\mathbb F_2\).
With
\[
 \begin{gathered}
 \mathcal O_p=\mathbb Z_2\otimes\mathbb Z[\zeta_p],\qquad
 U_p=1+2\mathcal O_p,\\
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad P_p=(s-1)T_p,
 \end{gathered}
\]
Proposition~\ref{prop-aq-cm-first-layer-test} gives the specified
identifications
\[
 \mathscr C_p=P_p/Q_pP_p
       \xrightarrow[\text{inclusion}]{\sim}T_p/Q_pT_p
       \xrightarrow[\overline\theta_p]{\sim}
       \mathscr M_p/\overline Q_p\mathscr M_p.
\]
Here
\[
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c
       =\bigoplus_{k=0}^{h-1}\mathbb F_2\beta_k
       \simeq\mathbb F_2[s]/(s^h-1),\qquad
 \beta_k=\overline\zeta_p^{\,g^k}
               +\overline\zeta_p^{-g^k}.
\]
The basis identification sends the ring element \(s^k\)
to \(\beta_k\).  Let
\(\pi_p:\mathscr M_p\to\mathscr C_p\) be the quotient map
under these particular identifications.
The inclusion above is not replaced by the separately
established isomorphism induced by \(s-1\).
The finite signs in \(T_p\) have already been included in the first-layer criterion. Write \[
 E=\mathscr E_p=\mathcal O_{K_p^+}^{\times},\qquad
 C=E_p^{\rm circ},\qquad
 B=C/(\{\pm1\}C^2).
\]
The arithmetic theorem used for the rank of \(C\) is the
prime-conductor circular-unit finite-index theorem:
the normalized real circular units, including \(-1\),
have finite index in the full unit group of \(K_p^+\).
Ewing states this theorem, together with the Dirichlet unit
rank, in the published 1979 version, \S5, p.~64
\cite[\S5, p.~64]{C6AEwing1979}. His displayed list of generators
\(\theta_1,\ldots,\theta_{2p-1}\) includes \(\theta_p=0\); the theorem is used
for the units with \(p\nmid a\), as in
Proposition~\ref{prop-aq-cm-circular-unit-comparison} and its proof.
The field has degree \(h\), its only roots of unity are
\(\{\pm1\}\), and therefore \(C/\{\pm1\}\) has rank \(h-1\).
No parity condition on the real class number is used.
The classical proof of the finite-index theorem is an
import here; Ewing refers it to Borevich--Shafarevich,
\emph{Number Theory} (1966), p.~362.
The proof below supplies the integral change of generators,
so that this theorem is applied to precisely the group in
the target, with no conductor or normalization change.

The map to full real-unit square classes that will be compared is
\begin{equation}\label{eq-aq-cm-real-unit-map}
 \mathscr K_p:\mathscr C_p^\vee\longrightarrow
       E/(\{\pm1\}E^2),\qquad
 \ell\longmapsto
 \left[\prod_{k=0}^{h-1}
  (\zeta_p^{g^k}+\zeta_p^{-g^k})^{\ell(\pi_p\beta_k)}\right].
\end{equation}
Each factor is a real unit: it is a root of unity times
\(1+\zeta_p^{2g^k}\), whose cyclotomic norm is one.
This quotient uses the entire real unit group. Put
\(W_p=(\ker\mathscr K_p)^\perp\subseteq\mathscr C_p\), where
the orthogonal complement uses the evaluation pairing with
\(\mathscr C_p^\vee\). The comparison below distinguishes
this map from the positive circular-unit identification.

\subsection{Signatures and the two coefficient maps}

\begin{proposition}[The circular-unit comparison]
\label{prop-aq-cm-circular-unit-comparison}
For \(p\in\mathcal A\), put
\[
 U_a=\frac{\zeta_p^a-\zeta_p^{-a}}{\zeta_p-\zeta_p^{-1}}
       \quad(p\nmid a),\qquad
 I_p=\ker(\operatorname{aug}:\mathscr M_p\to\mathbb F_2).
\]
There is an equivariant isomorphism
\[
 \mathcal V_p:I_p\xrightarrow{\sim}B,\qquad
 \sum_{k=0}^{h-1}m_ks^k
       \longmapsto
       \left[\prod_{k=0}^{h-1}U_{g^k}^{m_k}\right].
\]
It sends \(\ker\overline Q_p\) onto the classes having
constant signatures, where signatures in \(B\) are taken
modulo the constant sign vector.
Choosing the unique totally positive class modulo \(C^2\)
in each such class gives an isomorphism
\[
             \ker\overline Q_p\xrightarrow{\sim}C^{++}/C^2.
\]
Let \(\iota(s)=s^{-1}\) and
\(\overline Q_p^*=\iota(\overline Q_p)\).
The coefficient vector of \(\ell\in\mathscr C_p^\vee\) is
\[
 m_\ell=\sum_{k=0}^{h-1}\ell(\pi_p\beta_k)s^k
               \in\ker\overline Q_p^*.
\]
The map \(\ell\mapsto\mathcal V_p(\iota(m_\ell))\),
followed by the stated positive-class choice, identifies
\(\mathscr C_p^\vee\) with \(C^{++}/C^2\).
If
\[
 j_p:B\longrightarrow E/(\{\pm1\}E^2)
\]
is induced by inclusion, then the original full-real-unit map
satisfies
\begin{equation}
 \mathscr K_p(\ell)=j_p\mathcal V_p((1+[2])m_\ell).
 \label{eq-aq-cm-circular-full-unit-map}
\end{equation}
Here
\[
 \mathscr K_p(\ell)=
 \left[\prod_{k=0}^{h-1}
  (\zeta_p^{g^k}+\zeta_p^{-g^k})^{\ell(\pi_p\beta_k)}
 \right]
        \quad\text{in }E/(\{\pm1\}E^2).
\] \end{proposition} \sourcecredit{The statement and signature-convolution method are those of \cite[Proposition~32.8]{C5AArithmeticQuotient2026}. Ewing's circular-unit
normalization and the stated finite-index theorem are used
at \S5, p.~64 \cite[p.~64]{C6AEwing1979}.
The following derivation writes out the
integral generator comparison, coefficient duality, and
the separate full-unit map.}

\begin{proof}\label{prop:cm-circular-unit-proof}\leavevmode\par
\textbf{Step 1: the generators agree as integral unit groups.}
For every integer \(a\) with \(p\nmid a\), define
\[
 \theta_a=\frac{\sin(\pi a/p)}{\sin(\pi/p)},\qquad
 \eta=-\zeta_p^{(p+1)/2}=\exp(\pi i/p).
\]
The exact identities are
\[
 \eta^2=\zeta_p,\qquad
 \frac{1-\zeta_p^a}{1-\zeta_p}=\eta^{a-1}\theta_a.
\]
For \(1\leq a<p\), the left side is an algebraic integer
by the geometric-series formula.  Its absolute field
norm is \(p/p=1\), because \(a\) is nonzero modulo the
prime \(p\).  It is therefore a unit in
\(\mathbb Z[\zeta_p]\).
The root of unity \(\eta^{1-a}\) is also a unit in that ring.
Consequently \(\theta_a\) is an algebraic unit; since it
is real, it belongs to \(E\).
For all remaining allowed integers the same conclusion
follows from
\[
 \theta_{a+p}=-\theta_a,\qquad
 \theta_{-a}=-\theta_a,\qquad
 \theta_{p-a}=\theta_a.
\]
The group \(C\) is the group generated by these normalized
sine units and their signs.  The restriction \(p\nmid a\)
is essential: \(\theta_p=0\) is not a unit.
The literal omission of this restriction in Ewing's
displayed generator range is treated separately below.

The relation to the target generators is exact:
\[
 U_a=\frac{\theta_{2a}}{\theta_2},\qquad
 \theta_2=-(\zeta_p^{(p+1)/2}+\zeta_p^{-(p+1)/2}),\qquad
 \zeta_p^a+\zeta_p^{-a}=\frac{U_{2a}}{U_a}.
\]
The first follows by expressing both numerator and
denominator as sines with angle \(2\pi a/p\).
The second follows from
\(\eta+\eta^{-1}=2\cos(\pi/p)=\theta_2\).
The third is the factorization
\(\zeta_p^{2a}-\zeta_p^{-2a}
 =(\zeta_p^a-\zeta_p^{-a})(\zeta_p^a+\zeta_p^{-a})\).
Thus each \(U_a\) is a real circular unit.

For the converse, \(2h=p-1\) gives
\[
                       U_h=\frac{\theta_{p-1}}{\theta_2}
                            =\theta_2^{-1}.
\]
If \(p\nmid a\), choose an integer \(b\) with
\(1\leq b<p\) and \(2b\equiv a\pmod p\).
Writing \(2b=a+np\) gives
\[
                  \theta_a=(-1)^n\theta_{2b}
                           =(-1)^nU_b\theta_2.
\]
Hence every sine generator lies in the group generated
by \(-1\) and the \(U_b\).  This proves both inclusions
of the actual multiplicative groups:
\[
                     C=\langle-1,U_a:p\nmid a\rangle.
\]
No tensor product or finite-index replacement occurs
in this equality.

\textbf{Step 2: the stated \(h-1\) generators are an integral basis.}
The identities
\[
                       U_{a+p}=U_a,\qquad U_{-a}=-U_a,
                       \qquad U_1=1
\]
show that \(-1,U_{g},\ldots,U_{g^{h-1}}\) generate \(C\).
Indeed, \(g^0,\ldots,g^{h-1}\) represent exactly the
nonzero residue classes modulo the relation \(a\sim-a\).
By the imported rank theorem, \(C/\{\pm1\}\) is a
free abelian group of rank \(h-1\).
The surjection from \(\mathbb Z^{h-1}\) given by the
displayed \(h-1\) generators has a kernel of rank zero.
A subgroup of a free abelian group is torsion-free,
so this kernel is zero.  These generators are therefore
an integral basis of \(C/\{\pm1\}\).
In particular \(B\) has their classes as an
\(\mathbb F_2\)-basis.

Let
\[
 f:\mathscr M_p\longrightarrow B,\qquad
 f(m)=\left[\prod_{k=0}^{h-1}U_{g^k}^{m_k}\right],
\]
where the coefficients are lifted to \(0\) or \(1\).
Changing a lift by an even integer changes the product
by a circular square, so the map is well defined and
additive in the square-class group.
The preceding integral basis calculation gives
\[
                             \ker f=\mathbb F_2\cdot1.
\]
Here \(1=s^0\) is the single ring-basis vector.
It is not the vector \(1+s+\cdots+s^{h-1}\).
Since \(\operatorname{aug}(1)=1\), there is a direct
sum decomposition of vector spaces
\[
                 \mathscr M_p=I_p\oplus\mathbb F_2\cdot1.
\]
For example, the \(I_p\)-component of \(m\) is
\(m+\operatorname{aug}(m)\,1\).
It follows that \(\mathcal V_p=f|_{I_p}\) is an
isomorphism.  This argument does not assume \(h\) is odd.

\textbf{Step 3: equivariance includes the denominator and its sign.}
For integers \(j,k\), the exact Galois formula is
\[
                     s^j(U_{g^k})
                       =\frac{U_{g^{j+k}}}{U_{g^j}}.
\]
Let \(m\in I_p\), choose its coefficient lifts
\(\widetilde m_k\in\{0,1\}\), and put
\(n=\sum_k\widetilde m_k\).
Then \(n\) is even.  Applying the formula to the product
representing \(f(m)\) yields
\[
 s^j\left(\prod_kU_{g^k}^{\widetilde m_k}\right)
       =U_{g^j}^{-n}
               \prod_k U_{g^{j+k}}^{\widetilde m_k}.
\]
The denominator is the circular square
\((U_{g^j}^{-n/2})^2\).
Reducing \(j+k\) modulo \(h\) can introduce a sign:
\(U_{g^{r+h}}=-U_{g^r}\).
These signs form a single factor in \(\{\pm1\}\),
which is exactly part of the denominator in \(B\).
The remaining coefficient permutation is multiplication
by \(s^j\) in \(\mathscr M_p\).  Therefore
\[
                         s^j\mathcal V_p(m)
                              =\mathcal V_p(s^jm).
\]
This proves the asserted equivariance on \(I_p\).
The unrestricted map \(f\) need not be equivariant;
the augmentation condition is what removes its denominator.

\textbf{Step 4: calculate every signature and the cyclic boundary.}
For each integer \(j\), let \(\epsilon_j\in\mathbb F_2\)
be \(0\) when the least positive residue of \(g^j\)
lies in \(1,\ldots,h\), and \(1\) otherwise.
Then
\[
                 \epsilon_{j+h}=\epsilon_j+1.
\]
At the real embedding \(s^j\), the numerator of
\(U_{g^k}\) has the sign of
\(\sin(2\pi g^{j+k}/p)\), while the denominator has the
sign of \(\sin(2\pi g^j/p)\).
Their sign bits are \(\epsilon_{j+k}\) and
\(\epsilon_j\), respectively.
For \(m\in I_p\), the sign bit of the specified product
is consequently
\[
 \sum_km_k(\epsilon_{j+k}+\epsilon_j)
       =F_j,\qquad F_j:=\sum_km_k\epsilon_{j+k}.
\]
The augmentation condition also gives
\[
 F_{j+h}=F_j+\sum_km_k=F_j.
\]
Thus \(F_j\) is a function on the \(h\) real embeddings,
despite the antiperiodicity of the individual
\(\epsilon_j\).
Multiplying the representative by \(-1\) adds the
constant vector \(1\) to \(F\); multiplying it by
a circular square changes no signature.

Write \(\overline Q_p=\sum_{l=0}^{h-1}\overline q_l s^l\).
The definitions give, in \(\mathbb F_2\),
\[
              \overline q_l=\epsilon_{-l}+\epsilon_{1-l}.
\]
The right side is \(h\)-periodic, since increasing \(l\)
by \(h\) adds \(1\) to both summands.
It may therefore be used with any cyclic coefficient
index \(l\).  The coefficient of \(s^{1-j}\) in the
actual cyclic product \(\overline Q_pm\) is
\[
 \begin{split}
 (\overline Q_pm)_{1-j}
  &=\sum_{k=0}^{h-1}\overline q_{1-j-k}m_k\\
  &=\sum_{k=0}^{h-1}
       m_k(\epsilon_{j+k-1}+\epsilon_{j+k})\\
  &=F_{j-1}+F_j .
 \end{split}
\]
This also proves the formula at the wraparound
\(j=0\), since both sides have just been proved
\(h\)-periodic.
The vector \(F\) is constant if and only if all its
successive differences vanish.  Since \(1-j\) ranges
over every coefficient index, this is equivalent to
\(\overline Q_pm=0\).
Conversely, any \(m\in\ker\overline Q_p\) automatically
belongs to \(I_p\), because
\[
 0=\operatorname{aug}(\overline Q_pm)
   =\overline Q_p(1)\operatorname{aug}(m)
   =\operatorname{aug}(m).
\]
This proves exactly the claimed description of
the constant-signature classes.

\textbf{Step 5: choose a positive class, not a particular unit.}
Suppose \(u\in C\) has a constant signature, with bit
\(\delta\in\mathbb F_2\).
Then \(u^+=(-1)^\delta u\) is totally positive.
If another representative of its class in \(B\) is
\(u'=(-1)^\tau uv^2\), with \(v\in C\), then its
constant signature bit is \(\delta+\tau\), and
\[
                 (u')^+=(-1)^{\delta+\tau}u'=u^+v^2.
\]
The positive class in \(C^{++}/C^2\) is thus
well defined.  It is unique, because a negative of
a totally positive square is negative at every
real embedding:
\[
                     C^{++}\cap(\{\pm1\}C^2)=C^2.
\]
Every class in \(C^{++}/C^2\) has constant signature,
so this is a bijection.  It is multiplicative,
as the constant sign bits add under multiplication.
Composing it with Step~4 proves the displayed
isomorphism from \(\ker\overline Q_p\).
The uniqueness concerns a class modulo circular squares;
there is no assertion of a unique unit representative.

\textbf{Step 6: coefficient duality gives the reversed polynomial.}
On \(\mathscr M_p\) use the nondegenerate pairing
\[
              \langle m,n\rangle
                    =\sum_{k=0}^{h-1}m_kn_k .
\]
For every integer \(a\),
\[
                  \langle m,s^an\rangle
                         =\langle s^{-a}m,n\rangle .
\]
By addition this implies
\[
              \langle m,\overline Q_p n\rangle
                        =\langle\overline Q_p^*m,n\rangle.
\]
A functional on \(\mathscr C_p\) pulls back along
\(\pi_p\) to a functional on \(\mathscr M_p\) vanishing
on \(\overline Q_p\mathscr M_p\).
Its unique coefficient vector for this pairing is
precisely the displayed \(m_\ell\).
Nondegeneracy now proves, in both directions,
\[
 \ell\in\mathscr C_p^\vee
 \quad\longleftrightarrow\quad
 m_\ell\in(\overline Q_p\mathscr M_p)^\perp
                     =\ker\overline Q_p^*.
\]
This is a vector-space isomorphism; no dimension
comparison alone is being substituted for the map.
The ring automorphism \(\iota\) satisfies \(\iota^2=1\),
and
\[
             \iota(\overline Q_p^*m)
                            =\overline Q_p\,\iota(m).
\]
It therefore gives an isomorphism
\(\ker\overline Q_p^*\to\ker\overline Q_p\).
Together with Steps~4--5 this proves the asserted
identification of the dual with the positive
circular-unit space.
The reversal satisfies
\(\iota(sm)=s^{-1}\iota(m)\); its inversion twist
is explicit.  The equivariance asserted for
\(\mathcal V_p\) in Step~3 is not a claim that
index reversal commutes with the original \(s\)-action.

\textbf{Step 7: the full-real-unit map uses the unreversed vector.}
Let \(m=m_\ell\), with coefficient lifts
\(\widetilde m_k\in\{0,1\}\).
Set \(R_a=\zeta_p^a+\zeta_p^{-a}\).
Step~1 proves that \(R_a=U_{2a}/U_a\) is a real
circular unit, and gives the exact equality of units
\[
                    \prod_k R_{g^k}^{\widetilde m_k}
                      =\prod_k
                         U_{2g^k}^{\widetilde m_k}
                         U_{g^k}^{-\widetilde m_k}.
\]
Choose \(r\) with \(2\equiv g^r\pmod p\).
On \(\mathscr M_p\), \([2]\) is multiplication by \(s^r\),
with the exponent reduced modulo \(h\).
The product of \(U_{2g^k}\) in the last display therefore
has class \(f([2]m)\).
If reduction modulo \(h\) replaces an index by its
negative modulo \(p\), the exact change is a factor
\(-1\), already divided out in \(B\).
Inverting a circular unit has the same class as
the unit in \(B\), since their ratio is a circular
square.  Consequently the displayed unit has class
\[
                      f(([2]-1)m)=f((1+[2])m)
                                          \quad\text{in }B.
\]
The vector on the right lies in \(I_p\), since
\[
       \operatorname{aug}((1+[2])m)
                        =2\,\operatorname{aug}(m)=0
                                             \quad\text{in }\mathbb F_2.
\]
Thus \(f((1+[2])m)=\mathcal V_p((1+[2])m)\).
Taking its image under the inclusion-induced \(j_p\)
gives exactly the defining product for
\(\mathscr K_p(\ell)\).
This proves the boxed formula with its stated
coefficient vector, signs, and full-unit denominator.
\end{proof}

\subsection{The kernel of passage to full-unit squares}

The preceding result does not identify circular squares
with squares of all real units.
The distinction can be made exact without any numerical
class-number input.
There is a canonical isomorphism
\[
                  (E/C)[2]\xrightarrow{\sim}(C\cap E^2)/C^2,
                  \qquad uC\longmapsto u^2C^2 .
\]
It is well defined because \(uC\) has order dividing two
exactly when \(u^2\in C\), and changing \(u\) by an element
of \(C\) changes \(u^2\) by a circular square.
If \(u^2=v^2\) with \(v\in C\), then \(u/v=\pm1\in C\),
so the map is injective; it is surjective by the
definition of \(C\cap E^2\).
Since squares in a totally real field are positive
at every embedding, removing the common factor
\(\{\pm1\}\) gives
\[
                    \ker j_p\simeq(C\cap E^2)/C^2
                                    \simeq(E/C)[2].
\]
In particular, \(j_p\) is injective precisely when the
finite index \([E:C]\) is odd.
Neither that oddness nor the equality
\(E^{++}=E^2\) is an assumption of Proposition~\ref{prop-aq-cm-circular-unit-comparison}.
The equality of a signature kernel with
\(C^{++}/C^2\) makes no such assertion about \(E\).

\space
\section{The full real-unit criterion for the arithmetic CM image}
\label{sec:cm-global-image}

The local reflex image determines an open subgroup of the scalar
target. The remaining finite obstruction is global: a selected
real unit must become a square in the entire real unit group,
up to sign. We identify that obstruction by two arithmetic
methods. A normalized Weil-pairing calculation gives the individual
quadratic characters; a separate Jacobi-sum calculation recovers
the same quotient characters from Frobenius. Each argument then
uses actual mixed-inertia elements to realize every permitted
scalar with all other coordinates and invariant quadratic
characters simultaneously trivial.

\subsection{The exact groups, local quotient, and inputs} Write \(G=\widehat{\mathrm{GT}}\) and let \(H\) be its actual
arithmetic subgroup. Retain the positive marked multiplier
\(\lambda\), positive-root rational Kummer coordinates \(\rho_r\),
and the established full based primary actions and corrected frames.
Thus, on arithmetic elements, \(\lambda=1\) means that all roots
of unity are fixed, and \(\rho_r=0\) means that the specified
compatible roots of the rational prime \(r\) are fixed.
Put
\[
\begin{gathered}
 M=\ker\lambda,\qquad N=M\cap\ker\rho_2,\qquad
 X_2=\operatorname{Hom}_{\mathrm{cts}}(N,\F_2)^G,\\
 D=M\cap\bigcap_{r\ {\rm prime}}\ker\rho_r,\qquad
 R_D=D\cap\ker\Phi_2,\\
 V_D=D\cap\bigcap_\ell\ker\Phi_\ell
       \cap\ker d_{(3)}\cap\ker T_{\rm odd}\cap\ker W_{\rm odd},\\
 R_{\rm quad}
 =R_D\cap\ker\mathfrak t_2
       \cap\bigcap_{q\geq5}\ker\nu_q
       \cap\bigcap_{\substack{r<q\\r,q\ {\rm odd}}}\ker\xi_{r,q},
 \qquad V_{\rm quad}=V_D\cap R_{\rm quad}.
\end{gathered}
\]
All these are the actual closed subgroups and normalized maps of the components (Theorem~\ref{thm-aq-quadratic-normalization} and Proposition~\ref{prop-aq-cm-mixed-inertia}); in particular
the defect and odd projections have their established meanings.
The scalar \(h_q:M\to U_q\), for odd \(q\), is the principal
two-adic part of the actual compact-cover representation of
degree \(q\), not an abstractly chosen torus character.

Fix \(p\geq5\), put \(h=(p-1)/2\), and choose a primitive
residue \(g\) modulo \(p\). Define
\[
\begin{gathered}
 K_p=\Q(\zeta_p),\qquad \mathcal O_p=\Z_2\otimes\Z[\zeta_p],
 \qquad \Gamma_p=\Gal(K_p/\Q)=\langle s\rangle,\\
 s(\zeta_p)=\zeta_p^g,\qquad c=s^h,\\
 U_p=1+2\mathcal O_p,\qquad
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad P_p=(s-1)T_p.
\end{gathered}
\]
Here \([a](\zeta_p)=\zeta_p^a\), and group-ring operators
on units act multiplicatively, so \((s-1)u=s(u)/u\).
The full unramified dyadic algebra has the canonical
decomposition
\(\mathcal O_p^\times=\mu_{\rm odd}(\mathcal O_p)\times U_p\).
The map \(\operatorname{pr}_{U_p}\) is its projection,
retaining every two-primary sign and commuting with \(\Gamma_p\).
Let \(\varphi_k\), with period \(2h\), be one if the least
positive residue of \(g^{-k}\) is at most \(h\), and zero otherwise.
The original polynomial and signed ring are
\[
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k,\qquad
 \mathcal R_p=\Z_2[X]/(X^h+1),\qquad
 \mathcal D_p=\det(Q_p\mid\mathcal R_p).
\]
Set
\[
\begin{gathered}
 d_p=\operatorname{ord}_p(2),\quad m_p=(p-1)/d_p,\quad
 e_p=\begin{cases}m_p,&d_p\text{ even},\\m_p/2,&d_p\text{ odd},\end{cases}\\
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c,\qquad
 \beta_k=\overline\zeta_p^{\,g^k}+\overline\zeta_p^{-g^k},\\
 b_p=\deg\gcd(\overline Q_p,X^h-1),\qquad
 t_p=\deg\gcd(\overline Q_p,X^{e_p}-1),\\
 \mathcal A=\{p\geq5:\mathcal D_p\ne0,\ t_p=0,\
                         v_2(\mathcal D_p)=b_p\}.
\end{gathered}
\]
All gcds are monic gcds over \(\F_2\). For \(p\in\mathcal A\), the first-layer theorem and residual-operator lemma (Proposition~\ref{prop-aq-cm-first-layer-test} and Lemma~\ref{lem-aq-cm-residual-operators}) give the
specified equivariant identifications
\begin{equation}\label{eq:cm-global-specified-quotients}
 \mathscr C_p=P_p/Q_pP_p
       \xrightarrow[\text{inclusion}]{\sim}T_p/Q_pT_p
       \xrightarrow[\overline\theta_p]{\sim}
          \mathscr M_p/\overline Q_p\mathscr M_p,\qquad
 \theta_p(t)=\frac{t-1}{2}\bmod2\mathcal O_p.
\end{equation}
We write \(\pi_p:\mathscr M_p\to\mathscr C_p\) for the quotient
with these maps understood. Both \(s-1\) and \(1+[2]\) are
automorphisms of \(\mathscr C_p\). Its dimension is \(b_p\).
The basis \((\beta_k)_{0\leq k<h}\) identifies
\(\mathscr M_p\) with \(\F_2[X]/(X^h-1)\).

Let \(\mathscr E_p=\mathcal O_{K_p^+}^{\times}\).
For \(a\in(\Z/p)^\times\), put
\(\varepsilon_a=\zeta_p^a+\zeta_p^{-a}\); thus
\(\varepsilon_{-a}=\varepsilon_a\).
It is a real unit: it equals
\(\zeta_p^{-a}(1+\zeta_p^{2a})\), whose norm is
\(\Phi_p(-1)=1\), where in this norm formula
\(\Phi_p(X)=1+X+\cdots+X^{p-1}\) is the cyclotomic polynomial.
The original global map and subspace are
\[
 \mathscr K_p:\mathscr C_p^\vee\longrightarrow
       \mathscr E_p/(\{\pm1\}\mathscr E_p^2),\qquad
 \ell\longmapsto
 \left[\prod_{k=0}^{h-1}
           \varepsilon_{g^k}^{\,\ell(\pi_p\beta_k)}\right],
 \qquad W_p=(\ker\mathscr K_p)^\perp.
\]
The symbol \(W_p\) here denotes this annihilator, as in the
target; it does not denote the finite sign subgroup of \(T_p\).
Duals and annihilators in \eqref{eq-aq-cm-real-unit-map} use the
ordinary perfect pairing of the finite vector space \(\mathscr C_p\)
with its \(\F_2\)-dual. \paragraph{The arithmetic inputs at their actual scopes.}
The compact-cover component (Lemma~\ref{lem:aq-cyclic-cover-similitudes}), the CM inertia component
(Lemma~\ref{lem-aq-cm-reflex-inertia}), and the complete mixed-inertia derivation (Proposition~\ref{prop-aq-cm-mixed-inertia})
give the following facts for the actual curve
\[
 C_p:\ t^2-t=w^p,\qquad J_p=\operatorname{Jac}(C_p).
\]
The endomorphism assigned to \(\zeta_p\) is the covariant
Jacobian action of \((w,t)\mapsto(\zeta_p w,t)\).
The module \(T_2J_p\) is free of rank one over \(\mathcal O_p\);
for \(b\in G_{K_p}\), its actual action is a scalar
\(\alpha_b=\rho_{J_p,2}(b)\in\mathcal O_p^\times\).
The compact-cover action and this action differ on \(G_{K_p}\)
by a character with values in \(\mu_p\), as proved in Step 6
of (Proposition~\ref{prop-aq-cm-mixed-inertia}). Their principal two-adic parts therefore agree.

The signs component (Proposition~\ref{prop-aq-cm-coinvariants-signs}) proves
\begin{equation}\label{eq:cm-global-upper-principal}
                          h_p(R_{\rm quad})\subseteq P_p.
\end{equation}
This uses its actual two specified normalizer characters.

Finally choose inertia \(a_p\) at \(p\) with
\(\lambda(a_p)\bmod p=g\), and let \(e_2\in\widehat\Z\)
be one at coefficient two and zero at all odd coefficients. For every \(b\in G_{K_p}\), the construction \begin{equation}\label{eq:cm-global-mixed-construction}
 z_p(b)=[a_p,b]^{e_2},\qquad
 w_p(b)=[a_p,z_p(b)]
\end{equation}
has the exact properties
\begin{equation}\label{eq:cm-global-mixed-properties}
\begin{gathered}
 w_p(b)\in V_{\rm quad}\cap H,\qquad
 \chi(w_p(b))=0\quad(\chi\in X_2),\\
 h_q(w_p(b))=1\quad(q\geq5,\ q\ne p),\\
 h_p(w_p(b))=(s-1)^2\operatorname{pr}_{U_p}(\alpha_b).
\end{gathered}
\end{equation}
Its specified dyadic subfamily realizes every element of
\(Q_pP_p\), with all the same vanishings.
This last exact range follows from actual dyadic reciprocity
and the full integral identity
\((s-1)\Phi_p^*(U_p)=Q_pT_p\), including signs
(Proposition~\ref{prop-aq-cm-integral-reflex}, Lemma~\ref{lem-aq-cm-reflex-inertia} and Proposition~\ref{prop-aq-cm-mixed-inertia}).
No unrestricted principal-unit image of \(G_{K_p}\) is
assumed in using these facts.

\subsection{The complete assertion}

\begin{theorem}[The complete global CM image]
\label{thm-aq-cm-global-image}
For \(p\in\mathcal A\) and any set \(\Lambda\) of primes at
least five with \(p\notin\Lambda\), define
\[
 R_\Lambda=R_{\rm quad}\cap\bigcap_{q\in\Lambda}\ker h_q,
 \qquad V_\Lambda=V_{\rm quad}\cap R_\Lambda.
\]
Then
\begin{equation}\label{eq-aq-cm-global-image}
 h_p(R_\Lambda\cap H)=h_p(V_\Lambda\cap H)
   =\{u\in P_p:u\bmod Q_pP_p\in W_p\}.
\end{equation}
Every value on the right has an arithmetic preimage in
\(V_{\rm quad}\) on which every other prime scalar is one
and every character in \(X_2\) is zero. Moreover
\[
 [P_p:h_p(R_\Lambda\cap H)]=2^{\dim\ker\mathscr K_p},
 \qquad
 \dim\bigl(h_p(R_\Lambda\cap H)/Q_pP_p\bigr)
       =\dim\operatorname{im}\mathscr K_p.
\]
There is no finiteness assumption on \(\Lambda\).
\end{theorem} \sourcecredit{The full image theorem and its mixed-inertia assembly are from \cite[Theorem~32.9]{C5AArithmeticQuotient2026}.
The first proof uses the classical Weil-pairing and descent method at
\citet[Section~7, equation~(10), p.~12; Theorem~9.3 proof, p.~16]
{C6APoonenSchaefer1997}. The original Jacobi-sum method is given below with its exact published inputs and conventions. The component results it shares with the first proof are credited where they are proved.}

\subsection{The arithmetic residue calculation}

For the remainder of the proof fix \(p\in\mathcal A\) and
suppress subscripts when unambiguous. Set
\[
                  r=2^{1/p},\qquad F=K(i,r),\qquad K^+=\Q(\zeta_p)^+.
\]
All Galois groups are taken in the fixed algebraic closure.
For \(d\in F^\times\), write its quadratic character additively:
\[
             (-1)^{\chi_d(\sigma)}
                     =\frac{\sigma(\sqrt d)}{\sqrt d}
                      \qquad(\sigma\in G_F).
\]
It is independent of the chosen square root, and is trivial
exactly when \(d\in F^{\times2}\).

\begin{lemma}\label{lem:cm-global-square-intersection}
The exact square-class intersection for the full real unit group is
\[
             \mathscr E_p\cap F^{\times2}
                         =\{\pm1\}\mathscr E_p^2.
\]
\end{lemma}
\begin{proof}\label{proof:cm-global-square-intersection}
The extension \(F/K(i)\) has odd degree dividing \(p\):
\(K(i)\) contains \(\mu_p\), and adjoining a root of \(X^p-2\)
gives an extension of degree one or \(p\).
If a unit \(u\in\mathscr E_p\) is a square in \(F\), taking
the norm to \(K(i)\), of odd degree \(d\), shows that
\(u^d\), and hence \(u\), is a square in \(K(i)\).
Explicitly, from \(u=x^2\) one gets
\[
       u=\left(\frac{N_{F/K(i)}(x)}{u^{(d-1)/2}}\right)^2.
\]

The field \(K\) is unramified at two, whereas \(\Q(i)\) is
ramified there, so \(i\notin K\). Thus \(K(i)/K^+\) is
biquadratic. At the unique prime of \(K^+\) above \(p\),
\(K/K^+\) is ramified of degree two: \(K/\Q\) is totally
ramified at \(p\), as also follows from the Eisenstein
polynomial \(\Phi_p(X+1)\).
The quadratic extension \(K^+(i)/K^+\) is unramified at that
prime, since \(p\ne2\). The third quadratic subfield of
\(K(i)/K^+\) is ramified there as well: its quadratic
character is the product of the ramified character for
\(K\) and the unramified one for \(K^+(i)\).

An extension obtained by adjoining the square root of the
unit \(u\) is unramified at this odd prime; the algebra
defined by \(X^2-u\) is finite etale over its local integer
ring because \(u\) and \(2\) are units.
Consequently \(K^+(\sqrt u)\), as a subfield of \(K(i)\),
is either \(K^+\) or \(K^+(i)\).
Thus \(u\) or \(-u\) is a square in \(K^+\).
Its square root has valuation zero at every finite place,
so is a unit of \(\mathcal O_{K^+}\).
This proves the asserted inclusion. The reverse inclusion
holds because \(i\in F\).
\end{proof}

\subsubsection{The needed classical descent interface}

We use the divisor formula for the Weil pairing and its
coboundary-evaluation consequence. A primary reference is
Poonen--Schaefer \cite[Section 7, equation (10), p.~12;
proof of Theorem 9.3, p.~16]{C6APoonenSchaefer1997}.
We give the precise odd-degree specialization, including
the normalizations that enter the calculation.

Over \(F\), the change of variables
\[
                  w=-r^{-2}x,\qquad Y=i(2t-1)
\]
identifies the actual curve \(C_p\) with
\[
                         C':Y^2=x^p-1.
\]
This isomorphism preserves the point at infinity and sends
the covariant deck action to \(x\mapsto\zeta_p x\).
Let
\[
             D_j=[(\zeta_p^j,0)-\infty]\in J_p[2],
                         \qquad j\in\Z/p\Z.
\]
These are \(F\)-rational. Put \(f_j=x-\zeta_p^j\), so
\(\operatorname{div}(f_j)=2((\zeta_p^j,0)-\infty)\).
In function evaluations the symbol \(D_j\) also denotes
this displayed degree-zero divisor.
The parameter \(x^h/Y\) at infinity makes the leading
coefficient of \(f_j\), whose pole has order two, equal to one.
Normalized evaluations below use this parameter; changing it
changes the relevant evaluations only by squares.

The divisor formula for the Weil pairing gives
\begin{equation}\label{eq:cm-global-branch-pairing}
 e_2(D_j,D_k)=
 \begin{cases}1,&j=k,\\-1,&j\ne k.\end{cases}
\end{equation}
Indeed, for \(j\ne k\), the finite evaluations have ratio
\((\zeta_p^j-\zeta_p^k)/(\zeta_p^k-\zeta_p^j)=-1\);
the normalized contribution at their common infinity is one.
The diagonal follows from alternation.
Also \(\sum_jD_j=0\), by the divisor of \(Y\).
The matrix of exponents in \eqref{eq:cm-global-branch-pairing} is
the all-ones matrix plus the identity. Its kernel over
\(\F_2\) is exactly the all-ones line, because \(p\) is odd.
Its rank is \(p-1=2\dim J_p\).
It follows that the \(D_j\) span \(J_p[2]\), with precisely
the displayed relation. In particular
\[
        \mathcal O_p/2\mathcal O_p\xrightarrow{\sim}J_p[2],
                    \qquad \overline\zeta_p^j\longmapsto D_j
\]
is the covariant deck-module identification.

Choose any half \(E_0\in J_p[4]\) of \(D_0\).
For \(j\ne0\), the same descent interface gives
\begin{equation}\label{eq:cm-global-descent-pair}
 e_2(\sigma E_0-E_0,D_j)
       =(-1)^{\chi_{1-\zeta_p^j}(\sigma)}
                       \qquad(\sigma\in G_F).
\end{equation}
Here is the coboundary calculation underlying this assertion.
Move a rational divisor representing \(D_0\) to a divisor
\(\mathcal D\) disjoint from the relevant evaluation supports,
and choose a divisor \(\mathcal E\) for \(E_0\), with
\(2\mathcal E-\mathcal D=\operatorname{div}(v)\).
These support choices follow from approximation for rational
functions, or the usual Riemann--Roch moving argument;
the forbidden points form a finite \(F\)-rational set.
After the corresponding support choices, set
\[
                         b_j=\frac{f_j(\mathcal E)}{v(D_j)}.
\]
Weil reciprocity gives
\[
 b_j^2
   =\frac{f_j(2\mathcal E)}{v(2D_j)}
   =\frac{f_j(\mathcal D+\operatorname{div}v)}
                         {v(\operatorname{div}f_j)}
   =f_j(\mathcal D).
\]
The Weil pairing gives
\[
 e_2(\sigma E_0-E_0,D_j)
   =\frac{f_j(\sigma\mathcal E-\mathcal E)}
                    {(\sigma v/v)(D_j)}
   =\frac{\sigma b_j}{b_j}.
\]
Moving \(\mathcal D\) back to \(D_0\) changes its evaluated
class only by a square, again by Weil reciprocity and
\(\operatorname{div}(f_j)=2D_j\).
The normalized value on \(D_0\) is \(1-\zeta_p^j\), including
the leading coefficient one at infinity. This proves
\eqref{eq:cm-global-descent-pair}. This use of Weil reciprocity and
the classical pairing is a credited human interface.

\begin{lemma}\label{lem:cm-global-scalar-residue}
For \(\sigma\in G_F\), the actual scalar
\(\alpha_\sigma\) belongs to \(U_p\). Its residue
\[
                 A(\sigma)=\frac{\alpha_\sigma-1}{2}
                                         \bmod2\mathcal O_p
\]
belongs to \(\mathscr M_p\) and satisfies
\begin{equation}\label{eq:cm-global-A-character-formula}
 A(\sigma)=\sum_{k=0}^{h-1}
                \chi_{1-\zeta_p^{g^k}}(\sigma)\,\beta_k.
\end{equation}
\end{lemma}
\begin{proof}\label{proof:cm-global-scalar-residue}
The full two-torsion is \(F\)-rational by the preceding calculation,
so the scalar action is one modulo two. Hence
\(\alpha_\sigma=1+2v_\sigma\in U_p\).
Its action on \(E_0\) gives
\[
                   \sigma E_0-E_0=v_\sigma D_0.
\]
Represent \(\overline v_\sigma\) uniquely as
\(\sum_{j=0}^{p-1}a_j\overline\zeta_p^j\), with
\(a_j\in\F_2\) and \(\sum_j a_j=0\).
Uniqueness follows because the only relation among these \(p\)
powers is their all-ones sum, whose augmentation is one.
Equation \eqref{eq:cm-global-branch-pairing} then yields
\[
                       e_2(\overline v_\sigma D_0,D_j)
                                      =(-1)^{a_j}.
\]
By \eqref{eq:cm-global-descent-pair},
\(a_j=\chi_{1-\zeta_p^j}(\sigma)\) for \(j\ne0\).
The elements \(1-\zeta_p^{-j}\) and \(1-\zeta_p^j\)
differ by the factor \(-\zeta_p^{-j}\), which is a square
in \(F\): \(i\in F\), and every \(p\)-th root of unity is
a square in \(K_p\).
Thus \(a_j=a_{-j}\), and the zero-augmentation condition
gives \(a_0=0\). Pairing the nonzero indices proves
\eqref{eq:cm-global-A-character-formula}, including membership in
\(\mathscr M_p\).
\end{proof}

\subsubsection{From differences to the original real units}

Define a second, entirely arithmetic, residue map
\[
                   B(\sigma)=\sum_{k=0}^{h-1}
                        \chi_{\varepsilon_{g^k}}(\sigma)\,\beta_k
                  \quad(\sigma\in G_F).
\]
Both \(A\) and \(B\) are continuous homomorphisms to
the additive residue module.
For indexing purposes write \(\beta_a=\overline\zeta_p^a+
\overline\zeta_p^{-a}\), depending only on the class of \(a\)
modulo sign. Division by two or four in such indices takes
place in \((\Z/p)^\times\).

The exact identity is
\begin{equation}\label{eq:cm-global-index-shift}
                         (1+[2])A(\sigma)=[4]B(\sigma).
\end{equation}
To check the index as well as the sign, the coefficient of
\(\beta_a\) on the left is
\[
 \chi_{1-\zeta_p^a}(\sigma)+
 \chi_{1-\zeta_p^{a/2}}(\sigma)
       =\chi_{1+\zeta_p^{a/2}}(\sigma)
       =\chi_{\varepsilon_{a/4}}(\sigma).
\]
The first equality uses the quotient
\((1-\zeta_p^a)/(1-\zeta_p^{a/2})=1+\zeta_p^{a/2}\);
product and quotient have the same square class.
The second uses
\(\varepsilon_{a/4}=\zeta_p^{-a/4}(1+\zeta_p^{a/2})\)
and the square root of its root-of-unity factor in \(K_p\).
Changing a representative to its negative has no effect on
these characters because \(-1\) is a square in \(F\).
This is exactly the coefficient of \([4]B(\sigma)\).

The image of \(\pi_p B\) is precisely \(W_p\).
Indeed, for \(\ell\in\mathscr C_p^\vee\),
\[
 \ell(\pi_p B(\sigma))
   =\chi_{\prod_k\varepsilon_{g^k}^{\,\ell(\pi_p\beta_k)}}(\sigma).
\]
This is zero for every \(\sigma\in G_F\) exactly when the
displayed real unit is a square in \(F\), and
Lemma~\ref{lem:cm-global-square-intersection} says that this is exactly
\(\ell\in\ker\mathscr K_p\).
Thus the annihilator of the finite subgroup
\(\pi_p B(G_F)\) is \(\ker\mathscr K_p\).
Perfect finite-dimensional duality gives
\begin{equation}\label{eq:cm-global-B-image}
                              \pi_p B(G_F)=W_p.
\end{equation}
This is a global Galois calculation using the full real unit
group, not a local-unit or circular-unit substitute.

We must retain the actual operators in passing from \(B\) to \(A\).
The map \(\mathscr K_p\) is equivariant for the natural
contragredient action on \(\mathscr C_p^\vee\) and the Galois
action on real unit square classes. This follows directly by
permuting \(\beta_a\) and \(\varepsilon_a\) in
\eqref{eq-aq-cm-real-unit-map}: \(s\) sends their indices to \(ga\).
Explicitly, \((s\ell)(v)=\ell(s^{-1}v)\), and reindexing gives
\(\mathscr K_p(s\ell)=s\,\mathscr K_p(\ell)\).
Hence its kernel, and therefore \(W_p\), is \(\Gamma_p\)-stable.
In particular \(W_p\) is stable under \(s-1\) and \(1+[2]\).
These operators are automorphisms of \(\mathscr C_p\);
their restrictions to the finite subgroup \(W_p\) are
injective and hence surjective. Thus their inverses preserve
\(W_p\) as well. The group element \([4]\) also preserves it.

Taking \(\pi_p\) in \eqref{eq:cm-global-index-shift}, using
\eqref{eq:cm-global-B-image}, and using the invertibility of \(1+[2]\) gives the exact image
\begin{equation}\label{eq:cm-global-A-image}
                              \pi_p A(G_F)=W_p.
\end{equation}
The equality is unaffected by these invertible operators
because their preservation of \(W_p\) has just been proved;
no unidentified quotient automorphism is suppressed.

\subsection{Proof of the global image and all simultaneous conditions}

\begin{proof}[Proof of Theorem~\ref{thm-aq-cm-global-image}]\label{thm:cm-global-image-proof}
First take \(\sigma\in R_{\rm quad}\cap H\).
It fixes \(K_p\), \(i\), and \(r=2^{1/p}\), since
\(R_{\rm quad}\subseteq D\).
It is therefore an arithmetic element of \(G_F\).
Lemma~\ref{lem:cm-global-scalar-residue} gives \(\alpha_\sigma\in U_p\). The compact-cover/Jacobian comparison differs only
by an odd deck scalar, so
\[
                            h_p(\sigma)=\alpha_\sigma.
\]
Together with \eqref{eq:cm-global-upper-principal} and
\eqref{eq:cm-global-A-image}, this gives
\[
 h_p(\sigma)\in P_p,\qquad
 h_p(\sigma)\bmod Q_pP_p
       =\pi_p A(\sigma)\in W_p.
\]
The displayed quotient class uses exactly inclusion and
\(\overline\theta_p\) in \eqref{eq:cm-global-specified-quotients}.
This proves the required upper bound, hence also the upper
bound for \(R_\Lambda\cap H\) and for \(V_\Lambda\cap H\).

Conversely, take any \(u\in P_p\) with class
\(\overline u\in W_p\).
The restriction of \((s-1)^2\) to \(W_p\) is an automorphism.
By \eqref{eq:cm-global-A-image}, choose an actual
\(b\in G_F\subseteq G_{K_p}\) with
\[
                         (s-1)^2\pi_p A(b)=\overline u. \] Apply the mixed-inertia construction to this \(b\).
It gives \(w_1=w_p(b)\in V_{\rm quad}\cap H\), with
every stated off-coordinate scalar equal to one and every
\(X_2\)-character equal to zero.
Its scalar is \((s-1)^2\alpha_b\), since \(\alpha_b\in U_p\).
The first-layer map on \(U_p\) is additive and equivariant,
so the class of this scalar in \(\mathscr C_p\) is
\((s-1)^2\pi_p A(b)=\overline u\).
Consequently
\[
                            u\,h_p(w_1)^{-1}\in Q_pP_p.
\]
The specified dyadic subfamily of the same construction supplies \(w_2\in V_{\rm quad}\cap H\) with
\[
                         h_p(w_2)=u\,h_p(w_1)^{-1},
\]
and again all off-coordinate scalars and all \(X_2\)-characters
vanish. Therefore \(w=w_1w_2\) is an actual arithmetic element
of \(V_{\rm quad}\), and
\[
 h_p(w)=u,\qquad h_q(w)=1\ (q\geq5,\ q\ne p),\qquad
                      \chi(w)=0\ (\chi\in X_2).
\]
The last equality uses that these are homomorphisms on \(N\),
and both factors lie in \(N\).

The degree-three scalar is also one.
For each factor \(w_p(b)=[a_p,z_p(b)]\), both \(a_p\) and
\(z_p(b)\) fix \(K_3\): inertia at \(p\geq5\) fixes its
roots of unity, and \(\lambda(z_p(b))=1\). The degree-three compact-cover action therefore
puts both operators in the commutative scalar centralizer
of its deck action. Their commutator is one.
This also follows for their product \(w\).

This single constructed \(w\) lies in every
\(\ker h_q\) with \(q\geq5\), \(q\ne p\), simultaneously.
In particular it lies in \(V_\Lambda\cap H\) for the given
\(\Lambda\), even if \(\Lambda\) is infinite.
It proves the reverse inclusion in \eqref{eq-aq-cm-global-image} and
the stronger simultaneous-preimage clause.
No passage from finite-coordinate density to an infinite
arithmetic intersection is being used.

For completeness, the topology is consistent with all
the exact identifications. The original groups are compact,
the scalar and character maps are continuous, and arbitrary
intersections of their kernels are closed.
Thus \(R_\Lambda\cap H\) and \(V_\Lambda\cap H\) are
compact, with closed scalar images.
The subgroup on the right of \eqref{eq-aq-cm-global-image} is the
inverse image of the finite subspace \(W_p\) under the
continuous quotient \(P_p\to\mathscr C_p\).
All equalities above are equalities of actual groups,
with their induced profinite topology.

Finally put \(I=h_p(R_\Lambda\cap H)\).
The equality just proved gives \(Q_pP_p\subseteq I\)
and \(I/Q_pP_p=W_p\). Therefore
\[
 [P_p:I]=|\mathscr C_p/W_p|
        =2^{\dim\mathscr C_p-\dim W_p}
        =2^{\dim\ker\mathscr K_p}.
\]
Rank-nullity for the finite-dimensional domain
\(\mathscr C_p^\vee\) also gives
\[
 \dim(I/Q_pP_p)=\dim W_p
                    =\dim\operatorname{im}\mathscr K_p.
\]
This proves every clause.
\end{proof}

\subsection{The alternative arithmetic proof by Jacobi sums}

For this proof put \(K=K_p\), \(K^+=K_p^+\), \(L=K(i)\),
and suppress the subscript \(p\) on \(\mathcal O,U,T,P\).
Retain all the groups, specified quotient maps and actual Jacobian
scalars above. Write \(\beta_a=\overline\zeta_p^a+
\overline\zeta_p^{-a}\), so \(\beta_k=\beta_{g^k}\), and
\(d=[2]\). This proof uses the larger parameter group \(G_L\);
it does not require the auxiliary radical \(2^{1/p}\).
The classical four-division statement is taken at its specialized
scope from \citet[Lemma~33, p.~137]{C6ASiksekVisser2025}.
The exact homology and arithmetic-Frobenius interface is
\citet[Theorem~8.1, Remark~8.3 and Corollary~8.4, pp.~638--639]
{C5AOtsubo2016}. Their cited earlier descent and motivic inputs
remain classical theorem inputs.

\begin{proof}[Alternative proof of Theorem~\ref{thm-aq-cm-global-image}]\label{thm:cm-global-image-jacobi-proof}\leavevmode\par
\paragraph{1. The full real-unit square classes.}
We first prove
\begin{equation}\label{eq:c6a-jacobi-square-intersection}
             \mathscr E_p\cap L^{\times2}
                    =\{\pm1\}\mathscr E_p^2.
\end{equation}
The cyclotomic field \(K\) is unramified at two, so \(i\notin K\).
Thus \(L/K^+\) is biquadratic.
Set
\[
                  \Delta=(\zeta_p-\zeta_p^{-1})^2\in K^+.
\]
The element \(\zeta_p-\zeta_p^{-1}\) has normalized valuation
one at the prime of \(K\) above \(p\).
Since \(K/K^+\) has ramification index two there,
\(\Delta\) has valuation one in \(K^+\).
The three quadratic subfields of \(L/K^+\) correspond to the
classes of \(-1\), \(\Delta\), and \(-\Delta\).
A unit class cannot equal either of the last two classes,
because multiplication by a square changes every finite valuation
by an even integer.
Consequently a real unit which becomes a square in \(L\) is
a square or the negative of a square already in \(K^+\).
The square root has valuation zero everywhere and belongs to
\(\mathscr E_p\).
Conversely both of those classes become squares in \(L\).
This proves \eqref{eq:c6a-jacobi-square-intersection} and injectivity
of the natural map
\[
 \iota:\mathscr E_p/(\{\pm1\}\mathscr E_p^2)
                  \longrightarrow L^\times/L^{\times2}.
\]

\paragraph{2. The classical four-division field and the actual twist.}
This supplies a useful geometric interpretation of the square
classes used below.
Let
\[
 X_p:\quad Y^2=X^p+1,\qquad
 r_j=-\zeta_p^j\quad(j\in\mathbb Z/p\mathbb Z).
\]
\citet[Lemma~33 and its proof, p.~137]{C6ASiksekVisser2025}
prove the root-difference formula for any monic separable
polynomial of odd degree at least five over a field of
characteristic different from two.
It therefore applies to this actual curve and gives
\begin{equation}\label{eq-aq-cm-classical-four-division}
 \mathbb Q(J(X_p)[4])
   =K\bigl(\sqrt{r_i-r_j}:i\ne j\bigr)
   =K\bigl(\sqrt{1-\zeta_p^a}:a\in(\mathbb Z/p)^\times\bigr).
\end{equation}
Indeed
\[
 r_i-r_j=\zeta_p^j(1-\zeta_p^{i-j}),\qquad
       \zeta_p^j=\bigl(\zeta_p^{j(p+1)/2}\bigr)^2,
\]
and choosing \(j=0\) gives the reverse containment.
The field contains \(i\), because the ratio of the two opposite
difference classes is
\[
        \frac{1-\zeta_p^{-a}}{1-\zeta_p^a}
                       =-\zeta_p^{-a}.
\]
The factor \(\zeta_p^{-a}\) is a square in \(K\), so a square
root of the displayed ratio supplies \(i\).

The root-difference formula also appears in \citet[Theorem~1.2.2(a), p.~7]{C6AYeltonThesis2015}, but that theorem inherits the independent
transcendental roots fixed on his p.~3.
The specialized statement needed here is justified directly
by the just-cited Siksek--Visser proof; no generic monodromy
assertion is transferred to the present CM curve.

Choose \(a_p'=4^{1/p}\) and define
\[
 \phi_p:C_p\longrightarrow X_p,\qquad
        (t,w)\longmapsto(a_p'w,2t-1).
\]
For \(\sigma\in G_K\), put
\(\delta_\sigma=\sigma(a_p')/a_p'\in\mu_p\) and
\(d_\delta(X,Y)=(\delta X,Y)\).
Then
\[
 \sigma(\phi_p)=d_{\delta_\sigma}\phi_p,\qquad
 \phi_{p,*}\rho_{C_p,2}(\sigma)\phi_{p,*}^{-1}
        =d_{\delta_\sigma,*}^{-1}\rho_{X_p,2}(\sigma).
\]
The inverse in the last formula follows by moving the
Galois-conjugated morphism to the other side of the
covariant equivariance identity.
The discrepancy is an odd deck scalar and disappears under
\(\operatorname{pr}_U\).
Thus the principal scalar belongs to the actual curve with
the specified convention, even when \(\sigma\) does not fix
\(4^{1/p}\).

\paragraph{3. The exact homology and Frobenius convention.}
For \(b\in G_L\), define
\[
 u_b=\operatorname{pr}_U(\alpha_b),\qquad
 v_b=\frac{u_b-1}{2}\bmod2\mathcal O.
\]
The principal projection commutes with \(c\).
The polarization identity
\(\alpha_b c(\alpha_b)=\lambda_2(b)\) therefore gives
\(u_bc(u_b)=\lambda_2(b)\): the odd part of the product is one,
since \(\lambda_2(b)\in\mathbb Z_2^\times\) has trivial odd part.
As \(b\) fixes \(i\), its multiplier is one modulo four.
Expansion modulo four shows
\(v_b+c(v_b)=0\), hence \(v_b\in\mathscr M_p\).
The map \(b\mapsto v_b\) is a continuous additive homomorphism,
because \(b\mapsto u_b\) is a multiplicative homomorphism
on \(G_L\).

Consider the Fermat curve
\[
                F_p:\quad u^p+v^p=1
\]
and the quotient morphism
\[
 f:F_p\longrightarrow C_p,\qquad
                    (u,v)\longmapsto(t=u^p,w=-uv).
\]
The invariant subgroup is
\[
 D_p=\{(u,v)\mapsto(\zeta_p^r u,\zeta_p^{-r}v):
                             r\in\mathbb Z/p\mathbb Z\}.
\]
The fixed function field is \(K(t,w)\), and \(f\) has degree \(p\).
On Jacobian Tate modules the pullback and push-forward satisfy
\[
 f_*f^*=[p],\qquad f^*f_*=\sum_{\gamma\in D_p}\gamma_*.
\]
Since \(p\) is a unit in \(\mathbb Z_2\), these identities identify
\(T_2J_p\) with the \(D_p\)-invariant direct summand of
\(T_2\operatorname{Jac}(F_p)\), integrally.
This also explains why no rationalization or unverified
integral saturation is needed.

\citet[p.~626]{C5AOtsubo2016} lets \((r,s)\) act on the Fermat curve by
\((u,v)\mapsto(\zeta_p^r u,\zeta_p^s v)\), and acts on homology
by push-forward.
His positive character is
\((r,s)\mapsto\zeta_p^{ar+bs}\).
The \(D_p\)-invariant components are exactly \((a,a)\) with
\(a\ne0\); the \((1,1)\)-component is the component on which
the quotient deck transformation \(w\mapsto\zeta_p w\)
has eigenvalue \(\zeta_p\).

Let \(\mathfrak v\) be a prime of \(L\) away from \(2p\),
write \(q=|\mathbb F_{\mathfrak v}|\), and use arithmetic
Frobenius at \(\mathfrak v\).
The residue field contains \(\mu_p\) and \(\mu_4\), so
\(q\equiv1\pmod{4p}\).
Put \(m=(q-1)/p\), and let
\[
 \chi:\mathbb F_q^\times\longrightarrow\mu_p,\qquad
 \chi(x)\bmod\mathfrak v=x^m,\qquad \chi(0)=0.
\]
Theorem~8.1 and Remark~8.3 of \citet[pp.~638--639]{C5AOtsubo2016}, with coefficient prime two, give the scalar on the specified homology
component as
\begin{equation}\label{eq:c6a-jacobi-frobenius}
             j=-\sum_{x\in\mathbb F_q}\chi(x)\chi(1-x).
\end{equation}
In detail, geometric Frobenius on the cohomology component
labelled \((-a,-b)\) has scalar \(j_p^{-a,-b}\).
Covariant homology corresponds to the inverse deck action on
cohomology, with the Tate twist.
Arithmetic Frobenius on the homology component \((a,b)\)
therefore has scalar
\[
                   \frac{q}{j_p^{-a,-b}}=j_p^{a,b}.
\]
The equality uses \(j_p^{a,b}j_p^{-a,-b}=q\).
Thus \eqref{eq:c6a-jacobi-frobenius} has neither an inverted
residue character nor a missing norm factor.
The condition \(a,b,a+b\ne0\) holds for \((1,1)\), since \(p\geq5\).
Using all embeddings of \(K\) at two identifies the scalar
with the element \(j\) in the whole algebra \(\mathcal O\).
Otsubo's Corollary~8.4 also supplies the continuous character
interpretation; below it suffices to apply Chebotarev to
finite residual characters.

\paragraph{4. A uniform Jacobi-sum calculation of the residual character.}
Define
\[
 \mathscr D_p:\mathscr C_p^\vee\longrightarrow L^\times/L^{\times2},
 \qquad
 \mathscr D_p(\ell)=
 \left[\prod_{k=0}^{h-1}
       (1-\zeta_p^{g^k})^{\,\ell(\pi_p\beta_k)}\right].
\]
Write \(\kappa_\eta:G_L\to\mathbb F_2\) for the additive
quadratic Kummer character of \(\eta\in L^\times\).
We prove
\begin{equation}\label{eq-aq-cm-jacobi-kummer}
                \ell(\pi_pv_b)=\kappa_{\mathscr D_p(\ell)}(b)
       \qquad(b\in G_L,\ \ell\in\mathscr C_p^\vee).
\end{equation}

First take the Frobenius considered above.
The substitution \(y=2x-1\) in
\eqref{eq:c6a-jacobi-frobenius} gives
\[
 \chi(4)j=-\sum_{y\in\mathbb F_q}\chi(1-y^2)
       =-1-2\sum_{y\in\mathbb F_q^\times/\{\pm1\}}
                                      \chi(1-y^2).
\]
The last expression is one modulo two in every factor of
\(\mathcal O\).
Since \(\chi(4)\) is an odd root of unity, uniqueness of the
Teichmuller decomposition proves
\[
                  u_{\operatorname{Frob}_{\mathfrak v}}
                                         =\chi(4)j.
\]
This is an equality of full principal units, including signs.

For a nonzero residue \(a\pmod p\), let \(n_a\) count the
terms in the last sum equal to \(\zeta_p^a\).
The assignment \(y\mapsto z=1-y^2\) gives a bijection from
the counted classes modulo \(y\sim-y\) to
\[
 \{z\in\mathbb F_q^\times:
       z^m=\overline\zeta_p^{\,a},\
       1-z\text{ is a nonzero square}\}.
\]
There are exactly \(m\) roots of
\(z^m=\overline\zeta_p^{\,a}\), all in \(\mathbb F_q^\times\).
None is one, and their product identity is
\[
          \prod_{z^m=\overline\zeta_p^{\,a}}(1-z)
                         =1-\overline\zeta_p^{\,a}.
\]
The number \(m\) is even.
Consequently the parity of the number of square values \(1-z\)
equals the parity of the number of nonsquare values.
The latter is the quadratic character of their product.
It follows that
\[
 n_a\bmod2=
          \kappa_{1-\zeta_p^a}(\operatorname{Frob}_{\mathfrak v}).
\]
The characters for \(a\) and \(-a\) agree, because their
radicands differ by \(-\zeta_p^{-a}\), a square in \(L\)
and in the residue field in question.
Writing the possible constant coefficient separately therefore gives
\[
 v_{\operatorname{Frob}_{\mathfrak v}}
    =\epsilon\cdot1+
       \sum_{k=0}^{h-1}
       \kappa_{1-\zeta_p^{g^k}}(\operatorname{Frob}_{\mathfrak v})
                                                  \,\beta_k
       \quad\text{in }\mathscr M_p
\]
for some \(\epsilon\in\mathbb F_2\).
There is no need to identify the constant coefficient.

Indeed the telescoping definition of \(Q_p\) gives
\[
 Q_p(1)=\varphi_{h-1}-\varphi_{-1}\in\{1,-1\},
 \qquad \overline Q_p(1)=1.
\]
Since \(s(1)=1\), the vector \(1\) belongs to
\(\overline Q_p\mathscr M_p\), and \(\pi_p(1)=0\).
Applying \(\ell\pi_p\) proves
\eqref{eq-aq-cm-jacobi-kummer} for these Frobenius elements.

Both sides of that identity are continuous homomorphisms
to the finite group \(\mathbb F_2\).
Their difference cuts out a finite abelian extension of \(L\).
If the difference were nonzero, Chebotarev would supply a
prime outside the finite excluded set with a nonzero
Frobenius value, contrary to the identity just proved.
This establishes \eqref{eq-aq-cm-jacobi-kummer} on all of \(G_L\).

\paragraph{5. Reindexing to the full real-unit map.}
The exact identity
\[
 \varepsilon_a=\zeta_p^{-a}
                   \frac{1-\zeta_p^{4a}}{1-\zeta_p^{2a}}
\]
gives, in \(L^\times/L^{\times2}\),
\begin{equation}\label{eq-aq-cm-unit-reindexing}
 \iota\bigl(\mathscr K_p(\ell)\bigr)
       =\mathscr D_p\bigl(\ell\circ d^{-2}(1+d)\bigr),
       \qquad d=[2].
\end{equation}
To check the direction of the operator, the coefficient
of the class of \(1-\zeta_p^a\) on the right is
\[
             \ell(\pi_p\beta_{a/4})
                        +\ell(\pi_p\beta_{a/2}).
\]
These are exactly the contributions from the factors with
indices \(a/4\) and \(a/2\) in the unit product.
Every root-of-unity factor is a square, and changing the
representative \(a\) to \(-a\) changes the difference by a square.
Thus \eqref{eq-aq-cm-unit-reindexing} is well defined and
retains the required inverse square \(d^{-2}\).

Let \(J=\ker\mathscr D_p\).
Extend \(s\) to \(L\) by fixing \(i\).
Reindexing the same products proves
\[
             \mathscr D_p(\ell\circ s)
                         =s^{-1}\mathscr D_p(\ell).
\]
Hence \(J\) is stable under precomposition by \(s\) and by
every polynomial in \(s\) over \(\mathbb F_2\).
The operators \(s-1\) and
\[
                         A=d^{-2}(1+d)
\]
are invertible on \(\mathscr C_p\).
Their inverses are polynomials in \(s\): each invertible
operator on this finite vector space has finite order,
and its inverse is a nonnegative power.
Consequently precomposition by \(A\) and by \(A^{-1}\)
preserves \(J\), so it permutes \(J\) bijectively.
Injectivity of \(\iota\) and
\eqref{eq-aq-cm-unit-reindexing} now give
\begin{equation}\label{eq:c6a-jacobi-kernels}
                         \ker\mathscr K_p=\ker\mathscr D_p.
\end{equation}

Let \(I_0=\{\pi_pv_b:b\in G_L\}\).
It is a vector subspace of the finite space \(\mathscr C_p\).
By \eqref{eq-aq-cm-jacobi-kummer}, an element \(\ell\) annihilates
\(I_0\) exactly when the Kummer character of
\(\mathscr D_p(\ell)\) is trivial.
A quadratic Kummer character of \(L\) is trivial exactly
when its defining element is a square in \(L\).
Thus
\[
 I_0^\perp=\ker\mathscr D_p=\ker\mathscr K_p.
\]
Taking annihilators again gives the exact, actual image
\begin{equation}\label{eq-aq-cm-global-kummer-image}
                         \{\pi_pv_b:b\in G_L\}=W_p.
\end{equation}
There is no density or closure in this equality.
The stability of \(J\) also shows that \(W_p\) is stable
under \(s-1\) and its inverse.
Equivalently this follows by evaluating
\((\ell\circ(s-1))(w)\) for \(\ell\in J\) and \(w\in W_p\).

\paragraph{6. Upper image, exact arithmetic lifting, and topology.}
Let \(x\in R_\Lambda\cap H\).
Because \(x\in M\), any arithmetic representative fixes all
roots of unity and in particular fixes \(L\).
Its principal Tate scalar is exactly \(h_p(x)\), since the compact-cover discrepancy is odd.
By \eqref{eq:cm-global-upper-principal} it belongs to \(P\).
The inclusion identification
\eqref{eq:cm-global-specified-quotients} identifies its class modulo
\(Q_pP\) with \(\pi_pv_x\).
Equation \eqref{eq-aq-cm-global-kummer-image} therefore proves
the required upper containment.

Conversely, let \(u\in P\) have class
\(\overline u\in W_p\).
Since \(s-1\) is an automorphism of \(W_p\), equation
\eqref{eq-aq-cm-global-kummer-image} supplies \(b\in G_L\)
such that
\[
                         (s-1)^2\pi_pv_b=\overline u.
\]
Apply \eqref{eq:cm-global-mixed-properties} to this \(b\in G_K\),
and write \(w_1=w_p(b)\).
Equivariance and additivity of the first-layer map give
\[
                  h_p(w_1)\bmod Q_pP=\overline u.
\]
Although \(u_b\) need not lie in \(T\), its residue \(v_b\)
lies in \(\mathscr M_p\), and \(h_p(w_1)\in P\).
Thus this calculation uses the actual inclusion identification,
not an alternative inverse chosen on the quotient.
We have \(u\,h_p(w_1)^{-1}\in Q_pP\).
The dyadic mixed-inertia family supplies \(w_2\in V_{\rm quad}\cap H\)
with
\[
                         h_p(w_2)=u\,h_p(w_1)^{-1},
\]
and with all the same off-coordinate and quadratic vanishings.
Then \(w=w_1w_2\) is an actual arithmetic element of
\(V_{\rm quad}\), and
\[
 h_p(w)=u,\qquad
 h_q(w)=1\quad(q\geq5,\ q\ne p),\qquad
 \chi(w)=0\quad(\chi\in X_2).
\]
The last identity uses that both factors lie in \(N\),
where the characters in \(X_2\) are homomorphisms.

The degree-three scalar also equals one.
For each factor \(w_p(b)=[a_p,z_p(b)]\),
inertia \(a_p\) at \(p\geq5\) fixes \(K_3\), and
\(\lambda(z_p(b))=1\) implies that \(z_p(b)\) fixes \(K_3\).
The compact-cover normalizer identity places both degree-three
operators in the scalar centralizer of the deck action.
That centralizer is commutative because the module is free
of rank one over \(\mathcal O_3\).
Their commutator is one, as is the degree-three scalar of \(w\).
The prime scalar family here is the original odd-prime family;
no additional degree-two scalar is being postulated.

The same element \(w\) lies in every \(\ker h_q\) with
\(q\geq5\), \(q\ne p\), simultaneously.
It therefore lies in \(V_\Lambda\cap H\) for arbitrary
\(\Lambda\), proving the lower containment and the full
preimage assertion.
This construction does not replace an infinite intersection
by a finite approximation.

All original groups are compact, the arithmetic image \(H\)
is compact, and every scalar and character map used here is
continuous on its stated domain.
Arbitrary intersections of the corresponding closed kernels
remain closed.
Thus the arithmetic intersections and their scalar images
are compact and closed.
The group on the asserted right-hand side is the inverse
image of the finite subspace \(W_p\) under
\(P\to\mathscr C_p\).
The proved equalities are equalities of actual groups with
their induced profinite topology.

Finally, putting \(I=h_p(R_\Lambda\cap H)\), the equality
already proved gives
\[
              Q_pP\subseteq I,\qquad I/Q_pP=W_p.
\]
Finite duality and rank-nullity now yield
\[
 \begin{split}
 [P:I]
 &=|\mathscr C_p/W_p|
   =2^{\dim\mathscr C_p-\dim W_p}
   =2^{\dim\ker\mathscr K_p},\\
 \dim(I/Q_pP)
 &=\dim W_p
   =\dim\operatorname{im}\mathscr K_p.
 \end{split}
\]
Every target clause follows.
\end{proof}

\space
\section{Exact local cokernels in degrees 29, 113 and 163}
\label{sec-aq-cm-examples}

Three small residual fields reveal different arithmetic behavior in
the subsequent global criterion. We first determine their integral
local targets and their natural scalar actions. Short polynomial
identities certify the full dyadic cokernels and preserve the finite
sign subgroup at conductor \(113\). The resulting cyclic modules,
rather than their dimensions alone, fix the later signature and
duality calculations.

\subsection{The local groups and integral operators}

For \(p=29,113,163\), use respectively \(g=2,3,2\), and put
\[
 \begin{gathered}
 h=(p-1)/2,\qquad
 K_p=\mathbb Q(\zeta_p),\qquad
 \mathcal O_p=\mathbb Z_2\otimes\mathbb Z[\zeta_p],\\
 s(\zeta_p)=\zeta_p^g,\qquad c=s^h,\qquad
 U_p=1+2\mathcal O_p,\\
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad
 P_p=(s-1)T_p,\qquad (s-1)u=s(u)/u.
 \end{gathered}
\]
The canonical coefficients are defined by
\[
 \varphi_k=
 \begin{cases}
  1,&\text{the least positive residue of \(g^{-k}\) is at most \(h\)},\\
  0,&\text{otherwise},
 \end{cases}
 \qquad
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k.
\]
The indices on \(\varphi\) are modulo \(2h\).
Let
\[
 \begin{gathered}
 \mathcal R_p=\mathbb Z_2[X]/(X^h+1),\qquad
 \mathcal D_p=\det(Q_p\mid\mathcal R_p),\\
 d_p=\operatorname{ord}_p(2),\qquad m_p=(p-1)/d_p,\qquad
 e_p=
 \begin{cases}
  m_p,&d_p\text{ even},\\
  m_p/2,&d_p\text{ odd},
 \end{cases}\\
 b_p=\deg\gcd(\overline Q_p,X^h-1),\qquad
 t_p=\deg\gcd(\overline Q_p,X^{e_p}-1).
 \end{gathered}
\]
Bars and polynomial greatest common divisors in the last
line are over \(\mathbb F_2\).
The original class \(\mathcal A\) is defined by
\[
       \mathcal D_p\ne0,\qquad t_p=0,\qquad
                         v_2(\mathcal D_p)=b_p. \] The integral reflex and coinvariant/sign results give
the full coefficient algebra and
\[
 \begin{gathered}
 Q_p(1)=\pm1,\qquad
 \operatorname{rank}_{\mathbb Z_2}P_p=h,\qquad
 \operatorname{Tor}(P_p)\simeq C_2^{e_p-1},\\
 W_p^{\rm sign}:=\operatorname{Tor}(T_p)
           \simeq\mathbb F_2[s]/(s^{e_p}-1),\qquad
 \operatorname{Tor}(P_p)=(s-1)W_p^{\rm sign}.
 \end{gathered}
\]
The auxiliary superscript distinguishes this finite sign
module from the annihilator subspace \(W_p\) in the global
image theorem.
The ranks and torsion statements concern the actual compact
unit groups, not only their rational logarithmic spaces. The first-layer proposition says that for
\(p\in\mathcal A\) the specified maps
\[
 P_p/Q_pP_p
    \xrightarrow[\text{inclusion}]{\sim}T_p/Q_pT_p
    \xrightarrow[\overline\theta_p]{\sim}
               \mathscr M_p/\overline Q_p\mathscr M_p
\]
are isomorphisms, where
\[
 \begin{gathered}
 \theta_p(u)=(u-1)/2\bmod2\mathcal O_p,\\
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c
       =\bigoplus_{k=0}^{h-1}\mathbb F_2\beta_k
       \simeq\mathbb F_2[s]/(s^h-1),\\
 \beta_k=\overline\zeta_p^{\,g^k}
                  +\overline\zeta_p^{-g^k}.
 \end{gathered}
\]
These are the maps of
Proposition~\ref{prop-aq-cm-first-layer-test};
the inclusion map is not exchanged with the distinct
isomorphism induced by \(s-1\).

\subsection{The exact targets and first-layer maps}

\begin{proposition}[The three local cokernels]
\label{prop-aq-cm-three-local-cokernels}
All three primes belong to \(\mathcal A\).
Their compact targets, finite local cokernels, and residual
\(s\)-actions are
\begin{equation}
 \begin{array}{c|c|c|c}
 p&P_p&P_p/Q_pP_p&s\text{ on the last group}\\ \hline
 29&\mathbb Z_2^{14}
       &\mathbb F_2[\xi]/(\xi^3+\xi^2+1)&\xi\\
 113&\mathbb Z_2^{56}\times C_2^3
       &\mathbb F_2[\xi]/(\xi^3+\xi^2+1)&\xi\\
 163&\mathbb Z_2^{81}
       &\mathbb F_2[\xi]/(\xi^2+\xi+1)&\xi .
 \end{array}
 \label{eq-aq-cm-three-local-cokernels}
\end{equation}
The local cokernel identifications are the specified natural
first-layer maps, followed by \(s^k\mapsto\xi^k\).
The displayed decompositions of \(P_p\) as compact groups
are noncanonical.
\end{proposition} \sourcecredit{The exact polynomial-certificate proof and these specified local objects come from \cite[Proposition~33.1]{C5AArithmeticQuotient2026}.
Ewing already lists the primes \(29,113,163\) and ranks \(3,3,2\)
for his classical signature cokernels
\cite[\S4, final paragraph, p.~63]{C6AEwing1979}.
The following argument proves the stated integral operators
and maps; it does not identify an arithmetic image from those
historical ranks alone.}

\begin{proof}\label{prop:cm-three-local-cokernels-proof}\leavevmode\par
\textbf{Step 1: the generators and sign-module sizes.}
Primality of \(29,113,163\) follows by trial division by
the primes up to their respective square roots.
The prime divisors of \(28,112,162\) are respectively
\(\{2,7\},\{2,7\},\{2,3\}\).
The following modular values exclude every proper order:
\[
 \begin{array}{c|c|c|c}
 p&g&g^{(p-1)/2}&g^{(p-1)/q}
                    \text{ for the other prime divisor }q\\ \hline
 29&2&-1&2^4=16\quad(q=7)\\
 113&3&-1&3^{16}=49\quad(q=7)\\
 163&2&-1&2^{54}=104\quad(q=3).
 \end{array}
\]
For example \(2^7=12\) modulo \(29\), so
\(2^{14}=12^2=-1\).
Modulo \(113\), successive squaring gives
\[
 3^4=81,\quad3^8=7,\quad3^{16}=49,\quad3^{32}=28,
 \quad3^{56}=28\cdot49\cdot7=-1.
\]
Also \(3^{12}=7\cdot81=2\) modulo \(113\).
Thus \(3\) has order \(112\) and \(2=3^{12}\) has order
\(112/\gcd(112,12)=28\).
The values at \(163\) are also the order certificate in the period-square lemma.
It follows that
\[
 \begin{array}{c|rrrr}
 p&h&d_p&m_p&e_p\\ \hline
 29&14&28&1&1\\
 113&56&28&4&4\\
 163&81&162&1&1.
 \end{array}
\]

\textbf{Step 2: the actual canonical polynomials and their gcds.}
For a finite set \(I\) put \(E_I(X)=\sum_{j\in I}X^j\).
Computing the defining inverse residues and their
successive lower-half indicators gives
\begin{align}
 Q_{29}={}&-X+X^3-X^4+X^5-X^7+X^{10}-X^{11},
 \label{eq-aq-cm-q29}\\
 Q_{113}={}&-X^2+X^5-X^6+X^{13}-X^{15}+X^{16}-X^{19}
 \notag\\
 &+X^{21}-X^{22}+X^{23}-X^{24}+X^{26}-X^{30}
 \notag\\
 &+X^{37}-X^{39}+X^{45}-X^{47}+X^{52}-X^{53},
 \label{eq-aq-cm-q113}\\
 Q_{163}={}&E_{I_+}-E_{I_-}.
 \label{eq-aq-cm-q163}
\end{align}
where
\[
 \begin{split}
 I_+={}&\{2,4,9,13,16,18,20,25,27,31,35,42,44,49,
                              52,54,57,67,70,73\},\\
 I_-={}&\{1,3,5,11,15,17,19,22,26,28,32,38,43,47,50,
                              53,56,62,68,71,75\}.
 \end{split}
\]
In each case \(Q_p(1)=-1\).
These coefficients are reconstructed from the definition
in the additional exact control, not used there as the
input defining \(Q_p\).

Write \(F_p=X^h+1\) and
\[
 f_{29}=f_{113}=X^3+X^2+1,\qquad
 f_{163}=X^2+X+1.
\]
The following finite certificates are identities in
\(\mathbb F_2[X]/(\overline F_p)\):
\begin{equation}\label{eq-aq-cm-gcd-certificates}
                   E_{J_p}\overline Q_p=f_p,
\end{equation}
with
\[
 \begin{split}
 J_{29}={}&\{5,9,12\},\\
 J_{113}={}&\{10,11,12,13,18,19,21,23,24,25,26,29,34,35,
                                      37,40,45,48,52\},\\
 J_{163}={}&\{0,1,4,5,7,8,9,10,11,12,14,16,18,19,24,27,
                  31,34,41,42,44,45,\\
          &\hspace{8mm}47,48,50,51,54,55,61,62,66,69,74,79,80\}.
 \end{split}
\]
In addition, each \(f_p\) divides both
\(\overline Q_p\) and \(\overline F_p\).
These assertions can be checked by binary polynomial
division and cyclic convolution, reducing \(X^h\) to \(1\).
An exact polynomial calculation verifies each operation
and supplies the full coefficient output.

These are certificates of the exact polynomial, not just
its degree: divisibility gives
\((\overline Q_p,\overline F_p)\subseteq(f_p)\),
and the displayed product gives the opposite ideal
inclusion.  Therefore
\[
                 \gcd(\overline Q_p,\overline F_p)=f_p.
\]
In particular \(b_{29}=b_{113}=3\) and \(b_{163}=2\).
Both displayed polynomials have no root in
\(\mathbb F_2\); their degrees three and two imply
irreducibility.
This argument permits repeated factors in
\(\overline F_p\), as occur at \(29\) and \(113\).

\textbf{Step 3: the signed integral certificate at \(29\).}
Let
\[
             A_{29}=X^2(1+X^2+X^3+X^4)(1+X^7).
\]
Signed convolution, with \(X^{14}=-1\), gives
\begin{equation}\label{eq-aq-cm-29-integral-certificate}
                  Q_{29}A_{29}=-2(1+2X^{13})
                         \quad\text{in }\mathcal R_{29}.
\end{equation}
The complete coefficient vector is
\((-2,0,\ldots,0,-4)\).
The factor \(1+2X^{13}\) is a unit of the finite free,
two-adically complete ring \(\mathcal R_{29}\):
its inverse is the convergent geometric series.
Consequently \(2\mathcal R_{29}\subseteq Q_{29}\mathcal R_{29}\).
After tensoring with \(\mathbb Q_2\) the identity gives an
inverse for \(Q_{29}\), so its determinant is nonzero.
The integral cokernel is killed by two, and reduction gives
\[
 \mathcal R_{29}/Q_{29}\mathcal R_{29}
     \simeq\mathbb F_2[X]/(\overline F_{29},\overline Q_{29})
     =\mathbb F_2[X]/(f_{29}).
\]
Its order is \(2^3\), so \(v_2(\mathcal D_{29})=3\).

\textbf{Step 4: the signed integral certificate at \(113\).}
Define
\[
 A_{113}=E_{A_+}+2E_{A_2}-E_{A_-},
\]
where
\[
 \begin{split}
 A_+={}&\{1,5,7,12,14,21,22,23,26,28,29,35,36,37,
                                         42,43,47,49,50,51\},\\
 A_2={}&\{3,17,24,39,45,48,52,53,55\},\\
 A_-={}&\{0,2,8,9,15,16,19,30,33,40,44,54\}.
 \end{split}
\]
The exact signed convolution has constant coefficient \(6\)
and every other coefficient divisible by \(4\).
Thus
\begin{equation}\label{eq-aq-cm-113-integral-certificate}
           Q_{113}A_{113}\equiv2\pmod{4,X^{56}+1}.
\end{equation}
Equivalently, in \(\mathcal R_{113}\),
\[
                    Q_{113}A_{113}=2(1+2B)
                                  \quad\text{for some }B\in\mathcal R_{113}.
\]
The factor \(1+2B\) is a unit by the same completeness
argument.  Therefore \(2\mathcal R_{113}\subseteq
Q_{113}\mathcal R_{113}\), and \(Q_{113}\) becomes invertible
over \(\mathbb Q_2\).
Reduction and the exact gcd certificate show
\[
       \mathcal R_{113}/Q_{113}\mathcal R_{113}
                      \simeq\mathbb F_2[X]/(f_{113}).
\]
This proves \(v_2(\mathcal D_{113})=3\).
No square-free hypothesis at residue characteristic two
is used in this argument.

\textbf{Step 5: the unramified quadratic component at \(163\).}
Integer polynomial division gives
\begin{equation}\label{eq-aq-cm-163-integral-certificate}
             Q_{163}(X)\equiv2(X+1)\pmod{X^2-X+1}.
\end{equation}
Put \(r(X)=X^2-X+1\).
It divides \(X^3+1\), which divides \(X^{81}+1\), since
\(81/3=27\) is odd.
Modulo two, the derivative of \(X^{81}+1\) is \(X^{80}\),
relatively prime to \(X^{81}+1\).
Thus \(\overline F_{163}\) is square-free, and
\(\overline r=f_{163}\) is relatively prime to the
reduction of \(F_{163}/r\).
Lifting this coprimeness gives the integral decomposition
\[
 \mathcal R_{163}\simeq
 \mathbb Z_2[X]/(r)\ \times\ \mathbb Z_2[X]/(F_{163}/r).
\]
The first ring is the unramified quadratic integer ring:
\(\overline r=X^2+X+1\) is irreducible and separable.
On this factor \(Q_{163}\) is exactly \(2(X+1)\), and
\(X+1\) is a unit because it is nonzero modulo
\(\overline r\).
On the other factor, the exact gcd certificate says that
\(Q_{163}\) is invertible modulo two; it is therefore
a unit of that finite free complete ring.
It follows that
\[
          \mathcal R_{163}/Q_{163}\mathcal R_{163}
                    \simeq\mathbb F_2[X]/(X^2+X+1),
          \qquad v_2(\mathcal D_{163})=2.
\]
The determinant is nonzero on both factors.

\textbf{Step 6: no finite sign factor is lost.}
At \(29\) and \(163\) the sign module has \(e_p=1\),
and the operator on it is the reduction of
\(Q_p(1)=-1\), hence the identity.
At \(113\), reducing on the actual four-sign module gives
\begin{equation}\label{eq-aq-cm-113-sign-inverse}
\begin{gathered}
 \overline Q_{113}=1+s^2+s^3\pmod{s^4-1},\\
 (1+s^2+s^3)(1+s+s^2)=1\pmod{s^4-1}.
\end{gathered}
\end{equation}
This explicit inverse is valid even though \(s^4-1\)
has repeated factors in characteristic two.
Thus \(Q_p\) is an automorphism of
\(W_p^{\rm sign}\) in every case, and \(t_p=0\).
Since it commutes with \(s-1\), it also is an
automorphism on \((s-1)W_p^{\rm sign}
=\operatorname{Tor}(P_p)\).
In particular all three signs in the \(113\) target
already belong to \(Q_{113}P_{113}\).
They must be retained in the target even though they
contribute no additional cokernel here.

Steps~2--6 prove
\[
 \begin{array}{c|rrr}
 p&v_2(\mathcal D_p)&b_p&t_p\\ \hline
 29&3&3&0\\
 113&3&3&0\\
 163&2&2&0 .
 \end{array}
\]
Every determinant is nonzero, so all three primes belong
to \(\mathcal A\).

\textbf{Step 7: the actual targets and the natural residual action.}
The compact abelian pro-two group \(P_p\) is a finitely
generated \(\mathbb Z_2\)-module: its open logarithmic
subgroup is a finite-rank lattice, and its quotient is finite. The rank and torsion computation, followed by
the structure theorem over \(\mathbb Z_2\), gives
\[
                 P_p\simeq\mathbb Z_2^h\times C_2^{e_p-1}.
\]
Such a splitting is noncanonical; no compatibility of
its two factors with a chosen Galois basis is asserted.
Substituting the values from Step~1 proves all three target entries. The first-layer maps now apply. Under \(s^k\mapsto\beta_k\), their residual target is
\[
 \mathscr M_p/\overline Q_p\mathscr M_p
    \simeq\mathbb F_2[X]/(X^h-1,\overline Q_p)
    =\mathbb F_2[X]/(f_p).
\]
Writing the image of \(X\) as \(\xi\), the actual map
sends
\[
 \theta_p(u)=\sum_k a_k\beta_k
        \quad\longmapsto\quad
        \sum_k a_k\xi^k
             \qquad(u\in P_p),
\]
and induces the isomorphism on \(P_p/Q_pP_p\).
Multiplication by \(s\) sends this class to \(\xi\)
times the class, so the final column is the specified
action, not merely an abstract group of the same order.
The orders of \(\xi\) are \(7,7,3\), respectively.
This proves every original clause.
\end{proof}

\subsection{Signed determinants and local group orders}

The exact determinant calculation for Proposition~\ref{prop-aq-cm-first-layer-test} uses the
canonical inverse-residue polynomial and the signed shift
matrix on \(\mathbb Z_2[X]/(X^h+1)\).
It gives the exact signed integers
\[
 \begin{aligned}
 \mathcal D_{29}&=4520,\\
 \mathcal D_{113}&=1028233560187751537651440165000,\\
 \mathcal D_{163}&=40176902897933369663096255063282475371772362696316.
 \end{aligned}
\]
They are positive in these three cases.
These integers are not the finite local group orders,
which are their two-primary parts \(8,8,4\).
The present proof obtains their required valuations from
the short integral certificates, independently of these large
integer values.
In particular it never replaces the signed shift
\(X^h=-1\) by an unsigned cyclic shift over \(\mathbb Z_2\).

\space
\section{An exact period-product identity at conductor 163}
\label{sec:period-products-conductor-163}
\label{sec:c6-cm163-period-source}

Let \(\zeta\) be a primitive \(163\)-rd root of unity and set
\[
 s(\zeta)=\zeta^2,\qquad
 H_0=\langle8\rangle\subset(\mathbb Z/163)^\times,\qquad
 H_i=2^iH_0\quad(i\in\mathbb Z/3).
\]
Put
\[
 \vartheta_i=\sum_{a\in H_i}\zeta^a,\qquad
 \epsilon_k=\zeta^{2^k}+\zeta^{-2^k},\qquad
 U_i=\prod_{j=0}^{26}\epsilon_{i+3j},\qquad
 v_i=5+\vartheta_{i+1}.
\]
\begin{lemma}[Exact real-unit period squares]
\label{lem-aq-cm-163-period-squares}
For \(i\in\mathbb Z/3\), one has the identity of real units
\begin{equation}\label{eq-aq-cm-163-period-square}
 \prod_{j=0}^{26}(\zeta^{2^i8^j}+\zeta^{-2^i8^j})
                         =-(5+\vartheta_{i+1})^2.
\end{equation}
\end{lemma}

\begin{proof}\proofanchor{lem:cm-period-squares-proof}
\subsection{The three real periods}

Trial division by the primes at most \(\sqrt{163}\) proves that
163 is prime. Exact modular exponentiation gives
\[
       2^{54}=104,\qquad 2^{81}=-1,\qquad 2^{162}=1
                                  \pmod {163}.
\]
The only prime divisors of 162 are two and three. These identities
therefore imply \(\operatorname{ord}_{163}(2)=162\), and hence
\[
          |H_0|=54,\qquad 8^{27}=-1,\qquad
          H_0\ \sqcup\ H_1\ \sqcup\ H_2
                         =(\mathbb Z/163)^\times.
\]
The first 27 powers of eight, in order, are
\[
\begin{gathered}
1,8,64,23,21,5,40,157,115,105,25,37,133,86,\\
36,125,22,13,104,17,136,110,65,31,85,28,61.
\end{gathered}
\]
Their negatives give the other 27 powers. In particular each
\(H_i\) is stable under negation, each \(\vartheta_i\) is real,
and
\[
                         \vartheta_0+\vartheta_1+\vartheta_2=-1.
\]
The automorphism \(s\) cyclically permutes these periods.
Also \(U_{i+3}=U_i\): multiplication of the exponents by eight
shifts the product by one position, and its new final factor
equals its old first factor because \(8^{27}=-1\).
Thus both indices in the asserted identity are genuinely modulo three.

\subsection{Integer multiplication certificates}

All the following computations take place in the finite free
integer module
\[
                     R=\mathbb Z[X]/(X^{163}-1).
\]
For \(i\in\mathbb Z/3\) set \(S_i=\sum_{a\in H_i}X^a\).
The coefficient of \(X^t\) in \(S_iS_j\) is exactly
\[
                         \#\{a\in H_i:t-a\in H_j\}.
\]
Multiplication of all exponents by \(H_0\) makes this coefficient
constant on each nonzero coset. Counting with the displayed
residue list gives the complete four-coefficient table
\[
\begin{array}{c|rrrr}
       &0&H_0&H_1&H_2\\ \hline
 S_0^2 &54&20&17&16\\
 S_1^2 &54&16&20&17\\
 S_0S_1&0&17&16&21 .
\end{array}
\]
After \(X=\zeta\), this is the full period table
\[
\begin{aligned}
 \vartheta_0^2
      &=54+20\vartheta_0+17\vartheta_1+16\vartheta_2,\\
 \vartheta_1^2
      &=54+16\vartheta_0+20\vartheta_1+17\vartheta_2,\\
 \vartheta_0\vartheta_1
      &=17\vartheta_0+16\vartheta_1+21\vartheta_2.
\end{aligned}
\]

For the product define its integer coefficients recursively by
\[
 c_0(t)=
 \begin{cases}1&t=0,\\0&t\ne0,\end{cases}
 \qquad
 c_{j+1}(t)=c_j(t-8^j)+c_j(t+8^j)\quad(0\le j<27),
\]
where every argument is reduced modulo 163.
Induction on \(j\) proves that these are exactly the coefficients
of the first \(j\) symmetric binomials; no rounding or division occurs.
The final coefficient vector is constant on the three \(H_0\)-cosets
because the final product is invariant under exponent multiplication
by eight. The computed identity is
\[
 \prod_{j=0}^{26}(X^{8^j}+X^{-8^j})
       =823364+823427S_0+823413S_1+823426S_2
                                      \quad\text{in }R.
\]
Its augmentation is
\[
               823364+54(823427+823413+823426)=2^{27}.
\]
An exact program keeps every one of the 163 coefficients,
not only this augmentation.

Substitution \(X=\zeta\), followed by subtracting \(823426\)
times \(1+\vartheta_0+\vartheta_1+\vartheta_2=0\), gives
\[
                            U_0=-62+\vartheta_0-13\vartheta_1.
\]
The second row of the period table gives, independently of that
product reduction,
\[
 \begin{aligned}
 -(5+\vartheta_1)^2
   &=-25-10\vartheta_1-\vartheta_1^2\\
   &=-79-16\vartheta_0-30\vartheta_1-17\vartheta_2\\
   &=-62+\vartheta_0-13\vartheta_1.
 \end{aligned}
\]
This proves the desired equality for \(i=0\).
Applying \(s\) and \(s^2\) proves the other two.

There is also a compact form of the same certificate, which was
checked coefficient by coefficient for each \(i\):
\[
 \prod_{j=0}^{26}
    (X^{2^i8^j}+X^{-2^i8^j})+(5+S_{i+1})^2
        =823443\,\Phi_{163}(X)\quad\text{in }R.
\]
This follows from the preceding tables and records the exact
multiple killed when \(X\) is specialized to a primitive root.
It is the same integer method, not a second independent proof.

\subsection{The real-unit assertion}

Every factor \(e(a)=\zeta^a+\zeta^{-a}\), \(a\not\equiv0\),
is an algebraic integer and is real.
Writing \(\eta=\zeta^{2a}\) gives
\[
                         e(a)=\zeta^{-a}(1+\eta).
\]
The usual norm argument is immediate:
\(N_{\mathbb Q(\zeta)/\mathbb Q}(1+\eta)=\Phi_{163}(-1)=1\).
For completeness there is an explicit integral inverse:
\[
                  (1+\eta)^{-1}
                     =-\sum_{r=0}^{80}\eta^{2r+1}.
\]
Indeed multiplying by \(1+\eta\) gives
\(-\sum_{j=1}^{162}\eta^j=1\).
Therefore every factor, and every \(U_i\), is a unit.

The element \(v_i=5+\vartheta_{i+1}\) is a real algebraic integer.
Since \(v_i^2=-U_i\) is a unit, it too is a unit; explicitly,
\[
                              v_i^{-1}=-v_iU_i^{-1}.
\]
This completes the whole real-unit assertion of the original lemma.
The result places \(U_i\) in the circular-unit group and \(v_i\)
in the full real-unit group. It supplies no assertion that these
two groups coincide, nor any arithmetic-image conclusion at 163.

\end{proof} \begingroup \microtypesetup{protrusion=false} \paragraph{Proof method and source.} The integer coefficient certificate is the method of \cite[Lemma~33.3]{C5AArithmeticQuotient2026}.
The complete residue lists, multiplication tables and all coefficients
were regenerated from their definitions in exact integer arithmetic.
The displayed recurrence and its complete coefficient identity are
the certificate; no numerical embedding or CM-image theorem is used.
The square roots \(5+\vartheta_{i+1}\) are established here as
units of the full real field.  Membership in its circular-unit
subgroup is not an additional conclusion of the lemma.
\par\endgroup
\space
\section{The complete images at 29 and 113 and the arithmetic image at 163}
\label{sec:cm-finite-images}

The local three-dimensional quotients at \(29\) and \(113\) have injective
full real-unit maps. A reciprocal-polynomial signature argument proves this
without a class-number assumption. A distinct Frobenius calculation explicitly
supplies the residual generators. At \(163\), the period-square identities
instead make the entire two-dimensional real-unit map zero. Exact dyadic
corrections give every permitted scalar with all other coordinates and
invariant quadratic characters simultaneously trivial.

\sourcecredit{The finite-prime statements and the Frobenius and period methods are those of \cite[Theorems~33.2 and~33.4]{C5AArithmeticQuotient2026}.
The reciprocal-signature derivation uses the integral circular comparison of
Proposition~\ref{prop-aq-cm-circular-unit-comparison}; its finite-index input is used at the scope of Ewing's theorem. The Frobenius proof uses
\citet[Theorem~8.1 and Remark~8.3, pp.~638--639]{C5AOtsubo2016} through the
actual integral Fermat quotient. Both complete methods are given below.}

\subsection{The actual groups and the specified local quotients}

Let \(G=\widehat{\mathrm{GT}}\) and let \(H\) be its actual
arithmetic subgroup. Retain the positive marked multiplier
\(\lambda\), rational Kummer coordinates \(\rho_r\), full
based primary actions \(\Phi_\ell\), and corrected harmonic and cubic frames of the mixed-inertia component Proposition~\ref{prop-aq-cm-mixed-inertia}. Put
\[
\begin{gathered}
 M=\ker\lambda,\qquad
 N=M\cap\ker\rho_2,\qquad
 D=M\cap\bigcap_{r\ {\rm prime}}\ker\rho_r,\\
 R_D=D\cap\ker\Phi_2,\qquad
 X_2=\operatorname{Hom}_{\mathrm{cts}}(N,\F_2)^G,\\
 V_D=D\cap\bigcap_\ell\ker\Phi_\ell
       \cap\ker d_{(3)}
       \cap\ker T_{\rm odd}\cap\ker W_{\rm odd},\\
 R_{\rm quad}
   =R_D\cap\ker\mathfrak t_2
        \cap\bigcap_{q\geq5}\ker\nu_q
        \cap\bigcap_{\substack{r<q\\r,q\ {\rm odd}}}\ker\xi_{r,q},
 \qquad
 V_{\rm quad}=V_D\cap R_{\rm quad}.
\end{gathered}
\]
The defect \(d_{(3)}\), the frame projections, and the quadratic
characters here are the actual normalized maps in that component.
The scalar \(h_q\), for an odd prime \(q\), is the principal
two-adic part of the actual compact-cover action of degree \(q\)
on \(M\). In particular it is a continuous homomorphism on
every subgroup considered below.

For \(p\geq5\), write \(h=(p-1)/2\), choose the specified
primitive residue \(g\) modulo \(p\), and put
\[
\begin{gathered}
 K_p=\Q(\zeta_p),\qquad K_p^+=\Q(\zeta_p+\zeta_p^{-1}),\qquad
 \mathcal O_p=\Z_2\otimes\Z[\zeta_p],\\
 s(\zeta_p)=\zeta_p^g,\qquad c=s^h,\qquad
 U_p=1+2\mathcal O_p,\\
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad
 P_p=(s-1)T_p .
\end{gathered}
\]
An integral group-ring operator acts multiplicatively on units;
in particular \((s-1)(u)=s(u)/u\). Its action on a residue
module is additive. The automorphism \([a]\) sends
\(\zeta_p\) to \(\zeta_p^a\). Thus \([2]=s^r\) for the
appropriate exponent \(r\).

Let \(\varphi_k\), of period \(2h\), be one when the least
positive residue of \(g^{-k}\) is at most \(h\), and zero
otherwise. The canonical polynomial is
\[
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k.
\]
Set
\[
\begin{gathered}
 \mathcal R_p=\Z_2[X]/(X^h+1),\qquad
 \mathcal D_p=\det(Q_p\mid\mathcal R_p),\\
 d_p=\operatorname{ord}_p(2),\qquad m_p=(p-1)/d_p,\qquad
 e_p=
 \begin{cases}
 m_p,&d_p\text{ even},\\
 m_p/2,&d_p\text{ odd},
 \end{cases}\\
 b_p=\deg\gcd(\overline Q_p,X^h-1),\qquad
 t_p=\deg\gcd(\overline Q_p,X^{e_p}-1).
\end{gathered}
\]
Bars and these monic gcds are over \(\F_2\).
The prime class \(\mathcal A\) is defined by
\(\mathcal D_p\neq0\), \(t_p=0\), and \(v_2(\mathcal D_p)=b_p\). The first-layer and residual-operator results
Proposition~\ref{prop-aq-cm-first-layer-test} and Lemma~\ref{lem-aq-cm-residual-operators} give, for \(p\in\mathcal A\),
the specified equivariant identifications
\begin{equation}\label{eq:cm-finite-natural-quotients}
\begin{split}
 \mathscr C_p=P_p/Q_pP_p
 &\xrightarrow[\text{inclusion}]{\sim}T_p/Q_pT_p\\
 &\xrightarrow{\ \overline\theta_p\ }
       \mathscr M_p/\overline Q_p\mathscr M_p,
 \qquad \theta_p(t)=\frac{t-1}{2}\bmod2\mathcal O_p,
\end{split}
\end{equation}
where
\[
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c
       =\bigoplus_{k=0}^{h-1}\F_2\beta_k
       \simeq\F_2[s]/(s^h-1),\qquad
 \beta_k=\overline\zeta_p^{\,g^k}
                  +\overline\zeta_p^{-g^k}.
\]
The basis correspondence sends \(s^k\) to \(\beta_k\).
Write \(\pi_p:\mathscr M_p\to\mathscr C_p\) for the
quotient using exactly \eqref{eq:cm-finite-natural-quotients}.
Both \(s-1\) and \(1+[2]\) are automorphisms of
\(\mathscr C_p\), and \(\dim_{\F_2}\mathscr C_p=b_p\).
These identifications include the finite signs in \(T_p\);
they are not identifications of only its logarithmic quotient. \subsubsection{The local data at the three primes}

The complete local proof Proposition~\ref{prop-aq-cm-three-local-cokernels}
establishes the following values:
\[
\begin{array}{c|rrrrrr}
 p&g&h&e_p&v_2(\mathcal D_p)&b_p&t_p\\ \hline
 29&2&14&1&3&3&0\\
 113&3&56&4&3&3&0\\
 163&2&81&1&2&2&0 .
\end{array}
\]
In particular all three primes belong to \(\mathcal A\).
With \(F_p=X^h-1\), that proof gives the exact gcds
\begin{equation}\label{eq:cm-finite-gcds}
 \gcd(\overline Q_p,F_p)=f_p,\qquad
 f_{29}=f_{113}=X^3+X^2+1,\qquad
 f_{163}=X^2+X+1.
\end{equation}
These are identities of monic polynomials, with the
corresponding ideal certificates; only their degrees
would not suffice for the arguments below. The same local calculation and the signs component
Proposition~\ref{prop-aq-cm-coinvariants-signs} and Proposition~\ref{prop-aq-cm-three-local-cokernels} give
\[
\begin{array}{c|c|c}
 p&P_p&\mathscr C_p\\ \hline
 29&\Z_2^{14}&\F_2[\xi]/(\xi^3+\xi^2+1)\\
 113&\Z_2^{56}\times C_2^3&\F_2[\xi]/(\xi^3+\xi^2+1)\\
 163&\Z_2^{81}&\F_2[\xi]/(\xi^2+\xi+1).
\end{array}
\]
The decompositions of \(P_p\) are noncanonical compact-group
decompositions. The quotient identifications are the natural
ones: in every row,
\begin{equation}\label{eq:cm-finite-natural-coefficients}
             \pi_p(\beta_k)=\xi^k,\qquad s\text{ acts by }\xi.
\end{equation}
At \(113\), \(Q_{113}\) is an automorphism of the finite
sign subgroup, so all three factors \(C_2\) lie in
\(Q_{113}P_{113}\). The subsequent image assertions
retain these factors.

\subsubsection{Real-unit classes and the arithmetic image theorem} Put \(E_p=\mathcal O_{K_p^+}^{\times}\), and define
\begin{equation}\label{eq:cm-finite-real-unit-map}
\begin{split}
 \mathscr K_p:\mathscr C_p^\vee
    &\longrightarrow E_p/(\{\pm1\}E_p^2),\\
 \ell&\longmapsto
 \left[\prod_{k=0}^{h-1}
  \left(\zeta_p^{g^k}+\zeta_p^{-g^k}\right)^{
                                      \ell(\pi_p\beta_k)}\right].
\end{split}
\end{equation}
The products are units in the full real field.
Let
\[
                   W_p=(\ker\mathscr K_p)^\perp
                              \subseteq\mathscr C_p
\]
for the perfect evaluation pairing. Here \(W_p\) is the
annihilator, not the finite sign subgroup of \(T_p\).

The checked global image theorem Theorem~\ref{thm-aq-cm-global-image}, used as a complete component, gives \begin{equation}\label{eq:cm-finite-arithmetic-upper}
 h_p(R_{\rm quad}\cap H)
   =h_p(V_{\rm quad}\cap H)
   =\{u\in P_p:\overline u\in W_p\}.
\end{equation}
It supplies more than this equality: every value on the
right has an actual arithmetic preimage in \(V_{\rm quad}\)
with all other odd-prime scalar coordinates one and all
characters of \(X_2\) zero. The proof of that component
also checks the degree-three coordinate directly.
We use its explicit construction, rather than infer simultaneous lifting from a statement of density. Here are the exact construction facts needed. Choose \(a_p\in I_p\subseteq G_{\Q}\) with
\(\lambda(a_p)\bmod p=g\), and let
\(e_2\in\widehat\Z\) have coefficient one at two and zero
at every odd prime. With
\([x,y]=xyx^{-1}y^{-1}\), set
\begin{equation}\label{eq:cm-finite-mixed-word}
        \mathsf w_p(b)=[a_p,[a_p,b]^{e_2}]
                          \qquad (b\in G_{K_p}).
\end{equation}
The powers are taken in the closed procyclic subgroup.
For the actual scalar
\(\alpha_b=\rho_{J_p,2}(b)\) on the Jacobian of
\(t^2-t=w^p\), mixed inertia Proposition~\ref{prop-aq-cm-mixed-inertia} gives
\begin{equation}\label{eq:cm-finite-word-properties}
\begin{gathered}
 \mathsf w_p(b)\in V_{\rm quad}\cap H,\qquad
 \chi(\mathsf w_p(b))=0\quad(\chi\in X_2),\\
 h_q(\mathsf w_p(b))=1\quad(q\geq5,\ q\neq p),\\
 h_p(\mathsf w_p(b))
       =(s-1)^2\operatorname{pr}_{U_p}(\alpha_b).
\end{gathered}
\end{equation}
The specified dyadic subfamily \(b=b(v)\), \(v\in U_p\),
has
\[
 \alpha_{b(v)}=\Phi_p^*(v),\qquad
 \Phi_p^*=\sum_{a=1}^{h}[a^{-1}],\qquad
       (s-1)^2\Phi_p^*(U_p)=Q_pP_p .
\]
These are identities on full unit groups, including signs.
Thus each value in \(Q_pP_p\) has a preimage of the form
\(\mathsf w_p(b(v))\).

The same word has degree-three scalar one. Indeed,
\(a_p\) fixes \(K_3\) because \(p\geq5\), and
\([a_p,b]^{e_2}\) has multiplier one and therefore also
fixes \(K_3\). Their degree-three compact-cover operators
commute in the scalar centralizer of the deck operator,
so their commutator is one. This is the degree-three
argument already included in Theorem~\ref{thm-aq-cm-global-image}.

Finally let \(F=K_p(i,2^{1/p})\). The arithmetic residue
calculation in that component gives, for \(b\in G_F\),
\[
 \alpha_b\in U_p,\qquad
 A_p(b)=\frac{\alpha_b-1}{2}\bmod2\mathcal O_p
              \in\mathscr M_p,\qquad
                 \pi_p A_p(G_F)=W_p .
\]
The actual comparison between the compact-cover action
and the Jacobian action, the descent normalization,
and the exact square-class intersection for the full
real units remain imported from that checked component.
They are not re-proved in this derivation.

\subsection{A signature test using reciprocal polynomials}

We first make explicit the coefficient dual and the
operator needed on it. Let \(C_p^{\rm circ}\) denote
the circular-unit subgroup of \(E_p\), and put
\[
 B_p=C_p^{\rm circ}/(\{\pm1\}(C_p^{\rm circ})^2),\qquad
 I_p^{\rm aug}=\ker(\operatorname{aug}:\mathscr M_p\to\F_2). \] The circular-unit comparison Proposition~\ref{prop-aq-cm-circular-unit-comparison}
uses
\[
 U_a=\frac{\zeta_p^a-\zeta_p^{-a}}{\zeta_p-\zeta_p^{-1}}
\]
and gives an isomorphism
\[
 \mathcal V_p:I_p^{\rm aug}\xrightarrow{\sim}B_p,\qquad
 \sum_k n_ks^k\longmapsto
                   \left[\prod_k U_{g^k}^{n_k}\right].
\]
Under this isomorphism, the classes with constant
signatures are exactly \(\mathcal V_p(\ker\overline Q_p)\).
Signatures are taken modulo the constant sign vector,
as required by the quotient by \(\{\pm1\}\).

Let \(\iota(s)=s^{-1}\), and write
\(\overline Q_p^*=\iota(\overline Q_p)\) as an operator
on the cyclic module \(\mathscr M_p\). For
\(\ell\in\mathscr C_p^\vee\), set
\[
             m_\ell=\sum_{k=0}^{h-1}\ell(\pi_p\beta_k)s^k.
\]
With the coefficient pairing
\(\langle m,n\rangle=\sum_km_kn_k\), this identifies
\begin{equation}\label{eq:cm-finite-coefficient-dual}
       \mathscr C_p^\vee
           \xrightarrow{\sim}\ker\overline Q_p^*
                            \subseteq\mathscr M_p.
\end{equation}
The full-real-unit map is exactly
\begin{equation}\label{eq:cm-finite-circular-factor}
 \mathscr K_p(\ell)=j_p\mathcal V_p((1+[2])m_\ell),
 \qquad
 j_p:B_p\longrightarrow E_p/(\{\pm1\}E_p^2).
\end{equation}
The vector here is unreversed. It is not replaced by
the coefficient-reversed vector used for a different
identification with positive circular-unit classes.

\begin{lemma}[Reciprocal separation detects the full-unit class]
\label{lem:cm-finite-signature-separation}
Suppose \(p\in\mathcal A\) and
\[
              \ker\overline Q_p\cap
                    \ker\overline Q_p^*=\{0\}
                       \quad\text{in }\mathscr M_p.
\]
Then \(\mathscr K_p\) is injective.
\end{lemma}
A full real square has constant signatures. The circular comparison therefore
places the transformed coefficient vector in two reciprocal kernels; their
trivial intersection detects the unit class.

\begin{proof}\label{lem:cm-finite-signature-separation-proof}\leavevmode\par
Write \([2]=s^r\) on the cyclic residue module and \(S=1+s^r\). The residual-operator lemma makes \(S\) an automorphism of \(\mathscr C_p\).
Its adjoint under the coefficient pairing is
\[
                          S^\dagger=1+s^{-r},
 \qquad
             \langle S^\dagger m,n\rangle
                          =\langle m,Sn\rangle .
\]
The perfect pairing between
\(\ker\overline Q_p^*\) and \(\mathscr C_p\) therefore
makes \(S^\dagger\) an automorphism of
\(\ker\overline Q_p^*\). For example, if
\(S^\dagger m=0\), the corresponding functional
vanishes on \(S\mathscr C_p=\mathscr C_p\), hence is
zero. The space is finite, so injectivity implies
bijectivity. Multiplication by \(s^r\) preserves the
space and is invertible, and
\[
                            S=s^rS^\dagger .
\]
It follows that \(1+[2]\) itself is also an automorphism
of this coefficient-dual space.

Now let \(\mathscr K_p(\ell)=0\), and put
\(m=m_\ell\) and \(n=(1+[2])m\).
The augmentation of \(n\) is zero, because \([2]\)
permutes the coefficients. Also
\(\overline Q_p^*n=0\), since the operators commute.
Thus \(\mathcal V_p(n)\) is defined.
By \eqref{eq:cm-finite-circular-factor}, a unit representing
this circular-unit class is a sign times a square of
a full real unit. Its signs at all real embeddings are therefore constant. The signature description gives \(\overline Q_p n=0\).
Consequently \(n\) lies in the displayed intersection
of kernels and is zero. Invertibility of \(1+[2]\)
on \(\ker\overline Q_p^*\) gives \(m=0\), and
\eqref{eq:cm-finite-coefficient-dual} gives \(\ell=0\).

This argument only uses the signatures of full real
squares. It needs no assertion that a full real
square root is circular, and no parity assumption
on the circular-unit index in the full unit group.
\end{proof}

\subsection{The full images at 29 and 113}

For a set \(\Lambda\) of odd primes different from \(p\),
with no finiteness assumption, define
\[
 R_\Lambda=R_{\rm quad}\cap\bigcap_{q\in\Lambda}\ker h_q,
 \qquad
 V_\Lambda=V_{\rm quad}\cap R_\Lambda .
\]
This includes the specified family with scalar indices
at least five. If the degree-three scalar is included
among the restrictions, the exact word construction
above already makes it one.

\begin{theorem}[The full images at 29 and 113]
\label{thm-aq-cm-29-113-full-images}
For \(p=29\) and \(p=113\), the map \(\mathscr K_p\)
is injective. For every set \(\Lambda\) as above,
\[
 h_p(R_\Lambda)=h_p(V_\Lambda)
    =h_p(R_\Lambda\cap H)=h_p(V_\Lambda\cap H)=P_p.
\]
Every \(u\in P_p\) has an actual arithmetic preimage
\(w\in V_{\rm quad}\cap H\) such that
\[
 h_p(w)=u,\qquad
 h_q(w)=1\quad(q\text{ odd},\ q\neq p),\qquad
                  \chi(w)=0\quad(\chi\in X_2).
\]
\end{theorem}
The reciprocal polynomials have an explicit Bézout identity. This proves
injectivity on the actual residue modules. The global criterion supplies each
residue, and an exact dyadic correction supplies the desired whole scalar.

\begin{proof}\label{thm:cm-29-113-signature-proof}\leavevmode\par
In both cases let
\[
                f=X^3+X^2+1,\qquad
                f^\vee=X^3f(X^{-1})=X^3+X+1. \] The exact gcd identity \eqref{eq:cm-finite-gcds} implies that, as operators on
\(\mathscr M_p=\F_2[s]/(s^h-1)\),
\[
 \overline Q_p m=0\ \Longrightarrow\ f(s)m=0.
\]
Indeed, an ideal certificate writes \(f\) as a
polynomial multiple of \(\overline Q_p\) modulo
\(X^h-1\). Applying the involution \(s\mapsto s^{-1}\)
to that certificate gives
\[
 \overline Q_p^*m=0\
        \Longrightarrow\ s^{-3}f^\vee(s)m=0
        \Longrightarrow f^\vee(s)m=0 .
\]
The inverse power is a unit because \(s^h=1\).
The exact polynomial identity
\begin{equation}\label{eq:cm-finite-reciprocal-bezout}
                      (1+X)f+Xf^\vee=1
                                      \quad\text{in }\F_2[X]
\end{equation}
now shows that a vector killed by both
\(\overline Q_p\) and \(\overline Q_p^*\) is zero.
This proves the hypothesis of
Lemma~\ref{lem:cm-finite-signature-separation}, and hence
injectivity of \(\mathscr K_p\) for both primes.
The argument remains valid for the repeated factors
of \(X^{14}-1\) and \(X^{56}-1\) in characteristic two;
no semisimplicity assumption has been used.

The kernel of \(\mathscr K_p\) is zero, so its
annihilator is all of \(\mathscr C_p\):
\[
                               W_p=\mathscr C_p.
\]
Equation~\eqref{eq:cm-finite-arithmetic-upper} therefore gives
the arithmetic image \(P_p\). We next give the exact
lift with all the simultaneous requirements.

Fix \(u\in P_p\), and let
\(\overline u\in\mathscr C_p=P_p/Q_pP_p\)
be its natural quotient class. Since \(s-1\) is an
automorphism of \(\mathscr C_p\), choose
\[
                       \eta=(s-1)^{-2}\overline u. \] The equality \(\pi_pA_p(G_F)=W_p=\mathscr C_p\)
provides an actual \(b\in G_F\) with
\(\pi_pA_p(b)=\eta\). Set \(w_1=\mathsf w_p(b)\).
Since \(\alpha_b\in U_p\), the exact scalar formula is
\[
                h_p(w_1)=(s-1)^2\alpha_b.
\]
The first-layer map on principal units is additive
and equivariant, so this value has quotient class
\[
                     (s-1)^2\pi_pA_p(b)=\overline u .
\]
Thus
\[
                        \delta=u\,h_p(w_1)^{-1}\in Q_pP_p .
\]
Choose \(v\in U_p\) with
\[
                       (s-1)^2\Phi_p^*(v)=\delta . \] Such a \(v\) exists by the full-unit image identity. The corresponding actual dyadic element
\(b(v)\) gives \(w_2=\mathsf w_p(b(v))\) with
\(h_p(w_2)=\delta\). Consequently the explicit
two-word preimage
\begin{equation}\label{eq:cm-finite-full-preimage}
                     w=\mathsf w_p(b)\mathsf w_p(b(v))
\end{equation}
satisfies \(h_p(w)=u\).

Each factor in \eqref{eq:cm-finite-full-preimage} is an
arithmetic element of \(V_{\rm quad}\), has every
other odd-prime scalar equal to one, and is killed
by every character in \(X_2\).
The degree-three coordinate was checked above.
All these properties persist in their product:
the scalar maps are homomorphisms on \(M\), the
characters are homomorphisms on \(N\), and both
factors belong to \(V_{\rm quad}\subseteq N\).
This proves the asserted exact preimage clause.
In particular this same \(w\) belongs to
\(V_\Lambda\cap H\) for every possible \(\Lambda\)
simultaneously, including infinite sets.

The full-GT upper bound comes from the actual
coinvariants/signs component Proposition~\ref{prop-aq-cm-coinvariants-signs}:
\[
                         h_p(R_{\rm quad})\subseteq P_p .
\]
Combining it with the constructed arithmetic preimages
gives the inclusion chains
\[
\begin{gathered}
 P_p\subseteq h_p(V_\Lambda\cap H)
      \subseteq h_p(V_\Lambda)
      \subseteq h_p(R_\Lambda)\subseteq P_p,\\
 h_p(V_\Lambda\cap H)
      \subseteq h_p(R_\Lambda\cap H)\subseteq P_p.
\end{gathered}
\]
Every inclusion is therefore an equality. At \(113\)
this is the entire group \(\Z_2^{56}\times C_2^3\);
the dyadic correction covers its finite signs as
part of \(Q_{113}P_{113}\). Thus the proof gives the
full compact target and not only its torsion-free
quotient.
\end{proof}

\subsection{The real-unit map and arithmetic image at 163}

Now take \(p=163\), \(g=2\), \(h=81\), and write
\[
 \varepsilon_k=\zeta_{163}^{\,2^k}
                   +\zeta_{163}^{-2^k}.
\]
Let \(H_0=\langle8\rangle\subset(\Z/163)^\times\),
\(H_i=2^iH_0\) for \(i\) modulo three, and set
\[
 \vartheta_i=\sum_{a\in H_i}\zeta_{163}^a,\qquad
 U_i=\prod_{j=0}^{26}\varepsilon_{i+3j},\qquad
                         v_i=5+\vartheta_{i+1}. \] The complete period-square identity
Lemma~\ref{lem-aq-cm-163-period-squares} is the equality of real units
\begin{equation}\label{eq:cm-finite-period-squares}
                           U_i=-v_i^2
                         \qquad(i\in\Z/3).
\end{equation}
In particular every \(v_i\) is a unit of the full
real field. No assertion about its belonging to
the circular-unit subgroup is needed.

\begin{lemma}\label{lem:cm163-unit-map-zero}
The map \(\mathscr K_{163}\) is zero on its
two-dimensional domain.
\end{lemma}
\begin{proof}\label{lem:cm163-unit-map-zero-proof}\leavevmode\par
The natural local quotient is
\[
                  \mathscr C_{163}
                       =\F_2[\xi]/(\xi^2+\xi+1),
 \qquad \pi_{163}\beta_k=\xi^k .
\]
It is two-dimensional. For
\(\ell\in\mathscr C_{163}^{\vee}\), put
\(a_i=\ell(\xi^i)\), \(i=0,1,2\), with representatives
\(a_i\in\{0,1\}\). The relation
\(\xi^2+\xi+1=0\) gives
\[
                    a_0+a_1+a_2=0\quad\text{in }\F_2.
\]
Also \(\xi^3=1\), so the coefficient vector
\(\ell(\pi_{163}\beta_k)\), \(0\leq k<81\), is
exactly three-periodic with these entries.
Partitioning all 81 factors into their three
residue classes gives the exact unit product
\[
 \prod_{k=0}^{80}\varepsilon_k^{\,\ell(\pi_{163}\beta_k)}
             =U_0^{a_0}U_1^{a_1}U_2^{a_2}.
\]
The integer \(a_0+a_1+a_2\) is even. By
\eqref{eq:cm-finite-period-squares}, the last product is
\[
             (-1)^{a_0+a_1+a_2}
                       (v_0^{a_0}v_1^{a_1}v_2^{a_2})^2
                 =(v_0^{a_0}v_1^{a_1}v_2^{a_2})^2 .
\]
Its square root is a full real unit. Hence its
class in \(E_{163}/(\{\pm1\}E_{163}^2)\) is zero,
which is exactly \(\mathscr K_{163}(\ell)=0\).

For explicit bases, take the two functionals whose
values on \(1,\xi\) are \((1,0)\) and \((0,1)\).
Their three coefficient bits are \((1,0,1)\) and
\((0,1,1)\), and their unit products are respectively
\[
                U_0U_2=(v_0v_2)^2,\qquad
                U_1U_2=(v_1v_2)^2 .
\]
Their sum gives \(U_0U_1=(v_0v_1)^2\).
This exhibits the vanishing on every member of
the domain with the stated natural coefficients.
\end{proof}

\begin{theorem}[The arithmetic image at 163]
\label{thm-aq-cm-163-arithmetic-image}
The real-unit map \(\mathscr K_{163}\) is zero on
its two-dimensional domain. For every set \(\Lambda\)
of other odd-prime scalar indices, finite or infinite,
\[
 h_{163}(R_\Lambda\cap H)
        =h_{163}(V_\Lambda\cap H)
        =Q_{163}P_{163},
 \qquad
 [P_{163}:Q_{163}P_{163}]=4,\qquad
 P_{163}\simeq\Z_2^{81}.
\]
Every element of this arithmetic image has an
actual arithmetic preimage in \(V_{\rm quad}\)
whose other odd-prime scalar coordinates are all one.
\end{theorem}
\begin{proof}\label{thm:cm163-arithmetic-image-proof}\leavevmode\par
Lemma~\ref{lem:cm163-unit-map-zero} gives
\(\ker\mathscr K_{163}=\mathscr C_{163}^\vee\).
The pairing is perfect, so its annihilator is
\[
                                W_{163}=0 . \] The arithmetic upper bound \eqref{eq:cm-finite-arithmetic-upper} therefore gives
\[
 h_{163}(R_{\rm quad}\cap H)
          =h_{163}(V_{\rm quad}\cap H)
          =Q_{163}P_{163}.
\]
In particular every additionally restricted
arithmetic image is contained in this group.

Conversely let \(u\in Q_{163}P_{163}\). The dyadic range identity supplies
\(v\in U_{163}\) such that
\[
                        (s-1)^2\Phi_{163}^*(v)=u .
\]
For its actual dyadic arithmetic element \(b(v)\),
the single word
\begin{equation}\label{eq:cm-finite-163-preimage}
                        w=\mathsf w_{163}(b(v))
\end{equation}
belongs to \(V_{\rm quad}\cap H\) and has
\(h_{163}(w)=u\). Every other odd-prime scalar
is one, including degree three. Its \(X_2\)-characters are also zero by the same word calculation. Thus this actual element belongs to
\(V_\Lambda\cap H\) for every \(\Lambda\) at once.
It proves both reverse inclusions and the entire preimage clause. Finally the natural quotient is \[
                 P_{163}/Q_{163}P_{163}
                         \simeq\F_2[\xi]/(\xi^2+\xi+1),
\]
of order four. The local target calculation gives
\(P_{163}\simeq\Z_2^{81}\): its rank is 81 and its
finite sign subgroup has order \(2^{e_{163}-1}=1\).
This proves the exact index and compact-group
assertions.
\end{proof}

\subsection{Exactness and topology}

The same constructed preimage works for every imposed
set of other-prime kernels. No limiting choice of
different arithmetic elements for increasing finite
sets is required. All original groups are compact,
all scalar and character maps are continuous, and
arbitrary intersections of their kernels are closed.
Their arithmetic intersections are compact as well,
because \(H\) is the compact image of \(G_{\Q}\).
The scalar images above are therefore closed
subgroups, and the equalities are equalities of
the actual compact groups.

The full-GT equality in Theorem~\ref{thm-aq-cm-29-113-full-images}
uses the arithmetic lower bound together with the
full-GT upper bound \(h_p(R_{\rm quad})\subseteq P_p\).
Theorem~\ref{thm-aq-cm-163-arithmetic-image} is an arithmetic
image statement and uses the more precise arithmetic
upper bound of the global theorem.

\subsection{The complete Frobenius proof at 29 and 113} \sourcecredit{The finite Frobenius choices, complete count formula and tables, principal projection, two residue calculations, and dyadic adjustment are those of the proof of \cite[Theorem~33.2]{C5AArithmeticQuotient2026}.
The arithmetic homology formula is
\citet[Theorem~8.1 and Remark~8.3, pp.~638--639]{C5AOtsubo2016},
with the integral Fermat quotient and deck convention checked
in the Frobenius argument for Theorem~\ref{thm-aq-cm-global-image}. The mixed-inertia, first-layer, sign, and residual operator inputs are used at their original scope.
The earlier signature proof supplies the unit-map injectivity;
the alternative deduction from Theorem~\ref{thm-aq-cm-global-image}
is recorded explicitly below.}

We compute the positive-character Jacobi scalar at two degree-one primes,
remove its odd Teichmuller factor, and exhibit a basis in the specified residual
quotient. The actual mixed-inertia construction and a dyadic correction then
supply every full scalar with all simultaneous vanishings.

\begin{proof}[Frobenius proof]\label{thm:cm-29-113-frobenius-proof}\leavevmode\par
\paragraph{1. The actual scalar and the primary interface.}
Retain
\[
 C_p:\ t^2-t=w^p,\qquad J_p=\operatorname{Jac}(C_p),
 \qquad K_p=\mathbb Q(\zeta_p),
\]
with the covariant deck action
\((w,t)\mapsto(\zeta_pw,t)\) on \(T_2J_p\). The compact-cover comparison differs from this
actual action on \(G_{K_p}\) by an odd \(\mu_p\)-character.
Thus its principal projection agrees with that of the
actual Tate scalar; this does not assert equality before
removing the odd factor.

The precise Fermat quotient behind the primary input is
\[
 F_p:\ u^p+v^p=1
   \longrightarrow C_p,\qquad
 (u,v)\longmapsto(t=u^p,w=-uv).
\]
Indeed \((-uv)^p=u^{2p}-u^p\).
Its group is the anti-diagonal subgroup
\[
 D=\{(u,v)\mapsto(\zeta_p^ru,\zeta_p^{-r}v):r\bmod p\}.
\]
The push-pull identities \(f_*f^*=[p]\) and
\(f^*f_*=\sum_{\gamma\in D}\gamma_*\)
identify the \(D\)-invariant summand integrally at the
coefficient prime two, since \(p\) is a unit in \(\mathbb Z_2\).
The invariant Fermat components are \((a,a)\);
the \((1,1)\)-component has positive deck eigenvalue
\(\zeta_p\), in the stipulated covariant convention.

Take \(\ell=2p+1\), so \((p,\ell)=(29,59)\) or \((113,227)\).
Trial division proves that these two \(\ell\) are primes.
The identities \(2^p=-1\bmod\ell\) and \(2^2\ne1\bmod\ell\),
together with primality of \(p\), give order \(2p\) for \(2\).
Hence \(4\) has order \(p\), and there is a degree-one prime
\(\mathfrak l\) of \(K_p\) at which \(\zeta_p\) reduces to \(4\).
For the positive residue character,
\[
 \chi:\mathbb F_\ell^\times\longrightarrow\mu_p,\qquad
 \chi(x)\bmod\mathfrak l=x^2,
\]
one therefore has \(\chi(2)=\zeta_p\).
Extend \(\chi\) by \(\chi(0)=0\).

Otsubo's theorem applies over \(K_p\), which contains \(\mu_p\).
It has no requirement that this field contain \(i\);
the coefficient prime two is different from \(\ell\),
and \(\mathfrak l\nmid p\).
For an arithmetic Frobenius lift \(b\in G_{K_p}\), the
actual Tate scalar is
\begin{equation}
 J=-\sum_{x\in\mathbb F_\ell}\chi(x)\chi(1-x)
   =-\sum_{j=0}^{p-1}n_j\zeta_p^j,
 \label{eq-aq-cm-jacobi-counts}
\end{equation}
In the primary convention, geometric Frobenius on the
inverse-index cohomology component has eigenvalue
\(j_p^{-1,-1}\).
The duality and Tate twist in Remark~8.3 give arithmetic
Frobenius on the positive homology component the scalar
\(\ell/j_p^{-1,-1}=j_p^{1,1}\).
Thus neither an inverse residue character nor an omitted
norm factor occurs in \eqref{eq-aq-cm-jacobi-counts}.
The equality is in the whole dyadic coefficient algebra,
through all its embeddings, and
\[
                           Jc(J)=\ell.
\]
The finite point-count control below checks the global
minus sign; the primary comparison is still required
to identify the individual deck component.

\paragraph{2. Every count and the full principal projection.}
Let \(n_j\) be the number of \(x\) contributing
\(\zeta_p^j\) in the sum without its initial minus sign.
The kernel of \(\chi\) is \(\{1,-1\}\).
Thus the two possible nonzero values of \(x(1-x)\)
with character \(\zeta_p^j\) are \(2^j\) and \(-2^j\).
Each equation \(x(1-x)=a\) has
\(1+\varepsilon_\ell(1-4a)\) solutions, where
\(\varepsilon_\ell\) is the quadratic character, extended
by zero at zero.
Consequently
\begin{equation}
 n_j=2+\varepsilon_\ell(1-2^{j+2})
          +\varepsilon_\ell(1+2^{j+2}),
 \qquad
 \varepsilon_\ell(u)\equiv u^p\pmod\ell.
 \label{eq-aq-cm-count-formula}
\end{equation}
The integer \(\varepsilon_\ell(u)\) is selected in
\(\{0,1,-1\}\).
This specifies each count without any analytic approximation.
The only zero discriminant occurs at \(j=p-2\);
there the other discriminant is \(2\), which is a nonsquare
because \(2\) is primitive.
Thus \(n_{p-2}=1\), and every other count is \(0,2,\) or \(4\).
The full zero and four sets are
\[
\begin{array}{c|l}
(p,n_j)&j\\ \hline
(29,0)&4,5,9,13,14,24,26\\
(29,4)&7,10,17,19,22,23,25\\[1mm]
(113,0)&0,9,15,16,17,21,24,28,38,46,56,57,59,62,70,73,75,77,\\
 &80,82,96,97,98,101,102,107,108,110\\
(113,4)&3,5,20,25,33,35,42,43,44,45,49,55,58,61,68,69,72,78,\\
 &79,83,86,87,90,91,95,99,103,105 .
\end{array}
\]
An exact program computes these counts twice:
directly from the finite-field character and independently
from \eqref{eq-aq-cm-count-formula}.
The two lists agree at every index, with total \(\ell-2\).

Since \(\sum_{j=0}^{p-1}\zeta_p^j=0\),
subtracting the common coefficient two gives the
integer cyclotomic equality
\begin{equation}\label{eq-aq-cm-jacobi-integral}
 J=\zeta_p^{p-2}
       +2\sum_{n_j=0}\zeta_p^j
       -2\sum_{n_j=4}\zeta_p^j.
\end{equation}
It follows exactly, before reduction, that
\begin{equation}
 \delta=\zeta_p^2J=1+2r,\qquad
 r=\sum_{n_j=0}\zeta_p^{j+2}
           -\sum_{n_j=4}\zeta_p^{j+2}.
 \label{eq:cm-finite-principal-projection}
\end{equation}
Thus \(\delta\in U_p=1+2\mathcal O_p\).
The residue of \(J\) in each unramified dyadic factor
is the residue of the odd root \(\zeta_p^{-2}\).
Uniqueness of the Teichmuller decomposition therefore
proves
\[
                      \operatorname{pr}_{U_p}(J)=\delta
\]
as an equality of full principal units, including signs.
In particular \(J\) itself must not be used as a principal unit. Let \(a=a_p\) be the inertia element with \(\lambda(a)\bmod p=g\), and let \(s=[g]\).
The exact mixed-word identity gives
\begin{equation}
 w=w_p(b)=[a,[a,b]^{e_2}]\in V_{\rm quad}\cap H,
 \qquad
 h_p(w)=(s-1)^2\delta.
 \label{eq-aq-cm-frobenius-word}
\end{equation}
Here \(g=2\) at \(29\) and \(g=3\) at \(113\).
One must not assume \(\delta\in T_p\):
its norm is \(\delta c(\delta)=\ell\ne1\).
Nevertheless the first difference belongs to \(T_p\),
since
\[
 ((s-1)\delta)c((s-1)\delta)
       =\frac{s(\delta c(\delta))}{\delta c(\delta)}=1.
 \]
The second difference therefore belongs to \(P_p=(s-1)T_p\).
This justifies applying the natural first-layer map to
the actual word.

\paragraph{3. The natural residue at \(29\).}
On all of \(U_p\), the additive first principal layer is
\(\theta_U(1+2r)=\overline r\).
Its homomorphism law follows by multiplying modulo four.
Therefore
\[
 \theta_p((s-1)^2\delta)
          =(s-1)^2\overline r=\overline r+s^2\overline r.
\]
Using \eqref{eq:cm-finite-principal-projection} and the complete \(29\)
table, the right side is
\[
                   \beta_2+\beta_{11}+\beta_{12}+\beta_{13},
 \qquad
 \beta_a=\overline\zeta_{29}^{\,a}
                     +\overline\zeta_{29}^{-a}.
\]
In the ordered cyclic basis \(\beta_{2^k}\), this is
\[
                            s+s^4+s^7+s^{11}. \] The local-table identification is the natural one:
\[
 \mathscr C_{29}=P_{29}/Q_{29}P_{29}
       \simeq\mathbb F_2[\xi]/(\xi^3+\xi^2+1).
\]
Reducing the displayed polynomial gives \(1+\xi\).
Conjugation by \(a\) multiplies the scalar residue by \(s\).
Hence the words \(w,awa^{-1},a^2wa^{-2}\) have natural
quotient values
\[
                       1+\xi,\qquad \xi+\xi^2,\qquad1.
\]
These are a basis: their coordinate vectors relative to
\(1,\xi,\xi^2\) have rank three over \(\mathbb F_2\).
This uses the fixed inclusion/first-layer identification,
not an arbitrarily changed quotient coordinate.

\paragraph{4. The logarithmic residue at \(113\), and its coordinates.} Use the extended logarithm \[ \mathcal L(u)=\tfrac12\log(u^2),\qquad
 L(u)=\frac{\mathcal L(u)}2\bmod2\mathcal O_{113}.
\]
For \(u=1+2r\) one has \(u^2=1+4(r+r^2)\).
The convergent logarithm on \(1+4\mathcal O_{113}\)
therefore gives
\[
                           L(u)=\overline r+\overline r^2.
\]
The remaining coefficients are divisible by two after
the indicated division; their convergence and integrality
are the already checked residual-operator lemma.
This fixes the meaning of the source's notation
\(\log(u)/2\) on the full principal-unit group.
It does not discard its finite signs without justification.

If \(u\) is a rational odd unit, then \(r\in\mathbb Z_2\)
and \(\overline r+\overline r^2=0\).
Since \(\delta c(\delta)=227\), the homomorphism and
equivariance laws give
\[
                 L(\delta)+c(L(\delta))=L(227)=0.
\]
Thus \(L(\delta)\) belongs to the invariant module
\(\mathscr M_{113}\), although \(\delta\) is not norm one.

In the basis
\(\beta_k=\overline\zeta_{113}^{\,3^k}
                     +\overline\zeta_{113}^{-3^k}\),
the support of \(\overline r+\overline r^2\) is exactly
\[
\begin{split}
\mathcal I=\{&
0,1,2,5,7,12,14,15,16,17,18,20,22,24,26,28,\\
&33,34,38,39,40,41,43,45,46,49,50,55\}.
\end{split}
\]
This follows by doubling every exponent in \(r\), adding
modulo two, and pairing the residues \(a,-a\). Using the natural residual polynomial, \[
 \pi_{113}L(\delta)=\sum_{k\in\mathcal I}\xi^k
                  =1+\xi+\xi^2,\qquad
              \xi^3+\xi^2+1=0.
\]
The exact logarithmic comparison on \(T_{113}\) is
\[
                         \overline L=(1+[2])\overline\theta.
\]
Here \(3^{12}=2\bmod113\), so \([2]=s^{12}\).
The element \(\xi\) has order seven, and
\[
                      1+\xi^{12}=1+\xi^5=\xi.
\]
Thus the logarithmic detector is an isomorphism on
the residual quotient, with explicit multiplier \(\xi\)
relative to the natural first-layer map.
Using \eqref{eq-aq-cm-frobenius-word},
\[
 \pi_{113}L(h_{113}(w))
       =(\xi-1)^2(1+\xi+\xi^2)=1.
\]
The next two conjugates have detector values \(\xi,\xi^2\),
which are a basis.
In the fixed natural first-layer coordinates, the same
three classes are instead
\[
                           \xi^6,\qquad1,\qquad\xi,
 \qquad \xi^6=\xi^2+\xi.
\]
These too form a basis, and multiplication by \(\xi\)
gives precisely the stated logarithmic values.
No identification of these two coordinate systems is silently made. The finite-sign inverse gives \[ \overline Q_{113}=1+s^2+s^3,\qquad
 \overline Q_{113}^{-1}=1+s+s^2
          \quad\text{on the sign module}.
\]
Consequently all signs of \(P_{113}\) already belong
to \(Q_{113}P_{113}\).
The detector's zero value on finite signs therefore
loses no quotient class.
At \(29\), \(P_{29}\) is torsion-free.

\paragraph{5. The source's exact adjustment to \(K_p(i)\).}
The arithmetic Frobenius has
\(\lambda_2(b)=\ell\equiv3\bmod4\), so it does not fix \(i\).
To retain the comparison directly over \(K_p(i)\),
choose a principal unit \(u\in U_p\) satisfying
\[
              N_{K_p\otimes\mathbb Q_2/\mathbb Q_2}(u)
                      \equiv3\pmod4.
\]
Such a unit exists without any extra norm hypothesis.
In one unramified factor, choose a residue element of
trace one to \(\mathbb F_2\), lift it to \(x\), and set
that factor of \(u\) to \(1+2x\), all other factors to one.
The finite-field trace is onto, and expansion of the
norm gives
\[
                       N(1+2x)\equiv1+2\operatorname{Tr}(x)
                                  \equiv3\pmod4. \] The actual dyadic reciprocity Lemma~\ref{lem-aq-cm-reflex-inertia}
supplies the product \(b(u)\in G_{K_p}\) of its local inertia
elements, with actual Tate scalar \(\Phi_p^*(u)\).
Polarization and the identity
\(\Phi_p^*+c\Phi_p^*=\sum_{\gamma\in\Gamma_p}\gamma\)
give the exact equality
\[
                         \lambda_2(b(u))=N(u).
\]
Hence \(b'=b\,b(u)^{-1}\) fixes \(K_p(i)\).
The Tate scalar is multiplicative on \(G_{K_p}\), so
\[
 h_p(w_p(b'))=
 h_p(w_p(b))\,\bigl((s-1)^2\Phi_p^*(u)\bigr)^{-1}.
\]
The correcting factor belongs to \(Q_pP_p\), by the integral reflex and mixed-inertia identities.
Thus the residual basis is unchanged.
This step explains exactly why the original Frobenius
need not itself lie in \(G_{K_p(i)}\), while all the
displayed residue classes can also be realized by
parameters in that subgroup.
No replacement of an actual inertia image by a formal
reflex character occurs.

\paragraph{6. Exact full images and every simultaneous vanishing.}
Let \(z_0,z_1,z_2\) be the three conjugate Frobenius words
at either prime.
By the complete mixed-inertia proposition they lie in
\(V_{\rm quad}\cap H\), have scalar one at every other
degree \(q\geq5\), and are killed by every character in
\[
                    X_2=\operatorname{Hom}_{\rm cts}
                                   (N,\mathbb F_2)^G.
\]
For the conjugates these properties persist because
\(V_{\rm quad}\) is normal, the scalar kernel condition
is invariant under its cyclotomic action, and every
character in \(X_2\) is \(G\)-invariant.
All the conjugating elements are themselves arithmetic.

If the degree-three coordinate is included in the specified
odd-prime family, it is also one.
Inertia at \(p\geq5\) fixes \(K_3\), and
\([a,b]^{e_2}\) has cyclotomic character one and therefore
also fixes \(K_3\).
The compact-cover normalizer identity places both
degree-three operators in the scalar centralizer of the
deck action.
That centralizer is commutative, since the degree-three
module is free of rank one over \(\mathcal O_3\).
Their commutator is one.
This is the same checked additional coordinate argument
as in the complete global-image comparison; no new
degree-two scalar is being postulated.

Now fix any \(v\in P_p\).
The three computed residue classes form a basis of
\(\mathscr C_p=P_p/Q_pP_p\).
Choose coefficients \(\epsilon_j\in\{0,1\}\) so that
\[
 z=\prod_{j=0}^2z_j^{\epsilon_j}
       \quad\text{satisfies}\quad
                  h_p(z)\equiv v\pmod{Q_pP_p}.
\]
Then \(v h_p(z)^{-1}\in Q_pP_p\).
The unrestricted dyadic word family realizes
the entire subgroup \(Q_pP_p\), including its finite signs.
It supplies \(y\in V_{\rm quad}\cap H\) with
\[
                         h_p(y)=v h_p(z)^{-1},
\]
and all the same off-coordinate and character vanishings.
The actual product \(zy\) realizes \(v\) exactly and
satisfies every required vanishing simultaneously.
The character assertion follows from the homomorphism
law on \(N\), which contains both factors.

In particular one actual preimage lies in the kernels
of all the other prime scalar maps at once.
It lies in any chosen intersection of those kernels,
including an infinite intersection. The upper bound \(h_p(R_{\rm quad})\subseteq P_p\)
then proves equality for all four images: the abstract
\(R_{\rm quad}\) and \(V_{\rm quad}\) intersections, and
both their arithmetic intersections.
The argument uses exact finite-quotient lifting followed
by one exact dyadic correction, not a density assertion.

\paragraph{7. The unit-map conclusion and the dependency in the cited proof.}
The signature calculation in the initial part of this
derivation proves injectivity of \(\mathscr K_{29}\) and
\(\mathscr K_{113}\) directly in the full real-unit group
modulo signs and squares.
Together with the full images and exact preimages just
proved, this establishes every sentence of Theorem~\ref{thm-aq-cm-29-113-full-images}.

For completeness, the Frobenius proof of \cite[Theorem~33.2]{C5AArithmeticQuotient2026} deduces
that injectivity instead from Theorem~\ref{thm-aq-cm-global-image}.
Its exact stated image formula identifies
\[
 h_p(R_{\rm quad}\cap H)/Q_pP_p
                  =(\ker\mathscr K_p)^\perp.
\]
The left side has just been proved to be all of
\(\mathscr C_p\); finite perfect duality therefore gives
\(\ker\mathscr K_p=0\).
This is the precise additional theorem import used in
the source's final sentence.
The Frobenius image construction above uses the checked
Otsubo interface from that comparison, but not the
global-image conclusion itself.
Retaining both this last original deduction and the
already complete signature deduction keeps their
different dependencies explicit.
\end{proof}

\subsection{Exact finite arithmetic certificates}

The known-answer calibration is
\[
             (p,\ell)=(5,11),\qquad
             (n_0,\ldots,n_4)=(2,4,0,1,2).
\]
It gives \(J=\zeta_5^3+2\zeta_5^2-2\zeta_5\) and
thirteen points on the smooth proper curve
\(t^2-t=w^5\) over \(\mathbb F_{11}\).
The geometric control counts all affine pairs directly
and then adds the unique point at infinity.
For odd \(p\), that point is rational because completing
the square gives
\((2t-1)^2=1+4w^p\), of odd degree \(p\) in \(w\).
The same direct counts at the target primes give
\[
\begin{array}{c|r|r|r}
(p,\ell)&\#C_p(\mathbb F_\ell)&\operatorname{Tr}_{K_p/\mathbb Q}(J)
 &\ell+1+\operatorname{Tr}(J)\\ \hline
(5,11)&13&-1&11\\
(29,59)&61&-1&59\\
(113,227)&3&225&453 .
\end{array}
\]
Indeed
\[
 \operatorname{Tr}(J)=(\ell-2)-pn_0,\qquad
 \ell+1-\operatorname{Tr}(J)=3+pn_0.
\]
The last table column is the prediction after changing
the actual Jacobi sign; it disagrees in every case,
although \(Jc(J)=\ell\) would survive that error.
This adverse control therefore tests a sign which the
norm alone could not detect.

A second adverse check uses the unnormalized \(J\).
Its residue is \(\zeta_p^{-2}\ne1\), so
\((J-1)/2\) is not integral in the cyclotomic ring.
The program detects this at every tested prime.
The required principal projection is essential.

The exact calculation returns the
displayed \(29\) basis
\((1+\xi,\xi+\xi^2,1)\), the \(113\) logarithmic basis
\((1,\xi,\xi^2)\), and its natural counterpart
\((\xi+\xi^2,1,\xi)\).
These finite checks do not prove Otsubo's theorem,
the deck orientation of a single CM component, a
number-field unit-group theorem, an infinite Galois
image, or the simultaneous mixed-inertia vanishings.
Those are supplied by the arguments above.
\space
\section{The integral lattice and circular square extension at conductor 163}
\label{sec-aq-circular163-units}

The local scalar lattice and the circular-unit lattice give two precise
integral descriptions at conductor \(163\). Integral idempotents separate
the two-dimensional local defect from its complementary lattice. The
specified period roots then enlarge the circular-unit group by exactly
four cosets and exhibit a character that does not extend along that inclusion.
All square maps below use the actual inclusions in the full real unit group.

\subsection{The actual local lattice}

\begin{proposition}[The conductor-163 lattice pair]
\label{prop-aq-cm-163-lattice-pair}
There are cyclotomic-stable free \(\mathbb Z_2\)-modules
\(B_2,L_{79}\) of ranks \(2,79\) such that
\[
          P_{163}=B_2\oplus L_{79},\qquad
          Q_{163}P_{163}=2B_2\oplus L_{79}.
\]
\end{proposition}
\sourcecredit{This is \cite[Proposition~33.5]{C5AArithmeticQuotient2026}, with its idempotent method.
The following argument supplies the actual-lattice
step from the already checked coefficient-ring
decomposition.}

The logarithm identifies the rational representation of the actual lattice.
Each integral idempotent component is then a rank-one lattice over an
unramified discrete valuation ring, so the exact operator remainder determines
the image on each component.

\begin{proof}\label{prop:cm163-lattice-pair-proof}\leavevmode\par
Write \(P=P_{163}\), \(T=T_{163}\), \(s(\zeta)=\zeta^2\).
The local proposition proves that \(P\) is torsion-free.
On the additive \(\mathbb Z_2\)-module underlying \(T\),
the norm-one condition gives \(s^{81}=-1\).
Thus \(P\) is a module over
\[
                         R=\mathbb Z_2[s]/(s^{81}+1).
\]
It is finitely generated over \(R\), since it is
finitely generated over \(\mathbb Z_2\).

It is necessary to identify its rational representation,
not merely its \(\mathbb Z_2\)-rank. The extended logarithm is equivariant, has
kernel exactly the finite signs, and has full lattice
image on \(T\):
\[
 4\mathcal O_{163}^-\subseteq\mathcal L(T)
           \subseteq2\mathcal O_{163}^-.
\]
Its restriction to \(P\) is injective because \(P\)
has no torsion.
Moreover
\[
                \mathcal L(P)=(s-1)\mathcal L(T).
\]
On the rational signed representation, \(s-1\) is
invertible, since
\[
        (s-1)(1+s+\cdots+s^{80})=s^{81}-1=-2.
\]
The signed basis
\(\zeta^{2^k}-\zeta^{-2^k}\), \(0\leq k<81\),
identifies \(\mathcal O_{163}^-\) with \(R\).
Consequently
\[
                    P\otimes\mathbb Q_2
                         \simeq R\otimes\mathbb Q_2
\]
as \(R\)-modules. In particular this is a rank-one
regular \(R\)-representation.

The reduction of \(s^{81}+1\) is square-free, so
\(R\) is a product of unramified discrete valuation
rings \(R_i\).
The corresponding integral idempotents \(e_i\)
decompose \(P\):
\[
                              P=\bigoplus_i e_iP.
\]
Each \(e_iP\) is a finitely generated torsion-free
rank-one \(R_i\)-module.
Torsion-freeness follows from its injection into
its one-dimensional vector space over
\(\operatorname{Frac}(R_i)\).
Since a discrete valuation ring is a principal ideal
domain, \(e_iP\) is free of rank one over \(R_i\).

Let \(e\) be the idempotent for the quadratic factor
\(s^2-s+1\), and set
\[
                       B_2=eP,\qquad L_{79}=(1-e)P.
\]
Their \(\mathbb Z_2\)-ranks are \(2\) and \(79\).
They are stable under \(s\), hence under the entire
cyclotomic Galois action.
The checked integral remainder
\[
                         Q_{163}(s)=2(s+1)
                         \quad\bmod(s^2-s+1)
\]
makes \(Q_{163}\) twice a unit on \(B_2\).
The exact residual gcd makes it a unit on every
other \(R_i\), hence on \(L_{79}\).
It follows that
\[
                         Q_{163}P=2B_2\oplus L_{79}.
\]
This proves both equalities on the actual lattice.
It uses no global-image theorem.
\end{proof}

The original proof writes \(t=-s\), so that
\(t^{81}=1\).
The quadratic factor then becomes \(t^2+t+1\).
This is the same integral idempotent decomposition,
with the signed variable change explicit.
The completed argument above adds the logarithmic
identification establishing rank one on every
integral component; a total-rank count alone would
not justify that conclusion.

\paragraph{An additive trace-zero model.}
One can also describe \(P_{163}/Q_{163}P_{163}\) as
\(\mathbb F_8^0\), the trace-zero subspace of
\(\mathbb F_8/\mathbb F_2\).
This is an additive \(C_3\)-module model, not a
field identification with \(\mathbb F_4\).
Indeed, Frobenius \(z\mapsto z^2\) preserves the
two-dimensional trace-zero subspace and has no
nonzero fixed vector there.
If \(0\ne z\in\mathbb F_8^0\), then \(z,z^2\)
are independent and \(z^4=z+z^2\).
The map
\[
             \mathbb F_2[\xi]/(\xi^2+\xi+1)
                    \longrightarrow\mathbb F_8^0,\qquad
             1\longmapsto z,\quad \xi\longmapsto z^2
\]
is therefore an equivariant additive isomorphism,
where \(s\) acts by multiplication by \(\xi\) on
the left and by Frobenius on the right.
Its choice of \(z\) is noncanonical; the natural
first-layer field presentation above remains fixed.

\subsection{The circular lattice and its square roots}

Retain \(\zeta=\zeta_{163}\), \(s(\zeta)=\zeta^2\), and
the fixed normalization
\[
 \eta_a=\zeta^{(1-a)/2}\frac{1-\zeta^a}{1-\zeta},
 \qquad
 \epsilon_k=\zeta^{2^k}+\zeta^{-2^k}\quad(0\leq k<81),
\]
where \(1/2\) in the exponent is interpreted modulo \(163\).
Then \(\eta_1=1\), \(\eta_{-a}=-\eta_a\), and \(C\)
is generated by \(-1\) and the \(\eta_a\) indexed
modulo sign.
With the earlier periods set
\[
 U_i=\prod_{j=0}^{26}\epsilon_{i+3j},\qquad
 v_i=5+\vartheta_{i+1},\qquad
 C^*=\langle C,v_0,v_1,v_2\rangle
           \subseteq\mathcal O_{K_{163}^+}^{\times}.
\]
Here \(U_i\) is a global real unit, not the local
principal-unit group \(U_{163}\).

\begin{proposition}[The conductor-163 circular lattice]
\label{prop-aq-circular163-lattice}
Sending the \(k\)-th standard vector to the class of
\(\epsilon_k\) gives an isomorphism
\begin{equation}
       \mathbb Z^{81}/\mathbb Z(1,\ldots,1)
                       \xrightarrow{\sim}C/\{\pm1\}.
       \label{eq-aq-circular163-lattice}
\end{equation}
Before passing to signs, the total product is
\begin{equation}
                          \prod_{k=0}^{80}\epsilon_k=-1.
                          \label{eq-aq-circular163-total-product}
\end{equation}
The three classes of \(U_0,U_1,U_2\) in
\(C/(\{\pm1\}C^2)\) are the three nonzero vectors
of an irreducible two-dimensional
\(\mathbb F_2[C_3]\)-module.
Their sole linear relation is their sum, and
\(s\) cycles them.

For \(C^*\) as defined above, the square map gives
an \(s\)-equivariant isomorphism
\begin{equation}
 C^*/C\xrightarrow{\sim}
       \langle[U_0],[U_1],[U_2]\rangle
           \subseteq C/(\{\pm1\}C^2),\qquad
 wC\longmapsto[w^2].
 \label{eq-aq-circular163-square-map}
\end{equation}
In particular \(C^*/C\simeq\mathbb F_2^2\).
\end{proposition} \sourcecredit{The full statement, normalized-ratio argument, period-support calculation, and square-map construction are those of \cite[Proposition~34.1]{C5AArithmeticQuotient2026}.
The circular-unit rank is the already checked
classical finite-index import
\cite[\S5, p.~64]{C6AEwing1979};
the exact real-unit roots are supplied by
Lemma~\ref{lem-aq-cm-163-period-squares}.}

The adjacent unit ratios generate the integral lattice and determine its
single relation with the exact sign. Disjoint supports identify the three
period classes. The real square roots then make the square map surjective,
and positivity proves its injectivity.

\begin{proof}\label{prop:circular163-lattice-proof}\leavevmode\par
First identify the unit normalization to which the rank theorem applies. For integer representatives \(a\), put
\(\tau=-\zeta^{82}=\exp(\pi i/163)\).
The sine generator satisfies
\[
 \theta_a=\tau^{1-a}\frac{1-\zeta^a}{1-\zeta}
                         =(-1)^{1-a}\eta_a.
\]
Thus the two generated groups, both including \(-1\), agree integrally. The finite-index theorem therefore gives
\(\operatorname{rank}(C/\{\pm1\})=80\), with no
class-number parity assumption.
The quotient is torsion-free, since the only
roots of unity in a totally real field are
\(\{\pm1\}\).

Direct division in the exact half-exponent convention gives
\[
  \frac{\eta_{4a}}{\eta_{2a}}
        =\zeta^{-a}\frac{1-\zeta^{4a}}{1-\zeta^{2a}}
        =\zeta^{-a}(1+\zeta^{2a})
        =\zeta^a+\zeta^{-a}.
\]
Consequently
\begin{equation}\label{eq-aq-circular163-ratio}
                  \epsilon_k
                      =\frac{\eta_{2^{k+2}}}{\eta_{2^{k+1}}}.
\end{equation}
There is no sign ambiguity in this equality.
Since \(2^{81}=-1\) modulo \(163\),
\[
 \prod_{k=0}^{80}\epsilon_k
          =\frac{\eta_{2^{82}}}{\eta_2}
          =\frac{\eta_{-2}}{\eta_2}=-1.
\]
Also
\[
                    \epsilon_{80}
                         =\frac{\eta_{-2}}{\eta_{-1}}
                         =\eta_2 .
\]
Starting from this generator and using the adjacent
ratios reconstructs every \(\eta_{2^j}\).
The powers of two enumerate every nonzero residue,
and \(\eta_{-a}=-\eta_a\).
Thus \(-1,\epsilon_0,\ldots,\epsilon_{80}\)
generate \(C\).

Let \(e_0,\ldots,e_{80}\) be the standard integral
basis and \(t=\sum_ke_k\).
The map \(\mathbb Z^{81}\to C/\{\pm1\}\) is onto
and kills \(t\), by the exact total product.
Its kernel has rank one, because the target has
rank \(80\).
Every kernel vector is therefore a rational multiple
of \(t\); its equal integral coordinates make this
multiple an integer.
The kernel is exactly \(\mathbb Zt\), proving the
first isomorphism integrally.

Reduction modulo two gives
\[
             C/(\{\pm1\}C^2)
                    \simeq\mathbb F_2^{81}/\mathbb F_2t.
\]
Set \(w_i=\sum_{j=0}^{26}e_{i+3j}\).
The supports of these three vectors are disjoint
and partition the coordinates.
Therefore \(\sum_i a_iw_i\) lies in the constant
line \(\mathbb F_2t\) exactly when
\(a_0=a_1=a_2\).
It follows that the three images \([U_i]\) are
nonzero and distinct, span a two-dimensional space,
and have the sole nontrivial relation
\([U_0]+[U_1]+[U_2]=0\).
The identity
\(s(\epsilon_k)=\epsilon_{k+1}\), with indices
modulo \(81\), makes \(s\) cycle these three
nonzero vectors.
Over \(\mathbb F_2\), a stable line would contain
one fixed nonzero vector; none exists.
The two-dimensional module is therefore irreducible,
and its action factors through \(C_3\). The period identity \(v_i^2=-U_i\in C\)
shows that every coset in \(C^*/C\) has order at
most two and every element of \(C^*\) has square
in \(C\).
Changing \(w\) by an element of \(C\) changes
\(w^2\) by a circular square, so the displayed
square map is well defined and is a homomorphism.
Its image is precisely the span of the three
\([U_i]\), because \(C^*/C\) is generated by
the \(v_iC\).

It is also injective.
If \(w^2\in\{\pm1\}C^2\), write \(w^2=\delta c^2\)
with \(c\in C\) and \(\delta=\pm1\).
Every real embedding makes \(w^2\) and \(c^2\)
strictly positive, so \(\delta=1\).
Then \(w/c=\pm1\), hence \(w\in C\).
This proves injectivity and the order-four
quotient assertion.
The exact sign relation is consistent:
\[
       -1=U_0U_1U_2=-(v_0v_1v_2)^2,
       \qquad v_0v_1v_2\in\{\pm1\}\subset C.
\]
Finally \(C^*\) is \(s\)-stable, since
\(s(v_i)=v_{i+1}\), and the square map commutes
with \(s\).
This proves the proposition.
\end{proof}

An alternative proof of injectivity uses the exact product relation. The group
\(C^*/C\) is generated by the three involutions \(v_iC\), whose product is one.
It therefore has order at most four. The square-map image has order four,
so the map is bijective. Neither argument claims \(C^*\) is the entire
real-unit group.
The statement concerns this specified subgroup
and its actual inclusion.

\subsection{A specified character that cannot extend}

\begin{corollary}[A circular character with no extension to \(C^*\)]
\label{cor-aq-circular163-character}
There is a homomorphism \(\ell:C\to\mathbb F_2\)
such that
\[
 \ell(-1)=0,\qquad
 \ell(\epsilon_0)=\ell(\epsilon_1)=1,\qquad
 \ell(\epsilon_k)=0\quad(2\leq k<81).
\]
It has
\[
                    (\ell(U_0),\ell(U_1),\ell(U_2))=(1,1,0)
\]
and has no extension to a homomorphism
\(C^*\to\mathbb F_2\).
\end{corollary} \sourcecredit{This is the specified character and nonextension argument of \cite[Corollary~34.2]{C5AArithmeticQuotient2026}, applied to the integral presentation and actual square roots just established.} \begin{proof}\label{cor:circular163-character-proof}\leavevmode\par The integral functional \[ \mathbb Z^{81}\longrightarrow\mathbb F_2,\qquad (n_0,\ldots,n_{80})\longmapsto n_0+n_1 \] kills \(t=(1,\ldots,1)\), since \(1+1=0\) in \(\mathbb F_2\).
It therefore descends through the proved integral
presentation to \(C/\{\pm1\}\), and then pulls
back to the required homomorphism on \(C\).
This gives all specified values, including
\(\ell(-1)=0\).
The product \(U_0\) includes \(\epsilon_0\) but not
\(\epsilon_1\); \(U_1\) includes \(\epsilon_1\)
but not \(\epsilon_0\); and \(U_2\) includes neither.
Thus their values are exactly \((1,1,0)\).

If a homomorphism on \(C^*\) extended \(\ell\),
it would kill every square, because its target
has exponent two.
But the actual equality \(v_0^2=-U_0\) gives
\[
                   0=\ell(v_0^2)
                       =\ell(-1)+\ell(U_0)=1,
\]
a contradiction.
This proves nonextension along the specified
inclusion \(C\subset C^*\).
No invariance condition on the character, or
larger unit-group assertion, is added.
\end{proof}

\space
\section{The conductor-163 orbit and its affine quotient}
\label{sec:cm163-mobius-quotient}

\subsection{Standing objects and the input} Fix a primitive \(163\)-rd root \(\zeta\), put
\[
 s(\zeta)=\zeta^2,\qquad
 H_0=\langle8\rangle\subset(\mathbb Z/163)^\times,\qquad
 H_i=2^iH_0,\qquad
 \vartheta_i=\sum_{a\in H_i}\zeta^a
 \quad(i\in\mathbb Z/3),
\]
and retain
\[
 U_i=\prod_{j=0}^{26}
       (\zeta^{2^i8^j}+\zeta^{-2^i8^j}),\qquad
                         v_i=5+\vartheta_{i+1}.
\]
Lemma~\ref{lem-aq-cm-163-period-squares} gives
\[
 \vartheta_0+\vartheta_1+\vartheta_2=-1,\qquad
 s(\vartheta_i)=\vartheta_{i+1},\qquad
                      v_i^2=-U_i.
\]
It proves that each \(U_i\) and each \(v_i\) is a real
algebraic unit.
The part of the multiplication table used here is
\begin{equation}
 \vartheta_j\vartheta_{j+1}
       =17\vartheta_j+16\vartheta_{j+1}+21\vartheta_{j+2}
       \qquad(j\in\mathbb Z/3).
 \label{eq:c6-mobius-period-input}
\end{equation}
The first identity is the already checked table row
for \(j=0\); applying \(s\) gives the other two.
Proposition~\ref{prop-aq-circular163-lattice} retains these same normalizations and the actual subgroup generated by the \(v_i\).

\begin{proposition}[The conductor-163 orbit and quotient]
\label{prop-aq-circular163-mobius}
For indices modulo three,
\begin{equation}
             v_iv_{i+1}=v_i-1,\qquad
             v_{i+1}=1-v_i^{-1}.
 \label{eq-aq-circular163-orbit}
\end{equation}
The three units are exactly the roots of
\begin{equation}
                       X^3-14X^2+11X+1,
 \label{eq-aq-circular163-polynomial}
\end{equation}
whose discriminant is \(163^2\).

On \(X=\mathbf P^1_{\mathbb Q}\setminus\{0,1,\infty\}\), let
\[
              T(v)=1-v^{-1},\qquad
              J(v)=\frac{v^3-3v+1}{v^2-v}.
\]
Then \(T\) has order three, and \(J:X\to\mathbf A^1_{\mathbb Q}\)
is its quotient morphism:
\begin{equation}
 \mathbb Q[v,v^{-1},(v-1)^{-1}]^{\langle T\rangle}
                                      =\mathbb Q[J].
 \label{eq-aq-circular163-quotient-ring}
\end{equation}
Its fiber over \(14\in\mathbf A^1(\mathbb Q)\) is
\begin{equation}
 J^{-1}(14)
   =\operatorname{Spec}
       \bigl(\mathbb Q[v]/(v^3-14v^2+11v+1)\bigr)
   \simeq\operatorname{Spec}\mathbb Q(v_0).
 \label{eq-aq-circular163-rational-fibre}
\end{equation}
Its geometric fiber consists of the three distinct
points \(\{v_0,v_1,v_2\}\), cycled by \(T\).
\end{proposition} \sourcecredit{The period-unit orbit and the exact localized quotient are \cite[Proposition~34.3]{C5AArithmeticQuotient2026}. The polynomial family is Shanks's simplest-cubic
family, in the coordinates described by \citet[p.~161, equations~(1.1)--(1.2)]
{C6AKimHwang2000}. The precise change of variables is given below.
The period multiplication and square identities are those of
Lemma~\ref{lem-aq-cm-163-period-squares}.}

We first compute the ordered orbit from the period table and derive its
irreducible cubic. The orbit sum gives the invariant coordinate. Polynomial
inverse formulas identify the whole localized coordinate ring, and averaging
identifies its invariant ring. Specializing the same formulas then gives the
scheme-theoretic fiber. An integral-closure argument provides a second proof
of the invariant-ring step.

\begin{proof}\label{prop:circular163-mobius-proof}\leavevmode\par
\paragraph{1. The actual ordered orbit, with its signs.}
Apply \eqref{eq:c6-mobius-period-input} at \(j=i+1\).
In the fixed real cyclotomic field,
\[
\begin{aligned}
 v_iv_{i+1}
  &=25+5\vartheta_{i+1}+5\vartheta_{i+2}
                +\vartheta_{i+1}\vartheta_{i+2}\\
  &=25+22\vartheta_{i+1}
                  +21\vartheta_{i+2}+21\vartheta_i\\
  &=25+21(\vartheta_0+\vartheta_1+\vartheta_2)
                  +\vartheta_{i+1}\\
  &=4+\vartheta_{i+1}=v_i-1. \end{aligned} \] The unit assertion gives \(v_i\ne0\).
Dividing this exact equality by \(v_i\) proves
\[
                            v_{i+1}=1-v_i^{-1}.
\]
Moreover \(v_i-1=v_iv_{i+1}\) is itself a unit;
in particular \(v_i\ne1\).
Thus each actual period unit gives a point of \(X\).
The index direction is unchanged:
\(s(v_i)=v_{i+1}=T(v_i)\).

The elementary symmetric functions can now be computed
without choosing numerical approximations.
First,
\[
                  v_0+v_1+v_2=15-1=14.
\]
Next, summing the three product identities gives
\[
             v_0v_1+v_1v_2+v_2v_0
                        =v_0+v_1+v_2-3=11.
\]
Finally, using two of them in their indicated order,
\[
             v_0v_1v_2=(v_0-1)v_2
                          =v_0v_2-v_2=-1.
\]
The sign of this norm is therefore exactly minus one.
Consequently
\begin{equation}
 \prod_{i=0}^2(Y-v_i)=Y^3-14Y^2+11Y+1.
 \label{eq:c6-mobius-actual-product}
\end{equation}

\paragraph{2. Irreducibility and the exact discriminant.}
Let \(f(Y)=Y^3-14Y^2+11Y+1\).
As a monic integer cubic with constant coefficient one,
it could have a rational root only at \(1\) or \(-1\).
But
\[
                         f(1)=-1,\qquad f(-1)=-25.
\]
Thus \(f\) is irreducible over \(\mathbb Q\).
In particular it is the minimal polynomial of \(v_0\)
and \([\mathbb Q(v_0):\mathbb Q]=3\).
Both other roots already lie in that field, by the
Möbius formulas \(v_1=1-v_0^{-1}\) and
\(v_2=(1-v_0)^{-1}\).

For a monic cubic \(Y^3+aY^2+bY+c\), its discriminant
is
\[
                  a^2b^2-4b^3-4a^3c-27c^2+18abc.
\]
Here the exact substitution gives
\[
\begin{aligned}
 \operatorname{disc}(f)
 &=(-14)^2\,11^2-4\,11^3
       -4(-14)^3-27+18(-14)\,11\\
 &=23716-5324+10976-27-2772\\
 &=26569=163^2.
\end{aligned}
\]
It is nonzero.
Thus the three roots in \eqref{eq:c6-mobius-actual-product}
are distinct, proving the complete root assertion.

\paragraph{3. The transformation on the punctured line.}
The coordinate ring of \(X\) is
\[
                          A=\mathbb Q[v,v^{-1},(v-1)^{-1}].
\]
The rational transformation \(T(v)=(v-1)/v\)
permutes the missing points
\[
                           0\longmapsto\infty
                              \longmapsto1\longmapsto0.
\]
It therefore restricts to an automorphism of \(X\).
Direct substitution gives
\[
              T^2(v)=\frac1{1-v},\qquad T^3(v)=v.
\]
Since \(T(v)\ne v\) as rational functions, its order is
exactly three.
Equivalently, on coordinate rings the automorphism is
the pullback \(F(v)\mapsto F(T(v))\);
this fixes the direction of the action being used.

The denominator of \(J(v)\) is invertible in \(A\),
so \(J\) is a regular function on \(X\) and defines
the displayed morphism to \(\mathbf A^1_{\mathbb Q}\).
Its most useful expression is the exact orbit sum
\begin{equation}
                J(v)=v+T(v)+T^2(v).
 \label{eq:c6-mobius-orbit-sum}
\end{equation}
Indeed the common denominator is \(v(v-1)\), and
the numerator of the right side is \(v^3-3v+1\).
The orbit sum is invariant under \(T\).

The corresponding pair sum and product are
\[
\begin{aligned}
 vT(v)+T(v)T^2(v)+T^2(v)v&=J(v)-3,\\
 vT(v)T^2(v)&=-1.
\end{aligned}
\]
For the first identity, each neighboring product is
the preceding term minus one:
\[
 vT(v)=v-1,\quad
 T(v)T^2(v)=T(v)-1,\quad
 T^2(v)v=T^2(v)-1.
\]
These are identities of rational functions, independent
of the conductor-163 specialization.
They give the orbit polynomial
\begin{equation}
 (Y-v)(Y-T(v))(Y-T^2(v))
                   =Y^3-JY^2+(J-3)Y+1
                   \quad\text{in }A[Y].
 \label{eq:c6-mobius-universal-orbit}
\end{equation}
In particular \(v\) is integral over \(\mathbb Q[J]\).

\paragraph{4. The full invariant ring.}
Put \(B=\mathbb Q[J]\subset A\).
The function \(J\) is nonconstant, for instance it has
a pole at \(v=0\).
Thus \(J\) is transcendental over \(\mathbb Q\), and
\(B\) is a polynomial ring in the indicated parameter.
Evaluating \eqref{eq:c6-mobius-universal-orbit} at \(Y=v\)
gives the exact relations
\begin{equation}
 \begin{split}
 v^{-1}&=-v^2+Jv-J+3,\\
 (v-1)^{-1}&=v^2+(1-J)v-2.
 \end{split}
 \label{eq:c6-mobius-inverse-certificates}
\end{equation}
The second follows as well by writing
\[
 v^3-Jv^2+(J-3)v+1
       =(v-1)\bigl(v^2+(1-J)v-2\bigr)-1.
\]
Consequently
\[
                                  A=B[v].
\]
The monic cubic relation reduces every element of
\(A\) to \(a+bv+cv^2\) for some \(a,b,c\in B\);
uniqueness is not needed for the following argument.
This also proves that \(A\) is finite over \(B\).

Every element of \(B\) is fixed by \(T\).
Conversely, let \(z=a+bv+cv^2\) be invariant.
Since three is invertible over \(\mathbb Q\), average
over the group:
\[
 z=\tfrac13\bigl(z+T(z)+T^2(z)\bigr).
\]
The trace of \(v\) in this expression is \(J\).
The two symmetric functions above give
\[
             v^2+T(v)^2+T^2(v)^2=J^2-2(J-3).
\]
Therefore the actual invariant \(z\) equals
\[
                a+\frac{bJ}{3}
                   +\frac{c}{3}(J^2-2J+6)\in B.
\]
This proves
\[
                              A^{\langle T\rangle}=B
\]
in the full localized coordinate ring.
No argument about invariance only in the fraction
field is substituted for this ring equality.

It follows directly that \(\operatorname{Spec}A
\to\operatorname{Spec}B\) is the affine quotient
morphism by the finite group \(\langle T\rangle\).
Explicitly, an invariant morphism from \(X\) to an
affine \(\mathbb Q\)-scheme corresponds to a ring map
whose image lies in \(A^{\langle T\rangle}\), so
factors uniquely through \(B\).
The morphism is finite by the preceding monic relation.
Over an algebraic closure, its fibers are single
\(T\)-orbits: for any point \(x\) in a fiber,
\eqref{eq:c6-mobius-universal-orbit} has exactly the
roots \(x,T(x),T^2(x)\), counted with multiplicity.
Thus this is also the usual finite geometric quotient.
There is no assertion that its action is free at
every geometric point.

\paragraph{5. The scheme-theoretic fiber over \(14\).}
The fiber ring is \(A/(J-14)\).
The defining identity gives
\[
                        J(v)-14=\frac{f(v)}{v(v-1)}.
\]
Since \(v(v-1)\) is invertible in \(A\), the ideals
\((J-14)\) and \((f(v))\) agree there.
Hence this fiber ring is the localization
of \(\mathbb Q[v]/(f(v))\) obtained by inverting
the classes of \(v\) and \(v-1\).
Those classes are already units:
the inverse certificates \eqref{eq:c6-mobius-inverse-certificates}
specialize to
\[
                         v^{-1}=-v^2+14v-11,\qquad
                         (v-1)^{-1}=v^2-13v-2.
\]
Therefore the localization changes nothing, and
\[
                    A/(J-14)\simeq\mathbb Q[v]/(f(v)).
\]
This proves the claimed scheme equality, with no
extra deleted point or reducedness assumption.
The evaluation homomorphism \(v\mapsto v_0\), together
with the proved irreducibility, now gives
\[
                  \mathbb Q[v]/(f(v))\simeq\mathbb Q(v_0).
\]

Finally \(\operatorname{disc}(f)\ne0\), so over
\(\overline{\mathbb Q}\) this quotient splits as
\[
 \overline{\mathbb Q}[v]/(f(v))
     \simeq\prod_{i=0}^2\overline{\mathbb Q},
\]
using the three distinct actual roots \(v_0,v_1,v_2\).
The geometric fiber is thus reduced and has precisely
those three points.
The exact initial period identity gives
\[
                       T(v_i)=v_{i+1},
\]
so \(T\) cycles this entire geometric fiber.
This proves the proposition.
\end{proof}

\subsection{An explicit boundary of the quotient assertion}

The whole quotient map is not claimed to be everywhere
étale. Its fixed points satisfy
\[
                    v=T(v)\quad\Longleftrightarrow\quad
                    v^2-v+1=0.
\]
They lie in \(X(\overline{\mathbb Q})\), and their
orbit-sum parameters satisfy \(J=3v\).
At such a point the orbit polynomial is \((Y-v)^3\).
The fiber at \(14\) has discriminant \(163^2\ne0\).

\subsection{The fixed-field and integral-closure argument}

The original invariant-ring proof can also be given in full. Retain
\(A=\Q[v,v^{-1},(v-1)^{-1}]\) and \(B=\Q[J]\).
The numerator \(v^3-3v+1\) and denominator \(v(v-1)\) of \(J\)
are coprime: the numerator takes the values \(1\) and \(-1\) at the
zeros of the denominator. The orbit polynomial gives
\([\Q(v):\Q(J)]\leq3\), while the three distinct automorphisms
\(1,T,T^2\) fixing \(J\) force the opposite inequality. Thus
\[
 [\Q(v):\Q(J)]=3,\qquad
 \Q(v)^{\langle T\rangle}=\Q(J).
\]
The inverse formulas in the proof show that \(A=B[v]\) is integral over
\(B\). Hence every invariant element of \(A\) lies in \(\Q(J)\)
and is integral over \(B\). Write it as a reduced fraction
\(P(J)/Q(J)\). A monic integral equation, multiplied by a suitable power
of \(Q(J)\), implies that \(Q(J)\) divides a power of \(P(J)\).
Coprimality forces \(Q(J)\) to be constant. Consequently
\(A^{\langle T\rangle}=B\), as before.

For completeness, passage from invariant rings to invariant fields also
holds directly here. For an invariant fraction \(a/d\), multiply numerator
and denominator by \(T(d)T^2(d)\). The denominator
\(dT(d)T^2(d)\) is invariant; because the value of the fraction is invariant,
its new numerator is invariant as well. This proves
\(\operatorname{Frac}(A^{\langle T\rangle})
 =\operatorname{Frac}(A)^{\langle T\rangle}\).

\subsection{The classical simplest-cubic coordinates}

Put \(x=v-1\) and \(t=J-3\). Direct expansion gives
\[
 v^3-Jv^2+(J-3)v+1=x^3-tx^2-(t+3)x-1,
 \qquad T(x)=-\frac1{x+1}.
\]
The source curve becomes
\(\mathbf P^1\setminus\{-1,0,\infty\}\). This is Shanks's
simplest-cubic family. To compare it precisely with
\citet[p.~161, equations~(1.1)--(1.2)]{C6AKimHwang2000}, put
\(u=-x=1-v\) and \(m=t\). Then
\[
 v^3-Jv^2+(J-3)v+1
       =-\bigl(u^3+m u^2-(m+3)u+1\bigr).
\]
Our cyclic order on \(u\) is \(u\mapsto1/(1-u)\), the order in their
equation~(1.2). Their discriminant parameter is \(m^2+3m+9\).
The fiber \(J=14\) is therefore \(m=t=11\), and
\[
 (m^2+3m+9)^2=(11^2+3\cdot11+9)^2=163^2.
\]
This identification credits the classical family; the exact period-unit
normalization and the localized scheme fiber have been proved above.
\space
\section{Simultaneous complete scalar images and relative quotients}
\label{sec:cm-simultaneous-global}

For every prime passing the full real-unit criterion, the arithmetic image
supplies the entire scalar axis. Compactness supplies the full product, even
for infinitely many primes. Matching that tuple arithmetically preserves the
whole pro-odd quotient and its arithmetic image. Continuous product descent
then identifies the whole relative quotient on the larger kernel; coprime
extension gives the precise maximal pro-two assertion on the smaller kernel.

\sourcecredit{The complete theorem and its scalar matching, product-descent and coprime methods are in \cite[Theorem~35.1]{C5AArithmeticQuotient2026}.
The proof below supplies the full actual arithmetic matching and all continuous
quotient maps using Theorems~\ref{thm-aq-cm-global-image} and
\ref{thm-aq-quadratic-normalization}. Their published and arithmetic inputs are used at the scopes established in those proofs.}

\subsection{Notation and the exact inputs} Retain the actual profinite arithmetic setting
\[
 G=\widehat{\mathrm{GT}},\qquad H=H_{\Q},\qquad
 M=\ker\lambda,\qquad N=M\cap\ker\rho_2,
 \qquad X_2=\operatorname{Hom}_{\rm cts}(N,\F_2)^G.
\]
The superscript denotes invariance under conjugation by the whole
group \(G\).  The subgroup \(H\) is the continuous image of an
absolute Galois group, and hence is compact and closed.
No normality of \(H\) is assumed.
The subgroups \(R_{\rm quad}\) and \(V_{\rm quad}\) have their
complete definitions, including the primary actions,
corrected frames, cubic defect and specified quadratic coordinates.
The checked simultaneous quadratic normalization theorem
Theorem~\ref{thm-aq-quadratic-normalization} proves that they are closed and \(G\)-normal,
with
\begin{equation}\label{eq:cm-simultaneous-old-groups}
 V_{\rm quad}\subseteq R_{\rm quad}\subseteq N,\qquad
 G=R_{\rm quad}H,\qquad
 R_{\rm quad}/V_{\rm quad}\text{ pro-odd}.
\end{equation}
This is a statement about the whole quotient, not just an
abelian or primary quotient.

For a closed \(G\)-normal subgroup \(L\subseteq N\), set
\[
 C(L)=\overline{\langle[G,L],L\cap H\rangle},\qquad
 B(L)=L/C(L),\qquad B=B(N),\qquad B_{\max2}=B^{(2)}.
\]
Commutators are \([g,l]=glg^{-1}l^{-1}\).
The superscript \((2)\) denotes the maximal pro-two quotient
of a profinite abelian group.
For any such \(L\), write
\[
 Z_L=\{\theta\in\operatorname{Hom}_{\rm cts}(L,\F_2)^G:
                                    \theta(L\cap H)=0\}.
\]
The full normalization theorem, including its character-image
assertion, gives
\begin{equation}\label{eq:cm-simultaneous-old-characters}
 \ker(\operatorname{res}_{R_{\rm quad}}:X_2
                 \to\operatorname{Hom}_{\rm cts}(R_{\rm quad},\F_2))
       =\mathcal S,\qquad
 \operatorname{res}_{R_{\rm quad}}(X_2)=Z_{R_{\rm quad}},
\end{equation}
where the original specified character subspace is
\[
 \mathcal S=
 \F_2\eta_3
 \oplus\bigoplus_{r\ {\rm odd}}\F_2\psi_r
 \oplus\bigoplus_{r\ {\rm odd}}\F_2\nu_r
 \oplus\bigoplus_{\substack{r<q\\r,q\ {\rm odd}}}\F_2\xi_{r,q}. \] These are the characters on \(N\), with their actual
arithmetic normalization, and every direct sum has finite support.
In particular, \eqref{eq:cm-simultaneous-old-characters} says that every character
of the original \(X_2\) vanishes on \(R_{\rm quad}\cap H\).
We do not replace \(X_2\) by a character space on a smaller group.

For each odd prime \(p\), use the fixed cyclotomic notation
\[
\begin{gathered}
 K_p=\Q(\zeta_p),\qquad
 \mathcal O_p=\Z_2\otimes\Z[\zeta_p],\qquad
 \Gamma_p=\langle s\rangle,\qquad s(\zeta_p)=\zeta_p^g,\\
 h=(p-1)/2,\qquad c=s^h,\qquad
 U_p=1+2\mathcal O_p,\\
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad
 P_p=(s-1)T_p.
\end{gathered}
\]
Here \(g\) is the fixed primitive residue for this prime.
Operators on units act multiplicatively, so
\((s-1)u=s(u)/u\).
The subgroup \(P_p\) is compact and closed, as the continuous
image of the compact group \(T_p\).

The set \(\mathcal A\), the canonical operator \(Q_p\),
and the finite first-layer quotient keep the definitions and scope of the first-layer theorem:
\[
 \mathcal A=\{p\geq5:\mathcal D_p\ne0,\ t_p=0,\
                            v_2(\mathcal D_p)=b_p\},\qquad
 \mathscr C_p=P_p/Q_pP_p
       \simeq\mathscr M_p/\overline Q_p\mathscr M_p.
\]
The displayed identification is the established inclusion
identification, where
\[
 \mathscr M_p=(\mathcal O_p/2\mathcal O_p)^c,\qquad
 \beta_k=\overline\zeta_p^{\,g^k}+\overline\zeta_p^{-g^k},
 \qquad \pi_p:\mathscr M_p\to\mathscr C_p.
\]
Thus \(\mathscr C_p\) is a finite-dimensional \(\F_2\)-vector
space for \(p\in\mathcal A\).
With the full real unit group
\(\mathscr E_p=\mathcal O_{K_p^+}^{\times}\), put
\[
 \mathscr K_p:\mathscr C_p^\vee
      \longrightarrow\mathscr E_p/(\{\pm1\}\mathscr E_p^2),
 \qquad
 \mathscr K_p(\ell)=
 \left[\prod_{k=0}^{h-1}
  (\zeta_p^{g^k}+\zeta_p^{-g^k})^{\,\ell(\pi_p\beta_k)}\right],
 \qquad W_p=(\ker\mathscr K_p)^\perp.
\]
These are exactly the objects in the checked global image
theorem Theorem~\ref{thm-aq-cm-global-image}.  No circular-unit substitute is used.

The compact-cover lemma Lemma~\ref{lem:aq-cyclic-cover-similitudes} supplies a continuous
representation \(\varrho_{p,2}\) with a free rank-one
\(\mathcal O_p\)-lattice and the exact deck identity
\[
 \varrho_{p,2}(\gamma)\Delta_p\varrho_{p,2}(\gamma)^{-1}
                  =\Delta_p^{\,\lambda(\gamma)\bmod p}.
\]
On \(M\), its action is scalar and \(h_p\) is its full principal
two-adic part.  It follows, including its finite signs, that
\begin{equation}\label{eq:cm-simultaneous-scalar-equivariance}
 h_p(\gamma x\gamma^{-1})
             =[\,\lambda(\gamma)\bmod p\,]\,h_p(x)
                   \qquad(\gamma\in G,\ x\in M).
\end{equation}
Indeed conjugation sends every polynomial in \(\Delta_p\)
to the polynomial with that deck substitution, and the principal
projection commutes with the resulting automorphism of
\(\mathcal O_p\).
The signs component Proposition~\ref{prop-aq-cm-coinvariants-signs} gives
\[
                         h_p(R_{\rm quad})\subseteq P_p.
\]

The arithmetic input used in this proof is the complete, checked
global theorem Theorem~\ref{thm-aq-cm-global-image}, specifically the following clause:
for every \(p\in\mathcal A\) and every \(u\in P_p\) with
class in \(W_p\), there exists an actual element
\(w\in V_{\rm quad}\cap H\) such that
\begin{equation}\label{eq:cm-simultaneous-pure-arithmetic-input}
 h_p(w)=u,\qquad
 h_q(w)=1\quad(q\ {\rm odd},\ q\ne p),\qquad
                  \chi(w)=0\quad(\chi\in X_2).
\end{equation}
This exact assertion already includes all off-coordinate and
arithmetic-intersection conditions.  Its established proof uses
actual Jacobian descent and the full mixed-inertia construction;
it is not being inferred here from a local torus or a finite test.

Finally, the coprime restriction theorem Lemma~\ref{lem:aq-coprime-relative} applies
to closed \(G\)-normal groups \(E\subseteq L\), with \(G=LH\)
and \(L/E\) pro-odd.  It identifies the \(G\)-invariant
relative characters on \(L\) and \(E\) with every finite
abelian two-group of coefficients, and identifies their
maximal pro-two relative quotients by inclusion.
We will check its arithmetic-intersection hypotheses explicitly.

\subsection{Complete statement}

Define
\begin{equation}\label{eq-aq-cm-global-primes}
\begin{gathered}
 \Pi=\Pi_{\rm global}
        =\{p\in\mathcal A:\mathscr K_p\text{ is injective}\},\\
 \mathcal P_{\rm global}=\prod_{p\in\Pi}P_p
\end{gathered}
\end{equation}
with its product topology, and set
\[
 R_0=R_{\rm global}
     =R_{\rm quad}\cap\bigcap_{p\in\Pi}\ker h_p,\qquad
 V_0=V_{\rm global}=V_{\rm quad}\cap R_0.
\]

\begin{theorem}[The simultaneous complete global image]
\label{thm-aq-cm-simultaneous-global}
The joint images of $R_{\rm quad}$, $V_{\rm quad}$,
$R_{\rm quad}\cap H$, and $V_{\rm quad}\cap H$ under
$(h_p)_{p\in\Pi_{\rm global}}$ are all
\[
                         \mathcal P_{\rm global}
                                =\prod_{p\in\Pi_{\rm global}}P_p.
\]
The scalar maps induce isomorphisms
\begin{equation}
 R_{\rm quad}/R_{\rm global}\simeq\mathcal P_{\rm global},\qquad
 V_{\rm quad}/V_{\rm global}\simeq\mathcal P_{\rm global},\qquad
                         G=R_{\rm global}H.
\label{eq-aq-cm-global-factorization}
\end{equation}
The corresponding quotients of the arithmetic intersections are
the same product. Inclusion gives
\begin{equation}
 R_{\rm global}/V_{\rm global}
          \xrightarrow{\sim}R_{\rm quad}/V_{\rm quad},
\label{eq-aq-cm-global-proodd}
\end{equation}
preserving the arithmetic images in this pro-odd quotient, and
\begin{equation}
 B(R_{\rm global})\xrightarrow{\sim}B,\qquad
 B(V_{\rm global})_{\max2}\xrightarrow{\sim}B_{\max2}.
\label{eq-aq-cm-global-relative}
\end{equation}
Restriction of $X_2$ to either new group has kernel $\mathcal S$
and image all its continuous $G$-invariant quadratic characters
vanishing on the arithmetic intersection. Each individual scalar
kernel has infinite index in the intersection of any collection
of the other global kernels, on both the $R$- and the $V$-group
and on their arithmetic intersections.
\end{theorem}

\begin{proof}\label{thm-aq-cm-simultaneous-global-proof}\leavevmode\par
For brevity put \(R=R_{\rm quad}\), \(V=V_{\rm quad}\), and
\[
 A_R=R\cap H,\qquad A_V=V\cap H,\qquad
 A_0=R_0\cap H,\qquad A_{V,0}=V_0\cap H.
\]

\paragraph{1. Closed groups and the simultaneous arithmetic product}

Each \(h_p\) is a continuous homomorphism on \(M\).
Equation \eqref{eq:cm-simultaneous-scalar-equivariance} proves that its identity
fiber is stable under conjugation by \(G\).
Also \(T_p\) and \(P_p\) are \(\Gamma_p\)-stable, since
\(\Gamma_p\) is abelian and commutes with \(s-1\).
Thus the joint map
\[
              f=(h_p)_{p\in\Pi}:R\longrightarrow
                                      \mathcal P_{\rm global}
\]
is a continuous homomorphism to a compact Hausdorff group,
and its kernel \(R_0\) is closed and \(G\)-normal.
The same is true of \(V_0=V\cap R_0\).
Every arithmetic intersection just defined is a compact
closed subgroup.  These conclusions apply to arbitrary
intersections of the scalar kernels.

If \(p\in\Pi\), injectivity of \(\mathscr K_p\) gives
\(\ker\mathscr K_p=0\), so
\[
                              W_p=\mathscr C_p.
\]
Consequently \eqref{eq:cm-simultaneous-pure-arithmetic-input} applies to
every \(u\in P_p\).

Fix an arbitrary full tuple
\(u=(u_p)_{p\in\Pi}\in\mathcal P_{\rm global}\).
For a finite subset \(J\subseteq\Pi\), choose the actual
arithmetic elements \(w_p\in A_V\) supplied by
\eqref{eq:cm-simultaneous-pure-arithmetic-input}, with \(h_p(w_p)=u_p\).
Take their product in any order.
Even if the elements themselves do not commute, every
\(h_q\) is a homomorphism on \(R\); the off-coordinate
vanishings therefore give
\[
 h_q\Bigl(\prod_{p\in J}w_p\Bigr)=
 \begin{cases}
 u_q,&q\in J,\\
 1,&q\in\Pi\setminus J.
 \end{cases}
\]
This proves exact simultaneous realizability on any finite
set of coordinates, using actual elements of \(A_V\).

To pass to the entire product, consider the closed subsets
\[
         F_J=\{a\in A_V:h_p(a)=u_p\text{ for every }p\in J\}.
\]
They are nonempty by the preceding construction and have
the finite intersection property:
\(F_{J_1}\cap\cdots\cap F_{J_n}=F_{J_1\cup\cdots\cup J_n}\).
Compactness of \(A_V\) gives
\[
                            \bigcap_{J\subseteq\Pi,\ J\ {\rm finite}}
                                      F_J\ne\varnothing.
\]
An element in this intersection has joint scalar tuple \(u\).
We have proved the actual equality
\begin{equation}\label{eq:cm-simultaneous-joint-arithmetic-image}
                             f(A_V)=\mathcal P_{\rm global}.
\end{equation}
This uses compactness of the arithmetic intersection itself;
there is no replacement of the infinite arithmetic image
by a dense subgroup or a finite-dimensional surrogate.
If \(\Pi\) is empty, the product is trivial and the same
argument uses the identity element.

The inclusions \(A_V\subseteq V\subseteq R\) and
\(A_V\subseteq A_R\subseteq R\), together with
\eqref{eq:cm-simultaneous-joint-arithmetic-image}, prove all four joint
image assertions.  Since every original character vanishes
on \(A_R\) by \eqref{eq:cm-simultaneous-old-characters}, the full simultaneous
lift also has every \(X_2\)-character equal to zero.

\paragraph{2. Closed quotients and exact arithmetic matching}

The four scalar kernels are, respectively,
\[
 R_0,\qquad V_0,\qquad A_0,\qquad A_{V,0}.
\]
Their equality with these stated intersections follows directly
from the definition of \(f\).
Thus the first isomorphism theorem gives continuous bijections
from the four displayed quotients in the theorem to
\(\mathcal P_{\rm global}\).
They are homeomorphisms, because the quotient sources are
compact and the product target is Hausdorff.

Every relevant inclusion-induced quotient map sends the class
of an element to the class of the same element.
Both of its compositions to the product are therefore its
actual tuple \((h_p(a))_{p\in\Pi}\).
This proves all inclusion compatibilities: under the four
specified isomorphisms, each such map is the identity on the
same product.

For an arbitrary \(r\in R\), use
\eqref{eq:cm-simultaneous-joint-arithmetic-image} to choose \(a\in A_V\)
with \(f(a)=f(r)\).
Then \(ra^{-1}\in R_0\).
If \(r\in V\), the difference belongs to \(V_0\);
if \(r\in A_R\), it also belongs to \(H\).
The reverse containments are immediate, so
\begin{equation}\label{eq:cm-simultaneous-matching}
 R=R_0A_V,\qquad
 V=V_0A_V,\qquad
 A_R=A_0A_V.
\end{equation}
Combining the first equality with \(G=RH\) proves
\begin{equation}\label{eq:cm-simultaneous-new-factor}
                              G=R_0H.
\end{equation}
No continuous section of \(f\), and no normality of \(H\),
is required for these exact product identities.

\paragraph{3. The whole pro-odd quotient and its arithmetic image}

Since \(A_V\subseteq V\), equation \eqref{eq:cm-simultaneous-matching}
gives \(R=R_0V\).
The natural inclusion consequently induces a continuous
surjection
\[
                R_0\longrightarrow R/V
\]
with kernel \(R_0\cap V=V_0\).
Hence
\begin{equation}\label{eq:cm-simultaneous-odd-isomorphism}
                j:R_0/V_0\xrightarrow{\sim}R/V
\end{equation}
is a topological isomorphism.
Its target is pro-odd by \eqref{eq:cm-simultaneous-old-groups};
therefore its source is pro-odd as a whole group.

On the arithmetic subgroups,
\(A_R=A_0A_V\) and
\(A_0\cap A_V=A_{V,0}\).
They give the commuting diagram
\[
 \begin{array}{ccc}
 A_0/A_{V,0}&\xrightarrow{\ \sim\ }& A_R/A_V\\
 \big\downarrow&&\big\downarrow\\
 R_0/V_0&\xrightarrow{\ j\ }&R/V .
 \end{array}
\]
The upper map is surjective by the arithmetic product equality,
has the stated kernel, and is a homeomorphism by compactness.
Each vertical map is a continuous injection from a compact
group into a Hausdorff group, so is a closed topological
embedding.
Their images are exactly the corresponding arithmetic images.
The commutative diagram proves their preservation in
\eqref{eq:cm-simultaneous-odd-isomorphism}, including their induced topologies.

\paragraph{4. The whole relative quotient}

We give the product-descent argument explicitly, following the method of
Proposition~\ref{prop:aq-relative-abelianization-splitting}.  The portion used here does not require
the additional multiplier hypotheses of its full splitting
statement.

Let \(L\triangleleft G\) be closed with \(G=LH\).
Put \(C_L^0=\overline{\langle[G,L]\rangle}\).
It is a closed normal subgroup of \(G\), and \(L/C_L^0\)
is central in \(G/C_L^0\).
The image of \(L\cap H\) there is compact and central.
Its inverse image
\[
 C_L^0(L\cap H)
      =\overline{\langle[G,L],L\cap H\rangle}=C(L)
\]
is therefore closed and \(G\)-normal.
In particular \(B(L)\) is a profinite abelian group, and
its quotient map from \(L\) is \(G\)-invariant.

Define
\[
                     q_L:G\longrightarrow B(L),\qquad
                         q_L(lh)=lC(L).
\]
If \(lh=l'h'\), then \(l'^{-1}l=h'h^{-1}\in L\cap H\);
hence the value is well defined.
The identity
\[
                  (lh)(l'h')=l(hl'h^{-1})hh'
\]
and \(G\)-invariance of the quotient map prove multiplicativity.
The product map \(L\times H\to G\) is a continuous
surjection from a compact space to a Hausdorff space, and
therefore is a quotient map.
The pullback of \(q_L\) is the continuous map
\((l,h)\mapsto lC(L)\), so \(q_L\) is continuous.
It is onto, is trivial on \(H\), and its restrictions to
\(L\) and \(H\) determine it uniquely.

Now put
\[
                   \mathscr B=
                       G/\overline{\langle[G,G],H\rangle}.
\]
The denominator is closed and normal: modulo the closed
commutator subgroup, the compact image of \(H\) is a
closed subgroup of an abelian profinite group.
Inclusion induces a continuous surjection
\(j_L:B(L)\to\mathscr B\).
Conversely \(q_L\), having abelian target and killing \(H\),
induces a continuous homomorphism
\(\overline q_L:\mathscr B\to B(L)\).
Their two composites are the identity, as can be checked
on the image of \(L\); that image generates both relevant
quotients because \(G=LH\).
Thus
\begin{equation}\label{eq:cm-simultaneous-universal-relative}
                         B(L)\xrightarrow[\ j_L\ ]{\sim}\mathscr B
\end{equation}
is canonical and topological.

We may apply this to \(L=R_0\), by
\eqref{eq:cm-simultaneous-new-factor}, and to \(L=N\), since
\(R_0\subseteq N\) gives \(G=NH\).
The two maps to \(\mathscr B\) commute with the inclusion
\(R_0\hookrightarrow N\).
Their isomorphisms in \eqref{eq:cm-simultaneous-universal-relative}
therefore prove that the actual inclusion induces
\begin{equation}\label{eq:cm-simultaneous-whole-relative}
                             B(R_0)\xrightarrow{\sim}B(N)=B.
\end{equation}
This proves the whole relative quotient assertion at every
coefficient prime; it does not merely compare quadratic
characters or maximal pro-two quotients.

\paragraph{5. The maximal pro-two relative quotient} Apply the coprime restriction theorem Lemma~\ref{lem:aq-coprime-relative} with ambient group \(G\), normal factor \(R_0\),
smaller normal subgroup \(V_0\), arithmetic subgroup \(H\),
and coefficient prime two.
All groups are closed; \eqref{eq:cm-simultaneous-new-factor} gives \(G=R_0H\);
and \eqref{eq:cm-simultaneous-odd-isomorphism} gives the pro-odd quotient
\(R_0/V_0\).
These verify its hypotheses at their exact scope.

For completeness, its relative-intersection step is as follows.
Let \(A\) be any finite abelian two-group, and let
\(\theta:V_0\to A\) be continuous, \(G\)-invariant, and
zero on \(A_{V,0}\).
Coprime extension gives a unique continuous \(G\)-invariant
extension \(\phi:R_0\to A\).
Its restriction to \(A_0\) factors continuously through
\[
                          A_0/A_{V,0}\hookrightarrow R_0/V_0.
\]
This is the closed embedding proved above.
Its source is therefore pro-odd.
A continuous homomorphism from a pro-odd group to a finite
two-group is zero, so \(\phi(A_0)=0\).
There is no assumption \(A_0\subseteq V_0\).

It follows that precomposition with the inclusion map
\[
                        i:B(V_0)^{(2)}\longrightarrow B(R_0)^{(2)}
\]
is bijective on homomorphisms to every finite abelian
two-group \(A\).
This determines the topological groups, not only their
quadratic quotients.
Indeed the image of \(i\) is compact and closed.
If it were proper, the nonzero profinite abelian pro-two
quotient by its image would have a nonzero finite quotient,
contradicting injectivity of precomposition.
If a nonidentity element lay in \(\ker i\), a finite quotient
detecting it would factor through \(i\) by surjectivity of
precomposition, another contradiction.
Thus \(i\) is bijective, and compactness makes its inverse
continuous.
Together with \eqref{eq:cm-simultaneous-whole-relative}, this gives
\[
                         B(V_0)_{\max2}\xrightarrow{\sim}B_{\max2}.
\]
The map is precisely the one induced by inclusion
\(V_0\hookrightarrow R_0\hookrightarrow N\).
Nothing here asserts a corresponding isomorphism before
taking the maximal pro-two quotient of \(B(V_0)\).

\paragraph{6. Exact kernels and images of the original characters}

Every \(\chi\in X_2\) restricts to \(Z_R\) by
\eqref{eq:cm-simultaneous-old-characters}.
Its restrictions to \(R_0\) and \(V_0\) are therefore
\(G\)-invariant and vanish on their arithmetic intersections.
This proves containment in the two claimed character images.

Since \(\mathcal S\) vanishes on \(R\), it vanishes on
both new groups.
Conversely, suppose \(\chi\in X_2\) vanishes on \(R_0\).
The equality \(R=R_0A_V\) in \eqref{eq:cm-simultaneous-matching},
together with \(\chi(A_V)=0\), shows \(\chi(R)=0\).
Equation \eqref{eq:cm-simultaneous-old-characters} then gives
\(\chi\in\mathcal S\).
We have proved the first exact kernel.

If \(\chi\in X_2\) vanishes on \(V_0\), its restriction
to \(R_0\) descends continuously to \(R_0/V_0\).
This quotient is pro-odd and has no nonzero continuous
homomorphism to \(\F_2\).
Consequently \(\chi\) vanishes on \(R_0\) and lies in
\(\mathcal S\).
The reverse containment was already proved.
Thus
\[
 \ker(\operatorname{res}_{R_0}|_{X_2})
       =\ker(\operatorname{res}_{V_0}|_{X_2})=\mathcal S.
\]

Let now \(\theta\in Z_{R_0}\).
The same product-descent verification as for \(q_L\)
defines a continuous homomorphism
\[
                    \widetilde\theta:G\to\F_2,\qquad
                    \widetilde\theta(rh)=\theta(r)
                       \quad(r\in R_0,\ h\in H).
\]
The factorization ambiguity lies in \(R_0\cap H\);
\(G\)-invariance proves the homomorphism law; and the
compact product quotient proves continuity.
Its restriction to \(N\) belongs to the original \(X_2\),
because an abelian character of \(G\) is invariant under
all conjugation.
That restriction agrees with \(\theta\) on \(R_0\).
Hence every character of \(Z_{R_0}\) occurs.

For \(\theta\in Z_{V_0}\), the coprime extension in
subsection 5, with \(A=\F_2\), gives a continuous
\(G\)-invariant character on \(R_0\) extending \(\theta\)
and vanishing on \(R_0\cap H\).
The preceding product descent and restriction to \(N\)
then provide an element of \(X_2\) with the required
restriction to \(V_0\).
We have therefore proved
\[
 \operatorname{res}_{R_0}(X_2)=Z_{R_0},\qquad
 \operatorname{res}_{V_0}(X_2)=Z_{V_0},
 \qquad
 X_2/\mathcal S\simeq Z_{R_0}\simeq Z_{V_0}.
\]
The last identification is actual restriction from \(R_0\)
to \(V_0\).
The arithmetic-annihilating condition is retained throughout.

\paragraph{7. Infinite index after arbitrary other scalar conditions}

We first verify that every \(P_p\), for \(p\geq5\), is infinite.
This is an integral assertion and requires no numerical classification of \(\Pi\). The logarithm and exponential on \(1+4\mathcal O_p\) give inverse, \(\Gamma_p\)-equivariant
isomorphisms with \(4\mathcal O_p\), as proved in
Proposition~\ref{prop-aq-cm-integral-reflex}.
Let
\[
                a=\zeta_p-\zeta_p^{-1}\in\mathcal O_p,\qquad
                b=(s-1)a.
\]
The element \(a\) is nonzero and \(c(a)=-a\).
If \(b=0\), then \(s(a)=a\), so
\(c(a)=s^h(a)=a\), giving \(2a=0\).
The algebra \(\mathcal O_p\) is free over \(\Z_2\), hence
torsion free, a contradiction.
Thus \(b\ne0\).

For every \(z\in\Z_2\), the element
\(\exp(4za)\) lies in \(T_p\), since its conjugate under
\(c\) is its inverse.
Its image under \(s-1\) is \(\exp(4zb)\).
Therefore
\[
              \Z_2\longrightarrow P_p,\qquad
                           z\longmapsto\exp(4zb)
\]
is a continuous homomorphism.
It is injective: taking logarithms of an equality to one
gives \(4zb=0\), and freeness over the integral domain
\(\Z_2\) forces \(z=0\).
It is a closed embedding by compactness.
In particular \(P_p\) is infinite.
Only the logarithm on \(1+4\mathcal O_p\) is used here.

Fix \(p\in\Pi\) and any
\(\Lambda\subseteq\Pi\setminus\{p\}\).
Set
\[
 R_\Lambda=R\cap\bigcap_{q\in\Lambda}\ker h_q,\qquad
 V_\Lambda=V\cap R_\Lambda.
\]
Given any \(u\in P_p\), choose in
\eqref{eq:cm-simultaneous-joint-arithmetic-image} the full tuple whose
\(p\)-coordinate is \(u\) and whose other coordinates are
all one.
Its arithmetic preimage lies in \(V_\Lambda\cap H\).
Thus \(h_p\) is onto \(P_p\) on each of
\[
             R_\Lambda,\qquad V_\Lambda,\qquad
             R_\Lambda\cap H,\qquad V_\Lambda\cap H.
\]
These are closed compact groups, and the respective scalar
kernels are their intersections with \(\ker h_p\).
The resulting quotients are topologically \(P_p\), and
their indices are infinite.
This remains true when \(\Lambda\) is the entire set of
other global primes.
It proves the final clause on all four groups.

Every assertion of the target has now been established.
\end{proof}

\paragraph{The scalar-axis proof of the character kernels.}
There is also a direct proof from the scalar quotient. If
\(\chi\in X_2\) vanishes on \(R_{\rm global}\), its restriction to
\(R_{\rm quad}\) descends continuously to \(\mathcal P_{\rm global}\).
Every element of each \(P_p\)-axis is represented by an arithmetic element
killed by \(\chi\). The descended character therefore kills every axis,
then every finite product of axes, and by continuity their closure, the
entire product. Hence it vanishes on \(R_{\rm quad}\), so belongs to
\(\mathcal S\) by Theorem~\ref{thm-aq-quadratic-normalization}.
For a character vanishing on \(V_{\rm global}\), use the exact scalar
quotient of \(V_{\rm quad}\) and the same arithmetic axis elements. It
vanishes on \(V_{\rm quad}\), whose original restriction kernel is again
\(\mathcal S\). The reverse inclusions follow from the same normalization
theorem. This is the original density argument for both kernels.
\space
\section{Exact products of the full and arithmetic scalar images}
\label{sec:cm-exact-products}

The full scalar image can be separated into its individual prime axes even
when the real-unit criterion does not give a complete arithmetic image.
The integral relation \(Q_p(1)=\pm1\) combines an isolated arithmetic
correction with a single inertia commutator. It works for every prime at
least five and preserves every finite sign. Compactness then supplies both
infinite products and their canonical quotient.

\sourcecredit{The exact-product theorem and integral coordinate-separation method are in \cite[Theorem~35.2]{C5AArithmeticQuotient2026}.
The proof uses the actual mixed-inertia arithmetic range and compact-cover
normalizer identity with their previously established human and arithmetic
interfaces. It does not impose a new local determinant or global-unit condition.} \subsection{Exact notation and inputs} Retain the actual profinite arithmetic subgroup \(H\subseteq G\),
the cyclotomic multiplier \(\lambda\), and
\[
           M=\ker\lambda,\qquad
           R_0=R_{\rm quad},\qquad V_0=V_{\rm quad}.
\]
The complete checked normalization theorem Theorem~\ref{thm-aq-quadratic-normalization}
gives
\begin{equation}\label{eq:cm-exact-normalization-input}
 V_0\subseteq R_0\subseteq M,\qquad
 G=R_0H,\qquad R_0/V_0\text{ pro-odd}.
\end{equation}
Both \(R_0\) and \(V_0\) are closed and \(G\)-normal.
The subgroup \(H\) is compact and closed, as the continuous
image of the absolute Galois group.  It need not be normal.
All arithmetic intersections used below therefore are
compact closed subgroups.

For every prime \(p\geq5\), use the fixed local data
\[
 \begin{gathered}
 h=(p-1)/2,\qquad K_p=\Q(\zeta_p),\qquad
 \mathcal O_p=\Z_2\otimes\Z[\zeta_p],\\
 \Gamma_p=\langle s\rangle,\qquad
 s(\zeta_p)=\zeta_p^g,\qquad c=s^h,\\
 U_p=1+2\mathcal O_p,\qquad
 T_p=\{u\in U_p:u\,c(u)=1\},\qquad P_p=(s-1)T_p.
 \end{gathered}
\]
The residue \(g\) is primitive modulo \(p\).
On multiplicative units, \((s-1)u=s(u)/u\).
The full unramified dyadic unit algebra has its canonical
principal projection onto \(U_p\), retaining every finite
two-primary sign.
The compact-cover lemma Lemma~\ref{lem:aq-cyclic-cover-similitudes} supplies the actual
continuous scalar \(h_p:M\to U_p\).
Its deck-normalizer identity implies
\begin{equation}\label{eq-aq-cm-scalar-equivariance}
 h_p(\gamma x\gamma^{-1})
      =[\,\lambda(\gamma)\bmod p\,]\,h_p(x)
                  \qquad(\gamma\in G,\ x\in M).
\end{equation}
Here the bracket is the cyclotomic automorphism of
\(\mathcal O_p\), acting on its principal units.
This follows by applying the exact substitution to the
deck operator; the principal projection commutes with it.
The signs component Proposition~\ref{prop-aq-cm-coinvariants-signs} proves the full bound
\begin{equation}\label{eq:cm-exact-upper}
                           h_p(R_0)\subseteq P_p.
\end{equation}
No finite sign quotient is removed.

The integral polynomial is
\begin{equation}\label{eq:cm-exact-Q-definition}
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k,
 \qquad
 \varphi_k=
 \begin{cases}
 1,&\text{the least positive residue of \(g^{-k}\) is at most \(h\)},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The sequence has period \(2h\).
The notation \(Q_pP_p\) means the continuous image of \(P_p\)
under the operator \(Q_p(s)\), so it is a compact subgroup. We use two precise parts of the mixed-inertia component Proposition~\ref{prop-aq-cm-mixed-inertia}.

First, there is an actual arithmetic inertia element
\(a_p\in H\) at \(p\) satisfying
\begin{equation}\label{eq:cm-exact-isolating-inertia}
 \lambda(a_p)\bmod p=g,\qquad
 \lambda(a_p)\bmod q=1\quad(q\geq5,\ q\ne p).
\end{equation}
The first identity is the tame cyclotomic inertia quotient.
The second holds simultaneously because prime-to-\(p\)
roots of unity are unramified at \(p\).

Second, for every \(u\in Q_pP_p\) there is an actual
element \(w\in V_0\cap H\) such that
\begin{equation}\label{eq:cm-exact-arithmetic-axis-input}
          h_p(w)=u,\qquad h_q(w)=1
                       \quad(q\geq5,\ q\ne p).
\end{equation}
This is the exact dyadic-family range of the mixed-inertia
theorem, proved using the full integral reflex identity,
actual dyadic reciprocity and the compact-cover/Jacobian
comparison.
It holds for every \(p\geq5\), with finite signs included.
Its arithmetic parameter condition is not extended to a
nonarithmetic element anywhere in the proof below.

Fix now any set \(\mathcal I\) of primes at least five and put
\begin{equation}\label{eq-aq-cm-actual-images}
 \begin{aligned}
 \mathcal C_p&=h_p(R_0),&
 \mathcal C_p^{\rm ar}&=h_p(R_0\cap H),\\
 \mathcal C&=(h_p)_{p\in\mathcal I}(R_0),&
 \mathcal C^{\rm ar}&=(h_p)_{p\in\mathcal I}(R_0\cap H).
 \end{aligned}
\end{equation}
The joint images have their induced product topology.
These are the actual scalar images, not the finite
first-layer spaces denoted \(\mathscr C_p\) in the preceding
global-image theorem.

\subsection{Complete statement}

\begin{theorem}[Exact products for arbitrary prime degrees]
\label{thm-aq-cm-exact-products}
For every $\mathcal I$ the scalar maps give
\begin{equation}
 \mathcal C=\prod_{p\in\mathcal I}\mathcal C_p,\qquad
 \mathcal C^{\rm ar}=\prod_{p\in\mathcal I}\mathcal C_p^{\rm ar},\qquad
 \mathcal C/\mathcal C^{\rm ar}
             \simeq\prod_{p\in\mathcal I}
                           \mathcal C_p/\mathcal C_p^{\rm ar}.
\label{eq-aq-cm-exact-products}
\end{equation}
These are also the full and arithmetic images of $V_0$.
Moreover,
\begin{equation}
 \prod_{p\in\mathcal I}Q_pP_p\subseteq\mathcal C^{\rm ar},
 \qquad
 \mathcal C=\mathcal C^{\rm ar}+\overline{[G,\mathcal C]}.
\label{eq-aq-cm-arithmetic-coinvariants}
\end{equation}
The last formula uses additive notation and the conjugation
action \eqref{eq-aq-cm-scalar-equivariance}.
\end{theorem}

\begin{proof}\label{thm-aq-cm-exact-products-proof}\leavevmode\par
Except in the definitions of the unit groups, we henceforth
write all scalar groups additively.
Thus the identity unit is denoted by \(0\), integer
multiplication denotes a unit power, and a polynomial in
\(s\) acts additively.

\paragraph{1. Topology, equivariance, and stability of the arithmetic image}

Each \(U_p\) is an abelian pro-two group.
Indeed \(\mathcal O_p\) is a product of unramified dyadic
integer rings, and the quotients in the filtration by
\(1+2^n\mathcal O_p\) have two-power order.
The groups \(T_p\), \(P_p\), and all compact scalar images
are closed subgroups or continuous images of such groups.
Arbitrary products of them are again profinite abelian
pro-two groups.

Let
\[
 f=(h_p)_{p\in\mathcal I}:R_0
                          \longrightarrow\prod_{p\in\mathcal I}P_p.
\]
It is continuous for the product topology.
Its full and arithmetic images are compact and hence
closed in that Hausdorff product.
The same is true of each coordinate image.
The compact-cover equivariance \eqref{eq-aq-cm-scalar-equivariance}
makes these images \(G\)-modules whenever the corresponding
domain is stable.

The full domain \(R_0\) is \(G\)-normal, so \(\mathcal C\)
and every \(\mathcal C_p\) are \(G\)-stable.
The arithmetic domain \(R_0\cap H\) is stable under \(H\):
both factors are preserved by conjugation within \(H\).
Thus its joint and coordinate images are \(H\)-stable.
The action of \(R_0\) on every scalar target is trivial,
since \(R_0\subseteq\ker\lambda\).
The exact factorization \(G=R_0H\) in
\eqref{eq:cm-exact-normalization-input} therefore proves that
\(\mathcal C^{\rm ar}\) and every \(\mathcal C_p^{\rm ar}\)
are \(G\)-stable too.
In particular both coordinate image groups are stable
under \(s\), realized by \(a_p\).
Integer polynomials in \(s\) preserve them.

These facts also show that all quotient groups in the
theorem are well-defined profinite abelian groups with
the specified continuous \(G\)-action.

\paragraph{2. The integral operator identity}

For every integer \(k\),
\[
                             \varphi_{k+h}=1-\varphi_k.
\]
This follows from \(g^{-h}=-1\pmod p\): the least
positive residues of a nonzero residue and its negative
lie in opposite halves of \(\{1,\ldots,p-1\}\).
The definition \eqref{eq:cm-exact-Q-definition} consequently telescopes to
\begin{equation}\label{eq:cm-exact-Q-at-one}
 Q_p(1)=\varphi_{h-1}-\varphi_{-1}
       =1-2\varphi_{-1}\in\{1,-1\}.
\end{equation}
Set
\[
 \epsilon_p=Q_p(1),\qquad
 L_p(X)=\frac{1-\epsilon_pQ_p(X)}{X-1}\in\Z[X].
\]
The quotient is an integral polynomial, since its numerator
vanishes at \(X=1\).
We obtain the exact identity
\begin{equation}\label{eq:cm-exact-bezout}
                       1=\epsilon_pQ_p(X)+(X-1)L_p(X).
\end{equation}
It acts on every subgroup of the scalar group stable
under \(s\), including finite signs.
There is no assertion that \(s-1\) or \(Q_p(s)\) is
invertible on \(P_p\).

In particular, for either
\(J_p=\mathcal C_p\) or \(J_p=\mathcal C_p^{\rm ar}\),
every \(c\in J_p\) decomposes as
\begin{equation}\label{eq:cm-exact-coordinate-decomposition}
 c=q+(s-1)v,\qquad
 q=\epsilon_pQ_p(s)c\in Q_pP_p,\qquad
 v=L_p(s)c\in J_p.
\end{equation}
The first membership uses \(J_p\subseteq P_p\);
the second uses the stability proved in subsection 1.
This is an integral equality in the full group.

\paragraph{3. Isolating every actual coordinate}

Fix \(p\geq5\) and \(c\in\mathcal C_p\).
Use \eqref{eq:cm-exact-coordinate-decomposition} to write
\(c=q+(s-1)v\).
By definition of \(\mathcal C_p\), choose \(x\in R_0\)
with \(h_p(x)=v\).
Because \(R_0\) is \(G\)-normal,
\[
                              z=[a_p,x]\in R_0.
\]
The commutator convention, additivity of \(h_q\) on \(R_0\),
and \eqref{eq-aq-cm-scalar-equivariance} give
\[
                  h_q(z)=
                    \bigl([\lambda(a_p)\bmod q]-1\bigr)h_q(x).
\]
Using \eqref{eq:cm-exact-isolating-inertia}, this becomes
\begin{equation}\label{eq:cm-exact-single-commutator-axis}
       h_p(z)=(s-1)v,\qquad
       h_q(z)=0\quad(q\geq5,\ q\ne p).
\end{equation}
This calculation uses only normality and the actual
compact-cover conjugation law; \(x\) may be nonarithmetic.

The element \(q\) belongs to \(Q_pP_p\).
The arithmetic input \eqref{eq:cm-exact-arithmetic-axis-input}
therefore supplies \(w\in V_0\cap H\) with scalar \(q\)
at \(p\) and zero at every other degree at least five.
The product \(wz\in R_0\) has scalar \(c\) at \(p\)
and zero at all those other degrees.
Thus every element of the full coordinate image has a
pure-coordinate preimage in \(R_0\).

Now suppose \(c\in\mathcal C_p^{\rm ar}\).
The same decomposition has \(v\in\mathcal C_p^{\rm ar}\),
so choose \(x\in R_0\cap H\).
Since \(a_p\in H\), its single commutator \(z=[a_p,x]\)
also belongs to \(H\).
The same product \(wz\) then lies in \(R_0\cap H\).
We have proved the arithmetic pure-coordinate assertion
for every element of \(\mathcal C_p^{\rm ar}\).

The mixed-inertia theorem is used only for the independent
arithmetic correction \(q\in Q_pP_p\).
It is not applied with the possibly nonarithmetic
parameter \(x\).
All other coordinates vanish as actual scalars,
not just modulo a first-layer quotient.

\paragraph{4. Both infinite products and their quotient}

For each \(p\in\mathcal I\), subsection 3 places the
entire \(\mathcal C_p\)-axis in \(\mathcal C\).
Finite products of these axes form the finite-support
subgroup of \(\prod_{p\in\mathcal I}\mathcal C_p\).
It is dense for the product topology: a basic nonempty
open set constrains only finitely many coordinates,
which can be matched on those axes.
The image \(\mathcal C\) is closed and lies in that
product by definition.
It follows that
\begin{equation}\label{eq:cm-exact-full-product}
                          \mathcal C=\prod_{p\in\mathcal I}\mathcal C_p.
\end{equation}

The arithmetic construction supplies every
\(\mathcal C_p^{\rm ar}\)-axis in \(\mathcal C^{\rm ar}\).
Its finite-support subgroup is dense in the corresponding
product, while \(\mathcal C^{\rm ar}\) is the compact,
closed image of the actual arithmetic intersection.
Thus
\begin{equation}\label{eq:cm-exact-arithmetic-product}
                  \mathcal C^{\rm ar}
                         =\prod_{p\in\mathcal I}\mathcal C_p^{\rm ar}.
\end{equation}
This is equality of the actual image, not only of its closure.
Compactness is essential to this passage for an infinite
collection.

Each arithmetic coordinate image is compact and closed.
The product of the coordinate quotient maps is a
continuous surjection
\[
 \prod_{p\in\mathcal I}\mathcal C_p
          \longrightarrow
       \prod_{p\in\mathcal I}
                    \mathcal C_p/\mathcal C_p^{\rm ar}.
\]
Surjectivity follows by choosing representatives
coordinate by coordinate; equivalently the closed fibers
of finite prescriptions in the compact source have
the finite intersection property.
Its kernel is exactly
\(\prod_{p\in\mathcal I}\mathcal C_p^{\rm ar}\).
Equations \eqref{eq:cm-exact-full-product} and
\eqref{eq:cm-exact-arithmetic-product} therefore induce
\[
              \mathcal C/\mathcal C^{\rm ar}
                      \xrightarrow{\sim}
       \prod_{p\in\mathcal I}
                    \mathcal C_p/\mathcal C_p^{\rm ar}.
\]
The isomorphism is topological by compactness of the
source quotient and the Hausdorff property of the target.
It is canonical: it sends an actual joint scalar class
to its coordinate classes.
It also respects the stated \(G\)-actions.

Finally \eqref{eq:cm-exact-arithmetic-axis-input} already gives
\(Q_pP_p\subseteq\mathcal C_p^{\rm ar}\) for each \(p\).
Taking products in \eqref{eq:cm-exact-arithmetic-product} proves
\begin{equation}\label{eq:cm-exact-product-lower-bound}
                    \prod_{p\in\mathcal I}Q_pP_p
                              \subseteq\mathcal C^{\rm ar}.
\end{equation}
Every point of this product consequently has an actual
arithmetic preimage, including when \(\mathcal I\) is infinite.

\paragraph{5. The full and arithmetic images of \(V_0\)}

We now verify the statement about the deeper subgroup,
with the arithmetic intersection treated separately.
The compact image \(f(V_0)\) is a closed subgroup of the
abelian pro-two group \(\mathcal C\).
The map \(f\) induces a continuous surjection
\[
                      R_0/V_0\longrightarrow\mathcal C/f(V_0).
\]
The target is pro-odd because the source is pro-odd, and
pro-two because it is a quotient of \(\mathcal C\).
Every finite quotient therefore has order both odd and
a power of two, so is trivial.
Finite continuous quotients separate points of a
profinite group.  Hence
\begin{equation}\label{eq:cm-exact-V-full}
                                  f(V_0)=\mathcal C.
\end{equation}

Put \(A_R=R_0\cap H\) and \(A_V=V_0\cap H\).
Inclusion induces the continuous injection
\[
                              A_R/A_V\longrightarrow R_0/V_0.
\]
The map from \(A_R\) has kernel exactly \(A_V\),
which proves injectivity of this quotient map.
Its compact image is closed, so it is a topological embedding.
A closed subgroup of a pro-odd group is pro-odd:
each of its finite quotients is a quotient of a
subgroup of some finite odd quotient of the ambient group.
Thus \(A_R/A_V\) is pro-odd.

The image \(f(A_V)\) is compact and closed in
\(\mathcal C^{\rm ar}\), and there is a continuous
surjection
\[
                     A_R/A_V\longrightarrow
                               \mathcal C^{\rm ar}/f(A_V).
\]
The target is again both pro-odd and pro-two, so is trivial.
Therefore
\begin{equation}\label{eq:cm-exact-V-arithmetic}
                            f(V_0\cap H)=\mathcal C^{\rm ar}.
\end{equation}
This proves the whole arithmetic image assertion, not
just the equality of separate coordinate projections.
Together with \eqref{eq:cm-exact-V-full}, every product and quotient
already identified is also the corresponding one for \(V_0\).
In particular, projecting to one coordinate gives
\(h_p(V_0)=\mathcal C_p\) and
\(h_p(V_0\cap H)=\mathcal C_p^{\rm ar}\).
The lower product \eqref{eq:cm-exact-product-lower-bound} is likewise
realized inside \(V_0\cap H\).
This is the coprime separation mechanism of Lemma~\ref{lem:aq-coprime-relative},
at the whole pro-odd quotient and its exact arithmetic
intersection.

\paragraph{6. The arithmetic coinvariant equality}

Let
\[
        D_{\mathcal C}=
             \overline{\langle\gamma c-c:
                             \gamma\in G,\ c\in\mathcal C\rangle}.
\]
The closure is taken in the actual compact group \(\mathcal C\).
For a fixed \(p\), any cyclotomic automorphism is a power
\(s^{j_p}\), with \(j_p\) an integer between zero and \(p-2\).
Consequently
\[
             (s^{j_p}-1)\mathcal C_p
                              \subseteq(s-1)\mathcal C_p.
\]
The subgroup \((s-1)\mathcal C_p\) is compact and closed.
Every action difference therefore lies in the product
of these closed coordinate subgroups, and hence
\[
                  D_{\mathcal C}
                         \subseteq\prod_{p\in\mathcal I}(s-1)\mathcal C_p.
\]

For the reverse inclusion, fix \(p\in\mathcal I\) and
\(c_p\in\mathcal C_p\).
By \eqref{eq:cm-exact-full-product}, the pure tuple \(c\) with
coordinate \(c_p\) at \(p\) and zero elsewhere lies in
\(\mathcal C\).
The difference \(a_p c-c\) is the pure tuple with
coordinate \((s-1)c_p\) at \(p\), by
\eqref{eq:cm-exact-isolating-inertia}.
It belongs to the subgroup defining \(D_{\mathcal C}\).
Thus \(D_{\mathcal C}\) contains every coordinate axis
of \(\prod_p(s-1)\mathcal C_p\).
Finite products of these axes are dense in that product;
closedness gives the reverse inclusion.
We have proved the exact helper identity
\begin{equation}\label{eq:cm-exact-closed-differences}
                         D_{\mathcal C}
                            =\prod_{p\in\mathcal I}(s-1)\mathcal C_p.
\end{equation}

For an arbitrary \(c=(c_p)_p\in\mathcal C\), apply
\eqref{eq:cm-exact-coordinate-decomposition} in every coordinate:
\[
 c_p=q_p+(s-1)v_p,\qquad
 q_p=\epsilon_pQ_p(s)c_p\in Q_pP_p,\qquad
 v_p=L_p(s)c_p\in\mathcal C_p.
\]
Equation \eqref{eq:cm-exact-product-lower-bound} places the full
tuple \(q=(q_p)_p\) in \(\mathcal C^{\rm ar}\).
Equation \eqref{eq:cm-exact-closed-differences} places the full
tuple \(((s-1)v_p)_p\) in \(D_{\mathcal C}\).
Therefore
\[
                         c\in\mathcal C^{\rm ar}+D_{\mathcal C}.
\]
The reverse inclusion holds since both summands are
subgroups of \(\mathcal C\).
This proves exactly
\[
                 \mathcal C
                  =\mathcal C^{\rm ar}+\overline{[G,\mathcal C]}.
\]
Both summands are compact, so their sum is compact and
closed as well.
Equivalently the quotient \(\mathcal C/\mathcal C^{\rm ar}\)
has trivial continuous \(G\)-coinvariants.
This does not assert that the quotient itself is trivial.

All constructions include an empty collection
\(\mathcal I\), where each product is the trivial group.
No finiteness assumption was used anywhere.
Every target clause is proved.
\end{proof}

\paragraph{The coordinate-projection form of the same identity.}
Let \(i_p\) insert one coordinate into the full product, and let \(S_p\)
be conjugation by the specified arithmetic inertia element at \(p\).
It acts by \(s\) on that coordinate and identically on every other coordinate.
Write
\begin{equation}\label{eq-aq-cm-augmentation-division}
 Q_p(X)=\epsilon_p+(X-1)F_p^{\rm op}(X),\qquad
 \epsilon_p=Q_p(1)\in\{1,-1\},\qquad F_p^{\rm op}\in\mathbb Z[X].
\end{equation}
For \(x\in\mathcal C\), direct evaluation in the full product gives
\begin{equation}\label{eq-aq-cm-coordinate-projection}
 \epsilon_p i_p(x_p)
   =i_p(Q_px_p)-(S_p-1)F_p^{\rm op}(S_p)x.
\end{equation}
The first term belongs to an isolated arithmetic \(Q_pP_p\)-axis,
because \(x_p\in P_p\). The second is an actual action difference in
\(\mathcal C\). If \(x\in\mathcal C^{\rm ar}\), its polynomial transform
and both terms remain in that \(G\)-stable subgroup. This proves both
coordinate projections directly. The relation
\(L_p=-\epsilon_pF_p^{\rm op}\) identifies the formula with the exact
preimage construction above. All coordinate axes lie in the compact closed
sum \(\mathcal C^{\rm ar}+\overline{[G,\mathcal C]}\); density of their
finite sums supplies the same coinvariant equality.
\space
\chapter{Relative characters and central obstructions}
\label{ch:relative-central-obstructions}
\section{Relative restriction after all scalar coordinates are killed}
\label{sec:cm-all-prime-relative}

The full scalar coinvariant identity preserves the original relative
characters after every scalar coordinate is killed. Actual joint matching
also preserves the entire odd quotient and its arithmetic image. The
maximal pro-two comparison uses every finite abelian two-group as a
coefficient group.

\sourcecredit{The complete theorem is in \cite[Theorem~35.3]{C5AArithmeticQuotient2026}.
Its compact quotient and coprime extension methods use
Lemma~\ref{lem:aq-coprime-relative} and
Proposition~\ref{prop:aq-relative-abelianization-splitting}.
The classical transfer and continuous cohomology results are
\citet[Chapter~II, Proposition~1.30 and Corollary~1.31, p.~70;
Remark~1.35, p.~72; Proposition~4.2, pp.~87--88]{MilneCFT}.
The full scalar image used here is Theorem~\ref{thm-aq-cm-exact-products}.}

We first establish the finite-coefficient extension on a normal subgroup
of odd index. Joint scalar matching then identifies the whole odd quotient
and its arithmetic image. The scalar coinvariant identity identifies the
two original character kernels and gives the relative surjection. Finally,
finite abelian two-group characters detect both the kernel and image of
the first relative map.

\subsection{Groups, characters, and the scalar quotient}

All groups are profinite, all homomorphisms are continuous, and
all subgroups used here are closed. Retain the actual groups
\[
 G=\widehat{\mathrm{GT}},\qquad H=H_{\mathbb Q},\qquad
 M=\ker\lambda,\qquad
 N=M\cap\ker\rho_2,\qquad K=N\cap H.
\]
The arithmetic image \(H\) is compact, and therefore closed.
No normality of \(H\) is imposed.
For a closed \(G\)-normal subgroup \(L\subseteq N\), set
\begin{equation}\label{eq:c6allrel-relative-definition}
 D_L=\overline{\langle[G,L],\,L\cap H\rangle},\qquad
 B(L)=L/D_L,\qquad B=B(N).
\end{equation}
Commutators have the convention \([g,l]=glg^{-1}l^{-1}\).
We write \(A^{(2)}=A_{\max2}\) for the maximal pro-two
quotient of a profinite abelian group \(A\).

The original quadratic character domain is
\[
 X_2=\operatorname{Hom}_{\mathrm{cts}}(N,\F_2)^G,\qquad
 Y_2=\operatorname{Hom}_{\mathrm{cts}}(K,\F_2)^H.
\]
The coefficient action is trivial.
The specified arithmetic section is the finite-support direct sum
\begin{equation}\label{eq:c6allrel-section}
 \mathcal S=
 \F_2\eta_3
 \oplus\bigoplus_{p\ \mathrm{odd}}\F_2\psi_p
 \oplus\bigoplus_{p\ \mathrm{odd}}\F_2\nu_p
 \oplus\bigoplus_{p<q\ \mathrm{odd}}\F_2\xi_{p,q}
 \subseteq X_2.
\end{equation}
In particular the indices in this character basis include all
odd primes. They differ from the scalar-degree indices \(p\geq5\)
used below. The notation and the complete arithmetic section are those of the normalization component (see Theorem~\ref{thm-aq-quadratic-normalization}).

Put
\[
                    R_0=R_{\mathrm{quad}},\qquad
                    V_0=V_{\mathrm{quad}}. \] The normalization theorem gives the following precise facts:
\begin{equation}\label{eq:c6allrel-normalization}
 \begin{gathered}
 V_0\triangleleft G,\quad R_0\triangleleft G,\quad
 V_0\subseteq R_0\subseteq N,\quad R_0/V_0\text{ pro-odd},\\
 B(R_0)\xrightarrow[\mathrm{inclusion}]{\ \sim\ }B,\qquad
 \ker\bigl(X_2\longrightarrow\operatorname{Hom}_{\mathrm{cts}}(R_0,\F_2)^G\bigr)
     =\mathcal S,\\
 \operatorname{res}_K:\mathcal S\xrightarrow{\ \sim\ }Y_2.
 \end{gathered}
\end{equation}
Its separate saturation statement is \(G=R_0H\).
The proof below uses no saturation assertion for the smaller subgroup
\(R_{\mathrm{all}}\).

For every prime \(p\geq5\), the actual compact-cover scalar is a
continuous homomorphism on \(M\), with the equivariance
\begin{equation}\label{eq:c6allrel-equivariance}
 h_p(gxg^{-1})=[\lambda(g)\bmod p]\,h_p(x)
       \qquad(g\in G,\ x\in M).
\end{equation}
Here the bracket denotes the induced cyclotomic automorphism of
the coefficient-two scalar group. The notation on the right is
an action, not multiplication by a residue. The signs component gives \(h_p(R_0)\subseteq P_p\),
where \(P_p\) is a compact abelian pro-two group, with its finite
signs retained (see Proposition~\ref{prop-aq-cm-coinvariants-signs}; Proposition~\ref{prop-aq-cm-mixed-inertia}; Theorem~\ref{thm-aq-cm-exact-products}).
These facts hold for every \(p\geq5\), with no determinant or
first-layer hypothesis on \(p\).

Let \(\mathcal I\) be the entire set of primes at least five and put
\[
 \begin{aligned}
 h&=(h_p)_{p\in\mathcal I}:R_0\longrightarrow
                      \prod_{p\in\mathcal I}P_p,\\
 \mathcal C&=h(R_0),&
 \mathcal C^{\mathrm{ar}}&=h(R_0\cap H).
 \end{aligned}
\]
These are actual joint compact images, with their induced product
topologies. We use additive notation for scalar groups from now on,
so the multiplicative identity scalar is denoted by \(0\). The exact-product theorem (see Theorem~\ref{thm-aq-cm-exact-products}) applies to this
entire infinite collection. Its consequence needed here is
\begin{equation}\label{eq:c6allrel-coinvariant-input}
 \mathcal C=\mathcal C^{\mathrm{ar}}+\overline{[G,\mathcal C]},
 \qquad
 [G,\mathcal C]=
 \bigl\langle g c-c:g\in G,\ c\in\mathcal C\bigr\rangle.
\end{equation}
The action is \eqref{eq:c6allrel-equivariance}, coordinate by coordinate.
In particular \(\mathcal C^{\mathrm{ar}}\) is a closed \(G\)-stable subgroup. The same theorem identifies the joint images of \(V_0\)
and \(V_0\cap H\) with \(\mathcal C\) and \(\mathcal C^{\mathrm{ar}}\), respectively.
We rederive those two equalities from pro-odd separation below
because they give the actual matching needed for the quotient map.

Define
\begin{equation}\label{eq:c6allrel-all-kernels}
 R_{\mathrm{all}}=\ker(h|_{R_0})
     =R_0\cap\bigcap_{p\geq5}\ker h_p,\qquad
 V_{\mathrm{all}}=V_0\cap R_{\mathrm{all}}.
\end{equation}
All infinite intersections and products in these definitions are
taken in the profinite topology.

\subsection{Restriction after all scalar coordinates are killed}

\begin{theorem}[All-prime relative restriction]
\label{thm-aq-cm-all-prime-relative}
For the groups in \eqref{eq:c6allrel-all-kernels}, the two original
restriction kernels are
\begin{equation}\label{eq:c6allrel-original-kernels}\csname ltx@label\endcsname{eq-aq-cm-all-prime-restriction}
 \begin{aligned}
 \ker\bigl(X_2\longrightarrow H^1_{\mathrm{cts}}(R_{\mathrm{all}},\F_2)^G\bigr)
 &=\mathcal S,\\
 \ker\bigl(X_2\longrightarrow H^1_{\mathrm{cts}}(V_{\mathrm{all}},\F_2)^G\bigr)
 &=\mathcal S.
 \end{aligned}
\end{equation}
Inclusion induces canonical continuous maps
\begin{equation}\label{eq:c6allrel-relative-maps}\csname ltx@label\endcsname{eq-aq-cm-all-prime-relative-maps}
 B(V_{\mathrm{all}})_{\max2}\xrightarrow{\ \sim\ }
 B(R_{\mathrm{all}})_{\max2}\twoheadrightarrow B_{\max2}.
\end{equation}
It also induces a canonical topological isomorphism
\begin{equation}\label{eq:c6allrel-odd-isomorphism}
                 R_{\mathrm{all}}/V_{\mathrm{all}}\xrightarrow{\ \sim\ }R_0/V_0.
\end{equation}
Both sides of \eqref{eq:c6allrel-odd-isomorphism} are pro-odd.
This isomorphism carries the image of \(R_{\mathrm{all}}\cap H\) exactly onto
the image of \(R_0\cap H\), with their induced topologies.
\end{theorem}

We first prove the precise finite-coefficient extension used for
the first map in \eqref{eq:c6allrel-relative-maps}. This is the normal-subgroup part of the coprime restriction argument (see Lemma~\ref{lem:aq-coprime-relative}); its proof is included to make its hypotheses explicit.

\begin{lemma}\label{lem:c6allrel-normal-subgroup-extension}
Let \(E\subseteq R\) be closed \(G\)-normal subgroups of a profinite
group \(G\), let \(H\leq G\) be closed, and suppose \(R/E\) is pro-odd.
For every finite abelian two-group \(A\), with trivial action,
restriction is a natural isomorphism
\begin{equation}\label{eq:c6allrel-finite-extension}
 \begin{aligned}
 &\{\phi\in\operatorname{Hom}_{\mathrm{cts}}(R,A)^G:\phi(R\cap H)=0\}\\
 &\hspace{18mm}\xrightarrow{\ \sim\ }
 \{\psi\in\operatorname{Hom}_{\mathrm{cts}}(E,A)^G:\psi(E\cap H)=0\}.
 \end{aligned}
\end{equation}
The same assertion holds for every profinite abelian pro-two
coefficient group \(A\). No equality \(G=RH\) is an assumption.
\end{lemma}

\begin{proof}
\label{lem:cm-all-prime-extension-proof}\leavevmode\par
A homomorphism from a pro-odd group to a finite two-group has
trivial image, since that image has both odd and two-power order.
Also, a closed subgroup \(J\) of a pro-odd group \(Q\) is pro-odd.
Indeed, for each open normal subgroup \(W\) of \(J\), the induced
topology gives an open normal \(U\) of \(Q\) with \(J\cap U\subseteq W\).
Then \(J/W\) is a quotient of the subgroup \(J/(J\cap U)\) of the
finite odd-order group \(Q/U\).

Fix a finite coefficient group \(A\) and a character \(\psi\)
on the right of \eqref{eq:c6allrel-finite-extension}.
There is an open normal \(U\triangleleft R\) with
\(U\cap E\subseteq\ker\psi\).
In the finite quotient \(F=R/U\), put \(C=EU/U\).
The character \(\psi\) descends to an \(F\)-invariant character
\(\psi_C:C\to A\). The quotient \(Q=F/C\) is a finite quotient
of \(R/E\), so its order \(n\) is odd.

Choose representatives \(s(t)\in F\) for \(t\in Q\), with \(s(1)=1\).
If \(\bar f\) is the class of \(f\in F\), put
\[
 k(t,f)=s(t)f s(t\bar f)^{-1}\in C,\qquad
 \phi_F(f)=n^{-1}\sum_{t\in Q}\psi_C(k(t,f)).
\]
Multiplication by \(n\) is an automorphism of \(A\), which defines
\(n^{-1}\) in this formula.
Cancellation gives
\[
                  k(t,ff')=k(t,f)k(t\bar f,f').
\]
Applying \(\psi_C\), summing, and reindexing shows that \(\phi_F\)
is a homomorphism. If \(c\in C\), then
\(k(t,c)=s(t)c s(t)^{-1}\), so invariance gives
\(\phi_F(c)=n^{-1}n\psi_C(c)=\psi_C(c)\).
Composing with \(R\to F\) gives a continuous extension
\(\phi:R\to A\) of \(\psi\).

Two extensions differ by a continuous homomorphism \(R/E\to A\),
which is zero by pro-odd separation. The extension is therefore
unique, independently of \(U\) and the representatives.
For each \(g\in G\), the character \(r\mapsto\phi(grg^{-1})\)
is another extension of \(\psi\), using normality of \(E,R\)
and \(G\)-invariance of \(\psi\).
Uniqueness gives \(G\)-invariance of \(\phi\).

Set \(J=R\cap H\).
The equality \(J\cap E=E\cap H\) shows that \(\phi|_J\)
factors through \(J/(E\cap H)\).
This quotient embeds continuously into \(R/E\).
It is a topological embedding onto a closed subgroup because its
source is compact and its target is Hausdorff.
It is therefore pro-odd, so \(\phi|_J=0\).
Conversely restriction of a character on the left of
\eqref{eq:c6allrel-finite-extension} has the required invariance
and vanishing. Uniqueness proves bijectivity.

For a profinite abelian pro-two \(A\), compose \(\psi\) with every
finite quotient \(A/W\), where \(W\) is open in \(A\).
The finite extensions are compatible under quotient maps by
uniqueness. Their inverse limit is a continuous extension to \(A\),
since each of its finite coordinates is continuous.
Uniqueness, invariance, and the relative vanishing hold in every
finite quotient and hence in \(A\).
Composition of characters with any continuous homomorphism between
coefficient groups respects the unique extensions, giving naturality.
\end{proof}

\subsection{The complete proof}

\begin{proof}[Proof of Theorem~\ref{thm-aq-cm-all-prime-relative}]
\label{thm:cm-all-prime-relative-proof}\leavevmode\par
\paragraph{1. Closed normal subgroups and exact joint matching.}
The joint map \(h\) is continuous for the product topology.
Its image \(\mathcal C\) is compact and closed in the Hausdorff
product of the \(P_p\). It is an abelian pro-two group.
Equivariance \eqref{eq:c6allrel-equivariance} makes \(R_{\mathrm{all}}\)
\(G\)-normal. It is closed as a kernel, and \(V_{\mathrm{all}}\) is closed
and \(G\)-normal as its intersection with \(V_0\).

The compact image \(h(V_0)\) is a closed subgroup of \(\mathcal C\).
There is a continuous surjection
\[
                    R_0/V_0\twoheadrightarrow
                           \mathcal C/h(V_0).
\]
Its target is both pro-odd, as an image of \(R_0/V_0\), and
pro-two, as a quotient of \(\mathcal C\).
Every finite quotient is therefore trivial, so the target is trivial.
Thus
\begin{equation}\label{eq:c6allrel-full-matching}
                             h(V_0)=\mathcal C.
\end{equation}

Write \(A_0=R_0\cap H\) and \(A_V=V_0\cap H\).
The group \(A_V\) is normal in \(A_0\), and inclusion induces a
continuous injection \(A_0/A_V\to R_0/V_0\).
By compactness it is an embedding onto a closed subgroup.
The quotient \(A_0/A_V\) is consequently pro-odd.
Exactly the same argument applied to
\[
                    A_0/A_V\twoheadrightarrow
                              \mathcal C^{\mathrm{ar}}/h(A_V)
\]
proves
\begin{equation}\label{eq:c6allrel-arithmetic-matching}
                              h(A_V)=\mathcal C^{\mathrm{ar}}.
\end{equation}
These equalities concern the entire joint tuple, including
infinitely many scalar coordinates at once. No choices of separate
coordinate lifts have been combined.

\paragraph{2. The pro-odd quotient and its arithmetic image.}
For \(r\in R_0\), use \eqref{eq:c6allrel-full-matching} to choose
\(v\in V_0\) with \(h(v)=h(r)\).
Then \(rv^{-1}\in R_{\mathrm{all}}\). Hence \(R_0=R_{\mathrm{all}} V_0\).
The inclusion map \(R_{\mathrm{all}}\to R_0/V_0\) is onto and has kernel
\(R_{\mathrm{all}}\cap V_0=V_{\mathrm{all}}\). It induces the bijection
\eqref{eq:c6allrel-odd-isomorphism}, which is a homeomorphism
because its source is compact and its target is Hausdorff.
The target is pro-odd by \eqref{eq:c6allrel-normalization},
so the source is pro-odd as well.

For \(a\in A_0\), equation \eqref{eq:c6allrel-arithmetic-matching}
gives \(v\in A_V\) with \(h(v)=h(a)\).
The element \(av^{-1}\) lies in \(R_{\mathrm{all}}\cap H\) and represents
the same class as \(a\) in \(R_0/V_0\).
Every arithmetic class on the right is therefore attained by
an actual element of the arithmetic intersection on the left.
The reverse containment follows from inclusion.
More precisely, there is a commutative square
\[
 \begin{array}{ccc}
 (R_{\mathrm{all}}\cap H)/(V_{\mathrm{all}}\cap H)
       &\xrightarrow{\ \sim\ }&(R_0\cap H)/(V_0\cap H)\\
 \big\downarrow&&\big\downarrow\\
 R_{\mathrm{all}}/V_{\mathrm{all}}&\xrightarrow{\ \sim\ }&R_0/V_0 .
 \end{array}
\]
The upper arrow is surjective by the preceding matching and has
trivial kernel by the displayed intersections.
Both vertical arrows are closed embeddings.
Compactness makes both horizontal arrows topological isomorphisms.
This proves the exact arithmetic-image clause with its topology.

\paragraph{3. Kernels on the original character space.}
Every element of \(\mathcal S\) vanishes on \(R_0\), by
\eqref{eq:c6allrel-normalization}, and hence vanishes on \(R_{\mathrm{all}}\)
and \(V_{\mathrm{all}}\).

Conversely let \(\chi\in X_2\) vanish on \(R_{\mathrm{all}}\).
Its restriction to \(R_0\) descends to a continuous homomorphism
\[
                       \bar\chi:\mathcal C\longrightarrow\F_2.
\]
Indeed \(R_0/R_{\mathrm{all}}\to\mathcal C\) is a continuous bijection between
compact Hausdorff groups and is therefore a homeomorphism.
Equivariance of \(h\) and \(G\)-invariance of \(\chi\)
make \(\bar\chi\) \(G\)-invariant. It kills every difference
\(gc-c\), and continuity makes it kill
\(\overline{[G,\mathcal C]}\).

We also check its vanishing on \(\mathcal C^{\mathrm{ar}}\).
The restriction \(\chi|_K\) belongs to \(Y_2\).
Use the specified section in \eqref{eq:c6allrel-normalization}
to choose the unique \(s_\chi\in\mathcal S\) with
\(s_\chi|_K=\chi|_K\).
Since \(A_0\subseteq K\) and \(s_\chi|_{R_0}=0\), we have
\(\chi|_{A_0}=0\). Thus \(\bar\chi(\mathcal C^{\mathrm{ar}})=0\).
Equation \eqref{eq:c6allrel-coinvariant-input} now forces
\(\bar\chi=0\). Consequently \(\chi|_{R_0}=0\), and
\eqref{eq:c6allrel-normalization} gives \(\chi\in\mathcal S\).

If instead \(\chi\in X_2\) vanishes on \(V_{\mathrm{all}}\),
its restriction to \(R_{\mathrm{all}}\) descends to \(R_{\mathrm{all}}/V_{\mathrm{all}}\).
This is pro-odd by paragraph~2, so the descended map to \(\F_2\)
is zero. Hence \(\chi\) vanishes on \(R_{\mathrm{all}}\) and lies in
\(\mathcal S\) by the preceding paragraph.
With trivial coefficients, continuous first cohomology is
continuous homomorphisms, and the subgroup normality gives the
stated \(G\)-invariant targets.
This proves both equalities in
\eqref{eq:c6allrel-original-kernels} on the original domain \(X_2\).

\paragraph{4. The canonical surjection onto the retained relative quotient.}
We use the closed-denominator argument of the relative abelianization component (see Proposition~\ref{prop:aq-relative-abelianization-splitting}).
For any closed \(G\)-normal \(L\), the group
\(\overline{\langle[G,L]\rangle}\) is closed and \(G\)-normal.
Its quotient makes the image of \(L\) central, hence abelian.
The image of \(L\cap H\) in that central subgroup is compact
and closed. Its inverse image is \(D_L\), proving that
\(D_L\) is closed and \(G\)-normal and that \(B(L)\) is
profinite abelian.

Apply this to \(L=R_0\), and write \(D_0=D_{R_0}\).
The compact image \(h(D_0)\) is a closed subgroup of \(\mathcal C\).
It contains \(h(R_0\cap H)=\mathcal C^{\mathrm{ar}}\).
For \(g\in G\) and \(r\in R_0\), equivariance and the homomorphism
property give
\[
                          h([g,r])=g h(r)-h(r).
\]
Since \(h\) is onto \(\mathcal C\), the closed group \(h(D_0)\)
contains \(\overline{[G,\mathcal C]}\). The identity \eqref{eq:c6allrel-coinvariant-input}
therefore gives
\[
                               h(D_0)=\mathcal C.
\]
For each \(r\in R_0\), choose \(d\in D_0\) with \(h(d)=h(r)\).
Then \(rd^{-1}\in R_{\mathrm{all}}\), and
\begin{equation}\label{eq:c6allrel-relative-matching}
                               R_0=R_{\mathrm{all}} D_0.
\end{equation}
Thus inclusion induces a surjection \(R_{\mathrm{all}}\to R_0/D_0=B(R_0)\).
Its kernel contains \([G,R_{\mathrm{all}}]\) and \(R_{\mathrm{all}}\cap H\), and hence
contains \(D_{R_{\mathrm{all}}}\). It factors to a continuous surjection
\[
                           B(R_{\mathrm{all}})\twoheadrightarrow B(R_0).
\]
Compose with the canonical inclusion isomorphism
\(B(R_0)\simeq B\) in \eqref{eq:c6allrel-normalization}.
The resulting full relative map \(B(R_{\mathrm{all}})\twoheadrightarrow B\)
is already surjective. Composing with \(B\to B_{\max2}\)
and using the universal property of the maximal pro-two quotient
gives the second arrow of \eqref{eq:c6allrel-relative-maps}.
This arrow is precisely the one induced by \(R_{\mathrm{all}}\hookrightarrow N\).

\paragraph{5. The canonical pro-two isomorphism.}
Apply Lemma~\ref{lem:c6allrel-normal-subgroup-extension}
with \(E=V_{\mathrm{all}}\) and \(R=R_{\mathrm{all}}\).
All its hypotheses were proved in paragraphs~1--2.
For every finite abelian two-group \(A\), it gives a bijection
between the \(G\)-invariant homomorphisms on \(R_{\mathrm{all}}\) killing
\(R_{\mathrm{all}}\cap H\) and those on \(V_{\mathrm{all}}\) killing \(V_{\mathrm{all}}\cap H\).
These are exactly the continuous homomorphisms from
\(B(R_{\mathrm{all}})\) and \(B(V_{\mathrm{all}})\), respectively.
Every such homomorphism factors through the corresponding
maximal pro-two quotient.

Inclusion induces a continuous map
\[
                          i:B(V_{\mathrm{all}})_{\max2}\longrightarrow
                                      B(R_{\mathrm{all}})_{\max2}.
\]
It is well defined because inclusion sends \(D_{V_{\mathrm{all}}}\)
into \(D_{R_{\mathrm{all}}}\), followed by the maximal pro-two quotient.
Precomposition with \(i\) is bijective for every finite
abelian two-group \(A\).

The image of \(i\) is compact and closed.
If it were proper, the nonzero profinite abelian pro-two group
\(B(R_{\mathrm{all}})_{\max2}/i(B(V_{\mathrm{all}})_{\max2})\) would have a nonzero
finite quotient. That quotient would be a nonzero character of
\(B(R_{\mathrm{all}})_{\max2}\) whose pullback is zero, contradicting
injectivity of precomposition.
If \(z\ne1\) lay in \(\ker i\), a finite quotient of
\(B(V_{\mathrm{all}})_{\max2}\) would detect \(z\).
Surjectivity of precomposition would factor this quotient through
\(i\), contradicting that detection.
Thus \(i\) is bijective; compactness and the Hausdorff property
make it a topological isomorphism.

Every map used here comes from the displayed subgroup inclusions
and quotient maps. In particular the composite in
\eqref{eq:c6allrel-relative-maps} is the map induced by
\(V_{\mathrm{all}}\hookrightarrow N\). All canonicity assertions refer to
these actual maps, rather than a choice of abstract isomorphism.
This completes every clause of the theorem.
\end{proof}

\subsection{Coefficient scope and the original surjection argument}

The two kernel equalities concern \(\F_2\) and the original space
\(X_2\). The proof of the first relative map uses all finite
abelian two-groups, and the extension lemma also holds for every
profinite abelian pro-two coefficient group, including \(\Z_2\).
It therefore detects the full maximal pro-two quotients, with
no finite-generation assumption.
A calculation with \(\F_2\) alone would not establish this
quotient isomorphism.

The scalar-degree set is all primes \(p\geq5\).
No restriction to the primes with an already computed finite
first layer is imposed. Compact joint images, their closed
quotients, and exact matching are used throughout; coordinatewise
surjectivity is not substituted for joint surjectivity.
The arithmetic statement concerns the actual compact subgroup \(H\).
The transfer argument does not require \(H\) to be normal.

The proof establishes a surjection on the full relative groups
\(B(R_{\mathrm{all}})\to B\), as well as the stated pro-two surjection.
It makes no assertion that the first arrow before taking maximal
pro-two quotients is an isomorphism, or that the right-hand
surjection is injective.

The original proof gives another argument for the final surjection.
By the established relative splitting,
\[
 X_2=\operatorname{Hom}_{\mathrm{cts}}(B,\F_2)\oplus\mathcal S.
\]
The image of the inclusion-induced map
\(B(R_{\mathrm{all}})_{\max2}\to B_{\max2}\) is compact and closed.
If it were proper, its nonzero compact abelian pro-two quotient would have
a nonzero continuous character to \(\F_2\): take a nontrivial finite
abelian two-group quotient and then a quotient of order two. Pulling that
character back gives an original relative character vanishing on
\(R_{\mathrm{all}}\). The proved kernel equality puts it in
\(\mathcal S\), whereas the displayed direct sum makes its intersection
with the relative character summand zero. This contradiction proves
surjectivity by the original finite-character method as well.

The original second kernel argument also applies directly.
A relative character vanishing on \(V_{\mathrm{all}}\) descends on
\(V_0\) to the same actual joint scalar group \(\mathcal C\), because
\(h(V_0)=\mathcal C\). Its descended character vanishes on the arithmetic
image, since \(h(V_0\cap H)=\mathcal C^{\mathrm{ar}}\), and kills the
closed action differences by invariance. The coinvariant identity makes
it zero. The known relative restriction isomorphism for \(V_0\) then
makes the original relative character zero. Together with the same
section summand, this gives the second original kernel equality.
\space
\section{The continuous conjugation module has vanishing cohomology}
\label{sec:cm-conjugation-cohomology}

The scalar character module is a continuous direct sum of finite modules.
The integral augmentation identity makes the cyclic difference invertible,
but the ambient cohomology calculation also needs the structure of the
whole normalized quotient. Normal odd translations can be removed, after
which a central odd multiplier group has no fixed vectors. Exact averaging
then proves vanishing in every degree.

\sourcecredit{The complete module statement and its odd-inertia method are \cite[Lemma~35.4]{C5AArithmeticQuotient2026}.
The proof below gives a second construction using the exact joint quotient
of Lemma~\ref{lem:aq-radical-protwo-intersection} and the whole normalization
of Theorem~\ref{thm-aq-quadratic-normalization}.
The classical averaging and continuous-cochain results are in
\citet[Chapter~II, Proposition~1.30 and Corollary~1.31, p.~70;
Remark~1.35, p.~72; Proposition~4.2, pp.~87--88]{MilneCFT}.
The all-degree continuous descent needed here is proved explicitly.}

\subsection{The actual quotient and its discrete character module}

Let \(G=\widehat{\mathrm{GT}}\), let \(H\) be its actual compact
arithmetic subgroup, and retain the multiplier \(\lambda\).
Write
\[
 M=\ker\lambda,\qquad
 D=M\cap\bigcap_{q\ {\rm prime}}\ker\rho_q,\qquad
 R_D=D\cap\ker\Phi_2,\qquad R_0=R_{\rm quad}.
\]
The complete normalization theorem (see Theorem~\ref{thm-aq-quadratic-normalization}) gives
closed normality, \(R_0\subseteq R_D\), and \(G=R_0H\).
Its exact normalized quotient is
\begin{equation}\label{eq:cm-cohomology-normalization-kernel}
 K_0:=R_D/R_0
 \simeq \mathcal U_{\rm cub}
       \times\prod_{q\geq5}\F_2
       \times\prod_{\substack{r<q\\r,q\ {\rm odd\ primes}}}\F_2.
\end{equation}
Here
\[
 \mathcal U_{\rm cub}
 =\{u\in1+4\Z_2[\omega]:u\bar u=1\},
 \qquad \omega^2+\omega+1=0.
\]
This is a compact abelian pro-two group.
The normalization coordinates are equivariant: \(G\) acts
trivially on the displayed quadratic factors, and acts on
\(\mathcal U_{\rm cub}\) by identity or inversion.
Consequently the conjugation action on \(K_0\) has image of
order at most two.  This conclusion concerns the whole
kernel \(K_0\), including the infinite product of quadratic
coordinates.

Let \(\mathcal I\) be any collection of primes at least five.
For each \(p\in\mathcal I\), retain the full signed local groups
\[
 \begin{gathered}
 h=(p-1)/2,\qquad
 \mathcal O_p=\Z_2\otimes\Z[\zeta_p],\qquad
 \Gamma_p=\langle s_p\rangle\simeq(\Z/p\Z)^\times,\\
 s_p(\zeta_p)=\zeta_p^{g_p},\qquad
 c_p=s_p^h,\qquad
 U_p=1+2\mathcal O_p,\\
 T_p=\{u\in U_p:u\,c_p(u)=1\},\qquad
 P_p=(s_p-1)T_p .
 \end{gathered}
\]
The residue \(g_p\) is primitive modulo \(p\).
For multiplicative units, \((s_p-1)u=s_p(u)/u\).
The compact-cover component (see Lemma~\ref{lem:aq-cyclic-cover-similitudes}) supplies the actual
continuous scalar \(h_p:M\to U_p\) and its exact equivariance
\begin{equation}\label{eq:cm-cohomology-scalar-action}
 h_p(gxg^{-1})=[\lambda(g)\bmod p]\,h_p(x)
                       \qquad(g\in G,\ x\in M).
\end{equation}
The signs component (see Proposition~\ref{prop-aq-cm-coinvariants-signs}) gives \(h_p(R_0)\subseteq P_p\)
without discarding any two-primary torsion.

Set
\[
 \begin{aligned}
 \mathcal C_p&=h_p(R_0),&
 \mathcal C_p^{\rm ar}&=h_p(R_0\cap H),\\
 \mathcal C&=h_{\mathcal I}(R_0),&
 \mathcal C^{\rm ar}&=h_{\mathcal I}(R_0\cap H),&
 E_p&=\mathcal C_p/\mathcal C_p^{\rm ar}.
 \end{aligned}
\]
The checked complete exact-product theorem (see Theorem~\ref{thm-aq-cm-exact-products}) gives
the canonical equivariant topological identifications
\begin{equation}\label{eq:cm-cohomology-product-input}
 \mathcal C=\prod_{p\in\mathcal I}\mathcal C_p,\qquad
 \mathcal C^{\rm ar}=\prod_{p\in\mathcal I}\mathcal C_p^{\rm ar},
 \qquad
 \mathcal C/\mathcal C^{\rm ar}
       \simeq\prod_{p\in\mathcal I}E_p.
\end{equation}
All these are actual compact images or compact Hausdorff
quotients.  In particular, the arithmetic subgroup in each
quotient is closed.  That theorem also gives, for every prime
in the present arbitrary collection,
\begin{equation}\label{eq:cm-cohomology-arithmetic-lower-input}
                Q_p(s_p)P_p\subseteq\mathcal C_p^{\rm ar}.
\end{equation}
This is the complete arithmetic range supplied by the mixed-inertia input (see Proposition~\ref{prop-aq-cm-mixed-inertia}), as used and proved sufficient
in (see Theorem~\ref{thm-aq-cm-exact-products}); no full arithmetic scalar surjectivity is
being added here.

The polynomial in \eqref{eq:cm-cohomology-arithmetic-lower-input} is the specified
integral polynomial
\begin{equation}\label{eq:cm-cohomology-polynomial}
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k,
 \qquad
 \varphi_k=
 \begin{cases}
 1,&\text{the least positive residue of \(g_p^{-k}\) is at most \(h\)},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The sequence has period \(2h\) and satisfies
\(\varphi_{k+h}=1-\varphi_k\).
Neither a nonzero determinant for \(Q_p\) nor membership in the
earlier restricted prime set \(\mathcal A\) is assumed.

Finally put
\[
 \Gamma_0=G/R_0,\qquad
 \mathscr U_p=\operatorname{Hom}_{\mathrm{cts}}(E_p,\F_2),\qquad
 \mathscr U=\operatorname{Hom}_{\mathrm{cts}}
                   (\mathcal C/\mathcal C^{\rm ar},\F_2).
\]
All character groups carry the discrete topology and the specified
left action
\begin{equation}\label{eq:cm-cohomology-dual-convention}
                      (g\chi)(x)=\chi(g^{-1}xg).
\end{equation}
The scalar equivariance shows that \(R_0\), which has
multiplier one, acts trivially.  Thus these are actions of
the specified group \(\Gamma_0\).

\subsection{Two coprime group and cohomology facts}

\begin{lemma}\label{lem:cm-cohomology-central-odd-lift}
Suppose
\[
                      1\longrightarrow K\longrightarrow P
                         \longrightarrow A\longrightarrow1
\]
is an exact sequence of profinite groups, \(K\) is abelian
pro-two, \(A\) is abelian pro-odd, and the conjugation action
of \(P\) on \(K\) has pro-two image.
Then \(P\) is abelian and
\[
                        P=K\times P_{\rm o},
\]
where \(P_{\rm o}\to A\) is a topological isomorphism and
\(P_{\rm o}\) is the unique pro-odd complement of \(K\).
This complement is characteristic in \(P\).
\end{lemma}

\begin{proof}\label{lem:cm-cohomology-central-odd-lift-proof}\leavevmode\par
The action on \(K\) kills \(K\), since \(K\) is abelian.
It factors through the pro-odd group \(A\), so its pro-two
image is trivial.  Thus \(K\) is central in \(P\).
Because \(A\) is abelian, every commutator in \(P\) lies
in \(K\).  For fixed \(x\in P\), the map
\[
                          y\longmapsto[x,y]
\]
is then a continuous homomorphism to \(K\), is trivial
on \(K\), and factors through \(A\).
A continuous image of a pro-odd group in a pro-two group
is trivial: every finite quotient of the image has both
odd order and two-power order.  Hence all commutators
in \(P\) vanish.

Every profinite abelian group has its canonical primary
decomposition \(P=P_2\times P_{\rm o}\).
One can construct the factors by the idempotents of
\(\widehat{\Z}=\Z_2\times\prod_{\ell\ne2}\Z_\ell\)
acting by continuous powers, or by the compatible
primary decompositions of all finite quotients.
The pro-two factor \(P_2\) maps trivially to \(A\), so
\(P_2\subseteq K\); conversely \(K\subseteq P_2\).
Thus \(P_2=K\).
The remaining factor maps bijectively to \(A\) and is
homeomorphic to it by compactness.
Every pro-odd subgroup of \(P\) is contained in this
factor, which proves uniqueness of the complement.
The primary factors are characteristic.
\end{proof}

\begin{lemma}\label{lem:cm-cohomology-odd-inflation}
Let \(\Pi\) be a profinite group and let \(L\) be a closed
normal pro-odd subgroup.  For any discrete continuous
\(\F_2[\Pi]\)-module \(A\), there are natural isomorphisms
\begin{equation}\label{eq:cm-cohomology-odd-inflation}
 H^j_{\mathrm{cts}}(\Pi/L,A^L)\xrightarrow{\sim}
 H^j_{\mathrm{cts}}(\Pi,A)\qquad(j\geq0).
\end{equation}
In particular, \(A^L=0\) implies vanishing in every degree.
\end{lemma}

\begin{proof}\label{lem:cm-cohomology-odd-inflation-proof}\leavevmode\par
We include the all-degree argument so that no low-degree
relative-character theorem is being extrapolated.
For a discrete continuous \(L\)-module, each vector is
fixed by an open normal subgroup of \(L\).
If \(J\triangleleft L\) is such a subgroup, put
\[
                 \operatorname{av}_L(a)
                    =\frac{1}{[L:J]}\sum_{\ell\in L/J}\ell a .
\]
The index is odd, hence invertible on \(\F_2\)-modules.
The result is independent of \(J\): passing to a smaller
normal subgroup repeats every term by the refinement
index and divides by the same index.
This defines an invariant projection.
If an invariant vector in a quotient module has a lift,
averaging that lift gives an invariant lift.
Thus the functor of \(L\)-invariants is exact on discrete
continuous \(\F_2\)-modules.
Normality of \(L\) makes the invariant subspace a discrete
continuous \(\Pi/L\)-module and makes averaging compatible
with the ambient action.

For completeness, continuous cohomology is the derived
functor of invariants in this discrete module category.
The standard continuous coinduced resolution proves this:
continuous maps from a finite Cartesian power of the
profinite group to a discrete module are locally constant
with finite image, the homogeneous bar differential is
alternating deletion of coordinates, and insertion of
the identity contracts the underlying augmented complex.
Its coinduced terms are injective here, since vector
spaces over \(\F_2\) are injective and coinduction is
right adjoint to the exact forgetful functor.
This identifies its invariant complex with the usual
continuous cochain complex.

The functor \(A\mapsto A^L\), from discrete \(\Pi\)-modules
to discrete \(\Pi/L\)-modules, is right adjoint to exact
inflation.  It therefore carries injectives to injectives.
Apply it to an injective resolution of \(A\).
Exactness just proved makes the result an injective
resolution of \(A^L\).
Taking \(\Pi/L\)-invariants of that resolution is precisely
the same complex as taking \(\Pi\)-invariants of the
original resolution.
Their cohomology groups are equal in every degree.
This proves \eqref{eq:cm-cohomology-odd-inflation}, including degree zero.
\end{proof}

The averaging in this lemma is the usual coprime
cohomology mechanism underlying (see Lemma~\ref{lem:aq-coprime-relative}).
The proof above supplies the all-degree discrete-module
and quotient statements required here.

\subsection{The module theorem}

\begin{lemma}[The continuous conjugation module]
\label{lem-aq-cm-conjugation-cohomology}
There is an equivariant identification
$\mathscr U=\bigoplus_{p\in\mathcal I}\mathscr U_p$.
Each $\mathscr U_p$ is finite and $s_p-1$ is invertible
on it. The discrete module $\mathscr U$ is continuous, and
\begin{equation}
               H^j_{\mathrm{cts}}(\Gamma_0,\mathscr U)=0
                                      \qquad(j\geq0).
\label{eq-aq-cm-conjugation-cohomology}
\end{equation}
\end{lemma}

The proof first determines the finite-support dual and its exact cyclic
operator. It then lifts the normal odd translations of the full radical
quotient, identifies the remaining central odd multiplier factor, and
computes its invariant space. Two applications of the preceding
continuous-cohomology lemma give every degree, for an arbitrary collection
of scalar primes.

\begin{proof}\label{lem:cm-conjugation-cohomology-proof}\leavevmode\par
\paragraph{1. The finite character modules.}

The arithmetic images in \eqref{eq:cm-cohomology-product-input} are
\(G\)-stable, as already established in (see Theorem~\ref{thm-aq-cm-exact-products}).
Explicitly, they are \(H\)-stable, \(R_0\) acts trivially
on all scalar images by \eqref{eq:cm-cohomology-scalar-action}, and
\(G=R_0H\).
Thus the product quotient and every \(E_p\) carry precisely
the coordinatewise cyclotomic actions used below.

\paragraph{Finite support and finiteness of the factors}

Let \(\chi:\prod_p E_p\to\F_2\) be a continuous homomorphism.
Its kernel is open, so it contains a basic neighborhood
\[
               \prod_{p\in F}W_p\times\prod_{p\notin F}E_p
\]
of the identity for some finite \(F\subseteq\mathcal I\)
and identity neighborhoods \(W_p\subseteq E_p\).
In particular, \(\chi\) kills the entire product outside \(F\).
It therefore factors through \(\prod_{p\in F}E_p\).
A homomorphism on this finite product is the sum of its
restrictions to the individual coordinate factors.
These restrictions are continuous and uniquely determined.
Conversely, any finite sum of continuous coordinate
characters is continuous on the full product.
Together with \eqref{eq:cm-cohomology-product-input}, this proves the
canonical identification
\begin{equation}\label{eq:cm-cohomology-dual-sum}
                \mathscr U\simeq\bigoplus_{p\in\mathcal I}\mathscr U_p .
\end{equation}
The action does not permute the coordinate factors, and
\eqref{eq:cm-cohomology-dual-convention} restricts to the same convention
on each one.  Hence \eqref{eq:cm-cohomology-dual-sum} is equivariant.

We next check finiteness without assuming that \(E_p\) itself is finite. The integral logarithm (see Proposition~\ref{prop-aq-cm-integral-reflex}) is
the topological group isomorphism
\[
                   \log:1+4\mathcal O_p\xrightarrow{\sim}4\mathcal O_p.
\]
It is used only on this indicated domain.
The ring \(\mathcal O_p\) is finite free over \(\Z_2\).
The subgroup
\[
                   \mathcal C_{p,4}=\mathcal C_p\cap(1+4\mathcal O_p)
\]
is open and closed in \(\mathcal C_p\).
Its logarithm is a closed additive subgroup of
\(4\mathcal O_p\).  It is stable under every element of
\(\Z_2\): approximate that element by integers, apply the
integer multiples, and use closedness.
It is consequently a submodule of a finite free
\(\Z_2\)-module and is finitely generated over \(\Z_2\).
The quotient \(\mathcal C_p/\mathcal C_{p,4}\) is finite,
since \(U_p/(1+4\mathcal O_p)\) is finite.
A finite set of lifts of its generators, together with
finitely many logarithmic generators of \(\mathcal C_{p,4}\),
topologically generates \(\mathcal C_p\).
Indeed, their closed generated subgroup contains
\(\mathcal C_{p,4}\) and maps onto the finite quotient.

A continuous homomorphism from a group with \(d\) fixed
topological generators to \(\F_2\) is determined by their
\(d\) values.  Hence
\(\operatorname{Hom}_{\mathrm{cts}}(\mathcal C_p,\F_2)\) is finite.
Pullback from \(E_p\) embeds \(\mathscr U_p\) into this finite
character group.  Thus \(\mathscr U_p\) is finite.
This proof keeps all finite signs and does not apply the
logarithm injectively to \(1+2\mathcal O_p\).

\paragraph{The integral inverse and the contragredient action}

Telescoping the specified polynomial gives
\[
 \epsilon_p:=Q_p(1)
   =\varphi_{h-1}-\varphi_{-1}
   =1-2\varphi_{-1}\in\{1,-1\}.
\]
Therefore
\[
                  L_p(X)=\frac{1-\epsilon_pQ_p(X)}{X-1}
\]
is an integral polynomial and
\begin{equation}\label{eq:cm-cohomology-bezout}
                 1=\epsilon_pQ_p(X)+(X-1)L_p(X)
                                      \quad\text{in }\Z[X].
\end{equation}
The group \(\mathcal C_p\) and its arithmetic subgroup are
stable under \(s_p\); the latter follows either from the
already stated equivariance or from an arithmetic lift
of a generator modulo \(p\).
By \(\mathcal C_p\subseteq P_p\) and
\eqref{eq:cm-cohomology-arithmetic-lower-input}, the operator \(Q_p(s_p)\)
acts trivially on \(E_p\).
The identity \eqref{eq:cm-cohomology-bezout} therefore becomes
\begin{equation}\label{eq:cm-cohomology-inverse-on-E}
        (s_p-1)L_p(s_p)=L_p(s_p)(s_p-1)=1
                                     \quad\text{on }E_p .
\end{equation}
Both operators are continuous.  Thus \(s_p-1\) is
a topological automorphism of the entire compact quotient
\(E_p\), even when this quotient is infinite.

There is a convention to check on the dual.
Let \(T\) denote the automorphism \(s_p\) of \(E_p\).
By \eqref{eq:cm-cohomology-dual-convention}, \(s_p\) acts on characters
by precomposition with \(T^{-1}\), not with \(T\).
Accordingly,
\[
                   (s_p-1)\chi=\chi\circ(T^{-1}-1).
\]
The continuous automorphism on the right has inverse
\[
          (T^{-1}-1)^{-1}=-L_p(T)T,
\]
because \(T^{-1}-1=-T^{-1}(T-1)\) and
\eqref{eq:cm-cohomology-inverse-on-E} holds.
Precomposition with this inverse is the inverse of
\(s_p-1\) on \(\mathscr U_p\).
This proves the claimed invertibility with exactly the
original left-action convention.

\paragraph{Continuity of the discrete action}

The action on \(E_p\), and hence on \(\mathscr U_p\),
factors through the finite group
\(\Gamma_p=(\Z/p\Z)^\times\) by \eqref{eq:cm-cohomology-scalar-action}.
The map \(\Gamma_0\to\Gamma_p\) is continuous:
it is the multiplier modulo \(p\), which kills \(R_0\).
Every element of \(\mathscr U\) has finite support by
\eqref{eq:cm-cohomology-dual-sum}.
The intersection of the kernels of these finitely many
maps \(\Gamma_0\to\Gamma_p\) is open and fixes that element.
Every stabilizer is therefore open, which is exactly
continuity of this action on the discrete module.
This also verifies continuity when \(\mathcal I\) is infinite.

\paragraph{2. The exact ambient group.}

We now use the earlier joint-image theorem
(see Lemma~\ref{lem:aq-radical-protwo-intersection}), which is an explicitly cited dependency
of the complete normalization theorem.
Write
\[
 \mathcal E_2=\Phi_2(G),\qquad
 D_2=\{(u,t)\in\Z_2^\times\ltimes\Z_2:
                  t\bmod2=(u^2-1)/8\bmod2\}.
\]
The group \(\mathcal E_2\) is pro-two and comes with its
specified based quotient \(\mathcal E_2\to D_2\).
Let
\begin{equation}\label{eq:cm-cohomology-radical-group}
 A_{\rm rad}
 =\{(u,(t_q)_q):
      u\in\widehat{\Z}^{\times},\
      t_q\in\widehat{\Z},\
      t_q\bmod2=\epsilon_q(u)\}.
\end{equation}
Here \(q\) runs through every rational prime and
\(\epsilon_q:\widehat{\Z}^{\times}\to\F_2\) is the
continuous quadratic character recording the action
on \(\sqrt q\).  The group law is
\[
       (u,(t_q))(v,(r_q))=(uv,(t_q+u r_q)).
\]
Its map to \(D_2\) takes the two-adic multiplier and
the two-adic coordinate \(t_{2,2}\). The exact statement is the topological isomorphism
\begin{equation}\label{eq:cm-cohomology-joint-quotient}
       \overline\Gamma:=G/R_D
           \simeq\mathcal E_2\times_{D_2}A_{\rm rad}.
\end{equation}
It identifies both the full and arithmetic images with
this complete fiber product.  In particular, it is not
only a description of a few finite quotients.
Combining it with \eqref{eq:cm-cohomology-normalization-kernel} gives
\begin{equation}\label{eq:cm-cohomology-Gamma-extension}
 1\longrightarrow K_0\longrightarrow\Gamma_0
                 \longrightarrow\overline\Gamma\longrightarrow1.
\end{equation}

\paragraph{3. Removing odd radical translations.}

Put
\[
                    \widehat{\Z}_{\rm o}
                       =\prod_{\ell\ne2}\Z_\ell.
\]
Inside \(\overline\Gamma\), define \(\overline T_{\rm o}\)
by setting the \(\mathcal E_2\)-coordinate to \(1\), the
multiplier to \(1\), and every two-adic radical coordinate
to \(0\), while allowing all odd-primary radical coordinates.
The parity conditions in \eqref{eq:cm-cohomology-radical-group} are then
satisfied.  This gives a closed normal subgroup
\begin{equation}\label{eq:cm-cohomology-odd-translations}
             \overline T_{\rm o}\simeq
                       \prod_{q\ {\rm prime}}\widehat{\Z}_{\rm o}.
\end{equation}
It is abelian pro-odd.
Normality follows directly from the affine law:
conjugation scales each translation by the multiplier
and preserves its zero two-adic component.

Let \(P_T\) be its full preimage in \(\Gamma_0\).
The exact sequence
\[
           1\longrightarrow K_0\longrightarrow P_T
                    \longrightarrow\overline T_{\rm o}
                    \longrightarrow1
\]
satisfies Lemma~\ref{lem:cm-cohomology-central-odd-lift}, since the
conjugation image on \(K_0\) has order at most two.
It follows that
\[
                         P_T=K_0\times T_{\rm o},
 \qquad T_{\rm o}\xrightarrow{\sim}\overline T_{\rm o}.
\]
The subgroup \(T_{\rm o}\) is characteristic in the
normal group \(P_T\), hence normal in \(\Gamma_0\).
It is closed and pro-odd.
Its multiplier is exactly \(1\), since the multiplier
factors through \(\overline\Gamma\) and is \(1\) on
\(\overline T_{\rm o}\).
Consequently \(T_{\rm o}\) acts trivially on all \(E_p\)
and on \(\mathscr U\).

Set
\[
                         \Gamma_1=\Gamma_0/T_{\rm o}.
\]
The kernel \(K_0\) injects as a closed subgroup of
\(\Gamma_1\), and
\begin{equation}\label{eq:cm-cohomology-Gamma1-extension}
 1\longrightarrow K_0\longrightarrow\Gamma_1
       \longrightarrow\overline\Gamma/\overline T_{\rm o}
       \longrightarrow1.
\end{equation}
Its conjugation action still has order at most two.
All these are genuine topological quotient identifications:
the kernels are closed, and continuous bijections between
the displayed compact Hausdorff groups are homeomorphisms.

\paragraph{4. The central odd multiplier factor.}

Let
\[
             \mathbb V=\widehat{\Z}^{\times}
                         =\mathbb V_2\times\mathbb V_{\rm o}
\]
be the primary decomposition of this profinite abelian
group into its pro-two and pro-odd factors.
Every \(\epsilon_q\) kills \(\mathbb V_{\rm o}\), because
its target has order two.
The local projection \(\mathbb V\to\Z_2^\times\) also
kills \(\mathbb V_{\rm o}\).
After quotienting by \(\overline T_{\rm o}\), only the
two-adic radical coordinates remain.
Their affine action therefore depends only on
\(\mathbb V_2\).
The parity conditions and the fiber-product condition
with \(D_2\) also depend only on \(\mathbb V_2\).

More explicitly, let \(J_2\) be the group of tuples
\[
                   (e,u_2,(t_{q,2})_q)
\]
with \(e\in\mathcal E_2\), \(u_2\in\mathbb V_2\), and
\(t_{q,2}\in\Z_2\), subject to
\[
 t_{q,2}\bmod2=\epsilon_q(u_2),\qquad
 \pi(e)=(\operatorname{pr}_2(u_2),t_{2,2})\in D_2.
\]
It is a closed subgroup of
\[
             \mathcal E_2\times
                      \bigl(\mathbb V_2\ltimes\prod_q\Z_2\bigr),
\]
and hence is pro-two.
The map which decomposes \(u=u_2u_{\rm o}\) and keeps
these two-adic translation coordinates gives
\begin{equation}\label{eq:cm-cohomology-base-splitting}
       \overline\Gamma/\overline T_{\rm o}
                       \simeq J_2\times\mathbb V_{\rm o}.
\end{equation}
To check surjectivity, choose the omitted odd-primary
translation coordinates to be zero.
This gives a tuple in \eqref{eq:cm-cohomology-radical-group}, with the
required parity and common \(D_2\)-coordinate.
The kernel is precisely \(\overline T_{\rm o}\).
The affine law shows that the displayed product is a
direct product; compactness gives the stated topology.

Take the full preimage \(P_V\) of the normal central
factor \(\mathbb V_{\rm o}\) in \(\Gamma_1\).
The extension
\[
              1\longrightarrow K_0\longrightarrow P_V
                       \longrightarrow\mathbb V_{\rm o}
                       \longrightarrow1
\]
again satisfies Lemma~\ref{lem:cm-cohomology-central-odd-lift}.
There is a characteristic pro-odd factor \(Z_{\rm o}\)
such that
\begin{equation}\label{eq:cm-cohomology-central-multiplier}
                 P_V=K_0\times Z_{\rm o},\qquad
                 Z_{\rm o}\xrightarrow{\sim}\mathbb V_{\rm o}.
\end{equation}
It is closed and normal in \(\Gamma_1\).
In fact it is central.
Conjugation by any element of \(\Gamma_1\) preserves the
unique pro-odd factor of \(P_V\), and its induced action
on \(\mathbb V_{\rm o}\) is trivial by
\eqref{eq:cm-cohomology-base-splitting}.
The isomorphism in \eqref{eq:cm-cohomology-central-multiplier} forces
that conjugation to be trivial on \(Z_{\rm o}\).
Under this isomorphism, the multiplier of \(Z_{\rm o}\)
is exactly the corresponding element of
\(\mathbb V_{\rm o}\subseteq\widehat{\Z}^{\times}\).
No arithmetic section or choice of a central inertia
lift has been presumed.

\paragraph{5. Vanishing in every degree.}

For a fixed \(p\), write \(p-1=2^a m\) with \(m\) odd.
Let
\[
                       \Delta_p=\langle s_p^{2^a}\rangle
                                  \subseteq\Gamma_p.
\]
This is its unique subgroup of odd order.
The multiplier image of \(Z_{\rm o}\) modulo \(p\)
is exactly \(\Delta_p\).
Indeed, the projection
\(\widehat{\Z}^{\times}\to(\Z/p\Z)^\times\) is surjective;
primary decomposition carries its pro-odd factor onto
the odd-order factor of this finite abelian quotient.
For a direct verification, lift any element of
\(\Delta_p\), decompose the lift into its pro-two and
pro-odd factors, and compare the unique primary
components of its image in the cyclic target.

We claim
\begin{equation}\label{eq:cm-cohomology-no-odd-invariants}
                         \mathscr U_p^{\Delta_p}=0.
\end{equation}
The subspace on the left is stable under \(s_p\).
On it, \(s_p^{2^a}\) is the identity.
Over \(\F_2\),
\[
                         (s_p-1)^{2^a}=s_p^{2^a}-1.
\]
Hence \(s_p-1\) is nilpotent on this subspace.
But it is invertible on all of \(\mathscr U_p\), by
the already proved dual operator calculation, so the
subspace must be zero.
This also handles \(m=1\): in that case the full
\(\mathscr U_p\) is zero.
The argument uses the actual dual action and is
unaffected by its inverse convention.

The \(Z_{\rm o}\)-action is coordinatewise under
\eqref{eq:cm-cohomology-dual-sum}.  A vector fixed by \(Z_{\rm o}\)
has every coordinate fixed by its full image
\(\Delta_p\), so \eqref{eq:cm-cohomology-no-odd-invariants} gives
\[
                              \mathscr U^{Z_{\rm o}}=0.
\]
This holds for an arbitrary collection \(\mathcal I\).
Only finite support of each individual vector is used;
no finite-dimensional bound on the full module is needed.

The module \(\mathscr U\) descends continuously to
\(\Gamma_1\), because \(T_{\rm o}\) acts trivially.
Apply Lemma~\ref{lem:cm-cohomology-odd-inflation} first to
\(T_{\rm o}\triangleleft\Gamma_0\):
\[
             H^j_{\mathrm{cts}}(\Gamma_0,\mathscr U)
                      \simeq H^j_{\mathrm{cts}}(\Gamma_1,\mathscr U).
\]
Apply it again to \(Z_{\rm o}\triangleleft\Gamma_1\):
\[
 H^j_{\mathrm{cts}}(\Gamma_1,\mathscr U)
       \simeq H^j_{\mathrm{cts}}(\Gamma_1/Z_{\rm o},
                                \mathscr U^{Z_{\rm o}})
       =0.
\]
Both applications are valid in every degree \(j\geq0\).
Together with the finite direct-sum, finiteness, operator,
and continuity arguments, this proves every clause of
the lemma at its exact \(\Gamma_0=G/R_0\) scope.

\end{proof}

\subsection{Alternative proof through the odd inertia normal closure}

The following alternative follows the original prime-specific inertia method of \cite[Lemma~35.4]{C5AArithmeticQuotient2026}.
Its arithmetic inputs are Theorem~\ref{thm-aq-quadratic-normalization},
Theorem~\ref{thm-aq-cm-exact-products},
Proposition~\ref{prop-aq-cm-mixed-inertia}, and
Lemma~\ref{lem:aq-joint-rational-kummer}, with their established source credits.
The classical cohomology construction is due to Hochschild and Serre at the
locators specified below.

Let \(G=\widehat{\mathrm{GT}}\), let \(H\) be the actual
closed arithmetic subgroup, and put
\[
 M=\ker\lambda,\qquad
 D=M\cap\bigcap_{q\ {\rm prime}}\ker\rho_q,\qquad
 R_D=D\cap\ker\Phi_2,\qquad R_0=R_{\rm quad}. \] The normalization theorem gives closed normality
of these kernels and the actual equality \(G=R_0H\).
Let \(\mathcal I\) be any collection of primes at least five.
For the actual scalar maps \(h_p\), retain
\[
 \begin{aligned}
 \mathcal C_p&=h_p(R_0),&
 \mathcal C_p^{\rm ar}&=h_p(R_0\cap H),&
 E_p&=\mathcal C_p/\mathcal C_p^{\rm ar},\\
 \mathcal C&=h_{\mathcal I}(R_0),&
 \mathcal C^{\rm ar}&=h_{\mathcal I}(R_0\cap H),&
 \Gamma_0&=G/R_0.
 \end{aligned}
\]
Every arithmetic image is compact and therefore closed. The complete product theorem gives \begin{equation}\label{eq:cm-odd-inertia-products}
 \mathcal C=\prod_p\mathcal C_p,\qquad
 \mathcal C^{\rm ar}=\prod_p\mathcal C_p^{\rm ar},\qquad
 \mathcal C/\mathcal C^{\rm ar}\simeq\prod_pE_p
\end{equation}
as equivariant compact Hausdorff groups.
No restriction to the earlier prime set \(\mathcal A\)
is imposed.

The local notation is
\[
 \begin{gathered}
 h=(p-1)/2,\quad
 \mathcal O_p=\Z_2\otimes\Z[\zeta_p],\quad
 s_p(\zeta_p)=\zeta_p^{g_p},\quad c_p=s_p^h,\\
 U_p=1+2\mathcal O_p,\quad
 T_p=\{u\in U_p:u\,c_p(u)=1\},\quad P_p=(s_p-1)T_p,
 \end{gathered}
\]
where \(g_p\) is primitive modulo \(p\).
The compact-cover normalizer identity is
\begin{equation}\label{eq:cm-odd-inertia-scalar-conjugation}
 h_p(gxg^{-1})=[\lambda(g)\bmod p]\,h_p(x)
                         \qquad(g\in G,\ x\in M). \end{equation} The signs and mixed-inertia components, as assembled
in the product theorem, give
\begin{equation}\label{eq:cm-odd-inertia-bounds}
                  \mathcal C_p\subseteq P_p,\qquad
                  Q_p(s_p)P_p\subseteq\mathcal C_p^{\rm ar}.
\end{equation}
The complete signed groups are meant in these formulas.

The polynomial \(Q_p\in\Z[X]\) is
\[
 Q_p(X)=\sum_{k=0}^{h-1}(\varphi_k-\varphi_{k-1})X^k,
 \qquad
 \varphi_k=
 \begin{cases}
 1,&g_p^{-k}\text{ has least positive residue at most }h,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Since \(\varphi_{k+h}=1-\varphi_k\), it satisfies
\[
                 \varepsilon_p:=Q_p(1)\in\{1,-1\}.
\]
Write its augmentation division in the notation of the augmentation identity:
\begin{equation}\label{eq:cm-odd-inertia-augmentation}
       Q_p(X)=\varepsilon_p+(X-1)F_p^{\rm op}(X),
                 \qquad F_p^{\rm op}(X)\in\Z[X].
\end{equation}

The discrete character groups have the specified left action
\[
 \mathscr U_p=\operatorname{Hom}_{\mathrm{cts}}(E_p,\F_2),\qquad
 \mathscr U=\operatorname{Hom}_{\mathrm{cts}}
                     (\mathcal C/\mathcal C^{\rm ar},\F_2),
 \qquad (g\chi)(x)=\chi(g^{-1}xg).
\]
By \eqref{eq:cm-odd-inertia-scalar-conjugation}, \(R_0\) acts trivially,
so the acting group is exactly \(\Gamma_0\).

The proof first isolates a finite odd cyclotomic action with no fixed
vectors. Its arithmetic normal closure lies in the required based and
signed cubic kernels. The affine radical quotient and a central-complement
argument then make its full normal closure pro-odd. Finite-group
Hochschild--Serre and an explicit continuous-cochain passage finish the proof.

\begin{proof}[Alternative proof of Lemma~\ref{lem-aq-cm-conjugation-cohomology}]
\label{lem:cm-conjugation-cohomology-inertia-proof}\leavevmode\par
\paragraph{Finite support, finite characters, and the operator}

The integral logarithm is used only on its injective domain:
\[
                       1+4\mathcal O_p\xrightarrow{\log}4\mathcal O_p.
\]
It is an isomorphism of topological groups by the integral reflex calculation. The intersection of a closed subgroup of \(1+2\mathcal O_p\)
with this open subgroup maps to a closed additive subgroup
of the finite free \(\Z_2\)-module \(4\mathcal O_p\).
Closedness makes that subgroup stable under \(\Z_2\):
integer multiples converge to every two-adic multiple.
It is therefore finitely generated over \(\Z_2\).
The remaining quotient is finite.
Lifting generators of that finite quotient proves that
the original closed subgroup is topologically finitely
generated.  This applies to \(\mathcal C_p\) and its quotient
\(E_p\).  Consequently \(\mathscr U_p\) is finite, because
a character to \(\F_2\) is determined by finitely many
topological generators.
This reasoning does not assert that \(E_p\) is finite.

The two groups in the definition of \(E_p\) are
\(G\)-stable.  For the arithmetic group this follows from
\(H\)-stability, trivial scalar action of \(R_0\), and
\(G=R_0H\).  Thus all polynomial operators descend.
By \eqref{eq:cm-odd-inertia-bounds}, \(Q_p(s_p)\) annihilates \(E_p\).
The augmentation division gives
\[
 (s_p-1)\bigl(-\varepsilon_pF_p^{\rm op}(s_p)\bigr)=1
                                          \quad\text{on }E_p.
\]
The operators commute, so this is a two-sided continuous
inverse of \(s_p-1\).
The dual action uses \(s_p^{-1}\), and
\[
                     s_p^{-1}-1=-s_p^{-1}(s_p-1).
\]
This is also an automorphism of \(E_p\).
Precomposition proves the asserted invertibility on
\(\mathscr U_p\) with the specified left-action convention.

A continuous character on \(\prod_pE_p\) has open kernel.
A basic identity neighborhood in that kernel contains
the full factors outside a finite set.
The character therefore factors through a finite
subproduct, and is the sum of its restrictions to the
coordinate factors.  The converse and uniqueness are
immediate from finite sums of continuous homomorphisms.
This proves the direct sum assertion using
\eqref{eq:cm-odd-inertia-products}, and coordinatewise action makes it
equivariant.
The action on each summand factors through the continuous
finite multiplier quotient \((\Z/p\Z)^\times\).
A finite-supported vector is fixed by the intersection
of finitely many open kernels.
Thus the discrete action is continuous for arbitrary
\(\mathcal I\).

\paragraph{The central intermediate quotient and odd inertia}

Introduce the original intermediate kernel
\begin{equation}\label{eq:cm-odd-inertia-L0}
                  L_0=D\cap\ker\Phi_2\cap\ker\mathfrak t_2.
\end{equation}
It is closed and \(G\)-normal. For the cubic frame, the conjugation law is identity or inversion, so its identity fiber is normal.
The complete normalization definition gives
\begin{equation}\label{eq:cm-odd-inertia-R0}\csname ltx@label\endcsname{eq-aq-cm-central-intermediate}
 R_0=L_0\cap\bigcap_{q\geq5}\ker\nu_q
            \cap\bigcap_{\substack{\ell<q\\\ell,q\ {\rm odd}}}
                                                  \ker\xi_{\ell,q}.
\end{equation}
All characters displayed in \eqref{eq:cm-odd-inertia-R0} are \(G\)-invariant.
Their product map embeds \(L_0/R_0\) as a closed subgroup
of a product of copies of \(\F_2\).
Moreover every \([g,l]\), with \(g\in G\) and \(l\in L_0\),
lies in \(R_0\).
Consequently
\begin{equation}\label{eq:cm-odd-inertia-central-kernel}
                  Z_0:=L_0/R_0
       \text{ is a central pro-two subgroup of }\Gamma_0.
\end{equation}
Surjectivity of the displayed character product is not
needed for this conclusion.
Since \(R_0\subseteq L_0\), the actual factorization gives
\begin{equation}\label{eq:cm-odd-inertia-L0-factor}
                         G=L_0H.
\end{equation}

Fix \(p\in\mathcal I\) and write \(p-1=2^a m\) with \(m\)
odd.  If \(m=1\), the finite cyclic action and invertibility
already give \(\mathscr U_p=0\): the operator \(s_p-1\)
is simultaneously nilpotent and invertible in
characteristic two.  The argument below also includes
this case, but we may assume \(m>1\).

Let \(Z_p\subseteq\widehat{\Z}^{\times}\) be the finite
order-\(m\) subgroup in the \(p\)-component, with all
other local components equal to \(1\).
In the \(p\)-component it is the odd-order root-of-unity
subgroup of \(\Z_p^\times\).
Actual inertia at \(p\) maps onto \(\Z_p^\times\) by the
cyclotomic character.
Indeed, each \(p\)-power cyclotomic extension is totally
ramified: \(\Phi_{p^r}(X+1)\) is Eisenstein at \(p\).
The finite surjections pass to the inverse limit by
compactness.
For every coefficient prime \(\ell\ne p\), the
\(\ell\)-power roots of unity are unramified at \(p\),
so inertia has multiplier \(1\) in that component.
Thus there is an actual arithmetic inertia element
\(\widetilde u\in H\) whose full multiplier is a chosen
generator of \(Z_p\).

In the compact procyclic closure of \(\widetilde u\),
take its pro-odd part:
\[
                    u=\widetilde u^{\,e_{\rm o}},
 \qquad e_{\rm o}\in\widehat{\Z},\quad
 (e_{\rm o})_2=0,\quad(e_{\rm o})_\ell=1\;(\ell\ne2).
\]
Continuous powers are defined in this procyclic group.
The element remains in the closed inertia subgroup, its
procyclic closure is pro-odd, and
\(\lambda(u)=\lambda(\widetilde u)\), because that multiplier
already has odd order.

The action of \(u\) on \(\mathscr U_p\) generates the
odd-order subgroup of the cyclic action.
Its fixed space is stable under \(s_p\); on that space
\(s_p^{2^a}=1\).
In characteristic two,
\[
                          (s_p-1)^{2^a}=s_p^{2^a}-1.
\]
Invertibility of \(s_p-1\) forces
\begin{equation}\label{eq:cm-odd-inertia-u-fixed}
                              \mathscr U_p^u=0.
\end{equation}
The inverse convention on the dual does not change
the subgroup generated by this odd cyclic action.

\paragraph{The arithmetic normal closure and its exact kernel}

Let \(\mathscr N_H\) be the closed normal closure of \(u\)
in \(H\).  We prove the original arithmetic intersection
\begin{equation}\label{eq:cm-odd-inertia-arithmetic-intersection}\csname ltx@label\endcsname{eq-aq-cm-odd-inertia-intersection}
                            \mathscr N_H\cap D\subseteq L_0.
\end{equation}
Both parts of this containment will be checked on the
actual based or Tate actions.

\paragraph{The entire based pro-two action}

The image \(\Phi_2(G)\) is pro-two.
Here one needs only the basic peripheral action and
the finite Frattini-kernel argument used in the mixed-inertia proof, not the stronger joint fiber product.
On the mod-two Frattini quotient of the based free pro-two
group, every positive GT automorphism is the identity:
the multiplier is odd and conjugations disappear.

For a finite two-group \(P\), the kernel
\[
      \ker\bigl(\operatorname{Aut}(P)\to
          \operatorname{Aut}(P/P^2[P,P])\bigr)
\]
is a two-group.  To verify this, choose a basis of the
Frattini quotient.  Every ordered tuple of lifts generates
\(P\), since a proper subgroup is contained in a maximal
subgroup and every such subgroup contains the Frattini
subgroup.  The kernel acts freely on these generating
tuples.  Their number is a power of two, so the kernel's
order is a power of two.
Finite characteristic quotients are cofinal in a finitely
generated free pro-two group: there are finitely many
subgroups of each fixed finite index, and their intersections
are characteristic.
The action is therefore an inverse limit of two-group
images.  This proves the claimed pro-two property for
the entire based action.

The pro-odd closure of \(u\) has trivial continuous image
in this pro-two group.  Thus \(\Phi_2(u)=1\).
The kernel of the actual action restricted to \(H\)
is closed and normal, so
\begin{equation}\label{eq:cm-odd-inertia-based-NH}
                              \Phi_2(\mathscr N_H)=1.
\end{equation}

\paragraph{The full signed coefficient-two cubic frame}

The actual elliptic curve
\[
                              E_3:y^2=x^3+1
\]
has discriminant \(-432=-2^4\,3^3\).
For \(p\geq5\) this integral equation has good reduction.
Multiplication by \(2^n\) on its smooth proper elliptic
model is finite étale, so its \(2^n\)-torsion is unramified
at \(p\).  Passing through all \(n\), the complete
two-adic Tate representation is unramified there.
The actual inertia element \(u\) acts trivially, and the
closed normal kernel contains \(\mathscr N_H\):
\begin{equation}\label{eq:cm-odd-inertia-Tate-NH}
                          \rho_{E_3,2}(\mathscr N_H)=1.
\end{equation}

The field \(\Q(\mu_4,3^{1/4})\) is also unramified at
every \(p\geq5\).
One may see this directly: both the fourth-root-of-unity
equation and \(X^4-3\) define finite étale root algebras
over \(\Z_p\), since their roots and derivatives are
units there.  Equivalently, the latter polynomial's
discriminant is supported only at \(2\) and \(3\).
Its splitting field, together with \(\mu_4\), is
unramified at these primes.
Its actual arithmetic kernel is closed and normal,
contains \(u\), and therefore contains \(\mathscr N_H\).

For \(\sigma\in\mathscr N_H\cap D\), the signed path comparison applies on the cyclotomic arithmetic
subgroup, since \(\sigma\in H\) and \(\lambda(\sigma)=1\).
At coefficient two it is the exact integral formula
\begin{equation}\label{eq:cm-odd-inertia-signed-frame}
 \mathfrak t_2(\sigma)
       =\kappa(\sigma)\rho_{E_3,2}(\sigma),\qquad
 \kappa(\sigma)=\frac{\sigma(3^{1/4})}{3^{1/4}}.
\end{equation}
The preceding two actual kernels make both factors
on the right the identity.
No coefficient-two sign is dropped.
Combining this with \eqref{eq:cm-odd-inertia-based-NH} and the definition
of \(L_0\) proves \eqref{eq:cm-odd-inertia-arithmetic-intersection}.
This use of the signed comparison is strictly arithmetic;
no Tate action on arbitrary nonarithmetic GT elements
is asserted.

\paragraph{The odd affine image and lifting its normal closure} The full rational Kummer calculation identifies
the topological quotient \(G/D\) with
\begin{equation}\label{eq:cm-odd-inertia-affine}
 A_{\rm rad}
 =\{(v,(t_r)_r):v\in\widehat{\Z}^{\times},\
       t_r\in\widehat{\Z},\
       t_r\bmod2=\epsilon_r(v)\},
 \qquad (v,t)(w,z)=(vw,t+vz).
\end{equation}
Here \(r\) runs through every rational prime and the
\(\epsilon_r\) are the quadratic multiplier characters.
Only this affine quotient is needed in the present route.

Consider its subgroup
\begin{equation}\label{eq:cm-odd-inertia-Op}
 \mathscr O_p=\{(v,t):v\in Z_p,\quad
                           t_{r,2}=0\text{ for every }r\}.
\end{equation}
Each \(\epsilon_r\) vanishes on the odd-order group \(Z_p\).
Thus
\[
             \mathscr O_p
                  \simeq\left(\prod_r\prod_{\ell\ne2}\Z_\ell\right)
                                   \rtimes Z_p.
\]
This is a closed pro-odd subgroup.
For completeness, in any finite continuous quotient
its translation image has odd order and its quotient
by that image is a quotient of the odd-order group \(Z_p\);
the whole finite quotient therefore has odd order.
The affine law gives
\[
 (w,z)(v,t)(w,z)^{-1}
                       =(v,wt+(1-v)z).
\]
Since \(v_2=1\), the two-adic coordinates on the right
remain zero.  The multiplier group is abelian, so its
first coordinate remains in \(Z_p\).
This proves normality of \(\mathscr O_p\) in the entire
affine quotient.

The image of \(u\) belongs to \(\mathscr O_p\).
Its multiplier does by construction.
On its pro-odd procyclic closure the local multiplier
at two is \(1\), so each dyadic Kummer coordinate is a
continuous homomorphism to \(\Z_2\), and must be zero.
Closed normality of \(\mathscr O_p\) now implies that
the image of \(\mathscr N_H\) in \(G/D\) is contained in it.
In particular,
\begin{equation}\label{eq:cm-odd-inertia-NH-odd}
                      \mathscr N_H/(\mathscr N_H\cap D)
                                     \text{ is pro-odd}.
\end{equation}
The image is closed because \(\mathscr N_H\) is compact.
The indicated quotient identifies topologically with
that image by its exact kernel.

By \eqref{eq:cm-odd-inertia-L0-factor}, the map \(H\to G/L_0\) is onto.
Its image of \(\mathscr N_H\) is the closed normal closure
of \(uL_0\) in \(G/L_0\): every full conjugating element
has an arithmetic representative in this quotient.
Since \(L_0\subseteq D\) and
\eqref{eq:cm-odd-inertia-arithmetic-intersection} holds,
\[
                   \mathscr N_H\cap L_0=\mathscr N_H\cap D.
\]
Thus \eqref{eq:cm-odd-inertia-NH-odd} proves that this normal closure in
\(G/L_0\) is pro-odd.

Let \(\mathscr N\) be the closed normal closure of \(uR_0\)
in \(\Gamma_0\).
We lift the last conclusion through the central
pro-two kernel \(Z_0=L_0/R_0\).
The following finite argument supplies the needed
normality and uniqueness, including nonabelian odd
quotients.

Suppose a finite group \(P\) fits into a central extension
\[
                         1\longrightarrow Z\longrightarrow P
                                    \longrightarrow A\longrightarrow1,
\]
where \(Z\) is a two-group and \(A\) has odd order.
The central kernel is abelian.
Choose a normalized section and write its central
cocycle additively as \(f:A^2\to Z\).
The cocycle identity is
\[
             f(x,y)+f(xy,z)=f(y,z)+f(x,yz).
\]
Multiplication by \(|A|\) is an automorphism of \(Z\).
Summing the identity over \(z\in A\), and setting
\[
                       b(x)=|A|^{-1}\sum_{z\in A}f(x,z),
\]
gives
\[
                           f(x,y)=b(x)+b(y)-b(xy).
\]
Correcting the section by \(-b\) makes it a homomorphism.
Hence \(P=Z\times A'\) for an odd complement \(A'\).
Two such splittings differ by a homomorphism \(A\to Z\),
which is zero because its finite image has both odd
and two-power order.
The odd complement is unique.
Equivalently, it is the set of all odd-order elements
in \(Z\times A'\), so it is characteristic in \(P\).

Apply this to an arbitrary finite quotient \(F\) of
\(\Gamma_0\).  Let \(Z_F\) be the image of \(Z_0\);
it is central and has two-power order.
In \(F/Z_F\), the normal closure \(A_F\) of the image
of \(u\) is an image of the pro-odd normal closure
already proved in \(G/L_0\), so \(A_F\) has odd order.
Its full preimage \(P_F\) in \(F\) is normal and is
a central extension of \(A_F\) by \(Z_F\).
The unique odd complement of \(Z_F\) in \(P_F\) is
characteristic in \(P_F\), hence normal in \(F\).
It contains the image of \(u\), because that image has
odd order, and therefore contains its entire normal
closure in \(F\).
Every finite quotient of the closed subgroup \(\mathscr N\) factors through
its image in a sufficiently small finite quotient of \(\Gamma_0\): choose
an ambient open normal subgroup whose intersection lies in the prescribed
open kernel. It follows that every finite continuous image of
\(\mathscr N\) has odd order. Thus
\begin{equation}\label{eq:cm-odd-inertia-N-odd}
                    \mathscr N\triangleleft\Gamma_0
                  \text{ is closed and pro-odd}.
\end{equation}
Since it contains \(uR_0\), \eqref{eq:cm-odd-inertia-u-fixed} gives
\begin{equation}\label{eq:cm-odd-inertia-N-invariants}
                             \mathscr U_p^{\mathscr N}=0.
\end{equation}

\paragraph{The Hochschild--Serre step with its continuous passage}

We now follow the original normal-subgroup cohomology route
and make its passage to continuous cochains explicit.
The construction for ordinary groups is due to Hochschild and Serre \cite[Chapter~II, \S1, pp.~118--119;
\S4, Theorem~2, and \S5, p.~125]{HochschildSerre1953}.
Their Chapter~III, \S4, Theorem~2 and its proof,
pp.~129--130, give an exact transgression sequence.
That is a consequence of the spectral sequence, not a
statement about profinite continuous cohomology.
The finite-quotient argument below supplies the latter
step at the exact scope needed here.
In the type-(B) shuffle calculation of the original printing, p.~124, one inversion-count formula uses the wrong local shuffle symbol; with the defined right-hand shuffle \(U\) it reads \(\nu(S)-\nu(U)=s_p^*-p\), and the sign comparison is unchanged. The spectral-sequence
construction and the argument here are unchanged.

For a finite odd group \(A\) acting on an \(\F_2\)-vector
space \(V\), averaging divides by the invertible odd
integer \(|A|\).  On homogeneous positive-degree
cocycles, average in the first argument:
\[
 (hf)(a_0,\ldots,a_{n-1})
     =|A|^{-1}\sum_{t\in A} f(t,a_0,\ldots,a_{n-1}).
\]
The equivariance of \(f\) makes \(hf\) an equivariant
homogeneous cochain, and the alternating differential
gives \(dh+hd=1\) in positive degrees.
Thus \(H^j(A,V)=0\) for \(j>0\), with no assumption that
the action is trivial.
In degree zero the cohomology is \(V^A\).

Let \(W\) be an open normal subgroup of \(\Gamma_0\)
contained in the kernel of its action on the finite
space \(\mathscr U_p\), and put
\[
                         F_W=\Gamma_0/W,\qquad
                         N_W=\mathscr N W/W.
\]
Then \(N_W\) is a finite normal odd subgroup of \(F_W\).
Its image on the coefficient module is exactly the
image of \(\mathscr N\).  By \eqref{eq:cm-odd-inertia-N-invariants},
\(\mathscr U_p^{N_W}=0\).
Averaging gives \(H^b(N_W,\mathscr U_p)=0\) also for
every \(b>0\).
The ordinary finite-group Hochschild--Serre sequence
has
\[
  E_2^{a,b}
       =H^a(F_W/N_W,H^b(N_W,\mathscr U_p))
             \ \Longrightarrow\ H^{a+b}(F_W,\mathscr U_p).
\]
Every row is zero, so
\begin{equation}\label{eq:cm-odd-inertia-finite-vanishing}
                        H^j(F_W,\mathscr U_p)=0
                                         \qquad(j\geq0).
\end{equation}
The convergence involves a finite filtration in every
total degree.
Equivalently, the exact sequence in the ordinary
Theorem~III.2 can be applied for each positive degree:
all its required lower subgroup cohomology groups vanish,
its invariant coefficient module is zero, and its
restriction target is zero.  This gives the same
finite-group conclusion in every degree.

To pass to the profinite group, let
\[
                     f:\Gamma_0^n\longrightarrow\mathscr U_p
\]
be a continuous cochain.
Its domain is compact and its target finite discrete.
A finite cover by product neighborhoods on which \(f\)
is constant admits a common open normal subgroup in
every coordinate; intersect also with the open kernel
of the coefficient action.
Thus \(f\) factors through \(F_W^n\) for some \(W\)
as above.
The differential is compatible with this quotient
because \(W\) acts trivially on the coefficients.
If \(f\) is a cocycle, its finite-quotient representative
is a cocycle, since the quotient map is onto.
By \eqref{eq:cm-odd-inertia-finite-vanishing}, it is a coboundary there;
lifting a finite-quotient primitive gives a continuous
primitive on \(\Gamma_0\).
For degree zero the invariant space is already zero.
Consequently
\begin{equation}\label{eq:cm-odd-inertia-single-p}
                     H^j_{\mathrm{cts}}(\Gamma_0,\mathscr U_p)=0
                                            \qquad(j\geq0).
\end{equation}
This proves the continuous content of the original
Hochschild--Serre collapse without treating an ordinary
discrete-group theorem as a profinite theorem.

Finally let \(\mathcal I\) be infinite, if desired.
A continuous cochain
\(\Gamma_0^n\to\bigoplus_p\mathscr U_p\) has finite image,
since its domain is compact and its target discrete.
The union of the finite supports of those values is
a finite set \(F\subseteq\mathcal I\).
It therefore belongs to the cochain complex for
\(\bigoplus_{p\in F}\mathscr U_p\).
The differential preserves this complex because the
action preserves the coordinate summands.
For a finite direct sum, cochains and cohomology are
coordinatewise finite direct sums, so \eqref{eq:cm-odd-inertia-single-p}
gives vanishing in every degree.
Every cocycle of the full complex thus has a primitive
already in one finite summand complex.
In degree zero, the finite sum of zero invariant spaces
is zero.
This proves the required
\[
                     H^j_{\mathrm{cts}}(\Gamma_0,\mathscr U)=0
                                            \qquad(j\geq0)
\]
and completes the lemma by the odd inertia method.

\end{proof}
\space
\section{The relative central obstruction for arbitrary scalar kernels}\label{sec:cm-central-obstruction}

\subsection{The actual scalar pair and its character module}

Retain the actual profinite group \(G\), its compact arithmetic
subgroup \(H\), and
\[
 R=R_0=R_{\rm quad},\qquad V=V_0=V_{\rm quad},\qquad
                         H_0=R\cap H. \] The normalization theorem gives closed \(G\)-normal
subgroups \(V\subseteq R\), the exact factorization
\[
                         G=RH,\qquad R/V\text{ pro-odd},
\]
and the canonical inclusion isomorphism \(B(R)\simeq B\), where
\[
 B(L)=L/\overline{\langle[G,L],L\cap H\rangle},\qquad
 B=B(N)
\]
is the already specified relative arithmetic quotient.
No replacement of \(H\) by an abstract isomorphic group is made.

Fix an arbitrary set \(\mathcal I\) of primes at least five,
including the empty set, and use the actual joint scalar map
\[
 q=(h_p)_{p\in\mathcal I}:R\twoheadrightarrow C,
 \qquad
 C=\mathcal C,\qquad D=\mathcal C^{\rm ar}=q(H_0),\qquad
 J=\ker q=R\cap\bigcap_{p\in\mathcal I}\ker h_p.
\]
Here \(D\) denotes the arithmetic scalar image only; it is
not the earlier radical-kernel subgroup.
The images \(C,D\) are compact abelian pro-two groups, with
\(D\) closed in \(C\).
The scalar equivariance, or directly the quotient \(R/J\),
gives their continuous \(G\)-action.
The subgroup \(R\) acts trivially on \(C\).
The arithmetic image \(D\) is \(H\)-stable, so \(G=RH\)
makes it \(G\)-stable as well.
The subgroup \(J\) is closed and \(G\)-normal.
Since \(R\) is compact and \(C\) is Hausdorff, \(q\)
identifies \(R/J\) topologically with the actual image \(C\).

Theorem~\ref{thm-aq-cm-exact-products}
proves, at this full scope,
\begin{equation}
                         C=D+\overline{[G,C]}.
 \label{eq:c6-central-coinvariants}
\end{equation}
The closed subgroup on the right is generated by the
action differences \(gc-c\).
This equality does not assert \(C=D\).
Put
\[
 \Gamma=G/R,\qquad
 \mathscr U=\operatorname{Hom}_{\rm cts}(C/D,k),
 \qquad k=\mathbb F_2.
\]
The character module has the discrete topology and left action
\[
                         (g u)(c)=u(g^{-1}cg).
\]
This action factors through \(\Gamma\).
Equation \eqref{eq:c6-central-coinvariants} already implies
\begin{equation}
                              \mathscr U^\Gamma=0:
 \label{eq:c6-central-U-invariants}
\end{equation}
a relative invariant character kills \(D\), every action
difference, and their closed generated subgroup.
Continuity makes it kill the closure.

The additional module input needed for the extension step is
\begin{equation}
                            H^1_{\rm cts}(\Gamma,\mathscr U)=0.
 \label{eq:c6-central-H1-input}
\end{equation}
This is the degree-one clause of
Lemma~\ref{lem-aq-cm-conjugation-cohomology}, for exactly
\(\Gamma=G/R\), arbitrary \(\mathcal I\), and the specified continuous
contragredient module. Its complete ambient-group proof was given in the
preceding section. The remaining extension and relative-cochain constructions
are supplied below.

\subsection{Relative continuous cochains}

For a profinite group \(C\) and a closed subgroup \(D\), write
\[
 C^n_{\rm cts}(C,D;k)
  =\{f:C^n\to k:\ f\text{ continuous and }f|_{D^n}=0\}.
\]
In degree zero the relative cochain group is zero,
because restriction \(k\to k\) is the identity.
The coefficients have trivial action.
For a one-cochain \(b\),
\[
                    (db)(x,y)=b(x)+b(y)-b(xy).
\]
For a two-cochain \(a\), the cocycle identity is
\[
                a(x,y)+a(xy,z)=a(y,z)+a(x,yz).
\]
All minus signs may be replaced by plus signs in \(k\),
but the displayed section convention fixes their meaning.
Restriction commutes with the differential, so this
is a cochain subcomplex.
Its cohomology is the prescribed relative cohomology.
In particular a relative two-cocycle has zero class
exactly when it is \(db\) for a continuous \(b:C\to k\)
which vanishes on \(D\).

For completeness, every continuous map from a closed
subset \(Y\) of a profinite space \(X\) to a finite
discrete set extends continuously to \(X\).
Its finitely many fibers are disjoint compact subsets
of \(X\).
Disjoint compact subsets of a zero-dimensional compact
Hausdorff space can be separated by clopen neighborhoods:
choose clopen separating neighborhoods pointwise and
then take finite subcovers.
Applying this successively to the finitely many fibers
gives pairwise disjoint clopen neighborhoods of all of them.
Assign the remaining clopen complement any one value.
The resulting finite clopen partition gives the extension.
This proves the stated surjectivity of restriction of
finite-valued continuous cochains in every degree.

\subsection{The canonical obstruction theorem}

Define
\[
 \mathscr X(J)=
 \{\kappa\in\operatorname{Hom}_{\rm cts}(J,k)^G:
                                      \kappa(J\cap H)=0\}.
\]
The restriction map in the theorem is the specified one:
if \(q_B:N\to B\) is the original relative quotient map,
then
\[
                 \operatorname{res}(\beta)
                              =\beta\circ q_B|_J .
\]
Here \(J\subseteq R\subseteq N\); no abstract identification
of character spaces is used to choose this map.

\begin{theorem}[Canonical relative central obstruction]
\label{thm-aq-cm-central-obstruction}
There is a canonical linear map
\begin{equation}
 o_2:\mathscr X(J)\longrightarrow
                   H^2_{\rm cts}(C,D;k)^G
 \label{eq-aq-cm-central-obstruction}
\end{equation}
and an exact sequence
\begin{equation}
 0\longrightarrow\operatorname{Hom}_{\rm cts}(B,k)
   \xrightarrow{\rm res}\mathscr X(J)
   \xrightarrow{o_2}H^2_{\rm cts}(C,D;k)^G.
 \label{eq-aq-cm-central-exact-sequence}
\end{equation}
For nonzero \(\kappa\), its class is represented by the
central extension \(R/\ker\kappa\to C\) and its prescribed
arithmetic splitting over \(D\); set \(o_2(0)=0\).
A character in \(\mathscr X(J)\) extends to a character
of \(G\) zero on \(H\) precisely when this class is zero.
The extension is unique.
These assertions also apply to relative characters of
\(V\cap J\), through their unique coprime extension to \(J\).
\end{theorem} \sourcecredit{The theorem and its relative-cochain convention are \cite[Theorem~35.5]{C5AArithmeticQuotient2026}. The classical group-extension and transgression
methods are those of \citet[Chapter~II, pp.~118--125;
Chapter~III, \S4, Theorem~2, pp.~129--130]{HochschildSerre1953}.
The relative splitting and continuous-section constructions are proved here.
The exact arithmetic factorization is Theorem~\ref{thm-aq-quadratic-normalization};
the scalar coinvariants are Theorem~\ref{thm-aq-cm-exact-products}.
The module vanishing is Lemma~\ref{lem-aq-cm-conjugation-cohomology},
used in degree one. The coprime method uses Lemma~\ref{lem:aq-coprime-relative}, at the scope of its cited sources.}

We form the central quotient and its prescribed arithmetic section, then
construct a continuous relative cocycle. A common finite kernel proves
linearity, and the arithmetic factorization proves invariance. Vanishing
of the relative class gives a character on \(R\); its continuous conjugation
defect is removed by the preceding cohomology lemma. Compact descent gives
the unique global relative character. Finally, coprime restriction transports
the complete construction to \(V\cap J\).

\begin{proof}\label{thm:cm-central-obstruction-proof}\leavevmode\par
\paragraph{1. The actual central extension and its canonical arithmetic section.}
First take \(0\ne\kappa\in\mathscr X(J)\).
Since its target has order two, \(\kappa\) is onto.
Its closed kernel \(K_\kappa=\ker\kappa\) is normal
in all of \(G\), by the \(G\)-invariance of \(\kappa\).
Set
\[
                         E_\kappa=R/K_\kappa.
\]
The induced map \(p:E_\kappa\to C\) has kernel
\(J/K_\kappa\).
The map \(\kappa\) identifies this kernel canonically
with \(k\); write its inclusion as \(\iota:k\to E_\kappa\).
For \(r\in R\) and \(j\in J\),
\[
                   \kappa(rjr^{-1}j^{-1})=0.
\]
Thus the kernel is central and we have a profinite
central extension
\begin{equation}
               1\longrightarrow k\xrightarrow{\iota}
                 E_\kappa\xrightarrow{p}C\longrightarrow1.
 \label{eq:c6-central-extension}
\end{equation}

The map \(H_0\to E_\kappa\) kills \(H_0\cap J\),
because this intersection is \(J\cap H\) and
\(\kappa\) vanishes there.
Conversely its kernel is exactly \(H_0\cap J\).
The quotient map \(q:H_0\to D\) has the same kernel.
Both are continuous maps from a compact group into
Hausdorff groups, so they induce the canonical
continuous homomorphism
\begin{equation}
 \sigma_D:D\longrightarrow E_\kappa,\qquad
           \sigma_D(q(h))=hK_\kappa\quad(h\in H_0).
 \label{eq:c6-central-arithmetic-section}
\end{equation}
It is well-defined and satisfies \(p\sigma_D=\operatorname{id}_D\).
It is the prescribed arithmetic splitting.
There is no choice of a lift \(D\to H_0\) in its construction,
and no assertion that \(H_0\) is normal in \(G\).

\paragraph{2. A continuous section agreeing with the arithmetic splitting.}
We record the needed topological construction for any
profinite extension with finite kernel \(A\).
Choose an open normal subgroup \(U\) of its total group
which meets \(A\) trivially; this is possible by separating
the finitely many nonidentity kernel elements.
The image \(p(U)\) is open in the base.
The restriction \(p|_U:U\to p(U)\) is a continuous
bijection between compact Hausdorff groups, hence
a homeomorphism.
Choose representatives for the finitely many cosets
of \(p(U)\) in the base and lifts of those representatives.
On each coset, the inverse of \(p|_U\), followed by
translation by its chosen lift, gives a continuous
set-theoretic section.
The cosets are clopen, so these pieces give a
continuous global section \(s_0\).

Suppose a continuous section \(\sigma_D\) has been
prescribed on a closed subgroup \(D\).
The difference between \(\sigma_D\) and \(s_0|_D\)
is a continuous \(A\)-valued function on \(D\).
Extend it to a continuous function on the whole base
by the finite clopen extension argument.
Multiplying \(s_0\) by that kernel-valued function
gives a continuous section \(s\) with
\[
                              s|_D=\sigma_D.
\]
In the present case the prescribed section is a
homomorphism, so \(s(1)=1\).
This construction supplies a continuous set section
only; it does not assume the central extension splits.

\paragraph{3. The relative cocycle and independence of the section.}
Apply the construction to \eqref{eq:c6-central-extension}.
There is a unique continuous function \(a_\kappa:C^2\to k\)
such that
\begin{equation}
              s(x)s(y)=\iota(a_\kappa(x,y))s(xy).
 \label{eq:c6-central-cocycle}
\end{equation}
Associativity and centrality give the two-cocycle identity.
Because \(s|_D=\sigma_D\) is a homomorphism,
\[
                             a_\kappa|_{D^2}=0.
\]
Thus it defines a class in \(H^2_{\rm cts}(C,D;k)\).

If \(s'\) is another such section, write
\[
                            s'(x)=\iota(b(x))s(x).
\]
The difference \(b:C\to k\) is continuous and vanishes
on \(D\).
Substituting in \eqref{eq:c6-central-cocycle} gives
\[
                            a'_\kappa=a_\kappa+db.
\]
The relative cohomology class is therefore independent
of every section choice.
Define \(o_2(\kappa)=[a_\kappa]\) and define \(o_2(0)=0\).
The quotient, kernel identification, and arithmetic
splitting are canonical, so this defines a canonical map.

\paragraph{4. Linearity, including the zero character.}
Let \(\kappa,\lambda\in\mathscr X(J)\), allowing zero,
and put
\[
 K=\ker\kappa\cap\ker\lambda,\qquad E=R/K,\qquad
 A=J/K\simeq\operatorname{im}
                       \bigl(J\xrightarrow{(\kappa,\lambda)}k^2\bigr).
\]
The kernel \(A\) is a finite central subgroup of \(E\).
The image of \(H_0\) gives the same canonical splitting
over \(D\), now for this extension by \(A\).
Choose a continuous section agreeing with it and let
\(a:C^2\to A\) be its relative cocycle.

Projection to either coordinate of \(A\subseteq k^2\)
gives the cocycle for the corresponding nonzero character:
the projection \(E\to R/\ker\kappa\), for example,
maps the chosen section and arithmetic splitting to
the previously specified ones.
If that character is zero, the projected cocycle is
identically zero, consistent with the definition.
The sum of the two projections similarly gives the
cocycle for \(\kappa+\lambda\), or zero when that
character is zero.
Consequently
\[
                          o_2(\kappa+\lambda)
                             =o_2(\kappa)+o_2(\lambda).
\]
Over \(k=\mathbb F_2\), additivity and the value at zero
give linearity.
This common-kernel cocycle is the Baer-sum construction with the prescribed
arithmetic splittings: the two coordinate projections give the two extensions,
and addition of their central values gives the sum extension. In particular,
the arithmetic sections are carried through the same construction.

\paragraph{5. Why the class is \(G\)-fixed.}
For \(h\in H\), conjugation induces an automorphism
of \(E_\kappa\), fixes its central kernel pointwise,
and covers the specified action on \(C\).
It also preserves the prescribed splitting:
\[
               h\sigma_D(d)h^{-1}
                       =\sigma_D(hdh^{-1}).
\]
Indeed conjugation by \(h\) preserves \(H_0=R\cap H\),
and \eqref{eq:c6-central-arithmetic-section} proves
the identity directly.

If \(s\) is the chosen relative section, then
\[
                 s_h(x)=h\,s(h^{-1}xh)\,h^{-1}
\]
is another continuous section with the same restriction
to \(D\).
Its cocycle is the usual left translate
\[
        (h a_\kappa)(x,y)
               =a_\kappa(h^{-1}xh,h^{-1}yh).
\]
The section-independence just proved shows that the
relative class is fixed by \(H\).
Conjugation by \(R\) is trivial on the base pair \((C,D)\)
and on the coefficient group, so it acts trivially
on this relative cochain complex.
Since \(G=RH\), the class is \(G\)-fixed.
This reasoning does not require the arithmetic section
itself to be equivariant under all of \(G\).
It proves that the codomain in the target statement
is exactly the stated invariant subspace.

\paragraph{6. Vanishing means an extension to \(R\), with the prescribed relative value.}
Suppose first \(0\ne\kappa\) and \(o_2(\kappa)=0\).
There is a continuous \(b:C\to k\), zero on \(D\),
with \(a_\kappa=db\).
Replace \(s\) by
\[
                           t(x)=\iota(-b(x))s(x).
\]
Its cocycle is zero, so \(t:C\to E_\kappa\) is a
continuous group homomorphism and a section of \(p\).
It still agrees with \(\sigma_D\) on \(D\).
Every element of \(E_\kappa\) has a unique expression
\(\iota(e)t(x)\) with \(e\in k\), \(x\in C\).
Centrality and the section homomorphism law show that
\[
                \iota(e)t(x)\longmapsto e
\]
is a homomorphism.
It is continuous: the product map \(k\times C\to E_\kappa\)
is a continuous bijection between compact Hausdorff
spaces and therefore a homeomorphism.
Composing with \(R\to E_\kappa\) gives a continuous
character
\begin{equation}
 \phi:R\to k,\qquad
                   \phi|_J=\kappa,\qquad\phi(H_0)=0.
 \label{eq:c6-central-relative-R-extension}
\end{equation}

Conversely, suppose \(\phi\) has these properties.
It kills \(K_\kappa\), hence gives a continuous
homomorphism \(r:E_\kappa\to k\) which is the identity
on the central kernel and zero on \(\sigma_D(D)\).
The restriction of \(p\) to \(\ker r\) is a continuous
bijection onto \(C\): adjust any lift of a base point
by the central element with its \(r\)-value, and use
the identity restriction on the kernel for uniqueness.
Compactness makes this restriction an isomorphism.
Its inverse is a homomorphic section which agrees
with \(\sigma_D\), so the relative cocycle class is zero.

For \(\kappa=0\), the zero character is an \(R\)-extension,
and its obstruction was defined to be zero.
Thus, for all \(\kappa\),
\begin{equation}
 o_2(\kappa)=0
 \quad\Longleftrightarrow\quad
 \text{there exists a character \(\phi\) satisfying
 \eqref{eq:c6-central-relative-R-extension}.}
 \label{eq:c6-central-zero-relative-R}
\end{equation}
The prescribed arithmetic splitting matters here:
vanishing of an absolute class alone would not ensure
the specified zero value on \(H_0\).

\paragraph{7. The continuous conjugation defect.}
Let \(\mathcal T_\kappa\) be the set of characters
\(\phi\) in \eqref{eq:c6-central-relative-R-extension}.
When it is nonempty, it is a torsor under \(\mathscr U\):
the difference of two members kills \(J\), hence factors
continuously through \(q:R\to C\), and it kills \(H_0\),
hence vanishes on \(D=q(H_0)\).
Conversely addition of any such character preserves
the two required restrictions.

Conjugation gives a left action on continuous characters
of \(R\), namely
\[
                         (g\phi)(r)=\phi(g^{-1}rg).
\]
Every character is invariant under inner conjugation
by \(R\), since its target is abelian.
Thus this action factors through \(\Gamma=G/R\).
The set \(\mathcal T_\kappa\) is preserved by \(H\):
\(H\) preserves \(H_0\), and \(\kappa\) is \(G\)-invariant.
The inner action of \(R\) is trivial, so \(G=RH\)
makes \(\mathcal T_\kappa\) a \(\Gamma\)-stable torsor.

This is a continuous action on a discrete character space.
To see this without a finite-generation assumption, fix
one continuous character \(\phi:R\to k\).
The function
\[
                (g,r)\longmapsto\phi(g^{-1}rg)-\phi(r)
\]
on \(G\times R\) is continuous and zero on \(\{1\}\times R\).
For each \(r\), continuity provides a product neighborhood
on which it is zero.
A finite subcover of the compact group \(R\) gives a
single open neighborhood of \(1\) in \(G\) which stabilizes
\(\phi\) for every \(r\).
The stabilizer, being a subgroup containing that
neighborhood, is open.
Hence the orbit map is continuous with finite image.
The quotient action of \(\Gamma\) is continuous as well.
The submodule \(\mathscr U\) inherits this same continuity
through pullback along \(q\).

Fix \(\phi\in\mathcal T_\kappa\).
Define \(z_\phi:\Gamma\to\mathscr U\) uniquely by
\begin{equation}
                         g\phi-\phi=z_\phi(\bar g)\circ q,
 \label{eq:c6-central-defect}
\end{equation}
where \(\bar g\) is the class in \(\Gamma\).
The torsor statement proves existence and uniqueness;
the trivial inner action proves independence of the
chosen representative.
The continuity just established proves that this is a
continuous map to the discrete module \(\mathscr U\).
Its cocycle identity is
\[
                   z_\phi(\bar g\bar h)
                        =z_\phi(\bar g)+\bar g\,z_\phi(\bar h),
\]
as follows by expanding \(gh\phi-\phi\).
Thus it is an actual continuous one-cocycle, not merely
an abstract group cocycle.

\paragraph{8. Correction to an invariant extension and descent to \(G\).}
Use the completed module vanishing
\eqref{eq:c6-central-H1-input}.
It gives \(u\in\mathscr U\) with
\[
                           z_\phi(\gamma)=\gamma u-u.
\]
Then
\[
                            \phi_0=\phi-u\circ q
\]
belongs to \(\mathcal T_\kappa\) and is \(G\)-invariant.
No change to the restriction on \(J\) or the zero value
on \(H_0\) is made.

Define
\begin{equation}
                  \chi(rh)=\phi_0(r)\qquad(r\in R,\ h\in H).
 \label{eq:c6-central-global-descent}
\end{equation}
If \(rh=r'h'\), then \(r'^{-1}r=h'h^{-1}\in H_0\),
where \(\phi_0\) is zero.
The definition is therefore independent of factorization.
For multiplication, the identity
\[
                    (rh)(r'h')=r(hr'h^{-1})hh'
\]
and \(G\)-invariance of \(\phi_0\) prove the character law.
The product map \(R\times H\to G\) is a continuous
surjection from a compact space to a Hausdorff space,
hence a quotient map.
The continuous map \((r,h)\mapsto\phi_0(r)\) is constant
on its fibers, so its descent \(\chi\) is continuous.
It vanishes on \(H\) and extends \(\kappa\).

Conversely any continuous character of \(G\) zero on
\(H\) restricts to a character of \(R\) as in
\eqref{eq:c6-central-relative-R-extension}.
Equation \eqref{eq:c6-central-zero-relative-R} then
gives \(o_2(\kappa)=0\).
This proves the asserted equivalence at the full
global relative scope.

\paragraph{9. Uniqueness and the canonical exact sequence.}
If \(\chi_1,\chi_2:G\to k\) both vanish on \(H\)
and restrict to the same \(\kappa\) on \(J\), their
difference on \(R\) factors through \(C\), vanishes
on \(D\), and is \(G\)-invariant.
It therefore lies in \(\mathscr U^\Gamma\), which is
zero by \eqref{eq:c6-central-U-invariants}.
The difference also vanishes on \(H\), and \(G=RH\)
then makes it zero on all of \(G\).
This proves uniqueness, including when \(\kappa=0\). The relative-abelianization and product-descent
components identify, with their actual maps,
\[
 \operatorname{Hom}_{\rm cts}(B,k)
   \simeq
 \{\chi\in\operatorname{Hom}_{\rm cts}(G,k):\chi(H)=0\}.
\]
One may equivalently use the canonical \(B(R)\simeq B\):
a \(G\)-invariant character of \(R\) zero on \(H_0\)
kills \(\overline{\langle[G,R],H_0\rangle}\), and
\eqref{eq:c6-central-global-descent} gives exactly
the corresponding global character.
These are canonical identifications relative to the
given inclusion and arithmetic subgroup.

Restriction to \(J\) lands in \(\mathscr X(J)\).
The uniqueness argument with \(\kappa=0\) proves
that this restriction is injective.
The vanishing equivalence proves that its image is
exactly \(\ker o_2\).
Linearity and \(G\)-fixedness of \(o_2\) were already
proved, giving the entire displayed exact sequence.
No surjectivity onto the relative \(H^2\) group is asserted.

\paragraph{10. The full coprime transfer from \(V\cap J\).}
Put \(L=V\cap J\).
Both \(L\) and \(J\) are closed and \(G\)-normal.
Inclusion induces a continuous injection
\[
                           J/L\hookrightarrow R/V.
\]
Its compact image is closed, so it is a topological
embedding.
The whole quotient \(R/V\) is pro-odd; hence its
closed subgroup \(J/L\) is pro-odd.

Let
\[
 \psi\in\operatorname{Hom}_{\rm cts}(L,k)^G,\qquad
                                  \psi(L\cap H)=0. \] The coprime invariant-extension lemma,
applied first with ambient group \(J\), normal subgroup
\(L\), and trivial relative subgroup, gives a unique
continuous extension \(\kappa:J\to k\).
Its hypotheses hold because \(\psi\) is \(J\)-invariant
and \(J/L\) is pro-odd.
For every \(g\in G\), the conjugate \(g\kappa\) is
another extension of \(\psi\); uniqueness therefore
makes \(\kappa\) \(G\)-invariant.

On \(J\cap H\), this extension kills \(L\cap H\).
The quotient
\[
              (J\cap H)/(L\cap H)
\]
embeds as a closed subgroup of \(J/L\) and is pro-odd.
Its continuous homomorphism to the two-group \(k\)
must be zero.
Thus \(\kappa(J\cap H)=0\), so \(\kappa\in\mathscr X(J)\).
Conversely restriction of any member of \(\mathscr X(J)\)
has the stipulated properties on \(L\).
Uniqueness of the coprime extension proves that this
restriction is a linear isomorphism
\[
 \mathscr X(J)\xrightarrow{\sim}
 \{\psi\in\operatorname{Hom}_{\rm cts}(V\cap J,k)^G:
                              \psi(V\cap J\cap H)=0\}.
\]
Transporting \(o_2\) and the exact sequence through this
isomorphism gives all the asserted statements for
\(V_0\cap J\).
In particular its relative character extends globally
precisely when the transported obstruction vanishes,
and the extension is unique.
This argument never assumes \(G=JH\), which need not hold.

All steps apply to an empty prime collection:
\(C=D=1\), \(J=R\), \(\mathscr U=0\), and the relative
cochain complex is zero.
They also include the zero character and the possibility
\(C=D\).
No finite generation, finite prime set, or equality of
full and arithmetic scalar images has been imposed.
\end{proof}

\subsection{Two original topological arguments}

The original proof gives another verification that the conjugation stabilizer
of a continuous character \(\ell:R\to k\) is open. Since \(\ker\ell\)
is open in the closed subgroup \(R\), choose an open normal subgroup
\(W\triangleleft G\) with \(W\cap R\subseteq\ker\ell\).
Both \(W\) and \(R\) are normal, so
\[
 [W,R]\subseteq W\cap R\subseteq\ker\ell.
\]
Thus \(W\) fixes \(\ell\), proving the same continuous discrete action
as the compact-cover argument in the proof.

For the final coprime passage one also has the stronger exact quotient
identity used in the original proof. Theorem~\ref{thm-aq-cm-exact-products}
gives \(q(V)=q(R)=C\). For any \(r\in R\), choose \(v\in V\) with
\(q(v)=q(r)\); then \(rv^{-1}\in J\), proving \(R=JV\). Inclusion
therefore gives a continuous bijection
\[
 J/(J\cap V)\xrightarrow{\sim}R/V,
\]
which is a homeomorphism by compactness. This proves pro-oddness by an
isomorphism with the whole original odd quotient, and yields the same
unique relative extension on \(J\).
\space
\providecommand{\cts}{\mathrm{cts}}
\section{Relative degree-two cohomology of the scalar product}
\label{sec:cm-relative-product-cohomology}

A relative central extension of the scalar product is determined by its
restrictions to individual prime coordinates and the commutators between
different coordinates. Compactness makes every continuous class depend on
only finitely many primes, even when the scalar product is infinite.

\subsection{The exact product and the coordinate modules}

Fix an arbitrary set \(\mathcal I\) of primes at least five
and put \(k=\mathbb F_2\), with trivial coefficient action.
Theorem~\ref{thm-aq-cm-exact-products} identifies the actual scalar pair equivariantly and
topologically as
\[
 \begin{aligned}
 C&=\mathcal C=\prod_{p\in\mathcal I}C_p,&
 D&=\mathcal C^{\rm ar}=\prod_{p\in\mathcal I}D_p,\\
 C_p&=\mathcal C_p,& D_p&=\mathcal C_p^{\rm ar}.
 \end{aligned}
\]
Each \(C_p\) is a compact abelian pro-two group, and
\(D_p\) is a closed subgroup.
The continuous \(G\)-action preserves every coordinate
pair and does not permute the primes.
Only these product and action facts are used below;
the argument in fact applies to any family of
profinite abelian pairs with these properties.

Use the stipulated relative continuous cochain complex
\[
 C^n_{\rm cts}(C,D;k)
  =\{a:C^n\to k:\ a\text{ continuous},\ a|_{D^n}=0\}.
\]
The relative degree-zero group is zero.
All scalar groups will be written additively in the proof.
For a one-cochain \(f\),
\[
                    (df)(x,y)=f(x)+f(y)-f(x+y),
\]
and a two-cocycle \(a\) satisfies
\[
                  a(x,y)+a(x+y,z)=a(y,z)+a(x,y+z).
\]
The minus signs are retained to fix the conventions,
although they equal plus signs in \(k\).

For each coordinate define
\[
 \begin{gathered}
 W_p=\operatorname{Hom}_{\rm cts}(C_p,k),\qquad
 A_p=\operatorname{Hom}_{\rm cts}(D_p,k),\\
 U_p^{\rm rel}=\ker(W_p\to A_p)=\mathscr U_p.
 \end{gathered}
\]
For \(p<q\), put
\[
 K_{pq}=\ker(W_p\otimes_k W_q\longrightarrow A_p\otimes_k A_q).
\]
The proof will verify, without assuming surjectivity
of either restriction map, that
\begin{equation}
 K_{pq}
   =U_p^{\rm rel}\otimes W_q+W_p\otimes U_q^{\rm rel}.
 \label{eq:cm-relative-product-tensor-kernel}
\end{equation}
These tensors are identified with continuous bilinear
functions \(C_p\times C_q\to k\).

\subsection{Individual restrictions and mixed commutators}

\begin{proposition}[Relative product cohomology]
\label{prop-aq-cm-relative-product-cohomology}
There is a natural equivariant isomorphism
\begin{equation}
 H^2_{\cts}(\mathcal C,\mathcal C^{\rm ar};k)
 \simeq
 \bigoplus_{p\in\mathcal I}
       H^2_{\cts}(\mathcal C_p,\mathcal C_p^{\rm ar};k)
       \ \oplus\!\!\bigoplus_{p<q}K_{pq}.
\label{eq-aq-cm-relative-product-cohomology}
\end{equation}
The individual coordinates are restrictions to the indicated
pairs. A mixed coordinate is the commutator pairing between
lifts of the corresponding coordinate groups in a relative
central extension. Every class has finite coordinate support.
\end{proposition} \sourcecredit{The proposition and its coordinate definitions are \cite[Proposition~35.6]{C5AArithmeticQuotient2026}. The ordinary group-cohomology framework is that of
\citet[Chapter~II, pp.~118--125]{HochschildSerre1953}. The prescribed
relative splitting and its continuous-section construction are proved here,
in the convention of Theorem~\ref{thm-aq-cm-central-obstruction}.
The actual full and arithmetic products are supplied by
Theorem~\ref{thm-aq-cm-exact-products}.}

We first identify continuous bilinear forms with character tensors and
compute the exact restriction kernel. Relative cocycles then give the
individual restrictions and mixed commutators. An explicit sum constructs
every finite tuple, while commuting coordinate sections prove injectivity.
Finite-coordinate dependence of continuous cochains gives the infinite
direct sum and equivariance. The Baer-sum and filtered-union formulations
of the proof of \cite[Proposition~35.6]{C5AArithmeticQuotient2026} are given afterward.

\begin{proof}\label{prop:cm-relative-product-proof}\leavevmode\par
\paragraph{1. Continuous bilinear forms and the exact tensor kernel.}
For any two profinite abelian groups \(L,M\), the map
\begin{equation}
 \begin{aligned}
 \operatorname{Hom}_{\rm cts}(L,k)\otimes_k
       \operatorname{Hom}_{\rm cts}(M,k)
 &\longrightarrow\operatorname{Bil}_{\rm cts}(L\times M,k),\\
 \alpha\otimes\beta
 &\longmapsto((x,y)\mapsto\alpha(x)\beta(y)).
 \end{aligned}
 \label{eq:cm-relative-product-bilinear-tensor}
\end{equation}
is a natural isomorphism.
Here continuity on the right is joint continuity.

To prove surjectivity, take a continuous bilinear form \(b\).
For each \(y\in M\), continuity at \((0,y)\) gives
neighborhoods \(O_y\) of zero and \(V_y\) of \(y\)
on whose product \(b\) is zero.
A finite subcover of the compact group \(M\), followed
by an open subgroup \(L'\subseteq\bigcap O_y\), gives
\[
                              b(L',M)=0.
\]
The same argument in the other variable gives an open
subgroup \(M'\subseteq M\) with \(b(L,M')=0\).
Thus \(b\) factors through a bilinear form on the two
finite abelian quotients \(L/L'\) and \(M/M'\).
It kills twice each argument, so factors further through
their finite \(k\)-vector-space quotients modulo two.
Finite-dimensional linear algebra writes such a form
as a sum of products of linear characters, which
pull back to continuous characters of \(L,M\).

For injectivity, express any proposed tensor using
bases of finite-dimensional subspaces of the two
character groups.
Evaluation on \(L\) maps onto the dual of its chosen
finite-dimensional character subspace:
otherwise a nonzero linear functional on that finite
dual would annihilate the evaluation image, giving
a nonzero character that vanishes identically.
The same holds for \(M\).
Thus a coefficient matrix whose bilinear function
is zero on all of \(L\times M\) is zero.
This proves injectivity and the isomorphism.
The construction and the formula show its naturality.

Apply this to \(C_p,C_q\) and to \(D_p,D_q\).
Under \eqref{eq:cm-relative-product-bilinear-tensor}, the map
\(W_p\otimes W_q\to A_p\otimes A_q\)
is exactly restriction of bilinear functions.
If \(I_p\) is the image of \(W_p\to A_p\), then
\(W_p/U_p^{\rm rel}\simeq I_p\).
Tensoring the quotient maps over the field \(k\) gives
kernel
\[
                       U_p^{\rm rel}\otimes W_q
                           +W_p\otimes U_q^{\rm rel}.
\]
The subsequent map \(I_p\otimes I_q\to A_p\otimes A_q\)
is injective, since tensoring over a field preserves
injections.
This proves \eqref{eq:cm-relative-product-tensor-kernel} without
any surjectivity assumption.
It also proves that \(K_{pq}\) is exactly the space
of continuous bilinear forms zero on \(D_p\times D_q\).

\paragraph{2. Relative cocycles and their central extensions.}
A relative two-cocycle is automatically normalized.
Indeed it is zero at \((0,0)\), and substituting zero
in the cocycle identity shows
\[
                             a(0,x)=a(x,0)=0.
\]
It defines a profinite group \(E_a=k\times C\) with law
\begin{equation}
           (t,x)(u,y)=(t+u+a(x,y),\,x+y).
 \label{eq:cm-relative-product-cocycle-group}
\end{equation}
The cocycle identity proves associativity, and
normalization gives the identity \((0,0)\).
For example the inverse of \((t,x)\) is
\((-t-a(x,-x),-x)\); the cocycle identity gives
\(a(x,-x)=a(-x,x)\), so this is a two-sided inverse.
All maps are continuous.
The subgroup \(k\times\{0\}\) is central, and the
projection to \(C\) is a central extension by \(k\).
Since \(a|_{D^2}=0\), its prescribed splitting over \(D\) is
\[
                               d\longmapsto(0,d).
\]

Replacing \(a\) by \(a+df\), where \(f\) is continuous
and zero on \(D\), gives an isomorphism of extensions
preserving this splitting and the specified kernel.
Explicitly, from \(E_{a+df}\) to \(E_a\) it is
\[
                              (t,x)\longmapsto(t+f(x),x).
\]
Thus the constructions below depend only on the relative
cohomology class.

Conversely, an arbitrary profinite central extension
of \(C\) by the finite group \(k\), supplied with
a continuous homomorphic section over \(D\), has a
continuous set section agreeing there.
Here is the topological step explicitly.
Choose an open normal subgroup of the total group
avoiding the nonidentity kernel element.
It maps homeomorphically to its open image in \(C\);
finitely many coset representatives give a continuous
set section on \(C\).
Its discrepancy from the prescribed section over the
closed subset \(D\) is a continuous \(k\)-valued function.
A finite clopen partition extending the fibers of
this function extends it to all of \(C\), so the
section can be corrected to agree over \(D\).
The resulting cocycle is relative, and different
such sections differ by a relative one-cochain.
This is the finite-kernel construction used in
Theorem~\ref{thm-aq-cm-central-obstruction}.

\paragraph{3. The canonical individual and mixed coordinates.}
Let \(i_p:C_p\to C\) be the coordinate inclusion,
putting zero in all other coordinates.
It sends \(D_p\) into \(D\).
The individual coordinate of a class \(\alpha\) is
the restriction
\[
                              \alpha_p=i_p^*\alpha.
\]

For distinct \(p,q\), take lifts in a representative
relative central extension \(E\) of \(i_p(x)\) and
\(i_q(y)\), respectively.
Their commutator lies in its specified central kernel,
because the base \(C\) is abelian.
It is independent of the two chosen lifts, since
changing a lift by a central element leaves the
commutator unchanged.
For \(p<q\), denote its value in \(k\) by \(b_{pq}(x,y)\).

All commutators in \(E\) are central.
The usual commutator identities therefore make
\(b_{pq}\) additive in both variables.
It is continuous, either by using continuous sections
on the two coordinates or directly by the following
cocycle formula:
\begin{equation}
 b_{pq}(x,y)
   =a(i_p(x),i_q(y))-a(i_q(y),i_p(x)).
 \label{eq:cm-relative-product-commutator}
\end{equation}
For \(x\in D_p,y\in D_q\), use the prescribed arithmetic
lifts from the homomorphic section of the abelian
group \(D\).
Those lifts commute, so
\[
                              b_{pq}(D_p,D_q)=0.
\]
The tensor-kernel calculation therefore identifies this pairing with
a unique element of \(K_{pq}\).

Formula \eqref{eq:cm-relative-product-commutator} also proves
linearity in \(a\).
A coboundary \(df(x,y)\) is symmetric in \(x,y\)
because the base is abelian, so it contributes zero
to the difference in that formula.
The mixed coordinate is consequently well-defined
on relative cohomology, with the exact original
commutator convention \([u,v]=uvu^{-1}v^{-1}\).
The individual restriction coordinates are likewise
linear and well-defined.

\paragraph{4. Surjectivity for a finite set of coordinates.}
First suppose \(\mathcal I=F\) is finite.
For each \(p\in F\), choose a continuous relative
two-cocycle \(a_p\) representing a specified class
in \(H^2_{\rm cts}(C_p,D_p;k)\).
For each \(p<q\) in \(F\), interpret a prescribed
member of \(K_{pq}\) as its continuous bilinear
form \(b_{pq}\).
Define
\begin{equation}
 a(x,y)=\sum_{p\in F}a_p(x_p,y_p)
                  +\sum_{\substack{p<q\\p,q\in F}}
                                b_{pq}(x_p,y_q).
 \label{eq:cm-relative-product-inverse}
\end{equation}
This is continuous, as a finite sum of continuous
functions.
Each first summand is a two-cocycle by pullback.
Each second summand is a two-cocycle by bilinearity:
\[
\begin{aligned}
 b(x_p,y_q)+b(x_p+y_p,z_q)
   &=b(x_p,y_q)+b(x_p,z_q)+b(y_p,z_q)\\
   &=b(y_p,z_q)+b(x_p,y_q+z_q).
\end{aligned}
\]
All summands vanish when \(x,y\in D\).
Thus \(a\) is a relative two-cocycle.

Its restriction to the \(p\)-axis is \(a_p\):
all other terms vanish by normalization and bilinearity.
Its mixed commutator at \(p<q\) is \(b_{pq}\), since
the first evaluation in \eqref{eq:cm-relative-product-commutator}
is \(b_{pq}(x,y)\) and the reverse evaluation is zero.
Therefore every proposed finite tuple of coordinates
has a relative cohomology preimage.

If a chosen representative \(a_p\) changes by \(df_p\)
with \(f_p|_{D_p}=0\), the total cocycle changes by
\[
                         d\left(\sum_{p\in F}f_p\circ\pi_p\right),
\]
whose one-cochain is zero on \(D\).
Hence the inverse construction is independent of
all chosen representatives and is linear on the
specified direct sum.

\paragraph{5. Injectivity for a finite set of coordinates.}
Let \(\alpha=[a]\) have every individual and mixed
coordinate zero.
Use its relative central extension \(E_a\).
For each \(p\in F\), the restricted relative class
\([a_p]\) is zero, so
\[
                   a_p=df_p,\qquad f_p|_{D_p}=0
\]
for a continuous one-cochain \(f_p\).
The map
\[
              t_p:C_p\to E_a,\qquad
                       t_p(x)=(-f_p(x),i_p(x))
\]
is a continuous group homomorphism, by the multiplication
law \eqref{eq:cm-relative-product-cocycle-group}.
It is a section over the \(p\)-axis and agrees with
the prescribed section on \(D_p\).

The zero mixed pairings say precisely that the
subgroups \(t_p(C_p)\) and \(t_q(C_q)\) commute
whenever \(p\ne q\).
It follows that
\[
                     t(x)=\prod_{p\in F}t_p(x_p)
\]
is a continuous group homomorphism and a section
of \(E_a\to C\).
The product may be taken in increasing prime order;
the commuting property makes it independent of that order.
On \(D=\prod_{p\in F}D_p\) it is the prescribed
section, because that section is itself a homomorphism.

Write \(t(x)=(b(x),x)\).
Then \(b\) is continuous, zero on \(D\), and the
homomorphism law gives \(a=-db\).
Thus the relative class \(\alpha\) is zero.
This proves injectivity for every finite \(F\).
Together with the surjectivity construction, it proves the finite
version of \eqref{eq-aq-cm-relative-product-cohomology},
with its specified forward and inverse maps.

\paragraph{6. Finite support of continuous cochains on the infinite product.}
Now allow arbitrary \(\mathcal I\).
Every continuous map
\[
                       a:C^n\to k,\qquad n\geq1,
\]
depends on only finitely many prime coordinates.
Indeed each point has a basic open cylinder on which
the map is constant.
Compactness gives a finite covering by such cylinders.
Let \(F\) be the union of their finite coordinate sets,
where a prime is included if any of the \(n\) arguments
is constrained at that prime.
If two \(n\)-tuples agree on \(F\), a covering cylinder
containing one also contains the other.
Their \(a\)-values therefore agree.

Thus \(a\) factors uniquely as
\[
                  a=a_F\circ(\pi_F)^n,\qquad
                         C_F=\prod_{p\in F}C_p.
\]
The factor \(a_F\) is continuous, because \(\pi_F\)
is a compact quotient map.
If \(a|_{D^n}=0\), then \(a_F|_{D_F^n}=0\), where
\(D_F=\prod_{p\in F}D_p\): extend every finite
arithmetic tuple by zero in the other coordinates.
If \(a\) is a cocycle, so is \(a_F\), because the
differential commutes with pullback and the projection
from \(C^{n+1}\) to \(C_F^{n+1}\) is onto.

In particular every relative degree-two class on
\((C,D)\) is inflated from a class on a finite
coordinate pair \((C_F,D_F)\).
These inflation maps are injective on cohomology:
the inclusion of the finite product, with zero
outside \(F\), is a map of relative pairs and
its restriction map is a left inverse.
This also shows that increasing \(F\) cannot
destroy a previously nonzero relative class.

\paragraph{7. The infinite direct sum and equivariance.}
For a class inflated from \((C_F,D_F)\), every
individual coordinate outside \(F\) is zero.
Every mixed coordinate with an index outside \(F\)
is zero as well, by
\eqref{eq:cm-relative-product-commutator} and normalization.
Thus the canonical forward map lands in the direct
sum displayed in the statement, rather than an
unrestricted product of cohomology groups.

Conversely any element of that direct sum has only
finitely many nonzero entries.
The union of the primes appearing in those individual
and pair entries is a finite set \(F\).
Use \eqref{eq:cm-relative-product-inverse} on \(F\)
and inflate its class to \((C,D)\).
The finite calculation proves that its forward
coordinates are exactly the prescribed ones.
If a class on the whole product has all coordinates
zero, choose a finite \(F\) by the cochain factorization above.
Its finite restriction has zero coordinates and is
zero by finite-product injectivity; inflation then makes the
original class zero.
This proves the full isomorphism and its finite
coordinate-support assertion.

Every map in this description is natural.
The individual maps are pullbacks along the specified
coordinate inclusions.
The mixed maps are intrinsic commutators of lifts;
equivalently they are the cocycle differences
\eqref{eq:cm-relative-product-commutator}.
The tensor interpretation is the evaluation isomorphism
\eqref{eq:cm-relative-product-bilinear-tensor}.
The inverse uses only coordinate projections,
bilinear evaluation, and addition of relative classes.
Consequently all maps commute with pullback along
coordinatewise homomorphisms of profinite pairs.

In particular, for the actual \(G\)-action, the
cochain convention is
\[
                    (g a)(x,y)=a(g^{-1}xg,g^{-1}yg),
\]
and the action on each character is the same
contragredient convention.
Coordinate inclusions and projections are equivariant.
Restriction of \eqref{eq:cm-relative-product-commutator}
therefore gives exactly the diagonal action on
\(W_p\otimes W_q\), preserving \(K_{pq}\).
The direct-sum isomorphism is \(G\)-equivariant.

For an empty collection, the pair is \((1,1)\),
its relative complex is zero, and both direct sums
are zero.
For one coordinate the map is the identity.
No finiteness of the individual compact groups,
surjectivity of character restriction, or finite
prime collection has been assumed.
\end{proof}

\subsection{Baer sums and filtered unions}

The proof of \cite[Proposition~35.6]{C5AArithmeticQuotient2026} expresses the same finite-product construction by Baer
sums of relative central extensions. We spell out that formulation with the
prescribed arithmetic sections.

For two relative cocycles \(a,b\), form the fiber product of the extensions
\(E_a\) and \(E_b\) over \(C\), then quotient its kernel \(k\times k\)
by the anti-diagonal subgroup
\[
 \Delta^-k=\{(t,-t):t\in k\}.
\]
The quotient kernel is identified with \(k\) by addition. The map
\[
 ((t,x),(u,x))\longmapsto(t+u,x)
\]
induces an isomorphism from this quotient extension to \(E_{a+b}\):
multiplication in its first coordinate adds the two cocycles. The map is
continuous, and its induced bijection is a homeomorphism by compactness.
The pair of prescribed arithmetic sections maps to the prescribed section
of \(E_{a+b}\). Thus addition of relative cocycles is exactly Baer addition
of extensions with their specified arithmetic splittings.

An individual relative extension pulls back along its coordinate
projection and contributes only its individual class. For
\(b\in K_{pq}\), the normalized relative cocycle
\[
 f_b(x,y)=b(x_p,y_q)
\]
has zero individual restrictions and only the mixed commutator \(b\).
Their finite Baer sum is precisely
\eqref{eq:cm-relative-product-inverse}, proving surjectivity. If every
coordinate of a relative extension is zero, the coordinate sections
agree with the arithmetic sections and commute. Their finite product
is the prescribed homomorphic section on the whole product, proving
injectivity. Every construction commutes with coordinatewise actions.

For the infinite product, write
\[
 \mathcal K_F^\bullet=C^\bullet_{\rm cts}(C_F,D_F;k)
 \qquad(F\subseteq\mathcal I\text{ finite}).
\]
If \(F\subseteq F'\), pullback along the coordinate projection embeds
\(\mathcal K_F^\bullet\) into \(\mathcal K_{F'}^\bullet\).
The coordinate inclusion is a retraction of pairs, so these maps are
injective on both cochains and cohomology. The finite-cylinder argument
in the proof gives the equality of complexes
\begin{equation}
 C^\bullet_{\rm cts}(C,D;k)
   =\varinjlim_{\substack{F\subseteq\mathcal I\\F\text{ finite}}}
                         \mathcal K_F^\bullet.
 \label{eq:cm-relative-product-filtered-complex}
\end{equation}
In degree zero both sides are zero. In positive degrees every cochain
belongs to one finite-coordinate subcomplex, and any finite collection
of cochains belongs to a common such subcomplex.

Filtered unions of vector spaces are exact. Here the cohomology passage
can also be checked directly. A relative cocycle on the whole product
comes from some finite \(F\). If it is a boundary on the whole product,
its continuous relative primitive comes from a finite \(F'\). After
enlarging to \(F\cup F'\), the cocycle identity and boundary equation
hold already in that finite-coordinate complex. Conversely every
boundary in a finite subcomplex remains a boundary after pullback.
Consequently
\begin{equation}
 H^2_{\rm cts}(C,D;k)
   \simeq\varinjlim_{\substack{F\subseteq\mathcal I\\F\text{ finite}}}
                    H^2_{\rm cts}(C_F,D_F;k).
 \label{eq:cm-relative-product-filtered-cohomology}
\end{equation}
The finite calculation now gives exactly the algebraic direct sums in
\eqref{eq-aq-cm-relative-product-cohomology}. The restriction retraction
also shows that an individual finite-coordinate class cannot disappear
upon enlarging its prime set. This recovers finite support and the same
natural equivariant isomorphism.
\space
\providecommand{\cts}{\mathrm{cts}}
\section{Only individual-prime relative central obstructions remain}
\label{sec:cm-individual-obstructions}

Independent arithmetic inertia removes every invariant mixed commutator
class. The remaining obstruction to a global relative character is a
finite tuple of individual-prime central classes. We give both the
fixed-space restriction argument and the original odd-order averaging
argument.

\subsection{The coordinate action and intrinsic relative characters}

Fix an arbitrary collection \(\mathcal I\) of primes at least five.
Write \(k=\mathbb F_2\), and retain the actual scalar pairs
\[
 \begin{aligned}
 C&=\mathcal C=\prod_{p\in\mathcal I}C_p,&
 D&=\mathcal C^{\rm ar}=\prod_{p\in\mathcal I}D_p,\\
 C_p&=\mathcal C_p,& D_p&=\mathcal C_p^{\rm ar}.
 \end{aligned}
\]
These are the canonical full and arithmetic products
of Theorem~\ref{thm-aq-cm-exact-products}.
Every \(C_p\) is profinite abelian, every \(D_p\) is
closed, and the continuous \(G\)-action preserves
each coordinate pair.
All scalar groups are written additively in this proof.

Put
\[
 \begin{gathered}
 W_p=\operatorname{Hom}_{\rm cts}(C_p,k),\qquad
 A_p=\operatorname{Hom}_{\rm cts}(D_p,k),\\
 r_p:W_p\to A_p,\qquad U_p^{\rm rel}=\ker r_p.
 \end{gathered}
\]
The left action is the specified contragredient one:
\[
                            (g\chi)(x)=\chi(g^{-1}xg).
\]
Lemma~\ref{lem-aq-cm-conjugation-cohomology} proves that \(s_p-1\) is invertible on \(U_p^{\rm rel}\),
where \(s_p\) is a primitive cyclotomic residue action
at \(p\).
Only this operator conclusion is needed below;
no new higher-degree cohomological vanishing is assumed.

The actual inertia elements supplied by
Proposition~\ref{prop-aq-cm-mixed-inertia} and
Theorem~\ref{thm-aq-cm-exact-products} satisfy
\begin{equation}
 \begin{gathered}
 a_p\in H\subseteq G,\qquad \lambda(a_p)\bmod p=g_p,\\
 \lambda(a_p)\bmod q=1\qquad(q\geq5,\ q\ne p).
 \end{gathered}
 \label{eq:cm-individual-inertia}
\end{equation}
Thus \(a_p\) acts as \(s_p\) on \(W_p,A_p,U_p^{\rm rel}\)
and trivially on the corresponding \(q\)-spaces for \(q\ne p\).
The notation \(s_p\) on characters already includes
the inverse in the contragredient convention.
No commutativity of the actual elements \(a_p,a_q\)
inside \(G\) is required.

Relative cohomology uses continuous cochains zero
on the arithmetic subgroup in each degree, as fixed
in the preceding central-obstruction theorem.
Retain
\[
 R_0=R_{\rm quad},\quad V_0=V_{\rm quad},\quad
 J=R_0\cap\bigcap_{p\in\mathcal I}\ker h_p,
\]
and
\[
 \mathscr X(J)=
 \{\kappa\in\operatorname{Hom}_{\rm cts}(J,k)^G:
                                      \kappa(J\cap H)=0\}.
\]
Theorem~\ref{thm-aq-cm-central-obstruction} gives the canonical
obstruction \(o_2:\mathscr X(J)\to H^2_{\rm cts}(C,D;k)^G\)
and its exact global relative-extension criterion.

\subsection{The individual obstruction theorem}

\begin{theorem}[Individual-prime central obstructions]
\label{thm-aq-cm-individual-central-obstructions}
Restriction induces an isomorphism
\begin{equation}
 H^2_{\cts}(\mathcal C,\mathcal C^{\rm ar};k)^G
 \xrightarrow{\sim}
 \bigoplus_{p\in\mathcal I}
     H^2_{\cts}(\mathcal C_p,\mathcal C_p^{\rm ar};k)^G.
\label{eq-aq-cm-individual-central-obstructions}
\end{equation}
Thus $o_2$ has finitely many individual-prime components
on every intrinsic character and no mixed component.
Its kernel is $\operatorname{Hom}_{\cts}(B,k)$ through
restriction. Extension of an intrinsic relative character
is equivalent to vanishing of these individual-prime
relative central classes, and the extension is unique.
\end{theorem} \sourcecredit{The theorem and its odd-order averaging argument are \cite[Theorem~35.7 and its proof]{C5AArithmeticQuotient2026}. The classical averaging and transfer method is in \citet[Chapter~II, Proposition~1.30 and Corollary~1.31,
p.~70]{MilneCFT}. The actual coordinate actions come from
Proposition~\ref{prop-aq-cm-mixed-inertia} and
Theorem~\ref{thm-aq-cm-exact-products}; the relative-dual operator is supplied
by Lemma~\ref{lem-aq-cm-conjugation-cohomology}.
Proposition~\ref{prop-aq-cm-relative-product-cohomology} gives the relative
product decomposition, and Theorem~\ref{thm-aq-cm-central-obstruction}
gives the canonical kernel and unique global extension.}

Restriction to the arithmetic subgroup is injective on each fixed
character space. Independent inertia then forces an invariant mixed tensor
into a tensor product on which arithmetic restriction is injective, so
that tensor vanishes. We supply the finite-support, commuting-sections,
and pullback arguments for the resulting cohomology isomorphism, and then
apply the canonical obstruction theorem to every intrinsic character.

\begin{proof}\label{thm:cm-individual-obstructions-proof}\leavevmode\par
\paragraph{1. An invariant mixed tensor must vanish.}
For \(p<q\), set
\[
 K_{pq}=\ker(W_p\otimes_k W_q
                           \xrightarrow{r_p\otimes r_q}A_p\otimes_k A_q).
\]
As in the exact relative-product calculation, this is
the space of continuous bilinear functions on
\(C_p\times C_q\) zero on \(D_p\times D_q\).
The tensor interpretation needs no surjectivity of restriction.
Indeed, a continuous bilinear form kills a uniform
open subgroup in each variable, by continuity and
a finite covering of the compact other variable.
It therefore factors through finite elementary
two-group quotients, where it is a tensor of
linear characters.
Injectivity follows by evaluating independent finite
families of characters onto their dual spaces.
Factoring each restriction through its image then gives
\[
 K_{pq}=U_p^{\rm rel}\otimes W_q+W_p\otimes U_q^{\rm rel},
\]
because tensoring over \(k\) is exact.

Let
\[
                         F_p=\ker(s_p-1:W_p\to W_p).
\]
The restriction \(r_p|_{F_p}\) is injective:
an element of its kernel would lie in \(U_p^{\rm rel}\)
and be killed by the invertible operator \(s_p-1\).
The same holds for \(r_q|_{F_q}\).

Take \(b\in K_{pq}^G\).
By \eqref{eq:cm-individual-inertia}, the action of
\(a_p-1\) on \(W_p\otimes W_q\) is
\((s_p-1)\otimes1\).
Exactness of tensoring over a field gives
\[
                         b\in F_p\otimes W_q.
\]
The corresponding action of \(a_q-1\) similarly gives
\[
                         b\in W_p\otimes F_q.
\]
For vector spaces over a field,
\[
              (F_p\otimes W_q)\cap(W_p\otimes F_q)
                                      =F_p\otimes F_q.
\]
For example, choose algebraic complements of \(F_p\)
and \(F_q\) and expand the tensor into the four
resulting direct summands; no equivariant splitting
is being assumed.
Thus \(b\in F_p\otimes F_q\).
The map
\[
               r_p|_{F_p}\otimes r_q|_{F_q}:
                         F_p\otimes F_q\longrightarrow A_p\otimes A_q
\]
is injective, since both factors are injections and
the coefficients form a field.
But \(b\) lies in its kernel by the definition of \(K_{pq}\).
Therefore
\begin{equation}
                                  K_{pq}^G=0.
 \label{eq:cm-individual-mixed-zero}
\end{equation}
This argument uses two actual independent coordinate
actions and the relative-dual operator.
It does not assume semisimplicity of \(W_p\) or
surjectivity of \(W_p\to A_p\).

\paragraph{2. Every invariant class has zero mixed commutator.}
A continuous relative two-cocycle \(a:C^2\to k\)
is normalized, since \(a(0,0)=0\) and the cocycle
identity implies \(a(0,x)=a(x,0)=0\).
It gives the relative central extension \(E_a=k\times C\)
with law
\[
                   (t,x)(u,y)=(t+u+a(x,y),x+y)
\]
and prescribed arithmetic splitting \(d\mapsto(0,d)\).
The pairing between the \(p\)- and \(q\)-axes is
\[
 b_{pq}(x,y)=a(i_p(x),i_q(y))-a(i_q(y),i_p(x)),
\]
where \(i_p\) is the coordinate inclusion.
It is the commutator between any lifts of these
two base elements.
Centrality makes it independent of lifts and
additive in both variables, and the displayed
formula makes it continuous.
It is zero on \(D_p\times D_q\), because the
prescribed arithmetic lifts commute.
Thus it belongs to \(K_{pq}\).

The pairing depends only on the relative class:
a coboundary \(df(x,y)\) is symmetric in \(x,y\)
for an abelian base and cancels in the formula.
It commutes with the \(G\)-action, because the
coordinate inclusions are equivariant.
Consequently, if \(\alpha=[a]\) is \(G\)-fixed,
then \(b_{pq}\in K_{pq}^G\).
Equation \eqref{eq:cm-individual-mixed-zero} gives
\[
                               b_{pq}=0
                           \qquad(p<q).
\]
This proves the asserted absence of mixed components
for every invariant relative class.

\paragraph{3. Finite support and injectivity of restriction.}
Any continuous finite-valued cochain on \(C^n\)
depends on finitely many prime coordinates.
Choose basic cylinders on which it is constant,
take a finite subcover by compactness, and collect
their finite sets of constrained primes.
Agreement on their union forces equal cochain values.
The induced finite-coordinate cochain is continuous,
because projection is a compact quotient map.
If the original cochain vanishes on \(D^n\), its
finite-coordinate factor vanishes on \(D_F^n\):
extend a finite arithmetic tuple by zero elsewhere.
Cocycles remain cocycles, since the finite-coordinate
projection in the next degree is onto.

Thus every \(\alpha\in H^2_{\rm cts}(C,D;k)\)
is inflated from a class on some finite pair
\[
                         (C_F,D_F)
                            =\left(\prod_{p\in F}C_p,\prod_{p\in F}D_p\right).
\]
Its individual restriction classes vanish outside \(F\).
If \(\alpha\) is \(G\)-fixed, its individual
restrictions are \(G\)-fixed, by equivariance.
Hence restriction defines the map into the direct
sum in \eqref{eq-aq-cm-individual-central-obstructions}.

Suppose all of these individual classes are zero.
Represent the finite-coordinate class by a relative
cocycle \(a_F\), and form its central extension
\(E=k\times C_F\) with the multiplication above.
For each \(p\in F\), zero individual class means
\[
                      a_F|_{C_p^2}=df_p,\qquad f_p|_{D_p}=0
\]
for a continuous one-cochain \(f_p\).
The maps
\[
                  t_p:C_p\to E,\qquad
                             t_p(x)=(-f_p(x),i_p(x))
\]
are continuous homomorphic sections on the respective
axes, agreeing with the arithmetic splitting.
All their pairwise commutators vanish by the preceding invariant-pairing argument.
Therefore
\[
                              t(x)=\prod_{p\in F}t_p(x_p)
\]
is a continuous homomorphic section on \(C_F\),
agreeing with the prescribed section on \(D_F\).
Writing \(t(x)=(b(x),x)\) gives a continuous \(b\),
zero on \(D_F\), with \(a_F=-db\).
The finite relative class is zero, and inflation
makes \(\alpha\) zero.
This proves injectivity directly, including
arbitrary prime collections.

\paragraph{4. Surjectivity and the natural inverse.}
Take a finitely supported tuple of classes
\[
               \alpha_p\in H^2_{\rm cts}(C_p,D_p;k)^G.
\]
For the coordinate projection \(\pi_p:(C,D)\to(C_p,D_p)\),
define
\[
                              \alpha=\sum_p\pi_p^*\alpha_p.
\]
The sum is finite, so is a well-defined relative class.
Every pullback is equivariant, hence \(\alpha\)
is \(G\)-fixed.
The chosen individual cocycle representatives need
not themselves be \(G\)-fixed; only their cohomology
classes are used in this argument.

Restriction of \(\pi_p^*\alpha_p\) to its own
coordinate is \(\alpha_p\).
Its restriction to a different coordinate is zero:
a normalized representative is evaluated at \((0,0)\).
Thus the indicated sum is a preimage of the
prescribed tuple.
Combined with injectivity, it gives the inverse
of the restriction map and proves the full isomorphism.
Both directions are determined by the specified
coordinate maps; in particular this is a natural
isomorphism, with no choice of splittings involved.

Equivalently, taking invariants in the complete
relative-product decomposition of
Proposition~\ref{prop-aq-cm-relative-product-cohomology} commutes
with its direct sums, because the \(G\)-action
preserves each summand and every element has
finite support.
Equation \eqref{eq:cm-individual-mixed-zero} removes
all the mixed summands.
The direct argument above supplies this conclusion
without requiring a new exactness assertion about
the invariants functor.

\paragraph{5. Every intrinsic character and its extension criterion.}
For \(\kappa\in\mathscr X(J)\), define its canonical
individual obstruction classes by
\[
                           o_{2,p}(\kappa)=i_p^*o_2(\kappa).
\]
Theorem~\ref{thm-aq-cm-central-obstruction} puts
\(o_2(\kappa)\) in \(H^2_{\rm cts}(C,D;k)^G\).
The isomorphism just proved therefore shows that
the tuple \((o_{2,p}(\kappa))_p\) has finite support
and that every mixed commutator coordinate is zero.
For nonzero \(\kappa\), the class \(o_{2,p}(\kappa)\)
is concretely the pullback of
\[
                         R_0/\ker\kappa\longrightarrow C
\]
to the \(p\)-axis, with its prescribed splitting
restricted to \(D_p\).
For \(\kappa=0\) every component is zero.

Injectivity of the restriction isomorphism gives
\[
             o_2(\kappa)=0
                  \quad\Longleftrightarrow\quad
             o_{2,p}(\kappa)=0\text{ for every }p\in\mathcal I.
\]
The canonical exact sequence in
Theorem~\ref{thm-aq-cm-central-obstruction}
identifies this kernel with
\(\operatorname{Hom}_{\rm cts}(B,k)\) through
the specified restriction to \(J\).
Its global extension criterion now says precisely
that an intrinsic relative character extends to
a continuous character of \(G\) zero on \(H\)
if and only if all of these individual relative
central classes vanish.
The same theorem proves uniqueness of that extension.
This applies to all of \(\mathscr X(J)\), not merely
to characters initially obtained by restricting a
character of a larger subgroup.
Through the proved unique coprime extension from
\(V_0\cap J\) to \(J\), the same criterion and
uniqueness apply to its intrinsic relative characters.

For an empty collection, the relative cohomology
group and the displayed direct sum are zero;
the same extension criterion still applies.
No individual obstruction group has been assumed
to vanish, and no equality \(C=D\) is imposed.
\end{proof}

\subsection{Alternative proof by odd-order averaging}

The following proof uses the odd-order coordinate operators of the proof of \cite[Theorem~35.7]{C5AArithmeticQuotient2026}. It uses the same actual inertia actions and
the same relative-dual invertibility, but obtains the mixed vanishing by
averaging instead of by restriction on the fixed subspaces.

\begin{proof}[Alternative proof of Theorem~\ref{thm-aq-cm-individual-central-obstructions}]
\label{thm:cm-individual-obstructions-averaging-proof}\leavevmode\par
Choose primitive arithmetic inertia at \(p\), whose coordinate operator
\(S_p\) acts only at \(p\). Write
\[
 p-1=2^{e_p}m_p,\qquad m_p\text{ odd},\qquad
 T_p^{\rm op}=S_p^{2^{e_p}}.
\]
The coordinate action of \(S_p\) has order dividing \(p-1\), so
\((T_p^{\rm op})^{m_p}=1\). This is an assertion about the action on the
scalar and character groups, not about the order of the chosen inertia
element inside \(G\). The exponent is denoted by \(e_p\) here to distinguish
it from the actual inertia element \(a_p\) in
\eqref{eq:cm-individual-inertia}.

On \(U_p^{\rm rel}\), Lemma~\ref{lem-aq-cm-conjugation-cohomology}
and characteristic two give
\begin{equation}
 T_p^{\rm op}-1=(S_p-1)^{2^{e_p}},
 \qquad T_p^{\rm op}-1\text{ invertible on }U_p^{\rm rel}.
 \label{eq:cm-individual-odd-operator}
\end{equation}
Set
\[
 N_p^{\rm av}=\sum_{j=0}^{m_p-1}(T_p^{\rm op})^j.
\]
The elementary operator identities are
\[
 \begin{gathered}
 N_p^{\rm av}(T_p^{\rm op}-1)
     =(T_p^{\rm op})^{m_p}-1=0,\\
 (N_p^{\rm av})^2=m_pN_p^{\rm av}=N_p^{\rm av}.
 \end{gathered}
\]
Thus \(N_p^{\rm av}\) is the projection onto the fixed space of
\(T_p^{\rm op}\). Indeed its image is fixed, and on a fixed vector it is
multiplication by the odd integer \(m_p\), which is the identity in \(k\).
Equation~\eqref{eq:cm-individual-odd-operator} shows that this fixed space
is zero on \(U_p^{\rm rel}\), so the averaging operator vanishes there.
On every other coordinate the action of \(T_p^{\rm op}\) is already the
identity; its averaging operator is therefore the identity there too.

Take an invariant mixed tensor \(b\in K_{pq}^G\). Invariance under the
actual arithmetic inertia implies invariance under \(T_p^{\rm op}\) and
\(T_q^{\rm op}\), hence
\[
 N_p^{\rm av}N_q^{\rm av}b=b.
\]
On \(W_p\otimes W_q\) these are coordinate operators and commute. No
commutativity of the actual inertia elements inside \(G\) is needed.
The exact tensor-kernel equality gives
\[
 K_{pq}=U_p^{\rm rel}\otimes W_q+W_p\otimes U_q^{\rm rel}.
\]
The product \(N_p^{\rm av}N_q^{\rm av}\) kills the first summand by its
\(p\)-factor and the second by its \(q\)-factor. Therefore \(b=0\), proving
\(K_{pq}^G=0\).

The case \(m_p=1\) is included: then \(T_p^{\rm op}=1\) on the coordinate
module. Its difference can be invertible on \(U_p^{\rm rel}\) only if
that relative module is zero. Thus this argument also covers primes for
which \(p-1\) is a power of two.

Take invariants in the equivariant decomposition
\eqref{eq-aq-cm-relative-product-cohomology}. Every element has finite
coordinate support and each summand is preserved by \(G\), so an element
of the direct sum is fixed exactly when each of its components is fixed.
The vanishing of every \(K_{pq}^G\) leaves precisely
\eqref{eq-aq-cm-individual-central-obstructions}. This step uses the
explicit direct-sum decomposition; no general exactness of the invariants
functor is asserted.

For every \(\kappa\in\mathscr X(J)\),
Theorem~\ref{thm-aq-cm-central-obstruction} places \(o_2(\kappa)\) in this
invariant cohomology group. Its individual components
\(o_{2,p}(\kappa)=i_p^*o_2(\kappa)\) have finite support, and every mixed
component is zero. The same theorem's exact sequence identifies the
kernel with \(\operatorname{Hom}_{\rm cts}(B,k)\) through the specified
restriction map. Its extension criterion gives a global character of
\(G\), zero on \(H\), precisely when every individual relative central
class vanishes, and proves that this extension is unique. The unique
coprime passage from \(V_0\cap J\) to \(J\) gives the same conclusion for
its intrinsic relative characters. The zero character and empty prime
collection are included by the same formulas.
\end{proof}

\subsection{A finite example of the independent-action hypothesis}

The following example keeps a proper arithmetic restriction image and an
even-order action which is not semisimple in characteristic two. It shows
why independent coordinate actions, in addition to the local invertibility
of their differences, are needed to remove mixed classes.

\begin{example}[Separate coordinate actions and mixed classes]
\label{ex:cm-independent-coordinate-actions}
Put \(k=\mathbb F_2\) and take two copies, indexed by \(p,q\), of the finite
abelian pair
\[
 C_*=(\mathbb Z/4\mathbb Z)^2\times k^2,\qquad
 D_*=2(\mathbb Z/4\mathbb Z)^2\times k^2\subseteq C_*.
\]
On each copy use the automorphism
\[
 \sigma(a,b,c,d)=(-b,a-b,c+d,d),
\]
where the first two coordinates are taken modulo four and the last two
modulo two. Write
\[
 W_* =\operatorname{Hom}(C_*,k),\qquad
 A_* =\operatorname{Hom}(D_*,k),\qquad
 r:W_*\longrightarrow A_*,\qquad U_*^{\rm rel}=\ker r.
\]
The restriction has rank two between four-dimensional spaces. The
contragredient action \(S\) has order six, is not semisimple, and
\(S-1\) is invertible on the two-dimensional space \(U_*^{\rm rel}\).
For the mixed kernel
\[
 K=\ker(r\otimes r:W_p\otimes W_q\longrightarrow A_p\otimes A_q),
\]
which has dimension twelve, the independent action of
\(C_6\times C_6\), generated by \(S\otimes1\) and \(1\otimes S\),
satisfies \(K^{C_6\times C_6}=0\).
For the diagonal action of \(C_6\), generated by \(S\otimes S\), the
invariant subspace instead has dimension two. One nonzero invariant tensor
gives a relative central class of \((C_p\times C_q,D_p\times D_q)\) with
zero individual restrictions and a nonzero mixed commutator.
\end{example}
\sourcecredit{This finite example isolates the independent-coordinate
hypothesis of Theorem~\ref{thm-aq-cm-individual-central-obstructions}.
Its character, tensor, and central-extension calculations are given below;
the cocycle construction is the one in
Proposition~\ref{prop-aq-cm-relative-product-cohomology}.
No realization of these finite pairs as CM scalar images is asserted.}

\begin{proof}\label{ex:cm-independent-coordinate-actions-proof}\leavevmode\par
\paragraph{1. The actual character restriction and its cyclic action.}
The group \(C_*\) has order \(64\), and \(D_*\) has order \(16\).
A basis \(w_0,w_1,w_2,w_3\) of \(W_*\) evaluates
\[
 a\bmod2,\qquad b\bmod2,\qquad c,\qquad d.
\]
A basis \(v_0,v_1,v_2,v_3\) of \(A_*\) evaluates, on \(D_*\),
\[
 a/2\bmod2,\qquad b/2\bmod2,\qquad c,\qquad d.
\]
Every homomorphism to \(k\) is a unique linear combination of these
coordinate characters. In these bases the restriction is
\begin{equation}
 r=
 \begin{pmatrix}
 0&0&0&0\\
 0&0&0&0\\
 0&0&1&0\\
 0&0&0&1
 \end{pmatrix},\qquad
 U_*^{\rm rel}=\langle w_0,w_1\rangle.
 \label{eq:cm-independent-example-restriction}
\end{equation}
Thus \(r\) has rank two. In particular \(v_0,v_1\) do not extend to
characters of \(C_*\); the target is the whole arithmetic character
space, not merely the restriction image.

The first two coordinates of \(\sigma\) have order three, and its last
two coordinates have order two. Both actions are nontrivial, so
\(\sigma\) has order six and preserves \(D_*\). Its inverse is
\[
 \sigma^{-1}(a,b,c,d)=(b-a,-a,c+d,d).
\]
Using \((\sigma\chi)(x)=\chi(\sigma^{-1}x)\) gives the matrix
\begin{equation}
 S=
 \begin{pmatrix}
 1&1&0&0\\
 1&0&0&0\\
 0&0&1&0\\
 0&0&1&1
 \end{pmatrix}
   =\begin{pmatrix}P&0\\0&Q\end{pmatrix},\qquad
 P=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad
 Q=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
 \label{eq:cm-independent-example-action}
\end{equation}
The induced matrix on \(A_*\) in the \(v_i\) basis is the same, which
also verifies equivariance of \(r\). On \(U_*^{\rm rel}\) the matrix is
\(P\), and \(P-1\) has determinant one in \(k\), so it is invertible.
But
\[
 N=S^3-1=
 \begin{pmatrix}0&0\\0&Q-1\end{pmatrix},\qquad
 \operatorname{rank}N=1,\qquad N^2=0.
\]
The nonzero square-zero block proves that the full action is not
semisimple.

\paragraph{2. The exact mixed kernel and independent invariants.}
Write \(U=\langle w_0,w_1\rangle\) and
\(V=\langle w_2,w_3\rangle\), so \(W_*=U\oplus V\).
Restriction is zero on \(U\) and injective on \(V\). Hence
\begin{equation}
 K=(U_p\otimes U_q)\oplus(U_p\otimes V_q)
                          \oplus(V_p\otimes U_q).
 \label{eq:cm-independent-example-kernel}
\end{equation}
Every summand has dimension four, giving \(\dim K=12\).
This is also the actual bilinear restriction kernel: each summand
vanishes on \(D_p\times D_q\), while the remaining
\(V_p\otimes V_q\) summand injects into \(A_p\otimes A_q\).

The full fixed subspace of \(W_*\) is \(\langle w_3\rangle\).
Indeed \(P-1\) is invertible on \(U\), and the fixed space of \(Q\)
is the line spanned by \(w_3\). It follows directly from
\eqref{eq:cm-independent-example-kernel} that
\[
 \begin{aligned}
 K^{S\otimes1}&=\langle w_3\rangle\otimes U_q,\\
 K^{1\otimes S}&=U_p\otimes\langle w_3\rangle.
 \end{aligned}
\]
Both spaces have dimension two and their intersection is zero, because
they belong to distinct direct summands in
\eqref{eq:cm-independent-example-kernel}. Thus the independent action
has no invariant mixed kernel.

\paragraph{3. The diagonal invariant kernel.}
Under the diagonal action, the two mixed blocks
\(U_p\otimes V_q\) and \(V_p\otimes U_q\) have no fixed vectors.
For the first block, cubing the action gives \(1\otimes Q\); its fixed
space lies in \(U_p\otimes\langle w_3\rangle\). On that space the
original action is \(P\otimes1\), which has no fixed vectors.
The argument for the other block is identical with the coordinates
interchanged.

On \(U_p\otimes U_q\), identify a tensor with its coefficient matrix
\(M\) in the \(w_0,w_1\) bases. Invariance is the equation
\[
 PMP^{\mathsf T}=M.
\]
Solving its four entries over \(k\) gives exactly
\[
 M=\begin{pmatrix}x&x+z\\z&x\end{pmatrix},\qquad x,z\in k.
\]
The diagonal invariant kernel therefore has dimension two. A basis is
\[
 \begin{aligned}
 t&=w_0\otimes w_1+w_1\otimes w_0,\\
 t'&=w_0\otimes w_0+w_0\otimes w_1+w_1\otimes w_1.
 \end{aligned}
\]
In particular \(t\ne0\) is fixed diagonally but by neither independent
coordinate generator. For example,
\[
 \begin{aligned}
 (S\otimes1)t&=w_0\otimes w_1+w_1\otimes w_1+w_0\otimes w_0,\\
 (1\otimes S)t&=w_0\otimes w_0+w_1\otimes w_0+w_1\otimes w_1,
 \end{aligned}
\]
and both differ from \(t\).

\paragraph{4. A nonzero relative mixed central class.}
Let \(\pi:C_*\to k^2\) take the parity of the first two coordinates,
and define
\[
 b(u,v)=u_0v_1+u_1v_0\qquad(u,v\in k^2).
\]
This is the bilinear form represented by \(t\). It is invariant under
the simultaneous coordinate action, by the calculation above, and
\(\pi(D_*)=0\). On the actual finite product define
\begin{equation}
 f\bigl((x_p,x_q),(y_p,y_q)\bigr)
       =b\bigl(\pi(x_p),\pi(y_q)\bigr).
 \label{eq:cm-independent-example-cocycle}
\end{equation}
The function is normalized and bilinear in its two arguments. Thus
\[
 f(x,y)+f(x+y,z)=f(y,z)+f(x,y+z),
\]
so it is a two-cocycle. Its restriction to the arithmetic pair is zero,
and its restrictions to each individual coordinate group are zero.
Its diagonal invariance makes it an invariant relative class.

Take \(e=(1,0,0,0)\in C_p\) and
\(e'=(0,1,0,0)\in C_q\), and set \(x=(e,0)\), \(y=(0,e')\).
Then
\[
 f(x,y)=1,\qquad f(y,x)=0.
\]
The central extension defined by \(f\) therefore has mixed commutator
one between these coordinate lifts. Every coboundary on an abelian base
is symmetric in its two arguments, so no coboundary can have these two
values. The relative class is nonzero. These are actual elements of
\(C_p\times C_q\); factoring the formula through the parity quotient
does not remove its nonzero commutator on the original finite group.

The diagonal example consequently has zero individual and arithmetic
restrictions but a nonzero invariant mixed class. It is a failure of the
conclusion when the independent coordinate actions are omitted. The
arithmetic theorem supplies precisely those independent actions, and
makes no assertion that the finite pairs in this example are its CM
scalar images.
\end{proof}
\space
\section{Detection by actual finite images}\label{sec:finite-image-detection}
\providecommand{\cts}{\mathrm{cts}}
\providecommand{\Hom}{\operatorname{Hom}}

A continuous character with finite target factors through an actual finite
quotient of its domain. The following criterion records the exact relative
quotient at every such stage, including its transition maps. It applies to
an arbitrary profinite pair; the arithmetic examples do not impose an extra
hypothesis on it.

\begin{proposition}[Detection by actual finite images]
\label{prop-aq-finite-image-detection}
Let $\mathscr G$ be a profinite group, $\mathscr H$ a closed subgroup,
and $\ell$ a prime. For every open normal subgroup $U$ put
\[
 Q_U=\mathscr G/U,\qquad H_U=\mathscr H U/U,\qquad
 V_U=Q_U/\langle H_U,[Q_U,Q_U],q^\ell:q\in Q_U\rangle.
\]
Then $V_U$ is a finite $\F_\ell$-vector space, and inflation gives
\[
 \Hom_{\cts}(\mathscr G,\F_\ell)_{\mathscr H=0}
   =\underset{U}{\operatorname{colim}}\,
       \Hom(V_U,\F_\ell).
\]
This character space vanishes exactly when every $V_U$ is trivial.
\end{proposition}

\sourcecredit{The exact statement is
\cite[Proposition~36.1]{C5AArithmeticQuotient2026}.
The proof uses the defining finite quotients of a profinite group and
finite-dimensional vector-space duality. Every quotient and transition is
constructed below.}

\paragraph{Proof outline.}
The denominator gives the universal relative elementary quotient at each
finite stage. Its dual embeds by inflation. Open character kernels exhaust
the continuous character space, and passage to the intersection of two open
normal subgroups identifies any two representatives of the same character.

\begin{proof}\label{prop:finite-image-detection-proof}\leavevmode\par
\paragraph{1. The finite relative elementary quotient.}
Since \(U\) is open and \(\mathscr G\) is compact,
\(Q_U\) is finite.
The group \(H_U\) is the image of \(\mathscr H\);
it is a subgroup even when \(\mathscr H\) is not normal.

Write
\[
 N_U=\langle H_U,[Q_U,Q_U],q^\ell:q\in Q_U\rangle.
\]
The subgroup \(N_U\) contains \([Q_U,Q_U]\), so it is normal:
under the abelianization map it is the inverse image
of a subgroup of the abelian group \(Q_U/[Q_U,Q_U]\).
Thus the indicated quotient \(V_U=Q_U/N_U\) is a group.
It is finite, abelian, and annihilated by \(\ell\).
Writing its law additively, repeated addition defines the
canonical scalar action of \(\mathbb Z/\ell\mathbb Z=\mathbb F_\ell\).
It is therefore a finite vector space, including the zero space.

Every homomorphism \(\psi:Q_U\to\mathbb F_\ell\)
zero on \(H_U\) kills \(N_U\):
its abelian target kills commutators and its exponent
\(\ell\) kills every \(q^\ell\).
Conversely every homomorphism \(V_U\to\mathbb F_\ell\)
pulls back to such a \(\psi\).
Hence the quotient map induces a natural isomorphism
\begin{equation}
 \operatorname{Hom}(V_U,\mathbb F_\ell)
 \simeq
 \{\psi\in\operatorname{Hom}(Q_U,\mathbb F_\ell):\psi(H_U)=0\}.
 \label{eq:c6-finite-relative-quotient}
\end{equation}
Homomorphisms between these elementary abelian groups
are automatically \(\mathbb F_\ell\)-linear.
Every map on a finite group is continuous for its discrete topology.

\paragraph{2. The directed transition maps.}
Order the open normal subgroups by reverse inclusion:
\(U'\subseteq U\) gives the finite quotient homomorphism
\[
 \pi_{U',U}:Q_{U'}\twoheadrightarrow Q_U.
\]
It sends \(H_{U'}\) onto \(H_U\), sends the commutator
subgroup onto the commutator subgroup, and sends the
set of \(\ell\)-th powers onto the set of \(\ell\)-th powers.
For the latter two assertions, lift arbitrary elements
through the surjection and take their commutator or power.
Consequently \(\pi_{U',U}(N_{U'})=N_U\), and it induces
a surjective linear map
\[
 \overline\pi_{U',U}:V_{U'}\twoheadrightarrow V_U.
\]
Precomposition therefore gives an injective transition map
\[
 \overline\pi_{U',U}^{\,*}:
 \operatorname{Hom}(V_U,\mathbb F_\ell)
 \hookrightarrow\operatorname{Hom}(V_{U'},\mathbb F_\ell).
\]
These maps compose as required.
The indexing set is directed, since \(U_1\cap U_2\)
is an open normal subgroup contained in both.

Inflation along the continuous surjection
\(\mathscr G\twoheadrightarrow V_U\) defines an injection
\[
 \iota_U:\operatorname{Hom}(V_U,\mathbb F_\ell)
 \hookrightarrow
 \operatorname{Hom}_{\rm cts}(\mathscr G,\mathbb F_\ell)_{\mathscr H=0}.
\]
It is compatible with every transition map.
Its image consists precisely of the relative characters
whose kernels contain \(U\), by
\eqref{eq:c6-finite-relative-quotient}.

\paragraph{3. Every continuous relative character occurs.}
Let
\(\chi:\mathscr G\to\mathbb F_\ell\)
be continuous and zero on \(\mathscr H\), where
\(\mathbb F_\ell\) carries the discrete topology.
The kernel \(U_\chi=\chi^{-1}(0)\) is open and normal.
The map \(\chi\) factors through \(Q_{U_\chi}\), and its
factor is zero on \(H_{U_\chi}\).
By \eqref{eq:c6-finite-relative-quotient}, it factors
uniquely through \(V_{U_\chi}\).
Thus every character lies in an inflation image.

These inflation images form a directed union.
More explicitly, if characters represented at \(U_1\)
and \(U_2\) inflate to the same character of \(\mathscr G\),
pass to \(W=U_1\cap U_2\).
Their pulled-back homomorphisms on \(V_W\) agree,
because \(\mathscr G\twoheadrightarrow V_W\) is surjective.
Thus they represent the same element of the direct limit.
This proves injectivity as well as surjectivity of
the map from the stated colimit to the character space.
All maps are linear, so it is the claimed canonical
identification of vector spaces.
No countability, finite generation, or cofinal sequence
of open normal subgroups is assumed.

\paragraph{4. The vanishing criterion.}
If every \(V_U\) is zero, every finite-stage dual is zero,
so the colimit and the continuous relative character space vanish.

Conversely, suppose \(V_U\ne0\) for some \(U\).
Choose a nonzero vector \(v\in V_U\), extend \(v\)
to a basis of this finite-dimensional vector space,
and define a linear functional taking \(v\) to \(1\)
and the other basis vectors to zero.
This is a nonzero element of
\(\operatorname{Hom}(V_U,\mathbb F_\ell)\).
Its inflation remains nonzero, since
\(\mathscr G\twoheadrightarrow V_U\) is surjective.
It is a continuous character zero on \(\mathscr H\).
Thus vanishing of the global relative character space
forces every \(V_U\) to be trivial, proving the converse.
\end{proof}

The criterion retains every prime, including two, and requires neither
normality nor finite index of the closed subgroup. It includes the trivial
group and full-subgroup cases. A separately presented finite group contributes
to this criterion only after a quotient homomorphism from the actual
profinite group and its actual subgroup image have been established.
\space
\chapter{Finite braid quotients and GT-shadows}
\label{ch:finite-braid-shadows}
\section{An explicit coefficient over the unramified ring modulo four}
\label{sec:finite-formal-identities}

Throughout this section \(u,v,w\) belong to
\(\mathbb F_{163}\), with its additive law, and
\[
 \mathcal O_4=(\mathbb Z/4\mathbb Z)[Z]/(1+Z+\cdots+Z^{162}),
 \qquad \zeta=Z,\qquad k=\mathcal O_4/2\mathcal O_4.
\]
The symbol \(k\) in this section denotes the residue field
of degree \(162\), rather than the two-element coefficient
field in the preceding relative cohomology statements.
Let \(s\) be the ring automorphism \(s(\zeta)=\zeta^2\).
Choose \(\xi\in\mathbb F_8\subset k\) with
\(\xi^3+\xi+1=0\).
The expression \(2x\), for \(x\in k\), means twice any lift
to \(\mathcal O_4\); its exact well-definedness is proved below.

The original functions are
\begin{equation}
 \begin{aligned}
 c_0(0)&=0,&
 c_0(2^j)&=\xi^{2^j}\quad(j\in\mathbb Z/162\mathbb Z),\\
 \gamma_0(u)&=1+2c_0(u),&
 \beta(u,v)&=c_0(u)+c_0(v)+c_0(u+v),\\
 b(u,v)&=1+2\beta(u,v).&&
 \end{aligned}
 \label{eq-aq-finite-formal-data}
\end{equation}
For \(uv\ne0\) put
\begin{equation}
 a(u,v)=
 \frac{2\beta(u,v)}{(\zeta^u-1)(\zeta^v-1)}
 \in2\mathcal O_4,\qquad a(u,0)=a(0,v)=0.
 \label{eq-aq-finite-a-coefficient}
\end{equation}
Exponentiation of \(\zeta\) uses the residue class in
\(\mathbb Z/163\mathbb Z\).

\begin{proposition}[Formal coefficient identities modulo four]
\label{prop-aq-finite-formal-identities}
The functions in \eqref{eq-aq-finite-formal-data} satisfy
\[
 \gamma_0(0)=1,\qquad
 \gamma_0(2u)=s\gamma_0(u),\qquad
 \gamma_0(-u)=\gamma_0(u)^{-1},
\]
\[
 b(u,v)=\frac{\gamma_0(u)\gamma_0(v)}{\gamma_0(u+v)}
       =1+(\zeta^u-1)(\zeta^v-1)a(u,v).
\]
They are Frobenius equivariant, with
$a(2u,2v)=s(a(u,v))$, and
\[
 \begin{gathered}
 b(u,0)=b(0,v)=1,\qquad b(u,v)=b(v,u),\\
 b(-u,-v)=b(u,v)^{-1},\\
 b(u,v)b(u+v,w)=b(v,w)b(u,v+w).
 \end{gathered}
\]
The coefficient $a$ is symmetric and satisfies
\begin{equation}
 a(u,v)+\zeta^{-v}a(-u-v,u)
            +\zeta^{-u-v}a(v,-u-v)=0.
\label{eq-aq-finite-three-cycle-coefficient}
\end{equation}
Moreover,
\begin{equation}
 \begin{split}
 b(1,1)&=1+2\xi^2
       =\frac{s(1+2\xi^4)}{1+2\xi^4},\\
 (1+2\xi^4)s^{81}(1+2\xi^4)&=1,\\
 \sum_{j=0}^{26}s^{3j}\bigl((b(1,1)-1)/2\bigr)&=\xi^2\ne0.
 \end{split}
\label{eq-aq-finite-formal-trace}
\end{equation}
\end{proposition}

\sourcecredit{The exact coefficient definitions and proposition are
\cite[Proposition~36.2]{C5AArithmeticQuotient2026}.
The following algebraic proof gives the ring and residue conventions,
verifies the order-of-two certificate, and proves every identity at its
stated modulus.}

\paragraph{Proof outline.}
Multiplication in the square-zero principal ideal turns unit multiplication
into addition of residue coefficients. The even Frobenius-equivariant
function then gives the coboundary and cocycle identities. Clearing three
unit denominators proves the three-cycle identity, and the final calculation
uses the trace from the fixed field of degree eighty-one.

\begin{proof}\label{prop:finite-formal-identities-proof}\leavevmode\par
\paragraph{1. The ring, Frobenius, and division notation.}
Here is an exact repeated-squaring certificate for the
finite-field assertion in the definitions:
\[
 \begin{array}{c|rrrr}
 n&8&16&32&64\\ \hline
 2^n\bmod163&93&10&100&57.
 \end{array}
\]
Indeed \(256=163+93\),
\(93^2=53\cdot163+10\),
\(10^2=100\), and
\(100^2=61\cdot163+57\).
It follows that
\[
 2^{81}\equiv57\cdot10\cdot2\equiv-1\pmod{163},
\]
where \(1140=6\cdot163+162\), and
\[
 2^{54}\equiv100\cdot10\cdot16\cdot4
            \equiv22\cdot16\cdot4
            \equiv26\cdot4=104\not\equiv1\pmod{163}.
\]
The order of \(2\) divides \(162\), since the first equality
gives \(2^{162}=1\).
Every proper divisor of \(162=2\cdot3^4\) divides either
\(81\) or \(54\), so the displayed inequalities prove
that the order is exactly \(162\).

For a nonidentity \(163\)-rd root in an algebraic closure
of \(\mathbb F_2\), the Frobenius orbit length is therefore
\(162\): it is the least positive \(d\) such that
\(2^d\equiv1\pmod{163}\).
Thus \(1+Z+\cdots+Z^{162}\) is irreducible modulo two,
and \(k\) is \(\mathbb F_{2^{162}}\).
Its nonidentity \(163\)-rd root \(\bar\zeta\) has order \(163\).
The monic presentation makes \(\mathcal O_4\) free of rank
\(162\) over \(\mathbb Z/4\mathbb Z\).
In particular the map
\[
 k\longrightarrow2\mathcal O_4,\qquad
 x\longmapsto2\widetilde x
\]
is an additive isomorphism: changing a lift changes its
double by zero, and coefficientwise freeness proves injectivity.
The ideal \(2\mathcal O_4\) has square zero.

In the ring, \(\zeta^{163}=1\).
Multiplication by \(2\) permutes the residues modulo \(163\),
so \(\sum_{j=0}^{162}\zeta^{2j}=0\).
Consequently \(\zeta\mapsto\zeta^2\) gives a ring endomorphism;
the inverse residue \(82\) gives its inverse.
Its reduction is the Frobenius \(x\mapsto x^2\) on \(k\),
and hence
\begin{equation}
                         s(2x)=2x^2\quad(x\in k).
 \label{eq:c6-formal-double-frobenius}
\end{equation}
Also \(s^{81}(\zeta)=\zeta^{-1}\).

Every \(\zeta^u-1\) for \(u\ne0\) is a unit.
Its reduction is nonzero in the residue field.
To see the unit assertion directly, lift an inverse of
that reduction: their product has the form \(1+2t\),
whose inverse is \(1-2t\).
Thus the denominators in the definition of \(a\) are units,
and \(a(u,v)\) really belongs to \(2\mathcal O_4\).

For any \(x,y\in k\),
\begin{equation}
 (1+2x)(1+2y)=1+2(x+y),\qquad
 (1+2x)^{-1}=1+2x.
 \label{eq:c6-formal-principal-unit-law}
\end{equation}
Whenever \((b-1)/2\) is used below, it means the
inverse of the displayed additive isomorphism
\(k\to2\mathcal O_4\).
It is not division by a unit inside \(\mathcal O_4\).

\paragraph{2. The function \(c_0\) and its symmetries.}
Since \(3\mid162\), the field \(k\) contains \(\mathbb F_8\).
The polynomial \(X^3+X+1\) has no root in \(\mathbb F_2\),
so it is irreducible there and has its roots in that subfield.
Its chosen root \(\xi\) is nonzero.
The Frobenius orbit of \(\xi\) has period three.

The powers \(2^j\) run through all nonzero elements
of \(\mathbb F_{163}\), with period \(162\).
The value \(\xi^{2^j}\) also has period \(162\),
because its period divides three.
Thus \(c_0\) is well-defined on the full stated domain.
It satisfies
\[
 c_0(2u)=c_0(u)^2,\qquad c_0(-u)=c_0(u)
                         \quad(u\in\mathbb F_{163}).
\]
For nonzero \(u=2^j\), the first equality shifts \(j\) by one.
For the second, \(-1=2^{81}\) shifts \(j\) by \(81\),
which is divisible by three.
At \(u=0\) both equalities hold directly.

Equations \eqref{eq:c6-formal-double-frobenius}
and \eqref{eq:c6-formal-principal-unit-law} now give
\[
 \gamma_0(0)=1,\qquad
 \gamma_0(2u)=s\gamma_0(u),\qquad
 \gamma_0(-u)=\gamma_0(u)=\gamma_0(u)^{-1}.
\]

\paragraph{3. Every identity for \(b\), and Frobenius for \(a\).}
The definition of \(\beta\), the preceding symmetries,
and characteristic two give
\[
 \begin{gathered}
 \beta(u,0)=\beta(0,v)=0,\qquad
 \beta(u,v)=\beta(v,u),\\
 \beta(-u,-v)=\beta(u,v),\qquad
 \beta(2u,2v)=\beta(u,v)^2.
 \end{gathered}
\]
Using the principal-unit law,
\[
 \frac{\gamma_0(u)\gamma_0(v)}{\gamma_0(u+v)}
 =1+2\bigl(c_0(u)+c_0(v)+c_0(u+v)\bigr)=b(u,v).
\]
This formula holds also when any of its arguments is zero.
It gives
\[
 b(u,0)=b(0,v)=1,\quad b(u,v)=b(v,u),\quad
 b(-u,-v)=b(u,v)=b(u,v)^{-1}.
\]
The same quotient formula proves the full cocycle identity:
both \(b(u,v)b(u+v,w)\) and \(b(v,w)b(u,v+w)\) equal
\[
 \frac{\gamma_0(u)\gamma_0(v)\gamma_0(w)}
      {\gamma_0(u+v+w)}.
\]
No denominator here vanishes, since every \(\gamma_0\)
is a principal unit.

The same equality may be checked on the residue coefficients directly:
\[
\begin{aligned}
\beta(u,v)+\beta(u+v,w)
 &=c_0(u)+c_0(v)+c_0(w)+c_0(u+v+w),\\
\beta(v,w)+\beta(u,v+w)
 &=c_0(u)+c_0(v)+c_0(w)+c_0(u+v+w).
\end{aligned}
\]
The two repeated intermediate values cancel in characteristic two.
The principal-unit multiplication law transports this common residue
coefficient to the two products. This verification also includes every
zero-argument case.

Frobenius equivariance of \(b\) follows from that of \(\beta\).

If \(uv\ne0\), the definition of \(a\) gives
\[
 b(u,v)=1+(\zeta^u-1)(\zeta^v-1)a(u,v).
\]
If either argument is zero, the right side is \(1\),
as is the left side, so the equality holds everywhere.
Symmetry of \(\beta\) and of the denominator gives
\(a(u,v)=a(v,u)\), including the defined zero values.
For nonzero \(u,v\), applying \(s\) to its defining fraction
and using \(s(2\beta)=2\beta^2\) yields
\[
 s(a(u,v))
 =\frac{2\beta(2u,2v)}
        {(\zeta^{2u}-1)(\zeta^{2v}-1)}
 =a(2u,2v).
\]
If \(uv=0\), both sides are zero.
This proves every stated Frobenius equivariance.

\paragraph{4. The three-cycle identity, including degeneracies.}
First note that
\[
                        \beta(u,-u)=0,\qquad a(u,-u)=0
                                  \quad(u\in\mathbb F_{163}).
\]
The first follows from \(c_0(-u)=c_0(u)\) and \(c_0(0)=0\);
the second follows from its fraction when \(u\ne0\)
and from the definition at \(u=0\).

Put \(w=-u-v\).
If any of \(u,v,w\) is zero, each term of
\eqref{eq-aq-finite-three-cycle-coefficient} has either a
zero argument or two opposite arguments.
Every term is therefore zero, without dividing by
a nonunit or using an undefined fraction.

Suppose now that \(u,v,w\) are all nonzero.
Evenness of \(c_0\) shows that the three numerators agree:
\[
 \beta(u,v)=\beta(w,u)=\beta(v,w)
                    =c_0(u)+c_0(v)+c_0(w).
\]
Write \(A=\zeta^u-1\), \(B=\zeta^v-1\), \(C=\zeta^w-1\),
all units, and \(N=2\beta(u,v)\).
The left side of the three-cycle identity is
\[
 \frac{N}{AB}+\zeta^{-v}\frac{N}{CA}
                       +\zeta^w\frac{N}{BC}
 =\frac{N}{ABC}\bigl(C+\zeta^{-v}B+\zeta^w A\bigr).
\]
The parenthesis is exactly zero in \(\mathcal O_4\):
\[
 (\zeta^w-1)+(1-\zeta^{-v})
                   +(\zeta^{w+u}-\zeta^w)=0,
 \qquad w+u=-v.
\]
This proves the coefficient identity with precisely
the original powers of \(\zeta\).

\paragraph{5. The displayed value, unit, norm, and trace.}
By definition \(c_0(1)=\xi\) and \(c_0(2)=\xi^2\).
Consequently
\[
 \beta(1,1)=\xi+\xi+\xi^2=\xi^2,\qquad
 b(1,1)=1+2\xi^2.
\]
The relation \(\xi^3=\xi+1\) gives
\[
                     \xi^4=\xi^2+\xi,\qquad \xi^8=\xi.
\]
Set \(\eta=1+2\xi^4\).
Then
\[
 \frac{s\eta}{\eta}
 =(1+2\xi^8)(1+2\xi^4)
 =1+2(\xi+\xi^4)=1+2\xi^2=b(1,1).
\]
The Frobenius \(s^{81}\) fixes \(\mathbb F_8\), since \(3\mid81\).
It therefore fixes \(2\xi^4\) and \(\eta\) exactly in the ring.
By the principal-unit law,
\[
                              \eta\,s^{81}\eta=\eta^2=1.
\]
Finally, with the specified meaning of division by two,
\[
                            (b(1,1)-1)/2=\xi^2\in k.
\]
Each \(s^{3j}\) fixes this element.
The printed sum has \(27\) terms, so in characteristic two
\[
 \sum_{j=0}^{26}s^{3j}\bigl((b(1,1)-1)/2\bigr)
                         =27\,\xi^2=\xi^2\ne0.
\]
This proves all clauses of the proposition.
\end{proof}

\subsection{The exact trace domain}

The coefficient \(\xi^2\) belongs to the subfield
\(k^{s^{81}}=\mathbb F_{2^{81}}\).
On that subfield the displayed \(27\)-term operator
is the trace to \(\mathbb F_8\).
It must not be replaced by the \(54\)-term trace
from the full field \(k=\mathbb F_{2^{162}}\) to
\(\mathbb F_8\); the latter would be zero on \(\xi^2\).

All identities have been proved in the stated ring modulo four
or in its residue field, with the original signs and powers.
They establish the formal functions and nonzero trace coefficient.
They do not alone produce a Grothendieck--Teichm\"uller element,
a quotient of the full profinite group, or an arithmetic
character. No lift of these identities to higher powers
of two is asserted.

\space
\section{The trace coordinate on the arithmetic CM quotient}
\label{sec:finite-trace-cm-isomorphism}

We work at \(p=163\), with the original integral objects
\[
 \begin{gathered}
 \mathcal O=\mathbb Z_2[\zeta_{163}],\qquad
 s(\zeta_{163})=\zeta_{163}^{\,2},\qquad c=s^{81},\\
 U=1+2\mathcal O,\qquad
 T=\{u\in U:u\,c(u)=1\},\qquad
 P=(s-1)T,\qquad Q=Q_{163}.
 \end{gathered}
\]
Here \((s-1)t=s(t)/t\), and integer polynomials in \(s\)
act multiplicatively on the compact abelian unit groups.
The finite ring and fields are
\[
 \begin{gathered}
 \mathcal O_4=\mathcal O/4\mathcal O
   =(\mathbb Z/4\mathbb Z)[Z]/(1+Z+\cdots+Z^{162}),\\
 k=\mathcal O/2\mathcal O=\mathbb F_{2^{162}},\qquad
 k_0=k^c=\mathbb F_{2^{81}},\qquad
 \mathbb F_8^0=\ker\!\left(
       \operatorname{Tr}_{\mathbb F_8/\mathbb F_2}\right).
 \end{gathered}
\]
The isomorphism with \(\mathcal O_4\) sends
\(\zeta_{163}\) to the original symbol \(\zeta=Z\).
On \(k\), the automorphism \(s\) is the absolute Frobenius.
In particular \(s^{81}\) restricts to the identity on \(k_0\),
and \(\mathbb F_8\) is a subfield of \(k_0\).

Choose the original element
\(\xi\in\mathbb F_8\) satisfying \(\xi^3+\xi+1=0\).
The finite functions needed below are exactly
\[
 \begin{gathered}
 c_0(0)=0,\qquad c_0(2^j)=\xi^{2^j}
                   \quad(j\in\mathbb Z/162\mathbb Z),\\
 \beta(u,v)=c_0(u)+c_0(v)+c_0(u+v),\qquad
 b(u,v)=1+2\beta(u,v)\in\mathcal O_4.
 \end{gathered}
\]
Here the arguments of \(c_0\) lie in \(\mathbb F_{163}\);
the symbol \(2a\) for \(a\in k\) means twice any lift to
\(\mathcal O_4\). It is independent of that lift.

\paragraph{The local and arithmetic inputs.}
The local calculation
Proposition~\ref{prop-aq-cm-three-local-cokernels} gives
\begin{equation}
 \gcd(\overline Q,X^{81}-1)=X^2+X+1,\qquad
 Q(1)=-1,\qquad [P:QP]=4.
 \label{eq:finite-trace-local-input}
\end{equation}
Its conclusions concern the actual compact group \(P\),
including its finite signs, and the canonical integral operator
\(Q\). They are not inferred here from a rational determinant
or from a computation in an unrelated finite vector space.
Theorem~\ref{thm-aq-cm-163-arithmetic-image} gives the actual
arithmetic scalar image \(QP\), for each of the arithmetic
groups occurring there, including its arbitrary other-prime
kernel restrictions. We use that theorem only to identify
the arithmetic subgroup on which the coordinate below vanishes.
The rest of the argument follows directly from the displayed
definitions and the exact local facts
\eqref{eq:finite-trace-local-input}.

\begin{proposition}[The exact conductor-163 trace quotient]
\label{prop-aq-finite-trace-cm-isomorphism}
The homomorphism
\begin{equation}
 \begin{gathered}\mathfrak d_{163}:P\longrightarrow\F_8^0,\\
 u\longmapsto
 \sum_{j=0}^{26}s^{3j}\bigl((u-1)/2\bmod2\mathcal O\bigr)
\end{gathered}
\label{eq-aq-finite-trace-map}
\end{equation}
has kernel $QP$ and induces an $s$-equivariant isomorphism
\[
                 P/QP\xrightarrow{\ \sim\ }\F_8^0.
\]
In particular it vanishes on the arithmetic scalar image computed
in Theorem~\ref{thm-aq-cm-163-arithmetic-image}.
The element $b(1,1)$ has a lift to $P$, and every such lift has
$\mathfrak d_{163}$-value $\xi^2$.
\end{proposition}

\sourcecredit{The exact proposition and the cyclic-basis proof are
\cite[Proposition~36.3]{C5AArithmeticQuotient2026}.
The local index and arithmetic-image inputs are proved, with their published inputs, in Propositions~\ref{prop-aq-cm-three-local-cokernels}
and Theorem~\ref{thm-aq-cm-163-arithmetic-image}. The classical norm-one
quotient construction is used only through the explicit unit calculation
below. No new arithmetic realization is assumed.}

\paragraph{Proof outline.}
First coefficients of norm-one units fill the fixed residue field by an
explicit exact unit quotient. Those of \(P\) form its absolute trace-zero
space. The twenty-seven-term trace is onto \(\mathbb F_8^0\), kills the
canonical \(Q\)-image, and has the same index. The final explicit unit
lifts the prescribed residue. A cyclic-basis projection proof follows.

\begin{proof}\label{prop:finite-trace-cm-isomorphism-proof}\leavevmode\par
\textbf{1. The first coefficient is an actual homomorphism.}
For \(u\in U\), define
\[
                 \theta(u)=(u-1)/2\bmod2\mathcal O.
\]
The division by two takes place in the torsion-free ring
\(\mathcal O\), before reduction. If
\(u=1+2x\) and \(v=1+2y\), then
\[
 uv=1+2(x+y)+4xy,\qquad
                       \theta(uv)=\theta(u)+\theta(v).
\]
Thus \(\theta:U\to(k,+)\) is a group homomorphism.
It is continuous, because it depends only on the residue
modulo \(4\mathcal O\). It also commutes with \(s\) and \(c\):
these integral automorphisms fix two and preserve both
ideals used in its definition.

If \(t\in T\), the exact norm equation gives
\[
       0=\theta(t\,c(t))=\theta(t)+c\theta(t).
\]
In characteristic two this says \(c\theta(t)=\theta(t)\).
Consequently
\begin{equation}
                          \theta(T)\subseteq k_0.
 \label{eq:finite-trace-theta-containment}
\end{equation}

\textbf{2. Every element of \(k_0\) has a norm-one lift.}
We prove the reverse inclusion in
\eqref{eq:finite-trace-theta-containment} by an explicit
construction in \(U\).
The field \(k\) contains \(\mathbb F_4\).
Choose \(\eta\in\mathbb F_4\) satisfying
\(\eta^2+\eta=1\). Since \(81\) is odd,
\[
                           c(\eta)=\eta^{2^{81}}=\eta^2.
\]
For any \(a\in k_0\), put \(z=\eta a\), choose a lift
\(\widetilde z\in\mathcal O\), and set
\[
       v=1+2\widetilde z,\qquad t=\frac{c(v)}{v}.
\]
Both \(v\) and \(c(v)\) are units congruent to one modulo two.
The element \(t\) therefore lies in \(U\), and
\[
               t\,c(t)=\frac{c(v)}v\frac{v}{c(v)}=1.
\]
Thus \(t\in T\). Its first coefficient is
\[
 \theta(t)=c(z)-z
           =(\eta^2+\eta)a=a.
\]
The minus sign becomes a plus sign only after reduction
to the field of characteristic two.
This proves
\begin{equation}
                             \theta(T)=k_0.
 \label{eq:finite-trace-theta-surjection}
\end{equation}
The construction uses an exact unit quotient, so it
requires neither convergence of a logarithm on \(1+2\mathcal O\)
nor an unproved lifting assertion.

\textbf{3. The first coefficients of \(P\) are the absolute
trace-zero elements.}
Equivariance and the definition of \(P\) give
\[
                   \theta(P)=(s-1)\theta(T)=(s-1)k_0.
\]
On \(k_0\), write
\[
              \operatorname{Tr}_0=\sum_{r=0}^{80}s^r
                    =\operatorname{Tr}_{k_0/\mathbb F_2}.
\]
Then
\[
                \operatorname{Tr}_0(s-1)=s^{81}-1=0.
\]
The kernel of \(s-1\) on \(k_0\) is exactly \(\mathbb F_2\):
the equation \(a^2=a\) has precisely the roots zero and one.
Hence \((s-1)k_0\) has dimension \(80\) over \(\mathbb F_2\).
The trace \(\operatorname{Tr}_0\) is onto, since
\(\operatorname{Tr}_0(1)=81\cdot1=1\).
Its kernel also has dimension \(80\), so
\begin{equation}
           \theta(P)=\ker(\operatorname{Tr}_0:k_0\to\mathbb F_2).
 \label{eq:finite-trace-trace-zero}
\end{equation}

\textbf{4. The displayed trace lands in the specified target
and is onto.}
Define the additive operator
\[
           \Delta=\sum_{j=0}^{26}s^{3j}:k_0\longrightarrow k_0.
\]
For \(a\in k_0\), telescoping gives
\[
                  (s^3-1)\Delta a=(s^{81}-1)a=0.
\]
The fixed field of \(s^3\) in \(k_0\) is \(\mathbb F_8\).
Thus \(\Delta a\in\mathbb F_8\); explicitly,
\(\Delta=\operatorname{Tr}_{k_0/\mathbb F_8}\).
The relevant extension degree is \(27\).
The product of the two trace operators is
\begin{equation}
        (1+s+s^2)\Delta
          =\sum_{r=0}^{80}s^r=\operatorname{Tr}_0.
 \label{eq:finite-trace-trace-transitivity}
\end{equation}
If \(u\in P\), equation
\eqref{eq:finite-trace-trace-zero} therefore implies
\[
 \operatorname{Tr}_{\mathbb F_8/\mathbb F_2}
           \bigl(\Delta\theta(u)\bigr)=0.
\]
This proves that the proposed homomorphism has codomain
\(\mathbb F_8^0\).

For surjectivity, take \(a\in\mathbb F_8^0\).
Inside \(k_0\), one has
\[
 \operatorname{Tr}_0(a)
       =27\,\operatorname{Tr}_{\mathbb F_8/\mathbb F_2}(a)=0.
\]
By \eqref{eq:finite-trace-trace-zero}, there is \(u\in P\)
with \(\theta(u)=a\). Since every \(s^{3j}\) fixes \(a\),
\[
                           \Delta a=27a=a.
\]
It follows that \(\mathfrak d_{163}(u)=a\).
The map is a continuous homomorphism as the composite
of \(\theta|_P\) with the additive map \(\Delta\).

\textbf{5. The canonical integral \(Q\)-image is in the kernel.}
Let \(\Phi_3(X)=X^2+X+1\).
By \eqref{eq:finite-trace-local-input},
\(\Phi_3\) divides \(\overline Q\) and
\(\overline Q(1)=1\).
Reducing \(\overline Q\) modulo
\[
                       X^3-1=(X-1)\Phi_3(X)
\]
therefore gives
\begin{equation}
              \overline Q(X)\equiv1+X+X^2\pmod{X^3-1}.
 \label{eq:finite-trace-q-reduction}
\end{equation}
Indeed, its remainder has degree less than three and
is divisible by the monic quadratic \(\Phi_3\), so it
is either zero or \(\Phi_3\); its value one at \(X=1\)
excludes zero.

For \(u\in P\), the integral polynomial action and
the homomorphism property of \(\theta\) imply
\[
                  \theta(Q(s)u)=\overline Q(s)\theta(u).
\]
This formula includes negative integer coefficients of \(Q\),
since inverses are taken in \(U\) before applying \(\theta\).
The operator \(\Delta\) commutes with \(\overline Q(s)\),
and \(s^3\) is the identity on its values in \(\mathbb F_8\).
Consequently
\[
 \begin{aligned}
 \mathfrak d_{163}(Q(s)u)
   &=\overline Q(s)\Delta\theta(u)\\
   &=(1+s+s^2)\Delta\theta(u)\\
   &=\operatorname{Tr}_0\theta(u)=0.
 \end{aligned}
\]
The second equality uses
\eqref{eq:finite-trace-q-reduction}, and the last
uses \eqref{eq:finite-trace-trace-zero}.
We have proved \(QP\subseteq\ker\mathfrak d_{163}\).

\textbf{6. Equality of kernels, topology and equivariance.}
The trace from \(\mathbb F_8\) to \(\mathbb F_2\) sends one
to \(3\cdot1=1\). It is a nonzero linear map on a
three-dimensional \(\mathbb F_2\)-space, so
\[
                              |\mathbb F_8^0|=2^2=4.
\]
Surjectivity of \(\mathfrak d_{163}\) now gives
\([P:\ker\mathfrak d_{163}]=4\).
The proved exact index \([P:QP]=4\), together with
the containment proved above, forces
\[
                              \ker\mathfrak d_{163}=QP.
\]

The group \(T\) is a closed subgroup of the compact group \(U\),
and \(P\) is the continuous image of \(T\) under \(s-1\);
thus \(P\) is compact. Its subgroup \(QP\) is compact as a
continuous image under the polynomial action, hence closed.
The induced continuous bijection from \(P/QP\) to the finite
discrete group \(\mathbb F_8^0\) is therefore a topological
isomorphism.
Both \(P\) and \(QP\) are stable under \(s\).
On the other side, Frobenius preserves the trace-zero
subspace of \(\mathbb F_8\).
Because \(\theta\) is equivariant and \(\Delta\) is a polynomial
in \(s\),
\[
                    \mathfrak d_{163}(s(u))
                             =s\bigl(\mathfrak d_{163}(u)\bigr).
\]
This proves the asserted \(s\)-equivariance of the quotient
isomorphism, with the original automorphism on each side.

\textbf{7. The actual arithmetic image.}
Theorem~\ref{thm-aq-cm-163-arithmetic-image} identifies the
arithmetic scalar image as \(Q_{163}P_{163}=QP\).
Since this is exactly the kernel just proved,
\(\mathfrak d_{163}\) vanishes on that arithmetic image.
The same conclusion holds for either arithmetic group
in that theorem and for every set of its other-prime
kernel restrictions, because that theorem identifies
each of those images with this same subgroup \(QP\).
No assertion about a lift from a finite shadow to an
arithmetic group is used here.

\textbf{8. The residue \(b(1,1)\), an explicit lift, and its value.}
The defining values of \(c_0\) are
\[
                          c_0(1)=\xi,\qquad c_0(2)=\xi^2.
\]
Therefore in characteristic two,
\[
 \beta(1,1)=\xi+\xi+\xi^2=\xi^2,\qquad
                         b(1,1)=1+2\xi^2\in\mathcal O_4.
\]
The equation for \(\xi\) gives
\[
                    \xi^3=\xi+1,\qquad
                    \xi^4=\xi^2+\xi,\qquad \xi^8=\xi.
\]
In particular
\[
 \operatorname{Tr}_{\mathbb F_8/\mathbb F_2}(\xi^2)
                    =\xi^2+\xi^4+\xi^8=0,
 \qquad
                    (s-1)\xi^4=\xi^8+\xi^4=\xi^2.
\]

For an explicit lift, use the same \(\eta\in\mathbb F_4\)
as in Step~2, choose any lift of
\(z=\eta\xi^4\) to \(\widetilde z\in\mathcal O\), and put
\[
 v=1+2\widetilde z,\qquad
 t=\frac{c(v)}v,\qquad
 u=\frac{s(t)}t.
\]
The exact norm computation already made shows \(t\in T\);
thus \(u\in P\). Since \(\xi^4\in\mathbb F_8\subset k_0\),
the same first-coefficient calculation gives
\[
                    \theta(t)=\xi^4,\qquad
                    \theta(u)=(s-1)\xi^4=\xi^2.
\]
Hence \(u\bmod4\mathcal O=1+2\xi^2=b(1,1)\),
which proves the required existence in \(P\).

Finally any lift \(u'\in P\) of this same element of
\(\mathcal O_4\) has \(\theta(u')=\xi^2\).
Every \(s^{3j}\) fixes \(\xi^2\), so
\[
                 \mathfrak d_{163}(u')
                     =\sum_{j=0}^{26}s^{3j}(\xi^2)
                     =27\xi^2=\xi^2.
\]
This proves the value for every lift and completes
all clauses.
\end{proof}

\subsection{The cyclic-basis and projection proof}

The original proof uses a cyclic basis for the fixed residue field and a
squarefree projection. We give that complete argument, together with its
relative-trace proof of the first-coefficient surjectivity
\cite[Proposition~36.3]{C5AArithmeticQuotient2026}.

\begin{proof}[Alternative proof of Proposition~\ref{prop-aq-finite-trace-cm-isomorphism}]
\label{prop:finite-trace-cm-isomorphism-cyclic-proof}\leavevmode\par
The homomorphism \(\theta(u)=(u-1)/2\bmod2\mathcal O\) commutes with
\(s,c\), and the norm equation gives \(\theta(T)\subseteq k_0\).
For any residue \(z\in k\), choose a lift \(v\in\mathcal O\).
The exact unit
\[
 t=\frac{1+2v}{1+2c(v)}
\]
belongs to \(T\) and satisfies \(\theta(t)=z+c(z)\).
The kernel of \(1+c:k\to k\) is the fixed field \(k_0\), and its image
lies in \(k_0\). The dimensions of \(k,k_0\) over \(\mathbb F_2\) are
\(162,81\). Thus the image has dimension \(81\) and is all of \(k_0\),
proving \(\theta(T)=k_0\).

Write \(\overline\zeta\) for the residue of \(\zeta_{163}\), and set
\[
 \beta_j=\overline\zeta^{\,2^j}+\overline\zeta^{-2^j},
 \qquad 0\leq j<81.
\]
Each \(\beta_j\) is fixed by \(c\). The unordered pairs
\(\{\pm2^j\}\) partition \(\mathbb F_{163}^{\times}\): the order of two
is \(162\) and its eighty-first power is \(-1\).
Suppose \(\sum_j a_j\beta_j=0\), with \(a_j\in\mathbb F_2\).
The corresponding polynomial in \(\overline\zeta\) has degree at most
\(162\), has zero constant coefficient, and vanishes at
\(\overline\zeta\). The minimal polynomial is the irreducible
\(\Phi_{163}(X)=1+X+\cdots+X^{162}\). Therefore the relation polynomial
is a scalar multiple of \(\Phi_{163}\). Comparing its constant coefficient
makes that scalar zero. Each nonzero exponent belongs to one pair, so all
\(a_j\) are zero. The eighty-one vectors are thus a basis of \(k_0\).

The operator \(s\) cyclically permutes this basis, including its last
vector, because \(2^{81}=-1\) and each pair is unordered. Consequently
\[
 k_0\simeq\mathbb F_2[X]/(X^{81}-1),\qquad X\text{ acts as }s.
\]
Each basis vector has absolute trace
\[
 \sum_{r=0}^{80}s^r\beta_j
   =\sum_{a=1}^{162}\overline\zeta^{\,a}=1.
\]
Thus absolute trace is exactly the augmentation of the coefficient vector
in this cyclic basis. Its kernel is \((s-1)k_0\), and equivariance gives
\[
 \theta(P)=(s-1)k_0
      =\ker\operatorname{Tr}_{k_0/\mathbb F_2}.
\]

Let \(\Pi=1+s^3+\cdots+s^{78}\). The derivative of
\(X^{81}-1\) over \(\mathbb F_2\) is \(X^{80}\), which is coprime to
that polynomial. The cyclic module therefore splits as the product of its
pairwise coprime irreducible factors. On the factor \(X^3-1\), the operator
\(\Pi\) is multiplication by \(27=1\). On every other irreducible factor,
\(s^3-1\) is invertible, while
\[
 (s^3-1)\Pi=s^{81}-1=0.
\]
Hence \(\Pi\) vanishes there. It is the projection onto
\(\ker(s^3-1)=\mathbb F_8\).

The augmentation-zero submodule excludes the \(X-1\) factor. Its image
under this projection is the remaining \(X^2+X+1\) factor, which is
\(\mathbb F_8^0\). More explicitly, on \(\mathbb F_8\) the absolute
trace from \(k_0\) equals \(27\operatorname{Tr}_{\mathbb F_8/\mathbb F_2}\),
so its augmentation-zero part is exactly the stated trace-zero plane.
Every vector of that plane already belongs to \(k_0\) and is fixed by
\(\Pi\); thus the restriction is onto.

The established local calculation gives
\[
 \gcd(\overline Q,X^{81}-1)=X^2+X+1,\qquad [P:QP]=4.
\]
On the \(X^2+X+1\) factor the operator \(\overline Q\) vanishes; on
every other nonconstant factor \(\Pi\) vanishes. The constant factor is
absent from \((s-1)k_0\). Therefore
\[
 \Pi\overline Q\bigl((s-1)k_0\bigr)=0.
\]
Since \(\theta(Q(s)u)=\overline Q(s)\theta(u)\), the homomorphism
\(\Pi\theta\) kills \(QP\) and maps \(P\) onto \(\mathbb F_8^0\).
Its target has four elements, and the index of \(QP\) is four. These
facts force the kernel to be exactly \(QP\). The subgroup is closed as a
compact image of \(P\), and the induced continuous bijection of compact
quotients is a topological isomorphism. The operators commute with \(s\),
so it has the stated equivariance. The actual arithmetic image is \(QP\)
by Theorem~\ref{thm-aq-cm-163-arithmetic-image}, proving its vanishing.

Finally choose \(v\in T\) with \(\theta(v)=\xi^4\), using the proved
surjectivity. Then \(s(v)/v\in P\) has first coefficient
\[
 s(\xi^4)+\xi^4=\xi^8+\xi^4=\xi^2.
\]
It reduces to \(b(1,1)=1+2\xi^2\) modulo four. Any other lift in \(P\)
has the same first coefficient, and hence the same trace value
\(\Pi(\xi^2)=27\xi^2=\xi^2\). This proves all remaining clauses.
\end{proof}
\space
\section{Affine representations separate the finite normal module}
\label{sec:finite-affine-separation}

Retain the ring
\[
 R=\mathcal O_4=(\mathbb Z/4\mathbb Z)[Z]/(1+Z+\cdots+Z^{162}),
 \qquad \zeta=Z.
\]
The constant ring \(\mathbb Z/4\mathbb Z\) embeds in \(R\),
because the monic presentation gives a free module with
basis \(1,\zeta,\ldots,\zeta^{161}\).
The element \(\zeta\) has order \(163\).
For \(j\not\equiv0\pmod{163}\), the element
\(\zeta^j-1\) is a unit: its reduction is nonzero
in the residue field \(\mathbb F_{2^{162}}\).
These exact ring properties were proved in
Proposition~\ref{prop-aq-finite-formal-identities}.
No trace or CM-image comparison is an input.

The affine target has multiplication
\[
 (x,z)(y,t)=(x+zy,zt)
 \qquad
 (x,y\in R,\ z,t\in\langle\zeta\rangle).
\]

\begin{lemma}[Finite affine separation]
\label{lem-aq-finite-affine-separation}
Let $E$ be a finite group with an abelian normal subgroup $M$
of exponent dividing four and quotient an elementary abelian
$163$-group $A$. Homomorphisms
$E\to(\mathcal O_4)_{\rm add}\rtimes\langle\zeta\rangle$
separate the elements of $M$.
\end{lemma}

\sourcecredit{The complete lemma and its two finite averaging steps are
\cite[Lemma~36.4]{C5AArithmeticQuotient2026}.
The classical coprime averaging method is used at the scope of
\citet[Chapter~II, Proposition~1.30 and Corollary~1.31, p.~70]{MilneCFT}.
The exact extension splitting, character extension and ring-valued
orthogonality needed here are all proved explicitly; no freeness or
field semisimplicity assertion is imported.}

\paragraph{Proof outline.}
A cocycle average splits the finite extension. A character to
\(\mathbb Z/4\mathbb Z\) detects any chosen nonzero element of the normal
module. Averaging that functional over the actual quotient characters
produces a detecting map of one affine weight, which combines with the
splitting to give the required group homomorphism.

\begin{proof}\label{lem:finite-affine-separation-proof}\leavevmode\par
Write the laws of \(M\) and \(A\) additively.
Conjugation induces a well-defined action of \(A\) on \(M\):
changing a lift of \(a\in A\) multiplies it by an element
of the abelian subgroup \(M\), which acts trivially on \(M\).
Let \(n=|A|\), an odd integer.
Choose an integer \(e\) such that \(en\equiv1\pmod4\).
Multiplication by \(n\) on \(M\) and on \(R_{\rm add}\)
is therefore invertible, with inverse multiplication by \(e\).

\paragraph{1. An explicit splitting of the extension.}
Choose a set-theoretic section \(\sigma:A\to E\)
with \(\sigma(0)=1\).
Define \(c:A\times A\to M\) by
\[
                    \sigma(a)\sigma(b)=c(a,b)\sigma(a+b).
\]
Associativity gives
\begin{equation}
 c(a,b)+c(a+b,t)=a\cdot c(b,t)+c(a,b+t).
 \label{eq:finite-affine-splitting-cocycle}
\end{equation}
Also \(c(0,b)=c(a,0)=0\).
Put
\[
                             T(a)=e\sum_{t\in A}c(a,t).
\]
Sum \eqref{eq:finite-affine-splitting-cocycle} over \(t\).
Translation by \(b\) permutes \(A\), so
\[
 n\,c(a,b)+\sum_t c(a+b,t)
             =a\cdot\sum_t c(b,t)+\sum_t c(a,t).
\]
Multiplying by \(e\) gives the exact identity in \(M\)
\[
                       c(a,b)=T(a)+a\cdot T(b)-T(a+b).
\]
Consequently
\[
                             \tau(a)=(-T(a))\sigma(a)
\]
is a homomorphic section of \(E\to A\):
\[
 \tau(a)\tau(b)
 =\bigl(-T(a)-a\cdot T(b)+c(a,b)\bigr)\sigma(a+b)
 =\tau(a+b).
\]
It is normalized because \(T(0)=0\).
Every element of \(E\) now has a unique form \(m\tau(a)\),
and its multiplication is
\begin{equation}
 (m\tau(a))(m'\tau(b))
                     =(m+a\cdot m')\tau(a+b).
 \label{eq:finite-affine-split-law}
\end{equation}
This proves the needed splitting even when the action
of \(A\) on \(M\) is nontrivial.

\paragraph{2. Characters to \(\mathbb Z/4\mathbb Z\) detect every element.}
Fix \(m_0\in M\setminus\{0\}\).
There exists an additive homomorphism
\[
 f:M\longrightarrow\mathbb Z/4\mathbb Z
                         \quad\text{with }f(m_0)\ne0.
\]
Here is a direct proof that also covers nonfree modules.
On the cyclic subgroup generated by \(m_0\), send
\(m_0\) to \(1\) if its order is four and to \(2\)
if its order is two.
This defines a homomorphism nonzero on \(m_0\).

Suppose a homomorphism has been defined on a subgroup
\(B\subsetneq M\), and choose \(x\notin B\).
Let \(d\) be the order of the coset \(x+B\).
Since \(M\) has exponent dividing four, \(d=2\) or \(4\).
If \(d=2\), the element \(f(2x)\) is killed by two,
so is even in \(\mathbb Z/4\mathbb Z\); choose \(y\)
such that \(2y=f(2x)\).
If \(d=4\), then \(4x=0\) and any \(y\) satisfies
\(4y=f(4x)=0\).
In either case define
\[
                         f'(b+jx)=f(b)+jy.
\]
This is well-defined: any relation \(b+jx=b'+j'x\)
has \(j-j'\) a multiple of \(d\), and the equality
\(dy=f(dx)\) gives the corresponding equality of values.
It is an additive extension of \(f\).
Repeating through the finite group extends the original
cyclic character to all of \(M\), preserving its
nonzero value at \(m_0\).
Regard this \(f\) as \(R\)-valued through the injective
constant inclusion \(\mathbb Z/4\mathbb Z\hookrightarrow R\).

\paragraph{3. Finite character orthogonality over the actual ring.}
Regard \(A\) as a finite-dimensional vector space over
\(\mathbb F_{163}\).
For every linear functional \(\lambda:A\to\mathbb F_{163}\),
put
\[
                             \chi_\lambda(a)=\zeta^{\lambda(a)}.
\]
Let \(\widehat A\) be this set of characters.
It has \(n=|A|\) elements, includes the trivial character,
and is closed under multiplication.
For each \(a\in A\),
\begin{equation}
 \sum_{\chi\in\widehat A}\chi(a)^{-1}
       =\begin{cases}n,&a=0,\\0,&a\ne0.\end{cases}
 \label{eq:finite-affine-character-orthogonality}
\end{equation}
For \(a=0\) this is immediate.
For \(a\ne0\), choose a linear functional nonzero at \(a\),
and write its character as \(\chi_0\).
Multiplication by \(\chi_0\) permutes \(\widehat A\).
The sum in \eqref{eq:finite-affine-character-orthogonality}
is consequently equal to itself times \(\chi_0(a)^{-1}\).
The difference \(1-\chi_0(a)^{-1}\) is a unit in \(R\),
so the sum is zero.
This is an identity in the ring modulo four;
no vector-space semisimplicity over a characteristic-zero
field is being used.

For \(\chi\in\widehat A\), define an additive map
\[
                F_\chi:M\to R,\qquad
                F_\chi(m)=e\sum_{a\in A}\chi(a)^{-1}f(a\cdot m).
\]
For \(b\in A\), change the summation variable from \(a\)
to \(a+b\). Since \(\chi(a+b)=\chi(a)\chi(b)\), this gives
\begin{equation}
                         F_\chi(b\cdot m)=\chi(b)F_\chi(m).
 \label{eq:finite-affine-equivariant-functional}
\end{equation}
By \eqref{eq:finite-affine-character-orthogonality},
\[
 \sum_{\chi\in\widehat A}F_\chi(m)
 =e\sum_{a\in A}
       \left(\sum_{\chi\in\widehat A}\chi(a)^{-1}\right)f(a\cdot m)
 =en\,f(m)=f(m).
\]
In particular this sum is nonzero at \(m_0\), so at least
one \(\chi\) satisfies \(F_\chi(m_0)\ne0\).
The trivial character is retained in this argument;
an \(A\)-fixed part of \(M\) need not be detected by
a nontrivial character.

\paragraph{4. The separating affine homomorphism.}
Choose such a \(\chi\) and define
\[
 \rho_\chi:E\longrightarrow R_{\rm add}\rtimes\langle\zeta\rangle,
 \qquad
 \rho_\chi(m\tau(a))=(F_\chi(m),\chi(a)).
\]
The decomposition is unique, so this is a well-defined map.
Equations \eqref{eq:finite-affine-split-law} and
\eqref{eq:finite-affine-equivariant-functional} give
\[
 \begin{split}
 \rho_\chi\bigl((m\tau(a))(m'\tau(b))\bigr)
  &=(F_\chi(m)+\chi(a)F_\chi(m'),\,\chi(a)\chi(b))\\
  &=\rho_\chi(m\tau(a))\,\rho_\chi(m'\tau(b)).
 \end{split}
\]
Thus it is a group homomorphism into exactly the target
in the statement.
On \(m_0\in M\) its value is
\((F_\chi(m_0),1)\ne(0,1)\).

Every nonzero element of \(M\) is detected in this way.
If \(m_1\ne m_2\), apply the construction to
\(m_1-m_2\); the resulting homomorphism has distinct
values at \(m_1,m_2\).
This proves separation of all elements of \(M\).
\end{proof}

\paragraph{The cyclic-decomposition formulation.}
The original proof obtains the detecting functional from a cyclic
decomposition of \(M\). The constructive extension step above also gives
that decomposition in the precise exponent-four case. If \(x\in M\)
has order four, extend the character \(x\mapsto1\) to \(h:M\to\mathbb Z/4\mathbb Z\).
The map \(1\mapsto x\) is a section of \(h\), and therefore
\[
 M=\langle x\rangle\oplus\ker h.
\]
Repeat on the smaller kernel whenever it contains an element of order four.
The remaining finite group has exponent two and is a finite-dimensional
\(\mathbb F_2\)-space; a basis decomposes it into two-cycles. Thus
\[
 M\simeq(\mathbb Z/4\mathbb Z)^r\oplus(\mathbb Z/2\mathbb Z)^s.
\]
For any nonzero element, choose a nonzero coordinate. A four-cycle
coordinate is detected by its projection to \(\mathbb Z/4\mathbb Z\).
A two-cycle coordinate is detected by its projection followed by
\(1\mapsto2\). These maps provide precisely the functional used in the
original argument, without a freeness assertion on \(M\). The splitting,
character-weighted averages and affine multiplication check then proceed
exactly as in the complete proof above.

The conclusion includes \(A=1\) and \(M=0\). It requires neither a
faithful action nor centrality of \(M\). It gives a separating family of
homomorphisms; it does not assert that a single affine representation is
injective on every possible normal module.
\space
\section{The exact pentagon in every finite affine image}
\label{sec:finite-affine-pentagon}

Write \(p=163\), \(R=\mathcal O_4\), \(k=R/2R\), and retain
the functions \(a(u,v)\) of Proposition~\ref{prop-aq-finite-formal-identities}.
Thus \(k=\mathbb F_{2^{162}}\), \(\zeta\) has order \(p\),
and \(2:k\to2R\) is the canonical additive isomorphism
defined by doubling any lift.
The coefficient \(a\) takes values in \(2R\), is symmetric,
vanishes when either argument is zero, and satisfies
\(s(a(u,v))=a(2u,2v)\).
All arguments \(u,v\) of \(a\) belong to \(\mathbb F_p\).

The exact original Fourier coefficients and ordinary word are
\begin{equation}
 \epsilon_{ij}=p^{-2}\sum_{u,v\in\mathbb F_p}
                  a(u,v)\zeta^{-iu-jv},\qquad 0\leq i,j<p,
 \label{eq-aq-finite-fourier-coefficients}
\end{equation}
\begin{equation}
 f(x,y)=\prod_{i=0}^{p-1}\prod_{j=0}^{p-1}
       \bigl(x^iy^j[x,y]y^{-j}x^{-i}\bigr)^{\epsilon_{ij}},
 \qquad [x,y]=xyx^{-1}y^{-1},
 \label{eq-aq-finite-canonical-word}
\end{equation}
with the displayed order and with each \(\epsilon_{ij}\)
represented by its integer value \(0\) or \(2\).
Their exact values and evaluation property are justified below.

Use the standard pure-braid generators
\[
 A_{ij}=\sigma_{j-1}\cdots\sigma_{i+1}\,
             \sigma_i^2\,
             \sigma_{i+1}^{-1}\cdots\sigma_{j-1}^{-1}.
\]
The pentagon under consideration is precisely
\begin{equation}
 \begin{split}
 &f(A_{23},A_{34})\,
  f(A_{12}A_{13},A_{24}A_{34})\,f(A_{12},A_{23})\\
 &\hspace{12mm}
   =f(A_{12},A_{23}A_{24})\,f(A_{13}A_{23},A_{34}).
 \end{split}
 \label{eq-aq-finite-pentagon-equation}
\end{equation}

\subsection*{The cited characteristic-variety input}

\begin{lemma}[Matei--Suciu; known human input]
\label{lem:matei-suciu-p4-characteristic}
Let \(K\) be a field and let \(V_d(P_4,K)\) denote the
Alexander characteristic varieties of the pure braid group.
The variety \(V_1(P_4,K)\) has five irreducible components,
each of dimension two, meeting pairwise only at the identity
character. Moreover,
\[
                              V_2(P_4,K)=\{1\}.
\]
\end{lemma}
\sourcecredit{This is the human result of
\citet[Example~9.1, p.~26 of the 2000 author version,
arXiv:math/0010046v1]{MateiSuciu2002}.
It applies to every field, including characteristic two.
The passage to rank-one cohomology uses their
Remark~5.4, p.~15, with the inverse-character convention
made explicit in the proof below.}

\begin{lemma}[Finite affine pentagon]
\label{lem-aq-finite-affine-pentagon}
In every homomorphism
$P_4\to(\mathcal O_4)_{\rm add}\rtimes\langle\zeta\rangle$,
the word $f$ satisfies \eqref{eq-aq-finite-pentagon-equation}.
\end{lemma}
\sourcecredit{The complete lemma and its affine rank-one reduction are
\cite[Lemma~36.5]{C5AArithmeticQuotient2026}.
The cited characteristic-variety result is
Lemma~\ref{lem:matei-suciu-p4-characteristic}.
The original presentation route uses
\citet[\S3, p.~52]{CohenSuciu1995}.
The linear-slice realization on that page omits a contractible diagonal factor: the full complement is \(\mathbb C\) times the essential slice, and the Burau presentation and the group map used here are unchanged.
The two full proofs retain the actual braid maps and
the exact translation calculation modulo four.}

\paragraph{Proof outline.}
The word's translation is an even coefficient times an affine
commutator. After its exact division by two, the pentagon becomes
a linear functional on rank-one cohomology over the residue field.
Five explicit free-group quotients account for every nonzero
cohomology space. Substitution in those quotients proves the
identity, and the doubling isomorphism returns it to the ring
modulo four.

\begin{proof}\label{lem:finite-affine-pentagon-proof}\leavevmode\par
\paragraph{1. The exact word in an affine group.}
Every \(\epsilon_{ij}\) lies in \(2R\).
Apply \(s\) to its definition and use the Frobenius
equivariance of \(a\); changing \((u,v)\) to \((2u,2v)\)
shows that \(s(\epsilon_{ij})=\epsilon_{ij}\).
Under \(2R\simeq k\), its coefficient is fixed by
Frobenius and hence belongs to \(\mathbb F_2\).
Thus \(\epsilon_{ij}\) is exactly \(0\) or \(2\) in \(R\),
as required for the specified ordinary integer word.

Put \(A(U,V)=\sum_{i,j}\epsilon_{ij}U^iV^j\).
Finite character orthogonality in \(R\) gives
\begin{equation}
                            A(\zeta^u,\zeta^v)=a(u,v).
 \label{eq-aq-finite-fourier-evaluation}
\end{equation}
Indeed the sum \(\sum_{i=0}^{p-1}\zeta^{ir}\) is \(p\)
when \(r=0\) and zero otherwise; in the latter case,
\(\zeta^r-1\) is a unit.
Expanding the two Fourier sums therefore leaves
\(p^{-2}p^2a(u,v)\).
The integer \(p\) is a unit in \(R\).

Write an affine element as \((X,U)\), with multiplication
\[
                         (X,U)(Y,V)=(X+UY,UV).
\]
A direct multiplication gives
\[
 [(X,U),(Y,V)]
                 =\bigl((1-V)X+(U-1)Y,1\bigr).
\]
Conjugation on translations by an affine element of
linear part \(U^iV^j\) multiplies the translation by
that scalar. All commutator images are translations
and commute with one another.
Consequently, for \(U=\zeta^u,V=\zeta^v\), evaluation
of the exact ordered word gives
\begin{equation}
 f\bigl((X,U),(Y,V)\bigr)
  =\bigl(a(u,v)((1-V)X+(U-1)Y),\,1\bigr).
 \label{eq:finite-affine-word-evaluation}
\end{equation}
No reordering is made in the ordinary free word;
commutativity is used only after mapping it to this target.
Its translation belongs to \(2R\).

Two consequences will be used:
\[
 f(g,1)=f(1,g)=f(g,g)=f(g,g^{-1})=1
\]
in any group for this commutator word, and
\begin{equation}
                              f(h,g)f(g,h)=1
 \label{eq:finite-affine-two-cycle}
\end{equation}
in every affine image.
For the second, interchange \(X,U\) and \(Y,V\) in
\eqref{eq:finite-affine-word-evaluation}.
Its bracket changes sign and its coefficient is unchanged
by symmetry of \(a\); the two translations cancel exactly in \(R\).

\paragraph{2. The modulo-four obstruction is a residue-field functional.}
Let \(\rho:P_4\to R_{\rm add}\rtimes\langle\zeta\rangle\)
be a homomorphism, written
\[
                       \rho(g)=(D(g),\chi(g)).
\]
Here \(\chi\) is a character and
\[
                       D(gh)=D(g)+\chi(g)D(h).
\]
Let \(\bar\chi:P_4\to k^\times\) and
\(d:P_4\to k\) be their reductions.
Thus \(d\) is a crossed homomorphism for the rank-one
module \(k_{\bar\chi}\).
Reduction identifies \(\langle\zeta\rangle\) with its
order-\(p\) image in \(k^\times\), so \(\bar\chi\)
determines \(\chi\) and all exponents \(u_g\in\mathbb F_p\).

Define \(\alpha(u,v)\in k\) by \(2\alpha(u,v)=a(u,v)\).
For any crossed homomorphism \(d\), put
\[
 Q_d(g,h)=\alpha(u_g,u_h)
        \bigl((1-\bar\chi(h))d(g)+(\bar\chi(g)-1)d(h)\bigr).
\]
This expression is linear in \(d\).
By \eqref{eq:finite-affine-word-evaluation}, the translation
of \(\rho(f(g,h))\) is exactly \(2Q_d(g,h)\), with
the canonical interpretation \(k\simeq2R\).

Let \(\mathcal P_\chi(d)\) be
\[
 \begin{split}
 &Q_d(A_{23},A_{34})
  +Q_d(A_{12}A_{13},A_{24}A_{34})
  +Q_d(A_{12},A_{23})\\
 &\qquad
  -Q_d(A_{12},A_{23}A_{24})
  -Q_d(A_{13}A_{23},A_{34}).
 \end{split}
\]
All five word values have linear part one.
The difference between the translations of the two
sides of the pentagon is therefore exactly
\(2\mathcal P_\chi(d)\).
Since \(k\to2R\) is injective, the desired pentagon
is equivalent to \(\mathcal P_\chi(d)=0\).

For a principal crossed homomorphism
\(d(g)=(\bar\chi(g)-1)t\), the bracket in every
\(Q_d(g,h)\) is zero.
Thus the linear functional \(\mathcal P_\chi\)
factors through \(H^1(P_4,k_{\bar\chi})\).
This argument concerns the translation divided by two.
It does not infer a modulo-four equality merely
from the reduction of the original word modulo two.

\paragraph{3. Five explicit free-group quotients of \(P_4\).}
Let \(F=\langle x,y\rangle\), and put
\[
                         b=x^{-1}y^{-1},\qquad
                         z=y^{-1}x^{-1}.
\]
There is a surjection \(q_0:P_3\to F\) with
\[
                  q_0(A_{12})=x,\quad q_0(A_{13})=b,
                  \quad q_0(A_{23})=y.
\]
The elementary geometry and the order convention can
be checked as follows. The configuration-space coordinates
\[
 (z_1,z_2,z_3)\longmapsto
 \left(z_1,\ z_3-z_1,\ \frac{z_2-z_1}{z_3-z_1}\right)
\]
give a homeomorphism
\[
 \operatorname{Conf}_3(\mathbb C)
 \simeq\mathbb C\times\mathbb C^\times
                 \times(\mathbb C\setminus\{0,1\}).
\]
Projection to the last factor kills the full twist.
The standard meridians \(A_{12},A_{23}\) give the
two free meridians about \(0,1\), respectively.
For \(S=\sigma_1,T=\sigma_2\), the standard pure
generators are \(A_{12}=S^2\), \(A_{13}=TS^2T^{-1}\),
and \(A_{23}=T^2\).
Their product is
\[
                       A_{12}A_{13}A_{23}=(ST)^3,
\]
the full twist, represented by rotating all three
points once. Its configuration ratio is constant.
Hence \(x\,q_0(A_{13})\,y=1\), giving exactly
\(q_0(A_{13})=x^{-1}y^{-1}\).
This also fixes the distinction between \(b\) and \(z\).

For each triple \(I\subset\{1,2,3,4\}\), forget the
remaining strand and then apply \(q_0\).
Standard pure generators with an omitted endpoint
become the identity; those on the retained triple
become the corresponding three-strand meridians.
These four surjections have the first four rows
of the table below.

A fifth surjection is obtained from the braid-group map
\[
 B_4\longrightarrow B_3,\qquad
       \sigma_1\longmapsto S,\quad
       \sigma_2\longmapsto T,\quad
       \sigma_3\longmapsto S.
\]
The two adjacent braid relations map to the relation
\(STS=TST\), and the distant commutation relation
maps to the commutation of \(S\) with itself.
The induced permutation map is the action of
\(\mathfrak S_4\) on the three pair partitions of
\(\{1,2,3,4\}\); hence the restriction sends \(P_4\)
to \(P_3\).
Compose it with \(q_0\) to obtain \(q_N:P_4\to F\).

Its values follow directly from the displayed Artin
generators. The braid relation gives
\[
                  TS^2T^{-1}=S^{-1}T^2S.
\]
Therefore the images of \(A_{14},A_{24}\) in \(P_3\)
are \(T^2\) and \(S^2A_{13}S^{-2}\), respectively.
After \(q_0\), these are \(y\) and
\(xbx^{-1}=y^{-1}x^{-1}=z\).
All six values, with the four forgetful maps, are
\[
 \begin{array}{c|cccccc}
   &A_{12}&A_{13}&A_{14}&A_{23}&A_{24}&A_{34}\\ \hline
 q_{123}&x&b&1&y&1&1\\
 q_{124}&x&1&b&1&y&1\\
 q_{134}&1&x&b&1&1&y\\
 q_{234}&1&1&1&x&b&y\\
 q_N&x&b&y&y&z&x
 \end{array}
\]
Every row is surjective, since \(x,y\) occur among its entries.

\paragraph{4. The verified human cohomology input and its exact coordinates.}
The primary calculation of Matei--Suciu gives, over
any field, five two-dimensional components of
\(V_1(P_4)\), with \(V_2(P_4)=\{1\}\).
Keep the inverse-character convention explicit:
the homology-to-cohomology comparison in their
Remark~5.4 gives
\[
 \dim_K H^1(P_4,K_t)=\dim_K H_1(P_4,K_{t^{-1}}).
\]
This dimension equality also follows by dualizing
the twisted chain complex over the field.
Thus, for nontrivial characters, the cohomology jump
locus \(\Sigma_d=\{t:\dim H^1(P_4,K_t)\geq d\}\)
is tested on \(V_d\) at \(t^{-1}\).
Inversion is an automorphism of the character torus
and fixes its identity.
Consequently \(\Sigma_1\) also has five
two-dimensional components, and
\(\Sigma_2\setminus\{1\}\) is empty.
No general inversion invariance of characteristic
varieties is assumed.
We identify the coordinates needed here using
the actual quotient maps, rather than attributing
unprinted coordinate equations to the source.

For a nontrivial character \(\theta:F\to K^\times\)
over a field \(K\), a crossed homomorphism on \(F\)
is freely determined by its two generator values.
The principal subspace has dimension one, since
\((\theta(x)-1,\theta(y)-1)\ne(0,0)\).
Thus
\[
                              \dim_KH^1(F,K_\theta)=1.
\]
Inflation along any of the five surjections \(q\)
is injective on \(H^1\): a principal inflated cocycle
is already principal on \(F\), by surjectivity of \(q\).
Therefore each nonidentity character on one of the
five pullback tori lies in \(\Sigma_1(P_4)\).

For \(q_I\), the corresponding torus has all edge
coordinates outside \(I\) equal to one, and the
three coordinates within \(I\) have product one.
For \(q_N\), the table gives exactly
\[
 t_{12}=t_{34},\qquad
 t_{13}=t_{24},\qquad
 t_{14}=t_{23},\qquad
 t_{12}t_{13}t_{23}=1.
\]
Each is a closed two-dimensional torus.
The four local tori are distinct, and the fifth
has points with all six coordinates different from
one, so is distinct from every local torus.
Over an algebraic closure, these five irreducible
two-dimensional subtori contained in \(\Sigma_1\)
must be exactly its five components.
This proves the precise coordinate description
from the verified primary count and the actual maps.
Each of these displayed tori is directly stable under
coordinatewise inversion: its support equations,
opposite-edge equalities, and product-one equation
are preserved. Only for these explicitly identified
\(P_4\) components can one therefore also identify
\(\Sigma_1\) with \(V_1\); no unrelated group's
inversion behavior is used.

For our field \(k\), the same description and dimensions
hold. Alternatively, passage to an algebraic closure
does not change the dimension of \(H^1\): \(P_4\)
is finitely presented by the finite Artin presentation
and its finite-index subgroup rewriting, so cocycles and coboundaries
are kernels and images of finite matrices, and
field extension preserves their ranks.
At each nonidentity point of a component the
dimension is exactly one, because that point
does not belong to \(\Sigma_2\), equivalently its
inverse does not belong to \(V_2\).

It follows that, when \(\bar\chi\ne1\),
either \(H^1(P_4,k_{\bar\chi})=0\), or
\(\bar\chi=\theta\circ q\) for one of the five
surjections and inflation gives an isomorphism
\[
                  H^1(F,k_\theta)\xrightarrow{\sim}
                              H^1(P_4,k_{\bar\chi}).
\]
The character \(\theta\) here has values in the
same order-\(p\) roots, since its values on \(x,y\)
are entries in the table for \(\bar\chi\).

\paragraph{5. The pentagon on all five free quotients.}
Consider a crossed homomorphism on \(F\) with
coefficient character \(\theta\).
Lift its two generator values arbitrarily from
\(k\) to \(R\), and lift the values of \(\theta\)
uniquely to \(\langle\zeta\rangle\).
Since \(F\) is free, these data define a homomorphism
\[
                         F\longrightarrow
                                  R_{\rm add}\rtimes\langle\zeta\rangle.
\]
Its reduction is the chosen crossed homomorphism.
After composition with \(q\), its linear character
is exactly \(\chi\), since two characters with values
in \(\langle\zeta\rangle\) and equal reductions agree.
Thus it suffices to check the exact pentagon on
the five quotient rows for arbitrary such affine
values of \(x,y\).

On each of the four forgetful rows, both sides
of the pentagon reduce to \(f(x,y)\).
This follows by direct substitution: every other
factor has an identity argument.
It holds for the ordinary word and does not
require any additional cohomology assertion.

On the fifth row, the first side is
\[
 f(y,x)\,f(xb,zx)\,f(x,y)
   =f(y,x)\,f(y^{-1},y^{-1})\,f(x,y)=1
\]
by \(xb=zx=y^{-1}\) and
\eqref{eq:finite-affine-two-cycle}.
The second side is
\[
 f(x,yz)\,f(by,x)
   =f(x,x^{-1})\,f(x^{-1},x)=1.
\]
The distinction \(b=x^{-1}y^{-1}\), \(z=y^{-1}x^{-1}\)
is used in these exact products.
This proves the pentagon in every lifted free-group
representation, so \(\mathcal P_\chi\) vanishes
on the inflated cohomology subspace for every row.

\paragraph{6. Every affine representation modulo four.}
If \(\bar\chi=1\), then \(\chi=1\).
The affine image is a translation group and is abelian,
so every evaluation of the commutator word \(f\) is one.
The pentagon holds.

If \(\bar\chi\ne1\) lies outside the five components,
the cohomology group is zero, and the functional
\(\mathcal P_\chi\), already zero on principal cocycles,
is identically zero.
If it lies on a component, paragraph 4 shows that
every cohomology class is inflated from the
corresponding free quotient.
Paragraph 5 proves that the same functional is
zero there, and hence on all of
\(H^1(P_4,k_{\bar\chi})\).

For the original arbitrary representation \(\rho\),
we therefore have \(\mathcal P_\chi(d)=0\).
Paragraph 2 identifies its exact modulo-four
pentagon difference with \(2\mathcal P_\chi(d)\),
which is zero in \(R\).
The two sides have linear part one, so equality
of their translations is the full group equality.
This proves the whole lemma.
\end{proof}

\subsection*{The presentation and folding route of the cited proof} The following proof uses the presentation basis of \cite[Lemma~36.5]{C5AArithmeticQuotient2026}.
Cohen--Suciu's presentation convention is \(u^v=v^{-1}uv\).

\begin{proof}[Proof by the Burau presentation]
\label{lem:finite-affine-pentagon-presentation-proof}\leavevmode\par
The presentation in \citet[\S3, p.~52]{CohenSuciu1995}
has, for each \(i<j<k\), the relations
\[
 A_{ik}A_{jk}A_{ij}
   =A_{ij}A_{ik}A_{jk}
   =A_{jk}A_{ij}A_{ik}.
\]
For \(P_4\), the other three relations are exactly
\begin{equation}
 [A_{12},A_{34}]=[A_{14},A_{23}]
   =[A_{24},A_{23}^{-1}A_{13}A_{23}]=1.
 \label{eq:finite-affine-burau-relations}
\end{equation}
The last conjugation direction is the one fixed by
\(u^v=v^{-1}uv\) on the cited page.

In the free group on \(X,Y\), put \(Z=(XY)^{-1}\) and define
\begin{equation}
 \begin{gathered}
 A_{12},A_{34}\longmapsto X,\qquad A_{13}\longmapsto Y,\\
 A_{14},A_{23}\longmapsto Z,\qquad
 A_{24}\longmapsto Z^{-1}YZ.
 \end{gathered}
 \label{eq-aq-finite-folding-map}
\end{equation}
For the triples \(123,124,134,234\), the products
\(A_{ij}A_{ik}A_{jk}\) have respective images
\[
 XYZ,\qquad XZ(Z^{-1}YZ),\qquad YZX,\qquad
 Z(Z^{-1}YZ)X.
\]
Every one is the identity, since \(XYZ=1\).
Every cyclic rotation is consequently also the identity,
so all triangle relations hold.
In the three commutators of
\eqref{eq:finite-affine-burau-relations}, the pairs of images are
\[
 (X,X),\qquad (Z,Z),\qquad
                    (Z^{-1}YZ,Z^{-1}YZ).
\]
Thus every remaining relation holds.
The images of \(A_{12},A_{13}\) are the two free generators,
so \eqref{eq-aq-finite-folding-map} is a surjection.

It is the same actual map as the Artin construction above,
in the exact free basis
\[
 X=x,\qquad Y=x^{-1}y^{-1}=b,\qquad
 Z=(XY)^{-1}=y.
\]
The inverse change of basis is \(x=X,\ y=(XY)^{-1}\), and
\[
                   Z^{-1}YZ=y^{-1}x^{-1}=z.
\]
In particular the conjugate at \(A_{24}\) is retained;
replacing it by the unconjugated image of \(A_{13}\)
would change the noncommutative map.

For an arbitrary affine homomorphism, the exact formula
\eqref{eq:finite-affine-word-evaluation} shows that the
translation of each word value depends only on the
translation coordinates modulo two, because \(a\in2R\).
The relevant quantity is that translation divided by two
under \(k\simeq2R\), as in the first proof.

If the character is trivial, all commutators are trivial.
If the residue cocycle is principal, conjugation of the
residue affine homomorphism makes its images pure dilations;
the commutator translations are zero and so are all exact
even-coefficient word translations in \(R\).
In the other cases, the component calculation of
Lemma~\ref{lem:matei-suciu-p4-characteristic},
with the inverse convention and coordinates proved above,
places the character on one of the five quotient tori.

For a triple torus use the corresponding forgetful map
\(P_4\to P_3\to F_2\). For the nonlocal torus use
\eqref{eq-aq-finite-folding-map}.
In either case pullback on \(H^1\) is injective, since
a pulled-back cocycle which is principal is already
principal on the surjective image.
Both nontrivial-character cohomology spaces have dimension one,
so this pullback is an isomorphism.
Moreover, the whole residue cocycle factors: if
\(d=q^*c+\delta t\), then the factored character gives
\(\delta t=q^*(\delta t)\), hence
\(d=q^*(c+\delta t)\).

Lift the two translations on the free generators to \(R\),
and lift their characters to the unique corresponding
order-\(163\) roots. Freeness gives an affine homomorphism
over \(R\). Its linear character agrees with the original
one, and the exact even-coefficient formula gives the same
word translations. Thus these free-group lifts compute
the divided translation obstruction for the original
representation, without a lifting claim for \(P_4\).

For each of the four forgetful maps, direct substitution
makes both sides of the pentagon equal to the same
factor on the retained triple.
For \eqref{eq-aq-finite-folding-map}, note that
\[
 A_{24}A_{34}\longmapsto Z^{-1}YZX=Z^{-1}=XY,
 \qquad
 A_{23}A_{24},\,A_{13}A_{23}\longmapsto YZ=X^{-1}.
\]
The pentagon therefore becomes
\[
 f(Z,X)f(XY,XY)f(X,Z)
                   =f(X,X^{-1})f(X^{-1},X).
\]
A commutator word is identity on a commuting pair,
so the middle left factor and both right factors are one.
The remaining two factors cancel by symmetry of \(a\)
and the exact affine commutator formula, namely
\(f(Z,X)f(X,Z)=1\).
The divided translation obstruction is therefore zero.
The isomorphism \(k\simeq2R\) gives the full modulo-four
group equality in every case.
\end{proof}

\paragraph{Coefficient scope.}
The two proofs use rank-one cohomology over the residue field
only for the translation divided by two.
Free-group representatives lift by choosing their generator
values, and the even coefficient preserves their exact
word values over \(R\).
The conclusion is an identity in every affine target
\(R_{\rm add}\rtimes\langle\zeta\rangle\);
the separate affine-separation lemma
\ref{lem-aq-finite-affine-separation} supplies its application
to the finite normal modules in the following construction.
\space
\section{The finite metabelian pentagon and its detector}
\label{sec:finite-metabelian-pentagon}

The Fourier coefficients define an ordinary commutator word with even
exponents. Its affine values satisfy the cycle equations and detect a
nonzero coefficient, while affine separation proves the complete relations
in the finite free-group and pure-braid quotients. The even exponents also
force the resulting substitution to be an involution.

\subsection{The coefficient ring and its identities}

Set \(p=163\) and retain
\[
 \mathcal O_4=(\mathbb Z/4\mathbb Z)[Z]/(1+Z+\cdots+Z^{162}),
 \qquad \zeta=Z,\qquad k=\mathcal O_4/2\mathcal O_4.
\]
Proposition~\ref{prop-aq-finite-formal-identities} supplies the following
facts, at exactly this modulus. The ring is free of rank \(162\) over
\(\mathbb Z/4\mathbb Z\); its residue field is
\(k=\mathbb F_{2^{162}}\); and \(s(\zeta)=\zeta^2\) reduces to Frobenius.
The map \(k\to2\mathcal O_4\) which doubles any lift is an additive
isomorphism. Its image has square zero. Every \(\zeta^u-1\), for
\(0\ne u\in\mathbb F_p\), is a unit. The order of \(2\) modulo \(p\)
is \(162\).

Choose \(\xi\in\mathbb F_8\subset k\) with \(\xi^3+\xi+1=0\), and set
\[
 \begin{gathered}
 c_0(0)=0,\qquad c_0(2^j)=\xi^{2^j}
                       \quad(j\in\mathbb Z/162\mathbb Z),\\
 \beta(u,v)=c_0(u)+c_0(v)+c_0(u+v),\\
 a(u,v)=\frac{2\beta(u,v)}{(\zeta^u-1)(\zeta^v-1)}
                 \quad(uv\ne0),\qquad a(u,0)=a(0,v)=0.
 \end{gathered}
\]
Here \(2\beta\) has the specified meaning under the additive
isomorphism; no division by two inside the ring is used.
All variables \(u,v\) in these functions belong to \(\mathbb F_p\).
The coefficient proposition proves
\begin{equation}
 \begin{gathered}
 a(u,v)\in2\mathcal O_4,\qquad a(v,u)=a(u,v),\qquad
 s(a(u,v))=a(2u,2v),\\
 a(u,v)+\zeta^{-v}a(-u-v,u)
                    +\zeta^{-u-v}a(v,-u-v)=0.
 \end{gathered}
 \label{eq:finite-metabelian-coefficient-input}
\end{equation}
The last identity includes all zero-argument cases.
We also retain \(\xi^8=\xi\), \(\xi\ne0\), and characteristic two in \(k\).
No assertion about a lift to modulus eight is used.

\subsection{The ordered ordinary word and the two finite quotients}

For \(0\leq i,j<p\), define
\begin{equation}
 \epsilon_{ij}=p^{-2}\sum_{u,v\in\mathbb F_p}
                     a(u,v)\zeta^{-iu-jv}.
 \label{eq:finite-metabelian-fourier-coefficients}
\end{equation}
The inverse of \(p^2\) exists in \(\mathcal O_4\), since \(p\) is odd.
Each coefficient belongs to \(2\mathcal O_4\). It is fixed by \(s\):
applying \(s\) to the sum and replacing \((2u,2v)\) by a new pair of
summation variables recovers the same sum, by
\eqref{eq:finite-metabelian-coefficient-input}.
If \(2v\in2\mathcal O_4\) is fixed by \(s\), the doubling isomorphism
shows that \(v^2=v\) in the field \(k\), so \(v\in\mathbb F_2\).
Consequently every \(\epsilon_{ij}\) is exactly \(0\) or \(2\).
Use these integer representatives below.

Let \(F=F(x,y)\) be the ordinary free group, and use
\([x,y]=xyx^{-1}y^{-1}\). Define the exact ordered word
\begin{equation}
 f=\prod_{i=0}^{p-1}\prod_{j=0}^{p-1}
       \left(x^iy^j[x,y]y^{-j}x^{-i}\right)^{\epsilon_{ij}},
 \label{eq:finite-metabelian-ordered-word}
\end{equation}
where the outer and inner indices increase in the displayed order.
Its integral polynomial is
\[
 A(U,V)=\sum_{i,j}\epsilon_{ij}U^iV^j\in\mathbb Z[U,V].
\]
For every \(u,v\in\mathbb F_p\), Fourier inversion gives
\begin{equation}
                 A(\zeta^u,\zeta^v)=a(u,v)
                         \quad\text{in }\mathcal O_4.
 \label{eq:finite-metabelian-fourier-evaluation}
\end{equation}
Indeed, for \(r\in\mathbb F_p\), the sum
\(\sum_{i=0}^{p-1}\zeta^{ir}\) is \(p\) when \(r=0\) and zero
otherwise. In the latter case multiply by the unit \(\zeta^r-1\)
and use \(\zeta^{pr}=1\). Substituting
\eqref{eq:finite-metabelian-fourier-coefficients} into the left side
of \eqref{eq:finite-metabelian-fourier-evaluation} therefore leaves
only the term with the prescribed \((u,v)\).

Put
\[
 L=\ker\bigl(F\to(\mathbb Z/p\mathbb Z)^2\bigr),\qquad
 Q_2=F/[L,L]L^4,
\]
where the map is abelianization modulo \(p\) and \(L^4\) is generated
by fourth powers of elements of \(L\). For the ordinary pure braid
group \(P_4\), with generators \(A_{ij}\), put
\[
 \mathcal K=\ker\bigl(P_4\to(\mathbb Z/p\mathbb Z)^6\bigr),\qquad
 Q_4=P_4/[\mathcal K,\mathcal K]\mathcal K^4.
\]
These are exactly the original quotients \(Q_2^{(1)}\) and \(Q_4^{(1)}\).
All displayed denominators are normal: their defining subgroups are
characteristic in the indicated normal kernels.

Write \(M_2\) for the image of \(L\) in \(Q_2\), and \(M_4\) for
the image of \(\mathcal K\) in \(Q_4\). They are abelian normal
subgroups of exponent dividing four, with exact quotients
\[
 Q_2/M_2\simeq(\mathbb Z/p\mathbb Z)^2,\qquad
 Q_4/M_4\simeq(\mathbb Z/p\mathbb Z)^6.
\]
Both groups are finite. A finite-index subgroup of a finitely generated
group is finitely generated: fixing a finite coset transversal rewrites
its elements as products of the finitely many elements
\(t a\,\overline{ta}^{-1}\), where \(a\) ranges over generators and
\(t\) over the transversal. Apply this to \(L\) and \(\mathcal K\).
Their abelian exponent-four quotients are therefore finite, and so are
the extensions \(Q_2,Q_4\) of those quotients by the displayed finite
abelian groups. In particular
\[
 J=[Q_2,Q_2]\subseteq M_2
\]
is abelian of exponent dividing four.

\subsection{Affine separation and the pentagon}

Use the finite affine group
\[
 \mathscr D=(\mathcal O_4)_{\rm add}\rtimes C_p,
 \qquad tvt^{-1}=\zeta v,
\]
with coordinates \((r,t^u)\) and multiplication
\begin{equation}
 (r,t^u)(s,t^v)=(r+\zeta^u s,t^{u+v}).
 \label{eq:finite-metabelian-affine-law}
\end{equation}
The following two lemmas give the required affine comparisons.

\begin{enumerate}
\item Lemma~\ref{lem-aq-finite-affine-separation}: if a finite group \(E\)
has an abelian normal subgroup \(M\) of exponent dividing four and
\(E/M\) is an elementary abelian \(p\)-group, homomorphisms
\(E\to\mathscr D\) separate the elements of \(M\).
\item Lemma~\ref{lem-aq-finite-affine-pentagon}: under every homomorphism
\(P_4\to\mathscr D\), this precise word \(f\) satisfies
\begin{equation}
 \begin{aligned}
 &f(A_{23},A_{34})
   f(A_{12}A_{13},A_{24}A_{34})f(A_{12},A_{23})\\
 &\hspace{12mm}=f(A_{12},A_{23}A_{24})
                      f(A_{13}A_{23},A_{34}).
 \end{aligned}
 \label{eq:finite-metabelian-pentagon}
\end{equation}
\end{enumerate}
The finite groups just defined meet every hypothesis of the
separation lemma. The affine-pentagon lemma concerns all affine
homomorphisms, so it also applies to every homomorphism factoring
through \(Q_4\). These comparisons use all affine homomorphisms,
not only a selected representation.

\subsection{The complete assertion}

For the cycle equations write \(z=(xy)^{-1}\). Their exact form is
\begin{equation}
 f(y,x)f(x,y)=1,\qquad
 f(z,x)f(y,z)f(x,y)=1.
 \label{eq:finite-metabelian-cycles}
\end{equation}

\begin{theorem}[Finite metabelian pentagon]
\label{thm-aq-finite-metabelian-pentagon}
The word $f$ of \eqref{eq-aq-finite-canonical-word} satisfies both
cycle equations in $Q_2$ and the complete pentagon in $Q_4$.
Its image belongs to $2[Q_2,Q_2]$.
The substitution
\[
          \varphi_f:x\longmapsto x,\qquad
                    y\longmapsto f^{-1}yf
\]
is an involutive automorphism of $Q_2$, fixes $f$, and has the
following nonzero detector. Put
\[
 \mathscr D=(\mathcal O_4)_{\rm add}\rtimes C_{163},
 \qquad tvt^{-1}=\zeta v,\qquad d=\zeta-1,
 \qquad X=(0,t),\quad Y=(d^{-1},t).
\]
Then
\begin{equation}
 \prod_{j=0}^{26}f(X^{2^{3j}},Y^{2^{3j}})
                   =(2d^{-2}\xi^2,1)\ne1.
\label{eq-aq-finite-affine-detector}\csname ltx@label\endcsname{eq:finite-metabelian-detector}
\end{equation}
The conjugator of the odd iterate $\varphi_f^{\,2^{81}+1}$
has the same value.
\end{theorem}
\sourcecredit{The theorem and its full-kernel involution
argument are \cite[Theorem~36.6 and its proof]{C5AArithmeticQuotient2026}.
The coefficient identities are Proposition~\ref{prop-aq-finite-formal-identities}.
The affine comparisons are Lemmas~\ref{lem-aq-finite-affine-separation}
and~\ref{lem-aq-finite-affine-pentagon}.
The former uses the coprime averaging method of
\citet[Chapter~II, Proposition~1.30 and Corollary~1.31, p.~70]{MilneCFT}.
The latter uses the rank-one classification of
\citet[Remark~5.4, p.~15; Example~9.1, p.~26]{MateiSuciu2002},
with its precise characteristic-two and five-component scope stated there.
All further quotient, word, automorphism, and detector calculations are
proved below.}

\paragraph{Proof outline.}
Fourier inversion computes every affine word value. Symmetry and the
three-cycle coefficient identity prove both cycles, and affine separation
transports them and the pentagon to the whole finite quotients. The doubled
derived subgroup gives the involution and fixes its conjugator. Direct
powers in the affine group then give every detector factor and the
conjugator of the specified odd iterate.

\begin{proof}\label{thm:finite-metabelian-pentagon-proof}\leavevmode\par
\paragraph{1. Evaluation of the ordered word in every affine image.}
Let \(U=(r,t^u)\), \(V=(s,t^v)\) be arbitrary elements of
\(\mathscr D\). Directly from \eqref{eq:finite-metabelian-affine-law},
\[
 U^{-1}=(-\zeta^{-u}r,t^{-u}),
\]
and
\begin{equation}
 [U,V]=(c(U,V),1),\qquad
 c(U,V)=(1-\zeta^v)r+(\zeta^u-1)s.
 \label{eq:finite-metabelian-affine-commutator}
\end{equation}
Conjugation of a translation by \((r,t^u)\) multiplies that translation
by \(\zeta^u\); the translational part \(r\) makes no contribution.
Thus conjugation by \(U^iV^j\) multiplies a translation by
\(\zeta^{iu+jv}\).

All factors of the word \(f(U,V)\) are translations and commute.
Taking their specified powers and multiplying in their specified order
therefore gives
\begin{equation}
 \begin{aligned}
 f(U,V)
  &=\left(\sum_{i,j}\epsilon_{ij}\zeta^{iu+jv}c(U,V),1\right)\\
  &=\bigl(a(u,v)c(U,V),1\bigr).
 \end{aligned}
 \label{eq:finite-metabelian-affine-evaluation}
\end{equation}
The second equality is Fourier inversion. This holds for every
\(u,v\), including zero values, with the original ordered ordinary
word. No faithfulness or special choice of \(U,V\) is used.

\paragraph{2. Both complete cycle equations.}
Swapping \(U,V\) negates the commutator coefficient:
\[
                         c(V,U)=-c(U,V).
\]
The symmetry \(a(v,u)=a(u,v)\) and
\eqref{eq:finite-metabelian-affine-evaluation} imply
\[
                             f(V,U)f(U,V)=1.
\]

For the three-cycle put \(W=(UV)^{-1}\) and \(w=-u-v\).
If \(\alpha=\zeta^u\) and \(\beta_*=\zeta^v\), then
\[
 W=(-\alpha^{-1}\beta_*^{-1}r-\beta_*^{-1}s,t^w).
\]
Applying \eqref{eq:finite-metabelian-affine-commutator} twice yields
\begin{equation}
 c(W,U)=\zeta^{-v}c(U,V),\qquad
 c(V,W)=\zeta^{-u-v}c(U,V).
 \label{eq:finite-metabelian-cycle-commutators}
\end{equation}
For example the coefficient of \(r\) in \(c(W,U)\) is
\(\beta_*^{-1}-1=\beta_*^{-1}(1-\beta_*)\), and its coefficient
of \(s\) is \(\beta_*^{-1}(\alpha-1)\).
For \(c(V,W)\), the coefficients are
\(\alpha^{-1}\beta_*^{-1}(1-\beta_*)\) and
\(\alpha^{-1}\beta_*^{-1}(\alpha-1)\), respectively.
This verifies both equalities without dividing by any
\(\zeta^u-1\).

The three word values are translations. Their product has translation
coefficient
\[
 \bigl(\zeta^{-v}a(w,u)
       +\zeta^{-u-v}a(v,w)+a(u,v)\bigr)c(U,V)=0
\]
by \eqref{eq:finite-metabelian-coefficient-input}. Hence
\[
                         f(W,U)f(V,W)f(U,V)=1
\]
in every affine image, including degenerate exponent triples.

Each cycle defect in \(Q_2\) belongs to its derived group
\(J\subseteq M_2\), because \(f\) is a product of commutators and
the same is true of every substitution into it. Under every homomorphism
\(Q_2\to\mathscr D\), the preceding calculations make that defect the
identity. Lemma~\ref{lem-aq-finite-affine-separation}, applied to
\(E=Q_2\) and \(M=M_2\), now makes each actual defect the identity
in \(Q_2\). This proves both cycle equations in the entire finite
quotient, not merely in its selected images.

\paragraph{3. The complete pentagon in the braid quotient.}
Let \(\Delta\in Q_4\) be the left side of
\eqref{eq:finite-metabelian-pentagon} multiplied by the inverse of
its right side. Each factor is an evaluation of a commutator word,
so \(\Delta\in[Q_4,Q_4]\subseteq M_4\).
For every homomorphism \(\theta:Q_4\to\mathscr D\), its composition
with \(P_4\to Q_4\) is one of the affine representations in the
affine-pentagon lemma. Consequently \(\theta(\Delta)=1\).
Lemma~\ref{lem-aq-finite-affine-separation} for \(E=Q_4\), \(M=M_4\) yields
\(\Delta=1\). The ordered five word values in the actual original
pentagon therefore satisfy the asserted equality in \(Q_4\).

\paragraph{4. The doubled derived subgroup and the automorphism.}
Recall that \(J=[Q_2,Q_2]\) is abelian of exponent dividing four.
Write
\[
 2J=\{j^2:j\in J\},
\]
using additive doubling terminology for this abelian subgroup.
It is characteristic in \(J\), normal in \(Q_2\), and has exponent
at most two. Every factor of the defining word \(f\) is a square
or the identity of a conjugate of \([x,y]\). Thus
\[
                              f\in2J,\qquad f^2=1.
\]

The substitution \(\varphi_f\) first defines an endomorphism of the
ordinary free group. It is the identity on its abelianization, and
therefore preserves \(L\). It then preserves \([L,L]\) and \(L^4\),
so it descends to an endomorphism \(\varphi\) of \(Q_2\).
Every endomorphism preserves the derived subgroup \(J\) and its
square subgroup \(2J\). The images of \(x,y\) under \(\varphi\)
are equal to those generators modulo \(2J\), because the conjugator
\(f\) lies in \(2J\). Hence \(\varphi\) induces the identity on
\(Q_2/2J\).

For every \(j\in J\), therefore,
\[
                       \varphi(j)=j e_j\qquad(e_j\in2J).
\]
Both factors lie in the abelian group \(J\), and \(e_j^2=1\).
Consequently
\[
                         \varphi(j^2)=j^2e_j^2=j^2.
\]
Every element of \(2J\) is a square in \(J\), so \(\varphi\) fixes
\(2J\) pointwise. In particular \(\varphi(f)=f\).
On the generators one now has
\[
 \varphi^2(x)=x,\qquad
 \varphi^2(y)=f^{-1}(f^{-1}yf)f=f^{-2}yf^2=y.
\]
Thus \(\varphi^2=1\), and \(\varphi\) is an automorphism with itself
as inverse. This proves the full involutive and fixed-word assertions.

\paragraph{5. The exact nonzero detector.}
Since \(1\ne\bar\zeta\in k\), \(d=\zeta-1\) is a unit, so
\(X=(0,t)\) and \(Y=(d^{-1},t)\) are defined.
For every positive integer \(n\), the group law gives
\begin{equation}
 X^n=(0,t^n),\qquad
 Y^n=\bigl(d^{-2}(\zeta^n-1),t^n\bigr).
 \label{eq:finite-metabelian-detector-powers}
\end{equation}
Indeed the translational part of \(Y^n\) is
\(d^{-1}\sum_{i=0}^{n-1}\zeta^i
  =d^{-2}(\zeta^n-1)\).
For \(p\nmid n\), put \(d_n=\zeta^n-1\), a unit. The
commutator formula and Fourier evaluation yield
\[
 \begin{aligned}
 c(X^n,Y^n)&=d_n^2d^{-2},\\
 f(X^n,Y^n)
  &=\bigl(a(n,n)d_n^2d^{-2},1\bigr)
    =\bigl(2\beta(n,n)d^{-2},1\bigr).
 \end{aligned}
\]
Here the arguments of \(a,\beta\) are the residues of \(n\) modulo
\(p\). This calculation cancels only the unit \(d_n^2\).

For \(n=2^{3j}\), with \(0\leq j\leq26\), characteristic two gives
\[
 \beta(n,n)=c_0(n)+c_0(n)+c_0(2n)
           =c_0(2^{3j+1})=\xi^{2^{3j+1}}=\xi^2.
\]
The last equality uses \(\xi\in\mathbb F_8\). All \(27\) factors
in the detector are therefore the same translation
\((2d^{-2}\xi^2,1)\). Translation multiplication is addition, and
\(27\) acts as one on the exponent-two group \(2\mathcal O_4\).
Their product is exactly
\[
                         (2d^{-2}\xi^2,1).
\]
It is not the identity: \(\xi^2\ne0\), the doubling map
\(k\to2\mathcal O_4\) is injective, and multiplication by the unit
\(d^{-2}\) preserves nonzero elements. This proves
\eqref{eq:finite-metabelian-detector} with its exact coefficient.

The same computation also shows that the involution is nontrivial,
if ``involutive'' is taken to require exact order two. The assignment
\(x\mapsto X,y\mapsto Y\) factors through \(Q_2\): the image of
\(L\) is contained in the abelian exponent-four translation subgroup,
so \([L,L]L^4\) is killed. At this image,
\(f(X,Y)=(2d^{-2}\xi^2,1)\) is a nonzero translation. It does not
commute with \(Y\), since its commutator coefficient with \(Y\) is
\(-d\,2d^{-2}\xi^2\ne0\). Thus \(\varphi(y)\ne y\) in \(Q_2\).

\paragraph{6. The conjugator of the specified odd iterate.}
In the ordinary free group define
\[
 f_m=f\,\varphi_f(f)\cdots\varphi_f^{m-1}(f)
                         \qquad(m\geq1).
\]
Induction on \(m\) gives
\[
 \varphi_f^m(x)=x,\qquad
 \varphi_f^m(y)=f_m^{-1}y f_m.
\]
For the induction step, applying \(\varphi_f\) to the displayed
conjugation produces the conjugator \(f\,\varphi_f(f_m)=f_{m+1}\)
in exactly that order.
In \(Q_2\), \(\varphi\) fixes \(f\), so the image of \(f_m\) is
\(f^m\). When \(m\) is odd this is \(f\), because \(f^2=1\).

For each \(n=2^{3j}\), the assignment
\(x\mapsto X^n,y\mapsto Y^n\) also factors through \(Q_2\).
Its composition with \(\mathscr D\to C_p\) kills \(L\), since both
exponent sums of an element of \(L\) are divisible by \(p\).
The image of \(L\) is therefore contained in the translation group,
which is abelian of exponent four; hence \([L,L]L^4\) is killed.
For odd \(m\) we obtain equality of every individual evaluation,
\[
                         f_m(X^{2^{3j}},Y^{2^{3j}})
                         =f(X^{2^{3j}},Y^{2^{3j}}).
\]
Take \(m=2^{81}+1\). The products of these values have the same
nonzero coefficient as in \eqref{eq:finite-metabelian-detector}.
This proves the assertion for the conjugator obtained by iterating the substitution.
\end{proof}

\subsection{Scope of the finite construction}

The coefficient proposition is used only for the exact ring and function
identities that it proves. The two affine lemmas separate the actual kernel elements and supply
the complete affine pentagon.
All remaining steps, including the two cycles, the doubled commutator
subgroup, the well-defined endomorphism, its involution, the exact detector,
and the iterated conjugator, were supplied above.
The trace-isomorphism statement for the integral arithmetic CM quotient is
not needed. No surjectivity from the full profinite Grothendieck--Teichm\"uller
group onto these finite quotients, no lift of the finite word to that group,
and no actual arithmetic character follows merely from this theorem.

\subsection{The argument on the full doubled kernel}

The proof of \cite[Theorem~36.6]{C5AArithmeticQuotient2026} fixes a larger subgroup than the doubled derived group
used above. Here \(M_2\) always denotes the image of the ordinary subgroup
\(L\) in \(Q_2\), namely
\[
 M_2=L/[L,L]L^4\subseteq Q_2.
\]
The following argument uses this full-kernel formulation.

\begin{proof}[Fixation on the full doubled kernel]
\label{thm:finite-metabelian-full-kernel-proof}\leavevmode\par
The group \(M_2\) is abelian of exponent dividing four. Its doubled
subgroup \(2M_2\) is characteristic in \(M_2\) and normal in \(Q_2\).
The ordinary substitution preserves \(L\), so its induced endomorphism
\(\varphi\) preserves \(M_2\) and \(2M_2\).
Since \(f\in2[Q_2,Q_2]\subseteq2M_2\), the displayed images of \(x,y\)
are equal to \(x,y\) modulo \(2M_2\). Therefore \(\varphi\) induces
the identity on \(Q_2/2M_2\).

For every \(v\in M_2\), use additive notation in this kernel to write
\[
 \varphi(v)=v+e_v,\qquad e_v\in2M_2.
\]
The kernel is abelian and \(2e_v=0\), so
\[
 \varphi(2v)=2\varphi(v)=2v+2e_v=2v.
\]
Thus \(\varphi\) fixes all of \(2M_2\) pointwise. In particular it fixes
\(f\). Together with \(f^2=1\), the substitution formula gives
\[
 \varphi^2(x)=x,\qquad
 \varphi^2(y)=f^{-2}yf^2=y.
\]
This is the same involutive automorphism. The exponent-four assertion
concerns the image \(M_2\), not the ordinary free subgroup \(L\).
\end{proof}

\subsection{The exact finite affine calculation}

The finite affine group is an actual quotient of \(Q_2\) under
\(x\mapsto X,y\mapsto Y\). It has order \(4^{162}\cdot163\).
The images generate it: \(YX^{-1}\) is the unit translation \(d^{-1}\),
and its conjugates by \(X\) generate all translations because
\(1,\zeta,\ldots,\zeta^{161}\) span \(\mathcal O_4\) over
\(\mathbb Z/4\mathbb Z\). Computation in this quotient can therefore
test the exact word and substitution without enumerating all its elements.

One exact calculation keeps the complete coefficient ring modulo four,
using canonical representatives of degree below \(162\). Its concrete
choice of the allowed cubic root is specified by
\[
 \begin{gathered}
 \xi=\sum_{i=0}^{161}e_i\bar\zeta^i,\qquad e_i\in\{0,1\},\\
 \sum_{i=0}^{161}e_i2^i
       =\mathtt{0x18133884811059012f5168af4809a0881211cc819}.
 \end{gathered}
\]
This is a binary coefficient encoding written in hexadecimal. The root
satisfies \(\xi^3+\xi+1=0\) in \(k\); all claims of the theorem hold
for any of the permitted choices, while the concrete coefficients below
refer to this one.

The calculation reconstructs all \(c_0,\beta,a\) values from their
definitions. For each nonzero \(u\) it verifies the complete ring identity
\[
 (\zeta^u-1)
 \left(163^{-1}\sum_{j=1}^{162}j\zeta^{uj}\right)=1.
\]
As a separate normalization test, the Fourier transform of
\(v\mapsto\zeta^{7v}\) has its sole coefficient equal to one at position
seven, and the inverse transform recovers every value. This test retains
an odd coefficient: omitting \(163^{-1}=3\) in \(\mathbb Z/4\mathbb Z\)
would give three instead of one. Direct group multiplication also gives
the nonzero calibration \([X,Y]=(1,1)\), where the group identity is
\((0,1)\).

The complete two-dimensional transform reconstructs all \(163^2=26{,}569\)
Fourier coefficients and verifies their membership in \(\{0,2\}\).
Inverse transformation recovers every original value of \(a\).
Symmetry and the three-cycle coefficient identity are verified on the
same entire domain, including the zero arguments. The resulting word
has \(13{,}208\) nonzero ordered factors. Their affine values are computed
by the actual group multiplication, inversion, powers, and conjugation.

At \((X,Y)\), both cycle equations hold and the word is fixed by its
substitution. If \(\tau=f(X,Y)_{\rm add}\), the substitution on the
translation group is multiplication by
\[
 U=1+d^2\tau.
\]
The exact ring calculation gives \(U^2=1\); hence the induced affine
automorphism is involutive on the whole finite affine group. Every one
of the \(27\) detector factors is separately evaluated from the ordered
word and has the common value \((2d^{-2}\xi^2,1)\). Their product, and
the detector for the odd-iterate conjugator, agree with
\eqref{eq:finite-metabelian-detector}.

\begin{example}[Removing the even exponents]
\label{ex:finite-metabelian-even-exponents}
Retain this exact finite affine pair, coefficient choice, Fourier support,
and order of factors, but replace every nonzero exponent two by one:
\[
 \widetilde f=\prod_{i=0}^{162}\prod_{j=0}^{162}
 \left(x^iy^j[x,y]y^{-j}x^{-i}\right)^{\epsilon_{ij}/2}.
\]
Its substitution on \(\mathscr D\) is still an automorphism, but it does
not fix \(\widetilde f\) and is not involutive.
\end{example}
\sourcecredit{This finite example uses the same defining word data as
Theorem~\ref{thm-aq-finite-metabelian-pentagon}, with its even exponents
removed. The exact coefficient witnesses below concern the actual finite
affine quotient only. They make no assertion about the pure-braid pentagon
for this altered word.}

\paragraph{The exact finite witness.}
\label{ex:finite-metabelian-even-exponents-witness}
For the explicit failure values put
\[
 \begin{gathered}
 F=\widetilde f(X,Y)=(\tau,1),\qquad
 Y'=F^{-1}YF,\\
 F'=\widetilde f(X,Y'),\qquad
 Y''=(F')^{-1}Y'F',\\
 \Delta_{\rm fix}=F'_{\rm add}-F_{\rm add},\qquad
 \Delta_{\rm inv}=Y''_{\rm add}-Y_{\rm add}.
 \end{gathered}
\]
The exact canonical coefficients modulo four satisfy
\[
 [1]\Delta_{\rm fix}=2,\qquad [\zeta]\Delta_{\rm inv}=1,
\]
where brackets select the constant coefficient and the coefficient of
\(\zeta\), respectively, in degree below \(162\). Thus both discrepancies
are nonzero. The multiplier \(1+d^2\tau\) is a unit, as checked by its
ring inverse, but its square is not one. This separates failure of
involution from failure to define an automorphism of the finite quotient.

\begingroup\microtypesetup{protrusion=false}

\par\endgroup

These calculations verify the exact finite Fourier construction, both
cycles in this affine quotient, the finite affine substitution, and all
detector factors, with explicit failure when evenness is removed. They
do not compute the whole \(Q_4\) pentagon or exhaust \(Q_2\). The proof
above supplies those group-level assertions through the full affine lemmas.
\space
\section{An isolated finite metabelian GT-shadow}
\label{sec:finite-metabelian-shadow}

Put \(p=163\), and use \(P_n=\operatorname{PB}_n\) for the
pure braid group. Its standard generators \(A_{ij}\) are the
generators \(x_{ij}\) of Dolgushev--Le--Lorenz.
For \(2\leq n\leq4\), set
\[
 \mathcal K_n=\ker\!\left(
       P_n\longrightarrow(\mathbb Z/p\mathbb Z)^{\binom n2}
                         \right),
 \qquad
 V_n=[\mathcal K_n,\mathcal K_n]\mathcal K_n^4.
\]
The map defining \(\mathcal K_n\) is abelianization modulo \(p\),
and the power subgroup is generated by all fourth powers.
The target is
\[
                    N=N^{(1)}=V_4,\qquad Q_4=P_4/N.
\]
Let \(F_2=\langle x,y\rangle\), identified with
\(\langle A_{12},A_{23}\rangle\leq P_3\), and put
\[
 L=\ker\!\left(F_2\longrightarrow(\mathbb Z/p\mathbb Z)^2\right),
 \qquad Q_2=F_2/[L,L]L^4.
\]

The word \(f\) is exactly the ordered Fourier word of the
finite metabelian pentagon theorem. It is an ordinary word
in \([F_2,F_2]\), because each of its factors is a power of
a conjugate of \([x,y]\).
We use Theorem~\ref{thm-aq-finite-metabelian-pentagon} only for:
the two cycle equations in \(Q_2\), the displayed complete
pentagon in \(Q_4\), and the fact that
\[
             \varphi_f:x\longmapsto x,\qquad
             y\longmapsto f^{-1}yf
\]
induces an automorphism of \(Q_2\).
In particular, no affine image computation is substituted
for one of those whole-quotient assertions.

\paragraph{Primary criterion and conventions.}
We use Dolgushev--Le--Lorenz,
\emph{What are GT-shadows?}, in the author version
arXiv:2008.00066v2, dated 31 October 2021, underlying the
2024 publication \cite{DLL2024}.
Its Definition~2.6 and equations (2.18)--(2.20), p.~13,
specify a GT-pair by two braid hexagons and the pentagon.
Definition~2.9 and Proposition~2.10, pp.~17--18,
say that a GT-pair is a shadow once its maps on
\(P_2\) and \(P_3\) are onto.
Definition~2.19, p.~25, adds, for charmingness, a representative
in \([F_2,F_2]\) and surjectivity of the induced \(F_2\)-map.
The source is the kernel of the \(P_4\)-map, as in the
opening of Proposition~2.11, p.~18.
Definition~3.2, p.~29, defines an isolated target by equality
of source and target for every charming shadow to it.
We will prove that equality for every shadow to the present
target, without imposing charmingness.

The proof of Proposition~2.10 uses surjectivity in arities
two and three to lift the inverse corrections to the two
generators of the truncated parenthesized-braid operad.
After those corrections, both the braiding and associator
are in the image; since they generate the operad, its whole
finite quotient is in the image.
The second lifting paragraph on v2 p.~18 prints the reference
(2.35) where the arity-three map (2.34) is needed.
We use the arity-three surjectivity already required in the
proposition's hypothesis. The criterion is unchanged.

\begin{corollary}[An isolated finite metabelian shadow]
\label{cor-aq-finite-metabelian-shadow}\label{cor:finite-metabelian-shadow}
For
\[
                      N^{(1)}
                         =[\mathcal K_4,\mathcal K_4]\mathcal K_4^4,
\]
the pair \((m,f)=(0,f)\) is a charming GT-shadow with
source and target \(N^{(1)}\) in the sense of
Dolgushev--Le--Lorenz. Every shadow with this target
has the same source. In particular, the target is isolated.
\end{corollary}
\sourcecredit{Dolgushev, Le, and Lorenz's shadow criterion and charmingness condition are \cite[Proposition~2.10, pp.~17--18; Definition~2.19, p.~25, in the 2021 author version]{DLL2024}. The exact metabelian target and its universal source equality are \cite[Corollary~36.7]{C5AArithmeticQuotient2026}. The proof combines that criterion with the functoriality of commutator and power subgroups. The two braid-hexagon calculations below use the source's precise conjugation conventions.}

The target's defining word subgroups are preserved by every homomorphism. This computes the lower braid targets and later forces every surjective shadow map to have the prescribed kernel. The intervening step checks the braid hexagons in the actual free factor, where their order is essential.

\begin{proof}
\textbf{1. The target is an admissible finite braid target.}
For any group \(J\), write
\[
                     W_p(J)=[J,J]J^p.
\]
This construction is functorial for group homomorphisms:
commutators map to commutators and \(p\)-th powers to
\(p\)-th powers.
Since the abelianization of \(P_n\) is the free abelian
group on its \(\binom n2\) standard pure-braid generators,
\begin{equation}
                         \mathcal K_n=W_p(P_n).
 \label{eq:metabelian-shadow-kernel-word}
\end{equation}
The standard presentation in
\cite[Appendix A.1, p.~44]{DLL2024} also gives this
abelianization directly: all its relators are conjugation
relations and impose no relation on the generator classes.

The subgroup \(\mathcal K_4\) is characteristic in \(P_4\).
The subgroup \(V_4\) is characteristic in \(\mathcal K_4\),
because commutator and fourth-power subgroups are
characteristic. Conjugation by any element of \(B_4\)
preserves \(P_4\), hence preserves \(\mathcal K_4\) and \(V_4\).
Thus \(N=V_4\) is normal in \(B_4\) and contained in \(P_4\).

Its index is finite. Indeed, \(\mathcal K_4\) has finite
index \(p^6\) in the finitely generated group \(P_4\),
so \(\mathcal K_4\) is finitely generated. Its quotient
\[
                    \mathcal K_4/
                       [\mathcal K_4,\mathcal K_4]\mathcal K_4^4
\]
is a finitely generated abelian group of exponent dividing
four, hence finite. Therefore \(P_4/N\), and also \(B_4/N\),
are finite. This verifies
\[
                       N\in\mathsf{NFI}_{P_4}(B_4).
\]

\textbf{2. Identify the actual lower targets in the DLL criterion.}
The lower target \(N_{P_3}\) is the intersection of the
inverse images of \(N\) under all five maps
\[
 \phi_{123},\quad\phi_{12,3,4},\quad
 \phi_{1,23,4},\quad\phi_{1,2,34},\quad\phi_{234}
                              :P_3\longrightarrow P_4.
\]
The lower target \(N_{P_2}\) is the intersection of the
inverse images of \(N_{P_3}\) under
\[
              \phi_{12},\quad\phi_{12,3},\quad
              \phi_{1,23},\quad\phi_{23}:P_2\longrightarrow P_3.
\]
These are precisely (2.4)--(2.5) on v2 p.~9,
with the explicit homomorphisms (A.18)--(A.19) on p.~49.

Functoriality of \eqref{eq:metabelian-shadow-kernel-word}
implies that each of the five maps sends
\(\mathcal K_3\) into \(\mathcal K_4\), and therefore sends
\(V_3\) into \(V_4=N\). It follows that
\[
                              V_3\subseteq N_{P_3}.
\]
For the reverse inclusion, use the standard inclusion
\(i_3=\phi_{123}:P_3\to P_4\), and the homomorphism
\(r_3:P_4\to P_3\) obtained by forgetting strand four.
They satisfy \(r_3i_3=\mathrm{id}_{P_3}\).
Again by functoriality,
\[
                    r_3(\mathcal K_4)\subseteq\mathcal K_3,
                    \qquad r_3(V_4)\subseteq V_3.
\]
If \(h\in N_{P_3}\), then \(i_3(h)\in N=V_4\), so
\(h=r_3i_3(h)\in V_3\). Consequently
\begin{equation}
                                N_{P_3}=V_3.
 \label{eq:metabelian-shadow-p3-target}
\end{equation}

The same argument applies to the four maps
\(P_2\to P_3\). They all send \(V_2\) into \(V_3\).
For the reverse inclusion, use \(\phi_{12}\) and the
retraction forgetting strand three. Thus
\begin{equation}
                                N_{P_2}=V_2.
 \label{eq:metabelian-shadow-p2-target}
\end{equation}
This checks the complete intersections in the definition,
rather than replacing them by a single unspecified embedding.

\textbf{3. Compute the free and central factors exactly.}
In the DLL conventions, put
\[
 x=A_{12}=\sigma_1^2,\qquad y=A_{23}=\sigma_2^2,\qquad
 c=A_{23}A_{12}A_{13}=A_{12}A_{13}A_{23}.
\]
The standard decomposition is
\[
                  P_3=F_2(x,y)\times\langle c\rangle,
                         \qquad\langle c\rangle\simeq\mathbb Z;
\]
see \cite[(A.4)--(A.6), p.~44]{DLL2024}.
The abelianization classes of \(x,y,c\), in the ordered
basis \(A_{12},A_{13},A_{23}\), are
\[
                    (1,0,0),\qquad(0,0,1),\qquad(1,1,1).
\]
This is an integral basis: its matrix has determinant
\(-1\). Reduction modulo \(p\) consequently gives
\[
                         \mathcal K_3
                              =L\times\langle c^p\rangle.
\]
Since the second factor is central, its commutators vanish,
and fourth powers act separately in the direct product.
Equation~\eqref{eq:metabelian-shadow-p3-target} becomes
\begin{equation}
                 N_{P_3}
                   =[L,L]L^4\times\langle c^{4p}\rangle.
 \label{eq:metabelian-shadow-p3-decomposition}
\end{equation}
It follows in particular that
\begin{equation}
 \begin{gathered}
 N_{F_2}:=N_{P_3}\cap F_2=[L,L]L^4,\qquad
                           F_2/N_{F_2}=Q_2,\\
                 P_3/N_{P_3}
                    \simeq Q_2\times(\mathbb Z/4p\mathbb Z).
 \end{gathered}
 \label{eq:metabelian-shadow-free-target}
\end{equation}
Also \(P_2=\langle A_{12}\rangle\simeq\mathbb Z\), so
\[
       \mathcal K_2=\langle A_{12}^p\rangle,\qquad
       N_{P_2}=\langle A_{12}^{4p}\rangle,\qquad
                     N_{\mathrm{ord}}=[P_2:N_{P_2}]=4p=652.
\]

\textbf{4. Convert the cycle equations to both braid hexagons.}
Write \(a=\sigma_1\), \(b=\sigma_2\) and
\(z=(xy)^{-1}=y^{-1}x^{-1}\).
The braid identities in (A.5)--(A.6) give
\[
 bxb^{-1}=A_{13}=a^{-1}ya,\qquad
 b^{-1}xb=zc,\qquad
                          c=xA_{13}y.
\]
In particular
\[
 \begin{gathered}
 axa^{-1}=x,\qquad aya^{-1}=zc,\\
 b^{-1}xb=zc,\qquad b^{-1}yb=y,\\
 (ab)x(ab)^{-1}=y,\qquad (ab)y(ab)^{-1}=zc.
 \end{gathered}
\]
For example,
\[
 aya^{-1}=xA_{13}x^{-1}
         =x(x^{-1}y^{-1}c)x^{-1}=zc,
\]
which also verifies the order of the two factors in \(z\).

An ordinary commutator word has zero exponent sum in each
argument. Thus, whenever \(c\) is central, multiplying
either argument by a power of \(c\) does not change the
value of \(f\). The preceding identities therefore imply
\begin{equation}
 \begin{gathered}
                 afa^{-1}=f(x,z),\\
                 b^{-1}fb=f(z,y),\\
                 (ab)f(ab)^{-1}=f(y,z).
 \end{gathered}
 \label{eq:metabelian-shadow-braid-actions}
\end{equation}
These are identities for the actual word evaluations in
\(B_3\); we can then reduce modulo \(N_{P_3}\).

The cycle equations of Theorem~\ref{thm-aq-finite-metabelian-pentagon} hold in \(Q_2\), which is the
actual free factor in \eqref{eq:metabelian-shadow-free-target}:
\[
 f(v,u)=f(u,v)^{-1},\qquad
                 f(z,x)f(y,z)f(x,y)=1
                         \quad\text{for the displayed }x,y,z.
\]
Here applications of the two-cycle identity to other
ordered pairs are legitimate because the relation subgroup
\([L,L]L^4\) is fully invariant in \(F_2\):
\(L=[F_2,F_2]F_2^p\), and both subsequent word-subgroup
constructions are functorial. Hence any substitution in
the free generators preserves that relation subgroup.

For \(m=0\), the first DLL hexagon (2.18) is
\[
                           af^{-1}bf=f^{-1}ab.
\]
After multiplying on the left by \(f\) and on the right
by \(b^{-1}a^{-1}\), this is equivalent to
\[
                f\,(af^{-1}a^{-1})\,((ab)f(ab)^{-1})=1.
\]
By \eqref{eq:metabelian-shadow-braid-actions} and the
two-cycle identity, its left side is
\[
                         f(x,y)f(z,x)f(y,z).
\]
This is a cyclic permutation of the product in the
three-cycle identity, so it equals one.

The second DLL hexagon (2.19), at \(m=0\), is
\[
                           f^{-1}bfa=baf.
\]
Equivalently,
\[
                         (b^{-1}f^{-1}b)f=afa^{-1}.
\]
Its two sides become
\[
                  f(z,y)^{-1}f(x,y)
                     =f(y,z)f(x,y)
                 \quad\text{and}\quad f(x,z).
\]
The three-cycle identity gives
\(f(y,z)f(x,y)=f(z,x)^{-1}=f(x,z)\).
This proves the second hexagon, with the precise DLL
braid convention.

\paragraph{A second hexagon calculation.}
The same identities can be checked using negative braid generators.
Write
\[
 \alpha=\operatorname{Ad}(\sigma_1^{-1}),\qquad
 \beta=\operatorname{Ad}(\sigma_2^{-1}),\qquad
 w=x^{-1}y^{-1},\qquad z=y^{-1}x^{-1}.
\]
Modulo the central factor, the braid relations give
\[
 \alpha(x,y)=(x,w),\quad \beta(x,y)=(z,y),\quad
 \beta\alpha(x,y)=(z,x),\quad\alpha\beta(x,y)=(y,w).
\]
For example, \(\alpha(y)=A_{13}=x^{-1}y^{-1}c\), while
\(\beta(x)=y^{-1}x^{-1}c\); applying the two automorphisms
successively gives the other two formulas. Central powers disappear
from the commutator word \(f\).
Multiplying the first hexagon on the left by
\((\sigma_1\sigma_2)^{-1}\) reduces its defect to
\[
 f(z,x)f(z,y)^{-1}f(x,y)
       =f(z,x)f(y,z)f(x,y)=1.
\]
For the second hexagon the corresponding multiplication by
\((\sigma_2\sigma_1)^{-1}\) gives
\[
 f(x,y)^{-1}f(y,w)^{-1}f(x,w)
       =f(y,x)f(w,y)f(x,w)=1.
\]
The final equality is the three-cycle for the triple \((x,w,y)\),
since \((xw)^{-1}=y\). Full invariance of \([L,L]L^4\)
justifies this substituted relation in the same quotient.

\textbf{5. Identify the pentagon in the shadow criterion.}
The five cabling maps on the arguments \(x=A_{12}\),
\(y=A_{23}\) give
\[
 \begin{array}{c|cc}
 \phi&\phi(x)&\phi(y)\\ \hline
 \phi_{234}&A_{23}&A_{34}\\
 \phi_{1,23,4}&A_{12}A_{13}&A_{24}A_{34}\\
 \phi_{123}&A_{12}&A_{23}\\
 \phi_{1,2,34}&A_{12}&A_{23}A_{24}\\
 \phi_{12,3,4}&A_{13}A_{23}&A_{34}.
 \end{array}
\]
These are (A.18) of the primary source.
Thus the complete pentagon asserted by Theorem~\ref{thm-aq-finite-metabelian-pentagon} is exactly
\[
 \phi_{234}(f)\phi_{1,23,4}(f)\phi_{123}(f)
              =\phi_{1,2,34}(f)\phi_{12,3,4}(f)
                         \quad\text{in }P_4/N,
\]
which is the DLL relation (2.20).
Together with both hexagons, this proves that \((0,f)\)
is a GT-pair for the specified target \(N\).

\textbf{6. Verify all required surjectivities and charmingness.}
For a GT-pair, the DLL braid formulas give
\[
 \begin{gathered}
 T^{P_2}_{0,f}(A_{12})=A_{12}\bmod N_{P_2},\\
 T^{P_3}_{0,f}(x)=x\bmod N_{P_3},\qquad
 T^{P_3}_{0,f}(y)=f^{-1}yf\bmod N_{P_3},\\
 T^{P_3}_{0,f}(c)=c\bmod N_{P_3};
 \end{gathered}
\]
these are the cases \(m=0\) of (2.26), (2.28)--(2.29).
The first map is onto the cyclic group
\(P_2/N_{P_2}\), and its multiplier \(2m+1=1\)
is a unit modulo \(N_{\mathrm{ord}}=652\).

Under \eqref{eq:metabelian-shadow-free-target},
the restriction of \(T^{P_3}_{0,f}\) to \(F_2\) is
the quotient map followed by the automorphism
\(\varphi_f\) of \(Q_2\). It is therefore onto \(Q_2\).
The central generator maps to the generator of the
cyclic central factor. Hence
\[
                  T^{P_3}_{0,f}:
                         P_3\longrightarrow P_3/N_{P_3}
\]
is onto the entire direct product.

Proposition~2.10 of Dolgushev--Le--Lorenz now applies,
and gives a GT-shadow with target \(N\), including
surjectivity of its \(P_4\)-map.
Moreover \(f\) itself belongs to \([F_2,F_2]\), and the
required \(F_2\)-map is onto its exact target
\(F_2/N_{F_2}=Q_2\). Thus both conditions of
Definition~2.19 hold: the shadow is charming.

\textbf{7. Every shadow with this target has this source.}
We prove a group-theoretic statement that does not
assume charmingness or the special multiplier \(m=0\).
Let
\[
                    E=P_4/N,\qquad
                    \pi:P_4\twoheadrightarrow E.
\]
Surjectivity of \(\pi\) and
\eqref{eq:metabelian-shadow-kernel-word} give
\[
              W_p(E)=[E,E]E^p
                     =\pi(\mathcal K_4)=\mathcal K_4/N.
\]
The last group is abelian of exponent dividing four,
by the definition \(N=[\mathcal K_4,\mathcal K_4]\mathcal K_4^4\).

For any group homomorphism \(\psi:P_4\to E\),
functoriality gives
\[
                         \psi(\mathcal K_4)\subseteq W_p(E).
\]
It follows that
\[
 \begin{aligned}
 \psi(N)
   &=\psi\bigl([\mathcal K_4,\mathcal K_4]\mathcal K_4^4\bigr)\\
   &\subseteq[W_p(E),W_p(E)]W_p(E)^4=1.
 \end{aligned}
\]
Thus every such homomorphism factors through the actual
quotient \(E\).

Now let \([(m',g)]\) be any GT-shadow with target \(N\).
Its map
\[
                   T^{P_4}_{m',g}:P_4\longrightarrow E
\]
is onto by Definition~2.9. By the preceding argument it
factors as \(\overline T\pi\) for an onto endomorphism
\(\overline T:E\to E\). The group \(E\) is finite,
so \(\overline T\) is an automorphism. Therefore
\[
                          \ker T^{P_4}_{m',g}=N.
\]
The left side is the source of the shadow.
This proves source equals target for every shadow to \(N\).
In particular it applies to the charming shadow \((0,f)\)
constructed above, and it implies that \(N\) is isolated
in the precise sense of Definition~3.2.
\end{proof}
\space
\section{A finite detector of powers of normalized GT elements}\label{sec:finite-actual-power-detector}

The compact-homology scalar converts an actual GT group power into a scalar power. The exponent \(2^{81}+1\) removes its odd component, and the remaining twenty-seven affine evaluations compute the exact relative trace modulo four. This identifies the detector kernel on the full quadratic normalization subgroup.

Write \(G=\widehat{\mathrm{GT}}\) with its fixed positive
action on the free profinite group \(F=\widehat F(x,y)\).
For \(g=(\lambda_g,f_g)\), the conventions are
\[
 f_g\in F',\qquad
 \Phi_g(x)=x^{\lambda_g},\qquad
 \Phi_g(y)=f_g^{-1}y^{\lambda_g}f_g,\qquad
 f_{gh}=f_g\,\Phi_g(f_h).
\]
Here \(F'\) is the closed commutator subgroup.
The last equality is the actual GT product law
\eqref{eq:aq-GT-product}, not ordinary multiplication of
the conjugating words.
The normalized subgroup of
Theorem~\ref{thm-aq-quadratic-normalization} satisfies
\[
 R_{\rm quad}\subseteq R_D\subseteq D\subseteq M=\ker\lambda.
\]
Thus every element considered below has multiplier exactly one
in \(\widehat{\mathbb Z}^{\times}\).

At conductor \(163\) put
\[
 \begin{gathered}
 \mathcal O=\mathbb Z_2[\zeta_{163}],\qquad
 s(\zeta_{163})=\zeta_{163}^{\,2},\qquad c=s^{81},\\
 U=1+2\mathcal O,\qquad
 T=\{u\in U:u\,c(u)=1\},\qquad
 P=(s-1)T,\qquad Q=Q_{163}.
 \end{gathered}
\]
The action of \(s-1\) on units is \(u\mapsto s(u)/u\).
Use the finite ring and fields
\[
 \begin{gathered}
 A=\mathcal O_4=\mathcal O/4\mathcal O
   =(\mathbb Z/4\mathbb Z)[Z]/(1+Z+\cdots+Z^{162}),\\
 \zeta=Z\in A,\qquad d=\zeta-1,\qquad
 k=\mathcal O/2\mathcal O=\mathbb F_{2^{162}},\\
 k_0=k^c=\mathbb F_{2^{81}},\qquad
 \mathbb F_8^0=
 \ker\bigl(\operatorname{Tr}_{\mathbb F_8/\mathbb F_2}\bigr).
 \end{gathered}
\]
The ring calculation in
Proposition~\ref{prop-aq-finite-formal-identities} proves that
\(2\) has order \(162\) modulo \(163\), so that this is the
unramified local ring with the indicated residue field.
In particular \(s\) reduces to absolute Frobenius,
\(c(\zeta)=\zeta^{-1}\), and \(d\) is a unit.
It also proves that
\[
 \iota:k\longrightarrow 2A,\qquad
 a\longmapsto 2\widetilde a
\]
is an additive isomorphism, where \(\widetilde a\) is any
lift to \(A\). We write \(\iota(a)\) as \(2a\).
This notation never divides an arbitrary element of \(A\)
by the zero divisor \(2\).

Lemma~\ref{lem:aq-cyclic-cover-similitudes} gives the actual
based compact-cover representation with monodromies
\((1,1,-2)\). Its two-adic homology is a free rank-one
\(\mathcal O\)-module. On \(M\), the action is multiplication
by a scalar \(z_g\in\mathcal O^\times\).
The definition of \(h_{163}\) is
\[
 h_{163}(g)=\operatorname{pr}_{U}(z_g).
\]
This projection removes precisely the odd-order Teichmuller
component. The signs and normalization calculation
gives
\[
                         h_{163}(R_{\rm quad})\subseteq P.
\]
The finite-character calculation in the proof of
Theorem~\ref{thm:aq-all-odd-companion-equality}
identifies \(z_g\) with the based Fox scalar, with the
positive deck generator. We give that calculation in the
specialization used below.

Proposition~\ref{prop-aq-finite-trace-cm-isomorphism} identifies the exact quotient:
\[
 \begin{split}
 \theta(u)&=(u-1)/2\bmod 2\mathcal O\quad (u\in U),\\
 \mathfrak d_{163}(u)
   &=\sum_{j=0}^{26}s^{3j}\theta(u)\quad (u\in P),\\
 \ker(\mathfrak d_{163}|_P)&=QP,\qquad
 P/QP\xrightarrow{\ \sim\ }\mathbb F_8^0.
 \end{split}
\]
This is an assertion about the actual integral unit groups,
including their finite signs.
Its surjectivity on \(P\) is not an assertion that
\(h_{163}(R_{\rm quad})=P\).

Define the finite semidirect product by
\[
 \mathscr D=A_{\rm add}\rtimes\langle t\rangle,\qquad
 t^{163}=1,\qquad tvt^{-1}=\zeta v.
\]
Thus
\[
 (a,t^i)(b,t^j)=(a+\zeta^i b,t^{i+j}).
\]
Set
\[
                 X=(0,t),\qquad Y=(d^{-1},t).
\]
These are the finite objects also occurring in Theorem~\ref{thm-aq-finite-metabelian-pentagon}. Here the word under evaluation will
always be the actual \(f_{r^n}\) of the stated GT element.

\begin{theorem}[A detector of actual GT powers]
\label{thm-aq-finite-actual-power-detector}
The elements $X,Y$ generate $\mathscr D$, which has order
$163\cdot4^{162}$. Put $n=2^{81}+1$, and let $a_j$ be the
least positive residue of $2^{3j}$ modulo $163$.
For every $r\in R_{\rm quad}$, let $f_{r^n}$ be the conjugator
of the group power $r^n$ in $\widehat{\mathrm{GT}}$. Then
\begin{equation}
 \prod_{j=0}^{26}f_{r^n}(X^{a_j},Y^{a_j})
     =\bigl(2d^{-2}\mathfrak d_{163}(h_{163}(r)),1\bigr)
       \quad\hbox{in }\mathscr D.
\label{eq-aq-finite-actual-power-detector}
\end{equation}
In particular this value is one exactly when
$h_{163}(r)\in Q_{163}P_{163}$.
All these values belong to the additive subgroup
$2d^{-2}\F_8^0$, of order four.
\end{theorem}
\sourcecredit{The full quadratic-domain assertion is \cite[Theorem~36.8]{C5AArithmeticQuotient2026}. The method uses Fox's discrete derivation and chain rules \cite[Sections~1--2, pp.~549--552]{C5AFox1953}; their continuous finite-character realization is proved below. The compact-cover action is Lemma~\ref{lem:aq-cyclic-cover-similitudes}, and the exact integral trace quotient is Proposition~\ref{prop-aq-finite-trace-cm-isomorphism}. The alternative finite-quotient calculation keeps the substitutions in the GT multiplication law.}

The proof first identifies the finite evaluation with the based compact scalar. Polarization controls its odd-order part, while the actual group law determines its powers. The trace then gives both the equality and the exact kernel; its ambient four-element range does not require realization of every class by an actual GT element.

\begin{proof}
\leavevmode\par
\paragraph{The finite group and the powers of its two generators.}
The monic presentation of \(A\) makes
\(1,\zeta,\ldots,\zeta^{161}\) a basis over
\(\mathbb Z/4\mathbb Z\). Hence \(|A|=4^{162}\),
and the definition of the semidirect product gives
\[
                         |\mathscr D|=163\cdot4^{162}.
\]
The inverse of \(X\) is \((0,t^{-1})\), so
\[
 YX^{-1}=(d^{-1},1),\qquad
 X^i(YX^{-1})X^{-i}=(\zeta^i d^{-1},1).
\]
The additive subgroup generated by these conjugates contains
their entire \(\mathbb Z/4\mathbb Z\)-span.
Since \(d\) is a unit, that span is all of \(A\).
Together with \(X\), it therefore generates \(\mathscr D\).

For every positive integer \(a\), the product law gives
\begin{equation}
 \begin{split}
 X^a&=(0,t^a),\\
 Y^a&=\left(d^{-1}\sum_{i=0}^{a-1}\zeta^i,t^a\right)
     =\left(d^{-2}(\zeta^a-1),t^a\right).
 \end{split}                                                    \label{eq:actual-power-generator-powers}
\end{equation}
The last equality divides only by the unit \(d\).
The cyclotomic relation gives
\(\sum_{i=0}^{162}\zeta^i=0\), so \(X^{163}=Y^{163}=1\).
Their images in \(C_{163}\) show that each has exact order
\(163\). Thus replacing an exponent by its least positive
residue modulo \(163\) leaves both arguments unchanged.

\paragraph{Continuous Fox evaluation at the finite characters.}
For a positive integer \(m\), let
\(A_m=\mathcal O/2^m\mathcal O\), and take units
\(U_0,V_0\in A_m^\times\).
The finite group
\[
                A_m^2\rtimes\langle U_0,V_0\rangle
\]
receives a continuous homomorphism from \(F\) sending
\[
              x\longmapsto(e_x,U_0),\qquad
              y\longmapsto(e_y,V_0).
\]
Its character coordinate is denoted by \(\chi\).
Write the additive coordinate of \(w\in F\) as
\((D_xw,D_yw)\), with \(U_0,V_0\) understood.
The product law gives
\[
 D_i(wv)=D_iw+\chi(w)D_iv,\qquad
 D_i(w^{-1})=-\chi(w)^{-1}D_iw .
\]
These formulas agree with the left Fox rules on ordinary words.
They apply to all profinite words by continuity.
The same is true of the substitution rule.
For \(f\in F'\), one has \(\chi(f)=1\), and
\begin{equation}
            (U_0-1)D_xf+(V_0-1)D_yf=0.                         \label{eq:actual-power-fox-boundary}
\end{equation}
Indeed the corresponding identity with right side
\(\chi(w)-1\) holds on the two generators and is preserved
by the product and inverse rules, and hence by continuity.
Compatible reduction in \(m\) defines the same evaluations
in \(\mathcal O\).

For any additive coordinates \(b_x,b_y\in A_m\), the map
\[
 (a_x,a_y)\longmapsto b_xa_x+b_ya_y
\]
is equivariant for the scalar action of
\(\langle U_0,V_0\rangle\).
It follows directly from this homomorphism of semidirect
products that
\begin{equation}
 f((b_x,U_0),(b_y,V_0))
             =(b_xD_xf+b_yD_yf,1)\quad(f\in F').                \label{eq:actual-power-fox-evaluation}
\end{equation}
In this formula the second coordinate may equally be an
element of a specified cyclic group acting through the
displayed units. No expansion at a pro-two formal variable
is being evaluated at an odd-order root.

For \(g\in M\), define
\begin{equation}
       B_g(U_0,V_0)=1+(V_0-1)D_yf_g(U_0,V_0).                  \label{eq:actual-power-fox-scalar}
\end{equation}
Apply \eqref{eq:actual-power-fox-evaluation} in \(A=A_2\) to \(f_g\) and to the arguments \eqref{eq:actual-power-generator-powers}.
Their characters are both \(\zeta^a\), their first additive
coordinate is zero, and their second is
\(d^{-2}(\zeta^a-1)\). Consequently
\begin{equation}
 f_g(X^a,Y^a)
   =\left(d^{-2}\bigl(B_g(\zeta^a,\zeta^a)-1\bigr),1\right).
                                                                    \label{eq:actual-power-affine-evaluation}
\end{equation}
The expression \(B_g\) on the right is reduced modulo four.
This formula holds for the actual profinite conjugator.

\paragraph{The exact based homology scalar and its polarization.}
Put \(z=\zeta_{163}\in\mathcal O\) for this paragraph.
At the character \(x\mapsto z,y\mapsto z\), the
nontrivial deck summand of the covering-chain boundary is
\[
         \mathcal O^2\longrightarrow\mathcal O,\qquad
                   (v,w)\longmapsto(z-1)(v+w).
\]
The coefficient \(z-1\) is a unit, so its kernel is the free
rank-one module generated by \((-1,1)^{\mathrm t}\).
The three compactifying peripheral fillings vanish on this
summand. Each has nonzero monodromy \(1,1,-2\) modulo
\(163\), and the corresponding sum of all its translates
is zero in the nontrivial cyclotomic summand.
Passing to this summand is exact because \(163\) is a
two-adic unit.
The resulting kernel is therefore precisely the compact
homology module in Lemma~\ref{lem:aq-cyclic-cover-similitudes}.

Since \(\lambda_g=1\), the character is fixed by \(\Phi_g\).
The product and inverse rules of the finite-character construction give its
evaluated chain matrix
\[
 J_g=
 \begin{pmatrix}
  1&(z-1)D_xf_g(z,z)\\
  0&1+(z-1)D_yf_g(z,z)
 \end{pmatrix}.
\]
Equation~\eqref{eq:actual-power-fox-boundary} gives \(D_xf_g(z,z)+D_yf_g(z,z)=0\).
Thus
\[
            J_g(-1,1)^{\mathrm t}
                    =B_g(z,z)(-1,1)^{\mathrm t}.
\]
It follows that the actual based compact scalar is exactly
\begin{equation}
                              z_g=B_g(z,z).                    \label{eq:actual-power-compact-scalar}
\end{equation}
This uses the fixed based action and the same positive deck
generator throughout. No comparison with a differently
based arithmetic Jacobian action is required here.

For completeness the norm condition also keeps its exact
multiplier. The compact homology has a perfect alternating
pairing, and the deck operator preserves that pairing.
Its adjoint is therefore its inverse.
As \(\mathcal O\) is generated by the deck operator,
the adjoint of multiplication by \(a\in\mathcal O\)
is multiplication by \(c(a)\).
The compact-cover representation has similitude
\(\lambda_{g,2}=1\). Hence, for all homology classes \(v,w\),
\[
 \langle v,c(z_g)z_gw\rangle
     =\langle z_gv,z_gw\rangle=\langle v,w\rangle.
\]
Perfectness of the pairing and faithfulness of the free
rank-one \(\mathcal O\)-module imply
\begin{equation}
                              z_g\,c(z_g)=1.                    \label{eq:actual-power-scalar-norm}
\end{equation}
The scalar is a unit because it represents an automorphism.

\paragraph{The actual group power, with its substitutions retained.}
For \(g,h\in M\) the GT product is
\[
 \Phi_{gh}=\Phi_g\circ\Phi_h,\qquad
                         f_{gh}=f_g\Phi_g(f_h).
\]
In particular induction gives, for every positive integer \(m\),
\begin{equation}
 f_{r^m}
      =f_r\,\Phi_r(f_r)\,\Phi_r^2(f_r)\cdots
                                      \Phi_r^{m-1}(f_r).        \label{eq:actual-power-ordered-conjugator}
\end{equation}
The product is ordered as displayed. It is not replaced by
\(f_r^m\).
On compact homology each factor \(\Phi_r\) is
\(\mathcal O\)-linear, since its multiplier is exactly one
and hence it fixes the deck character.
Composition of the actual actions therefore gives
\begin{equation}
                             z_{r^m}=z_r^{\,m}.                 \label{eq:actual-power-scalar-power}
\end{equation}
Equivalently the fixed-character Fox chain rule multiplies
the matrices \(J_gJ_h\) and their scalar actions on the
cycle line. This gives
\(B_{gh}(z,z)=B_g(z,z)B_h(z,z)\), and hence \eqref{eq:actual-power-scalar-power} through
\eqref{eq:actual-power-compact-scalar}, with every substitution in \eqref{eq:actual-power-ordered-conjugator} accounted for.
The full semilinear beta law specializes to this
same identity.

\paragraph{Removing the odd component by the specified exponent.}
Fix \(r\in R_{\rm quad}\), and abbreviate
\[
                         u=h_{163}(r)\in P.
\]
Write the actual scalar as its canonical unit decomposition
\[
                         z_r=\omega u,
\]
where \(\omega\) is an odd-order Teichmuller unit.
The decomposition commutes with \(c\).
Reducing \eqref{eq:actual-power-scalar-norm} modulo two, and using \(c=s^{81}\), gives
\[
                       \overline\omega^{\,1+2^{81}}=1
                                          \quad\hbox{in }k^\times .
\]
Reduction on odd-order units is injective: its kernel is
contained in the pro-two group \(1+2\mathcal O\), which
has no nonidentity odd-order element.
Consequently
\[
                         \omega^{\,n}=1,\qquad n=2^{81}+1.
\]
Using \eqref{eq:actual-power-scalar-power} and the definition of \(u\), we obtain
\[
                         z_{r^n}=u^n.
\]
For \(u=1+2v\), reduction modulo four gives
\(u^2=1\) in \(A^\times\). Since \(n\) is odd,
\begin{equation}
                 B_{r^n}(\zeta,\zeta)
                      =z_{r^n}\bmod4=u\bmod4.                  \label{eq:actual-power-principal-reduction}
\end{equation}
This calculation keeps all principal finite signs.
It uses neither a logarithm on \(1+2\mathcal O\)
nor an identification modulo torsion.

\paragraph{Each of the twenty-seven factors.}
For every \(j\) with \(0\leq j\leq26\), the defining
least positive residue \(a_j\) satisfies
\[
                       \zeta^{a_j}=s^{3j}(\zeta).
\]
The finite-character derivative constructions commute with
the coefficient automorphism \(s\). Indeed their values on
the generators have additive coordinates \(0\) or \(1\),
which are fixed by \(s\); the product and inverse rules
then give the assertion on ordinary words, and continuity
gives it for every profinite word.
It follows for this actual conjugator that
\[
 B_{r^n}(\zeta^{a_j},\zeta^{a_j})
              =s^{3j}\bigl(B_{r^n}(\zeta,\zeta)\bigr).
\]
Apply \eqref{eq:actual-power-principal-reduction} and the identity \(u\bmod4=1+2\theta(u)\).
As \(s\) respects the doubling identification \(k\simeq2A\),
equation \eqref{eq:actual-power-affine-evaluation} now yields the individual exact equality
\begin{equation}
 f_{r^n}(X^{a_j},Y^{a_j})
           =\left(2d^{-2}s^{3j}\theta(u),1\right)
                      \qquad(0\leq j\leq26).                  \label{eq:actual-power-individual-factors}
\end{equation}
The constant \(d^{-2}\) in this formula is the original
fixed constant from \(X,Y\); it is not acted on by
\(s^{3j}\).
Its position follows from the actual power formula for
\(Y^{a_j}\) in \eqref{eq:actual-power-generator-powers}. Thus no Frobenius transport of the
additive marking has been silently inserted.

All factors in \eqref{eq:actual-power-individual-factors} have cyclic coordinate one.
They therefore multiply by adding their translations,
with no further semidirect action.
Taking their product gives
\[
 \begin{split}
 \prod_{j=0}^{26}f_{r^n}(X^{a_j},Y^{a_j})
  &=\left(2d^{-2}\sum_{j=0}^{26}s^{3j}\theta(u),1\right)\\
  &=\bigl(2d^{-2}\mathfrak d_{163}(u),1\bigr),
 \end{split}
\]
which is the required formula for the actual group power.
The sum contains all \(27\) exponents
\(0,3,\ldots,78\); it is the trace from \(k_0\) to
\(\mathbb F_8\) on the first coefficient of \(u\).
To check that its stated domain is appropriate directly,
the equation \(u\,c(u)=1\) gives
\(\theta(u)+c(\theta(u))=0\) in characteristic two,
so \(\theta(u)\in k_0\).

\paragraph{The exact kernel and the stated range.}
Multiplication by the unit \(d^{-2}\) is an automorphism
of \(A_{\rm add}\), and \(k\to2A\) is injective.
Hence the displayed detector is the identity if and only if
\(\mathfrak d_{163}(u)=0\).
The exact trace quotient identifies that condition
with \(u\in QP=Q_{163}P_{163}\).
Thus the kernel on the actual group \(R_{\rm quad}\) is
exactly \(h_{163}^{-1}(Q_{163}P_{163})\).

The trace from \(\mathbb F_8\) to \(\mathbb F_2\)
is a nonzero linear map on a three-dimensional space:
the trace of \(1\) is \(3\bmod2=1\).
Its kernel \(\mathbb F_8^0\) therefore has dimension two
and order four.
The injective additive map
\(a\mapsto 2d^{-2}a\) identifies it with an additive
subgroup of \(A\) of order four.
Every actual detector value belongs to that subgroup,
by the exact trace formula.
No surjectivity of \(h_{163}|_{R_{\rm quad}}\), or
realization of the four possible scalar classes by actual
GT elements, is needed or asserted.
\end{proof}

\paragraph{A second proof through one finite quotient.}
The ordered-power identity can also be proved directly in \(\mathscr D\).
First, the generating calculation admits the shortcut
\[
 [X,Y]=(\zeta d^{-1}-d^{-1},1)=(1,1).
\]
Its \(X\)-conjugates have coordinates \(\zeta^j\), which span
\(\mathcal O_4\) over \(\mathbb Z/4\mathbb Z\).
For \(a\in\mathbb F_{163}^{\times}\), put
\[
 d_a=\zeta^a-1,\qquad \sigma_a(\zeta)=\zeta^a,\qquad
 q_a=d_a^2d^{-2}.
\]
Every \(d_a\) is a unit. The map
\[
 \beta_a(v,t^i)=(q_a\sigma_a(v),t^{ai})
\]
is a group homomorphism, since
\[
 q_a\sigma_a(v+\zeta^iw)
   =q_a\sigma_a(v)+\zeta^{ai}q_a\sigma_a(w).
\]
Moreover,
\[
 q_a\sigma_a(q_b)
   =d_a^2d^{-2}\,d_{ab}^2d_a^{-2}=q_{ab}.
\]
Thus \(\beta_a\beta_b=\beta_{ab}\), \(\beta_1=1\),
and \(\beta_{a^{-1}}\) is the inverse of \(\beta_a\).
The formula for generator powers gives
\[
 \beta_a(X)=X^a,\qquad
 \beta_a(Y)=(q_a d_a^{-1},t^a)
            =(d^{-2}d_a,t^a)=Y^a.
\]
Every pair \((X^a,Y^a)\) therefore generates the same finite group.

Let \(e_a:F\to\mathscr D\) be evaluation at that pair and put
\(b_a=\sigma_a(z_r)\bmod4\). Equation~\eqref{eq:actual-power-affine-evaluation} gives
\[
 e_a(f_r)=(d^{-2}(b_a-1),1).
\]
Conjugating \(Y^a=(d^{-2}d_a,t^a)\) in the prescribed orientation
\(e_a(f_r)^{-1}Y^ae_a(f_r)\) changes its additive coordinate to
\[
 d^{-2}d_a+d_a d^{-2}(b_a-1)=d^{-2}d_ab_a.
\]
The substitution fixes \(X^a\). Hence the automorphism
\(\alpha_a(v,t^i)=(b_av,t^i)\) has the same images on the two
generators as \(e_a\circ\Phi_r\), and
\[
 e_a\circ\Phi_r=\alpha_a\circ e_a.
\]
This is an equality of continuous homomorphisms from the free
profinite group. The exhibited automorphism proves descent through
this evaluation without any preliminary characteristic-quotient assumption.

Applying the equality to every factor of the ordered conjugator yields
\begin{equation}
 \begin{split}
 e_a(f_{r^n})
  &=\left(d^{-2}(b_a-1)\sum_{j=0}^{n-1}b_a^j,1\right)\\
  &=\bigl(d^{-2}(b_a^n-1),1\bigr).
 \end{split}
 \label{eq:actual-power-finite-geometric-sum}
\end{equation}
The last equality is a polynomial identity; it does not divide by
\(b_a-1\), which may be a zero divisor. The norm-one decomposition
\(z_r=\omega u\) proved above gives \(z_r^n\equiv u\pmod4\).
For \(a=a_j\), the displayed value is therefore
\((2d^{-2}s^{3j}\theta(u),1)\). Adding these twenty-seven
translations proves the same trace formula, and the exact trace kernel
gives the theorem's kernel and range.
\space
\section{Dominating cups in twisted pure-braid cohomology}
\label{sec:finite-dominating-cup}

Throughout, \(k=\mathbb F_{2^{162}}\), \(p=163\), and
\(\mu=\langle\zeta\rangle\subset k^\times\) has order \(p\).
The standard pure-braid generators are abbreviated as
\[
 (A,B,C,D,E,F)=(A_{12},A_{13},A_{14},A_{23},A_{24},A_{34}).
\]
A left-module 1-cocycle of weight \(\chi\) satisfies
\[
 u(gh)=u(g)+\chi(g)u(h).
\]
The cup convention is exactly
\begin{equation}\label{eq:finite-cup-convention}
 (u\cup v)(g,h)=u(g)\psi(g)v(h),
 \qquad u\in Z^1(P_4,k_\chi),\quad v\in Z^1(P_4,k_\psi).
\end{equation}
This is the ordinary cup product of left local coefficient systems,
with the tensor factors identified by scalar multiplication.

A \(\mu\)-character trivial on the full twist is identified with its
additive exponent vector \(\theta_{ij}\in\mathbb F_p\), initially for
\(1\leq i<j\leq4\).  Thus
\(\sum_{i<j\leq4}\theta_{ij}=0\).  Extend it by
\begin{equation}\label{eq-aq-finite-balanced-edges}
 \theta_{i5}=-\sum_{j\leq4,\,j\ne i}\theta_{ij}.
\end{equation}
Every vertex sum in the complete graph on \(\{1,2,3,4,5\}\) is zero.
We use the same symbol for an additive vector and its multiplicative
character when this causes no ambiguity; \(k_\theta\) always denotes
the module for \(g\mapsto\zeta^{\theta(g)}\).
The plane \(L_i\) consists of balanced vectors with every edge incident
to \(i\) equal to zero.  Its corresponding character torus is denoted
\(T_i\).  The given five quotient maps are
\begin{equation}\label{eq-aq-finite-five-free-quotients}
\begin{array}{c|cccccc}
i&A&B&C&D&E&F\\ \hline
1&1&1&1&x&x^{-1}y^{-1}&y\\
2&1&x&x^{-1}y^{-1}&1&1&y\\
3&x&1&x^{-1}y^{-1}&1&y&1\\
4&x&x^{-1}y^{-1}&1&y&1&1\\
5&x&x^{-1}y^{-1}&y&y&y^{-1}x^{-1}&x .
\end{array}
\end{equation}
In particular, \(y^{-1}x^{-1}\) in the last row is retained as a
noncommutative word.

The balanced space has dimension five.  Each \(L_i\) has dimension two,
and \(L_i\cap L_j=0\) for \(i\ne j\): a vector in their intersection is
supported on the complementary triangle, whose three vertex equations
force it to vanish because \(2\) is invertible in \(\mathbb F_p\).
Consequently
\begin{equation}\label{eq-aq-finite-component-sums}
 L_i+L_j=\{\theta:\theta_{ij}=0\}.
\end{equation}
The sum is direct, and the two summands in this decomposition are unique.

\begin{lemma}[Dominating cup]

\label{lem-aq-finite-dominating-cup}
Let \(\theta\ne0\) be balanced and lie on none of the \(L_i\).
Let \(Z(\theta)\) be its set of zero edges.  For
\(e=\{i,j\}\in Z(\theta)\), write
\(\theta=\chi_e+\psi_e\) with \(\chi_e\in L_i\), \(\psi_e\in L_j\),
and choose nonzero classes
\(u_e\in H^1(P_4,k_{\chi_e})\) and
\(v_e\in H^1(P_4,k_{\psi_e})\).
If
\[
 \sum_{e\in Z(\theta)}t_e[u_e\cup v_e]=0
       \quad\text{in }H^2(P_4,k_\theta),
\]
then \(t_e=0\) for every edge \(e\) meeting every edge of \(Z(\theta)\).
\end{lemma}

\sourcecredit{The statement and its presentation proof are \cite[Lemma~36.9]{C5AArithmeticQuotient2026}.
The geometric proof uses the rank-one calculation of
\citet[Example~9.1, p.~26 of the 2000 author version]{MateiSuciu2002}
in the coordinates of Section~\ref{sec:finite-affine-pentagon}, and the
configuration-space construction of
\citet[Theorem~1, pp.~111--112]{FadellNeuwirth1962}.
The original Heisenberg-lift and four-relator method is given in full as a second proof, with its product calculations expanded.}
\subsection{The rank-one input and the five-point configuration space}

Section~\ref{sec:finite-affine-pentagon} establishes the following precise consequence
of Matei and Suciu's calculation: a nonidentity character has nonzero
\(H^1(P_4,k_\chi)\) exactly on the five tori \(T_i\), and on each torus
away from the identity that cohomology space has dimension one.
The tori meet pairwise only at the identity.  Inflation from the
corresponding row of \eqref{eq-aq-finite-five-free-quotients} is an isomorphism on
this one-dimensional cohomology.  This input applies over the present
field; the source's Example 9.1 states its field scope explicitly.
We use no further characteristic-variety result.

\subsubsection{The central factor and the five-point space}

Put
\[
 B=\mathbb C\setminus\{0,1\},\qquad
 M=\{(x,y)\in B^2:x\ne y\}.
\]
There is an explicit homeomorphism
\begin{equation}\label{eq:finite-cup-configuration-product}
\begin{split}
 \operatorname{Conf}_4(\mathbb C)&\longrightarrow\mathbb C\times\mathbb C^\times\times M,\\
 (z_1,z_2,z_3,z_4)&\longmapsto
 \left(z_1,z_2-z_1,
       \frac{z_3-z_1}{z_2-z_1},
       \frac{z_4-z_1}{z_2-z_1}\right).
\end{split}
\end{equation}
The inverse is
\((a,\lambda,x,y)\mapsto(a,a+\lambda,a+\lambda x,a+\lambda y)\).
The positive loop in the \(\lambda\)-factor rotates the configuration
once and is the full twist.  Hence
\begin{equation}\label{eq:finite-cup-central-product}
 P_4\cong\mathbb Z\times G,\qquad G=\pi_1(M),
\end{equation}
with the full twist generating the displayed central factor.  A section
of the projection to \(G\) is given by \(a=0,\lambda=1\).

For completeness, \(M\) is aspherical.  Projection to its first coordinate
is a locally trivial bundle over \(B\), with fiber
\(\mathbb C\setminus\{0,1,x\}\).  One can construct a local trivialization by
choosing a small disk around a given \(x_0\), disjoint from \(0,1\),
and a continuous family of homeomorphisms supported in that disk which
moves \(x_0\) to \(x\).  Applying its inverse to the second point gives
the product trivialization.  This is the construction in
\citet[Theorem~1 and proof, pp.~111--112]{FadellNeuwirth1962}.
The base and fiber retract onto wedges of two and three circles,
respectively.  Their higher homotopy groups vanish, so the homotopy
sequence of the bundle gives \(\pi_n(M)=0\) for \(n\ge2\).
Thus \(M\) is a \(K(G,1)\), and \eqref{eq:finite-cup-configuration-product} is also a
\(K(P_4,1)\) model.  Group cohomology and the local-system cohomology used
below therefore agree, including their cup products.

The space \(M\) is also the space of five ordered points on \(\mathbb P^1\)
modulo projective transformations: adjoin label 5 at infinity to a
configuration of four finite points and divide by affine transformations.
Conversely, move the fifth point to infinity; the remaining freedom is
exactly affine.  Normalizing any three chosen labels to \(0,1,\infty\)
gives the same model \(M\), with the other two labels the coordinates
\(x,y\).  This supplies an actual action of every label permutation on
the central quotient, rather than an assumed permutation of a braid
presentation.

\subsubsection{Collision meridians and balanced coordinates}

For an unordered pair \(e=\{i,j\}\), let \(m_e\) be the positive
meridian obtained by bringing the two labeled points together, with the
other three points distinct.  Its conjugacy class is well defined for
the character calculations here.  If \(i,j\le4\), it is the image of
the usual pure-braid meridian \(A_{ij}\).  If \(e=\{i,5\}\), it can be
represented instead by the positive full twist on the three finite
labels other than \(i\).  To see the orientation as well, place those
three points at \(\varepsilon a_1,\varepsilon a_2,\varepsilon a_3\),
keep point \(i\) fixed away from zero, and let \(\varepsilon\) make one
positive turn.  After normalizing the three clustered labels to
\(0,1,\infty\), the distance between labels \(i\) and 5 is a nonzero
constant times \(\varepsilon\) to first order.  Thus it is a positive
collision meridian for \(\{i,5\}\).

A character trivial on the full twist consequently has monodromy
\(\zeta^{\theta_e}\) about \(m_e\) for every one of the ten edges:
for the last four edges the exponent is
\[
 \sum_{a<b,\,a,b\ne i,\,a,b\le4}\theta_{ab}
   =-\sum_{j\le4,\,j\ne i}\theta_{ij},
\]
which is exactly \eqref{eq-aq-finite-balanced-edges}.  In particular, the zero-edge
condition is the assertion of trivial normal monodromy at a collision.

Let \(p_i:M\to B\) be the map which forgets label \(i\), followed by
a choice of cross-ratio coordinate on the four remaining labels.
Its induced map on fundamental groups is onto: in a normalization
where label \(i\) is one of the two variable points, it is the
projection to the other variable, a bundle with connected fiber.
Every meridian incident to \(i\) becomes trivial after forgetting \(i\).
Thus the pullback of the two-dimensional space of \(\mu\)-characters
of \(B\) is contained in \(L_i\).  Surjectivity makes the pullback
injective; dimension two gives equality with \(L_i\).

For a nonidentity character in \(L_i\), the induced pullback on \(H^1\)
is injective: if a pulled-back cocycle is principal, surjectivity makes
the original cocycle principal as well.  Both cohomology spaces have
dimension one, by the rank-one cohomology calculation and the free-group computation
below.  Therefore every nonzero class of that weight is the pullback
of a nonzero class on \(B\).

There is no loss of a degree-one class in passing from \(P_4\) to \(G\).
Indeed, for a nontrivial character \(\chi\) trivial on the central full
twist \(z\), the cocycle identity applied to \(zg=gz\) gives
\[
 (1-\chi(g))u(z)=0.
\]
Some \(\chi(g)\ne1\), so \(u(z)=0\), and every cocycle factors through
\(G\).  Principality is preserved as well.  Hence the relevant
\(H^1(P_4,k_\chi)\) and \(H^1(G,k_\chi)\) are naturally identified.
A relation in \(H^2(P_4,k_\Theta)\) restricts along the section of
\eqref{eq:finite-cup-central-product} to the same cup relation in
\(H^2(M,k_\Theta)\).  An isomorphism in degree two is unnecessary.

\subsection{The local-coefficient calculations needed for the dominating-cup lemma}

\subsubsection{A punctured sphere and a circle}

Choose positive free meridians \(a_0,a_1\) of \(B\) about \(0,1\).
For a character \(\gamma\) with values \(r,s\), its cellular cochain
complex on the two-circle graph is
\begin{equation}\label{eq:finite-cup-graph-cochains}
 k\xrightarrow{\ d^0\ }k^2,
 \qquad d^0(t)=((r-1)t,(s-1)t).
\end{equation}
There are no higher cells.  If \(\gamma\ne1\), then
\(H^0(B,k_\gamma)=0\) and \(\dim H^1(B,k_\gamma)=1\).
If also \(r=1\), then \(s\ne1\), and restriction to a small punctured
disk about zero sends the class of \((u_0,u_1)\) to \(u_0\).
Its kernel is precisely the principal line \(k(0,s-1)\).
Consequently
\begin{equation}\label{eq:finite-cup-puncture-restriction}
 H^1(B,k_\gamma)\longrightarrow H^1(S^1,k)
 \quad\text{is an isomorphism if }\gamma\ne1,\ \gamma(a_0)=1.
\end{equation}
In particular a nonzero class has a nonzero puncture restriction.

For a circle with scalar monodromy \(q\), the cochain complex is
\(k\xrightarrow{q-1}k\).  It is acyclic if \(q\ne1\).
For monodromy 1 it has a one-dimensional group in each of degrees
zero and one, with zero differential.  These statements use only
invertibility of a nonzero element in the field.

\subsubsection{Products and the explicit diagonal localization}

For the product of two graphs with external rank-one coefficients, the
cellular cochain complex is the tensor product of their cochain
complexes.  Over a field its degree-two cohomology is
\begin{equation}\label{eq:finite-cup-product-cohomology}
 H^2(B\times B,k_{\alpha}\boxtimes k_{\beta})
   =H^1(B,k_\alpha)\otimes_k H^1(B,k_\beta).
\end{equation}
The cross product realizes this identification.  In particular, the
product of two nonzero degree-one classes of nontrivial weights is
nonzero.  Similarly, if \(N\cong B\times D^*\), where \(D^*\) is a
punctured disk, and the local system is nontrivial on the base but
trivial on the disk circle, then
\begin{equation}\label{eq:finite-cup-neighborhood-cohomology}
 H^2(N,k_\gamma)=H^1(B,k_\gamma)\otimes_k H^1(S^1,k).
\end{equation}
If instead a rank-one local system on \(N\) has nontrivial circle
monodromy, its entire cohomology vanishes: tensor the base complex
with the invertible circle differential.  Every rank-one character of
\(\pi_1(B)\times\mathbb Z\) splits into its base and circle characters, so this
argument covers all such local systems on \(N\).

Here is the exact localization statement used below.  Set
\(X=B\times B\), \(\Delta=\{(t,t):t\in B\}\), and \(M=X\setminus\Delta\).
Let \(\mathcal L\) be any rank-one local system on \(X\) whose
restriction to \(\Delta\) is nontrivial.  Then
\begin{equation}\label{eq:finite-cup-diagonal-injectivity}
 H^2(X,\mathcal L)\longrightarrow H^2(M,\mathcal L|_M)
 \quad\text{is injective}.
\end{equation}
Indeed, choose a continuous positive function \(r(t)\) so small that
the disk \(\{t+w:|w|<r(t)\}\) avoids \(0,1\).
The neighborhood
\[
 T=\{(x,y):|x-y|<r(y)\}\subset X
\]
is isomorphic to \(B\times D\) by
\((t,w)\mapsto(t+r(t)w,t)\), and \(\Delta\) corresponds to \(w=0\).
The restricted local system is pulled back from its restriction to
\(\Delta\), since \(T\) retracts to \(\Delta\).
Excision and the relative disk complex give
\[
 H^2(X,M;\mathcal L)
   \cong H^2(T,T\setminus\Delta;\mathcal L)
   \cong H^0(\Delta,\mathcal L|_\Delta)
             \otimes_k H^2(D,D^*;k)=0.
\]
The last equality follows because a global flat section of a
nontrivial rank-one local system on a connected space is zero.
The long exact sequence of the pair \((X,M)\) proves
\eqref{eq:finite-cup-diagonal-injectivity}.
This proof supplies the normal trivialization explicitly and uses no
orientation or Thom-isomorphism assertion requiring characteristic zero.
The relative disk has its single relative cohomology group in degree two
over the present field just as over any other field.

\subsection{Balanced zero graphs and the collision restriction}

\begin{lemma}[Balanced partition and zero-graph facts]
\label{lem:finite-cup-balanced-zero-graph}
For every balanced vector and every partition
\(\{i,j,a,b,c\}=\{1,2,3,4,5\}\),
\begin{equation}\label{eq:finite-cup-complementary-triangle}
 \theta_{ab}+\theta_{ac}+\theta_{bc}=\theta_{ij}.
\end{equation}
If \(\theta\) lies on none of the \(L_i\), every vertex of its
zero-edge graph has degree at most two.
If a zero edge \(e\) meets all zero edges, then either it is the sole
zero edge, or there is a zero edge \(f\ne e\) which meets \(e\) and
meets no other zero edge apart from \(e\).
\end{lemma}

\begin{proof}
Adding all five vertex equations gives twice the sum of all ten edge
values; hence that sum is zero in \(\mathbb F_{163}\).
If \(C\) is the sum of edges crossing the displayed two--three
partition, the two equations obtained by summing on its two-vertex
side and by summing all edges are
\[
 2\theta_{ij}+C=0,
 \qquad \theta_{ij}+C+
       (\theta_{ab}+\theta_{ac}+\theta_{bc})=0.
\]
Subtracting proves \eqref{eq:finite-cup-complementary-triangle}.
If three edges at a vertex are zero, its fourth incident edge is also
zero, placing the vector in that vertex's \(L_i\).  This proves the
degree bound under the stated exclusion.

Let \(e=\{i,j\}\) be dominating.  Every other zero edge is incident
to \(i\) or \(j\); the degree bound allows at most one extra edge at
each endpoint.  If those two extra edges share their other endpoint,
they and \(e\) form a zero triangle.  Equation
\eqref{eq:finite-cup-complementary-triangle} makes the complementary edge zero,
contradicting domination of \(e\).  Thus any two extra edges are
disjoint from one another.  Either extra edge is therefore the desired
\(f\).  This covers every possible zero graph with a dominating edge.
\end{proof}

\begin{lemma}[A collision neighborhood isolates an adjacent product]
\label{lem:finite-cup-collision-restriction}
Suppose \(\theta\) lies on none of the \(L_i\), and
\(e=\{i,j\}\) and \(f=\{i,a\}\) are distinct zero edges.
For each zero edge \(g\), form \(c_g=[u_g\cup v_g]\) from the nonzero
degree-one classes appearing in the dominating-cup lemma; no nonvanishing of
\(c_g\) itself is assumed.
There is a subspace \(N_f\subset M\) with a well-defined restriction
map on these local-system cohomology groups such that
\[
 \operatorname{res}_{N_f}(c_e)\ne0,\qquad
 \operatorname{res}_{N_f}(c_f)=0,
\]
and \(\operatorname{res}_{N_f}(c_g)=0\) whenever \(g\) is disjoint from \(f\).
\end{lemma}

\begin{proof}
Let \(b,c\) be the other two labels.  Normalize labels \(a,b,c\)
to \(0,1,\infty\); put label \(i\) at \(x\) and label \(j\) at \(y\).
The five forgetting maps can, with choices of coordinates on their
targets, be written exactly as follows:
\begin{equation}\label{eq:finite-cup-local-pencil-table}
\begin{array}{c|ccccc}
\text{forgotten label}&i&j&a&b&c\\ \hline
\text{map to }B&
y&x&\dfrac{x-1}{y-1}&\dfrac{x}{y}&
\dfrac{x(y-1)}{y(x-1)} .
\end{array}
\end{equation}
Each formula is a cross ratio of the four retained points.  Its values
are neither 0, 1, nor infinity on \(M\); for example, equality of the
last ratio with 1 would force \(x=y\).

Choose
\[
 r(y)=\min\left\{\frac14,\frac{|y|}{4},
                      \frac{|y|}{8(|y-1|+1)}\right\}>0
\]
and put
\[
 N_f=\{(x,y):y\in B,\ 0<|x|<r(y)\}.
\]
This is contained in \(M\).  The substitution \(x=r(y)w\) identifies
it with \(B\times D^*\), where \(D^*=\{0<|w|<1\}\).
The positive circle in \(w\) is precisely the collision meridian
\(m_f\).  The maps for labels \(j,b,c\) in
\eqref{eq:finite-cup-local-pencil-table} all take \(N_f\) into
\(A_0=\{0<|t|<1/2\}\).  The first two bounds are immediate; the last
follows from
\[
 \left|\frac{x(y-1)}{y(x-1)}\right|
  <\frac{4r(y)|y-1|}{3|y|}<\frac16.
\]
On each normal circle all three maps have degree one: each is \(x\)
times a nonvanishing function, and \(x-1\) has no zero inside that
small circle.

Write \(\theta=\chi_e+\psi_e\) with
\(\chi_e\in L_i\), \(\psi_e\in L_j\).
Both weights are nonzero, since otherwise \(\theta\) would be on a
component.  By the preceding pullback result, write their nonzero
classes as
\[
 u_e=p_i^*\alpha,\qquad v_e=p_j^*\beta,
\]
with nonzero classes on the corresponding copies of \(B\).
The \(i\)-pencil is \(y\), so it has trivial normal monodromy at
\(f\).  Since \(\theta_f=0\), the nontrivial character for the
\(j\)-pencil also has monodromy 1 at its puncture 0.
By \eqref{eq:finite-cup-puncture-restriction}, \(\beta\) restricts to a
nonzero scalar multiple \(\lambda\eta\), \(\lambda\ne0\), of the
circle generator \(\eta\in H^1(A_0,k)\).
On \(N_f\), the map \(x=r(y)w\) into \(A_0\) is homotopic to
\(w\mapsto w/4\): use the positive radius
\((1-t)r(y)+t/4\).  Therefore \(\beta\)'s pullback has exactly the
circle component \(\lambda\eta\), and its coefficient system is
trivial on all of \(N_f\).

It follows that the total local system on \(N_f\) is the pullback of
the nontrivial \(i\)-pencil character from its base \(B\), and
\[
 \operatorname{res}_{N_f}(c_e)=\alpha\times(\lambda\eta)\ne0
\]
by \eqref{eq:finite-cup-neighborhood-cohomology}.  This also proves explicitly that
the total local system on \(N_f\) is nontrivial, despite its trivial
normal monodromy.

For \(g=f=\{i,a\}\), both relevant maps extend across \(x=0\).
The \(i\)-map is \(y\), while the \(a\)-map is homotopic there to
\[
 y\longmapsto\frac{1}{1-y}.
\]
An explicit homotopy is obtained by replacing \(x\) by \(t x\) in
\((x-1)/(y-1)\), for \(0\le t\le1\).  It remains in \(B\):
\(|tx|<1\) and \(|tx|<|y|\) exclude the values 0 and 1, respectively.
Both degree-one classes thus come from the base \(B\), with their
respective base coefficient systems.  Their product is zero because
\(H^2(B,\mathcal L)=0\) for every local system \(\mathcal L\).
Hence \(\operatorname{res}_{N_f}(c_f)=0\).

Finally let \(g=\{r,s\}\) be disjoint from \(f\).
Both \(r,s\) belong to \(\{j,b,c\}\), so their pencils map \(N_f\)
into \(A_0\).  If both corresponding characters had normal monodromy
1, each restricted coefficient system would be trivial on all of
\(N_f\): a character on the annulus is determined by that single
meridian.  Their product would make the total system trivial on
\(N_f\), contradicting the preceding nontriviality.  At least one
therefore has nontrivial normal monodromy; because their product is
\(\theta\) and \(\theta_f=0\), both in fact have reciprocal nontrivial
normal monodromies.  Their degree-one cohomology on \(N_f\) vanishes
by the circle-complex calculation.  The restricted cup is consequently
zero.  This proves all assertions, without assuming any nonvanishing
condition at the other punctures beyond what was derived.
\end{proof}

\subsection{Proof of the dominating-cup lemma}

\begin{proof}[Proof of Lemma~\ref{lem-aq-finite-dominating-cup}]
Pass the stated relation to \(H^2(M,k_\theta)\) along the central
section.  All its chosen nonzero degree-one classes stay nonzero and
are the corresponding forgetting-pencil classes, as proved above.
Fix a dominating zero edge \(e\).

If there is another zero edge, Lemma~\ref{lem:finite-cup-balanced-zero-graph} supplies
an adjacent zero edge \(f\) which meets no other zero edge except
\(e\).  Every edge in the relation is therefore either \(e\),
\(f\), or disjoint from \(f\).  Restriction to \(N_f\) kills all
terms except \(t_e c_e\), by Lemma~\ref{lem:finite-cup-collision-restriction},
and the surviving class is nonzero.  A scalar multiple of a nonzero
vector over \(k\) is zero only when that scalar is zero.  Hence
\(t_e=0\).

It remains to treat \(Z(\theta)=\{e\}\), where
\(e=\{i,j\}\).  Normalize the other three labels \(a,b,c\) to
\(0,1,\infty\).  The variables \(x,y\) are labels \(i,j\), so
the two pencils are \(p_i=y\) and \(p_j=x\).
Both coefficient characters are nontrivial and both chosen classes
come from their factors.  The total coefficient system therefore
extends from \(M\) to
\(X=B\times B\) as the external product of these two systems, and
the cup extends to a nonzero class of \(H^2(X,\mathcal L)\) by
\eqref{eq:finite-cup-product-cohomology}.

Its restriction to the diagonal has nontrivial monodromy.
Indeed, moving both \(x,y\) around the puncture corresponding to
label \(a\) gives the product of the two factor monodromies, with
exponent
\[
 \theta_{ia}+\theta_{ja}
   =\theta_{bc}-\theta_{ij}
   =\theta_{bc}.
\]
The first equality is \eqref{eq:finite-cup-complementary-triangle} applied to
the complementary pair \(\{b,c\}\); the second uses
\(\theta_{ij}=0\).  Since \(e\) is the only zero edge,
\(\theta_{bc}\ne0\), and its \(\mu\)-monodromy is not 1.
Thus \(\mathcal L|_\Delta\) is nontrivial.
The injection \eqref{eq:finite-cup-diagonal-injectivity} shows that the
extended nonzero cup stays nonzero on \(M\).  The relation has only
this one term, so again \(t_e=0\).

These are all cases in Lemma~\ref{lem:finite-cup-balanced-zero-graph}; hence every
dominating coefficient vanishes as asserted.
\end{proof}

\subsection*{The complete proof from the Burau presentation}
\begin{proof}[Proof from the Burau presentation]
The braid relations used below are
\[
 \begin{gathered}
 BDA=ABD=DAB,\qquad CEA=ACE=EAC,\\
 EFD=DEF=FDE,\qquad [C,D]=1.
 \end{gathered}
\]
They are instances of the Burau presentation in
Section~\ref{sec:finite-affine-pentagon}.  Each cyclic triple product
commutes with each of its three factors.

First the possible zero-edge configurations are elementary.
Three zero edges at one vertex force the fourth to be zero by
balance, putting \(\theta\) on a component. Thus the zero graph
has degree at most two at every vertex.
If a zero edge \(e\) meets all zero edges, there can be at most one
additional zero edge at each endpoint of \(e\).
If those two edges meet the same third vertex, a triangle is zero.
Summing the three vertex equations on that triangle shows that
the sum of its six crossing edges is zero; the equations at the
remaining two vertices then make their joining edge zero, since
\(2\) is invertible in \(\mathbb F_{163}\). That edge is disjoint from \(e\).
We have proved that the exact zero set is a singleton, two
adjacent edges, or a three-edge path with \(e\) its middle edge.

We may permute the five vertices in this cup calculation.
Here is the geometric map establishing that assertion.
The ordered configuration space of four points in \(\mathbf C\)
has the product decomposition
\[
 (z_1,z_2,z_3,z_4)\longmapsto
 \left(z_1,z_2-z_1,
       \frac{z_3-z_1}{z_2-z_1},
       \frac{z_4-z_1}{z_2-z_1}\right)
 \in\mathbf C\times\mathbf C^\times\times M_{0,5}.
\]
The five points in the last factor are \(0,1,u,v,\infty\).
Consequently \(P_4=\mathbb Z\langle c_4\rangle\times\pi_1(M_{0,5})\),
where \(c_4\) is the full twist.
Permuting marked points and restoring three of them to
\(0,1,\infty\) gives actual automorphisms of \(M_{0,5}\).
For example its adjacent transpositions are represented in
\((u,v)\) coordinates by
\[
 (1-u,1-v),\quad (1/u,v/u),\quad (v,u),\quad
 \left(\frac{u(1-v)}{u-v},1-v\right).
\]
A small collision loop for the pair \(ij\), \(i,j\leq4\), has
character exponent \(\theta_{ij}\). For the pair \(i5\) it is the
full twist on the complementary three finite labels, with
exponent \(-\sum_{j\ne i}\theta_{ij}\) when the full twist has
exponent zero. Thus these automorphisms permute exactly the
ten coordinates \eqref{eq-aq-finite-balanced-edges}.
Their pullbacks on group cohomology preserve cup products.
A nontrivial-character cocycle kills the center: apply its
cocycle equation to \(gc_4=c_4g\) and choose \(g\) with
\(\chi(g)\ne1\). It therefore descends to \(\pi_1(M_{0,5})\).
The projection to that factor has a section, so pullback of its
\(H^2\) is injective. This proves the claimed permutation
invariance of cup relations. Each nontrivial \(H^1\) line is
one-dimensional, so changing a nonzero basis only rescales its
cup column by a nonzero scalar.

For a singleton zero edge, move it to \(34\).
The two characters are on \(L_4,L_3\).
Write their free parameters as \((a,b),(c,d)\) and put
\(p_0=(ab)^{-1},q_0=(cd)^{-1}\).
The other nine edges are nonzero, giving
\[
             a,b,ab,c,d,cd,ac,bd,abcd\ne1.
\]
Use the cocycles with free-generator values \((0,1)\).
Their translations and heads are
\[
\begin{array}{c|cccccc}
 &A&B&C&D&E&F\\ \hline
 u&0&p_0&0&1&0&0\\
 v&0&0&q_0&0&1&0\\
 \chi&a&p_0&1&b&1&1\\
 \psi&c&1&q_0&1&d&1 .
\end{array}
\]
A zero cup class gives a lift with multiplication law
\begin{equation}
\begin{split}
 &(v,w,z;\alpha,\beta)(V,W,Z;\alpha',\beta')\\
 &\quad=(v+\alpha V,w+\beta W,\,
 z+\alpha\beta Z+\beta vW;\alpha\alpha',\beta\beta').
\end{split}
\label{eq-aq-finite-heisenberg-law}
\end{equation}
The multiplication law is represented by
\[
 \begin{pmatrix}\alpha\beta&\beta v&z\\0&\beta&w\\0&0&1\end{pmatrix}.
\]
A function \(z(g)\) is the missing coordinate of a homomorphism precisely
when \(z(gh)=z(g)+\chi(g)\psi(g)z(h)+u(g)\psi(g)v(h)\).
This is the equation \(\delta z=u\cup v\) in characteristic two.
For a sum of cups, keep one pair of translation coordinates for each
summand and put \(\sum_r t_r\psi_r(g)u_r(g)v_r(h)\) in the last coordinate.
Associativity follows by placing the \(\psi_r\) on a middle diagonal,
\(t_r\psi_r u_r\) in the first row, and \(v_r\) in the last column.
For three generator images \(U,V,W\), the inhomogeneous last-coordinate
term for one unweighted cup is therefore
\begin{equation}\label{eq:finite-cup-triple-cross-term}
 C(U,V,W)=\psi(U)u(U)v(V)+\psi(U)\psi(V)u(U)v(W)
              +\theta(U)\psi(V)u(V)v(W).
\end{equation}
Its linear term is \(z_U+\theta(U)z_V+\theta(U)\theta(V)z_W\).
If two words have identical heads and translations, the last coordinate
of their quotient is the sum of their last coordinates.
Let \(z_A,\ldots,z_F\) be its central generator coordinates.
Conjugation by a translation \(s\) in the last coordinate replaces
\(z_g\) by \(z_g+(1+\theta(g))s\).  Choosing \(s=z_D/(1+b)\) permits \(z_D=0\),
since \(b\ne1\). The product \(BDA\) has translations zero, heads
\((1,c)\), and a central coordinate \(Z_1\).
Its commutation with \(D\) gives \((1+b)Z_1=0\).
Commutation with \(A\) then gives \((1+c)z_A=0\).
Thus \(Z_1=z_A=0\), and its product formula gives \(z_B=0\).
The relation \([C,D]=1\) now yields
\[
                    (1+b)z_C=q_0,
\]
so \(z_C\ne0\). The triple product \(CEA\) has translations zero,
heads \((a,1)\), and central coordinate \(Z_2=z_C+q_0z_E\).
Its commutation with \(C,A\) gives
\[
       (1+a)z_C=(1+q_0)Z_2,\qquad (1+ac)Z_2=0.
\]
The first makes \(Z_2\ne0\), contradicting the second.
Hence the sole cup is nonzero.

For two adjacent zero edges, move them to \(12,23\).
The total heads are
\[
       \theta=(1,a,b,1,c,(abc)^{-1}),\qquad
                  a,b,c,ab,bc,abc\ne1.
\]
There are exactly two cross-component cups, for edges \(23,12\).
Give them coefficients \(t,u\), respectively.
Choose the following nonzero cocycle representatives:
\begin{equation}
\begin{array}{c|cccccc}
 &A&B&C&D&E&F\\ \hline
 u_{23}&1&0&1&0&0&0\\
 \chi_{23}&1&1&c^{-1}&1&c&1\\
 v_{23}&0&0&bc&0&0&1\\
 \psi_{23}&1&a&bc&1&1&(abc)^{-1}\\ \hline
 u_{12}&0&0&b&0&0&1\\
 \chi_{12}&1&a&b&1&1&(ab)^{-1}\\
 v_{12}&0&0&0&1&1&0\\
 \psi_{12}&1&1&1&1&c&c^{-1}.
\end{array}
\label{eq-aq-finite-adjacent-cocycle-table}
\end{equation}
They are pullbacks under \(\pi_3,\pi_2\) for the first pair and
\(\pi_2,\pi_1\) for the second; their free commutator values are
nonzero because \(a,c\ne1\).
For a central lift of the sum of cups, let \(R_1,R_2,R_3,R_7\)
be the central values of the relators
\[
 BDA(ABD)^{-1},\quad BDA(DAB)^{-1},\quad
 CEA(ACE)^{-1},\quad EFD(DEF)^{-1}.
\]
Using \eqref{eq-aq-finite-heisenberg-law} with the sum of the
two cross terms gives the complete formulas
\begin{equation}
\begin{aligned}
 R_1&=(1+a)z_A,\\
 R_2&=(1+a)(z_A+z_D),\\
 R_3&=(1+bc)z_A+bc\,t,\\
 R_7&=(1+(ab)^{-1})z_D+u.
\end{aligned}
\label{eq-aq-finite-four-relator-identities}
\end{equation}

The full inhomogeneous word calculation is
\begin{equation}\label{eq:finite-cup-adjacent-word-cross-terms}
\begin{array}{c|rrrrrrr}
 &BDA&ABD&DAB&CEA&ACE&EFD&DEF\\ \hline
u_{23}\cup v_{23}&0&0&0&0&bc&0&0\\
u_{12}\cup v_{12}&0&0&0&b&b&1&0.
\end{array}
\end{equation}
The first row's only term is the \(A,C\) cross term in \(ACE\), equal to \(bc\).
In the second row, \(CEA\) and \(ACE\) each contribute \(b\), which cancel in
their difference.  The \(F,D\) contribution in \(EFD\) is
\(\theta(E)\psi_{12}(F)u_{12}(F)v_{12}(D)=c c^{-1}=1\).
These are direct substitutions in \eqref{eq:finite-cup-triple-cross-term}.

For an explicit verification, the linear central terms of
\(BDA\) are \(z_B+az_D+az_A\), whereas those of \(ABD,DAB\)
are \(z_A+z_B+az_D\) and \(z_D+z_A+z_B\).
Their cup terms are zero.
The central linear terms of \(CEA,ACE\) differ by
\((1+bc)z_A\); the first cup contributes \(bc\,t\) and the
second contributes zero to their difference.
Finally those of \(EFD,DEF\) differ by
\((1+(ab)^{-1})z_D\); the second cup contributes \(u\) and the
first contributes zero. This checks every term of
\eqref{eq-aq-finite-four-relator-identities}.
Their vanishing forces \(z_A=z_D=0\) and then \(t=u=0\).

For a three-edge path, move its middle edge to \(12\) and its
other edges to \(14,23\). This is the specialization \(b=1\):
\[
          \theta=(1,a,1,1,c,(ac)^{-1}),\qquad a,c,ac\ne1.
\]
There is one additional cup, for edge \(14\), with coefficient \(v\):
\[
\begin{array}{c|cccccc}
 &A&B&C&D&E&F\\ \hline
 u_{14}&1&1&0&0&0&0\\
 \chi_{14}&1&a&1&a^{-1}&1&1\\
 v_{14}&0&0&0&0&c&1\\
 \psi_{14}&1&1&1&a&c&(ac)^{-1}.
\end{array}
\]
The extra pair is pulled back from \(\pi_4,\pi_1\), with free cocycle
values \((1,0),(0,1)\), respectively.  Its free commutator values are
\(1+a^{-1}\) and \(1+a\), so both classes are nonzero.  Its inhomogeneous
contributions on the seven words in
\eqref{eq:finite-cup-adjacent-word-cross-terms} are \((0,0,0,0,c,0,0)\):
only the \(A,E\) cross term in \(ACE\) contributes.
Its contributions to \(R_1,R_2,R_7\) are zero, as the same
product formula shows. The fourth formula becomes
\(R_7=(1+a^{-1})z_D+u\), while the first two are unchanged.
Thus their vanishing still gives \(u=0\), the middle-edge
coefficient. The unused third equation is
\(R_3=(1+c)z_A+c(t+v)\).
The three configurations prove the lemma.
\end{proof}
\space
\section{Uniform cancellation of the finite cup defect}
\label{sec:finite-uniform-cup-cancellation}
Retain the notation and five quotient maps of Section~\ref{sec:finite-dominating-cup}.

\begin{lemma}[Uniform cup cancellation]

\label{lem-aq-finite-uniform-cup-cancellation}
Let \(\mathcal K:\mu^2\to k\) be symmetric and satisfy
\[
 \mathcal K(1,v)=\mathcal K(u,1)=\mathcal K(u,u^{-1})=0.
\]
For a cocycle \(u\) of weight \(\chi\), set
\[
 \kappa_u(U,V)=(1+\chi(V))u(U)+(1+\chi(U))u(V).
\]
Fix a total character \(\Theta:P_4\to\mu\), and let \(u_n,v_n\)
have respective weights \(\chi_n,\psi_n\) with
\(\chi_n\psi_n=\Theta\).  Put
\[
 \mathcal P=((D,F),(AB,EF),(A,D),(A,DE),(BD,F))
\]
and
\[
 \mathcal D_{\mathcal K}(u_n,v_n)=
 \sum_{(U,V)\in\mathcal P}
 \mathcal K(\Theta(U),\Theta(V))
       \kappa_{u_n}(U,V)\kappa_{v_n}(U,V).
\]
Every cohomological relation
\(\sum_n t_n[u_n\cup v_n]=0\) implies
\(\sum_n t_n\mathcal D_{\mathcal K}(u_n,v_n)=0\).
\end{lemma}

\sourcecredit{The statement and complete quotient-table argument are
\cite[Lemma~36.10]{C5AArithmeticQuotient2026}.
The proof gives all five quotient rows and every exceptional case,
displays the actual ordered quotient pairs, and makes the reduction of
the cohomological relation explicit.}
\subsection{The quotient-word computation}

\subsubsection{Cohomological invariance and normalization}

A principal cocycle is \(u(g)=(\chi(g)-1)t\).  Substitution gives
\begin{equation}\label{eq:finite-cup-principal-kappa}
 \kappa_u(U,V)=0
\end{equation}
because the two equal products cancel in characteristic two.
Thus \(\kappa\), and therefore \(\mathcal D_{\mathcal K}\), depends
only on the degree-one classes in its two arguments and is bilinear
in those classes.  If an individual weight is trivial, then
\(\kappa_u=0\) directly, whether or not its class is zero.

On a free group with weight \(a=\chi(x),b=\chi(y)\), put
\begin{equation}\label{eq:finite-cup-free-normalization}
 Q(u)=\kappa_u(x,y)=(1+b)u(x)+(1+a)u(y).
\end{equation}
For a nontrivial character, this nonzero linear functional on the
two-dimensional cocycle space has as kernel exactly the principal
line \(k(a-1,b-1)\).  It therefore identifies the one-dimensional
\(H^1\) with \(k\).  In particular \(Q(u)\ne0\) for every nonzero
class, including the specializations \(a=1\) or \(b=1\).

The orientation of two distinct components creates no problem.
For \(w(g)=u(g)v(g)\), the cocycle identities give
\[
 w(gh)=w(g)+\chi(g)\psi(g)w(h)
        +u(g)\psi(g)v(h)+v(g)\chi(g)u(h).
\]
Hence the sum of the two ordered cups is a coboundary:
\begin{equation}\label{eq:finite-cup-symmetry}
 [u\cup v]=[v\cup u]
       \quad\text{in characteristic two}.
\end{equation}
The value of \(\mathcal D_{\mathcal K}\) is also unchanged by swapping
the two factors, by its definition.

\subsubsection{The complete 25-entry word table}

For any cocycle, \(\kappa(1,g)=\kappa(g,g)=\kappa(g,g^{-1})=0\).
The last identity follows from
\(u(g^{-1})=\chi(g)^{-1}u(g)\) in characteristic two.
Also \(\kappa(y,x)=\kappa(x,y)\).
For clarity, the actual ordered images of all five pairs are listed
before evaluating \(\kappa\).  Write
\(b=x^{-1}y^{-1}\) and \(z=y^{-1}x^{-1}\).
Using \(xb=zx=y^{-1}\) and \(by=yz=x^{-1}\), the quotient maps give
\begin{equation}\label{eq:finite-cup-ordered-quotient-pairs}
\begin{array}{c|ccccc}
 & (D,F)&(AB,EF)&(A,D)&(A,DE)&(BD,F)\\ \hline
\pi_1&(x,y)&(1,x^{-1})&(1,x)&(1,y^{-1})&(x,y)\\
\pi_2&(1,y)&(x,y)&(1,1)&(1,1)&(x,y)\\
\pi_3&(1,1)&(x,y)&(x,1)&(x,y)&(1,1)\\
\pi_4&(y,1)&(y^{-1},1)&(x,y)&(x,y)&(x^{-1},1)\\
\pi_5&(y,x)&(y^{-1},y^{-1})&(x,y)&(x,x^{-1})&(x^{-1},x).
\end{array}
\end{equation}
Every entry follows by multiplying the two given free words in their
displayed order.  Therefore a cocycle inflated through row \(i\)
has its five \(\kappa\)-values equal to \(Q(u)\) times row \(i\) of
the matrix
\begin{equation}\label{eq-aq-finite-pentagon-commutator-table}
 S=\begin{pmatrix}
 1&0&0&0&1\\
 0&1&0&0&1\\
 0&1&0&1&0\\
 0&0&1&1&0\\
 1&0&1&0&0
 \end{pmatrix}.
\end{equation}
This calculation includes all character specializations.  In
particular, no division by \(1+\chi(x)\), \(1+\chi(y)\), or a
product-minus-one has occurred.

If both weights lie on the same component, both cocycles can be
inflated through that row, up to principal cocycles.  There are two
potential contributions.  For rows 1--4 the actual two pairs in
\eqref{eq:finite-cup-ordered-quotient-pairs} are both \((x,y)\); for row 5 they
are \((y,x)\) and \((x,y)\).  The total character also factors
through the same quotient.  Symmetry of \(\mathcal K\) therefore
makes the two scalar \(\mathcal K\)-values equal.  The two products
of \(\kappa\)-values are both \(Q(u)Q(v)\), and their sum is zero
in \(k\).  Thus
\begin{equation}\label{eq:finite-cup-same-component-defect}
 \mathcal D_{\mathcal K}(u,v)=0
       \quad\text{for two weights on the same component}.
\end{equation}

The cup itself also vanishes for two such component classes:
both inflate from \(F_2\), whose degree-two cohomology is zero because
a wedge of two circles is a classifying space.

\subsubsection{Distinct components and complementary triangles}

Suppose now that both classes are nonzero, both weights nontrivial,
and the weights lie on different components \(L_i,L_j\).
The total exponent vector \(\theta\) has \(\theta_{ij}=0\) and the
decomposition for \(e=\{i,j\}\) is the unique one in
\eqref{eq-aq-finite-component-sums}.
The supports of two different rows of \(S\) intersect in one column
exactly for the five pairs
\[
 e\in\{12,23,34,45,15\}.
\]
For the other five edges, \(\mathcal D_{\mathcal K}(u,v)=0\)
identically.

For the five possible nonzero cases, put
\(\Theta_{ab}=\zeta^{\theta_{ab}}\).
The table below gives the unique shared column, its two total-character
arguments after using \(\theta_e=0\), and the third complementary
edge.  The entry in \(\mathcal D\) is the displayed \(\mathcal K\)
value times \(Q(u)Q(v)\).
\begin{equation}\label{eq-aq-finite-complementary-triangles}
\begin{array}{c|c|c|c}
e&\text{shared pair}&\mathcal K\text{ arguments}&
       \text{third complementary edge }h\\ \hline
15&(D,F)&(\Theta_{23},\Theta_{34})&24\\
23&(AB,EF)&(\Theta_{45},\Theta_{15})&14\\
45&(A,D)&(\Theta_{12},\Theta_{23})&13\\
34&(A,DE)&(\Theta_{12},\Theta_{15})&25\\
12&(BD,F)&(\Theta_{45},\Theta_{34})&35
\end{array}
\end{equation}
Here are the substitutions that are not immediate from the pair.
For \(e=23\), the vertex equations and
\eqref{eq:finite-cup-complementary-triangle} give
\[
 \theta_{12}+\theta_{13}=\theta_{45},\qquad
 \theta_{24}+\theta_{34}=\theta_{15}.
\]
For \(e=34\), they give
\(\theta_{23}+\theta_{24}=\theta_{15}\), and for \(e=12\) they give
\(\theta_{13}+\theta_{23}=\theta_{45}\).
For example,
\(\theta_{12}+\theta_{13}=
-(\theta_{14}+\theta_{15})=\theta_{45}\) when \(\theta_{23}=0\).
The other equalities follow by the same displayed vertex equation
at the appropriate label, so no additional character relation is used.

In every row the two displayed edges and \(h\) are exactly the
three edges disjoint from \(e\), and
\eqref{eq:finite-cup-complementary-triangle} gives
\begin{equation}\label{eq:finite-cup-complementary-product}
 \alpha\beta\Theta_h=1
\end{equation}
for the two displayed multiplicative arguments \(\alpha,\beta\).
If any edge disjoint from \(e\) is zero, then either
\(\alpha=1\), \(\beta=1\), or \(\Theta_h=1\).
The first two alternatives kill \(\mathcal K\) by its unit
conditions; the third makes \(\beta=\alpha^{-1}\) and kills it by
its inverse-pair condition.  We have proved the pointwise implication
\begin{equation}\label{eq:finite-cup-nondominating-defect}
 \text{some zero edge is disjoint from }e
 \quad\Longrightarrow\quad
 \mathcal D_{\mathcal K}(u,v)=0.
\end{equation}
Together with the five identically zero rows, this is valid for
every distinct-component pair, without any restriction on the other
zero edges or on whether the total character is itself on a component.

\subsection{Proof of uniform cup cancellation, including all total characters}

\begin{proof}[Proof of Lemma~\ref{lem-aq-finite-uniform-cup-cancellation}]
First discard for purposes of \(\mathcal D\) any term with an
individual trivial weight or an individual zero cohomology class:
its \(\mathcal D\)-value is zero by
\eqref{eq:finite-cup-principal-kappa} and the direct trivial-weight calculation.
Every remaining individual weight is nontrivial and lies on one of
the five components, by the rank-one cohomology calculation.
In particular every such weight is trivial on the full twist.
Directly, if a central element \(z\) satisfies \(\chi(z)\ne1\), the equation
on \(zg=gz\) gives \((\chi(z)-1)u(g)=(\chi(g)-1)u(z)\), so
\(u(g)=(\chi(g)-1)u(z)/(\chi(z)-1)\) is principal.
If the total character is not trivial there, no remaining term
exists and the required sum is already zero.

Assume henceforth that the total character has a balanced exponent
vector \(\theta\).  Two weights on the same component contribute zero
by \eqref{eq:finite-cup-same-component-defect}.  For distinct-component pairs,
the preceding tables apply.  If the formulation allows individual
weights in \(k^\times\) rather than explicitly in \(\mu\), these
particular weights still belong to \(\mu\): if
\(\chi\in T_i,\psi\in T_j,i\ne j\), and \(\chi\psi=\Theta\), then
\(\chi^{163}=\psi^{-163}\in T_i\cap T_j=\{1\}\).
Thus their values are 163rd roots of unity, exactly \(\mu\).
The additive decompositions used in the tables are consequently
valid in that interpretation as well.

Suppose first that \(\theta=0\), so \(\Theta=1\).  Every coefficient in
the defining sum is then \(\mathcal K(1,1)=0\), which proves the assertion
directly.  The component description gives the same conclusion: two nontrivial weights on distinct
components cannot have product 1, since that would put either weight
in their intersection.  All contributions are therefore zero.

Next suppose that \(0\ne\theta\in L_\ell\).
For a distinct-component pair \(\chi\in L_i,\psi\in L_j\), both
nonzero, the label \(\ell\) cannot equal \(i\) or \(j\).
For example, if \(\theta\in L_i\), then
\(\psi=\theta-\chi\in L_i\cap L_j=0\), a contradiction.
Hence \(\ell\) lies among the three labels complementary to
\(e=\{i,j\}\).  Edges from \(\ell\) to either of the other two
complementary labels are zero.  They are disjoint from \(e\), so
\eqref{eq:finite-cup-nondominating-defect} makes this term zero too.
Thus whenever the total character belongs to any component, every
individual \(\mathcal D\)-value is zero.  No assertion about cups
having a trivial-weight factor is needed in this case.

It remains to consider \(\theta\ne0\) off all components.
Here a cup with an individual trivial weight has zero cohomology
class: its other weight is \(\Theta\), whose degree-one cohomology
is zero.  A term with any zero degree-one class has zero cup class
as usual.  Two nonzero individual classes cannot have both weights
on the same component, since their total would then be on that
component.  The original relation therefore reduces, in cohomology,
to the cups of nonzero weights on distinct components.
This justifies removal of the earlier zero \(\mathcal D\)-terms
from the cohomological relation in precisely the case where that
removal is used.

For each zero edge \(e=\{i,j\}\), choose once and for all nonzero
classes \(u_e,v_e\) in the unique weights of
\eqref{eq-aq-finite-component-sums}, with a fixed order of the endpoints.
Every remaining term of the original relation belongs to exactly
one such edge.  By one-dimensionality, and by
\eqref{eq:finite-cup-symmetry} if its endpoints were reversed, there are
scalars \(a_n,b_n\in k\) such that
\[
 [u_n\cup v_n]=a_n b_n[u_e\cup v_e],\qquad
 \mathcal D_{\mathcal K}(u_n,v_n)
       =a_n b_n\mathcal D_{\mathcal K}(u_e,v_e).
\]
The second equality follows from the already proved bilinearity and
principal invariance, not from an unproved assertion about degree-two
cohomology.  Define
\[
 T_e=\sum_{n\,\text{belonging to }e}t_n a_n b_n.
\]
Then the assumed relation is
\[
 \sum_{e\in Z(\theta)}T_e[u_e\cup v_e]=0.
\]
Lemma~\ref{lem-aq-finite-dominating-cup} gives
\(T_e=0\) for every dominating edge.
For each other zero edge there is a disjoint zero edge, so
\eqref{eq:finite-cup-nondominating-defect} gives
\(\mathcal D_{\mathcal K}(u_e,v_e)=0\).
Finally,
\[
 \sum_n t_n\mathcal D_{\mathcal K}(u_n,v_n)
  =\sum_{e\in Z(\theta)}
       T_e\mathcal D_{\mathcal K}(u_e,v_e)=0.
\]
All terms vanish for one of the two reasons just established.  This
covers every total character and all specializations of the individual
characters, proving uniform cup cancellation.
\end{proof}

\space
\section{Equivariant quadratic separation in exponent four}
\label{sec:finite-quadratic-separation}

Retain
\[
 k=\mathbb F_{2^{162}},\qquad
 \mu=\{\zeta\in k^\times:\zeta^{163}=1\}.
\]
The field \(k\) contains all \(163\)-rd roots of unity, and
\(X^{163}-1\) has distinct roots in \(k\).
For a character \(\theta:A_0\to\mu\), write \(k_\theta\)
for the additive group of \(k\) with action
\[
                             a\cdot t=\theta(a)t.
\]
A linear form of weight \(\chi\) means a map
\(\ell:V\to k\), linear over \(\mathbb F_2\), satisfying
\[
                         \ell(av)=\chi(a)\ell(v).
\]
Equivalently, it is the restriction to \(V\) of a \(k\)-linear
coordinate form on \(k\otimes_{\mathbb F_2}V\) with that
evaluation property. If one instead uses the usual
contragredient action on the dual, its eigencharacter is
\(\chi^{-1}\); the evaluation convention here makes the
product of the two weights equal to the output character.

\begin{lemma}[Equivariant quadratic separation]
\label{lem-aq-finite-quadratic-separation}\label{lem:finite-quadratic-separation}
Let \(F\) be a finite group of nilpotency class at most two
and exponent dividing four. Let an odd abelian group \(A_0\)
of exponent \(163\) act on \(F\). Put
\[
                 C=F^2,\qquad V=F/C,
\]
where \(F^2\) is the subgroup generated by all squares.
Then \(C\) is central elementary abelian, and the equivariant
homomorphisms \(C\to k_\theta\), as \(\theta\) varies, separate
the elements of \(C\).

For any such homomorphism, the pushout extension of \(V\)
by \(k_\theta\) has an equivariant presentation with cocycle
\[
              B(v,w)=\sum_i t_i\ell_i(v)m_i(w),
              \qquad t_i\in k,\qquad \chi_i\psi_i=\theta,
\]
where \(\ell_i,m_i\) have weights \(\chi_i,\psi_i\).
Its complete square map is
\[
                        q(v)=\sum_i t_i\ell_i(v)m_i(v).
\]
No finiteness assumption on \(A_0\) itself is required.
\end{lemma}

\sourcecredit{The central-extension classification by the full square map and the bilinear factor-set construction are classical; see Pakianathan--Yal\c{c}\i n, \cite[Proposition~2.2, Lemma~2.3 and Corollary~2.4, pp.~6083--6084]{PakianathanYalcin2007}. The equivariant separation statement is \cite[Lemma~36.11]{C5AArithmeticQuotient2026}. The proof below derives the finite-action reduction and the section correction explicitly, including the zero pushout map.}

The full square map is needed: its polarization alone loses the diagonal terms. The finite combined action image is also essential when the abstract acting group is infinite: an average over an infinite group is not defined.

\begin{proof}\label{proof:finite-quadratic-separation}
\textbf{1. Squares and commutators.}
Use the commutator convention \([x,y]=xyx^{-1}y^{-1}\).
The class-two power formula gives
\[
                      (xy)^4=x^4y^4[y,x]^6.
\]
For completeness, this follows by successively moving
\(y\) past \(x\) in the product: the central commutator
appears \(1+2+3=6\) times.
Both \(x^4\) and \(y^4\) are one, and every element of
\(F\), including \([y,x]\), has fourth power one.
Thus \([y,x]^6=1\) and \([y,x]^4=1\), whence
\[
                               [x,y]^2=1.
\]
Again using centrality of commutators,
\[
                               [x^2,y]=[x,y]^2=1.
\]
Every square is therefore central and has order dividing
two. The subgroup \(C\) generated by those squares is a
central elementary abelian group.

The quotient \(V=F/C\) has exponent dividing two.
Any group of exponent two is abelian: for its elements
\(u,v\), one has \(uv=(uv)^{-1}=v^{-1}u^{-1}=vu\).
Consequently \(V\) is also a finite elementary abelian group.
We henceforth use the additive \(\mathbb F_2\)-vector-space
structures on \(C\) and \(V\).
Both are preserved by the given action.

The square of a lift depends only on its class in \(V\):
if \(c\in C\), then
\[
                              (fc)^2=f^2c^2=f^2.
\]
This defines an \(A_0\)-equivariant square map
\[
                         q_F:V\longrightarrow C,\qquad
                         q_F(fC)=f^2.
\]
The commutator also descends to an alternating bilinear
map \(V\times V\to C\). Its relation to \(q_F\) is
\[
 q_F(v+w)=q_F(v)+q_F(w)+[\widetilde v,\widetilde w],
\]
where the commutator is written additively in \(C\).
The sign is immaterial here because its order divides two.

\textbf{2. Finite actions and separation.}
Although \(A_0\) may be infinite, its action on the finite
group \(F\) factors through a finite image
\[
                         \Gamma_F\leq\operatorname{Aut}(F).
\]
This image is abelian of exponent dividing \(163\), so
its order is a power of \(163\), in particular odd.
All representations used for separation can be taken
over this actual finite image.

Consider the \(k\)-vector space
\[
                         C_k=k\otimes_{\mathbb F_2}C.
\]
Every operator from \(\Gamma_F\) has minimal polynomial
dividing \(X^{163}-1\). That polynomial splits into
distinct linear factors over \(k\), so each operator is
diagonalizable. The operators commute. By successively
decomposing into eigenspaces, which are preserved by the
remaining commuting operators, one gets a simultaneous
eigenbasis. Each joint eigenspace has a character
\(\theta:\Gamma_F\to\mu\).

The map \(C\to C_k\), \(c\mapsto1\otimes c\), is injective:
an \(\mathbb F_2\)-basis of \(C\) becomes a \(k\)-basis of
\(C_k\). Given \(0\ne c\in C\), some coordinate of
\(1\otimes c\) in a simultaneous eigenbasis is nonzero.
The corresponding coordinate projection
\[
                              C_k\longrightarrow k_\theta
\]
is equivariant and does not kill \(1\otimes c\).
Its restriction to \(C\), with \(\theta\) pulled back to
\(A_0\), is the required equivariant homomorphism.
Applying this to a difference of two elements proves
separation of all elements.

\textbf{3. The actual pushout, including nonsurjective and zero maps.}
Fix any equivariant homomorphism
\[
                               \lambda:C\longrightarrow k_\theta.
\]
No surjectivity is assumed.
The pushout group is explicitly
\[
 E_\lambda=(F\times k)/
       \{(c,-\lambda(c)):c\in C\}.
\]
The subgroup in the denominator is central.
The map \(t\mapsto[(1,t)]\) embeds the additive group
of \(k\), and \([(f,t)]\mapsto fC\) gives the exact
central extension
\begin{equation}
             0\longrightarrow k_\theta
                \xrightarrow{\iota} E_\lambda
                \longrightarrow V\longrightarrow0.
 \label{eq:finite-quadratic-pushout}
\end{equation}
Indeed, an element \((1,t)\) lies in the displayed
denominator only when \(t=0\), and a class in the
kernel of the projection can be written uniquely in
the form \(\iota(t)\).
The diagonal action
\[
                       a\cdot[(f,t)]=[(af,\theta(a)t)]
\]
is well defined by equivariance of \(\lambda\).
The group \(E_\lambda\) is finite, of class at most two
and exponent dividing four.

For this fixed map, use the finite combined image
\[
 \Gamma=\operatorname{im}\!\left(
       A_0\longrightarrow\operatorname{Aut}(F)\times\mu
                              \right),
 \qquad a\longmapsto(a|_F,\theta(a)).
\]
Its order is odd and its exponent divides \(163\).
It acts on the entire extension
\eqref{eq:finite-quadratic-pushout}.
This combined image also handles a zero map with a
character that does not factor through \(\Gamma_F\).
All averages below are over the finite group \(\Gamma\),
never over \(A_0\).

\textbf{4. An ordered-lift section gives a bilinear cocycle.}
Choose an \(\mathbb F_2\)-basis \(e_1,\ldots,e_r\) of \(V\)
and choose lifts \(u_1,\ldots,u_r\) in \(E_\lambda\).
For \(v=\sum_i v_ie_i\), with \(v_i\in\{0,1\}\), put
\[
                           s_0(v)=u_1^{v_1}\cdots u_r^{v_r}.
\]
Identify the central kernel with the additive group of \(k\),
and write
\[
             u_i^2=\iota(q_i),\qquad
             [u_j,u_i]=\iota(b_{ji})\quad(i<j).
\]
Reordering \(s_0(v)s_0(w)\) into the displayed basis order
gives
\begin{equation}
 \begin{gathered}
 s_0(v)s_0(w)=\iota(B_0(v,w))s_0(v+w),\\
 B_0(v,w)=\sum_i q_iv_iw_i+
                      \sum_{i<j}b_{ji}v_jw_i.
 \end{gathered}
 \label{eq:finite-quadratic-initial-cocycle}
\end{equation}
The first sum records the carries \(u_i^2\); the second
records moving a right-hand \(u_i\) past a left-hand
\(u_j\) with \(j>i\).
All correction terms are central, so no additional
commutators appear.

Thus \(B_0:V\times V\to k\) is bilinear over \(\mathbb F_2\).
It is a normalized cocycle:
\[
 B_0(v,w)+B_0(v+w,z)
                 =B_0(w,z)+B_0(v,w+z),
\]
as follows by expanding both sides using bilinearity.
Its diagonal terms have been retained; they encode
squares even when the commutator pairing is zero.

\textbf{5. An explicit averaging correction makes the section equivariant
and keeps its cocycle bilinear.}
For \(a\in\Gamma\), define the normalized function
\(\eta_a:V\to k\) by
\[
                     a\,s_0(v)=\iota(\eta_a(v))s_0(av).
\]
The action law implies
\begin{equation}
                       \eta_{ab}(v)
                         =\theta(a)\eta_b(v)+\eta_a(bv).
 \label{eq:finite-quadratic-section-defect}
\end{equation}
Compatibility of the action with multiplication, using
\eqref{eq:finite-quadratic-initial-cocycle}, gives
\begin{equation}
 B_0(av,aw)=\theta(a)B_0(v,w)
                    +\eta_a(v)+\eta_a(w)+\eta_a(v+w).
 \label{eq:finite-quadratic-defect-boundary}
\end{equation}
Both formulas concern the actual action on \(E_\lambda\),
not just its induced action on an extension class.

Let \(m=|\Gamma|\), viewed as a nonzero element of \(k\),
and put
\[
                 t(v)=m^{-1}\sum_{b\in\Gamma}
                                      \theta(b)^{-1}\eta_b(v).
\]
Here \(m=1\) in characteristic two because \(m\) is odd;
the inverse notation records exactly why averaging is valid.
Using \eqref{eq:finite-quadratic-section-defect}
with the product \(ba\) gives
\[
                         \eta_b(av)
                            =\eta_{ba}(v)+\theta(b)\eta_a(v).
\]
Reindexing the sum by \(b\mapsto ba\), and using
\(\theta(ba)=\theta(b)\theta(a)\), yields
\begin{equation}
                             t(av)=\theta(a)t(v)+\eta_a(v).
 \label{eq:finite-quadratic-t-equivariance}
\end{equation}

Define a new section by
\[
                              s(v)=\iota(t(v))s_0(v).
\]
Equation~\eqref{eq:finite-quadratic-t-equivariance}
shows exactly that \(a\,s(v)=s(av)\).
The section is therefore \(\Gamma\)-equivariant.
Its cocycle is
\[
                       B(v,w)=B_0(v,w)+t(v)+t(w)+t(v+w).
\]
Averaging \eqref{eq:finite-quadratic-defect-boundary}
gives the more informative identity
\begin{equation}
                     B(v,w)=m^{-1}\sum_{a\in\Gamma}
                                   \theta(a)^{-1}B_0(av,aw).
 \label{eq:finite-quadratic-averaged-cocycle}
\end{equation}
Every summand is bilinear, so \(B\) remains bilinear.
The equivariant section, or direct reindexing in
\eqref{eq:finite-quadratic-averaged-cocycle}, gives
\[
                             B(av,aw)=\theta(a)B(v,w).
\]

Consequently the map
\[
                 k\times V\longrightarrow E_\lambda,\qquad
                       (z,v)\longmapsto\iota(z)s(v)
\]
is an equivariant extension isomorphism when \(k\times V\)
has multiplication and action
\begin{equation}
 \begin{gathered}
 (z,v)(z',w)=(z+z'+B(v,w),v+w),\\
                 a(z,v)=(\theta(a)z,av).
 \end{gathered}
 \label{eq:finite-quadratic-model}
\end{equation}
This proves equivariant representation of the actual
pushout, not merely invariance of its cohomology class.

\textbf{6. Resolve the bilinear cocycle into the required weights.}
Extend \(B\) uniquely to a \(k\)-bilinear form on
\[
                         V_k=k\otimes_{\mathbb F_2}V.
\]
The extension remains equivariant, since the original
identities hold on the spanning subset \(V\).
By the same simultaneous-diagonalization argument used
for \(C_k\), choose a weight basis \(v_1,\ldots,v_r\)
of \(V_k\), with
\[
                            a v_i=\chi_i(a)v_i.
\]
Let \(\ell_1,\ldots,\ell_r\) be its coordinate forms.
Then
\[
                            \ell_i(av)=\chi_i(a)\ell_i(v).
\]
Write the complete bilinear expansion as
\[
                         B(v,w)=\sum_{i,j}
                                     t_{ij}\ell_i(v)\ell_j(w).
\]
Equivariance evaluated on the basis pair \(v_i,v_j\)
implies
\[
              \bigl(\chi_i(a)\chi_j(a)-\theta(a)\bigr)t_{ij}=0
                                  \qquad(a\in\Gamma).
\]
If \(t_{ij}\ne0\), the field property forces
\(\chi_i\chi_j=\theta\) as characters.
Retain exactly those nonzero terms, rename the two
coordinate forms in each term as \(\ell_i,m_i\), and
pull their characters back to \(A_0\).
This gives precisely
\[
                    B(v,w)=\sum_i t_i\ell_i(v)m_i(w),
                             \qquad\chi_i\psi_i=\theta.
\]
Each individual term is a normalized bilinear cocycle
and has the specified equivariance.
Terms with the same two coordinate forms, including
diagonal terms, are allowed and have not been discarded.

\textbf{7. The full square map.}
By \eqref{eq:finite-quadratic-model}, every lift
\((z,v)\) has square
\[
                            (z,v)^2=(B(v,v),0),
\]
since \(2z=0\) in the additive kernel.
Therefore the square map is
\[
                         q(v)=B(v,v)
                              =\sum_i t_i\ell_i(v)m_i(v).
\]
It agrees with the pushout square map
\(\lambda(q_F(v))\), since a lift \([(f,0)]\) has
square \([(f^2,0)]=[(1,\lambda(f^2))]\).
The formula retains all square information, including
diagonal terms whose polarization is zero.
This proves every stated clause for the original
possibly infinite group \(A_0\).
\end{proof}

\subsection{The quadratic-polynomial proof}

Here is the second construction, starting directly with the square map.
It follows the original polynomial method, with averaging performed over
the finite combined image \(\Gamma\) defined above.
The classification used in this argument is precisely the classical
square-map classification in
\cite[Proposition~2.2 and Lemma~2.3, pp.~6083--6084]{PakianathanYalcin2007}.
We give the required argument, including its equivariant step.

\begin{proof}[Second proof of the equivariant presentation]
Choose an \(\mathbb F_2\)-basis \(e_1,\ldots,e_r\) of \(V\).
Let \(q:V\to k\) be the square map of the pushout and let
\[
 b(v,w)=q(v+w)+q(v)+q(w)
\]
be its commutator polarization. This is alternating and bilinear.
The unique homogeneous quadratic polynomial on
\(V_k=k\otimes_{\mathbb F_2}V\) extending \(q\) is
\[
 \widetilde q\Bigl(\sum_i z_i e_i\Bigr)
   =\sum_i q(e_i)z_i^2+\sum_{i<j}b(e_i,e_j)z_i z_j.
\]
The formula restricts to \(q\) by induction on the number of nonzero
binary coordinates, using the polarization identity. Uniqueness follows
by evaluating a homogeneous quadratic polynomial on each \(e_i\)
and \(e_i+e_j\): these values recover respectively its square
coefficients and mixed coefficients. In particular restriction of these
polynomials to \(V\) is injective, even in characteristic two.
The \(\Gamma\)-equivariance of \(q\) therefore implies
\[
                 \widetilde q(av)=\theta(a)\widetilde q(v)
                 \qquad(a\in\Gamma,\ v\in V_k).
\]

Choose weight coordinates \(\ell_1,\ldots,\ell_r\) on \(V_k\).
Their square and mixed monomials form a basis of the homogeneous
quadratic polynomials. Since the action is diagonal in this basis,
equivariance forces every nonzero monomial coefficient to have
weight \(\theta\). Thus, with repeated factors allowed,
\[
           \widetilde q(v)=\sum_i t_i\ell_i(v)m_i(v),
           \qquad \chi_i\psi_i=\theta.
\]
Define the bilinear cocycle
\[
                       B(v,w)=\sum_i t_i\ell_i(v)m_i(w).
\]
It is equivariant and has diagonal \(q\). We must identify its
extension with the actual pushout, including the action.

Use the ordered-lift bilinear cocycle \(B_0\) of the first proof.
The bilinear difference \(D=B+B_0\) has zero diagonal.
It is therefore alternating and, in characteristic two, symmetric.
Writing \(v=\sum_i v_i e_i\), put
\[
                  h(v)=\sum_{i<j}D(e_i,e_j)v_i v_j.
\]
Expanding the right side gives
\[
                 h(v)+h(w)+h(v+w)=D(v,w).
\]
Changing the ordered-lift section by \(h\) identifies the actual
pushout with the group whose multiplication is
\[
                    (z,v)(z',w)=(z+z'+B(v,w),v+w).
\]
This is the explicit square-map classification in the present
coordinates; no choice of polarization has discarded the squares.

The transported actual action need not yet equal the diagonal action.
Write it as
\[
                    a(z,v)=(\theta(a)z+\eta_a(v),av).
\]
Since \(B\) is equivariant, compatibility with multiplication gives
\(\eta_a(v+w)=\eta_a(v)+\eta_a(w)\); thus each \(\eta_a\)
is linear over \(\mathbb F_2\). The action law gives
\[
              \eta_{ab}(v)=\theta(a)\eta_b(v)+\eta_a(bv).
\]
For \(m=|\Gamma|\), define the linear function
\[
                   t(v)=m^{-1}\sum_{b\in\Gamma}
                                      \theta(b)^{-1}\eta_b(v).
\]
The same change of variable \(b\mapsto ba\) gives
\(t(av)=\theta(a)t(v)+\eta_a(v)\).
Replacing the section by \(t\) makes the action diagonal. Because
\(t\) is linear, its coboundary is zero and the bilinear cocycle
\(B\) remains unchanged. This proves an equivariant isomorphism
of the actual extensions. Squaring yields \(B(v,v)=q(v)\),
including every diagonal term. All sums are over the finite group
\(\Gamma\); the original abstract group \(A_0\) may be infinite.
\end{proof}
\space
\section{The complete pentagon in a finite class-two quotient}
\label{sec:finite-class-two-pentagon}

The square subgroup of the congruence kernel carries the next lift of the finite word. Its equivariant quadratic coordinates turn the actual pentagon defect into a linear combination of cup products. The quotient homomorphism itself makes that combination a coboundary, so the uniform cancellation lemma applies to the whole quotient.

Let \(p=163\), let \(F_2=F(x,y)\), and write
\[
 L=\ker(F_2\longrightarrow(\mathbb Z/p\mathbb Z)^2),\qquad
 \mathcal K_n=\ker(P_n\longrightarrow
                         (\mathbb Z/p\mathbb Z)^{\binom n2}).
\]
Here \(P_n\) is the ordinary pure braid group, all displayed maps
are abelianization modulo \(p\), and
\(\gamma_3(H)=[[H,H],H]\).
Set
\[
 Q_2^{(2)}=F_2/\gamma_3(L)L^4,\qquad
 Q_4^{(2)}=P_4/\gamma_3(\mathcal K_4)\mathcal K_4^4,
 \qquad N^{(2)}=\gamma_3(\mathcal K_4)\mathcal K_4^4.
\]
\begin{theorem}[A finite class-two pentagon]
\label{thm-aq-finite-class-two-pentagon}\label{thm:finite-class-two-pentagon}
The exact Fourier word \(f\) satisfies
\[
 f(y,x)f(x,y)=1,\qquad
 f(z,x)f(y,z)f(x,y)=1,\quad z=(xy)^{-1},
\]
in \(Q_2^{(2)}\), and satisfies the complete pentagon
\begin{equation}
 f(A_{23},A_{34})f(A_{12}A_{13},A_{24}A_{34})f(A_{12},A_{23})
 =f(A_{12},A_{23}A_{24})f(A_{13}A_{23},A_{34})
 \label{eq:class-two-pentagon}
\end{equation}
in \(Q_4^{(2)}\). Its conjugating substitution
\[
 \varphi_f(x)=x,\qquad \varphi_f(y)=f^{-1}yf
\]
is an involutive automorphism of \(Q_2^{(2)}\) fixing \(f\).
The pair \((0,f)\) is a charming shadow with source and target
\(N^{(2)}\); every shadow with this target has this source.
The natural metabelian images, and the nonzero detector, are precisely
those of Theorem~\ref{thm-aq-finite-metabelian-pentagon}.

\end{theorem}
\sourcecredit{The exact lift is \cite[Theorem~36.12]{C5AArithmeticQuotient2026}. Dolgushev--Le--Lorenz's shadow criterion and braid conventions are used at their explicit locators below. The quadratic factor-set method has the classical source credited in Lemma~\ref{lem-aq-finite-quadratic-separation}; the proof also uses the configuration-space and character methods credited in Lemmas~\ref{lem-aq-finite-dominating-cup} and~\ref{lem-aq-finite-uniform-cup-cancellation}. The lifted homomorphism supplies the cup relation needed for the complete pentagon.}

\Needspace{3\baselineskip}
\begin{proof}\label{proof:finite-class-two-pentagon}
\textbf{1. The scalar kernel attached to the exact word.}
Retain the established ring
\[
 \mathcal O_4=(\mathbb Z/4\mathbb Z)[Z]/(1+Z+\cdots+Z^{162}),
 \quad \zeta=Z,\quad k=\mathcal O_4/2\mathcal O_4,
 \quad \mu=\langle\bar\zeta\rangle\subset k^\times.
\]
The injection \(\iota:k\longrightarrow2\mathcal O_4\) doubles
any lift. It is additive and satisfies
\(r\iota(t)=\iota(\bar r t)\).
Write \(\epsilon_{ij}=2e_{ij}\), with
\(e_{ij}\in\{0,1\}\), for the already specified exact coefficients.
The word, with the original increasing order of both indices, is
\[
 f(U,V)=\prod_{i=0}^{p-1}\prod_{j=0}^{p-1}
       \bigl(U^iV^j[U,V]V^{-j}U^{-i}\bigr)^{2e_{ij}}.
\]
Define the finite scalar function
\begin{equation}
 \mathcal H(\alpha,\beta)
       =\sum_{i,j}e_{ij}\alpha^i\beta^j,
       \qquad(\alpha,\beta)\in\mu^2.
 \label{eq:class-two-scalar-kernel}
\end{equation}
Fourier inversion for the original coefficients, followed by injectivity
of \(\iota\), gives
\[
 \mathcal H(\bar\zeta^u,\bar\zeta^v)
  =\frac{\beta_0(u,v)}{(\bar\zeta^u-1)(\bar\zeta^v-1)}
       \quad(uv\ne0),
 \qquad \mathcal H(1,\bar\zeta^v)=\mathcal H(\bar\zeta^u,1)=0,
\]
where
\[
 \beta_0(u,v)=c_0(u)+c_0(v)+c_0(u+v),\qquad
 c_0(0)=0,\qquad c_0(2^j)=\xi^{2^j},
 \quad \xi\in\mathbb F_8,\quad\xi^3+\xi+1=0.
\]
The established order \(\operatorname{ord}_{163}(2)=162\) implies
\(2^{81}=-1\) modulo \(163\). Since \(81\) is divisible by three,
\(c_0(-u)=c_0(u)\), including \(u=0\). Therefore
\(\beta_0(u,-u)=0\). We obtain every hypothesis on the scalar
function in Lemma~\ref{lem-aq-finite-uniform-cup-cancellation}:
\begin{equation}
 \mathcal H(\alpha,\beta)=\mathcal H(\beta,\alpha),\qquad
 \mathcal H(1,\beta)=\mathcal H(\alpha,1)
                  =\mathcal H(\alpha,\alpha^{-1})=0.
 \label{eq:class-two-scalar-vanishing}
\end{equation}
Transporting the established three-cycle coefficient identity through
\(\iota\) also gives, with \(\gamma=(\alpha\beta)^{-1}\),
\begin{equation}
 \mathcal H(\alpha,\beta)
 +\beta^{-1}\mathcal H(\gamma,\alpha)
 +\gamma\mathcal H(\beta,\gamma)=0.
 \label{eq:class-two-scalar-cycle}
\end{equation}
All these identities include arguments equal to one. No division by
two in \(\mathcal O_4\), or by a vanishing scalar, has been made.

\paragraph{2. The finite kernels and their central square subgroups.}
For either quotient under consideration, let \(E\) denote the quotient
and let \(F\) be the image of its congruence kernel \(L\) or
\(\mathcal K_4\). Then
\[
 F\unlhd E,\qquad \gamma_3(F)=1,\qquad F^4=1,
 \qquad E/F=A_0\simeq(\mathbb Z/p\mathbb Z)^d,
\]
where \(d=2\) or \(6\).
Both groups are finite. The congruence kernel has finite index in a
finitely generated group and is finitely generated by the usual coset
rewriting. A class-two group of exponent dividing four generated by
\(r\) elements has normal forms using those generators and their
\(\binom r2\) central pairwise commutators, with finitely many exponent
choices. Thus its quotient here is finite. More precisely, the
commutators have exponent at most two, as the next calculation shows,
so \(4^r2^{\binom r2}\) is an available upper bound.

Put \(C=F^2\), the subgroup generated by all squares in \(F\).
For \(u,v\in F\), centrality of commutators gives
\[
 (uv)^4=u^4v^4[v,u]^6.
\]
Since both \([v,u]^4\) and the displayed fourth powers are one,
\([v,u]^2=1\). Consequently
\([u^2,v]=[u,v]^2=1\). Every square is central of order at most two,
so \(C\) is central in \(F\) and elementary abelian. Moreover
\(V=F/C\) is elementary abelian, since an exponent-two group is
abelian. The map
\[
 q:V\longrightarrow C,\qquad q(uC)=u^2
\]
is well defined: multiplying \(u\) by a central element of \(C\)
does not change its square. Its polarization is the commutator pairing.
The subgroup \(C\) is characteristic in \(F\) and normal in \(E\).
Conjugation on \(C\) factors through \(A_0\), because \(F\)
centralizes \(C\).

For all \(U,V\in E\), the commutator \([U,V]\) lies in \(F\).
Every nontrivial factor of the defining word \(f(U,V)\) is a conjugate
of \([U,V]^2\), hence lies in \(C\). Therefore
\begin{equation}
 f(U,V)\in C,\qquad f(U,V)^2=1.
 \label{eq:class-two-word-central-kernel}
\end{equation}
This asserts centrality in the kernel \(F\), not in all of \(E\).

\paragraph{3. Splitting the odd quotient and scalar separation.}
We may write \(E=F\rtimes A_0\). Here is an explicit justification
which does not assume a coprime splitting theorem without its needed
scope. An extension of an odd finite group \(A_0\) by an abelian
two-group \(M\) is described by a normalized additive two-cocycle
\(c(a,b)\) for its conjugation action. Let
\[
 b(a)=|A_0|^{-1}\sum_{t\in A_0}c(a,t).
\]
The cocycle identity, summed over \(t\), gives
\(c(a,b)=b(a)+a b(b)-b(ab)\). Changing the section by \(b\)
therefore splits the extension. The indicated inverse is legitimate
on the two-group \(M\).

Apply this first to \(E/C\), an extension of \(A_0\) by \(V\).
The preimage in \(E\) of the resulting complement is an extension
of \(A_0\) by the abelian group \(C\); apply the same argument
again. The resulting complement in \(E\) has trivial intersection
with \(F\) and maps isomorphically to \(A_0\), giving the claim.

The characteristic-two field \(k\) contains all \(p\)-th roots of
unity. We use the separation assertion in Lemma~\ref{lem-aq-finite-quadratic-separation}:
equivariant additive maps
\[
                 \lambda:C\longrightarrow k_\theta,
                 \qquad\theta:A_0\longrightarrow\mu,
\]
separate the elements of \(C\). The character on \(E\), or on a
group mapping to \(E\), always means composition with the quotient
to \(A_0\). For such a \(\lambda\), the exact ordered word gives
\begin{equation}
 \lambda(f(U,V))
   =\mathcal H(\theta(U),\theta(V))\,
                           \lambda([U,V]^2).
 \label{eq:class-two-word-value}
\end{equation}
Indeed, all factors lie in the elementary abelian group \(C\), and
conjugation of the squared commutator by \(U^iV^j\) multiplies its
\(\lambda\)-value by \(\theta(U)^i\theta(V)^j\).
Thus \eqref{eq:class-two-word-value} follows by adding the exact
ordered factors, not by replacing the word with a different word.

\paragraph{4. Both complete cycle equations.}
Put \(c=[U,V]\), \(W=(UV)^{-1}\),
\(\alpha=\theta(U)\), \(\beta=\theta(V)\), and
\(\gamma=(\alpha\beta)^{-1}\). The group identities
\[
 [V,U]=c^{-1},\qquad
 [W,U]=V^{-1}cV,\qquad
 [V,W]=(UV)^{-1}c(UV)
\]
hold before passing to any quotient. Since \(c^4=1\), its square
is equal to its inverse square. Applying
\eqref{eq:class-two-word-value} and symmetry of \(\mathcal H\)
shows
\[
 \lambda(f(V,U)f(U,V))=0.
\]
The two conjugation identities similarly give
\[
 \lambda([W,U]^2)=\beta^{-1}\lambda(c^2),\qquad
 \lambda([V,W]^2)=\gamma\lambda(c^2).
\]
Consequently
\[
 \begin{split}
 &\lambda(f(W,U)f(V,W)f(U,V))\\
 &\quad=
 \bigl(\beta^{-1}\mathcal H(\gamma,\alpha)
       +\gamma\mathcal H(\beta,\gamma)
       +\mathcal H(\alpha,\beta)\bigr)\lambda(c^2)=0
 \end{split}
\]
by \eqref{eq:class-two-scalar-cycle}. Each defect belongs to
\(C\), so scalar separation makes each actual defect the identity.
Taking \(E=Q_2^{(2)}\), \(U=x\), and \(V=y\) proves both
asserted cycles in the entire quotient. The argument also
establishes their substituted versions needed below.

\paragraph{5. From a lifted homomorphism to a zero cup class.}
This is the step needed to apply Lemma~\ref{lem-aq-finite-uniform-cup-cancellation}.
Take \(E=Q_4^{(2)}=F\rtimes A_0\), \(C=F^2\), and a separating
map \(\lambda:C\to k_\theta\). Lemma~\ref{lem-aq-finite-quadratic-separation} says that the
pushout of \(F\) by \(\lambda\), as an equivariant extension of
\(V\) by \(k_\theta\), is represented by a bilinear cocycle
\begin{equation}
 B(v,w)=\sum_i t_i\ell_i(v)m_i(w),\qquad
 \ell_i(av)=\chi_i(a)\ell_i(v),\qquad
 m_i(av)=\psi_i(a)m_i(v),\quad \chi_i\psi_i=\theta.
 \label{eq:class-two-bilinear-extension}
\end{equation}
Its square map is
\begin{equation}
 \lambda(q(v))=B(v,v)=\sum_i t_i\ell_i(v)m_i(v).
 \label{eq:class-two-square-form}
\end{equation}
The word ``equivariant'' in this input is used at its full
stated strength: coordinates can be chosen so that the action on the
pushout is the diagonal action on \(k_\theta\times V\).
The semidirect extension therefore has multiplication
\[
 (s,v,a)(t,w,b)
 =\bigl(s+\theta(a)t+B(v,aw),\ v+aw,\ ab\bigr).
\]

Compose the actual quotient homomorphism \(P_4\to E\) with this
pushout and write its coordinates as
\[
                     g\longmapsto(h(g),v(g),a(g)).
\]
The \(V\)-coordinate satisfies
\(v(gg')=v(g)+a(g)v(g')\). Hence
\[
 u_i(g)=\ell_i(v(g)),\qquad v_i(g)=m_i(v(g))
\]
are one-cocycles of weights \(\chi_i\) and \(\psi_i\), respectively.
The scalar coordinate satisfies
\[
 h(gg')=h(g)+\theta(g)h(g')
            +\sum_i t_i u_i(g)\psi_i(g)v_i(g').
\]
With the specified cup convention
\((u\cup v)(g,g')=u(g)\psi(g)v(g')\), this says precisely
\begin{equation}
                 \sum_i t_i[u_i\cup v_i]=0
                       \quad\hbox{in }H^2(P_4,k_\theta).
 \label{eq:class-two-cup-relation}
\end{equation}
It is the existence of the actual lifted homomorphism that gives this
zero class. No arbitrary quadratic form is assumed to have zero cup
class.

For any \(U,V\in P_4\), the commutator in \(V\rtimes A_0\)
has vector component
\[
 (1-a(V))v(U)+(a(U)-1)v(V).
\]
Since the coefficient field has characteristic two, applying \(\ell_i\)
or \(m_i\) gives exactly
\[
 \kappa_{u_i}(U,V)=(1+\chi_i(V))u_i(U)
                        +(1+\chi_i(U))u_i(V)
\]
and the analogous expression for \(v_i\). Thus
\eqref{eq:class-two-square-form} yields
\begin{equation}
 \lambda([U,V]^2)
      =\sum_i t_i\kappa_{u_i}(U,V)\kappa_{v_i}(U,V).
 \label{eq:class-two-kappa-square}
\end{equation}
The square depends only on the class modulo \(C\), as established
above, so no unrecorded scalar coordinate of the commutator appears.

\paragraph{6. The complete pentagon in the whole braid quotient.}
Abbreviate
\[
 (A,B,C',D,E',F')=(A_{12},A_{13},A_{14},A_{23},A_{24},A_{34}),
\]
using primes solely to avoid confusing these generators with the kernel
and its square subgroup. The five ordered pairs in Lemma~\ref{lem-aq-finite-uniform-cup-cancellation} are
\[
 \mathcal P=((D,F'),(AB,E'F'),(A,D),(A,DE'),(BD,F')).
\]
Every factor in the pentagon belongs to the elementary abelian group
\(F^2\). Therefore its actual defect \(\Delta\), left side times
the inverse of the right side, lies in \(F^2\); its scalar value is
the sum of the five values, with no residual signs or conjugations.
Equations~\eqref{eq:class-two-word-value} and
\eqref{eq:class-two-kappa-square} give
\[
 \begin{split}
 \lambda(\Delta)
 &=\sum_i t_i\sum_{(U,V)\in\mathcal P}
       \mathcal H(\theta(U),\theta(V))
                 \kappa_{u_i}(U,V)\kappa_{v_i}(U,V)\\
 &=\sum_i t_i\mathcal D_{\mathcal H}(u_i,v_i).
 \end{split}
\]
The scalar function has all the properties
\eqref{eq:class-two-scalar-vanishing}, and the cup classes satisfy
the genuine relation \eqref{eq:class-two-cup-relation}.
Lemma~\ref{lem-aq-finite-uniform-cup-cancellation} applies with these exact characters, cocycles,
coefficients, and five pairs. It gives \(\lambda(\Delta)=0\).
The scalar maps separate \(F^2\), so \(\Delta=1\).
This proves \eqref{eq:class-two-pentagon} in the whole
\(Q_4^{(2)}\), using Lemmas~\ref{lem-aq-finite-uniform-cup-cancellation} and~\ref{lem-aq-finite-quadratic-separation}.
Characters with one of the special scalar arguments equal to one,
or with reciprocal arguments, are included by the vanishing identities;
no generic-character restriction was made.

\paragraph{7. The involution and fixation in the actual free quotient.}
Now take \(E=Q_2^{(2)}\), with kernel \(F\) the image of \(L\)
and \(C=F^2\). The ordinary substitution \(\varphi_f\) fixes the
abelianization of \(F_2\), so it preserves \(L\). It consequently
preserves \(\gamma_3(L)L^4\), and descends to an endomorphism
\(\varphi\) of \(E\). It preserves \(F\) and \(C\).
Since \(f\in C\) and \(C\unlhd E\), its two generator images
are the original generators modulo \(C\); hence it induces the
identity on \(E/C\).

For each \(u\in F\), write \(\varphi(u)=u e_u\), with
\(e_u\in C\). The element \(e_u\) is central in \(F\) and has
square one, so
\[
                    \varphi(u^2)=(u e_u)^2=u^2.
\]
Since the squares generate \(C\), the map \(\varphi\) fixes
\(C\) pointwise. In particular \(\varphi(f)=f\), and
\(f^2=1\). It follows on the generators that
\[
 \varphi^2(x)=x,\qquad
 \varphi^2(y)=f^{-1}(f^{-1}yf)f=f^{-2}yf^2=y.
\]
Thus \(\varphi\) is an automorphism with inverse itself.

\paragraph{8. The admissible shadow target and its exact lower targets.}
For any group \(J\), set
\[
 W_p(J)=[J,J]J^p,\qquad
 R(J)=\gamma_3(W_p(J))W_p(J)^4.
\]
Both constructions are functorial under all homomorphisms.
The established pure-braid abelianization gives
\(W_p(P_n)=\mathcal K_n\). Thus
\[
 R(P_n)=\gamma_3(\mathcal K_n)\mathcal K_n^4.
\]
Characteristicity through this chain makes \(N^{(2)}=R(P_4)\)
normal in \(B_4\). The finiteness proof in paragraph 2 gives finite
index in \(P_4\), hence also in \(B_4\).

The DLL lower target is the intersection of the inverse images under
all five cablings \(P_3\to P_4\). Functoriality sends \(R(P_3)\)
into \(R(P_4)\) under every one, giving one inclusion. One of those
maps is the standard insertion of the fourth strand, with retraction
obtained by forgetting it. That retraction sends \(R(P_4)\) into
\(R(P_3)\), proving the reverse inclusion. The identical argument
with all four maps \(P_2\to P_3\) gives
\[
             N_{P_3}=R(P_3),\qquad N_{P_2}=R(P_2).
\]
These are complete intersections, not targets inferred from one
chosen embedding alone.

Use the established DLL convention
\[
 P_3=F_2(x,y)\times\langle c\rangle,\qquad
 x=A_{12},\quad y=A_{23},\quad
 c=A_{23}A_{12}A_{13}=A_{12}A_{13}A_{23}.
\]
The abelianization classes \((1,0,0),(0,0,1),(1,1,1)\) of
\(x,y,c\) form an integral basis, so
\(\mathcal K_3=L\times\langle c^p\rangle\).
The lower central series and powers in this direct product give
\[
 \begin{gathered}
 N_{P_3}=\gamma_3(L)L^4\times\langle c^{4p}\rangle,\qquad
 N_{F_2}:=N_{P_3}\cap F_2=\gamma_3(L)L^4,\\
 P_3/N_{P_3}=Q_2^{(2)}\times(\mathbb Z/652\mathbb Z),\qquad
 N_{P_2}=\langle A_{12}^{652}\rangle,\quad N_{\rm ord}=652.
 \end{gathered}
\]
In particular the free quotient required for charmingness is exactly
the quotient on which the automorphism has just been proved.

\paragraph{9. Both braid hexagons and charmingness.}
We use the criterion of Dolgushev--Le--Lorenz,
\cite[Definition 2.6 and equations (2.18)--(2.20), p.~13;
Proposition 2.10, pp.~17--18; Definition 2.19, p.~25,
in arXiv:2008.00066v2]{DLL2024}, with the conventions of Corollary~\ref{cor:finite-metabelian-shadow}.
Write \(a=\sigma_1\), \(b=\sigma_2\), and \(z=(xy)^{-1}\).
The established primary braid identities, and the vanishing exponent
sums of the ordinary commutator word \(f\), give
\[
 afa^{-1}=f(x,z),\qquad b^{-1}fb=f(z,y),\qquad
 (ab)f(ab)^{-1}=f(y,z).
\]
Central powers of \(c\) in the substituted arguments disappear
because both exponent sums of \(f\) are zero.
The relation subgroup \(\gamma_3(L)L^4\) is fully invariant in
\(F_2\), as is also immediate from its word-subgroup definition.
Thus the proved cycle equations can be substituted in this exact
free factor whenever needed.

For \(m=0\), the first hexagon is \(af^{-1}bf=f^{-1}ab\).
Its defect, after multiplication on the left by \(f\) and on the
right by \(b^{-1}a^{-1}\), is
\[
 f\,(af^{-1}a^{-1})\,((ab)f(ab)^{-1})
       =f(x,y)f(z,x)f(y,z)=1.
\]
The final equality is a cyclic permutation of the proved three-cycle.
The second hexagon, \(f^{-1}bfa=baf\), is equivalent to
\[
 (b^{-1}f^{-1}b)f=afa^{-1}.
\]
Its left side is \(f(z,y)^{-1}f(x,y)=f(y,z)f(x,y)\), which by
the three-cycle equals \(f(z,x)^{-1}=f(x,z)\), its right side.
Both hexagons therefore hold in \(B_3/N_{P_3}\).

The primary five cabling pairs are, in their required order,
\[
 (A_{23},A_{34}),\quad(A_{12}A_{13},A_{24}A_{34}),\quad
 (A_{12},A_{23}),\quad(A_{12},A_{23}A_{24}),\quad
 (A_{13}A_{23},A_{34}).
\]
Thus \eqref{eq:class-two-pentagon} is exactly the DLL pentagon,
and \((0,f)\) is a GT-pair for \(N^{(2)}\).
Its arity-two map is the identity modulo \(N_{P_2}\), with unit
multiplier \(2m+1=1\). Its arity-three map acts by
\(\varphi_f\) on \(Q_2^{(2)}\) and by the identity on the central
cyclic factor. Both maps are onto. DLL Proposition 2.10 consequently
gives a shadow, including surjectivity of the arity-four map.
Moreover the representative \(f\) belongs to the ordinary
\([F_2,F_2]\), and its free-group map is onto the exact
\(F_2/N_{F_2}=Q_2^{(2)}\). These are the two additional charmingness
conditions. Hence the constructed shadow is charming.

\paragraph{10. Every shadow to this target has this source.}
Let \(E=P_4/N^{(2)}\) and \(\pi:P_4\twoheadrightarrow E\).
Surjectivity of \(\pi\) gives
\[
 W_p(E)=\pi(\mathcal K_4)=\mathcal K_4/N^{(2)}.
\]
This is the finite class-two group of exponent dividing four already
considered. For every homomorphism \(\psi:P_4\to E\), functoriality
implies
\[
 \psi(\mathcal K_4)\subseteq W_p(E),\qquad
 \psi(N^{(2)})\subseteq\gamma_3(W_p(E))W_p(E)^4=1.
\]
Thus every such map factors through \(E\). In particular, any
shadow with target \(N^{(2)}\) has a surjective arity-four map
\(T:P_4\to E\) factoring as \(\bar T\pi\), with \(\bar T\)
an onto endomorphism of finite \(E\). It is an automorphism, so
\(\ker T=N^{(2)}\). The DLL source-kernel description identifies
this kernel with the source. This proves the claimed source equality
for every shadow, without assuming its charmingness or its multiplier.
It applies in particular to the shadow just constructed and also
implies that the target is isolated.

\paragraph{11. The precise metabelian image and inherited detector.}
The containments
\[
 \gamma_3(L)L^4\subseteq[L,L]L^4,\qquad
 \gamma_3(\mathcal K_4)\mathcal K_4^4
                 \subseteq[\mathcal K_4,\mathcal K_4]\mathcal K_4^4
\]
give natural surjections to the two established metabelian quotients.
They send the unchanged ordinary word \(f\) to that theorem's exact
word and intertwine its conjugating substitution.
In particular the established affine map to
\[
 \mathscr D=(\mathcal O_4)_{\rm add}\rtimes C_{163},\qquad
 X=(0,t),\quad Y=(d^{-1},t),\quad d=\zeta-1,
\]
factors through \(Q_2^{(2)}\) and has the already established value
\[
 \prod_{j=0}^{26} f(X^{2^{3j}},Y^{2^{3j}})
                       =(2d^{-2}\xi^2,1)\ne1.
\]
No new coefficient choice or finite representation is substituted.
Since \(\varphi(f)=f\) and \(f^2=1\) also in the class-two quotient,
the ordinary conjugator of every odd iterate has class \(f\);
in particular the iterate \(2^{81}+1\) has the same detector.
All detector equalities are inherited from the established metabelian
theorem through these exact quotient maps. They require no new computation.
\end{proof}

\paragraph{A separate finite control of the new bridge.}
An exact program constructs the independent group
\(\operatorname{UT}_3(\mathbb F_2)^3\rtimes C_3\), of order
\(1536\), with the odd group rotating the three factors.
Its nonabelian kernel has a central elementary abelian square subgroup.
Using \(\mathbb F_4\) and a six-factor ordered square word, it checks
the lifted cup-coboundary identity, the commutator-square formula,
the scalar Fourier word evaluation, and both cycle equations on all
\(36{,}864\) pairs of noncentral coordinates; the omitted central
coordinates cancel by the displayed formulas. The word has an
explicit nonzero value. On the same pair, replacing every exponent
two by one gives an element outside the square subgroup whose own
square is nontrivial.  This controls the new class-two bridge and its essential
evenness assumption at \(p=3\); the general \(P_4\) cup argument and the conductor-\(163\) theorem are proved above.

\subsection{The cycle calculation in quadratic coordinates}

The original proof also obtains the complete cycles directly from the
character coordinates of the quadratic square map. This is a second calculation: each of the two weights in a quadratic monomial transforms
separately, and their product is the total character.
\sourcecredit{This calculation follows the quadratic-coordinate cycle method of the proof of \cite[Theorem~36.12]{C5AArithmeticQuotient2026}. The equivariant quadratic
representation is Lemma~\ref{lem-aq-finite-quadratic-separation}.
The argument below expands the original character calculations,
including every degenerate and trivial-character case.}

\begin{proof}[The cycles by their quadratic character coordinates]
Let \(E\) be the relevant finite quotient, let \(F\) be its
class-two exponent-four kernel, and put \(C=F^2\).
Fix an equivariant functional \(\lambda:C\to k_\theta\).
In its equivariant pushout model the square map has the form
\[
 q(v)=\sum_i t_i\ell_i(v)m_i(v),\qquad \chi_i\psi_i=\theta.
\]
Projection to the quotient of the kernel by \(C\) gives one-cocycles
\(u_i,v_i\) of weights \(\chi_i,\psi_i\).
For any one-cocycle \(u\) of weight \(\chi\), put
\[
 \kappa_u(G,H)=(1+\chi(H))u(G)+(1+\chi(G))u(H).
\]
This is the corresponding coordinate of the commutator vector.

Take \(X,Y,Z\) with \(XYZ=1\). Write
\[
 \alpha=\chi(X),\qquad \beta=\chi(Y),\qquad
 \gamma=\chi(Z)=(\alpha\beta)^{-1}.
\]
The cocycle identity and characteristic two give
\[
 u(Z)=\gamma u(X)+\beta^{-1}u(Y).
\]
Indeed, \(0=u(XYZ)=u(X)+\alpha u(Y)+\alpha\beta u(Z)\).
It follows first that
\[
                    \kappa_u(Y,X)=\kappa_u(X,Y).
\]
For the other two commutators, substitution gives
\[
 \begin{split}
 \kappa_u(Z,X)
  &=(1+\alpha)\bigl(\gamma u(X)+\beta^{-1}u(Y)\bigr)
       +(1+\gamma)u(X)\\
  &=\beta^{-1}(1+\beta)u(X)
       +\beta^{-1}(1+\alpha)u(Y)
   =\beta^{-1}\kappa_u(X,Y),\\
 \kappa_u(Y,Z)
  &=(1+\gamma)u(Y)
       +(1+\beta)\bigl(\gamma u(X)+\beta^{-1}u(Y)\bigr)\\
  &=\gamma(1+\beta)u(X)+\gamma(1+\alpha)u(Y)
   =\gamma\kappa_u(X,Y).
 \end{split}
\]
Only character values have been inverted; they are always nonzero.
No nontriviality assumption on \(\alpha,\beta,\gamma\) was made.

Apply these identities separately to \(u_i\) and \(v_i\). Put
\[
 r_i=\kappa_{u_i}(X,Y)\kappa_{v_i}(X,Y),\qquad
 U=\theta(X),\quad V=\theta(Y),\quad W=(UV)^{-1}.
\]
Because \(\chi_i\psi_i=\theta\), multiplication of the individual
weight factors gives
\[
 \begin{gathered}
 \kappa_{u_i}(Y,X)\kappa_{v_i}(Y,X)=r_i,\\
 \kappa_{u_i}(Z,X)\kappa_{v_i}(Z,X)=V^{-1}r_i,\\
 \kappa_{u_i}(Y,Z)\kappa_{v_i}(Y,Z)=W r_i.
 \end{gathered}
\]
For the scalar Fourier kernel
\(\mathcal H(\alpha,\beta)=\sum e_{ij}\alpha^i\beta^j\),
the exact even-word formula is
\[
 \lambda(f(G,H))
   =\mathcal H(\theta(G),\theta(H))
          \sum_i t_i\kappa_{u_i}(G,H)\kappa_{v_i}(G,H).
\]
All word values belong to the elementary abelian group \(C\).
Consequently their products are evaluated additively. Symmetry gives
\[
 \lambda(f(Y,X)f(X,Y))
     =\bigl(\mathcal H(V,U)+\mathcal H(U,V)\bigr)
                          \sum_i t_i r_i=0.
\]
For the three-cycle the value is
\[
 \begin{split}
 &\lambda(f(Z,X)f(Y,Z)f(X,Y))\\
 &\quad=
 \bigl(V^{-1}\mathcal H(W,U)+W\mathcal H(V,W)
                              +\mathcal H(U,V)\bigr)
                              \sum_i t_i r_i=0.
 \end{split}
\]
The last equality is exactly the established three-cycle coefficient
identity transported through \(2\mathcal O_4\simeq k\).
If the total character is trivial, all three scalar arguments are
one and \(\mathcal H(1,1)=0\); the calculation still applies even
when the two individual characters in a quadratic monomial are
nontrivial. Other degenerate scalar arguments are covered by the
same identity and the axis-vanishing identities.

Finally the functionals separate \(C\), and both cycle defects lie
in \(C\). Their vanishing under every functional proves both actual
cycle equations in the whole quotient. This calculation uses the
quadratic separation lemma and coefficient identities, but does not
use the uniform cup-cancellation lemma or the pentagon.
\end{proof}
\space
\section{Simultaneous distribution in the fixed class-two target}
\label{sec:finite-simultaneous-distribution}

The Fourier row-sum identity supplies a word correction which preserves
all required finite values and vanishes under every higher distribution
map. Applying these corrections in descending order gives any finite
family of conditions. A second proof uses the Sylow subgroups of the
joint finite image. Compactness then supplies one profinite word for
the entire family.

Let \(F_2=F(x,y)\), put \(p=163\), and set
\[
 L=\ker(F_2\longrightarrow(\mathbb Z/p\mathbb Z)^2),\qquad
 Q=F_2/\gamma_3(L)L^4,\qquad q:F_2\twoheadrightarrow Q.
\]
The fixed word is the exact ordered Fourier word
\[
 f=\prod_{i=0}^{p-1}\prod_{j=0}^{p-1}
       \bigl(x^iy^j[x,y]y^{-j}x^{-i}\bigr)^{2e_{ij}},
 \qquad e_{ij}=\epsilon_{ij}/2\in\{0,1\},
 \qquad \alpha=q(f).
\]
For \(n\ge2\), let
\[
 K_n=\ker(F_2\longrightarrow\mathbb Z/n\mathbb Z),
 \qquad x\longmapsto1,\quad y\longmapsto0.
\]
Writing \(y_j=x^jyx^{-j}\), its free basis is
\(x^n,y_0,\ldots,y_{n-1}\). The homomorphism
\(\delta_n:K_n\to F_2\) is determined by
\[
 \delta_n(x^n)=x,\qquad \delta_n(y_0)=y,\qquad
 \delta_n(y_j)=1\quad(1\le j<n),
 \qquad c_n=\operatorname{exp}_y\circ\delta_n.
\]
\begin{theorem}[Simultaneous distribution in the fixed class-two target]
\label{thm-aq-finite-simultaneous-distribution}
\label{thm:finite-simultaneous-distribution}
For every finite set \(\mathcal S\) of integers \(n\ge2\), there is
an ordinary word \(w\in F_2'\) such that
\[
 q(w)=\alpha,\qquad q\delta_n(w)=\alpha,\qquad
 c_n(w)=0\ \hbox{in }\mathbb Z\quad(n\in\mathcal S).
\]
There is a single
\(w\in\overline{[\widehat F_2,\widehat F_2]}\) such that
\[
 q(w)=\alpha,\qquad q\delta_n(w)=\alpha,\qquad
 c_n(w)=0\ \hbox{in }\widehat{\mathbb Z}\quad(n\ge2).
\]
Consequently \(q\delta_n(w)=q(y^{c_n(w)}w)\) for every \(n\ge2\).
\end{theorem}
\sourcecredit{The full assertion and the Sylow-subgroup proof given below are
\cite[Theorem~36.13]{C5AArithmeticQuotient2026}.
The 
uses the distribution maps of
\cite[\S8, equation (50), pp.~30--32]{C5AEnriquez2007}.
The first proof gives an explicit ordinary-word construction from the
Fourier row-sum identity.}

The finite construction below in fact makes every integral
\(c_n(w)\) vanish, including \(n\) outside the prescribed finite set.

The coefficient identities are those of
Proposition~\ref{prop-aq-finite-formal-identities}; the exact word and
its Fourier inversion are fixed in
Theorem~\ref{thm-aq-finite-metabelian-pentagon}.
Both proofs use the resulting zero-axis identity and the elementary
class-two structure of the fixed quotient. The class-two pentagon is
not needed for this distribution assertion.

\Needspace{3\baselineskip}
\begin{proof}\label{proof:finite-simultaneous-distribution-constructive}
\textbf{1. The actual finite kernel and its square subgroup.}\quad
Let \(M=q(L)\). Then
\[
 M\unlhd Q,\qquad \gamma_3(M)=1,\qquad M^4=1,\qquad
 Q/M\simeq(\mathbb Z/p\mathbb Z)^2.
\]
The group \(L\) is finitely generated: take a finite coset transversal
for its finite index in the finitely generated free group and rewrite
words using the finitely many elements
\(t a\,\overline{ta}^{-1}\).
A class-two exponent-four group generated by \(r\) elements has
finite normal forms consisting of their powers and powers of their
central pairwise commutators. Thus \(M\), and hence \(Q\), is finite.

Put \(C=M^2\), the subgroup generated by all squares in \(M\).
In a class-two exponent-four group,
\[
 (uv)^4=u^4v^4[v,u]^6
\]
implies \([u,v]^2=1\), since that commutator also has fourth power
one. It follows that \([u^2,v]=[u,v]^2=1\).
Every square is therefore central in \(M\) and has order at most two.
Consequently \(C\) is central in \(M\), elementary abelian, and
normal in \(Q\). Use additive notation on \(C\).

Let \(X=q(x)\), \(Y=q(y)\), and let \(S,T\) be conjugation by
\(X,Y\), respectively, on \(C\). Their commutator acts trivially:
\([X,Y]\in M\), and \(M\) centralizes \(C\).
Thus \(S\) and \(T\) commute. Also \(X^p,Y^p\in M\), so
\[
                         S^p=T^p=1.
\]
Define endomorphisms of the elementary abelian group \(C\) by
\[
 \mathcal N(T)=1+T+\cdots+T^{p-1},\qquad
 R(T)=\sum_{j=0}^{p-1}jT^j=\sum_{\substack{0\le j<p\\j\ {\rm odd}}}T^j.
\]
The coefficients in the middle expression are taken modulo two.
Using \(T^p=1\), a direct subtraction of the two finite sums gives
\begin{equation}
                  (T-1)R(T)=p-\mathcal N(T)=1-\mathcal N(T).
 \label{eq:finite-distribution-norm-projector}
\end{equation}
The last equality uses the oddness of \(p\).

\paragraph{2. Fourier row parity and all substituted word values.}
Let \(\bar\zeta\) be the primitive \(p\)-th root in the field
\(k=\mathbb F_{2^{162}}\). Doubling identifies \(k\) additively
with \(2\mathcal O_4\), compatibly with scalar multiplication by
residues. Fourier inversion and \(a(u,0)=0\) therefore imply
\[
             \sum_{i,j}e_{ij}(\bar\zeta^u)^i=0
                       \qquad(u\in\mathbb F_p).
\]
The polynomial
\[
                   H(Z)=\sum_{i=0}^{p-1}
                            \left(\sum_{j=0}^{p-1}e_{ij}\right)Z^i
                       \quad\text{in }k[Z]
\]
has degree at most \(p-1\) and vanishes on the \(p\) distinct
\(p\)-th roots of unity. It is zero. Its coefficients lie in
\(\mathbb F_2\), so this gives the exact row-parity statement
\begin{equation}
                    \sum_{j=0}^{p-1}e_{ij}=0
                             \quad\text{in }\mathbb F_2
                             \quad(0\le i<p).
 \label{eq:finite-distribution-row-parity}
\end{equation}

For \(r\ge1\), write \(V_r:F_2\to F_2\) for the substitution
\[
                           V_r(x)=x^r,\qquad V_r(y)=y.
\]
Let \(b_r=[X^r,Y]^2\in C\). Every factor of \(qV_r(f)\) is a
conjugate of \(b_r\), since the defining exponents are zero or two.
All these factors lie in the abelian group \(C\); the exact ordered
word consequently gives
\[
                        qV_r(f)=\sum_{i,j}e_{ij}S^{ri}T^j b_r
                                  \quad\text{in }C.
\]
Since \(S,T\) commute and \(\mathcal N(T)T^j=\mathcal N(T)\),
equation \eqref{eq:finite-distribution-row-parity} yields
\begin{equation}
             qV_r(f)\in C,\qquad
             \mathcal N(T)qV_r(f)=0
                              \qquad(r\ge1).
 \label{eq:finite-distribution-stable-word}
\end{equation}
This includes \(r\) divisible by \(p\), or by any power of two;
no coprimality condition on \(r\) occurs.

\paragraph{3. Exact ordinary-word operators on the \(y\)-kernel.}
Put
\[
                   \mathcal Y=\ker(\operatorname{exp}_x:F_2\to\mathbb Z).
\]
It is freely generated by \(y_j=x^jyx^{-j}\), \(j\in\mathbb Z\).
One elementary way to see the assertion is the covering graph with
vertices indexed by \(\mathbb Z\), an \(x\)-edge from \(j\) to \(j+1\),
and a \(y\)-loop at each vertex. The \(x\)-edges form a tree; after
collapsing that tree, each loop is an independent free generator.
The based loop at vertex \(j\) is exactly \(y_j\).
The same argument for vertices modulo \(n\), keeping the \(n-1\)
successive \(x\)-edges as a tree, proves the displayed finite-index
basis \(x^n,y_0,\ldots,y_{n-1}\) and defines \(\delta_n\).

Every \(\mathcal Y\)-word lies in every \(K_n\).
For any integer \(j=nq+r\), \(0\le r<n\), one has
\[
                    y_j=(x^n)^q y_r(x^n)^{-q}.
\]
Consequently the restriction \(\Delta_n=\delta_n|_{\mathcal Y}\)
satisfies
\begin{equation}
 \Delta_n(y_j)=
 \begin{cases}
  y_{j/n},& n\mid j,\\
  1,& n\nmid j.
 \end{cases}
 \label{eq:finite-distribution-selection}
\end{equation}
In particular it maps \(\mathcal Y\) into \(\mathcal Y\).
For bookkeeping define \(\Delta_1=\mathrm{id}_{\mathcal Y}\).
The substitutions \(V_r\) preserve \(\mathcal Y\) and act by
\(V_r(y_j)=y_{rj}\).

For positive integers \(m,n\), with \(d=\gcd(m,n)\), comparison on
every free generator \(y_j\) gives the exact identity
\begin{equation}
                     \Delta_m V_n
                         =V_{n/d}\Delta_{m/d}
                          \quad\text{on }\mathcal Y.
 \label{eq:finite-distribution-gcd}
\end{equation}
Indeed, \(m\mid nj\) is equivalent to \(m/d\mid j\), and in that
case the resulting index is
\((n/d)(j/(m/d))\). Both sides send \(y_j\) to one in the other case.
This proves the formula for positive, zero, and negative \(j\).

\paragraph{4. A localization operator preserving every needed finite value.}
Define the following subgroup of ordinary words:
\[
 \mathcal U=\left\{u\in\mathcal Y:
       qV_r(u)\in C,\quad\mathcal N(T)qV_r(u)=0
                                      \text{ for every }r\ge1\right\}.
\]
It is a subgroup because each \(qV_r\) is a homomorphism, \(C\) is
abelian, and \(\mathcal N(T)\) is additive. It is preserved by every
\(V_s\), since \(V_rV_s=V_{rs}\).
The word \(f\) belongs to \(\mathcal Y\), since it is an ordinary
commutator word, and \eqref{eq:finite-distribution-stable-word} gives
\(f\in\mathcal U\).

For \(u\in\mathcal Y\), form the finite ordinary words
\[
 A(u)=\prod_{\substack{0\le j<p\\j\ {\rm odd}}}y_0^juy_0^{-j},
 \qquad
                         P(u)=[y_1,A(u)].
\]
Use increasing \(j\) in the displayed product. The output lies in
\(\mathcal Y'\). Moreover, for every \(n\ge2\),
\(\Delta_n(y_1)=1\). Hence
\begin{equation}
                          \Delta_nP(u)=1
                         \quad\text{as an ordinary word in }F_2.
 \label{eq:finite-distribution-localization}
\end{equation}
This assertion uses the actual homomorphism on the ordinary free
group, not only its image in \(Q\).

If \(u\in\mathcal U\), put \(c_r=qV_r(u)\in C\).
Since \(V_r(y_0)=y\), one has
\[
                            qV_r(A(u))=R(T)c_r.
\]
The element \(qV_r(y_1)=X^rYX^{-r}\) has the same action \(T\)
on \(C\) as \(Y\): their quotient lies in \(M\), which centralizes
\(C\). Evaluation of the commutator and
\eqref{eq:finite-distribution-norm-projector} now give
\[
 \begin{split}
 qV_r(P(u))
   &=(T-1)R(T)c_r\\
   &=(1-\mathcal N(T))c_r=c_r=qV_r(u).
 \end{split}
\]
Thus
\begin{equation}
            P(\mathcal U)\subseteq\mathcal U\cap\mathcal Y',
       \qquad qV_rP(u)=qV_r(u)\quad(u\in\mathcal U,\ r\ge1).
 \label{eq:finite-distribution-preservation}
\end{equation}
The localization therefore preserves all the substituted finite
values while annihilating every higher distribution ordinarily.

Combining \eqref{eq:finite-distribution-gcd} and
\eqref{eq:finite-distribution-localization} gives a triangular formula:
\begin{equation}
 \Delta_mV_nP(u)=
 \begin{cases}
  V_{n/m}P(u),&m\mid n,\\
  1,&m\nmid n.
 \end{cases}
 \label{eq:finite-distribution-triangular}
\end{equation}
The formula holds for all positive \(m,n\), including \(m=1\).
Each nonidentity expression on the right belongs to \(\mathcal U\)
when \(u\in\mathcal U\).

\paragraph{5. The complete finite simultaneous construction.}
Let \(\mathcal T=\{1\}\cup\mathcal S\), ordered in decreasing
numerical order. Begin with \(W=1\). At the step indexed by
\(n\in\mathcal T\), define
\begin{equation}
                  u_n=(\Delta_n W)^{-1}f,\qquad
                  W_{\rm new}=W\,V_nP(u_n).
 \label{eq:finite-distribution-recursion}
\end{equation}
These are explicit finite ordinary words. No lift or preimage is
chosen by an existence assertion.

We verify all needed invariants inductively. Before the step, \(W\)
is a product of terms \(V_jP(u_j)\) with \(u_j\in\mathcal U\).
For any \(m\ge1\), formula
\eqref{eq:finite-distribution-triangular} expresses \(\Delta_m W\)
as a product of elements of \(\mathcal U\). Thus
\(\Delta_mW\in\mathcal U\), in particular
\(u_n=(\Delta_nW)^{-1}f\in\mathcal U\).
The new factor has the same prescribed form, preserving this
invariant at the next step.

At the current index, \(\Delta_nV_n=\mathrm{id}_{\mathcal Y}\)
and \eqref{eq:finite-distribution-preservation} give
\[
 \begin{split}
 q\Delta_n W_{\rm new}
  &=q\Delta_n W\ qP(u_n)\\
  &=q\Delta_n W\ q((\Delta_nW)^{-1}f)=q(f)=\alpha.
 \end{split}
\]
If \(m\) was already handled, then \(m>n\), so \(m\nmid n\).
Equation \eqref{eq:finite-distribution-triangular} shows
\[
                         \Delta_mW_{\rm new}=\Delta_mW
                                  \quad\text{as ordinary words}.
\]
Every earlier target is preserved. After the last step, \(n=1\),
the resulting ordinary word \(w\) satisfies
\[
                 q(w)=\alpha,\qquad
                 q\delta_n(w)=\alpha\quad(n\in\mathcal S).
\]
The empty-set case is included: the sole step gives \(w=P(f)\).

Finally \(P(u_n)\in\mathcal Y'\), and \(V_n\) preserves
\(\mathcal Y'\). Thus the constructed word belongs to
\(\mathcal Y'\subset F_2'\). Since \(\Delta_m\) is an endomorphism
of \(\mathcal Y\), it sends \(\mathcal Y'\) into
\(\mathcal Y'\). The ordinary exponent homomorphism
\(\operatorname{exp}_y\) vanishes there. Therefore
\[
                      c_m(w)=0\quad\text{in }\mathbb Z
                                      \quad\text{for every }m\ge2.
\]
This proves all finite assertions, with the stated stronger
integral vanishing property.

\paragraph{6. The continuous maps on the profinite domain.}
The finite quotient map \(q\) extends continuously to
\(\widehat F_2\). The finite-index group \(K_n\) has its full
profinite topology induced from \(F_2\). To check this, for any
finite-index normal subgroup \(U\) of \(K_n\), its core in \(F_2\)
has finite index in \(F_2\) and is contained in \(U\).
Thus finite-index neighborhoods induced from \(F_2\) are cofinal
among those of \(K_n\).
It follows directly on completions that \(\widehat K_n\) embeds
as the open subgroup
\[
             \ker(\widehat F_2\longrightarrow\mathbb Z/n\mathbb Z).
\]
In particular its image is the closure of \(K_n\).

The homomorphism \(\delta_n:K_n\to F_2\), followed by
\(F_2\to\widehat F_2\), extends continuously to
\(\widehat K_n\to\widehat F_2\). For each finite quotient of
\(F_2\), its pullback along \(\delta_n\) has finite index in
\(K_n\), proving the required continuity; the compatible finite
maps then define the extension on the inverse limit.
Likewise \(\operatorname{exp}_y\) extends to
\(\widehat F_2\to\widehat{\mathbb Z}\), so
\[
                 c_n:\widehat K_n\longrightarrow\widehat{\mathbb Z}
\]
is continuous and extends the original integral homomorphism.

Put
\[
                       H=\overline{[\widehat F_2,\widehat F_2]}.
\]
This is a closed compact subgroup of \(\widehat F_2\).
Every continuous map to the abelian group \(\mathbb Z/n\mathbb Z\)
kills its commutators and their closure. Hence
\(H\subseteq\widehat K_n\) for every \(n\).
All maps \(q\delta_n\) and \(c_n\) are consequently defined and
continuous on the common compact domain \(H\).

\paragraph{7. One profinite word for every distribution.}
For each \(n\ge2\), consider the closed subset
\[
 E_n=\{h\in H:q(h)=\alpha,\ q\delta_n(h)=\alpha,\ c_n(h)=0\}.
\]
It is closed because the targets \(Q\) and
\(\widehat{\mathbb Z}\) are Hausdorff and all the maps are
continuous. Any finite intersection of these subsets contains
the image in \(\widehat F_2\) of the ordinary word constructed in
paragraph 5 for that finite set of indices. Its membership in
\(F_2'\) puts its image in \(H\); integral vanishing of each \(c_n\)
gives profinite vanishing as well.

Thus the closed family \((E_n)_{n\ge2}\) has the finite-intersection
property. Compactness of \(H\) gives
\[
                           \bigcap_{n\ge2}E_n\ne\varnothing.
\]
An element of this intersection is the required single profinite
word. This is precisely where compactness is used; no convergence
of an infinite product of the ordinary correction words is assumed.
For that word \(c_n(w)=0\), so \(y^{c_n(w)}=1\) under the continuous
power map from \(\widehat{\mathbb Z}\). Hence
\[
             q(y^{c_n(w)}w)=q(w)=\alpha=q\delta_n(w)
                                      \qquad(n\ge2).
\]
This completes the full assertion.
\end{proof}

\subsection{The Sylow-subgroup proof through the joint image}

There is a different finite-family argument. It first places the target
value in a characteristic subgroup generated by commutators with the
odd Sylow subgroup. The joint image of all prescribed distribution maps
then contains that subgroup independently in every coordinate.
\sourcecredit{This is the proof of \cite[Theorem~36.13]{C5AArithmeticQuotient2026},
with its normal closures and coordinate-axis arguments written out.
The classical Sylow inputs are existence and conjugacy, in
\cite[Theorem~5.2, p.~78; Theorem~5.6 and Lemma~5.7,
pp.~79--80]{MilneGT2025}.}

\Needspace{3\baselineskip}
\begin{proof}[Second proof by the joint finite image]
\label{proof:finite-simultaneous-distribution-sylow}
\textbf{1. The characteristic subgroup containing the target.}\quad
Retain \(\mathcal Y=\ker(\operatorname{exp}_x)\), and put
\[
                         A=q(\mathcal Y),\qquad P=A\cap M,
                         \qquad M=q(L).
\]
The finite group \(M\) has class at most two and exponent dividing four.
Its derived subgroup is central elementary abelian, and its
abelianization has exponent dividing four; hence \(M\), and therefore
\(P\), is a two-group. The image of \(A\) in
\(Q/M=(\mathbb Z/p\mathbb Z)^2\) is precisely the \(y\)-axis.
Thus
\[
                      1\longrightarrow P\longrightarrow A
                         \longrightarrow C_p\longrightarrow1.
\]
Choose a Sylow \(p\)-subgroup \(O\le A\). It has order \(p\),
meets \(P\) trivially, and maps isomorphically to \(A/P\).
Define
\[
                         D=\langle[A,O]\rangle^A,
\]
the normal subgroup of \(A\) generated by all commutators
\([a,o]\), \(a\in A\), \(o\in O\).
Since \(A/P\) is abelian, these commutators lie in \(P\), so
\[
                               D\subseteq P=A\cap q(L).
\]
In particular \(D\) is a two-group.

The definition is independent of the chosen Sylow subgroup.
If \(O'=aOa^{-1}\), then its normal closure is
\[
             \langle[A,O']\rangle^A
                       =a\langle[A,O]\rangle^Aa^{-1}=D.
\]
Conjugacy of Sylow subgroups gives this equality for every \(O'\).
Every automorphism of \(A\) permutes its Sylow \(p\)-subgroups, so
\(D\) is characteristic in \(A\).

In \(A/D\), the image \(\bar O\) of \(O\) is central, and
\(D\cap O=1\) because \(D\) is a two-group. As \(A=PO\), it follows
that
\[
                          A/D=(P/D)\times\bar O,
                          \qquad\bar O\simeq C_p.
\]
Its odd factor is characteristic: it is exactly the subgroup of
elements of odd order in this direct product.
The subgroup \(A\) is normal in \(Q\), being the image of the normal
subgroup \(\mathcal Y\) of \(F_2\). Thus conjugation by \(X=q(x)\)
preserves \(A\) and its characteristic subgroup \(D\).
It induces the identity on \(A/P\), since \(Q/M\) is abelian.
The characteristic odd factor of \(A/D\) maps isomorphically onto
\(A/P\), so this conjugation fixes it pointwise.

Consequently all \(q(y_i)=X^iYX^{-i}\) have the same odd component
in \(A/D\). Write
\[
                       \overline{q(y_i)}=o v_i,
                       \qquad o\in\bar O,\quad v_i\in P/D,
\]
with \(o\) independent of \(i\).
The group \(P/D\) still has class at most two and exponent dividing
four, so its squares are central and have order at most two.
The exact free-group identity
\[
 x^iy^j[x,y]y^{-j}x^{-i}
              =y_i^j(y_{i+1}y_i^{-1})y_i^{-j}
\]
therefore has image in \(A/D\) whose square is
\[
                              (v_{i+1}v_i^{-1})^2,
\]
independently of \(j\). The odd central factors cancel, and
conjugation by \(v_i^j\) fixes this square.

The required row sums follow directly from the original Fourier
formula:
\begin{equation}
 \sum_{j=0}^{p-1}\epsilon_{ij}
        =p^{-1}\sum_{u\in\mathbb F_p}a(u,0)\zeta^{-iu}
        =0\quad\text{in }\mathbb Z/4\mathbb Z.
 \label{eq-aq-finite-fourier-row-sums}
 \csname ltx@label\endcsname{eq:finite-distribution-fourier-row-sums}
\end{equation}
To obtain the middle expression, sum the Fourier coefficient formula
over \(j\); the root-of-unity sum vanishes unless its second
frequency is zero, when it is \(p\). The remaining expression is
zero by the zero-axis identity. The coefficient sum is a constant
modulo four, and the inclusion of that constant ring in
\(\mathcal O_4\) is injective.
Equivalently, \(\sum_j e_{ij}\) is even for each row.
Each row of \(f\) consequently has trivial image in \(A/D\):
its image is
\[
                    \bigl((v_{i+1}v_i^{-1})^2\bigr)^{\sum_j e_{ij}}=1.
\]
This proves
\[
                                      \alpha=q(f)\in D.
\]

\paragraph{2. The joint image contains all odd coordinate axes.}
Set \(\mathcal T=\{1\}\cup\mathcal S\), and use
\(\Delta_n(y_j)=y_{j/n}\) when \(n\mid j\), and one otherwise.
Let
\[
 J=\operatorname{im}\!\left(
       \mathcal Y\longrightarrow A^{\mathcal T},
                   \quad w\longmapsto(q\Delta_n(w))_{n\in\mathcal T}
                             \right).
\]
Every coordinate projection \(J\to A\) is onto, because
\(\Delta_n(y_{nk})=y_k\), and the \(q(y_k)\) generate \(A\).
The map
\[
                             J\longrightarrow C_p^{\mathcal T}
\]
induced by \(A\to A/P\) is onto as well. Indeed, the images of the
generators \(y_m\), \(m\in\mathcal T\), have matrix
\[
                              (\mathbf 1_{\,n\mid m})_{n,m\in\mathcal T}.
\]
Order both rows and columns increasingly. Nonzero entries require
\(n\le m\), and every diagonal entry is one. The matrix is upper
triangular with determinant one over \(\mathbb F_p\).
Its columns therefore span all of \(C_p^{\mathcal T}\).

The kernel of this map is contained in the two-group \(P^{\mathcal T}\).
Thus, if \(s=|\mathcal T|\), the order of \(J\) is \(2^b p^s\)
for some \(b\). A Sylow \(p\)-subgroup \(O_J\le J\) has order \(p^s\).
It meets the kernel trivially and consequently maps isomorphically
onto \(C_p^{\mathcal T}\).
For each coordinate \(n\), choose in \(O_J\) the preimage \(z_n\)
of a generator of that single coordinate axis.
It has order \(p\). Every other coordinate of \(z_n\) lies in \(P\)
and has order dividing \(p\), so is one. Its \(n\)-th coordinate
generates a Sylow \(p\)-subgroup \(O_n\) of \(A\).
Thus \(J\) contains an actual element supported on each individual
axis, with that coordinate generating \(O_n\).

\paragraph{3. Supported commutators give every \(D\)-axis.}
For \(j\in J\), the commutator \([j,z_n]\) is supported on the
\(n\)-th coordinate and has value
\[
                              [\pi_n(j),\pi_n(z_n)].
\]
The projection \(\pi_n:J\to A\) is onto. Taking these commutators
and their conjugates by \(J\) therefore gives, on that single
coordinate, the entire normal closure of commutators with the
generator of \(O_n\).
This equals \(\langle[A,O_n]\rangle^A\): commutators with powers
of a generator are products of conjugates of commutators with that
generator. By the independence of the Sylow choice established
above, this normal closure is \(D\).

Every such commutator belongs to \([J,J]\), and \([J,J]\) is
normal in \(J\). We have therefore proved that the full \(n\)-th
\(D\)-axis is contained in \([J,J]\), for every \(n\in\mathcal T\).
Multiplying the different supported axes gives
\[
                                D^{\mathcal T}\subseteq[J,J].
\]
Since \(\alpha\in D\), the constant tuple
\((\alpha)_{n\in\mathcal T}\) belongs to \([J,J]\).
The image of \(\mathcal Y'\) under the joint map is exactly
\([J,J]\): lift the two entries of each commutator in a finite
commutator product using the surjection \(\mathcal Y\to J\).
Hence the constant tuple has an ordinary preimage
\[
                                      w\in\mathcal Y'\subset F_2'.
\]
Its coordinate \(n=1\) is \(q(w)=\alpha\); the other coordinates
give \(q\delta_n(w)=\alpha\) for the prescribed indices.
For every \(m\ge2\), the homomorphism
\(\Delta_m:\mathcal Y\to\mathcal Y\) sends this word into
\(\mathcal Y'\), so \(c_m(w)=0\) as an ordinary integer.
This proves the complete finite assertion by a second method.

\paragraph{4. The single profinite word.}
The domain and continuity statements in the first proof apply to
these words as well: the profinite commutator closure lies in every
open subgroup \(\widehat K_n\), and the maps
\(q\delta_n\) and \(c_n\) are continuous there.
The conditions \(q(w)=\alpha\), \(q\delta_n(w)=\alpha\), and
\(c_n(w)=0\) define closed subsets of that compact domain.
The finite construction just proved makes every finite intersection
nonempty. Compactness gives a point satisfying all conditions for
every \(n\ge2\). Its zero exponents also give
\(q(y^{c_n(w)}w)=q(w)=q\delta_n(w)\).
This completes the second proof of every asserted clause.
\end{proof}

\subsection{The profinite domain and an exact finite control}

\paragraph{The need for the profinite domain.}
The detector of Theorem~\ref{thm-aq-finite-metabelian-pentagon} shows \(\alpha\ne1\). For any fixed ordinary
word \(w\in F_2'\subset\mathcal Y\), express it using finitely many
of the generators \(y_j\). For \(n\) larger than the absolute values
of all nonzero indices used, \(\delta_n(w)\) is a power of \(y_0=y\);
its exponent is \(c_n(w)\). If all these integral exponents are zero,
then \(\delta_n(w)=1\) for all sufficiently large \(n\).
Thus a single ordinary word cannot have the asserted nonzero target
value for every \(n\). The finite words and the final profinite
word therefore have the exact quantifiers stated in the theorem.

\paragraph{An exact finite word construction.}
An exact program tests the construction in
\(\operatorname{UT}_3(\mathbb F_2)^3\rtimes C_3\) with \(p=3\).
Write an element as \((a,b,c,r)\), with
\(a,b,c\in\mathbb F_2^3\) and \(r\in\mathbb Z/3\mathbb Z\).
If \(\rho\) cyclically permutes the three coordinates and
\(\odot\) denotes their componentwise product, multiplication is
\[
 (a,b,c,r)(a',b',c',s)
  =\bigl(a+\rho^r a',\ b+\rho^r b',\
        c+\rho^r c'+a\odot\rho^r b',\ r+s\bigr).
\]
In the recorded tuples, a vector \((v_0,v_1,v_2)\) is encoded by
the integer \(v_0+2v_1+4v_2\). Take
\[
 X=(0,0,0,1),\qquad Y=(1,1,0,1),\qquad
 q_3(x)=X,\quad q_3(y)=Y.
\]
The control word \(f_3\) has exponent two on precisely the six
pairs \(0\le i,j<3\) with \(i+j\not\equiv0\pmod3\), in the
same increasing order as the defining Fourier square word.
Every row has even parity. Its nonidentity target is
\[
                         \alpha_3=q_3(f_3)=(0,0,3,0).
\]
The program verifies localization by direct word reduction,
checks the gcd formula on \(8784\) basis cases, and constructs the
finite word for \(\mathcal S=\{2,3,4,6,9\}\).
The result has \(2480\) reduced letters in the \(y_j\)-basis and
\(14076\) reduced letters after expansion in \(x,y\).
A separate Reidemeister--Schreier implementation on that expanded
ordinary word verifies every prescribed finite value and integral
exponent. The \(c_n\) checks cover all remaining indices by the
finite support bound.

The initial control word has \(c_4(f_3)=-4\), so the correction is substantive.
Replacing the selecting \(y_1\) in \(P\) by \(y_0\) leaves a
nontrivial \(\delta_3\)-image, with finite value \((5,5,2,0)\);
this tests the exact localization choice. The complete output is kept with the program. This computation tests the finite ordinary-word construction in its
specified \(p=3\) model. The proof above supplies the fixed
\(p=163\) result and the profinite passage.

\space
\section{A cubic obstruction over the entire class-two fiber}
\label{sec:finite-class-three-obstruction}

The class-two image of the Fourier word satisfies the cycle equations, but
no word with that image can satisfy the two-cycle equation one nilpotency
class higher. Two finite noncommutative algebra constructions detect the
obstruction and account for every possible change within the fiber.

Put \(p=163\), let \(F=F(x,y)\) be the ordinary free group, and set
\[
 L=\ker\bigl(F\longrightarrow(\mathbb Z/p\mathbb Z)^2\bigr),\qquad
 Q^{(j)}_2=F/\bigl(\gamma_{j+1}(L)L^4\bigr).
\]
Here \([a,b]=aba^{-1}b^{-1}\), \(\gamma_1(L)=L\),
\(\gamma_{j+1}(L)=[\gamma_j(L),L]\), and \(L^4\) is the subgroup generated
by fourth powers of elements of \(L\).  Let \(\tau\) interchange \(x\)
and \(y\).  Every displayed denominator is characteristic in \(L\)
and normal in \(F\); it is also preserved by \(\tau\).
Write \(q_2:\widehat F_2\to Q_2^{(2)}\) for the natural quotient
map.  Finiteness of the class-three quotient, and hence of the
class-two quotient, is verified below.

Proposition~\ref{prop-aq-finite-formal-identities} and the ordered-word
construction in Theorem~\ref{thm-aq-finite-metabelian-pentagon} give the
following precise coefficient data.  There is a field \(k=\mathbb F_{2^{162}}\), an element
\(\zeta\) of order \(p\) with \(k=\mathbb F_2(\zeta)\), and
\(\xi\in\mathbb F_8\subset k\) satisfying \(\xi^3+\xi+1=0\).
The integer coefficients of the exact ordered word are
\(\epsilon_{ij}=2e_{ij}\), with \(e_{ij}\in\{0,1\}\), and
\begin{equation}
 f=\prod_{i=0}^{p-1}\prod_{j=0}^{p-1}g_{ij}^{2e_{ij}},
 \qquad
 g_{ij}=x^iy^j[x,y]y^{-j}x^{-i}.
 \label{eq:class-three-ordered-word}
\end{equation}
Both indices increase in the displayed order.  Define
\[
 H(U,V)=\sum_{i,j=0}^{p-1}e_{ij}U^iV^j\in\mathbb F_2[U,V].
\]
Symmetry of the Fourier coefficients gives \(e_{ij}=e_{ji}\).  Fourier
inversion and the coefficient identities give
\begin{equation}
 H(1,1)=0,
 \qquad
 H(\zeta,\zeta)=\frac{\xi^2}{(\zeta+1)^2}.
 \label{eq:class-three-coefficient-input}
\end{equation}
For completeness, the second value follows directly from
\(c_0(1)=\xi\), \(c_0(2)=\xi^2\), and
\[
 H(\zeta^u,\zeta^v)
 =\frac{c_0(u)+c_0(v)+c_0(u+v)}
              {(\zeta^u-1)(\zeta^v-1)}\quad(uv\ne0).
\]
The axis values of \(H\) vanish.  These are identities for the exact word \(f\).

\begin{theorem}[An obstruction over the entire class-two fiber]
\label{thm-aq-finite-class-three-obstruction}\label{thm:finite-class-three-obstruction}
For every \(w\in\widehat F_2\) whose image in \(Q^{(2)}_2\) equals
the image of the exact word \(f\), one has
\[
                     \tau(w)w\ne1\quad\hbox{in }Q^{(3)}_2.
\]
Consequently no Grothendieck--Teichm\"uller element, at any multiplier,
has this conjugator class in \(Q^{(2)}_2\).
\end{theorem}

\sourcecredit{The exact full-fiber obstruction is \cite[Theorem~36.14]{C5AArithmeticQuotient2026}. The noncommutative power-series method has the classical source \cite[Section~2, equations~(8)--(9), printed p.~111]{C5AMagnus1937}. The first proof uses a two-variable covering-graph detector; the second uses the characteristic free-product Magnus quotient and its complete cubic calculation.}

\begin{proof}\label{proof:finite-class-three-covering-detector}
\textbf{1. An interior diagonal coefficient.}\quad There is an integer \(r\) with \(1\le r\le p-2\) for which
\(e_{rr}=1\).
Let \(D(T)=\sum_{i=0}^{p-1}e_{ii}T^i\).  In characteristic two,
the off-diagonal terms of \(H(T,T)\) cancel in pairs.  Thus
\[
 H(T,T)=\sum_i e_{ii}T^{2i}=D(T)^2.
\]
Equation~\eqref{eq:class-three-coefficient-input}, together with injectivity
of squaring in a field, yields
\begin{equation}
 D(1)=0,
 \qquad D(\zeta)=\frac{\xi}{\zeta+1}\ne0.
 \label{eq:class-three-diagonal-evaluation}
\end{equation}
Suppose all interior coefficients vanish.  Then
\(D(T)=e_{00}+e_{p-1,p-1}T^{p-1}\), and \(D(1)=0\) says that
the two coefficients coincide.  They cannot both vanish, by the second
identity in \eqref{eq:class-three-diagonal-evaluation}.  They therefore both equal
one, whence
\[
 \frac{\xi}{\zeta+1}=1+\zeta^{-1},
 \qquad \xi=\zeta+\zeta^{-1}.
\]
This would make \(\zeta\) a root of
\(T^2+\xi T+1\in\mathbb F_8[T]\), so its degree over \(\mathbb F_8\) would
be at most two.  But \(\mathbb F_8(\zeta)=k\), and the already established
degree \([k:\mathbb F_2]=162\) gives \([k:\mathbb F_8]=54\).  This contradiction
proves the asserted existence of \(r\).

Fix such an \(r\) for the rest of the proof.  The argument applies to
each of the three allowed roots \(\xi\); no numerical choice of that
root or of the Fourier coefficient table is needed.

\paragraph{2. The covering graph and its complete first homology.}

Consider the graph \(\Gamma\) with vertices
\((i,j)\in(\mathbb Z/p\mathbb Z)^2\), a directed \(x\)-edge from \((i,j)\)
to \((i+1,j)\), and a directed \(y\)-edge from \((i,j)\) to
\((i,j+1)\).  Reverse traversal means the inverse letter.  The words
that give closed paths at \((0,0)\) are exactly the elements of \(L\).
Free reduction cancels successive opposite edge traversals, so this
identifies \(L\) with the based fundamental group of \(\Gamma\).
Contracting any spanning tree gives a free group of rank
\[
                  2p^2-p^2+1=p^2+1.
\]
The same contraction identifies
\(L/[L,L]L^2\) with the cycle space
\(H_1(\Gamma;\mathbb F_2)\).

Let \(C_{ij}\) be the homology class of \(g_{ij}\).  Its chain is
the boundary of the elementary square with lower left vertex
\((i,j)\), because the initial path \(x^iy^j\) and its inverse
cancel in homology.  Let \(A\) and \(B\) be the classes of
\(x^p\) and \(y^p\), respectively.

The classes \(C_{ij},A,B\) generate the cycle space and satisfy
exactly the one relation
\begin{equation}
                         \sum_{i,j}C_{ij}=0.
 \label{eq:class-three-face-homology-relation}
\end{equation}
Here is a direct verification.  Each edge occurs in exactly two face
boundaries, proving the displayed relation.  If
\(\sum t_{ij}C_{ij}=0\), the coefficient of the horizontal edge at
\((i,j)\) gives \(t_{ij}=t_{i,j-1}\), and the coefficient of the
vertical edge gives \(t_{ij}=t_{i-1,j}\).  Consequently all \(t_{ij}\)
coincide, so the space of relations among the faces is one dimensional.
Their span has dimension \(p^2-1\).  Counting crossings of the seam
\(i=p-1\) by horizontal edges, modulo two, is zero on every face,
one on \(A\), and zero on \(B\).  Counting vertical crossings of
\(j=p-1\) similarly gives zero on faces and the values zero, one on
\(A,B\).  The two handle cycles are therefore independent modulo
the face span.  The resulting dimension is \(p^2+1\), the dimension
of the entire cycle space.  This proves both generation and the exact
relation statement.

The interchange of the two graph coordinates induces \(\tau\), and
on this complete homology presentation it sends
\begin{equation}
              C_{ij}\longmapsto C_{ji},\qquad A\longleftrightarrow B.
 \label{eq:class-three-swap-homology}
\end{equation}
The reversed orientation of a square contributes no sign over
\(\mathbb F_2\).

Let \(V=\mathbb F_2X\oplus\mathbb F_2Y\).  Define a linear map
\(\phi:H_1(\Gamma;\mathbb F_2)\to V\) by
\begin{equation}
 \begin{gathered}
 \phi(C_{00})=X,\quad \phi(C_{rr})=Y,\quad
 \phi(C_{p-1,p-1})=X+Y,\\
 \phi(C_{ij})=0\ \hbox{otherwise},\quad
 \phi(A)=\phi(B)=0.
 \end{gathered}
 \label{eq:class-three-linear-covering-detector}
\end{equation}
The three displayed face values sum to zero.  The exact relation
statement therefore proves that \(\phi\) is well defined.
Equation~\eqref{eq:class-three-swap-homology} proves
\begin{equation}
                            \phi\tau=\phi
                  \quad\hbox{on all of }H_1(\Gamma;\mathbb F_2).
 \label{eq:class-three-homological-swap-invariance}
\end{equation}
In particular this assertion includes both handle cycles.

\paragraph{3. A finite noncommutative algebra detector.}

Let
\[
 \mathcal A=\mathbb F_2\langle X,Y\rangle/
       (\hbox{all words of length at least four}),
 \qquad J=(X,Y)\subset\mathcal A,
 \qquad G=1+J.
\]
Concatenation of words, with words of length at least four set to zero,
defines an associative algebra.  The monomials of lengths one, two,
and three form a basis of \(J\), of dimension \(2+4+8=14\).
Thus \(|G|=2^{14}\).  For \(a\in J\),
\[
 (1+a)^{-1}=1+a+a^2+a^3,
 \qquad (1+a)^4=1+a^4=1.
\]
These identities hold even though the algebra is noncommutative,
because only powers of the single element \(a\) occur.  Furthermore,
\begin{equation}
 [1+J^s,1+J^t]\subseteq1+J^{s+t}.
 \label{eq:class-three-algebra-filtration}
\end{equation}
Indeed the images of \(1+a\) and \(1+b\) commute modulo
\(J^{s+t}\) when \(a\in J^s\) and \(b\in J^t\).
Consequently \(G\) has nilpotency class at most three and exponent
dividing four.

We now construct a specific homomorphism \(m:L\to G\).
Use the integer representatives \(0,\ldots,p-1\) for the coordinates.
Put
\[
 v_0=X,\qquad v_r=Y,\qquad v_{p-1}=X+Y,
 \qquad v_i=0\ \hbox{for all other }i,
 \qquad S_i=\sum_{a=0}^{i-1}v_a.
\]
The total sum of the \(v_i\) is zero, so \(S_p=S_0=0\).
Label the directed edges by the following elements of \(G\):
\begin{equation}
 \begin{aligned}
 x\hbox{-edge at }(i,j)&:\quad 1+a(i,j),&
 a(i,j)&=\begin{cases}v_i&j>i,\\0&j\le i,\end{cases}\\
 y\hbox{-edge at }(i,j)&:\quad 1+b(i,j),&
 b(i,j)&=\begin{cases}S_i&j=p-1,\\0&j<p-1.\end{cases}
 \end{aligned}
 \label{eq:class-three-covering-edge-labels}
\end{equation}
Label a reverse traversal by the inverse of the forward label.
Multiplying labels along a based closed path defines \(m\).
Cancelling consecutive inverse edges does not change the product, and
concatenating based loops multiplies the products.  These facts prove
directly that \(m\) is a well-defined homomorphism on \(L\).

All labels along the path \(x^iy^j\), for \(0\le i,j<p\), are
one: its horizontal part lies on row zero, and its vertical part never
uses the wrapping edge in row \(p-1\).  Therefore
\begin{equation}
 m(g_{ij})=(1+a(i,j))(1+b(i+1,j))
       (1+a(i,j+1))^{-1}(1+b(i,j))^{-1},
 \label{eq:class-three-face-magnus-values}
\end{equation}
where the arguments of the edge-label functions are reduced modulo
\(p\) before the integer comparisons in
\eqref{eq:class-three-covering-edge-labels} are made.
The degree-one term of this expression is \(v_i\) when \(i=j\)
and zero otherwise.  To check the wrapping case explicitly, if
\(j=p-1\) and \(i<p-1\), its degree-one term is
\(v_i+S_{i+1}+S_i=0\); if \(i=j=p-1\), it is
\(S_{p-1}=v_{p-1}\).  For \(j<p-1\), the two vertical labels
are one, and the horizontal labels differ precisely when \(i=j\).
The images of \(x^p\) and \(y^p\) are both one, by their edge
labels.  The induced degree-one map of \(m\) is thus exactly \(\phi\).

There are stronger exact square identities:
\begin{equation}
 \begin{aligned}
 m(g_{00})&=(1+X)^{-1},&m(g_{rr})&=(1+Y)^{-1},&
 m(g_{p-1,p-1})&=(1+X+Y)^{-1},\\
 m(g_{ii}^2)&=1+v_i^2&&\text{for every }i,&
 m(g_{ij}^2)&=1&&\text{when }i\ne j.
 \end{aligned}
 \label{eq:class-three-face-squares}
\end{equation}
For a diagonal face with \(i<p-1\), formula
\eqref{eq:class-three-face-magnus-values} is \((1+v_i)^{-1}\); at
\(i=p-1\) it is \((1+S_{p-1})^{-1}=(1+v_{p-1})^{-1}\).
Squaring gives \(1+v_i^2\), since \(v_i^4=0\).
Every off-diagonal face has zero degree-one term, so its value is
\(1+t\) with \(t\in J^2\); its square is \(1+t^2=1\).
This proves every case of \eqref{eq:class-three-face-squares}.

\paragraph{4. Swap invariance on the cubic kernel.}

The exponent and class bounds on \(G\) show that \(m\) kills
\(\gamma_4(L)L^4\).  It therefore induces a homomorphism
\begin{equation}
 \overline m:N=L/\bigl(\gamma_4(L)L^4\bigr)\longrightarrow G.
 \label{eq:class-three-kernel-detector}
\end{equation}
This is a map on the congruence kernel quotient; no extension of it to
the whole free group is asserted or needed.

We claim that
\begin{equation}
           m(\tau(z))=m(z),\qquad m(\tau(z)z)=1
                         \quad\text{for every }z\in\gamma_3(L).
 \label{eq:class-three-cubic-norm-invariance}
\end{equation}
Here is the full calculation.  If \(u,v,w\in L\) have degree-one
images \(U,V,W\in V\), expanding products and inverses modulo
\(J^4\) gives
\begin{equation}
 m([[u,v],w])
  =1+(UV+VU)W+W(UV+VU).
 \label{eq:class-three-triple-commutator}
\end{equation}
Indeed, \(m([u,v])\) has degree-two term \(UV+VU\), and its
degree-three term commutes with every element of \(G\).  Taking its
commutator with \(m(w)\) therefore gives exactly the displayed
degree-three expression.  The formula depends only on \(\phi\),
not on the degree-two or degree-three terms of \(m(u),m(v),m(w)\).
Equation~\eqref{eq:class-three-homological-swap-invariance} makes this formula
unchanged when \(u,v,w\) are all replaced by their \(\tau\)-images.

For clarity, these triple commutators suffice for all of
\(\gamma_3(L)\) after applying \(m\).  The elementary identities
\[
 [ab,c]=a[b,c]a^{-1}[a,c],
 \qquad [a,bc]=[a,b]b[a,c]b^{-1}
\]
expand commutators of products into products of conjugates of
commutators.  They show that \([\gamma_2(L),L]\), modulo
\(\gamma_4(L)\), is generated by the classes of
\([[u,v],w]\).  Equivalently, the commutator pairing
\((\gamma_2/\gamma_3)\times(L/\gamma_2)\to\gamma_3/\gamma_4\)
is additive in each argument, and \(\gamma_2/\gamma_3\) is generated
by classes of \([u,v]\).  Their images lie in \(1+J^3\), which
is central in \(G\); products there are addition of cubic terms.
It follows that \(m\tau=m\) on all of \(\gamma_3(L)\).
Every element of \(1+J^3\) has square one.  This proves both claims
in \eqref{eq:class-three-cubic-norm-invariance}.

\paragraph{5. The nonzero swap defect of the exact word.}

The following word identity in the ordinary free group specifies all
conjugation corrections under the swap:
\begin{equation}
 \tau(g_{ij})=h_{ij}g_{ji}^{-1}h_{ij}^{-1},
 \qquad h_{ij}=y^ix^jy^{-i}x^{-j}\in L.
 \label{eq:class-three-swapped-face-word}
\end{equation}
To verify it, insert the definition of \(g_{ji}\), cancel the two
paths \(x^jy^i\), and use \([y,x]=[x,y]^{-1}\).
As \(G\) has exponent dividing four, the image of
\(g_{ji}^{-2}\) equals the image of \(g_{ji}^2\).
All the latter images belong to \(1+J^2\), an abelian subgroup:
products of two elements of \(J^2\) vanish.  The same is true of
their conjugates.  Off-diagonal squares are one by
\eqref{eq:class-three-face-squares}.  Consequently the exact product
order in \eqref{eq:class-three-ordered-word}, without any change to the word
itself, gives
\begin{equation}
 m(\tau(f)f)=\prod_{i=0}^{p-1}
       [m(h_{ii}),1+v_i^2]^{e_{ii}}.
 \label{eq:class-three-defect-factorization}
\end{equation}
In this equality each \(1+v_i^2\) is its own inverse.  Thus the
paired factors are exactly the displayed group commutators.

The path for \(h_{ii}=y^ix^iy^{-i}x^{-i}\) has three sides with
identity edge labels.  Its horizontal side in row \(i\) has labels
\(1+v_s\), for \(0\le s<i\), in that order.  Hence
\begin{equation}
                 m(h_{ii})=\prod_{s=0}^{i-1}(1+v_s),
       \qquad m(h_{ii})\equiv1+S_i\pmod{J^2}.
 \label{eq:class-three-rectangle-value}
\end{equation}
If \(T\in J\) has degree-one term \(T_1\), direct expansion gives
\[
                  [1+T,1+v^2]=1+T_1v^2+v^2T_1.
\]
Only three indices in \eqref{eq:class-three-defect-factorization} can
therefore contribute.  At \(i=0\), \(S_0=0\), so the contribution
is one.  At \(i=r\), \(S_r=X\) and \(v_r=Y\), so it is
\(1+XY^2+Y^2X\); the exponent is \(e_{rr}=1\).  At \(i=p-1\),
\(S_{p-1}=v_{p-1}=X+Y\), and this element commutes with its own
square, so the contribution is again one.  We have proved the exact
identity
\begin{equation}
                        m(\tau(f)f)=1+XY^2+Y^2X\ne1.
 \label{eq:class-three-nonzero-cubic-defect}
\end{equation}
The two words \(XYY\) and \(YYX\) are distinct members of the
specified monomial basis of \(J^3\); their sum is nonzero.

\paragraph{6. Every profinite element in the fiber.}

First, \(Q^{(3)}_2\) is finite.  The graph description makes \(L\)
a finitely generated free group.  Its quotient \(N\) in
\eqref{eq:class-three-kernel-detector} is finitely generated, nilpotent of
class at most three, and of exponent dividing four.  Each of its three
successive lower-central quotients is a finitely generated abelian
group of exponent dividing four.  To see finite generation without
an extra theorem, choose finitely many generators of \(N\) and apply
the two commutator identities above modulo the next lower-central
term.  They express each successive quotient as generated by the
finitely many simple commutators of its weight in those generators.
All three quotients are therefore finite, and so is \(N\).
The quotient \(Q^{(3)}_2/N\simeq(\mathbb Z/p\mathbb Z)^2\) is finite as well.
The ordinary quotient maps thus extend uniquely to the profinite
completion \(\widehat F_2\).

Write \(\bar f,\bar w\) for the images of \(f,w\) in
\(Q^{(3)}_2\).  The kernel of the natural map
\(Q^{(3)}_2\to Q^{(2)}_2\) is exactly the image of
\(\gamma_3(L)\): the factor \(L^4\) already vanishes in
\(Q^{(3)}_2\).  Therefore the fiber condition permits the expression
\[
                      \bar w=\bar f z,
       \qquad z\in\operatorname{image}(\gamma_3(L)).
\]
This uses only elements of the finite quotient, so it covers every
profinite \(w\), with no choice of an ordinary word representing
\(w\) in \(\widehat F_2\).  Both \(\bar f\) and \(\bar w\)
belong to \(N\).  The elements \(z\) and \(\tau(z)\) are central
in \(N\), since \([\gamma_3(L),L]\subseteq\gamma_4(L)\).  Thus
\[
             \tau(\bar w)\bar w
              =\tau(\bar f)\bar f\,\tau(z)z.
\]
Apply the well-defined map \(\overline m:N\to G\).
Choose any preimage of \(z\) in \(\gamma_3(L)\); the invariance
calculation \eqref{eq:class-three-cubic-norm-invariance} gives
\(\overline m(\tau(z)z)=1\), independently of that choice.
Equation~\eqref{eq:class-three-nonzero-cubic-defect} now gives
\[
       \overline m\bigl(\tau(\bar w)\bar w\bigr)
                     =1+XY^2+Y^2X\ne1.
\]
This proves the assertion for the whole fiber.  Notice that the
detector has only been applied inside \(N\); its construction does
not presume a homomorphism \(F\to G\).

Finally, the defining two-cycle equation for a
Grothendieck--Teichm\"uller conjugator is
\(w(y,x)w(x,y)=1\), independently of the multiplier.
It would survive in every finite quotient of \(\widehat F_2\).
The nonzero value just proved rules it out for every conjugator with
the specified image in \(Q^{(2)}_2\), at every multiplier.

\end{proof}

\subsection{A characteristic free-product Magnus quotient}

The covering detector acts on the congruence kernel.  The following
construction also gives a finite quotient of the entire free group in
which the defect is unchanged throughout the class-two fiber.

\begin{proof}[Second proof of Theorem~\ref{thm-aq-finite-class-three-obstruction}]
\label{proof:finite-class-three-characteristic-magnus}
\textbf{1. The diagonal Fourier polynomial.}\quad Put
\[
 b_k=\sum_{\substack{0\le i,j<p\\i+j=k\ ({\rm mod}\ p)}}e_{ij},
 \qquad B(T)=\sum_{k=0}^{p-1}b_kT^k\in\mathbb F_2[T].
\]
Thus \(B\) is the remainder of \(H(T,T)\) modulo \(T^p-1\).
Fourier inversion gives
\begin{equation}
 B(1)=0,\qquad
 B(\zeta^u)=\frac{c_0(2u)}{(\zeta^u-1)^2}\quad(u\ne0).
 \label{eq-aq-finite-diagonal-half-polynomial}
 \csname ltx@label\endcsname{eq:class-three-diagonal-half-polynomial}
\end{equation}
Here passage from the even Fourier coefficients to \(e_{ij}\) uses
the established additive isomorphism \(2\mathcal O_4\simeq k\);
it is not division by two inside \(\mathcal O_4\).
In particular \(B(\zeta)=\xi^2/(\zeta-1)^2\ne0\).
The support of \(B\) cannot be contained in \(\{0,p-2\}\).
Otherwise \(B(1)=0\) would make it either zero or
\(1+T^{p-2}\).  The zero polynomial is excluded by its value at
\(\zeta\), while the other choice gives
\[
 \xi^2=(1+\zeta^{-2})(\zeta-1)^2
                 =(\zeta+\zeta^{-1})^2.
\]
Injectivity of Frobenius would imply
\(\xi=\zeta+\zeta^{-1}\), so \(\zeta\) would satisfy
\(T^2+\xi T+1=0\) over \(\mathbb F_8\).  An extension of
\(\mathbb F_8\) of degree at most two embeds in
\(\mathbb F_{64}\), whose multiplicative group has order \(63\).
It cannot contain an element of order \(163\).  Hence
\begin{equation}
           b_k=1\quad\text{for some }k\notin\{0,161\}.
 \label{eq-aq-finite-nonexceptional-coefficient}
 \csname ltx@label\endcsname{eq:class-three-nonexceptional-coefficient}
\end{equation}
The relation to the first proof's polynomial is
\(B(T)\equiv D(T)^2\pmod{T^p-1}\); equivalently,
\(b_{2i\ ({\rm mod}\ p)}=e_{ii}\).  Thus the two coefficient
arguments identify the same nonzero data, in different coordinates.

\paragraph{2. The free kernel of a cyclic free product.}
Let
\[
 \mathscr E=C_p*C_p=\langle a,b:a^p=b^p=1\rangle,
 \qquad \mathscr F=\ker(\mathscr E\longrightarrow C_p),
\]
where both generators have the same image in \(C_p\).
The group \(\mathscr F\) is free on
\begin{equation}
 z_i=a^ib^{-i}\quad(1\le i<p),\qquad z_0=z_p=1.
 \label{eq:class-three-free-product-basis}
\end{equation}
An explicit presentation proves this.  For the transversal
\(1,b,\ldots,b^{p-1}\), the nontrivial Schreier generators are
\(g_i=b^iab^{-i-1}\), \(0\le i<p\); the generators obtained
from \(b\) vanish because \(b^p=1\).  Rewriting \(a^p=1\)
gives the single relation \(g_0\cdots g_{p-1}=1\).
Rewriting its conjugates by transversal elements gives cyclic
permutations of this relation, which impose no additional relation.
Thus the kernel has presentation
\[
            \langle g_0,\ldots,g_{p-1}\mid
                          g_0\cdots g_{p-1}=1\rangle.
\]
One can verify that this is the entire kernel presentation without
assuming any additional rewriting relation.  Let \(K\) be the group
with the displayed presentation.  Cyclic rotation of the \(g_i\)
preserves its relation and defines an automorphism of order dividing
\(p\).  Form \(K\rtimes\langle t:t^p=1\rangle\), where
\(t g_i t^{-1}=g_{i+1}\), with indices modulo \(p\).  The elements
\(a'=g_0t\), \(b'=t\) satisfy
\((a')^p=g_0\cdots g_{p-1}=1\) and \((b')^p=1\).
They generate this semidirect product.  Conversely the assignments
\(t\mapsto b\), \(g_i\mapsto b^iab^{-i-1}\) respect all its
relations in \(\mathscr E\).  The two resulting maps are inverse
on the stated generators.  They identify the map to \(C_p\) with
the semidirect-product projection and its kernel with \(K\).
Eliminating \(g_{p-1}\) makes it free of rank \(p-1\).
The successive products satisfy
\(g_0\cdots g_{i-1}=a^ib^{-i}=z_i\), by direct cancellation,
and the inverse change is \(g_i=z_i^{-1}z_{i+1}\).
This triangular change of generators proves
\eqref{eq:class-three-free-product-basis}.

\paragraph{3. A characteristic Magnus kernel.}
Let
\[
 \mathscr A=\mathbb F_2\langle X_1,\ldots,X_{p-1}\rangle/
       (\text{all monomials of degree at least four}),
 \qquad \mathfrak J=(X_1,\ldots,X_{p-1}),
\]
and let \(\mathscr P\) be the subgroup of \(1+\mathfrak J\)
generated by \(1+X_i\).  The group is finite, since the algebra
is finite dimensional over \(\mathbb F_2\).  The identities
\[
 [1+\mathfrak J^s,1+\mathfrak J^t]
       \subseteq1+\mathfrak J^{s+t},\qquad
 (1+v)^4=1+v^4=1
\]
prove that it has class at most three and exponent dividing four.
These are the same elementary filtered-algebra identities used in the
first proof.

Let \(\rho:\mathscr F\to\mathscr P\) send \(z_i\) to
\(1+X_i\).  Its kernel is characteristic in \(\mathscr F\).
Indeed, an automorphism \(\sigma\) of the free group defines the
algebra substitution
\[
                 X_i\longmapsto\rho(\sigma(z_i))-1.
\]
The substituted expressions have zero constant term.  Products of at
least four such expressions vanish, so the substitution respects the
truncation ideal.  Evaluation of words and their inverses gives
\(S_\sigma(\rho(u))=\rho(\sigma(u))\) for every
\(u\in\mathscr F\).  In particular it preserves the condition
\(\rho(u)=1\).  Applying the same argument to \(\sigma^{-1}\)
gives invariance in both directions.  This establishes characteristic
invariance without any assertion that the truncated map is injective.

Since \(\mathscr F\unlhd\mathscr E\), the kernel is normal in
\(\mathscr E\).  Therefore
\[
                \mathscr Q=\mathscr E/\ker\rho
\]
is a finite group in an exact sequence
\(1\to\mathscr P\to\mathscr Q\to C_p\to1\), split by
the image of \(a\).  The map \(F(x,y)\to\mathscr Q\) sending
\(x\mapsto a\), \(y\mapsto b\) is surjective.  It sends \(L\)
into \(\mathscr P\), because its quotient map to \(C_p\) is
the sum of the two exponents modulo \(p\).  It kills
\(\gamma_4(L)L^4\), and hence induces a surjective morphism
\begin{equation}
                         Q_2^{(3)}\longrightarrow\mathscr Q.
 \label{eq-aq-finite-magnus-quotient}
 \csname ltx@label\endcsname{eq:class-three-characteristic-magnus-quotient}
\end{equation}

\paragraph{4. Exact invariance throughout the class-two fiber.}
Interchanging \(a,b\) preserves \(\mathscr F\) and descends to
\(\mathscr Q\), by characteristic invariance of the kernel.
Write \(\tau\) also for this involution.  Its exact formulas are
\begin{equation}
 \tau(z_i)=z_i^{-1},\qquad
 \tau(X_i)=X_i+X_i^2+X_i^3.
 \label{eq:class-three-magnus-swap-substitution}
\end{equation}
The second formula is the expansion of \((1+X_i)^{-1}-1\).
Every element of \(\gamma_3(\mathscr P)\) lies in
\(1+\mathfrak J^3\), so it has the form \(1+T_3\) for a
homogeneous cubic polynomial \(T_3\).  It is central in
\(\mathscr P\), has square one, and is fixed by \(\tau\),
because the substitution leaves every cubic monomial unchanged after
truncation.

If \(q_2(w)=q_2(f)\), the image of \(f^{-1}w\) in the finite
group \(\mathscr Q\) lies in \(\gamma_3(\mathscr P)\): the
kernel of \(Q_2^{(3)}\to Q_2^{(2)}\) is the image of
\(\gamma_3(L)\), and fourth powers have already been killed.
This also applies to profinite \(w\), through the finite quotient
maps.  Write its image as \(fz\), with
\(z\in\gamma_3(\mathscr P)\).  Both \(f\) and \(\tau(f)\)
belong to \(\mathscr P\); centrality, \(\tau(z)=z\), and
\(z^2=1\) yield the exact equality
\begin{equation}
                        \tau(w)w=\tau(f)f\quad\text{in }\mathscr Q.
 \label{eq-aq-finite-whole-fibre-invariance}
 \csname ltx@label\endcsname{eq:class-three-whole-fiber-invariance}
\end{equation}

\paragraph{5. The quadratic part of the exact ordered word.}
Direct multiplication in \(\mathscr E\) gives
\[
 a z_i a^{-1}=z_{i+1}z_1^{-1},\qquad
 b=z_1^{-1}a,\qquad [a,b]=z_1z_2^{-1}z_1.
\]
Use indices modulo \(p\) and put \(X_0=0\).
On the first Magnus layer, conjugation by \(a\) sends
\(X_i\) to \(X_{i+1}+X_1\).  Conjugation by \(b\) has the
same effect, because the additional conjugation by \(z_1^{-1}\)
acts trivially on that layer.  Induction shows that the \(k\)-th
iterate sends \(X_i\) to \(X_{i+k}+X_k\): the two terms
\(X_1\) arising at each induction step cancel in characteristic two.
The displayed expression for \([a,b]\) has linear term \(X_2\).
It follows that the linear term of
\(a^ib^j[a,b]b^{-j}a^{-i}\) is
\begin{equation}
                              X_{i+j+2}+X_{i+j}.
 \label{eq:class-three-conjugated-face-linear-term}
\end{equation}

For a Magnus series \(h=1+l+q+r\), with homogeneous parts of
degrees one, two, and three, multiplication gives
\[
                         h^2=1+l^2+lq+ql.
\]
Every nontrivial factor in the exact word \(f\) is such a square.
Products of positive-degree terms from different factors have degree
at least four and vanish.  Thus its actual image is
\begin{equation}
 f=1+\mathcal F_2+\mathcal F_3,
 \qquad
 \mathcal F_2=\sum_{k=0}^{p-1}b_k(X_{k+2}+X_k)^2,
 \label{eq:class-three-magnus-quadratic-part}
\end{equation}
where \(\mathcal F_3\) is the actual homogeneous cubic part of
the ordered product.  No choice or omission of that cubic part has
been made.

\paragraph{6. The uncancelled cubic terms.}
Let \(\partial\) be the derivation of the free associative algebra
defined by \(\partial(X_i)=X_i^2\).  It raises degree by one.
The exact swap substitution
\eqref{eq:class-three-magnus-swap-substitution} gives, after truncation,
\[
 \tau(\mathcal F_2)=\mathcal F_2+\partial(\mathcal F_2),
 \qquad \tau(\mathcal F_3)=\mathcal F_3.
\]
Indeed, a quadratic monomial acquires its two possible cubic terms
by substituting \(X_i^2\) in one factor; replacing both factors,
or substituting a cubic term, gives degree at least four.  Every cubic
monomial keeps only its degree-one substitutions.  Multiplication
therefore gives the exact equality
\begin{equation}
                              \tau(f)f=1+\partial(\mathcal F_2).
 \label{eq:class-three-magnus-cubic-defect}
\end{equation}
For distinct nonzero indices \(i,j\), the derivation gives
\[
 \partial((X_i+X_j)^2)
   =X_i^2X_j+X_iX_j^2+X_j^2X_i+X_jX_i^2.
\]
These are four distinct cubic monomials.  If one index is zero, the
expression vanishes: \(X_0=0\) and
\(\partial(X_i^2)=X_i^2X_i+X_iX_i^2=0\).
The unordered pairs \(\{k,k+2\}\) are distinct as \(k\) runs
modulo \(163\).  Equality with the same orientation makes the
indices equal; equality with reversed orientation would force
\(4=0\pmod{163}\), which is impossible.  Each displayed cubic
monomial determines its unordered pair of letters.  Therefore no
cubic contribution belonging to one
\(k\notin\{0,161\}\) can cancel a contribution from another.
Equation~\eqref{eq-aq-finite-nonexceptional-coefficient} proves
\(\partial(\mathcal F_2)\ne0\).

The quotient map \eqref{eq-aq-finite-magnus-quotient}, the exact
fiber invariance \eqref{eq-aq-finite-whole-fibre-invariance}, and
the cubic defect now prove the theorem for every profinite word in
the specified fiber.  The defining two-cycle relation in
\(\mathrm{GT}\) is independent of the multiplier, so the final
assertion follows at every multiplier as well.
\end{proof}
\space
\section{The free subgroup inside the finite braid quotients}
\label{sec:finite-free-subgroup-intersection}

The comparison between the free-group and pure-braid quotients needs
an exact kernel intersection.  A retraction supplies it at every
nilpotency class, with the fourth-power subgroup retained.
Continue to write
\[
 L=\ker\bigl(F(x,y)\longrightarrow(\mathbb Z/163\mathbb Z)^2\bigr),
 \qquad
 \mathcal K_4=\ker\bigl(P_4\longrightarrow
                       (\mathbb Z/163\mathbb Z)^6\bigr).
\]
Both homomorphisms are abelianization modulo \(163\).
For a group \(H\), \(H^4\) denotes the subgroup generated by all
fourth powers, and \(\gamma_m(H)\) is its lower central series.

\begin{lemma}[Exact free-subgroup intersection]
\label{lem-aq-finite-free-subgroup-intersection}
\label{lem:finite-free-subgroup-intersection}
The homomorphism \(i:F_2=F(x,y)\to P_4\) given by
\(i(x)=A_{12}\), \(i(y)=A_{23}\) is injective.  With this
identification, for every integer \(m\geq2\),
\begin{equation}
 F_2\cap\gamma_m(\mathcal K_4)\mathcal K_4^4
                  =\gamma_m(L)L^4.
 \label{eq:finite-free-subgroup-intersection} \end{equation}  \end{lemma} \sourcecredit{The statement and its retraction proof are \cite[Lemma~36.15]{C5AArithmeticQuotient2026}.
The pure-braid presentation used here is the one already established
in Section~\ref{sec:finite-affine-pentagon}, with its classical source
\cite[\S3, p.~52]{CohenSuciu1995}.  The argument below gives the
retraction, its exponent-vector formulas and both containments
explicitly.  No novelty is claimed for the general retraction method.}

\begin{proof}\label{proof:finite-free-subgroup-intersection}
Forget the fourth strand to obtain \(P_4\to P_3\).  Write
\(a=A_{12}\), \(b=A_{13}\), \(d=A_{23}\) in \(P_3\).
Its presentation has the cyclic relations
\[
                         abd=bda=dab.
\]
Their common product \(c=abd\) is central: for example
\(ac=a(bda)=(abd)a=ca\), and the other two equalities follow
by the same cyclic calculation.  Conversely, after adjoining \(c\)
and eliminating \(b=a^{-1}cd^{-1}\), these relations say exactly
that \(c\) commutes with \(a,d\).  Thus
\[
                    P_3\simeq F(a,d)\times\langle c\rangle,
                    \qquad\langle c\rangle\simeq\mathbb Z.
\]
Projection onto the first factor, composed with forgetting the fourth
strand, gives a homomorphism \(r:P_4\to F(x,y)\) satisfying
\begin{equation}
 r(A_{12})=x,\qquad r(A_{23})=y,\qquad
 r(A_{13})=x^{-1}y^{-1},\qquad r(A_{i4})=1.
 \label{eq:finite-braid-free-retraction}
\end{equation}
In particular \(r\circ i=\mathrm{id}_{F_2}\), which proves the
claimed injectivity without presupposing a free-subgroup theorem.

Let \(\ell_{ij}:P_4\to\mathbb Z\) be the exponent coordinate of
\(A_{ij}\) in the abelianization.  Formula
\eqref{eq:finite-braid-free-retraction} gives the exact exponent
coordinates of its image:
\[
 \operatorname{exp}_x r(g)=\ell_{12}(g)-\ell_{13}(g),\qquad
 \operatorname{exp}_y r(g)=\ell_{23}(g)-\ell_{13}(g).
\]
All six coordinates vanish modulo \(163\) for \(g\in\mathcal K_4\),
so \(r(\mathcal K_4)\subseteq L\).  Conversely, an element of
\(L\), regarded as a word in \(A_{12},A_{23}\), has its two
possibly nonzero braid exponent coordinates divisible by \(163\).
Therefore \(i(L)\subseteq\mathcal K_4\).

A homomorphism takes \(\gamma_m(H)\) into the corresponding lower
central subgroup of its image, by induction on \(m\), and takes
each fourth power to the fourth power of the image.  Applying this
to \(i\) proves
\[
 i\bigl(\gamma_m(L)L^4\bigr)
       \subseteq i(F_2)\cap\gamma_m(\mathcal K_4)\mathcal K_4^4.
\]
For the reverse containment, let \(g\) belong to the intersection
on the right.  Since \(g\in i(F_2)\), it satisfies \(i(r(g))=g\).
Since \(g\in\gamma_m(\mathcal K_4)\mathcal K_4^4\), functoriality
and \(r(\mathcal K_4)\subseteq L\) give
\[
                         r(g)\in\gamma_m(L)L^4.
\]
Thus \(g\in i(\gamma_m(L)L^4)\), proving the equality for every
\(m\geq2\).
\end{proof}

In particular, the free quotient of class two embeds in the
corresponding pure-braid quotient by taking \(m=3\), and the
class-three free quotient embeds by taking \(m=4\).  These embeddings
are the maps induced by the same generators \(A_{12},A_{23}\);
the exact kernel equality above proves their injectivity.
\space
\section{A charming shadow excluded by the next finite target}
\label{sec:finite-shadow-nonsurjectivity}

The cubic obstruction prevents the isolated class-two shadow from
lifting to the next finite braid target.  Folding the pentagon into a
free group makes the obstruction apply to every possible multiplier.

Let \(p=163\), and retain
\[
 \mathcal K_n=\ker\bigl(P_n\longrightarrow
                 (\mathbb Z/p\mathbb Z)^{\binom n2}\bigr),\qquad
 L=\ker\bigl(F(x,y)\longrightarrow(\mathbb Z/p\mathbb Z)^2\bigr).
\]
All these maps are abelianization modulo \(p\).  For \(j=2,3\), put
\[
 N^{(j)}=\gamma_{j+1}(\mathcal K_4)\mathcal K_4^4,
 \qquad Q_2^{(j)}=F(x,y)/\gamma_{j+1}(L)L^4.
\]
The notation \(\operatorname{GT}^{\heartsuit}(N)\) denotes the
charming GT-shadows with target \(N\), with the lower targets and
the free subgroup understood in the Dolgushev--Le--Lorenz conventions.

\begin{corollary}[Failure of shadow reduction to be onto]
\label{cor-aq-finite-shadow-nonsurjectivity}
\label{cor:finite-shadow-nonsurjectivity}
Reduction of charming shadows gives a map
\[
 \operatorname{GT}^{\heartsuit}(N^{(3)})
             \longrightarrow\operatorname{GT}^{\heartsuit}(N^{(2)})
\]
whose image does not contain \((0,f)\).
In particular, the charming isolated shadow of
Theorem~\ref{thm-aq-finite-class-two-pentagon} is nongenuine.
Every word furnished by
Theorem~\ref{thm-aq-finite-simultaneous-distribution}
has the same excluded class in \(Q_2^{(2)}\).
\end{corollary}

\sourcecredit{The exact excluded shadow and its folding argument are
\cite[Corollary~36.16]{C5AArithmeticQuotient2026}.
The lower-target definitions are \cite[equations (2.4)--(2.5), p.~9;
Definition~2.19, p.~25, in the 2021 author version]{DLL2024}, with the
insertion maps in its equations (A.18)--(A.19), p.~49.  The proof uses
the complete folding homomorphism already established in
\eqref{eq-aq-finite-folding-map}, the exact kernel intersection in
Lemma~\ref{lem-aq-finite-free-subgroup-intersection}, and the full-fiber
obstruction in Theorem~\ref{thm-aq-finite-class-three-obstruction}.}

\begin{proof}\label{proof:finite-shadow-nonsurjectivity}
\textbf{1. Admissible targets and all insertion preimages.}\quad
For a group \(H\), define
\[
 W_p(H)=[H,H]H^p,
 \qquad R_j(H)=\gamma_{j+1}(W_p(H))W_p(H)^4.
\]
These constructions are functorial under all group homomorphisms.
The pure-braid abelianization gives
\(W_p(P_n)=\mathcal K_n\), so \(N^{(j)}=R_j(P_4)\).
Conjugation by a braid preserves \(\mathcal K_4\): on pure-braid
abelianization it permutes the linking-number coordinates.  It also
preserves the lower-central and fourth-power subgroups of
\(\mathcal K_4\).  Thus each \(N^{(j)}\) is normal in \(B_4\).

The group \(\mathcal K_4\) has finite index in the finitely generated
group \(P_4\), and is finitely generated by coset rewriting.  Its
quotient by \(\gamma_{j+1}(\mathcal K_4)\mathcal K_4^4\) is
nilpotent of class at most \(j\) and exponent dividing four.  Each
lower-central factor is generated by finitely many simple commutators
in a finite generating set and is abelian of exponent dividing four.
Those factors, and hence the quotient, are finite.  Since
\(P_4/\mathcal K_4\) and \(B_4/P_4\) are finite, both
\(N^{(j)}\) have finite index in \(B_4\).  Moreover
\(N^{(3)}\subseteq N^{(2)}\).

For clarity, the lower target is the complete intersection
\[
 (N^{(j)})_{P_3}
    =\bigcap_{\phi\in\{\phi_{123},\phi_{12,3,4},\phi_{1,23,4},
                         \phi_{1,2,34},\phi_{234}\}}
                                  \phi^{-1}(N^{(j)}).
\]
Every displayed homomorphism sends \(R_j(P_3)\) into \(R_j(P_4)\)
by functoriality, giving one inclusion.  The map \(\phi_{123}\)
is the standard insertion of strand four and has a retraction
\(r_3:P_4\to P_3\) obtained by forgetting that strand.  If \(h\)
belongs to the intersection, then \(\phi_{123}(h)\in R_j(P_4)\),
so
\[
            h=r_3\phi_{123}(h)\in R_j(P_3).
\]
This proves equality.  Applying the same argument to the four maps
\(\phi_{12},\phi_{12,3},\phi_{1,23},\phi_{23}:P_2\to P_3\),
using the standard inclusion and its forgetting retraction, gives
\begin{equation}
       (N^{(j)})_{P_3}=R_j(P_3),\qquad
       (N^{(j)})_{P_2}=R_j(P_2).
 \label{eq:finite-shadow-cubic-lower-targets}
\end{equation}
Thus no insertion-preimage condition has been omitted.

Use the established decomposition
\[
 P_3=F(x,y)\times\langle c\rangle,\qquad
 x=A_{12},\quad y=A_{23},\quad c=A_{12}A_{13}A_{23}.
\]
The abelianization vectors of \(x,y,c\) form an integral basis,
and therefore
\(\mathcal K_3=L\times\langle c^p\rangle\).
The second factor is central.  Lower-central subgroups and fourth
powers in this direct product give
\[
 (N^{(j)})_{P_3}
    =\gamma_{j+1}(L)L^4\times\langle c^{4p}\rangle.
\]
In particular the exact induced free-group target is
\begin{equation}
 (N^{(j)})_{F_2}
      =(N^{(j)})_{P_3}\cap F_2
      =\gamma_{j+1}(L)L^4\qquad(j=2,3).
 \label{eq:finite-shadow-cubic-free-targets}
\end{equation}
This agrees with the direct intersection of
Lemma~\ref{lem-aq-finite-free-subgroup-intersection}, now with all
insertion preimages also accounted for.  Similarly
\((N^{(j)})_{P_2}=\langle A_{12}^{4p}\rangle\), so the order
parameter in both targets is \(4p=652\).

The reduction map in the statement is consequently well defined.
The pentagon and both hexagons survive projection from the finer
quotients to the coarser ones.  The required surjective maps in
arities two and three, and on the free-group quotient, remain
surjective after projection.  A commutator representative remains
a commutator representative.  These are precisely the shadow and
charmingness conditions, so reduction preserves charming shadows.

\paragraph{2. Folding the complete pentagon.}
Let \(F(X,Y)\) be free on \(X,Y\), put \(Z=(XY)^{-1}\), and
write \(\pi:P_4\to F(X,Y)\) for the established folding map
\[
 \begin{gathered}
 \pi(A_{12})=\pi(A_{34})=X,\qquad \pi(A_{13})=Y,\\
 \pi(A_{14})=\pi(A_{23})=Z,\qquad
 \pi(A_{24})=Z^{-1}YZ.
 \end{gathered}
\]
The conjugation in the last formula is retained.  If \(\ell_{ij}\)
denotes the integral pure-braid exponent coordinate, then
\[
 \begin{aligned}
 \operatorname{exp}_X\pi(h)
       &=\ell_{12}(h)+\ell_{34}(h)-\ell_{14}(h)-\ell_{23}(h),\\
 \operatorname{exp}_Y\pi(h)
       &=\ell_{13}(h)+\ell_{24}(h)-\ell_{14}(h)-\ell_{23}(h).
 \end{aligned}
\]
All these exponents vanish modulo \(p\) for \(h\in\mathcal K_4\).
Thus \(\pi(\mathcal K_4)\subseteq L_{X,Y}\), where
\(L_{X,Y}\) is the abelianization kernel modulo \(p\) in \(F(X,Y)\).
Functoriality gives a map
\begin{equation}
 P_4/N^{(3)}\longrightarrow
       F(X,Y)/\gamma_4(L_{X,Y})L_{X,Y}^4.
 \label{eq:finite-shadow-cubic-folding-quotient}
\end{equation}

Suppose a charming shadow at \(N^{(3)}\) reduced to \((0,f)\).
Choose a representative \(g\in[F(x,y),F(x,y)]\) of its conjugator,
as allowed by charmingness.  Its full pentagon in \(P_4/N^{(3)}\) is
\[
 \begin{aligned}
 &g(A_{23},A_{34})g(A_{12}A_{13},A_{24}A_{34})g(A_{12},A_{23})\\
 &\hspace{35mm}=g(A_{12},A_{23}A_{24})g(A_{13}A_{23},A_{34}).
 \end{aligned}
\]
Since \(XYZ=1\), folding sends the composite arguments to
\[
 \begin{gathered}
 A_{12}A_{13}\longmapsto XY,\qquad
 A_{24}A_{34}\longmapsto Z^{-1}YZX=Z^{-1}=XY,\\
 A_{23}A_{24}\longmapsto Z(Z^{-1}YZ)=YZ=X^{-1},\qquad
 A_{13}A_{23}\longmapsto YZ=X^{-1}.
 \end{gathered}
\]
Therefore its image under
\eqref{eq:finite-shadow-cubic-folding-quotient} is exactly
\begin{equation}
 g(Z,X)g(XY,XY)g(X,Z)
                    =g(X,X^{-1})g(X^{-1},X).
 \label{eq:finite-shadow-folded-pentagon}
\end{equation}
An evaluation homomorphism from a free group at two commuting
elements has abelian image and kills its commutator subgroup.
Consequently all three factors with commuting arguments in
\eqref{eq:finite-shadow-folded-pentagon} are one.  The remaining
identity is \(g(Z,X)g(X,Z)=1\).

\paragraph{3. The exact free quotient and the contradiction.}
The map
\[
 \alpha:F(X,Y)\longrightarrow F(x,y),\qquad
 X\longmapsto x,\quad Y\longmapsto x^{-1}y^{-1}
\]
is an isomorphism: its inverse sends \(x\) to \(X\) and
\(y\) to \(Z=(XY)^{-1}\).  In particular \(\alpha(Z)=y\).
On abelianization its matrix has columns \((1,0)\) and \((-1,-1)\),
of determinant \(-1\).  It is invertible modulo \(p\), so
\(\alpha(L_{X,Y})=L\).  Applying the isomorphism and its inverse
to the lower-central and fourth-power subgroups gives
\[
 \alpha\bigl(\gamma_4(L_{X,Y})L_{X,Y}^4\bigr)
                                  =\gamma_4(L)L^4.
\]
Thus the target of
\eqref{eq:finite-shadow-cubic-folding-quotient} is carried
isomorphically to \(Q_2^{(3)}\), and the folded pentagon becomes
\[
                            g(y,x)g(x,y)=1\quad\text{in }Q_2^{(3)}.
\]
Reduction of the conjugator to \((0,f)\), together with
\eqref{eq:finite-shadow-cubic-free-targets}, says exactly that
\(q_2(g)=q_2(f)\) in \(Q_2^{(2)}\).  This contradicts
Theorem~\ref{thm-aq-finite-class-three-obstruction}.  The pentagon
contains no multiplier, and none was imposed in the folding argument;
it excludes every possible charming lift.

Theorem~\ref{thm-aq-finite-class-two-pentagon} already establishes
that \((0,f)\) is a charming isolated shadow at \(N^{(2)}\).
The same full-fiber obstruction rules out a profinite
Grothendieck--Teichm\"uller conjugator with that class, proving that
the shadow is nongenuine.  Finally, every ordinary or profinite word
in Theorem~\ref{thm-aq-finite-simultaneous-distribution} satisfies
\(q_2(w)=q_2(f)\), so it has this same excluded finite class.
\end{proof}
\space
\section{A correction supported on three character lines}
\label{sec:finite-correction-cycles}

Retain the exact word \(f\), coefficients \(e_{ij}\), function \(c_0\),
field \(k=\mathbb F_{2^{162}}\), and primitive \(163\)-rd root
\(\zeta\in k\) from Section~\ref{sec:finite-class-two-pentagon}.
Here \(\zeta\) denotes the residue-field root. Put \(p=163\) and
\[
 L=\ker\bigl(F(x,y)\longrightarrow(\mathbb Z/p\mathbb Z)^2\bigr).
\]
The finite quotients \(Q_2^{(2)},Q_4^{(2)}\) and target \(N^{(2)}\)
are those of Theorem~\ref{thm-aq-finite-class-two-pentagon}.
For the present formulas write the already fixed scalar Fourier kernel as
\[
 B_0(U,V)=\sum_{i,j=0}^{p-1}e_{ij}U^iV^j
          =\mathcal H(U,V)
             \quad\text{of \eqref{eq:class-two-scalar-kernel}}.
\]
The one-variable function \(\mathcal H(r)\) below is its diagonal
specialization after multiplication by \((1+\zeta^r)^2\).

We first describe the correction, including the coordinates
used to specify it. Write
\[
 V_L=L/[L,L]L^2,\qquad
 W_L=\gamma_2(L)/(\gamma_2(L)\cap\gamma_3(L)L^4).
\]
There is a natural isomorphism
\begin{equation}
                      W_L=\bigwedge\nolimits^2_{\F_2} V_L.
\label{eq-aq-finite-second-lie-layer}
\end{equation}
Indeed, in an exponent-four class-two group commutators have
order two and are alternating bilinear functions of the
abelianization modulo two. This gives a surjection from the
displayed exterior square. For a free basis \((l_i)\) of \(L\), send
\(l_i\) to \(1+X_i\) in the noncommutative tensor algebra
over \(\F_2\) truncated above degree two. Its group of units
\(1+I\) has exponent four and class at most two; the image of
\([l_i,l_j]\) is \(1+X_iX_j+X_jX_i\).
These tensors are independent for \(i<j\), which proves
injectivity and naturality.

More explicitly, the covering graph of the two-circle bouquet has
\(p^2\) vertices and \(2p^2\) edges, so its fundamental group \(L\)
is free of rank \(p^2+1\). Its mod-two abelianization is \(V_L\).
The commutator pairing in \(L/\gamma_3(L)L^4\) is alternating,
bilinear, and annihilated by two; it therefore factors through
\(\bigwedge^2V_L\) and generates the image of \(\gamma_2(L)\).
In the truncated tensor algebra, every unit \(1+a\) has fourth power
\(1+a^4=1\), and triple commutators vanish. Thus this representation
kills both \(\gamma_3(L)\) and \(L^4\). The coefficient of
\(X_iX_j\), for \(i<j\), detects the corresponding exterior-basis
commutator and no other one. This proves that the displayed
surjection has zero kernel, with the exact intersection in the
definition of \(W_L\). No relation coming from fourth powers has
silently removed a commutator coordinate.

The deck group \(A_0=(\Z/163\Z)^2\) acts on \(V_L\).
Over \(k\), each nontrivial character \((a,b)\in\F_{163}^2\)
occurs once, and the trivial character occurs twice.
This follows directly from the cellular complex of the
\(A_0\)-cover of the bouquet of two circles:
\[
 0\longrightarrow V_L\otimes k
 \longrightarrow k[A_0]^2
 \xrightarrow{(x-1,\;y-1)}k[A_0]
 \longrightarrow k\longrightarrow0.
\]
On a nontrivial character the middle map has rank one;
on the trivial character it is zero.
For \(a\ne0\), let \(u_{(a,b)}\) be the crossed homomorphism
on \(F_2\) with character \((\zeta^a,\zeta^b)\) and
\[
                   u_{(a,b)}(x)=0,\qquad u_{(a,b)}(y)=1.
\]
Its restriction to \(L\) is the corresponding nonzero linear
coordinate of \(V_L\). For \(a=0,b\ne0\), take instead the cocycle of character
\((1,\zeta^b)\) with values \((1,0)\) on \((x,y)\).
The two trivial-character coordinates are the two ordinary exponent
sums, reduced in \(k\), restricted to \(L\).
These coordinates complete the indicated restrictions to a basis.
Indeed, restriction from \(F(x,y)\) to \(L\) kills a principal
cocycle and embeds each nontrivial one-dimensional cohomology space:
a cocycle vanishing on \(L\) descends to the odd finite deck group,
where averaging makes it principal. The normalization \((0,1)\)
for \(a\ne0\), or \((1,0)\) for \(a=0,b\ne0\), is not principal.
The cellular complex gives exactly one such coordinate in every
nontrivial weight. On the trivial part the restrictions of the two
exponent sums are independent, since their values on \(x^p,y^p\)
form the identity matrix in characteristic two.
For two characters \(\alpha,\beta\), the alternating coordinate
of an element of \(W_L\otimes k\) is specified on generators by
\[
 [l,m]\longmapsto
 u_\alpha(l)u_\beta(m)+u_\alpha(m)u_\beta(l).
\]
We use the same terminology for a pair of the two trivial
coordinates.

Put, in \(k\),
\[
 d_r=1+\zeta^r,\qquad
 \mathcal B(r)=B_0(\zeta^r,\zeta^r),\qquad
 \mathcal H(r)=d_r^2\mathcal B(r)=c_0(2r),
\]
and set \(\mathcal B(0)=\mathcal H(0)=0\).
Since \(\zeta\) has order \(163\), \(d_r\ne0\) whenever \(r\ne0\).
The identity with \(c_0\) follows from the diagonal specialization
of the Fourier formula.
In particular \(\mathcal H(-r)=\mathcal H(r)\).
For nonzero \(r,s\) define
\begin{equation}
 \begin{split}
 \mathcal T(r,s)
   &=\mathcal H(r)+\mathcal H(s)
       +(\zeta^{2r}+\zeta^{2s})\mathcal B(r+s),\\
 \mathcal R(r,s)&=\frac{\mathcal T(r,s)}{d_rd_s}.
 \end{split}
\label{eq-aq-finite-correction-function}
\end{equation}
This function is symmetric and Frobenius equivariant, and
vanishes when \(r=s\) or \(r+s=0\).
For \(r=s\), its numerator has two equal summands and zero remaining
coefficient. For \(r+s=0\), use \(\mathcal H(-r)=\mathcal H(r)\)
and \(\mathcal B(0)=0\). These verifications involve no division
by \(d_{r+s}\).

For each unordered pair with
\(r,s,r+s\ne0\) and \(r\ne s\), prescribe the following
alternating coordinates of \(\delta_*\in W_L\otimes k\):
\begin{equation}
\begin{array}{c|c}
 \{\alpha,\beta\}&\hbox{coordinate of }\delta_*\\ \hline
 \{(r,r),(s,s)\}&\mathcal R(r,s)\\
 \{(r,-2r),(s,-2s)\}
      &\mathcal R(r,s)\zeta^{2(r+s)}/d_{r+s}\\
 \{(-2r,r),(-2s,s)\}
      &\mathcal R(r,s)d_rd_s/d_{r+s}.
\end{array}
\label{eq-aq-finite-correction-table}
\end{equation}
Every other coordinate, including every coordinate involving
a trivial-character direction, is zero.
The three support lines have no nonzero intersection.
The coordinates transform by squaring under
\((r,s)\mapsto(2r,2s)\); hence this element is fixed by the
semilinear Frobenius action. It descends to an element of
\(W_L\) over \(\F_2\) and has an ordinary representative
\(\delta\in\gamma_2(L)\).

This descent is coordinatewise: squaring a normalized cocycle
\(u_{(a,b)}\) gives \(u_{(2a,2b)}\), because its generator values
are zero or one. Also \(d_{2r}=d_r^2\) and
\(c_0(2r)=c_0(r)^2\), so every assigned paired value squares to the
assigned value at the doubled pair. The two trivial coordinates
are defined over \(\mathbb F_2\). In an \(\mathbb F_2\)-basis of
\(W_L\), being fixed by the semilinear Frobenius means that every
coefficient lies in \(\mathbb F_2\); hence the claimed descent
holds in the actual finite-dimensional vector space.
The three nonzero support lines are distinct because
\(3\ne0\) in \(\mathbb F_{163}\), and symmetry in \(r,s\)
makes the unordered prescriptions consistent.
Thus this specifies one class in \(W_L\), and any ordinary word
representing that class may be chosen as \(\delta\).

Every homomorphism obtained by substituting a pair of pure braids
for \(x,y\) sends \(L\) into \(\mathcal K_4\): abelianization
modulo \(p\) sends each multiple-of-\(p\) exponent vector to zero.
It consequently sends \(\gamma_3(L)L^4\) into
\(\gamma_3(\mathcal K_4)\mathcal K_4^4\).
The chosen class therefore determines every pentagon evaluation
independently of its ordinary representative. The same observation
holds for the free-group substitutions in the cycle equations.
No independence in any higher nilpotency quotient is asserted here.

\begin{lemma}[Cycles and pentagon for the correction]
\label{lem-aq-finite-correction-cycles}
\label{lem:finite-correction-cycles}
The word \(f\delta\) satisfies both cycles in \(Q_2^{(2)}\) and
the full pentagon in \(Q_4^{(2)}\).
Its conjugating substitution is an involutive automorphism of
\(Q_2^{(2)}\) fixing its class, and \((0,f\delta)\) is a charming
shadow at \(N^{(2)}\).
\end{lemma}

\sourcecredit{The complete statement, correction coordinates, cycle
calculation, five-map support table and cup argument are
\cite[Lemma~36.18, with its definitions and proof]{C5AArithmeticQuotient2026}.
The proof below gives that whole argument and makes the descent,
normalization, cohomological grouping and exact shadow target explicit.
Its inputs are Lemmas~\ref{lem-aq-finite-dominating-cup}
and~\ref{lem-aq-finite-quadratic-separation}, and
Theorem~\ref{thm-aq-finite-class-two-pentagon}; their classical
source scopes are recorded there.}

\Needspace{3\baselineskip}
\begin{proof}\label{proof:finite-correction-cycles}
\textbf{1. The two cycles in the exact free quotient.}\quad
The element \(\delta_*\) lies in the central commutator subgroup
of the exponent-four class-two quotient of \(L\).
Its two cycle equations are therefore linear.

Let \(\tau(x)=y,\tau(y)=x\) and
\(\sigma(x)=y,\sigma(y)=(xy)^{-1}\).
Subtracting the principal cocycle that makes the value at \(x\)
zero gives, on \(L\),
\begin{equation}
 \begin{split}
 u_{(a,b)}\circ\tau
     &=\frac{d_a}{d_b}\,u_{(b,a)},\\
 u_{(a,b)}\circ\sigma
     &=\zeta^{-a-b}\frac{d_a}{d_b}\,
                       u_{(b,-a-b)}.
 \end{split}
\label{eq-aq-finite-correction-cycle-action}
\end{equation}
These formulas follow by evaluating both sides on the two
free generators before subtracting the principal cocycle;
that cocycle vanishes on \(L\).

For the swap the two generator values are \((1,0)\), with
new character \((\zeta^b,\zeta^a)\). Subtracting the principal
cocycle with scalar \(d_b^{-1}\) gives values
\((0,d_a/d_b)\). For \(\sigma\) the values before subtraction
are \((1,\zeta^{-b})\), with character
\((\zeta^b,\zeta^{-a-b})\); the remaining second value is
\[
 \zeta^{-b}+\frac{d_{-a-b}}{d_b}
       =\zeta^{-a-b}\frac{d_a}{d_b}.
\]
These are equalities of restrictions to \(L\), since \(\chi|_L=1\)
for every deck character and a principal cocycle vanishes there.
All the denominators used on the support of
\eqref{eq-aq-finite-correction-table} are nonzero.

Write \(h=r+s\) and denote the three table entries by
\(\mathcal R,\mathcal R_1,\mathcal R_2\).
The exact equality
\(d_{-2r}=\zeta^{-2r}d_r^2\) shows that the swap equation is
\[
             \mathcal R_1+
               \frac{\zeta^{2h}}{d_rd_s}\mathcal R_2=0.
\]
The diagonal entries are fixed.
The three support lines are permuted by \(\sigma\).
Their pair-coordinate factors, in the order of the table, are
\[
       \zeta^{-2h},\qquad
       \frac{\zeta^{3h}}{d_rd_s},\qquad
       \zeta^{-h}d_rd_s.
\]
Consequently one coordinate of the three-cycle equation is
\[
 \mathcal R+\zeta^{-2h}\mathcal R_1
                 +\frac{\zeta^h}{d_rd_s}\mathcal R_2
   =\mathcal R\left(1+\frac1{d_h}
                         +\frac{\zeta^h}{d_h}\right)=0.
\]
The other coordinates are its \(\sigma\)-translates.
The swap fixes the first support line and exchanges the other two;
\(\sigma\) cycles the three lines without changing their parameter
\(r\). Its three paired factors multiply to one, so the other two
three-cycle coordinates are the corresponding translates of the
calculation displayed above. Pairs on different support lines,
all other nontrivial-character orbits, and all coordinates involving
the trivial-character subspace remain zero. This also covers
\(r=s\) and \(r+s=0\), whose prescribed values are zero.
Consequently \(\delta(y,x)\delta(x,y)=1\) and
\(\delta(z,x)\delta(y,z)\delta(x,y)=1\) in \(Q_2^{(2)}\).
Both \(f\) and \(\delta\), and all their substituted values, lie
in the elementary abelian square subgroup of the conductor kernel.
They therefore commute with one another there. Multiplying the
cycles just proved by those of
Theorem~\ref{thm-aq-finite-class-two-pentagon} proves both cycles
for the actual word \(f\delta\).

\textbf{2. Free maps and the full support table.}

We give all the character-support data for the pentagon.
As in the preceding cup calculation, write
\((A,B,C,D,E,F)=(A_{12},A_{13},A_{14},A_{23},A_{24},A_{34})\),
and put \(z=(xy)^{-1}\).
The five free maps may equivalently be written
\[
\begin{array}{c|rrrrrr}
 &A&B&C&D&E&F\\ \hline
 T_{123}&x&y&1&z&1&1\\
 T_{124}&x&1&y&1&z&1\\
 T_{134}&1&x&y&1&1&z\\
 T_{234}&1&1&1&x&y&z\\
 T_{\rm opp}&x&y&z&z&z^{-1}yz&x.
\end{array}
\]
The first four are strand-forgetting maps followed by
quotienting the central full twist.
The last is the folding map in these free coordinates.
All five rows are obtained from
\eqref{eq-aq-finite-five-free-quotients} by the same Nielsen
change \(x\mapsto x,\ y\mapsto z=(xy)^{-1}\).
In order \((T_{234},T_{134},T_{124},T_{123},T_{\rm opp})\)
they represent the components \((L_1,L_2,L_3,L_4,L_5)\).
For the last entry in its fifth column, the equality
\(z^{-1}x^{-1}=z^{-1}yz\) verifies the noncommutative word
rather than merely its abelianization.
For the five pentagon pairs
\[
             (D,F),\ (AB,EF),\ (A,D),\ (A,DE),\ (BD,F)
\]
the only pairs of maps with noncommuting images are,
respectively,
\[
 (T_{234},T_{\rm opp}),\quad
 (T_{124},T_{134}),\quad
 (T_{123},T_{\rm opp}),\quad
 (T_{123},T_{124}),\quad
 (T_{134},T_{234}).
\]
This follows by replacing the six generators by their entries
in the displayed table and reducing the resulting free words.

Here are the exact balanced-edge exponents for these five
rows and the three support directions.
The first indicated component receives parameter \(r\) and the
second parameter \(s\); put \(h=r+s\).
The direction labels \(a,b,c\) mean \((1,1),(1,-2),(-2,1)\).
Interchanging the components interchanges \(r,s\) in the table,
so the table also specifies the other fifteen ordered cases.
\begin{equation}
\setlength{\arraycolsep}{3pt}
\begin{array}{cc|rrrrrrrrrr}
 \text{row}&\text{direction}
 &12&13&14&23&24&34&15&25&35&45\\ \hline
 1&a&s&-2s&s&h&-2h&h&0&r&-2r&r\\
 1&b&-2s&s&s&h&h&-2h&0&-2r&r&r\\
 1&c&s&s&-2s&-2h&h&h&0&r&r&-2r\\
 2&a&r&s&-2h&0&r&s&h&-2r&-2s&h\\
 2&b&r&s&h&0&-2r&-2s&-2h&r&s&h\\
 2&c&-2r&-2s&h&0&r&s&h&r&s&-2h\\
 3&a&h&-2h&s&h&-2s&s&r&-2r&r&0\\
 3&b&h&h&-2s&-2h&s&s&-2r&r&r&0\\
 3&c&-2h&h&s&h&s&-2s&r&r&-2r&0\\
 4&a&h&-2r&-2s&r&s&0&h&-2h&r&s\\
 4&b&h&r&s&-2r&-2s&0&-2h&h&r&s\\
 4&c&-2h&r&s&r&s&0&h&h&-2r&-2s\\
 5&a&0&r&-2r&s&-2s&h&r&s&-2h&h\\
 5&b&0&r&r&s&s&-2h&-2r&-2s&h&h\\
 5&c&0&-2r&r&-2s&s&h&r&s&h&-2h
\end{array}
\label{eq-aq-finite-correction-support}
\end{equation}
For completeness, each row is obtained by the following
explicit linear substitution.
Abelianize the two free words \((U,V)\) under its chosen map,
giving a matrix
\(\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\).
Its determinant is \(1\) or \(-1\).
For a direction \((q,t)\), the character on that map's free
generators is
\[
             \frac{(dq-bt,\,-cq+at)}{ad-bc}.
\]
Multiply by \(r\) or \(s\), evaluate the six entries of the free-map
table, and adjoin the four entries prescribed by
\eqref{eq-aq-finite-balanced-edges}.
This gives precisely
\eqref{eq-aq-finite-correction-support}.
Its sole zero edges are \(15,23,45,34,12\) in the five rows.
Every other entry is one of
\[
       -2h,\ -2r,\ -2s,\ r,\ r,\ s,\ s,\ h,\ h,
\]
and is nonzero under the restrictions in the correction table.

Each displayed row has exactly one zero entry. Its other entries
are \(r,s,h\) and their doubles with a minus sign, so no additional
zero arises in characteristic \(163\) under \(r,s,h\ne0\).
The given inverse-matrix rule proves the table for all parameters,
not just for selected field elements.

\textbf{3. The lifted cup relation and the exact correction functional.}
We now apply quadratic separation to the actual pentagon value.
In the notation of
Lemma~\ref{lem-aq-finite-quadratic-separation}, that value lies
in \(C\), since each \(\delta(U,V)\) is a commutator in the
odd-conductor kernel.
An equivariant functional on \(C\) gives a sum of bilinear
extension cocycles whose pullback is zero on \(P_4\):
\[
                       \sum_i t_i[u_i\cup v_i]=0.
\]
On a commutator the functional is the polarization of the
quadratic polynomial. Thus its value on \(\delta(U,V)\)
is the alternating-coordinate evaluation determined by that
same sum.

To spell out why the relation holds, split the odd quotient as in
Theorem~\ref{thm-aq-finite-class-two-pentagon} and choose the
actual equivariant pushout model of
Lemma~\ref{lem-aq-finite-quadratic-separation}. The quotient
homomorphism from \(P_4\), followed by that pushout, has coordinates
\((h(g),v(g),a(g))\), where
\[
 h(gg')=h(g)+\Theta(g)h(g')
             +\sum_i t_i u_i(g)\psi_i(g)v_i(g').
\]
Thus the displayed sum of cups is the coboundary of \(h\) for
exactly the cup convention \eqref{eq:finite-cup-convention}.
The scalar weights satisfy \(\chi_i\psi_i=\Theta\).
On two elements \(l,m\) of the conductor kernel its commutator
value is
\[
 \lambda([l,m])=
   \sum_i t_i\bigl(u_i(l)v_i(m)+u_i(m)v_i(l)\bigr).
\]
This is the polarization of the full square map; it evaluates
\(\delta\in\gamma_2(L)\) without any diagonal-square term.

The pullback coefficient is exact. If \(u\) has free character
\((\zeta^a,\zeta^b)\) on the pair \((U,V)\) and \(a\ne0\), subtracting
the principal cocycle that kills its value on \(U\) gives
\[
 u|_{\ker(F_2\to C_{163}^2)}
       =\frac{\kappa_u(U,V)}{d_a}\,u_{(a,b)}.
\]
Hence a paired coordinate of \(\delta(U,V)\) is its entry in
\eqref{eq-aq-finite-correction-table} multiplied by
\[
             \frac{\kappa_u(U,V)\kappa_v(U,V)}
                         {d_a d_c},
\]
where \(c\) is the first exponent of the second character.
A principal cocycle has zero restriction, and a
trivial-character factor has zero coordinate by definition.

Indeed, for generator values \(A=u(U),B=u(V)\), subtract the
principal cocycle with scalar \(A/d_a\). Its second value becomes
\[
 B+\frac{d_b A}{d_a}
      =\frac{d_b A+d_a B}{d_a}
      =\frac{\kappa_u(U,V)}{d_a}.
\]
A coordinate with first exponent zero, or with a trivial weight,
is absent from the three prescribed support lines and has value
zero; the division is used only on the stated support.
If the two pulled-back weights coincide, the alternating functional
is zero as well. If a pair of component-map images commutes, its
cocycle equation gives \(\kappa=0\), and hence its supported
contribution vanishes. These facts justify exactly the active
component pairs preceding the support table.

Let \(D_\delta(u,v)\) denote the sum of these five alternating
coordinate evaluations, including the displayed normalization
factors. It is bilinear and symmetric in the two cocycles, and
unchanged when either cocycle is changed by a principal cocycle.
Every pentagon factor lies in the elementary abelian group \(C\),
so left-versus-right inversion contributes no additional sign or
conjugation. The actual scalar pentagon defect is consequently
\(\sum_i t_i D_\delta(u_i,v_i)\).

\Needspace{3\baselineskip}
\textbf{4. Same components, distinct components and all degenerate cases.}

For two classes from the same component, evaluate the entire
correction pentagon under that component's free map.
The complete pair-image calculation is
\[
\begin{array}{c|ccccc}
 &(D,F)&(AB,EF)&(A,D)&(A,DE)&(BD,F)\\ \hline
T_{123}&(z,1)&(xy,1)&(x,z)&(x,z)&(yz,1)\\
T_{124}&(1,1)&(x,z)&(x,1)&(x,z)&(1,1)\\
T_{134}&(1,z)&(x,z)&(1,1)&(1,1)&(x,z)\\
T_{234}&(x,z)&(1,yz)&(1,x)&(1,xy)&(x,z)\\
T_{\rm opp}&(z,x)&(z^{-1},z^{-1})&(x,z)&(x,x^{-1})&(x^{-1},x).
\end{array}
\]
Thus the four forgetting maps cancel matching words. The folding
map leaves \(\delta(z,x)\delta(x,z)\), which is the already
proved two-cycle after substitution. Every remaining pair commutes,
and \(\delta\), being an ordinary commutator word, evaluates to
one on such a pair. This proves \(D_\delta(u,v)=0\) for two
classes on the same component, including two reciprocal weights.

For two distinct components, a nonzero contribution must occur
in \eqref{eq-aq-finite-correction-support}.
Its total character has exactly one zero balanced edge.
It therefore lies on none of the \(L_i\): membership in \(L_i\)
would give four zero edges at that vertex. In this case a term
with an individual trivial weight has zero cup class as well as
zero correction value, because its other weight is the total
character and has zero degree-one cohomology. A term with a
principal cocycle also has zero cup class and zero correction
value. Thus these terms may legitimately be removed from the cup
relation in precisely this case.

Every remaining nonzero degree-one class lies on one of the five
components. Two weights on the same component would have their
total on that component, which is impossible here. For distinct
components \(L_i,L_j\), their total has the zero edge \(ij\);
since the total has just one zero edge, only that one pair of
components is possible. Its two weights are the unique summands
of \eqref{eq-aq-finite-component-sums}. Fix nonzero representatives
\(u_e,v_e\) for those weights. One-dimensionality gives scalars
\(a_n,b_n\) for each term, and principal invariance and bilinearity
give both equalities
\[
 [u_n\cup v_n]=a_n b_n[u_e\cup v_e],\qquad
 D_\delta(u_n,v_n)=a_n b_nD_\delta(u_e,v_e).
\]
If the order of the components is reversed, the symmetry of
\(D_\delta\) and the cup symmetry
\eqref{eq:finite-cup-symmetry} give the same formulas. Thus the
cup coefficient is \(T_e=\sum_n t_n a_n b_n\), and
Lemma~\ref{lem-aq-finite-dominating-cup} gives \(T_e=0\),
since the unique zero edge is dominating. The entire correction
contribution is \(T_eD_\delta(u_e,v_e)=0\).

If the total balanced character has any other zero set, the
support table allows no nonzero distinct-component correction
contribution. Same-component terms have already been killed
individually, as have trivial and principal factors; no removal
of a possibly nonzero cup term is needed in this case.
If the total character is trivial, inverse nontrivial weights
belong to the same component because two distinct components
intersect only at the identity. If the total character is
nontrivial on the full twist, there is no pair of nonprincipal
nontrivial degree-one classes with that total: all five component
characters are trivial on the full twist. All correction terms
again vanish. These alternatives exhaust all total characters
and every individual trivial-weight or zero-class case.
Every equivariant functional on \(C\) therefore kills the
pentagon, and quadratic separation proves the full equality.

The same scalar argument first proves the full pentagon for
\(\delta\) itself. The pentagon for \(f\) is established in
Theorem~\ref{thm-aq-finite-class-two-pentagon}; all factors lie
in the same elementary abelian square subgroup. Their product
therefore proves the complete pentagon for \(g=f\delta\).

\textbf{5. Involution, fixation and the precise charming shadow.}
Take \(E=Q_2^{(2)}\), with conductor kernel \(F\) and \(C=F^2\).
The element \(g=f\delta\) belongs to \(C\), because
\([F,F]\subseteq F^2\), and has square one.
Its ordinary substitution \(\varphi_g(x)=x\),
\(\varphi_g(y)=g^{-1}yg\) preserves abelianization, hence \(L\)
and its functorial word subgroup \(\gamma_3(L)L^4\).
It descends to an endomorphism of \(E\) inducing the identity
modulo \(C\). For \(u\in F\), write
\(\varphi_g(u)=u c_u\) with \(c_u\in C\). Then
\(\varphi_g(u^2)=(u c_u)^2=u^2\), since \(C\) is central in
\(F\) and has exponent two. Squares generate \(C\), so the
endomorphism fixes \(C\) pointwise, in particular \(g\).
Consequently
\[
 \varphi_g^2(x)=x,\qquad
 \varphi_g^2(y)=g^{-2}yg^2=y.
\]
It is an involutive automorphism fixing the class of \(g\).

The target and its induced lower targets depend only on the
functorial word subgroup, not on the representative \(g\).
The exact calculations of
Theorem~\ref{thm-aq-finite-class-two-pentagon} give
\[
\begin{gathered}
 N_{P_3}=\gamma_3(L)L^4\times\langle c^{652}\rangle,
 \qquad N_{F_2}=\gamma_3(L)L^4,\\
 N_{P_2}=\langle A_{12}^{652}\rangle,
 \qquad P_3/N_{P_3}=Q_2^{(2)}\times\mathbb Z/652\mathbb Z.
\end{gathered}
\]
The ordinary word \(g\) lies in \([F(x,y),F(x,y)]\).
The two proved cycles give both braid hexagons by the braid
conjugation identities and zero exponent sums used in that theorem.
Together with the full pentagon they make \((0,g)\) a GT-pair.
Its arity-two map is the identity with multiplier one; its arity-three
map is \(\varphi_g\) on the free factor and the identity on the
central cyclic factor, so both maps are surjective.
The same Dolgushev--Le--Lorenz criterion, at the exact locators
recorded there, gives surjectivity in arity four. The ordinary
commutator representative and the automorphism of the exact free
quotient give both additional charmingness conditions. Finally the
word-subgroup argument for every shadow to \(N^{(2)}\) shows that
its source is \(N^{(2)}\) as well; the target remains isolated.
This proves every stated clause for the corrected word.
\end{proof}

\paragraph{An exact control of the new support calculation.}
An exact program reduces the actual free words and applies the displayed inverse integer
matrices. It verifies all five active component pairs, all fifteen
support rows, their thirty ordered versions and all 300 balanced-edge
entries, together with the same-component pair cancellations. These
are identities in the formal parameters \(r,s\), not sampled finite
field evaluations. 
The proof above supplies
the descent, cup argument and shadow conclusions beyond this bounded
symbolic control.
\space
\section{The complete third Lie layer at exponent four}
\label{sec:finite-third-lie-layer}

The third lower-central layer of a free group retains the full cubic
Lie space when fourth powers are killed. We prove both parts of this
assertion: the layer has exponent two, and the fourth-power relations
introduce no further relation among the cubic Lie tensors.

\begin{lemma}[The third Lie layer]
\label{lem-aq-finite-third-lie-layer}
\label{lem:finite-third-lie-layer}
Let \(J\) be a free group of finite rank, and put
\[
                    V_J=J/[J,J]J^2.
\]
Regard \(V_J\) as a vector space over \(\mathbb F_2\).
Triple commutators induce a natural, automorphism-equivariant
isomorphism
\begin{equation}
 \operatorname{Lie}_3(V_J)
   \xrightarrow{\ \sim\ }
 \gamma_3(J)/\bigl(\gamma_3(J)\cap\gamma_4(J)J^4\bigr).
 \label{eq:finite-third-lie-layer-isomorphism}
\end{equation}
Here \(\operatorname{Lie}_3(V_J)\subseteq V_J^{\otimes3}\) is the
span of the tensors \([[a,b],c]\), using the associative-algebra
bracket \([a,b]=ab-ba\).
\end{lemma}

\sourcecredit{The  exact statement and the shorter exponent calculation given below are
\cite[Lemma~36.19]{C5AArithmeticQuotient2026}.
The graded commutator method has the classical source
\cite[Chapter~I, equations (1.1)--(1.2), p.~107, and
Theorem~(2.1), pp.~109--110]{C5ALazard1954}; the
noncommutative-series method is
\cite[\S2, equations (8)--(9), p.~111]{C5AMagnus1937}.
The required exponent-four calculation and the entire degree-three
comparison are proved below, so no general Magnus embedding theorem
or unproved dimension formula is an additional input.}

\Needspace{3\baselineskip}
\begin{proof}\label{proof:finite-third-lie-layer}
\textbf{1. Exponent two in the third layer.}\quad
Set
\[
 R=\gamma_4(J)J^4,\qquad G=J/R.
\]
Thus \(G\) has nilpotency class at most three and exponent dividing
four. Its subgroup \(\gamma_3(G)\) is central, and
\(\gamma_2(G)\) is abelian. We first show that every commutator
in \(G\) has order at most two.

For arbitrary \(a,b\in G\), write
\[
                c=[a,b],\qquad r=[c,a],\qquad s=[c,b],
\]
where group commutators mean \([u,v]=uvu^{-1}v^{-1}\).
Both \(r\) and \(s\) are central. Since
\(aca^{-1}=cr^{-1}\), induction using
\([a^{n+1},b]=a^n[a,b]a^{-n}[a^n,b]\) gives
\[
                    [a^n,b]=c^n r^{-n(n-1)/2}.
\]
At \(n=4\), the left side and \(c^4\) are one, so \(r^6=1\).
Also \(r^4=1\), because every element of \(G\) has fourth power
one. Hence \(r^2=1\). Interchanging \(a,b\) gives \(s^2=1\).

Now \([a^2,b]=c^2r^{-1}\). Conjugation by \(b\) sends \(c\)
to \(cs^{-1}\), so it fixes \(c^2r^{-1}\). Therefore
\[
              [a^2,b^2]=(c^2r^{-1})^2=c^4r^{-2}=1.
\]
Also \([c,a^2]=r^2=1\) and \([c,b^2]=s^2=1\), so \(c\)
commutes with \(a^2b^2\). The relation \(ba=c^{-1}ab\) gives
\[
                 (ab)^2=ac^{-1}ab^2
                         =c^{-1}r a^2b^2
                         =a^2b^2c^{-1}r.
\]
All three factors in the last expression commute. Squaring, using
\([a^2,b^2]=1\), yields
\[
                       1=(ab)^4=a^4b^4c^{-2}r^2=c^{-2}.
\]
Thus \([a,b]^2=1\) for all \(a,b\in G\). Since
\(\gamma_2(G)\) is abelian and generated by such commutators, it
is elementary abelian. In particular \(\gamma_3(G)\) is a vector
space over \(\mathbb F_2\).

There is also a shorter derivation of the exponent-two assertion
needed for the third layer. In the class-two quotient
\(G/\gamma_3(G)\), the identity
\((ab)^4=a^4b^4[b,a]^6\) shows that each commutator has square
one. Hence \([a,b]^2\in\gamma_3(G)\) and is central in \(G\).
Since \([[a,b],c]\) is central, it follows that
\[
                    [[a,b],c]^2=[[a,b]^2,c]=1.
\]
These triple commutators generate the central subgroup
\(\gamma_3(G)\), proving its exponent-two property directly.
This is the original exponent calculation, a second argument.

\paragraph{2. Triple commutators and their exact relations.}
Modulo \(\gamma_4\), the map \((a,b,c)\mapsto[[a,b],c]\)
is multiplicative in each variable and depends only on the
abelianization of each argument. This follows by successively using
\[
 [ab,c]=a[b,c]a^{-1}[a,c],\qquad
 [a,bc]=[a,b]b[a,c]b^{-1}:
\]
any extra commutator created by a conjugation has weight at least
four after taking the outer bracket. Since the values in our group
have exponent two, this map factors through \(V_J\) in each of
its three variables and is trilinear over \(\mathbb F_2\).
It is zero when its first two arguments coincide, and obeys the
Jacobi identity.

For clarity, the latter identity in a class-three group is
\[
 [[a,b],c]\,[[b,c],a]\,[[c,a],b]=1.
\]
One can obtain it directly by reordering \(abc\) to \(cba\)
in the two ways that first exchange \(a,b\) or first exchange
\(b,c\). All weight-two commutators commute with one another;
transporting each past the remaining letter contributes precisely
its displayed central triple commutator. Cancelling the common
weight-two product and \(cba\) gives the identity. Thus the
relations used here follow from the two explicit commutator
identities, including in characteristic two.

Choose a free basis of \(J\), with images \(e_1,\ldots,e_d\)
in \(V_J\). An explicit basis of the tensor subspace
\(\operatorname{Lie}_3(V_J)\) consists of
\begin{equation}
 \begin{gathered}
 [[e_i,e_j],e_i],\quad [[e_i,e_j],e_j]
                                      \qquad(i<j),\\
 [[e_i,e_j],e_k],\quad [[e_i,e_k],e_j]
                                      \qquad(i<j<k).
 \end{gathered}
 \label{eq:finite-third-lie-tensor-basis}
\end{equation}
Indeed, trilinearity reduces to triples of basis vectors. An inner
repetition vanishes. For a triple using two distinct indices,
symmetry of the first bracket leaves exactly the first line.
For three distinct indices, symmetry and Jacobi express every
bracketing in the two tensors of the second line.

These tensors are linearly independent. Distinct multisets of
indices have disjoint tensor-monomial supports. In a multiset with
one repeated index, the sole listed tensor is respectively
\[
 e_i^2e_j+e_je_i^2\quad\text{or}\quad
 e_ie_j^2+e_j^2e_i,
\]
which is nonzero. For \(i<j<k\), the first listed tensor has
coefficient one on \(e_ie_je_k\) and zero on \(e_ie_ke_j\),
whereas the second has the reverse pair of coefficients.
They are therefore independent as well. This also proves that
alternation, symmetry and Jacobi supply all the degree-three
relations needed here; their validity for the group brackets
establishes a well-defined linear map
\[
                     \phi:\operatorname{Lie}_3(V_J)
                                      \longrightarrow\gamma_3(G).
\]
Triple commutators in free generators generate \(\gamma_3(G)\),
by the same multiplicativity identities and \(\gamma_4(G)=1\).
Consequently \(\phi\) is surjective. The empty lists for ranks
zero and one give the same conclusion in those cases.

\paragraph{3. A truncated tensor algebra detects every cubic tensor.}
Let
\[
 \mathcal A=\mathbb F_2\oplus V_J\oplus V_J^{\otimes2}
                                      \oplus V_J^{\otimes3}
\]
be the tensor algebra truncated above degree three, and let
\(\mathfrak m\) be its positive-degree ideal. Thus
\(\mathfrak m^4=0\), and the multiplication of tensors is
concatenation unless the total degree exceeds three, when it is zero.
Every \(1+u\), \(u\in\mathfrak m\), is a unit with inverse
\[
                           1+u+u^2+u^3.
\]
In characteristic two,
\[
                           (1+u)^4=1+u^4=1.
\]
Moreover
\([1+\mathfrak m^a,1+\mathfrak m^b]
 \subseteq1+\mathfrak m^{a+b}\): modulo
\(\mathfrak m^{a+b}\), the two units commute, since both ordered
cross products have that degree. In particular \(1+\mathfrak m\)
has class at most three and exponent dividing four.

Freeness of \(J\) gives the homomorphism sending its \(i\)-th
free generator to \(1+e_i\). The preceding identities show that
it kills both \(\gamma_4(J)\) and \(J^4\), so it induces
\[
                          \rho:G\longrightarrow1+\mathfrak m.
\]
For units whose linear terms are \(u,v\), multiplication with
the finite inverse series shows that the degree-two term of their
commutator is \(uv-vu\). Taking its commutator with a unit of
linear term \(w\) gives exactly
\[
                              [[u,v],w]\in\mathfrak m^3.
\]
There are no terms of higher degree in \(\mathcal A\).
On \(1+\mathfrak m^3\), multiplication is addition of the cubic
terms. Therefore the composite
\[
 \operatorname{Lie}_3(V_J)\xrightarrow{\phi}\gamma_3(G)
               \xrightarrow{\rho}\mathfrak m^3=V_J^{\otimes3}
\]
is exactly the inclusion of the tensor subspace
\(\operatorname{Lie}_3(V_J)\). It is injective, so \(\phi\)
is injective. This proves that the fourth-power relations have
introduced no further degree-three relation.

\paragraph{4. The quotient and naturality.}
The natural map \(J\to G=J/R\) identifies
\[
 \gamma_3(G)=\gamma_3(J)/(\gamma_3(J)\cap R),
                  \qquad R=\gamma_4(J)J^4.
\]
Together with the established isomorphism \(\phi\), this is
\eqref{eq:finite-third-lie-layer-isomorphism}.
Although a basis was used to verify injectivity, the map itself sends
every tensor bracket to its corresponding group triple commutator.
A homomorphism of free groups preserves these brackets and induces
the corresponding linear map on abelianizations modulo two.
The resulting square therefore commutes on the spanning triple
brackets, and hence everywhere. This proves naturality and, in
particular, equivariance for every automorphism of \(J\).
\end{proof}
\space
\section{An ordinary correction of the finite two-cycle}
\label{sec:finite-corrected-two-cycle}

Put \(p=163\), \(F_2=F(x,y)\), and
\[
 L=\ker(F_2\longrightarrow(\mathbb Z/p\mathbb Z)^2)
      =[F_2,F_2]F_2^p.
\]
Let \(\tau\) interchange \(x\) and \(y\). Write
\[
 Q_2^{(j)}=F_2/\gamma_{j+1}(L)L^4,\qquad
 \mathcal K_4=[P_4,P_4]P_4^p,\qquad
 Q_4^{(2)}=P_4/\gamma_3(\mathcal K_4)\mathcal K_4^4,
 \quad N^{(2)}=\gamma_3(\mathcal K_4)\mathcal K_4^4.
\]
The exact previously fixed Fourier word is
\[
 f=\prod_{i,j=0}^{p-1}
       \bigl(x^iy^j[x,y]y^{-j}x^{-i}\bigr)^{2e_{ij}},
 \qquad e_{ij}\in\{0,1\},
\]
with the prescribed increasing-\(i\), then increasing-\(j\), order.
Retain its splitting field \(k=\mathbb F_{2^{162}}\), primitive
\(p\)-th root \(\zeta\), and \(\xi\in\mathbb F_8\subset k\) satisfying
\(\xi^3+\xi+1=0\). The function \(c_0\) is fixed by
\[
 c_0(0)=0,\qquad c_0(2^j)=\xi^{2^j}.
\]
The established order \(\operatorname{ord}_{163}(2)=162\) makes
this definition exhaustive and consistent. In particular
\(c_0(-r)=c_0(r)\). Put
\[
 \begin{gathered}
 B_0(U,V)=\sum_{i,j}e_{ij}U^iV^j,\qquad
 d_r=1+\zeta^r,\\
 \mathcal B(r)=B_0(\zeta^r,\zeta^r),\qquad
 \mathcal H(r)=d_r^2\mathcal B(r)=c_0(2r).
 \end{gathered}
\]
Set \(\mathcal B(0)=\mathcal H(0)=0\), as in the checked
correction lemma.

\begin{theorem}[A corrected two-cycle in the third quotient]
\label{thm-aq-finite-corrected-two-cycle}\label{thm:finite-corrected-two-cycle}
There are ordinary words
\(\delta\in\gamma_2(L)\) and \(\varepsilon\in\gamma_3(L)\)
such that \(w=f\delta\varepsilon\) satisfies
\[
                    w(y,x)w(x,y)=1\quad\text{in }Q_2^{(3)}.
\]
Its class in \(Q_2^{(2)}\) satisfies both cycles, and its full
pentagon is one in \(Q_4^{(2)}\). Its conjugating substitution
is an involutive automorphism of \(Q_2^{(2)}\) fixing its class.
The pair \((0,w)\) is a charming shadow at the isolated target
\(N^{(2)}\), with source \(N^{(2)}\).
Its image in \(Q_2=F_2/[L,L]L^4\) equals that of \(f\), and it has
the same nonzero conductor-\(163\) detector. Nevertheless its class
in \(Q_2^{(2)}\) differs from the class of \(f\).
\end{theorem}

\sourcecredit{The complete statement and the free-product proof are
\cite[Theorem~36.17 and its proof]{C5AArithmeticQuotient2026}.
The first proof gives the diagonal vanishing through a conjugate-generator
tensor model and a cubic coboundary calculation. The second gives the complete original free-product and diagonal-square argument. The Lie-filtration method is credited to
\cite[Chapter~I, equations~(1.1)--(1.2), p.~107, and Theorem~2.1, pp.~109--110]{C5ALazard1954};
the tensor expansion retains
\cite[Section~2, equations~(8)--(9), p.~111]{C5AMagnus1937}.
Both use the fully proved correction and third-layer
Lemmas~\ref{lem-aq-finite-correction-cycles}
and~\ref{lem-aq-finite-third-lie-layer}; the additional automorphism
and exact-source conclusions are those already established for that
correction. The second proof keeps the original final use of
Theorem~\ref{thm-aq-finite-class-three-obstruction}; the first instead
proves a nonzero correction coordinate directly.}

\Needspace{3\baselineskip}
\begin{proof}\label{proof:finite-corrected-two-cycle}
\textbf{1. The ordinary character correction.}\quad
Set
\[
 V=L/[L,L]L^2,\qquad
 W_L=\gamma_2(L)/(\gamma_2(L)\cap\gamma_3(L)L^4)
              \simeq\bigwedge\nolimits^2_{\mathbb F_2}V.
\]
For a character \((a,b)\) with \(a\ne0\), let \(u_{(a,b)}\)
be the crossed homomorphism of character
\((\zeta^a,\zeta^b)\) with values \(u(x)=0,u(y)=1\).
For \(a=0,b\ne0\) use values \(u(x)=1,u(y)=0\), and use the two
exponent sums on the trivial-character part.
Their restrictions to \(L\) give the coordinates of \(V\otimes k\).
For a pair of coordinates, the corresponding alternating coordinate
of a commutator is
\[
 [l,m]\longmapsto
      u_\alpha(l)u_\beta(m)+u_\alpha(m)u_\beta(l).
\]
The exterior-square identification, normalization, and descent
are all included in the checked correction lemma.

For \(r,s\ne0\), put
\[
 \mathcal T(r,s)=\mathcal H(r)+\mathcal H(s)
                  +(\zeta^{2r}+\zeta^{2s})\mathcal B(r+s),
 \qquad
 \mathcal R(r,s)=\frac{\mathcal T(r,s)}{d_rd_s}.
\]
The numerator vanishes if \(r=s\) or \(r+s=0\). Define
\(\delta_*\in W_L\otimes k\) by the following coordinates on
unordered pairs with \(r,s,r+s\ne0\) and \(r\ne s\):
\[
\begin{array}{c|c}
 \{(r,r),(s,s)\}&\mathcal R(r,s)\\
 \{(r,-2r),(s,-2s)\}
       &\mathcal R(r,s)\zeta^{2(r+s)}/d_{r+s}\\
 \{(-2r,r),(-2s,s)\}
       &\mathcal R(r,s)d_rd_s/d_{r+s}.
\end{array}
\]
All remaining coordinates are zero. The three lines are distinct,
and Frobenius equivariance makes \(\delta_*\) an element of
\(W_L\) over \(\mathbb F_2\). Choose any ordinary representative
\(\delta\in\gamma_2(L)\).
The checked lemma proves that \(g=f\delta\) has both cycles in
\(Q_2^{(2)}\), the full pentagon in \(Q_4^{(2)}\), and all the
stated class-two automorphism and charming-shadow properties.
It also proves that these assertions depend only on \(\delta_*\).
The remaining task is to correct its third-layer two-cycle.

\paragraph{2. The exact third-layer obstruction.} By the natural, automorphism-equivariant isomorphism of
Lemma~\ref{lem-aq-finite-third-lie-layer},
\[
 D_3:=\gamma_3(L)/(\gamma_3(L)\cap\gamma_4(L)L^4)
          \simeq\operatorname{Lie}_3(V).
\]
Here the Lie space is the span of \([[a,b],c]\) inside
\(V^{\otimes3}\), in characteristic two. In particular \(D_3\)
is elementary abelian. It is the kernel of
\(Q_2^{(3)}\to Q_2^{(2)}\), and it is central in the image of \(L\).
The word \(g\) belongs to \(L\). Since its two-cycle is one in
\(Q_2^{(2)}\), the defect
\[
                              d=\tau(g)g
\]
belongs to \(D_3\). It is fixed by \(\tau\), because
\[
                  \tau(d)=g\tau(g)=g d g^{-1}=d.
\]
For a class \(e\in D_3\) represented by
\(\varepsilon\in\gamma_3(L)\), centrality gives
\begin{equation}
        \tau(g\varepsilon)g\varepsilon=d+(1+\tau)e
                                           \quad\text{in }D_3.
\label{eq-aq-finite-full-norm-equation}
\csname ltx@label\endcsname{eq:finite-corrected-two-cycle-correction-equation}
\end{equation}
Thus the precise condition for a correction is
\begin{equation}
                              d\in(1+\tau)D_3.
\label{eq:finite-corrected-two-cycle-norm}
\end{equation}
Fixedness by itself is insufficient in characteristic two.

\paragraph{3. The first-layer swap module.}
Let \(\bar x,\bar y\) be the commuting deck operators on \(V\).
They have order dividing \(p\). Define
\[
 E=\sum_{a=0}^{p-1}\bar x^a\bar y^{-a}
          +\sum_{a,b=0}^{p-1}\bar x^a\bar y^b.
\]
The two sums are odd-order averaging projections; their normalizing
factors equal one in characteristic two. On a character
\((\lambda,\mu)\), the operator \(E\) equals one precisely when
\(\lambda=\mu\ne1\), and equals zero otherwise.
Consequently \(E^2=E\), \(E\tau=\tau E\), and
\[
                              V=T\oplus R,\qquad
                    T=EV,\quad R=(1-E)V.
\]

For completeness, the full swap calculation follows from the
\(p^2\)-sheeted graph cover of the two-petalled graph. Its chain
boundary over \(k\) is
\[
 k[(\mathbb Z/p\mathbb Z)^2]^2
       \longrightarrow k[(\mathbb Z/p\mathbb Z)^2],
 \qquad(a,b)\longmapsto(\bar x-1)a+(\bar y-1)b.
\]
There are no two-cells, so the kernel is \(k\otimes V\).
At a nontrivial character \((\lambda,\mu)\), the kernel of the
row \((\lambda-1,\mu-1)\) has dimension one. At the trivial
character it has dimension two. The swap interchanges both the
edge coordinates and the two character entries.
On a nontrivial diagonal character the kernel is the line
spanned by \((1,1)\), fixed pointwise by the swap.
The two trivial-character edge coordinates are exchanged.
Every other character belongs to a two-element swap orbit,
which also gives a free two-dimensional \(k[C_2]\)-module.

It follows that \(\tau\) is the identity on \(T\), while \(R\)
is free as an \(\mathbb F_2[C_2]\)-module. To justify descent,
\(\ker(1+\tau)=\operatorname{im}(1+\tau)\) holds after scalar
extension on \(k\otimes R\), so it holds on \(R\) by faithful
scalar extension. An involution in characteristic two has Jordan
blocks of size one or two. The equality excludes the size-one
blocks, proving the claimed freeness. In particular
\(\dim_{\mathbb F_2}T=p-1\).

\paragraph{4. Only the all-diagonal cubic component obstructs a norm.}
For any characteristic-two vector space \(Z\), the map
\[
 \mathcal D:Z^{\otimes3}\longrightarrow Z^{\otimes3},
 \qquad \mathcal D(a\otimes b\otimes c)=[[a,b],c]
\]
has image \(\operatorname{Lie}_3(Z)\) and is an idempotent.
Indeed, its value on \([[a,b],c]\), after expanding that tensor, is
\[
 [[a,b],c]+[[b,a],c]+[[c,a],b]+[[c,b],a]
                         =[[a,b],c].
\]
The first two terms cancel, and Jacobi gives the displayed last
equality. Naturality makes the idempotent commute with \(\tau\).

Let \(U\subset V^{\otimes3}\) be the sum of tensor summands for
\(V=T\oplus R\) involving at least one \(R\)-factor.
Each summand is a free swap module. In fact the tensor product of
a regular group module and any module, with diagonal action, is
free: on a regular summand the change
\(h\otimes v\mapsto h\otimes h^{-1}v\) moves the action to the
first factor alone. Apply it to one \(R\)-factor.
The idempotent \(\mathcal D\) preserves \(U\), because its tensor
terms only permute the same factors. Thus \(\mathcal D(U)\) is a
direct summand of a free swap module.
The equality of the norm kernel and norm image passes to direct
summands, and hence holds on \(\mathcal D(U)\).

On the other hand \(\tau\) acts identically on
\(\operatorname{Lie}_3(T)\), where the norm map is zero.
The decomposition
\[
 \operatorname{Lie}_3(V)
       =\operatorname{Lie}_3(T)\oplus\mathcal D(U)
\]
therefore proves, for any fixed \(d\in D_3\), the exact equivalence
\begin{equation}
 d\in(1+\tau)D_3
       \quad\Longleftrightarrow\quad
       \operatorname{Lie}_3(E)(d)=0.
\label{eq:finite-corrected-two-cycle-diagonal-criterion}
\end{equation}
This is the all-diagonal-character cubic projection.

Two elementary cases calibrate the criterion. For a free swapped
pair \(a,b\), the nonzero fixed tensor
\[
 [[a,b],a]+[[a,b],b]=(1+\tau)[[a,b],a]
\]
is a norm. For two independent fixed vectors the nonzero tensor
\[
                 [[a,b],a]=b\otimes a\otimes a+a\otimes a\otimes b
\]
is fixed, but no nonzero vector is a norm on that trivial module.
Thus no averaging by the order-two swap has been used.

\paragraph{5. A finite tensor model detecting this projection.}
Let \(Z\) be the \(k\)-space with basis \(z_r\), \(r\ne0\) in
\(\mathbb F_p\), and form the truncated tensor algebra
\[
 \mathcal A=k\oplus Z\oplus Z^{\otimes2}\oplus Z^{\otimes3},
 \qquad I=Z\oplus Z^{\otimes2}\oplus Z^{\otimes3},\quad I^4=0.
\]
Its group \(1+I\) has exponent dividing four:
\((1+a)^4=1+a^4=1\). Its nilpotency class is at most three,
as commutators increase degree. Let \(t\) of order \(p\) act by
\[
                       t z_r t^{-1}=\zeta^r z_r.
\]
Put \(u=\sum_{r\ne0}z_r\), \(s=1+u\), and define an ordinary
homomorphism into the finite group \((1+I)\rtimes\langle t\rangle\):
\begin{equation}
                    \rho(x)=t,\qquad \rho(y)=s^{-1}ts.
\label{eq:finite-corrected-two-cycle-tensor-representation}
\end{equation}
The image of \(L\) lies in \(1+I\), because both generators have
deck image \(t\). Hence \(\rho\) kills \(\gamma_4(L)L^4\)
and factors through \(Q_2^{(3)}\).

The linear term of the kernel part \(s^{-1}ts\,t^{-1}\) of
\(\rho(y)\) is \(\sum d_rz_r\). Consequently the linear map
induced on \(V\otimes k\) is
\begin{equation}
               v\longmapsto\sum_{r\ne0}d_r u_{(r,r)}(v)z_r.
\label{eq:finite-corrected-two-cycle-linear-map}
\end{equation}
The normalized crossed homomorphisms have exactly these generator
values. Their character decomposition, or the cover complex in
paragraph 3, shows that this map kills \(R\otimes k\) and is an
isomorphism \(T\otimes k\to Z\), since every \(d_r\ne0\).
On \(D_3\), triple commutators map to the degree-three tensors
obtained from this linear map. The natural isomorphism of 1403 thus gives
\begin{equation}
 \rho(d)=1\quad\Longleftrightarrow\quad
              \operatorname{Lie}_3(E)(d)=0
                       \qquad(d\in D_3).
\label{eq:finite-corrected-two-cycle-projection-detector}
\end{equation}
Only this third-layer projection is being detected; injectivity
on the full quotient \(Q_2^{(3)}\) is neither needed nor claimed.

\paragraph{6. The correction turns the quadratic kernel into a coboundary.}
The element \(\rho(g)\) has no linear term: each factor of \(f\)
is a square of an element of \(L\), and \(\delta\in[L,L]\).
Write
\[
                             \rho(g)=1+G_2+G_3,
\]
where \(G_j\) is homogeneous of degree \(j\).
The linear term of \(\rho([x,y])\) is
\(\sum_{r\ne0}d_r^2z_r\), by applying \(t-1\) to the linear
kernel part of \(\rho(y)\).
Conjugation by \(x^iy^j\) multiplies the \(r\)-th linear
coefficient by \(\zeta^{(i+j)r}\).
The quadratic term of a square is the square of its linear term,
and products of two such quadratic terms have degree at least four.
It follows that the coefficient of \(z_rz_s\) in \(\rho(f)\) is
\begin{equation}
                         d_r^2d_s^2\mathcal B(r+s).
\label{eq:finite-corrected-two-cycle-fourier-quadratic}
\end{equation}

Only the first support line of \(\delta_*\) survives \eqref{eq:finite-corrected-two-cycle-linear-map}.
For \(r\ne s\) its contribution to the ordered coefficient
\(z_rz_s\) is \(d_rd_s\mathcal R(r,s)=\mathcal T(r,s)\).
For \(r=s\) the alternating coordinate is zero and
\(\mathcal T(r,r)=0\). For \(r+s=0\), both are also zero.
Thus the formula with contribution \(\mathcal T(r,s)\) holds
for every pair \(r,s\ne0\).
Writing \(h=r+s\), the elementary identity
\[
     d_r^2d_s^2+\zeta^{2r}+\zeta^{2s}
                       =1+\zeta^{2h}=d_h^2
\]
now gives
\begin{equation}
\begin{split}
 [z_rz_s]G_2
   &=d_r^2d_s^2\mathcal B(h)+\mathcal T(r,s)\\
   &=\mathcal H(r)+\mathcal H(s)+\mathcal H(h)
                         =:\mathcal P(r,s).
\end{split}
\label{eq:finite-corrected-two-cycle-quadratic-coboundary}
\end{equation}
The equality also holds for \(h=0\), with no division by \(d_0\):
then \(\mathcal B(0)=\mathcal H(0)=0\) and
\(\mathcal H(-r)=\mathcal H(r)\).
Extend \(\mathcal P\) to all pairs in \(\mathbb F_p\) by the last
formula; it satisfies \(\mathcal P(0,r)=\mathcal P(r,0)=0\).
Thus
\[
                     G_2=\sum_{r,s\ne0}\mathcal P(r,s)z_rz_s.
\]
For every \(a,b,c\in\mathbb F_p\), including zero values and
zero partial sums, this quadratic kernel satisfies
\begin{equation}
 \mathcal P(a+b,c)+\mathcal P(a,b+c)
                +\mathcal P(a,b)+\mathcal P(b,c)=0.
\label{eq:finite-corrected-two-cycle-cubic-boundary}
\end{equation}
Indeed, after substitution from \eqref{eq:finite-corrected-two-cycle-quadratic-coboundary}, every value of
\(\mathcal H\) occurs twice.

\paragraph{7. The actual cubic swap defect.}
For the fixed ordinary word \(g\), write
\[
                         F(s)=g(t,s^{-1}ts)=\rho(g).
\]
Conjugating the swapped pair by \(s\) gives
\((t,sts^{-1})\). Therefore the word identity, with the indicated
orders of factors, is
\begin{equation}
                    \rho(\tau(g))=s^{-1}F(s^{-1})s.
\label{eq:finite-corrected-two-cycle-swap-conjugation}
\end{equation}
Since \(I^4=0\),
\[
                     s^{-1}=1+u+u^2+u^3.
\]
To expand \(F(s^{-1})\), regard \(F\) as its universal
noncommutative polynomial through degree three in the
character-homogeneous components of \(s-1\).
Its linear part is identically zero, for the same square and
commutator reason used in paragraph 6.
Under \(s\mapsto s^{-1}\), the degree-one variable \(z_r\) is
replaced by
\[
 z_r+(u^2)_r+(u^3)_r,\qquad
 (u^2)_r=\sum_{\substack{a,b\ne0\\a+b=r}}z_az_b.
\]
Let \(\partial G_2\) denote the cubic expression obtained by
replacing one factor \(z_r\) of \(G_2\) by \((u^2)_r\).
The cubic part \(G_3\) is unchanged through degree three, so
\begin{equation}
                        F(s^{-1})=1+G_2+G_3+\partial G_2.
\label{eq:finite-corrected-two-cycle-inverse-substitution}
\end{equation}

There is a necessary zero-character check in this substitution.
The inverse \(s^{-1}-1\) can have a weight-zero component beginning
in degree two, although \(u\) has none. One may first introduce a
formal weight-zero variable. The universal linear part of \(F\)
is still zero. Its quadratic coefficient involving that variable
is zero: the linear \(L\)-image has coefficient \(d_0=0\);
both \(x^p\) and \(y^p\) have trivial image; and \eqref{eq:finite-corrected-two-cycle-quadratic-coboundary} extends with
\(\mathcal P(0,r)=\mathcal P(r,0)=0\).
A cubic monomial involving the weight-zero variable contributes
degree at least four after this substitution.
Thus no omitted weight-zero term contributes to \eqref{eq:finite-corrected-two-cycle-inverse-substitution}, even when
\(a+b=0\) in the displayed sum.

Conjugation in \eqref{eq:finite-corrected-two-cycle-swap-conjugation} contributes \(uG_2+G_2u\) in degree three.
Since products of two quadratic terms vanish in \(\mathcal A\),
multiplication by \(F(s)\) gives the exact equality
\begin{equation}
              \rho(\tau(g)g)
                    =1+\partial G_2+uG_2+G_2u.
\label{eq:finite-corrected-two-cycle-swap-defect}
\end{equation}
In particular the entire cubic term \(G_3\), which can depend
on the ordinary representative of \(\delta_*\), cancels.
For \(a,b,c\ne0\), the coefficient of \(z_az_bz_c\) in \eqref{eq:finite-corrected-two-cycle-swap-defect}
minus one is
\[
       \mathcal P(a+b,c)+\mathcal P(a,b+c)
                       +\mathcal P(b,c)+\mathcal P(a,b).
\]
It is zero by \eqref{eq:finite-corrected-two-cycle-cubic-boundary}, including the cases of zero partial sums.
Therefore \(\rho(d)=1\). By \eqref{eq:finite-corrected-two-cycle-projection-detector} and \eqref{eq:finite-corrected-two-cycle-diagonal-criterion}, \(d\) belongs to
\((1+\tau)D_3\), which is precisely condition \eqref{eq:finite-corrected-two-cycle-norm}.

\paragraph{8. An ordinary third-layer correction.}
Choose \(e\in D_3\) with \((1+\tau)e=d\). The isomorphism \(D_3\simeq\operatorname{Lie}_3(V)\)
makes this an ordinary lifting problem in a finite-dimensional
\(\mathbb F_2\)-space. Express \(e\) as a finite sum of
\([[a_i,b_i],c_i]\); choose ordinary lifts of these vectors to
\(L\), and take the product of the corresponding triple
commutators. This gives
\(\varepsilon\in\gamma_3(L)\) with class \(e\).
Then
\[
              \tau(g\varepsilon)g\varepsilon
                         =d+(1+\tau)e=0\quad\text{in }D_3,
\]
so \(w=g\varepsilon=f\delta\varepsilon\) has the required
two-cycle in \(Q_2^{(3)}\).
The choice of \(\delta\) was arbitrary among ordinary
representatives of the checked \(\delta_*\); changing it only
changes the subsequently chosen \(\varepsilon\).

\paragraph{9. All class-two and metabelian conclusions persist.}
The word \(\varepsilon\) is trivial in \(Q_2^{(2)}\), so \(w\)
has the class of \(g\). Every substitution endomorphism of \(F_2\)
sends \(L=[F_2,F_2]F_2^p\) to \(L\), and therefore preserves
\(\gamma_3(L)L^4\). Thus the equality of classes gives both
cycle identities explicitly:
\[
 w(y,x)w(x,y)=1,\qquad
 w(z,x)w(y,z)w(x,y)=1,\qquad z=(xy)^{-1},
\]
in \(Q_2^{(2)}\).
For each pentagon substitution \(F_2\to P_4\), the image of \(L\)
is contained in \(\mathcal K_4=[P_4,P_4]P_4^p\), so the image
of \(\varepsilon\) belongs to \(\gamma_3(\mathcal K_4)\).
Consequently its five evaluations disappear in \(Q_4^{(2)}\),
and the exact full identity is
\[
\begin{split}
 &w(A_{23},A_{34})w(A_{12}A_{13},A_{24}A_{34})w(A_{12},A_{23})\\
 &\hspace{25mm}
       =w(A_{12},A_{23}A_{24})w(A_{13}A_{23},A_{34}).
\end{split}
\]
The induced conjugating substitution
\[
                    x\longmapsto x,\qquad y\longmapsto w^{-1}yw
\]
is the one already proved for \(g\); it is involutive, is an
automorphism, and fixes the class of \(w\).
All finite pair and charmingness conditions therefore agree
with those of \((0,g)\). The checked exact target and its
isolated-source property give source and target \(N^{(2)}\).

Both corrections lie in \([L,L]\), so they vanish in
\(Q_2=F_2/[L,L]L^4\). Hence \(w\) and \(f\) have exactly the
same metabelian image, without a change of Fourier coefficients.
The previous detector factors through this quotient and its
substitution maps. With its characteristic-four data denoted by
\(\widetilde\zeta,\widetilde\xi,\widetilde d=\widetilde\zeta-1\),
and \(X=(0,t)\), \(Y=(\widetilde d^{-1},t)\), it gives
\[
 \prod_{j=0}^{26}w(X^{2^{3j}},Y^{2^{3j}})
       =(2\widetilde d^{-2}\widetilde\xi^2,1)\ne1
       \quad\text{in }(\mathcal O_4)_{\rm add}\rtimes C_{163}.
\]
These are the fixed characteristic-four lifts of the previously
established detector; they are distinct from the residue-field
variables used in paragraphs 5--7.

\paragraph{10. Direct proof that the class has changed.}
It remains to show \(\delta_*\ne0\), which will prove
\(w\ne f\) in \(Q_2^{(2)}\) without the full-fiber obstruction.
The allowed pair \(r=1,s=2\) occurs on the first support line.
The identities
\[
 \mathcal H(1)=\xi^2,\qquad
 \mathcal H(2)=\xi^4,\qquad
 \xi^2+\xi^4=\xi
\]
give
\begin{equation}
 d_3^2\mathcal T(1,2)
       =\xi(1+\zeta^6)+\mathcal H(3)(\zeta^2+\zeta^4).
\label{eq:finite-corrected-two-cycle-nonzero-correction}
\end{equation}
The polynomial
\[
 A(Z)=\xi(1+Z^6)+\mathcal H(3)(Z^2+Z^4)\in\mathbb F_8[Z]
\]
is nonzero of degree six, since its constant and leading
coefficients are \(\xi\ne0\).
There are \(54\) distinct elements
\(\zeta,\zeta^8,\ldots,\zeta^{8^{53}}\), because
\[
             \operatorname{ord}_{163}(8)
                 =162/\gcd(162,3)=54.
\]
If \(A(\zeta)=0\), applying the \(\mathbb F_8\)-Frobenius
would make all these \(54\) elements roots of \(A\), contradicting
its degree. Thus the right side of \eqref{eq:finite-corrected-two-cycle-nonzero-correction} is nonzero.
Since \(d_1d_2d_3\ne0\), this proves
\(\mathcal R(1,2)\ne0\).
That is an actual alternating coordinate of \(\delta_*\), so
\(\delta_*\ne0\) in \(W_L\), whose definition identifies it with
the commutator image in \(Q_2^{(2)}\).
As \(\varepsilon\) dies there, \(f\delta\varepsilon\) cannot
equal \(f\). This proves the final assertion.
\end{proof}

\Needspace{3\baselineskip}
\begin{proof}[Second proof: the free-product and diagonal-square method]\label{proof:finite-corrected-two-cycle-free-product}
\textbf{1. The ordinary quotient selecting the diagonal characters.}\quad
Use the same checked ordinary correction \(\delta\), put \(g=f\delta\),
and write \(d=\tau(g)g\in D_3\). The first proof establishes from
centrality that \(d\) is fixed and that a third-layer correction
must solve \((1+\tau)e=d\).
We now prove the necessary diagonal vanishing by a different actual
quotient and a different Magnus quadratic form.

Let
\[
 \begin{gathered}
 \mathscr E=C_p*C_p
      =\langle a,b\mid a^p=b^p=1\rangle,\\
 \mathscr F=\ker(\mathscr E\to C_p),\quad a,b\mapsto t,\\
 \mathscr F_0=\ker(\mathscr E\to C_p^2).
 \end{gathered}
\]
The map \(F_2\to\mathscr E\), \(x\mapsto a,y\mapsto b\),
sends \(L\) onto \(\mathscr F_0\): its kernel is generated normally
by \(x^p,y^p\), which lie in \(L\), and the induced map on the
abelianizations modulo \(p\) is the identity.
Also \(\mathscr F/\mathscr F_0\) is the kernel of the sum
\(C_p^2\to C_p\), so has order \(p\).

The inclusion induces a surjection
\[
 H_1(\mathscr F_0,\mathbb F_2)
                  \longrightarrow H_1(\mathscr F,\mathbb F_2).
\]
Here is the full odd-index transfer argument used in the original.
Choose representatives \(r\) of the \(p\) cosets of \(\mathscr F_0\)
and write \(rh=k(r,h)r'\) with \(k(r,h)\in\mathscr F_0\).
The formula
\[
                  [h]\longmapsto\sum_r[k(r,h)]
\]
defines a homomorphism to the mod-two abelianization of
\(\mathscr F_0\): for a product \(h_1h_2\), the two factors
\(k(r,h_1)\) and \(k(r',h_2)\) add, and \(r\mapsto r'\)
permutes the summation set. After inclusion into the abelianization
of \(\mathscr F\), its value is
\[
                \sum_r([r]+[h]-[r'])=p[h]=[h].
\]
Thus the composite is the identity, proving the surjection.
Equivalently in this particular cyclic quotient, \(h^p\in
\mathscr F_0\) and its mod-two class maps to \([h]\).
It follows that
\begin{equation}
            V\longrightarrow H_1(\mathscr F,\mathbb F_2)
                  \quad\text{is surjective}.
\label{eq-aq-finite-diagonal-projection-map}
\csname ltx@label\endcsname{eq:finite-corrected-free-product-projection}
\end{equation}

\paragraph{2. The free basis and normalized character coordinates.}
The group \(\mathscr F\) is free on
\[
                    z_i=a^ib^{-i}\quad(1\le i<p),
                    \qquad z_0=z_p=1.
\]
For a complete presentation check, set \(g_i=b^iab^{-i-1}\).
The transversal \(1,b,\ldots,b^{p-1}\) gives the presentation
\[
                K=\langle g_0,\ldots,g_{p-1}
                       \mid g_0g_1\cdots g_{p-1}=1\rangle.
\]
One can verify that no relation is missing directly.
Cyclic rotation of the \(g_i\) preserves the relation and gives
an automorphism of order dividing \(p\). In
\(K\rtimes\langle t:t^p=1\rangle\), with
\(tg_it^{-1}=g_{i+1}\), the elements \(a'=g_0t,b'=t\)
satisfy \((a')^p=(b')^p=1\) and generate.
The converse maps \(t\mapsto b\) and \(g_i\mapsto b^iab^{-i-1}\)
respect every relation. The resulting homomorphisms are inverse,
identifying \(K\) with the kernel of \(\mathscr E\to C_p\).
Eliminating \(g_{p-1}\) makes \(K\) free of rank \(p-1\).
Finally
\[
 g_0\cdots g_{i-1}=a^ib^{-i}=z_i,\qquad
 g_i=z_i^{-1}z_{i+1},
\]
so the triangular change gives the stated free basis.

On \(H_1(\mathscr F,k)\), conjugation by \(a\) and by \(b\)
have the same action, because \(b=z_1^{-1}a\).
The functions
\[
                  u_r(z_i)=\frac{1+\zeta^{ri}}{d_r},
                        \qquad r\ne0,
\]
are the normalized restrictions of \(u_{(r,r)}\) used to define
\(\delta_*\). Indeed the crossed homomorphism with generator
values \(u(a)=0,u(b)=1\) gives exactly this value at \(a^ib^{-i}\);
it respects \(a^p=b^p=1\), since \(\zeta^{rp}=1\).
These \(p-1\) functions are independent. If a linear combination
vanishes at all \(z_i\), then after also including \(i=0\) it says
that a combination of the \(p-1\) nontrivial cyclic characters
is constant at all \(p\) indices. Fourier inversion, obtained
by multiplying by each inverse character and summing the \(p\)
values, forces every coefficient to vanish.
The dimension is \(p-1\), so they are all the coordinates.

For an explicit action check,
\[
                       az_ia^{-1}=z_{i+1}z_1^{-1}
\]
shows that \(u_r\) has eigenvalue \(\zeta^r\) under \(a\), hence
also under \(b\). Thus the target of
\eqref{eq:finite-corrected-free-product-projection} has exactly
the nontrivial diagonal characters. That surjection kills the
complement \(R\) of the first proof and restricts to an isomorphism
from \(T\otimes k\) onto \(H_1(\mathscr F,k)\).
The swap satisfies \(\tau(z_i)=z_i^{-1}\), so is the identity
on this mod-two first layer.

\paragraph{3. The actual Magnus image of the Fourier word.}
Use the tensor algebra on \(X_i\), \(1\le i<p\), truncated
above degree three, and set \(X_0=X_p=0\).
Send \(z_i\) to \(1+X_i\).
Its unit group has exponent dividing four and class at most
three; the homomorphism therefore kills
\(\gamma_4(\mathscr F)\mathscr F^4\).
On the third layer it is the injective tensor realization of
Lemma~\ref{lem-aq-finite-third-lie-layer}, now applied to the free group \(\mathscr F\).
Composing with \(L\to\mathscr F_0\subseteq\mathscr F\) gives
an actual finite quotient of \(L\) killing \(\gamma_4(L)L^4\).
The swap substitution in this algebra is exact:
\[
                     \tau(X_i)=X_i+X_i^2+X_i^3.
\]

Put, in \(\mathbb F_2\),
\[
 b_j=\sum_{\substack{0\le i,k<p\\i+k=j\ ({\rm mod}\ p)}}e_{ik},
 \qquad B(U)=\sum_{j=0}^{p-1}b_jU^j.
\]
Thus \(B\) is \(B_0(U,U)\) modulo \(U^p-1\), so
\[
       B(1)=0,\qquad B(\zeta^r)=\mathcal B(r).
\]
Direct multiplication in \(\mathscr E\) gives
\[
 az_ia^{-1}=z_{i+1}z_1^{-1},\qquad
 b=z_1^{-1}a,\qquad [a,b]=z_1z_2^{-1}z_1.
\]
On the first Magnus layer, conjugation by either \(a\) or \(b\)
sends \(X_i\) to \(X_{i+1}+X_1\); its \(j\)-th iterate sends it
to \(X_{i+j}+X_j\), by immediate induction and cancellation
of the two intervening \(X_1\) terms.
The linear term of \([a,b]\) is \(X_2\). Consequently the
linear term of
\(a^ib^j[a,b]b^{-j}a^{-i}\) is \(X_{i+j+2}+X_{i+j}\).
For a unit \(1+l+q+r\) with homogeneous degrees \(1,2,3\),
its square is \(1+l^2+lq+ql\). Products of two positive-degree
terms from different square factors have degree at least four.
Hence the image of the exact ordered word has the form
\[
                       f=1+\mathcal F_2+\mathcal F_3,\qquad
 \mathcal F_2=\sum_{j=0}^{p-1}b_j(X_{j+2}+X_j)^2.
\]
The cubic term is the actual one for that word; no choice of it
has been made. All indices in this paragraph are modulo \(p\).

\paragraph{4. The correction removes every mixed quadratic term.}
Set \(c_i=b_i+b_{i-2}\). The diagonal-square part of
\(\mathcal F_2\) is
\[
                       C=\sum_{i=0}^{p-1}c_iX_i^2.
\]
The shift of indices gives
\[
 \sum_i c_i=0,\qquad
 \sum_i c_i\zeta^{ri}
       =(1+\zeta^{2r})B(\zeta^r)=\mathcal H(r).
\]
For the tensor coordinate \(u_r\otimes u_s\), the value on
\(\mathcal F_2\) is
\[
                             d_rd_s\mathcal B(r+s).
\]
Indeed
\(u_r(X_{j+2}+X_j)=d_r\zeta^{rj}\), and multiplication of
the two coordinates gives this displayed Fourier sum.
Its value on \(C\) is
\[
               \frac{\mathcal H(r)+\mathcal H(s)
                                +\mathcal H(r+s)}{d_rd_s},
\]
by expanding
\((1+\zeta^{ri})(1+\zeta^{si})\) and using the two preceding
identities for \(c_i\).
Their difference, which is their sum in characteristic two,
equals \(\mathcal R(r,s)\), because
\[
           d_r^2d_s^2+d_{r+s}^2=\zeta^{2r}+\zeta^{2s}.
\]
This holds also for \(r=s\) and \(r+s=0\); the difference
is zero in those cases. No \(d_0\) is inverted.

The tensor \(\mathcal F_2+C\) is alternating: its diagonal
coefficients in the \(X_i\)-basis vanish, and each remaining
ordered pair has the same coefficient as its reversal.
It is therefore a legitimate exterior-square tensor.
Its complete set of character-pair coordinates is exactly the
first line of the table defining \(\delta_*\); the other two
lines vanish under the first-layer projection to
\(H_1(\mathscr F,k)\).
The quadratic term of \(\delta\) is consequently
\(\mathcal F_2+C\).
Thus the quadratic term of the image of \(g=f\delta\) is exactly
\[
                                  C=\sum_i c_iX_i^2.
\]

\paragraph{5. Vanishing on every diagonal cubic coordinate.}
Let \(\partial\) be the derivation with
\(\partial(X_i)=X_i^2\). For any element \(1+Q_2+Q_3\)
with zero linear term, the exact swap substitution gives
\[
 \tau(1+Q_2+Q_3)=1+Q_2+Q_3+\partial Q_2.
\]
A quadratic monomial acquires its two degree-three terms,
and every cubic monomial retains only its degree-one
substitutions. Multiplication then gives
\[
                   \tau(1+Q_2+Q_3)(1+Q_2+Q_3)
                                    =1+\partial Q_2.
\]
For the present quadratic term \(C\),
\[
                \partial(X_i^2)=X_i^2X_i+X_iX_i^2=0.
\]
The image of \(d=\tau(g)g\) therefore has zero cubic term.
The natural, injective third-layer tensor realization of
\(\mathscr F\), and the first-layer isomorphism
\(T\otimes k\simeq H_1(\mathscr F,k)\), show that the
projection of \(d\) to \(\operatorname{Lie}_3(T)\) is zero.
This is an equality of the entire cubic tensor, so includes
repeated indices and zero partial or total character sums.

\paragraph{6. The complete norm argument and the original conclusion.}
For clarity, the common norm step can also be expressed over the
splitting field as in the original proof. The first-layer cover
calculation gives \(V\otimes k=M\oplus P\), with \(M=T\otimes k\)
fixed pointwise and \(P=R\otimes k\) free over \(k[C_2]\).
The trivial-character component is a free pair: the two
deck-averaged classes of \(x^p,y^p\) are independent and exchanged.
Their exponent sums form the identity matrix modulo two
because \(p\) is odd; the cover complex gives this component
dimension two. Every remaining off-diagonal character is paired
with its swapped character, also a free pair.

The equivariant Dynkin idempotent on degree-three tensors has
image \(\operatorname{Lie}_3(V\otimes k)\). Its idempotence
follows by expanding the four words and applying Jacobi, as
proved in the first proof.
The tensor sum with at least one \(P\)-factor is free:
\(a\otimes z\mapsto a\otimes a^{-1}z\) on a regular factor
moves the diagonal action to that factor alone.
The idempotent preserves this sum and makes its Lie image a
direct summand. Hence
\[
 \operatorname{Lie}_3(V\otimes k)=\operatorname{Lie}_3(M)\oplus P_3,
 \qquad
 \ker(1+\tau)|_{P_3}=\operatorname{im}(1+\tau)|_{P_3}.
\]
The norm is zero on \(\operatorname{Lie}_3(M)\).
Our defect is fixed and has zero projection there, so
\((1+\tau)e=d\) has a solution after extension to \(k\).
Faithful scalar extension, or row reduction of this linear
equation over \(\mathbb F_2\), gives a solution already in \(D_3\).
An ordinary product of triple commutators represents that solution
by Lemma~\ref{lem-aq-finite-third-lie-layer}. Choosing this representative
\(\varepsilon\in\gamma_3(L)\) proves
\[
                   \tau(f\delta\varepsilon)f\delta\varepsilon
                                 =1\quad\text{in }Q_2^{(3)}.
\]
The third-layer word disappears in the class-two free quotient
and in all five braid evaluations, so every class-two conclusion
of the correction lemma persists. Both corrections vanish
in the metabelian quotient, preserving the exact scalar and
nonzero detector. These are the full preservation statements
proved in paragraph 9 of the first proof.

For the original finishing argument, suppose the class of this
word in \(Q_2^{(2)}\) equalled that of \(f\).
The full-fiber obstruction of
Theorem~\ref{thm-aq-finite-class-three-obstruction}
says that every profinite word in that fiber has nontrivial
two-cycle in \(Q_2^{(3)}\). An ordinary word is a particular
profinite word through the finite quotient maps, so this
contradicts the equality just proved.
This is the original final inference. The first proof's
direct coordinate argument proves the same inequality without
that additional theorem.
\end{proof}

\paragraph{Scope of the new finite calibration.}
The companion control uses the definition of \(c_0\) in
\(\mathbb F_8=\mathbb F_2[X]/(X^3+X+1)\).
It checks the denominator-cleared form of \eqref{eq:finite-corrected-two-cycle-quadratic-coboundary} in the group ring
\(\mathbb F_8[C_{163}]\) on all \(26{,}082\) nonzero-sum pairs,
and checks all \(162\) zero-sum pairs without division.
It then checks all \(163^3=4{,}330{,}747\) instances of \eqref{eq:finite-corrected-two-cycle-cubic-boundary},
including \(131{,}545\) with a zero entry or zero adjacent sum.
Removing the \(\mathcal H(r)+\mathcal H(s)\) terms yields a
nonzero coefficient at \((1,1,2)\), so the adverse calculation
detects the mechanism rather than only testing a zero output.

Separately, a degree-three tensor algebra with six variables at
\(p=7\) checks \eqref{eq:finite-corrected-two-cycle-swap-conjugation}--\eqref{eq:finite-corrected-two-cycle-swap-defect} by actual multiplication and substitution,
including an arbitrary nonzero cubic term that must cancel.
The corresponding adverse kernel has \(144\) nonzero cubic
defect coefficients. Free-pair and fixed-pair Lie tensors verify
the distinction in paragraph 4. The control also checks the
degree and Frobenius-orbit data in \eqref{eq:finite-corrected-two-cycle-nonzero-correction}.
These finite checks concern the new cubic calculation. They do
not enumerate \(Q_2^{(3)}\), replace any proof, evaluate the entire
original Fourier word, or repeat the class-two cup control.
\space
\chapter{Mixed beta values and relative central extensions}
\label{ch:mixed-beta-relative-central}
\section{The principal finite gamma function}
\label{sec:principal-finite-gamma}

The next arithmetic calculation uses a canonical primitive for a
finite beta cocycle. The coefficient group is a group of principal
units, so taking an odd root is an actual group automorphism, including
on its torsion. This makes the primitive unique.

Retain the unramified dyadic integer ring
\(\mathcal O=\mathbb Z_2[\zeta_{163}]\) and put
\(U_1=1+2\mathcal O\). The argument below applies to any abelian
pro-two coefficient group. A normalized multiplicative two-cocycle
\(b\) on an additive finite group satisfies
\[
 b(a,0)=b(0,a)=1,\qquad
 b(a,b_0)b(a+b_0,d)=b(b_0,d)b(a,b_0+d).
\]
The subscript on \(b_0\) only distinguishes a group element from the
name of the cocycle.

\begin{lemma}[The principal finite gamma function]
\label{lem-aq-principal-finite-gamma}
\label{lem:principal-finite-gamma}
Let \(p\) be odd and let
\(b:\mathbb F_p\times\mathbb F_p\to1+2\mathcal O\)
be a normalized two-cocycle for the additive group \(\mathbb F_p\)
with trivial action on its coefficient group. There is a unique
function \(\gamma:\mathbb F_p\to1+2\mathcal O\), with
\(\gamma(0)=1\), such that
\begin{equation}
 b(a,b_0)=\frac{\gamma(a)\gamma(b_0)}{\gamma(a+b_0)}.
 \label{eq-aq-principal-finite-gamma}
\end{equation}
Its value is
\[
 \gamma(a)=\left(\prod_{d\in\mathbb F_p}b(a,d)\right)^{1/p},
\]
where \(1/p\in\mathbb Z_2\) acts by the inverse of the
\(p\)th-power automorphism on this abelian pro-two group.
\end{lemma}

\sourcecredit{The finite-gamma normalization and its formula are
\cite[Lemma~37.1]{C5AArithmeticQuotient2026}.
The classical cohomological mechanism is the annihilation of
positive-degree finite-group cohomology by the group order;
see \cite[Chapter II, Proposition 1.30 and Corollary 1.31,
p.~70]{MilneCFT}. The complete degree-two product calculation and
its uniqueness argument are given here.}

\Needspace{3\baselineskip}
\begin{proof}\label{proof:principal-finite-gamma}
\textbf{Odd roots in the actual coefficient group.}\quad
For \(m\geq1\), let \(U_m=1+2^m\mathcal O\).
For every \(m\), the multiplication law modulo \(U_{m+1}\)
identifies \(U_m/U_{m+1}\) with the additive residue field,
by \(1+2^m a\mapsto\bar a\). Thus every finite quotient
\(U_1/U_m\) is an abelian two-group. Completeness and separatedness
of \(\mathcal O\) identify \(U_1\) with their inverse limit.

On an abelian group of exponent dividing \(2^e\), the map
\(u\mapsto u^p\) has inverse \(u\mapsto u^q\), where
\(pq\equiv1\pmod {2^e}\). The unique inverses on the finite
quotients commute with their transition maps. They therefore give
a continuous inverse to the \(p\)th-power map on \(U_1\).
Equivalently this inverse is continuous exponentiation by
\(p^{-1}\in\mathbb Z_2\). In particular \(U_1\) has no
nonidentity element annihilated by \(p\).

\paragraph{The product primitive.}
Write
\[
                         P(a)=\prod_{d\in\mathbb F_p}b(a,d).
\]
Multiplying the cocycle identity over every \(d\) gives
\[
 b(a,b_0)^p P(a+b_0)
        =P(b_0)\prod_{d\in\mathbb F_p}b(a,b_0+d)
        =P(b_0)P(a),
\]
because translation by \(b_0\) permutes \(\mathbb F_p\).
The coefficient group is abelian, so products may be rearranged.
Apply its inverse \(p\)th-power automorphism and set
\(\gamma(a)=P(a)^{1/p}\). This yields the required coboundary
identity. Normalization of the cocycle gives \(P(0)=1\),
so \(\gamma(0)=1\).

If \(\gamma_1,\gamma_2\) are two normalized primitives, then
\(\eta=\gamma_1\gamma_2^{-1}\) satisfies
\(\eta(a+b_0)=\eta(a)\eta(b_0)\). It is a homomorphism
from the additive group of order \(p\) to \(U_1\).
Every value therefore has \(p\)th power one, hence is one by
the established injectivity. This proves uniqueness.
\end{proof}

The construction is natural in the coefficient group: a continuous
homomorphism commutes with the finite product and with the unique
odd root. In particular every coefficient automorphism commutes with
this normalization. This follows directly from the displayed formula,
without choosing a logarithm or discarding the two-primary torsion.
\space
\section{A mixed beta value at conductor 163}
\label{sec-aq-mixed-beta-163}
\label{sec:mixed-beta-163}

The unique principal finite gamma function expresses a mixed beta ratio
in the same integral unit group as the based compact-homology scalar.
The exact trace coordinate identifies their residual classes. A specified
odd power removes the ratio's Teichmuller component and preserves that
same residual value.

Retain the actual conductor-163 objects
\[
 \begin{gathered}
 \mathcal O=\mathbb Z_2[\zeta_{163}],\qquad
 s(\zeta)=\zeta^2,\qquad c=s^{81},\qquad U=1+2\mathcal O,\\
 T=\{u\in U:u\,c(u)=1\},\qquad
 P=(s-1)T,\qquad Q=Q_{163}.
 \end{gathered}
\]
Here \(\zeta\) is the fixed positive primitive root,
\((s-1)t=s(t)/t\), and \(QP\) is the image of the established
integral CM operator on \(P\). For a unit \(z\), write \(z^+\)
for its principal component in the canonical decomposition
\[
             \mathcal O^\times=\mu_{2^{162}-1}\times U.
\]
Principal projection is a homomorphism commuting with every coefficient
automorphism. The order of \(2\) modulo \(163\) is \(162\), and
\(c(\zeta)=\zeta^{-1}\).

We use the full finite-character beta function with the positive based
action of Section~\ref{sec:finite-actual-power-detector}. Evaluation at
odd-order roots takes place in its finite exponent quotient, as in
\eqref{eq:c6dup-Fox-beta}; it does not substitute an odd root into a
formal pro-two Taylor quotient. The full beta identities
\eqref{eq:c6dup-beta-cocycle} and the inverse-boundary identity give,
for \(r\in R_{\rm quad}\subseteq M=\ker\lambda\),
\[
 \begin{gathered}
 B_r(X,Y)=B_r(Y,X),\qquad
 B_r(X,Y)B_r(XY,Z)=B_r(Y,Z)B_r(X,YZ),\\
 B_r(X,1)=B_r(1,X)=B_r(X,X^{-1})=1.
 \end{gathered}
\]
Their values are actual units. The based Fox calculation
\eqref{eq:actual-power-compact-scalar} and
Proposition~\ref{prop-aq-cm-coinvariants-signs} give
\begin{equation}
       h_{163}(r)=B_r(\zeta,\zeta)^+,
       \qquad h_{163}(R_{\rm quad})\subseteq P.
 \label{eq:mixed-beta-normalized-image}
\end{equation}
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism} supplies the exact
\(s\)-equivariant isomorphism
\begin{equation}
 \begin{gathered}
 \mathfrak d_{163}(u)=\sum_{j=0}^{26}s^{3j}
                 \left((u-1)/2\bmod2\mathcal O\right),\qquad u\in P,\\
 \ker\mathfrak d_{163}=QP,\qquad
 P/QP\xrightarrow{\ \sim\ }\mathbb F_8^0,
 \quad \mathbb F_8^0=\ker\operatorname{Tr}_{\mathbb F_8/\mathbb F_2}.
 \end{gathered}
 \label{eq:mixed-beta-exact-trace}
\end{equation}
The Frobenius \(s\) acts by squaring on this target. In particular
\(P/QP\) has exponent two, with the finite signs in the integral
unit groups already accounted for.

\begin{theorem}[The mixed conductor-163 beta value]
\label{thm-aq-mixed-beta-163}
\label{thm:mixed-beta-163}
For \(r\in R_{\rm quad}\), set
\[
 k_r=\frac{B_r(\zeta,\zeta)}{B_r(\zeta^2,\zeta)},
 \qquad n=2^{81}+1.
\]
Then \(k_r^+\in P\), \(k_r^n\in P\), and in the actual quotient
\(P/QP\) one has
\begin{equation}
             k_r^+\bmod QP=k_r^n\bmod QP
                           =h_{163}(r)\bmod QP.
 \label{eq-aq-mixed-beta-163-residual}
 \csname ltx@label\endcsname{eq:mixed-beta-163-residual}
\end{equation}
Equivalently, the finite detector of
\eqref{eq-aq-finite-trace-map} satisfies
\[
          \mathfrak d_{163}(k_r^n)=\mathfrak d_{163}(h_{163}(r)).
\]
These equalities retain the same scalar on
\(R_{\rm global}\subset R_{\rm quad}\) under the actual inclusion
of those subgroups.
\end{theorem}

\sourcecredit{The exact mixed value and its operator proof are
\cite[Theorem~37.2]{C5AArithmeticQuotient2026}.
The beta function used is that of Ihara and Furusho
\cite[Section~2.3, p.~101]{C5AFurusho2003}. The principal finite
primitive is Lemma~\ref{lem-aq-principal-finite-gamma}; the exact based
scalar and integral residual coordinate are established in
Theorem~\ref{thm-aq-finite-actual-power-detector} and
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism}.
The proof gives the multiplicative identities, their integral-operator
form, both residual calculations, and the convention change explicitly.}

\begin{proof}\label{proof:mixed-beta-163}
\textbf{1. The finite beta cocycle and its full inversion law.}\quad
Fix \(r\in R_{\rm quad}\).  It has multiplier one.  For \(a,b\in\mathbb F_p\)
write
\[
 \mathcal B(a,b)=B_r(\zeta^a,\zeta^b)\in\mathcal O^\times,
 \qquad b_r(a,b)=\mathcal B(a,b)^+\in U.
\]
The full beta identities supply a symmetric normalized two-cocycle
\(\mathcal B\) on the additive group of \(\mathbb F_p\), and
\(\mathcal B(a,-a)=1\).  Since principal projection is a homomorphism,
\(b_r\) has all the same identities.

The full unit \(\mathcal B\), before principal projection, also obeys
\begin{equation}
                 \mathcal B(a,b)\mathcal B(-a,-b)=1.
\label{eq:mixed-beta-full-unitarity}
\end{equation}
This is also the direct finite-character specialization of
Lemma~\ref{lem-aq-full-alexander-unitarity}, which establishes the
identity in the full completed coefficient algebra on \(M\).
Here it follows already from the beta cocycle and boundary values.
Indeed the cocycle identity at \((a,b,-b)\) gives
\[
 \mathcal B(a,b)\mathcal B(a+b,-b)
       =\mathcal B(b,-b)\mathcal B(a,0)=1.
\]
At \((-a,-b,a+b)\), it gives
\[
 \mathcal B(-a,-b)\mathcal B(-a-b,a+b)
       =\mathcal B(-b,a+b)\mathcal B(-a,a).
\]
Both inverse-boundary factors are one.  Symmetry identifies
\(\mathcal B(-b,a+b)\) with \(\mathcal B(a+b,-b)\), proving
\eqref{eq:mixed-beta-full-unitarity}.  These computations include
zero and opposite arguments, since the normalized identities apply
there too.  Coefficient naturality and \(c(\zeta)=\zeta^{-1}\) show that
\(c(\mathcal B(a,b))=\mathcal B(-a,-b)\).
Consequently every \(\mathcal B(a,b)\), and in particular their ratio
\(k_r\), has norm one for \(c\):
\begin{equation}
                             k_r\,c(k_r)=1.
\label{eq:mixed-beta-ratio-norm}
\end{equation}

\paragraph{2. Frobenius equivariance of the actual principal primitive.}
Apply Lemma~\ref{lem-aq-principal-finite-gamma} to \(b_r\), and let
\(\gamma:\mathbb F_p\to U\) be its unique normalized primitive.
For all \(a,b\),
\[
 s(b_r(a,b))=b_r(2a,2b).
\]
The two functions \(a\mapsto s(\gamma(a))\) and
\(a\mapsto\gamma(2a)\) are normalized primitives of this same cocycle.
Uniqueness therefore gives
\begin{equation}
                   \gamma(2a)=s(\gamma(a))
                         \quad(a\in\mathbb F_p).
\label{eq:mixed-beta-gamma-frobenius}
\end{equation}
More generally, if \([a_0]\) denotes the coefficient automorphism
\(\zeta\mapsto\zeta^{a_0}\), then
\[
        \gamma(a_0a)=[a_0]\gamma(a)
                  \qquad(a_0\in\mathbb F_{163}^{\times}).
\]
Every \(a_0\) is a power of \(2\), so this is obtained by iterating
the displayed identity; it also follows by the same uniqueness
argument for the coefficient automorphism \([a_0]\).
Iterating \(81\) times yields
\(c(\gamma(a))=\gamma(-a)\).
On the other hand, \(b_r(a,-a)=1\) and \(\gamma(0)=1\) give
\(\gamma(a)\gamma(-a)=1\).
Thus every \(\gamma(a)\) belongs to \(T\).  Put
\[
                               t=\gamma(1)\in T.
\]

The needed discrete exponent is fixed without a choice of field basis:
\[
 2^{10}\equiv46,\quad 2^{20}\equiv-3,\quad
 2^{40}\equiv9,\quad 2^{80}\equiv81,\quad
 2^{81}\equiv-1\pmod{163}.
\]
Hence \(2^{101}=2^{81}2^{20}\equiv3\pmod{163}\).
The alternative repeated-squaring chain gives the same exact check:
\[
 2^{16}\equiv10,\quad 2^{32}\equiv100,\quad
 2^{64}\equiv57,\quad 2^{96}\equiv-5,\quad
 2^{101}\equiv3\pmod{163}.
\]
Equation~\eqref{eq:mixed-beta-gamma-frobenius} now gives the exact
principal-unit identities
\begin{equation}
                \gamma(2)=s(t),\qquad \gamma(3)=s^{101}(t).
\label{eq:mixed-beta-gamma-two-three}
\end{equation}

\paragraph{3. Membership in the actual subgroup \(P\).}
Let \(u=h_{163}(r)\), which belongs to \(P\) by
\eqref{eq:mixed-beta-normalized-image}.  The based scalar identity and
the primitive formula give
\begin{equation}
                u=b_r(1,1)=\frac{t^2}{s(t)}.
\label{eq:mixed-beta-actual-h-scalar}
\end{equation}
Since \(t\in T\), the element \(s(t)/t\) belongs to \(P=(s-1)T\).
Equation~\eqref{eq:mixed-beta-actual-h-scalar} says
\[
                          \frac{t}{u}=\frac{s(t)}{t}\in P.
\]
Together with \(u\in P\), this proves \(t\in P\), as an equality
inside the actual principal-unit group.
Equivalently, on \(T/P\) the operator \(s\) is the identity.
The operator \(2-s\) is therefore the identity there, so the equation
\(u=(2-s)t\) and \(u\in P\) force \(t\in P\).

The group \(T\) is \(s\)-stable, since \(s\) commutes with \(c\).
Consequently its image \(P=(s-1)T\) is \(s\)-stable.
Using \eqref{eq:mixed-beta-gamma-two-three}, we obtain
\[
 b_r(2,1)=\frac{s(t)t}{s^{101}(t)},\qquad
 k_r^+=\frac{b_r(1,1)}{b_r(2,1)}
       =\frac{t\,s^{101}(t)}{s(t)^2}\in P.
\]
Write \(v=k_r^+\).
Writing the operator action additively on these abelian unit groups,
the two exact multiplicative identities are
\begin{equation}
 \begin{aligned}
 h_{163}(r)&=(2-s)t,\\
 k_r^+&=(1+[3]-2s)t,\qquad [3]=s^{101}.
 \end{aligned}
 \label{eq-aq-mixed-beta-163-operators}
 \csname ltx@label\endcsname{eq:mixed-beta-163-operators}
\end{equation}
Integer coefficients in this display mean integral powers in the
unit group; this notation does not apply a logarithm.

\paragraph{4. The calibrated residual value.}
Set \(\alpha=\mathfrak d_{163}(t)\in\mathbb F_8^0\).
The detector is a homomorphism to an additive group and is
\(s\)-equivariant.  Thus
\[
 \mathfrak d_{163}(u)=2\alpha-\alpha^2=\alpha^2.
\]
Likewise,
\[
 \mathfrak d_{163}(v)
       =\alpha+\alpha^{2^{101}}-2\alpha^2
       =\alpha+\alpha^4,
\]
because \(101\equiv2\pmod3\) and the cube of Frobenius is the
identity on \(\mathbb F_8\).
The trace-zero condition is exactly
\(\alpha+\alpha^2+\alpha^4=0\).  It follows that
\begin{equation}
              \mathfrak d_{163}(v)=\alpha^2
                                =\mathfrak d_{163}(u).
\label{eq:mixed-beta-residual-coordinate}
\end{equation}
The kernel assertion in \eqref{eq:mixed-beta-exact-trace} gives
\[
                              v\bmod QP=u\bmod QP.
\]
This is equality in the specified actual quotient with its specified
trace coordinate.  No arbitrary isomorphism between groups of order
four, or unrecorded scalar change, has been introduced.
The same calculation can be read directly in its operator form.
On \(E=P/QP\), the exact trace isomorphism gives
\(2=0\) and \(s^2+s+1=0\); hence
\[
             2-s=s,\qquad
             1+[3]-2s=1+s^{101}=1+s^2=s.
\]
Thus the two operators in
\eqref{eq-aq-mixed-beta-163-operators} act identically on this
particular integral quotient.

\paragraph{5. Removing precisely the odd component.}
Decompose the full ratio canonically as \(k_r=\omega v\), with
\(\omega\in\mu_{2^{162}-1}\) and \(v=k_r^+\in P\subseteq T\).
By \eqref{eq:mixed-beta-ratio-norm} and \(v\,c(v)=1\),
\(\omega\,c(\omega)=1\).
On Teichmuller units the automorphism \(s\) is squaring, so
\(c(\omega)=\omega^{2^{81}}\).  To see this without discarding
torsion, both \(s(\omega)\) and \(\omega^2\) are the unique odd-order
lifts of the same residue-field element.  Iteration gives the stated
formula for \(c\).  Therefore
\[
                        \omega^{\,n}=1,\qquad n=2^{81}+1.
\]
It follows exactly in \(\mathcal O^\times\) that
\[
                              k_r^n=v^n\in P.
\]
The integer \(n\) is odd, while \(P/QP\) has exponent two.
Thus \(v^n\bmod QP=v\bmod QP\).  Combining this with
\eqref{eq:mixed-beta-residual-coordinate} proves all the desired
equalities and their stated detector version.
The proof uses equality of \(v^n\) and \(v\) only in this quotient;
it makes no such assertion in the full principal-unit group.

\paragraph{6. Restriction along the actual global inclusion.}
With \(\Pi_{\rm global}\) as in
\eqref{eq-aq-cm-global-primes}, the definition is
\[
 R_{\rm global}
   =R_{\rm quad}\cap\bigcap_{q\in\Pi_{\rm global}}\ker h_q.
\]
For \(r\in R_{\rm global}\), the element \(r\), its canonical beta
function, the positive deck generator \(\zeta\), and the actual
compact scalar \(h_{163}(r)\) are the same objects as for
\(r\in R_{\rm quad}\).  The defining inclusion changes none of them.
In particular \eqref{eq:mixed-beta-actual-h-scalar} and
\eqref{eq:mixed-beta-residual-coordinate} restrict pointwise, using
the same detector and the same Frobenius action.  This proves the
last clause with its specified scalar normalization.

\paragraph{7. The actual convention involution.}
The alternative convention is transported by
\(\iota(g)=CgC\), where \(C\) is complex conjugation,
\(\lambda_C=-1\), and \(B_C=1\).
Apply the full semilinear law
\eqref{eq:c6dup-semilinear-beta} twice.  It gives
\[
              B_{\iota(r)}(X,Y)=B_r(X^{-1},Y^{-1}).
\]
The full unitarity identity therefore sends each beta value to its
inverse.  In particular the ratio \(k_r\) is sent to \(k_r^{-1}\);
the exact based scalar and principal projection send \(h_{163}(r)\)
to \(h_{163}(r)^{-1}\).  Inversion preserves both \(P\) and \(QP\),
and induces the identity on the exponent-two quotient \(P/QP\).
Thus this explicit convention change carries the residual equality
to the same equality under the actual quotient map.
\end{proof}

\space
\section{The arithmetically normalized crossed character at conductor 163}
\label{sec-aq-relative163}
\label{sec:relative163-crossed-character}

The arithmetic scalar image at conductor \(163\) has index four in its
local target. Its quotient is a two-dimensional binary space on which
the multiplier acts through a cyclic group of order three. The exact
product of the normalized subgroup and the arithmetic subgroup extends
this quotient coordinate to the full group. Arithmetic normalization
determines the resulting cocycle itself, as well as its cohomology class.
The argument determines two possible images; it does not decide which
image the full group actually has.

Put
\[
 R=R_{\rm quad},\qquad P=P_{163},\qquad
 A=Q_{163}P_{163},\qquad \mathcal E=P/A.
\]
Theorem~\ref{thm-aq-quadratic-normalization} and the scalar construction
give the following facts:
\begin{equation}
 \begin{gathered}
 R\triangleleft G,\qquad R\text{ closed},\qquad
 G=RH,\qquad \lambda(R)=1,\\
 h_{163}:R\longrightarrow P\text{ a continuous homomorphism}.
 \end{gathered}
 \label{eq:relative163-normal-product-input}
\end{equation}
The arithmetic subgroup \(H\) is the actual compact image of the absolute
Galois group. Its multiplier is onto \(\widehat{\mathbb Z}^{\times}\), as
in Section~\ref{sec:aq-cm-frame-quotient}. In particular \(H\) is closed.
The upper inclusion \(h_{163}(R)\subseteq P\) is
\eqref{eq:cm-exact-upper}. The exact arithmetic image and trace quotient
are Theorem~\ref{thm-aq-cm-163-arithmetic-image} and
Proposition~\ref{prop-aq-finite-trace-cm-isomorphism}:
\begin{equation}
 \begin{gathered}
 h_{163}(R\cap H)=A,\\
 \mathfrak d_{163}:P/A\xrightarrow{\ \sim\ }
 \mathbb F_8^0
   :=\ker\bigl(\operatorname{Tr}_{\mathbb F_8/\mathbb F_2}\bigr).
 \end{gathered}
 \label{eq-aq-relative163-arithmetic-quotient}
\end{equation}
We use the same symbol \(\mathfrak d_{163}\) for its composite with
\(P\to P/A\), so its kernel on \(P\) is exactly \(A\). The quotient is finite
and discrete, and the displayed isomorphism is a topological isomorphism.

In the fixed convention \(s=[2]\) acts on \(\mathbb F_8^0\) by
\(v\mapsto v^2\). The established order of \(2\) modulo \(163\) is \(162\).
Consequently the coefficient action is the specified quotient
\begin{equation}
 \bar\lambda_{163}:G\longrightarrow
 (\mathbb Z/163\mathbb Z)^\times/\langle8\rangle=C_3,
 \qquad \overline2\cdot v=v^2.
 \label{eq-aq-relative163-action}
\end{equation}
It is onto already on \(H\). The scalar equivariance
\eqref{eq-aq-cm-scalar-equivariance} and the trace equivariance give
\begin{equation}
 \mathfrak d_{163}\bigl(h_{163}(grg^{-1})\bigr)
  =\bar\lambda_{163}(g)\mathfrak d_{163}\bigl(h_{163}(r)\bigr)
       \qquad(g\in G,\ r\in R).
 \label{eq:relative163-trace-equivariance}
\end{equation}
Here multiplication by an element of \(C_3\) denotes its linear action,
not multiplication of two elements of the coefficient field.

\begin{theorem}[The relative crossed character of conductor \(163\)]
\label{thm-aq-relative163-crossed-character}
\label{thm:relative163-crossed-character}
There is a unique continuous crossed character
\[
 z_{163}:G\longrightarrow\mathcal E=\mathbb F_8^0
\]
such that
\begin{equation}
 \begin{gathered}
 z_{163}|_H=0,\qquad
 z_{163}(r)=\mathfrak d_{163}(h_{163}(r))\quad(r\in R),\\
 z_{163}(gg')=z_{163}(g)+\bar\lambda_{163}(g)z_{163}(g').
 \end{gathered}
 \label{eq-aq-relative163-character}
\end{equation}
Its cohomology class belongs to
\[
 \ker\bigl(H^1_{\mathrm{cts}}(G,\mathcal E)
                  \longrightarrow H^1_{\mathrm{cts}}(H,\mathcal E)\bigr).
\]
Every class in this kernel has exactly one representative
which is zero on \(H\). In particular, \([z_{163}]=0\) is
equivalent to \(z_{163}=0\).

The continuous homomorphism
\begin{equation}
 \Psi_{163}:G\longrightarrow\mathcal E\rtimes C_3,
 \qquad g\longmapsto(z_{163}(g),\bar\lambda_{163}(g))
 \label{eq-aq-relative163-semidir}
\end{equation}
has exactly one of the following two images:
\[
\begin{array}{c|c|c}
 \operatorname{im}\Psi_{163}&h_{163}(R)&[z_{163}]\\ \hline
 \{0\}\rtimes C_3&A&0\\
 \mathcal E\rtimes C_3&P&\ne0.
\end{array}
\]
The second target is explicitly isomorphic to \(\mathfrak A_4\).
For \(\xi^3+\xi+1=0\) in \(\mathbb F_8\), the isomorphism sends
\begin{equation}
 \begin{gathered}
 \xi\longmapsto(12)(34),\qquad
 \xi^2\longmapsto(14)(23),\\
 \xi^4\longmapsto(13)(24),\qquad
 \overline2\longmapsto(123).
 \end{gathered}
 \label{eq-aq-relative163-permutations}
\end{equation}
Permutations are composed from right to left.
\end{theorem} \sourcecredit{The complete theorem and its product-descent, cohomology, irreducibility and permutation arguments are \cite[Theorem~38.1]{C5AArithmeticQuotient2026}.
The proof below checks all these methods in full and uses the already
established arithmetic normalization, scalar equivariance, exact arithmetic
image and trace quotient at their stated scopes. The construction uses the actual quotient and the specified arithmetic
complement throughout.}

\begin{proof}\label{proof:relative163-crossed-character}
\textbf{1. Descent of the scalar coordinate.}\quad
Define the continuous additive homomorphism
\[
 \phi:R\longrightarrow\mathcal E,
 \qquad \phi(r)=\mathfrak d_{163}\bigl(h_{163}(r)\bigr).
\]
Its continuity and homomorphism property follow from those of the two
displayed maps. The exact equality in
\eqref{eq-aq-relative163-arithmetic-quotient} implies
\(\phi(R\cap H)=0\), and
\eqref{eq:relative163-trace-equivariance} says that
\[
 \phi(grg^{-1})=\bar\lambda_{163}(g)\phi(r)
                    \qquad(g\in G,\ r\in R).
\]
Normality of \(R\) makes the left side defined for every such pair.

Every element of \(G\) is \(rh\) with \(r\in R\) and \(h\in H\). Put
\begin{equation}
                         z_{163}(rh)=\phi(r).
 \label{eq-aq-relative163-descent}
\end{equation}
If \(rh=r'h'\), then
\[
 r'^{-1}r=h'h^{-1}\in R\cap H.
\]
The homomorphism property and the vanishing just proved give
\(\phi(r)=\phi(r')\). Thus the value is independent of the decomposition.
No selection of a representative in each coset is needed.

The multiplication map \(m:R\times H\to G\) is a continuous surjection.
Its domain is compact and its target is Hausdorff. It is therefore closed:
the image of a closed subset of its domain is compact, hence closed in
\(G\). A closed continuous surjection is a quotient map. The continuous
function \((r,h)\mapsto\phi(r)\) is constant on every fibre of \(m\), so its
descended function \(z_{163}\) is continuous. This also proves continuity
without an assumed continuous choice of the factors \(r,h\).
Equivalently, for any \(v\in\mathcal E\), the fibre is
\(z_{163}^{-1}(v)=\phi^{-1}(v)H\). It is compact, hence closed.
There are only four possible fibres, so the complement of each is
a finite union of closed fibres. Every fibre is therefore also open,
which proves continuity directly into this finite discrete target.

\textbf{2. The crossed law and uniqueness.}
For \(g=rh\) and \(g'=r'h'\), normality gives the decomposition
\[
 gg'=r(hr'h^{-1})hh'.
\]
Applying \eqref{eq-aq-relative163-descent} and equivariance yields
\[
 \begin{aligned}
 z_{163}(gg')
  &=\phi(r)+\phi(hr'h^{-1})\\
  &=\phi(r)+\bar\lambda_{163}(h)\phi(r')\\
  &=z_{163}(g)+\bar\lambda_{163}(g)z_{163}(g').
 \end{aligned}
\]
The last equality uses \(\lambda(r)=1\). The prescribed restrictions follow
by taking \(r=1\) or \(h=1\). Conversely, any crossed character with those
restrictions must satisfy
\[
 z(rh)=z(r)+\bar\lambda_{163}(r)z(h)=\phi(r).
\]
The exact product \(G=RH\) therefore proves uniqueness on all of \(G\).

\textbf{3. There are no arithmetic fixed vectors.}
The restriction \(\bar\lambda_{163}|_H\) is onto \(C_3\). An \(H\)-fixed vector
of \(\mathcal E\) is consequently fixed by \(v\mapsto v^2\). The roots of
\(v^2-v\) in the field \(\mathbb F_8\) are exactly \(0,1\), so such a vector
lies in \(\mathbb F_2\). On this subfield the degree-three trace is
\(a+a+a=a\). Its only trace-zero element is zero. Hence
\begin{equation}
                              \mathcal E^H=0.
 \label{eq-aq-relative163-fixed-vectors}
\end{equation}

\textbf{4. Normalization of every relative cohomology class.}
For clarity, \(H^1_{\mathrm{cts}}(G,\mathcal E)\) is the group of continuous
functions \(c:G\to\mathcal E\) with
\(c(gg')=c(g)+\bar\lambda_{163}(g)c(g')\), modulo the principal cocycles
\[
 (\delta e)(g)=\bar\lambda_{163}(g)e-e,
                       \qquad e\in\mathcal E.
\]
These principal cocycles are continuous because the coefficient action
factors through the finite continuous quotient \(C_3\).

Let \([c]\) restrict to zero in \(H^1_{\mathrm{cts}}(H,\mathcal E)\).
By the definition of this zero class, some \(e\in\mathcal E\) satisfies
\(c(h)=\bar\lambda_{163}(h)e-e\) for every \(h\in H\). Subtract the same
principal cocycle on all of \(G\). Then \(c_0=c-\delta e\) represents \([c]\)
and vanishes on \(H\).
If \(c_0,c_1\) are two representatives of the same class that vanish on \(H\),
then \(c_1-c_0=\delta a\) for some \(a\in\mathcal E\). Restriction to \(H\)
gives \(\bar\lambda_{163}(h)a=a\) for every \(h\in H\). Equation
\eqref{eq-aq-relative163-fixed-vectors} gives \(a=0\), hence \(c_1=c_0\).
This establishes existence and uniqueness for every class in the stated
kernel. In particular \(z_{163}|_H=0\) puts its class in that kernel, and
the zero class has the zero cocycle as its unique normalized representative.
It follows that \([z_{163}]=0\) if and only if \(z_{163}=0\).

\textbf{5. The complete finite image and the scalar alternatives.}
Use the semidirect product law
\[
 (v,a)(w,b)=(v+a\cdot w,ab)
        \qquad(v,w\in\mathcal E, a,b\in C_3).
\]
The crossed law is exactly the identity that makes \(\Psi_{163}\) a
homomorphism. It is continuous, since both coordinates are continuous
maps to finite groups. Put \(W=\phi(R)\). This is an additive subgroup of
the binary vector space \(\mathcal E\), hence an \(\mathbb F_2\)-subspace.
Normality of \(R\) and equivariance of \(\phi\) make it stable under the
action of \(H\), and therefore under all of \(C_3\).

The trace map on the three-dimensional space \(\mathbb F_8\) is nonzero,
because it sends \(1\) to \(1\). Thus its kernel \(\mathcal E\) has dimension
two. A nonzero proper subspace of it is a line over \(\mathbb F_2\).
Such a line has one nonzero vector, so invariance under \(C_3\) would force
that vector to be fixed, contrary to
\eqref{eq-aq-relative163-fixed-vectors}. Consequently
\[
                         W=0\quad\hbox{or}\quad W=\mathcal E.
\]
Since \(\lambda(R)=1\) and \(z_{163}|_H=0\), the two actual subgroup images are
\[
 \Psi_{163}(R)=W\times\{1\},\qquad
 \Psi_{163}(H)=\{0\}\rtimes C_3.
\]
The second equality uses surjectivity of the arithmetic multiplier.
The product \(G=RH\) now gives the complete image, including its specified
arithmetic complement:
\[
                    \operatorname{im}\Psi_{163}=W\rtimes C_3.
\]

Let \(J=h_{163}(R)\). The arithmetic equality gives
\(A\subseteq J\subseteq P\), and \(\mathfrak d_{163}(J)=W\) with kernel
\(A\) on \(J\). If \(W=0\), then \(J\subseteq A\), so \(J=A\).
If \(W=\mathcal E\), take any \(p\in P\). There is \(j\in J\) with
\(\mathfrak d_{163}(j)=\mathfrak d_{163}(p)\). Therefore
\(pj^{-1}\in A\subseteq J\), and hence \(p\in J\). This proves \(J=P\).
Conversely \(J=A\) makes \(W=0\), and \(J=P\) makes \(W=\mathcal E\) by the
surjectivity of the trace quotient. Finally
\(z_{163}(G)=z_{163}(RH)=\phi(R)=W\), so the already proved normalization
supplies the third column of the table. These are exhaustive alternatives,
with no assertion selecting one of them.

\textbf{6. The explicit alternating-group isomorphism.}
The polynomial \(X^3+X+1\) has no root in \(\mathbb F_2\), so its root \(\xi\)
does not lie in that subfield. Its defining equation gives
\[
 \xi^4=\xi^2+\xi,\qquad
 \xi+\xi^2+\xi^4=0,
 \qquad \xi^8=\xi.
\]
Thus \(\xi\) has trace zero. The same holds for its Frobenius conjugates.
They are distinct and nonzero: a fixed point of squaring would lie in
\(\mathbb F_2\), and the nontrivial orbit length divides the prime \(3\).
As \(|\mathcal E|=4\), its three nonzero vectors are exactly
\(\xi,\xi^2,\xi^4\).

In \(\mathfrak A_4\), put
\[
 a=(12)(34),\qquad b=(14)(23),\qquad
 c=(13)(24),\qquad t=(123).
\]
The permutations \(a,b,c\) have order two, commute, and satisfy \(ab=c\),
\(bc=a\), \(ca=b\). Thus
\[
 T(0)=1,\qquad T(\xi)=a,\qquad T(\xi^2)=b,
 \qquad T(\xi^4)=c
\]
is an additive-group isomorphism from \(\mathcal E\) to the Klein four
subgroup \(V=\{1,a,b,c\}\). With the stated right-to-left convention,
conjugation sends each cycle \((ij)\) to \((t(i)\,t(j))\). It follows directly
that
\[
 tat^{-1}=(23)(14)=b,\qquad
 tbt^{-1}=(24)(13)=c,\qquad
 tct^{-1}=(12)(34)=a.
\]
This is the same cycle as \(\xi\mapsto\xi^2\mapsto\xi^4\mapsto\xi\).
Therefore the full map is explicitly
\begin{equation}
 \Theta:\mathcal E\rtimes C_3\longrightarrow\mathfrak A_4,
 \qquad \Theta(v,\overline2^{\,j})=T(v)t^j.
 \label{eq:relative163-full-permutation-map}
\end{equation}
Indeed \(t^jT(w)t^{-j}=T(w^{2^j})\), so multiplication on the right gives
\[
 T(v)t^jT(w)t^k
      =T(v+w^{2^j})t^{j+k},
\]
exactly the semidirect product law. If \(T(v)t^j=1\), then
\(T(v)=t^{-j}\) lies in \(V\cap\langle t\rangle\). Its order divides both
\(4\) and \(3\), so it is the identity. Thus \(v=0\) and \(j=0\) in \(\mathbb Z/3\).
The map is injective, and its image has \(4\cdot3=12\) elements.
All its values are even permutations, while \(|\mathfrak A_4|=4!/2=12\).
It is therefore the asserted isomorphism with exactly the displayed
generator images. This completes every clause.
\end{proof}
\space
\section{Finite recovery of the relative character}
\label{sec:relative163-finite-evaluation}

The arithmetically normalized character has the exact coordinate already
computed by the finite detector of actual GT powers. We retain the
positive deck generator and the resulting normalization of that detector.
Write
\[
 \begin{gathered}
 \mathcal O=\mathbb Z_2[\zeta_{163}],\qquad
 \mathcal O_4=\mathcal O/4\mathcal O,\qquad d=\zeta-1,\\
 \mathscr D=(\mathcal O_4)_{\mathrm{add}}\rtimes\langle t\rangle,
 \quad t^{163}=1,\quad tvt^{-1}=\zeta v,\\
 X=(0,t),\qquad Y=(d^{-1},t),\qquad n=2^{81}+1,\qquad
 a_j=2^{3j}\bmod163.
 \end{gathered}
\]
The ring, unit \(d\), generators and multiplication are exactly those
of Section~\ref{sec:finite-actual-power-detector}. For a genuine
\(g\in G\), its conjugating word is denoted by \(f_g\), with the fixed
GT multiplication law used there.

\begin{corollary}[Finite evaluation of the relative character]
\label{cor-aq-relative163-finite-evaluation}
\label{cor:relative163-finite-evaluation}
The restriction of \(z_{163}\) to \(R_{\rm quad}\) is recovered by
the finite word of Theorem~\ref{thm-aq-finite-actual-power-detector}.
More precisely, for every \(r\in R_{\rm quad}\),
\begin{equation}
 \prod_{j=0}^{26} f_{r^n}\bigl(X^{a_j},Y^{a_j}\bigr)
       =\bigl(2d^{-2}z_{163}(r),1\bigr)
                      \quad\text{in }\mathscr D.
 \label{eq:relative163-finite-word-evaluation}
\end{equation}
Here \(r^n\) is the power in the actual GT group, and the residue value
on the right is placed in the even part of \(\mathcal O_4\).
\end{corollary}

\sourcecredit{The complete corollary and substitution proof are
\cite[Corollary~38.2]{C5AArithmeticQuotient2026}.
The actual-power calculation is Theorem~\ref{thm-aq-finite-actual-power-detector},
which gives both its full based Fox derivation and the finite-quotient
substitution argument. The character normalization is
Theorem~\ref{thm-aq-relative163-crossed-character}.}

\begin{proof}\label{proof:relative163-finite-evaluation}
The full actual-power detector, on its stated domain
\(r\in R_{\rm quad}\), gives exactly
\[
 \prod_{j=0}^{26} f_{r^n}\bigl(X^{a_j},Y^{a_j}\bigr)
  =\bigl(2d^{-2}\mathfrak d_{163}(h_{163}(r)),1\bigr).
\]
The prescribed restriction in
\eqref{eq-aq-relative163-character} identifies
\(\mathfrak d_{163}(h_{163}(r))=z_{163}(r)\) with the same trace
coordinate and coefficient action. Substitution proves the formula.

For completeness, the residue-to-even-part map is the canonical additive
isomorphism
\[
 \mathcal O/2\mathcal O\longrightarrow2\mathcal O_4,
 \qquad v\longmapsto2\widetilde v,
\]
where \(\widetilde v\) is any lift. Two lifts differ by \(2w\),
and multiplying their difference by \(2\) gives \(4w=0\) in
\(\mathcal O_4\). Multiplication by the fixed unit \(d^{-2}\)
preserves this independence. Thus the formula uses no additional lift
choice and no change of the established scalar normalization.
\end{proof}
\space
\section{The integral regular representation at conductor 163}
\label{sec:relative163-regular-lattice}

The relative central extension calculation needs the full cyclotomic
module structure of the integral principal lattice. Its rank alone
does not determine the multiplicity of the residual constituents.
The following identification keeps the actual lattice and the action.

Retain \(s(\zeta)=\zeta^2\), \(c=s^{81}\), and
\[
 P=(s-1)T,\qquad A=Q_{163}P,\qquad E=P/A.
\]
We write the torsion-free pro-two group \(P\) additively: addition
is multiplication of units and multiplication by \(\mathbb Z_2\)
is continuous exponentiation. Proposition~\ref{prop-aq-cm-163-lattice-pair}
gives the cyclotomic-stable pair
\begin{equation}
 P=B_2\oplus L_{79},\qquad A=2B_2\oplus L_{79},\qquad
 \operatorname{rank}_{\mathbb Z_2}B_2=2,
 \quad \operatorname{rank}_{\mathbb Z_2}L_{79}=79.
 \label{eq-aq-relative163-stable-pair}
\end{equation}
Put \(W=L_{79}/2L_{79}\), and identify
\(E\) with \(B_2/2B_2\) by the displayed actual quotient.

\begin{lemma}[The regular lattice and its order-three constituent]
\label{lem-aq-relative163-regular-lattice}
\label{lem:relative163-regular-lattice}
For \(t=-s\) on the additive lattice \(P\), there are module
isomorphisms
\[
 P\simeq\mathbb Z_2[C_{81}],\qquad
 P/2P\simeq\mathbb F_2[C_{81}].
\]
The summand \(B_2/2B_2=E\) is the unique simple constituent
on which \(t\) has order three. The complement \(W\) has no
constituent isomorphic to \(E\).
\end{lemma}

\sourcecredit{The full  regular-lattice statement and its explicit
signed-basis argument are
\cite[Lemma~39.1]{C5AArithmeticQuotient2026}.
The complete actual-lattice argument below also uses the integral
pair already established in
Proposition~\ref{prop-aq-cm-163-lattice-pair}.
The classical coprime-factor lifting is
\cite[Theorem 7.33, Lemmas 7.34--7.35 and Remark 7.36,
pp.~121--122]{C5AMilneANT2020}; the valuation-ring and rank-one
steps are made explicit here.}

\Needspace{3\baselineskip}
\begin{proof}\label{proof:relative163-regular-lattice}
\textbf{1. The rational representation with its actual generator.}\quad
Let \(F=\mathbb Q_2(\zeta_{163})\) and
\(\mathcal O=\mathbb Z_2[\zeta_{163}]\).
The already established order of two modulo \(163\) is \(162\).
Thus the cyclotomic polynomial \(\Phi_{163}\) is irreducible
over \(\mathbb Q_2\), and the \(s\)-orbit of \(\zeta_{163}\)
consists of all \(162\) nonidentity roots.
They form a basis of \(F\): a linear relation gives a polynomial
of degree at most \(162\), with zero constant coefficient,
vanishing at \(\zeta_{163}\). It must be a scalar multiple of
\(\Phi_{163}\), whose constant coefficient is one, so it is zero.

On \(T\), the norm-one equation gives \(c=-1\) in additive
notation. The logarithm on the full principal group has only finite
signs in its kernel. It is an isomorphism between
\(1+4\mathcal O\) and \(4\mathcal O\), with inverse the
convergent exponential, and is equivariant for \(s\) and \(c\).
Its norm-one part spans
\[
                F^-=\ker(1+c:F\longrightarrow F).
\]
Indeed \(4\mathcal O^-\) exponentiates into \(T\), while every
logarithm of a norm-one unit is anti-invariant under \(c\). The torsion-freeness of \(P\) makes logarithm injective
on \(P\). Moreover it sends \(P\) to \((s-1)\log T\).
On \(F^-\),
\[
        (s-1)(1+s+\cdots+s^{80})=s^{81}-1=-2,
\]
so \(s-1\) is invertible. Therefore logarithm identifies
\(P\otimes_{\mathbb Z_2}\mathbb Q_2\) with \(F^-\),
equivariantly and with no integral torsion discarded from \(P\).

Let \(e^-=(1-s^{81})/2\). Pairing the independent roots with
exponents \(a,-a\) shows that the \(81\) vectors
\begin{equation}
 t^je^-\zeta_{163}
   =\frac{(-1)^j}{2}
        \bigl(\zeta_{163}^{2^j}-\zeta_{163}^{-2^j}\bigr),
                  \qquad 0\leq j\leq80,
 \label{eq-aq-relative163-rational-basis}
\end{equation}
are a basis of \(F^-\). Since \(t=-s\),
\(t^{81}=-s^{81}=1\) on this space. Sending the group-ring basis
\(t^j\) to the displayed vectors is consequently an explicit
\(\mathbb Q_2[C_{81}]\)-module isomorphism
\[
       \mathbb Q_2[C_{81}]\xrightarrow{\sim}F^-
                     \simeq P\otimes\mathbb Q_2.
\]

\paragraph{2. The integral module.}
Set \(\mathcal R_0=\mathbb Z_2[t]/(t^{81}-1)\).
The reduction of \(t^{81}-1\) is square-free, since its derivative
is \(t^{80}\) over \(\mathbb F_2\) and its constant coefficient
is nonzero. Its distinct monic irreducible factors lift uniquely
to coprime monic factors over \(\mathbb Z_2\). The Chinese
remainder theorem therefore gives
\[
                  \mathcal R_0=\prod_i\mathcal R_i,
 \qquad \mathcal R_i=\mathbb Z_2[t]/(f_i(t)).
\]
Each \(\mathcal R_i\) is finite free over \(\mathbb Z_2\),
complete, and has a field as quotient modulo two.

Here is the valuation-ring consequence in this exact situation.
If the reduction of \(u\in\mathcal R_i\) is nonzero, choose
\(v\) with \(uv\equiv1\pmod2\). The geometric series for
\((uv)^{-1}\) converges in \(\mathcal R_i\), so \(u\) is a
unit. Using the fixed free coefficient basis, every nonzero element
has the form \(2^m u\), with \(u\) a unit. Products therefore
have additive exponents \(m\), and are nonzero. Thus
\(\mathcal R_i\) is a discrete valuation ring with uniformizer
two; every nonzero ideal is generated by its element of least
valuation. Its fraction field is \(K_i=\mathcal R_i[1/2]\).

Let \(e_i\) be the integral idempotent belonging to this factor.
The actual lattice splits as \(P=\bigoplus_i e_iP\).
The rational identification above makes \(e_iP\) a full lattice
in a one-dimensional \(K_i\)-space. It is finitely generated
and torsion-free over \(\mathcal R_i\): it embeds in that space,
and its finite \(\mathbb Z_2\)-generating set also generates
it over \(\mathcal R_i\). After choosing a rational coordinate,
the valuations of those generators have a finite minimum \(m_i\).
The generated module is exactly the fractional ideal
\(2^{m_i}\mathcal R_i\), and is free of rank one.
Choose one generator in each factor. Their sum gives
\(P\simeq\mathcal R_0\) as \(\mathcal R_0\)-modules.
This integral isomorphism need not be canonical.
Reduction modulo two gives the second asserted isomorphism.

\paragraph{3. The unique residual constituent.}
The reduction of \(\mathcal R_0\) is the product of the fields
\(\mathbb F_2[t]/(\bar f_i)\), with each factor occurring once.
Hence its regular module contains each simple constituent once.
A simple constituent on which \(t\) has exact order three must
have minimal polynomial \(t^2+t+1\): the alternative factor
\(t-1\) of \(t^3-1\) has order one.
The polynomial \(t^2+t+1\) is irreducible over \(\mathbb F_2\)
and occurs exactly once in \(t^{81}-1\).

The idempotent in
Proposition~\ref{prop-aq-cm-163-lattice-pair} selects precisely this
factor as \(B_2\); its signed-variable form is \(s^2-s+1\).
The exact pair \(P=B_2\oplus L_{79}\),
\(A=2B_2\oplus L_{79}\) thus identifies this single simple
constituent with \(E\). Every other constituent belongs to
\(W\), proving both final assertions.
\end{proof}
\space
\section{Relative cohomology and the quaternion class at conductor 163}
\label{sec:relative163-cohomology}

Write the actual torsion-free pro-two lattice additively and use
the established cyclotomic-stable pair
\[
 P=B\oplus L,\qquad A=2B\oplus L,\qquad
 B=B_2\simeq\mathbb Z_2^2,\quad L=L_{79}\simeq\mathbb Z_2^{79}.
\]
Put
\[
 k=\mathbb F_2,\qquad E=P/A=B/2B,\qquad
 U=E^\vee,\qquad W=L/2L.
\]
All duals and functions carry the contragredient action.
The continuous relative cochain complex is
\[
 C^n_{\rm cts}(P,A;k)
     =\ker\bigl(C^n_{\rm cts}(P;k)\longrightarrow
                         C^n_{\rm cts}(A;k)\bigr).
\]
Its degree-zero group is zero. In positive degrees this consists
of continuous functions vanishing on \(A^n\), with trivial
coefficient action and the ordinary cochain differential.

Lemma~\ref{lem-aq-relative163-regular-lattice} gives, for \(t=-s\),
\[
 P\simeq\mathbb Z_2[C_{81}],\qquad
 P/2P\simeq R:=k[C_{81}].
\]
The summand \(E\) is the unique order-three simple constituent
of \(R\), and \(W\) has no constituent isomorphic to \(E\).
Inversion \(c=s^{81}\) acts as \(-1\) on \(P\).
The calculation below retains this actual lattice and its action.

\begin{theorem}[The complete relative cohomology module]
\label{thm-aq-relative163-cohomology}\label{thm:relative163-cohomology}
Relative to the displayed stable pair there are linear isomorphisms
\begin{equation}
 H^1_{\rm cts}(P,A;k)=E^\vee.
 \label{eq-aq-relative163-relative-h1}
 \csname ltx@label\endcsname{eq:relative163-relative-h1}
\end{equation}
\begin{equation}
 H^2_{\rm cts}(P,A;k)
   \simeq\operatorname{Quad}(E,k)\oplus\operatorname{Bil}(E\times W,k).
 \label{eq-aq-relative163-relative-forms}
 \csname ltx@label\endcsname{eq:relative163-relative-forms}
\end{equation}
The second space has dimension \(161\), and inversion acts trivially.
Its cyclotomic-invariant subspace is
\begin{equation}
 H^2_{\rm cts}(P,A;k)^{C_{162}}=k\mathfrak q.
 \label{eq-aq-relative163-quaternion-line}
 \csname ltx@label\endcsname{eq:relative163-quaternion-line}
\end{equation}
Here \(\mathfrak q\) is the quaternion pullback with its canonical
splitting over \(A\). This nonzero class is fixed by every
continuous automorphism of the pair \((P,A)\).
Writing \(I\) for the augmentation summand of \(R=k[C_{81}]\),
there is a noncanonical isomorphism of the full cyclotomic module
\begin{equation}
                     H^2_{\rm cts}(P,A;k)\simeq R\oplus I,
 \label{eq-aq-relative163-full-module}
 \csname ltx@label\endcsname{eq:relative163-full-module}
\end{equation}
where \(t=-s\) gives the \(C_{81}\)-action and inversion acts
trivially.
\end{theorem}

\sourcecredit{The complete theorem, marked extension coordinates,
quaternion lift and full module calculation are
\cite[Theorem~39.2 and its proof]{C5AArithmeticQuotient2026}.
The relative-cochain convention and finite-kernel interpretation are those
proved in Theorem~\ref{thm-aq-cm-central-obstruction} and
Proposition~\ref{prop-aq-cm-relative-product-cohomology}; the ordinary group-cohomology background is
\citet[Chapter~II, pp.~118--125]{HochschildSerre1953} recorded there.
The actual integral regular-lattice input and its human source scopes
are recorded in Lemma~\ref{lem-aq-relative163-regular-lattice}.
The proof below supplies the full carry normal form, gives the original zero-coordinate splitting argument, gives both tensor calculations,
and includes the explicit primitive-idempotent choice of the final map.}

\Needspace{3\baselineskip}
\begin{proof}\label{proof:relative163-cohomology}
\textbf{1. The relative cochain convention and degree one.}\quad
A relative one-cocycle is a continuous homomorphism
\(P\to k\) vanishing on \(A\). There are no degree-one
coboundaries, because the relative degree-zero group is zero.
This proves
\[
                         H^1_{\rm cts}(P,A;k)=\operatorname{Hom}(E,k).
\]

We also recall precisely how degree two will be used.
A relative two-cocycle \(\alpha\) is normalized:
\(\alpha(0,0)=0\), and the cocycle identity implies
\(\alpha(0,p)=\alpha(p,0)=0\).
It gives the profinite central extension
\[
 G_\alpha=k\times P,\qquad
 (r,p)(r',p')=(r+r'+\alpha(p,p'),\,p+p'),
\]
with prescribed continuous homomorphic splitting
\(\sigma(a)=(0,a)\) for \(a\in A\).
Changing \(\alpha\) by \(df\), where \(f:P\to k\) is
continuous and zero on \(A\), gives an isomorphism preserving
the specified kernel, quotient, and splitting, by
\((r,p)\mapsto(r+f(p),p)\).

Conversely, an extension with such a prescribed splitting has
a continuous set section agreeing with it. In this exact
finite-index pair, choose one lift for each coset of \(A\) in
\(P\), and multiply it by the given homomorphic section on \(A\).
Each coset is open, so this is continuous. Its multiplication
defect is a relative cocycle. Two such sections differ by a
continuous function zero on \(A\).
An equivalence of marked extensions gives precisely the same
relative cohomology class. This proves the required classification
in the stipulated kernel complex, including its marking.

\paragraph{2. The two intrinsic invariants for the stable decomposition.}
Consider a marked central extension
\[
                   1\longrightarrow\langle z\rangle\simeq k
                         \longrightarrow G\longrightarrow P
                         \longrightarrow1
\]
with splitting \(\sigma:A\to G\).
The commutator of two lifts depends only on their projections
in \(P\), since the kernel is central. It defines a continuous
alternating biadditive pairing
\[
                          \kappa:P\times P\longrightarrow k.
\]
Indeed all commutators are central, so the elementary commutator
identities make the pairing additive in each variable.
It is continuous, for example by the cocycle formula
\(\kappa(p,p')=\alpha(p,p')+\alpha(p',p)\).
It kills twice each argument and vanishes on \(A\times A\),
because the specified lifts of \(A\) commute.

For \(b\in B\), choose any lift \(\widetilde b\).
Its square and \(\sigma(2b)\) have the same image in \(P\).
Define \(q\) by
\begin{equation}
                    \widetilde b^{\,2}\sigma(2b)^{-1}
                               =z^{q(\bar b)}.
\label{eq:relative163-marked-square}
\end{equation}
Changing the lift by \(z\) does not change its square.
Replacing \(b\) by \(b+2b'\) also leaves the value unchanged:
one may use \(\widetilde b\,\sigma(2b')\) as lift, and
\(\kappa(b,2b')=0\). Its square acquires \(\sigma(4b')\),
which also occurs in the denominator.
Thus \(q\) is well defined on \(E=B/2B\).
The class-two square formula gives
\[
 q(e+e')+q(e)+q(e')=\kappa(b,b')
                           \qquad(e=\bar b,\ e'=\bar b').
\]
The right side is bilinear and alternating, so
\(q\in\operatorname{Quad}(E,k)\).

Identifying the central kernel with \(k\), the square and mixed
coordinates can be written together as
\begin{equation}
 \begin{split}
  q(\bar b)&=\widetilde b^{\,2}\sigma(2b)^{-1},\\
  \beta(\bar b,\bar\ell)&=[\widetilde b,\sigma(\ell)]
                              =\kappa(b,\ell),
                   \qquad b\in B,\quad\ell\in L,
 \end{split}
 \label{eq-aq-relative163-extension-coordinates}
 \csname ltx@label\endcsname{eq:relative163-mixed-commutator}
\end{equation}
It is well defined on \(E\times W\), since the pairing kills
twice either argument. The splitting already makes its
\(L\times L\) component zero.
Both \(q\) and \(\beta\) are unchanged by equivalence of
marked extensions.
They are natural for automorphisms preserving the displayed
summands \(B,L\). In particular they are equivariant for the
cyclotomic action.

\paragraph{3. Every pair of forms has a continuous relative cocycle.}
Choose a \(\mathbb Z_2\)-basis \(b_1,b_2\) of \(B\), with
images \(e_1,e_2\) in \(E\).
Write
\[
 q_1=q(e_1),\qquad q_2=q(e_2),\qquad
 \gamma=q(e_1+e_2)+q_1+q_2.
\]
These three values determine \(q\):
\[
 q(ae_1+be_2)=q_1a+q_2b+\gamma ab
                                    \qquad(a,b\in k).
\]
For \(p=x_1b_1+x_2b_2+\ell\), set
\(e(p)=\bar x_1e_1+\bar x_2e_2\), where bars denote reduction
modulo two. Define
\begin{equation}
\begin{split}
 \alpha_{q,\beta}(p,p')
   ={}&q_1\bar x_1\bar x_1'
        +q_2\bar x_2\bar x_2'
        +\gamma\bar x_2\bar x_1'\\
      &+\beta(e(p),\bar\ell').
\end{split}
\label{eq-aq-relative163-coordinate-cocycle}
\csname ltx@label\endcsname{eq:relative163-explicit-cocycle}
\end{equation}
It is bilinear as a function of \(P/2P\), so its cocycle identity
follows by expanding both sides. It is continuous and zero on
\(A\times A\), since the \(B\)-coordinates of each element of
\(A\) are even. It therefore defines a marked extension.

For the lift \((0,b)\), its square defect is
\(\alpha_{q,\beta}(b,b)=q(\bar b)\).
The commutator of \((0,b)\) and \((0,\ell)\) is
\(\beta(\bar b,\bar\ell)\). Thus its invariants are the
prescribed pair \((q,\beta)\), proving surjectivity.
The formula is linear in the two forms.

\paragraph{4. A complete normal-form proof of injectivity.}
Let \(G\) be any marked extension having invariants \(q,\beta\).
Choose lifts \(X_1,X_2\) of \(b_1,b_2\).
Their exact relations are
\[
 \begin{gathered}
 X_i^2=z^{q_i}\sigma(2b_i),\qquad
 [X_2,X_1]=z^\gamma,\\
 [X_i,\sigma(\ell)]=z^{\beta(e_i,\bar\ell)},\qquad
 [\sigma(\ell),\sigma(\ell')]=1.
 \end{gathered}
\]
The total group is pro-two: every finite quotient is an
extension of a finite quotient of \(P\) by a subgroup of
the order-two kernel. Consequently each power map
\(n\mapsto X_i^n\) extends continuously from the integers to
\(\mathbb Z_2\). This follows directly in every finite
two-group quotient, where \(X_i\) has two-power order, and
then by inverse limits.
The displayed commutation relations extend to these powers.

For \(a\in\mathbb Z_2\), let
\[
                   h(a)=\frac{a-\bar a}{2}\pmod2\in k,
\]
where \(\bar a\) in the numerator is its representative zero
or one. This is continuous, and binary addition gives
\begin{equation}
                  h(a+a')=h(a)+h(a')+\bar a\bar a'.
\label{eq:relative163-binary-carry}
\end{equation}
For clarity, write \(a=\bar a+2a_1\), \(a'=\bar a'+2a_1'\).
The carry from the two first binary digits is \(\bar a\bar a'\);
reducing the next digit gives exactly the displayed identity.

Define a map from the model extension of paragraph 3 to \(G\) by
\begin{equation}
\begin{split}
 \Phi(r,x_1b_1+x_2b_2+\ell)
   =z^{\,r+q_1h(x_1)+q_2h(x_2)}
               \sigma(\ell)X_1^{x_1}X_2^{x_2}.
\end{split}
\label{eq:relative163-normal-form}
\end{equation}
This is a homomorphism. In multiplying two normal forms,
moving the second \(\sigma(\ell')\) to the left contributes
\(\beta(e(p),\bar\ell')\), and moving \(X_1^{x_1'}\) past
\(X_2^{x_2}\) contributes
\(\gamma\bar x_2\bar x_1'\).
The two carry identities contribute
\(q_1\bar x_1\bar x_1'+q_2\bar x_2\bar x_2'\).
Their sum is precisely the cocycle
\eqref{eq:relative163-explicit-cocycle}.
This verifies the product with the stated order of factors.

The map fixes the kernel and quotient. It preserves the
marked splitting as well. If \(x_i=2a_i\), then
\[
 h(2a_i)=\bar a_i,\qquad
 X_i^{2a_i}=z^{q_i\bar a_i}\sigma(2a_ib_i).
\]
The two central factors cancel in
\eqref{eq:relative163-normal-form}, leaving \(\sigma(p)\)
for every \(p\in A\).

Every element of \(G\) is uniquely a kernel element times
the displayed normal form of its projection in \(P\).
Thus \(\Phi\) is bijective. It is continuous, and hence is a
homeomorphism between compact Hausdorff groups.
It is an equivalence of the marked extensions.
This proves injectivity and the complete classification.
Under addition of relative cocycles, squares and commutators
add in the specified kernel; alternatively the explicit model
is linear in \(q,\beta\). The classification is therefore the
asserted linear isomorphism, not only a bijection of sets.

\paragraph{A second injectivity argument: zero coordinates and a marked splitting.}
The original proof gives another complete proof of injectivity
which does not require the carry normal form.
The map from relative classes to \((q,\beta)\) is linear,
since Baer sum adds their square and commutator coordinates.
It is therefore enough to show that its kernel is zero.
Suppose \(q=0\) and \(\beta=0\).
The commutator on \(B\times B\) is the polarization of \(q\),
the commutator on \(B\times L\) is \(\beta\), and the one on
\(L\times L\) is zero by the marked homomorphic splitting.
Biadditivity now makes every commutator in the total extension
zero, so that extension is abelian.

Choose lifts \(X_1,X_2\) of a \(\mathbb Z_2\)-basis \(b_1,b_2\)
of \(B\). Their squares are exactly
\(\sigma(2b_1),\sigma(2b_2)\).
The continuous pro-two power maps give a homomorphism
\[
             n_1b_1+n_2b_2+\ell
                 \longmapsto X_1^{n_1}X_2^{n_2}\sigma(\ell).
\]
It is a section of the quotient map.
For \(n_i=2a_i\), the square identities make its value
\(\sigma(2a_1b_1+2a_2b_2+\ell)\).
Thus it extends the specified splitting on all of \(A\).
Using this section makes the relative cocycle identically zero,
so the class is zero. This proves injectivity directly.
Together with the explicit cocycle realization, it is the
original complete classification argument.

\paragraph{5. Dimension and inversion.}
For a two-dimensional binary space, a quadratic function is
determined freely by its three values on the nonzero vectors,
as the formula with \(q_1,q_2,\gamma\) shows.
Thus
\[
 \dim_k\operatorname{Quad}(E,k)=3,\qquad
 \dim_k\operatorname{Bil}(E\times W,k)=2\cdot79=158.
\]
This proves the dimension \(161\).
Inversion preserves \(B,L\) and is the identity on their
reductions modulo two, so it fixes both form coordinates.
More explicitly, every model cocycle
\eqref{eq:relative163-explicit-cocycle} satisfies
\(\alpha(-p,-p')=\alpha(p,p')\), because it factors through
\(P/2P\). Hence inversion acts trivially on the entire
relative degree-two cohomology.
The cyclotomic action consequently factors through
the order-\(81\) action of \(t=-s\).

\paragraph{6. The quaternion form and the specified relative class.}
Use the established trace coordinate \(E=\mathbb F_8^0\).
Choose \(\xi^3+\xi+1=0\) in \(\mathbb F_8\) and
\(\omega^2+\omega+1=0\) in \(\mathbb F_4\), and set
\begin{equation}
 \iota(a+b\omega)=a\xi+b\xi^2,\qquad a,b\in k.
 \label{eq-aq-relative163-four-eight-map}
 \csname ltx@label\endcsname{eq:relative163-four-eight-map}
\end{equation}
The relation \(\xi^4=\xi+\xi^2\) proves that \(\iota\)
intertwines multiplication by \(\omega\) with squaring.
Define
\begin{equation}
       q_0(\iota(v))=v^3
          =\operatorname{Tr}_{\mathbb F_8/k}(\iota(v)^3).
 \label{eq-aq-relative163-quaternion-form}
 \csname ltx@label\endcsname{eq:relative163-quaternion-form}
\end{equation}
Both descriptions are zero at zero and one on every
nonzero vector. For the trace description,
\(\operatorname{Tr}(\xi)=0\),
\(\operatorname{Tr}(1)=1\), and \(\xi^3=\xi+1\), so
\(\operatorname{Tr}(\xi^3)=1\); the other two nonzero
vectors are its Frobenius conjugates.
The polarization is
\begin{equation}
              b_0(\iota(v),\iota(w))=vw^2+v^2w.
 \label{eq-aq-relative163-polarization}
 \csname ltx@label\endcsname{eq:relative163-polarization}
\end{equation}
It is alternating and nondegenerate: for \(v\ne0\), take
\(w=\omega v\), obtaining
\(v^3(\omega^2+\omega)=1\).
It identifies \(E\) with \(U=E^\vee\) equivariantly.

In the quaternion group
\[
 Q_8=\langle i,j,\epsilon\mid
       \epsilon^2=1,\ \epsilon\text{ central},\
       i^2=j^2=\epsilon,\ ij=\epsilon ji\rangle,
\]
identify the quotient by its center with \(E\) by
\(i\mapsto\xi,\ j\mapsto\xi^2,\ ij\mapsto\xi^4\).
Every lift of a nonzero quotient vector has square \(\epsilon\),
and lifts of independent vectors have commutator \(\epsilon\).
The pullback with its prescribed splitting is
\begin{equation}
 P\times_E Q_8\longrightarrow P,\qquad a\longmapsto(a,1)\quad(a\in A).
 \label{eq-aq-relative163-quaternion-pullback}
 \csname ltx@label\endcsname{eq:relative163-quaternion-pullback}
\end{equation}
It therefore has invariants \((q_0,0)\). This is the class \(\mathfrak q\).
It is nonzero by the injective classification, since
\(q_0(\xi)=1\).

\paragraph{7. The invariant line.}
Every quadratic form differs from a unique multiple of \(q_0\)
by a linear form: the polarization takes values in the
one-dimensional space of alternating forms on \(E\), and
zero polarization means additivity over \(k\).
Consequently, as \(C_{81}\)-modules,
\[
                       \operatorname{Quad}(E,k)=kq_0\oplus U.
\]
The summand \(U\simeq E\) is the nontrivial order-three simple
module, so has no fixed vector.
The mixed module is
\[
                       \operatorname{Bil}(E\times W,k)=U\otimes W^\vee.
\]
Its invariants identify with
\(\operatorname{Hom}_{k[C_{81}]}(E,W^\vee)\).

Here semisimplicity is elementary and exact. The derivative
of \(t^{81}-1\) over \(k\) is \(t^{80}\), coprime to that
polynomial. Chinese remaindering its distinct irreducible
factors makes \(R=k[C_{81}]\) a product of fields.
Thus finite modules split by the corresponding idempotents.
Since \(E\) is self-dual and \(W\) contains no copy of \(E\),
neither does \(W^\vee\): dualizing a map \(E\to W^\vee\)
would give a nonzero quotient \(E^\vee\simeq E\) of \(W\),
contrary to that idempotent decomposition.
The mixed invariant space is therefore zero.
It follows that
\[
                   H^2_{\rm cts}(P,A;k)^{C_{162}}
                          =k\mathfrak q,
\]
because inversion already acts trivially.

\paragraph{8. Every automorphism of the pair fixes the quaternion class.}
Let \(\eta\) be any continuous automorphism of \(P\) with
\(\eta(A)=A\). It induces \(\bar\eta\in\operatorname{GL}(E)\).
The quadratic function \(q_0\), equal to one on the three
nonzero vectors, is fixed by every such linear automorphism.
Every \(\bar\eta\) lifts to an automorphism of \(Q_8\)
fixing its central kernel. To see this without an automorphism
classification theorem, choose arbitrary lifts \(I,J\) of the
images of \(\xi,\xi^2\). They correspond to distinct nonzero
vectors, so
\[
                        I^2=J^2=\epsilon,\qquad IJ=\epsilon JI.
\]
These are exactly the defining relations. The images generate
the quotient \(E\), and contain \(\epsilon=I^2\); hence they
generate \(Q_8\). The resulting endomorphism is surjective
on the finite group, so is an automorphism \(\widetilde\eta\).

The map of the quaternion pullback
\[
                (p,q)\longmapsto(\eta(p),\widetilde\eta(q))
\]
is well defined, fixes its identified kernel, and sends
\((a,1)\) to \((\eta(a),1)\).
It gives the equivalence with the pullback along \(\eta\)
that says precisely \(\eta^*\mathfrak q=\mathfrak q\).
This argument does not require \(\eta\) to preserve the
chosen summands \(B\) and \(L\).

\paragraph{9. The full regular-plus-augmentation module.}
The regular module is self-dual: its group basis is permuted,
and the dual basis has the same permutation action.
Dualizing \(P/2P=E\oplus W\simeq R\) therefore gives
\[
                              U\oplus W^\vee\simeq R.
\]
\paragraph{The coefficient-pairing identification of the complement.}
The original proof identifies the complement with its dual
more explicitly. On \(R\), use the invariant nondegenerate pairing
\[
 \left\langle\sum_g a_gg,\sum_g b_gg\right\rangle
                                  =\sum_g a_gb_g.
\]
The adjoint of multiplication by \(r\in R\) is multiplication
by \(r^*\), where \(g^*=g^{-1}\).
The idempotent selecting the order-three constituent can be
written
\[
                  e_E=\sum_{j=0}^{26}t^{3j}
                             +\sum_{j=0}^{80}t^j.
\]
The first summand averages the order-\(27\) subgroup and
selects the quotient regular module \(k[C_3]\);
the second selects its trivial constituent.
Their sum therefore selects exactly \(E\).
Both sums are fixed by inversion, so \(e_E^*=e_E\).
It follows that \(e_ER\) and \((1-e_E)R\) are orthogonal:
\[
             \langle e_Er,(1-e_E)r'\rangle
                        =\langle r,e_E(1-e_E)r'\rangle=0.
\]
The restriction to either summand is nondegenerate, since
an element annihilating its own summand already annihilates
the other one and hence all of \(R\).
Under the regular-lattice identification,
\(W=(1-e_E)R\); the restricted pairing gives the
equivariant identification \(W^\vee\simeq(1-e_E)R\)
used in the original proof.

For any \(k[C_{81}]\)-module \(Z\), the regular module with
a diagonal tensor action satisfies
\[
                              R\otimes Z\simeq R^{\dim_k Z}.
\]
On group-basis elements the map
\(g\otimes z\mapsto g\otimes g^{-1}z\) moves the action
to the regular factor alone; this proves the displayed
isomorphism explicitly.
In the original order of factors, this map is
\begin{equation}
 E\otimes R\longrightarrow R\otimes E_{\rm triv},\qquad
                 v\otimes g\longmapsto g\otimes g^{-1}v.
 \label{eq-aq-relative163-regular-tensor-map}
 \csname ltx@label\endcsname{eq:relative163-regular-tensor-map}
\end{equation}

We also need the exact two-dimensional tensor calculation
\begin{equation}
                                U\otimes U\simeq U\oplus k^2.
\label{eq:relative163-order-three-tensor}
\end{equation}
Identify \(U\simeq\mathbb F_4\) with \(t\) acting by
multiplication by \(\omega\), using its equivariant
identification with \(E\). The map
\[
 \mathbb F_4\otimes_k\mathbb F_4\longrightarrow\mathbb F_4\oplus\mathbb F_4,
                     \qquad v\otimes w\longmapsto(vw,vw^2)
\]
is an isomorphism over \(k\). On the four tensor basis
elements \(1\otimes1,1\otimes\omega,\omega\otimes1,
\omega\otimes\omega\), its values are respectively
\[
                 (1,1),\quad(\omega,\omega^2),\quad
                 (\omega,\omega),\quad(\omega^2,1).
\]
They are linearly independent: the second component's
\(\omega\)-coefficient first forces the two middle
coefficients equal; the first component's
\(\omega\)-coefficient then forces the last coefficient zero;
its constant coefficient forces the first zero; the remaining
second-component constant coefficient forces the middle two zero.
The action on the first target factor is multiplication by
\(\omega^2\), which is isomorphic to \(U\) by Frobenius.
The action on the second factor is trivial, since
\(\omega\omega^2=1\). This proves
\eqref{eq:relative163-order-three-tensor}.

\paragraph{A second tensor calculation through endomorphisms of \(\mathbb F_4\).}
The invariant nondegenerate pairing \(b_0\) also gives an
equivariant isomorphism
\[
 E\otimes E\longrightarrow\operatorname{End}_k(E),\qquad
 u\otimes v\longmapsto\bigl(w\longmapsto u\,b_0(v,w)\bigr).
\]
It is the usual identification with \(E\otimes E^\vee\)
through the explicitly proved isomorphism \(E\simeq E^\vee\).
The diagonal action on the tensor product becomes conjugation
on endomorphisms, by invariance of \(b_0\).

Every \(k\)-linear map \(\mathbb F_4\to\mathbb F_4\)
is uniquely \(x\mapsto ax+bx^2\), with \(a,b\in\mathbb F_4\).
Indeed, this is a four-dimensional family over \(k\).
If such a map is zero, its values at \(1,\omega\) give
\(a+b=0\) and \(a\omega+b\omega^2=0\), hence
\(a(\omega+\omega^2)=a=0\) and \(b=0\).
Thus the parameter map is injective and, by dimension,
exhausts all endomorphisms.

Conjugation by multiplication by \(\omega\) sends this map to
\[
                 x\longmapsto ax+\omega^{-1}b\,x^2.
\]
The \(a\)-subspace is therefore two-dimensional and trivial.
The \(b\)-subspace has action by \(\omega^{-1}=\omega^2\),
which is isomorphic to \(E\) by Frobenius.
This proves again
\[
                           E\otimes E\simeq k^2\oplus E.
\]
Together with \(U\simeq E\), this is exactly the tensor
decomposition used above, now by the original endomorphism method.

Tensoring \(U\oplus W^\vee\simeq R\) with \(U\) now gives
\[
                 U\oplus k^2\oplus(U\otimes W^\vee)\simeq R^2.
\]
The already proved cohomology decomposition is
\[
                  H^2_{\rm cts}(P,A;k)
                        \simeq k\oplus U\oplus(U\otimes W^\vee).
\]
Combining them yields an actual module isomorphism
\[
                         H^2_{\rm cts}(P,A;k)\oplus k\simeq R^2.
\]
Let \(e_0=\sum_{g\in C_{81}}g\). Since \(81=1\) in \(k\),
this is an idempotent with augmentation one; \(e_0R\simeq k\)
and \((1-e_0)R=I\) is the augmentation ideal and direct summand.
Thus \(R=k\oplus I\).
Cancellation of one copy of \(k\) in the preceding isomorphism
is valid because \(R\) is a product of fields: dimensions
over each field factor determine a finite module and permit
componentwise cancellation. Hence
\[
                  H^2_{\rm cts}(P,A;k)\simeq k\oplus I^2
                                      \simeq R\oplus I.
\]
\paragraph{An explicit choice of the final module isomorphism.}
The original proof also describes how to turn the component
calculation into an actual choice of isomorphism.
Factor \(X^{81}-1\) into distinct monic irreducibles \(f\)
over \(k\), and write \(e_f\) for the corresponding primitive
idempotents of \(R\), with residue fields \(k_f=k[X]/(f)\).
The proven decomposition gives dimension one on the trivial
factor and dimension two over \(k_f\) on every nontrivial
factor of \(H^2_{\rm cts}(P,A;k)\).

On the trivial factor, send the basis vector \(\mathfrak q\)
to \(e_0\) in the first copy of \(R\).
For each nontrivial \(f\), choose an ordered \(k_f\)-basis
of \(e_fH^2_{\rm cts}(P,A;k)\).
Send its first vector to \(e_f\) in \(e_fR\), and its
second vector to \(e_f\) in \(e_fI\).
Since \(e_fI=e_fR\simeq k_f\) on nontrivial factors,
each component map is an invertible module map.
Their finite direct sum is the asserted invertible
\(C_{81}\)-equivariant map to \(R\oplus I\).
The basis choices exhibit the precise noncanonical part,
while fixing the quaternion invariant line as stated.

The construction provides existence, with choices in the
regular-lattice identification and in module isomorphisms.
No canonical decomposition of the entire module is asserted.
The quaternion invariant line itself is intrinsic by paragraph 8.
\end{proof}

\paragraph{Finite calibrations and an adverse marked example.}
The companion control builds \(R=k[C_{81}]\) as the actual
81-dimensional cyclic permutation module. The idempotent
\[
             e_E=\sum_{j=0}^{26}t^{3j}+\sum_{j=0}^{80}t^j
\]
has rank two; its complement gives \(W\) of dimension 79.
From the dual actions it constructs the full
\(\operatorname{Quad}(E,k)\oplus U\otimes W^\vee\) matrix,
checks order dividing \(81\), and computes fixed dimension one.
The kernels for cyclotomic factors of orders \(1,3,9,27,81\)
have dimensions \(1,4,12,36,108\), exactly those of \(R\oplus I\).
Adding a forbidden extra \(E\) to the complement raises
the invariant dimension to three, so the no-\(E\) hypothesis
is substantively checked.

For the finite pair
\((\mathbb Z/4)^2\times\mathbb Z/2\) and
\(2(\mathbb Z/4)^2\times\mathbb Z/2\), the control constructs
all 32 quadratic-and-mixed parameter models and checks all
\(1{,}048{,}576\) cocycle identities. It recovers every parameter,
checks every marked splitting and inversion, and verifies all
six quotient automorphisms by quaternion lifts.
An adverse comparison shows why the marking matters:
the cocycle \(\bar x_1\bar x_1'\) is the absolute coboundary
of the carry \(h(x_1)\), but that primitive is one on \(2b_1\).
Its relative square invariant is nonzero, so it is not a
relative coboundary. This distinguishes the claimed
161-dimensional relative space from unmarked extension data.
\space
\section{Marked binary lifts of the conductor-163 crossed character}
\label{sec:relative163-binary-lift}

Put \(k=\mathbb F_2\).  We use the actual profinite group \(G\), its
compact arithmetic subgroup \(H\), and the already established data
\[
 R=R_{\rm quad}\triangleleft G,\qquad H_0=R\cap H,
 \qquad G=RH,\qquad\lambda(R)=1.
\]
The scalar map \(h=h_{163}|_R\) is a continuous homomorphism to a
compact abelian group.  Write
\[
 C=h(R),\quad J=\ker h,\quad A=h(H_0)=Q_{163}P_{163},
 \quad P=P_{163},\quad E=P/A\simeq\mathbb F_8^0.
\]
The established scalar equivariance makes \(J\) closed and
\(G\)-normal, and \(A\) is stable under the specified action.
Theorem~\ref{thm-aq-relative163-crossed-character} gives \(C=A\) or \(C=P\),
the specified continuous action
\[
 \gamma:G\longrightarrow C_3,\qquad
 \overline2\cdot v=v^2,
\]
and the continuous homomorphism
\[
 \pi=(z,\gamma):G\longrightarrow E\rtimes C_3.
\]
Here \(\gamma(H)=C_3\), \(\gamma(R)=1\), \(z|_H=0\), and
\(z(r)=d(h(r))\), where \(d:P\twoheadrightarrow E\) is the
specified trace quotient.  The scalar quotient is equivariant:
\begin{equation}
 d(h(grg^{-1}))=\gamma(g)d(h(r)).
 \label{eq:relative163-binary-scalar-equivariance}
\end{equation}
In particular \(\pi(G)=C_3\) with its designated complement when
\(C=A\), and \(\pi(G)=E\rtimes C_3\) when \(C=P\).

Theorem~\ref{thm-aq-cm-central-obstruction} gives the following
maps for these actual groups:
\begin{equation}
 \begin{gathered}
 \mathscr X(J)=\{\kappa\in\operatorname{Hom}_{\rm cts}(J,k)^G:
                                      \kappa(J\cap H)=0\},\\
 o_2:\mathscr X(J)\longrightarrow H^2_{\rm cts}(C,A;k)^G,\\
 0\longrightarrow\operatorname{Hom}_{\rm cts}(B,k)
 \longrightarrow\mathscr X(J)\xrightarrow{o_2}
                              H^2_{\rm cts}(C,A;k)^G.
 \end{gathered}
 \label{eq-aq-relative163-actual-obstruction}
 \csname ltx@label\endcsname{eq:relative163-binary-obstruction-input}
\end{equation}
For \(\kappa\ne0\), the marked extension representing \(o_2(\kappa)\)
is \(R/\ker\kappa\to C\), with kernel identified by \(\kappa\)
and arithmetic section supplied by \(H_0\).  Set \(o_2(0)=0\).
At the scope of the actual scalar image,
Lemma~\ref{lem-aq-cm-conjugation-cohomology} supplies
\begin{equation}
 \begin{gathered}
 H^1_{\rm cts}(\Gamma,U)=0,\qquad
 \Gamma=G/R,\\
 U=\operatorname{Hom}_{\rm cts}(C/A,k),
 \quad (g u)(v)=u(g^{-1}v).
 \end{gathered}
 \label{eq:relative163-binary-cohomology-input}
\end{equation}
We shall apply this only when \(C=P\), so \(U=E^\vee\) is a
four-element discrete module.  The exact factorization identifies
\(H/H_0\) topologically with \(\Gamma\): the map is a continuous
bijection from a compact group onto a Hausdorff group.
Theorem~\ref{thm-aq-quadratic-normalization} gives the identification
\begin{equation}
 B(R)=R/\overline{\langle[G,R],H_0\rangle}\simeq B.
 \label{eq:relative163-binary-relative-quotient-input}
\end{equation}

Theorem~\ref{thm-aq-relative163-cohomology} determines the invariant
quaternion line.  The arithmetic action
contains the full specified cyclotomic action modulo \(163\), whose
fixed space is that line, and the theorem also makes \(\mathfrak q\)
fixed by every continuous automorphism of the pair \((P,A)\).
Consequently its assertion gives precisely
\begin{equation}
 H^2_{\rm cts}(P,A;k)^G=k\mathfrak q,
 \qquad \mathfrak q\ne0,
 \label{eq:relative163-binary-quaternion-line-input}
\end{equation}
where \(\mathfrak q\) is represented by
\[
 D=P\times_E Q_8\longrightarrow P,
 \qquad a\longmapsto(a,1)\quad(a\in A).
\]
Here
\[
 Q_8=\langle i,j,\epsilon:\epsilon^2=1,
 \ \epsilon\text{ central},\ i^2=j^2=\epsilon,
 \ ij=\epsilon ji\rangle,
\]
and its quotient \(Q_8/\langle\epsilon\rangle\simeq E\) sends
\(i,j,ij\) to \(\xi,\xi^2,\xi^4\), respectively, with
\(\xi^3+\xi+1=0\).  This fixes both the nonzero invariant class and its prescribed
arithmetic section.

\subsection{The finite group and its marking}

Define \(\theta\) on \(Q_8\) by
\[
 \theta(i)=j,\qquad\theta(j)=ij,\qquad
 \theta(ij)=i,\qquad\theta(\epsilon)=\epsilon.
\]
The defining relations are preserved.  Indeed \(j^2=(ij)^2=\epsilon\),
and \(j(ij)=i\), whereas \((ij)j=\epsilon i\).  Thus the two
new generators have precisely the required anticommutation relation.
The displayed cycle proves \(\theta^3=1\), and it induces the specified
Frobenius cycle on \(E\).  Put
\begin{equation}
 \widetilde A_4=Q_8\rtimes_\theta\langle\tau\rangle,
 \qquad\tau^3=1.
 \label{eq-aq-relative163-binary-group}
 \csname ltx@label\endcsname{eq:relative163-binary-group}
\end{equation}
There is a central extension
\begin{equation}
 1\longrightarrow\langle\epsilon\rangle
 \longrightarrow\widetilde A_4\xrightarrow{p}E\rtimes C_3
 \longrightarrow1,
 \qquad p(\tau)=\overline2.
 \label{eq:relative163-binary-central-extension}
\end{equation}
The subgroup \(\langle\tau\rangle\) is fixed as part of this data.
If \(\gamma(g)=\overline2^{\,j}\), the notations
\(\tau^{\gamma(g)}\) and \(\theta^{\gamma(g)}\) mean \(\tau^j\)
and \(\theta^j\).

For completeness the given matrix model is verified directly.  Over
\(\mathbb F_3\), let
\begin{equation}
 I_q=\begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
 J_q=\begin{pmatrix}1&1\\1&2\end{pmatrix},\qquad
 T_q=\begin{pmatrix}0&1\\2&2\end{pmatrix}.
 \label{eq-aq-relative163-binary-matrices}
 \csname ltx@label\endcsname{eq:relative163-binary-matrices}
\end{equation}
Then
\[
 K_q=I_qJ_q=\begin{pmatrix}1&2\\2&2\end{pmatrix},
 \qquad T_q^2=\begin{pmatrix}2&2\\1&0\end{pmatrix},
\]
and multiplication gives
\[
 I_q^2=J_q^2=K_q^2=-I,\quad I_qJ_q=-J_qI_q,
 \quad T_q^3=I,
\]
\[
 T_qI_qT_q^{-1}=J_q,\qquad
 T_qJ_qT_q^{-1}=K_q,\qquad
 T_qK_qT_q^{-1}=I_q.
\]
All three determinants are one.  The quaternion presentation reduces
every word to \(\epsilon^a i^b j^c\), with \(a,b,c\in\{0,1\}\).
Its eight matrix values are the distinct elements
\(\{\pm I,\pm I_q,\pm J_q,\pm K_q\}\).  Thus the presented
group has exactly eight elements and this quaternion representation
is faithful.  The order-three matrix subgroup intersects it trivially,
so the twenty-four products \(qT_q^j\) are distinct.  There are also
exactly twenty-four matrices in \(\operatorname{SL}_2(\mathbb F_3)\):
eight choices of nonzero first column and, for each, three choices of
second column with determinant one.  Therefore
\begin{equation}
 \widetilde A_4\xrightarrow{\sim}\operatorname{SL}_2(\mathbb F_3),
 \quad i\mapsto I_q,\ j\mapsto J_q,\epsilon\mapsto-I,
 \quad\tau\mapsto T_q.
 \label{eq-aq-relative163-binary-matrix-isomorphism}
 \csname ltx@label\endcsname{eq:relative163-binary-matrix-isomorphism}
\end{equation}
The quotient sends the classes of \(I_q,J_q,K_q\) to
\(\xi,\xi^2,\xi^4\), and \(T_q\) to Frobenius.  Composing with
the specified isomorphism \(E\rtimes C_3\simeq\mathfrak A_4\)
preserves exactly the given marking.

We will use both squares and commutators in this quaternion subgroup.
Every noncentral element has square \(\epsilon\).  For the full
commutator calculation, write
\[
 x=\epsilon^t i^a j^b,\qquad y=\epsilon^u i^c j^d,
 \qquad a,b,c,d,t,u\in\mathbb F_2.
\]
Regard the binary exponents as \(0\) or \(1\), and write
\(a\oplus c\) and \(b\oplus d\) for their sums modulo two.
The defining anticommutation and square relations give
\[
 \begin{aligned}
 xy&=\epsilon^{t+u+bc+ac+bd}i^{a\oplus c}j^{b\oplus d},\\
 yx&=\epsilon^{t+u+ad+ac+bd}i^{a\oplus c}j^{b\oplus d}.
 \end{aligned}
\]
The terms \(ac\) and \(bd\) are exactly the carries from the two
squares.  Taking the ratio gives
\begin{equation}
 [x,y]=\epsilon^{ad+bc}.
 \label{eq:relative163-binary-quaternion-commutator}
\end{equation}
The quotient vectors of \(x,y\) are independent precisely when
\(ad+bc=1\).  Thus the commutator of any two lifts of independent
vectors is \(\epsilon\).  Both usual commutator orientations give
this same central value, since its order is two.

Let \(\mathscr L\) be the continuous homomorphisms
\(\widetilde\pi:G\to\widetilde A_4\) such that
\begin{equation}
 p\widetilde\pi=\pi,\qquad
 \widetilde\pi(a)=\tau^{\gamma(a)}\quad(a\in H).
 \label{eq-aq-relative163-normalized-lifts}
 \csname ltx@label\endcsname{eq:relative163-binary-normalized-lifts}
\end{equation}
The pullback
\begin{equation}
 \widetilde G_\pi
 =\{(g,v)\in G\times\widetilde A_4:\pi(g)=p(v)\}
 \longrightarrow G
 \label{eq-aq-relative163-binary-pullback}
 \csname ltx@label\endcsname{eq:relative163-binary-pullback}
\end{equation}
is a profinite central extension by \(k\), identifying
\(1\in k\) with \(\epsilon\), and it has the prescribed
homomorphic section \(a\mapsto(a,\tau^{\gamma(a)})\) on \(H\).
Let \(\delta_\pi\in H^2_{\rm cts}(G,H;k)\) be its relative class.

\begin{theorem}[The marked binary lift]
\label{thm-aq-relative163-binary-lift}
\label{thm:relative163-binary-lift}
The following are equivalent:
\begin{enumerate}
\item The linear map \(o_2\) in
\eqref{eq:relative163-binary-obstruction-input} has nonzero image.
\item The set \(\mathscr L\) contains a surjective homomorphism to
\(\widetilde A_4\simeq\operatorname{SL}_2(\mathbb F_3)\).
\item The map \(\pi\) is surjective and \(\delta_\pi=0\).
\end{enumerate}
The set \(\mathscr L\) is nonempty exactly when \(\delta_\pi=0\).
Every nonempty \(\mathscr L\) is a torsor under
\(\operatorname{Hom}_{\rm cts}(B,k)\), acting by central pointwise
multiplication.  Every member maps \(H\) onto the marked \(C_3\).
If \(C=P\), every member is surjective.  If \(C=A\), the map
\(g\mapsto\tau^{\gamma(g)}\) belongs to \(\mathscr L\), and
the members have image either the marked \(C_3\) or its product
with the central \(C_2\).
\end{theorem}
\sourcecredit{The marked binary group and the complete theorem are given in
\cite[Theorem~39.3]{C5AArithmeticQuotient2026}.
The proof gives its relative-extension, conjugation-defect, quaternion
commutator, arithmetic adjustment and central-character arguments.
The character-space identification is also
\cite[Theorem~39.3]{C5AArithmeticQuotient2026};
its actual product-descent construction is given in the proof below.
Continuous relative sections and the actual obstruction map are developed
in Theorem~\ref{thm-aq-cm-central-obstruction}; the conjugation-module
vanishing is Lemma~\ref{lem-aq-cm-conjugation-cohomology}.  The scalar
alternatives are Theorem~\ref{thm-aq-relative163-crossed-character}, and
the invariant quaternion line is
Theorem~\ref{thm-aq-relative163-cohomology}.  The square and abelian-image
arguments below give additional complete finite proofs of the relevant
surjectivity and nonvanishing steps.}

\begin{proof}\label{thm:relative163-binary-lift-proof}
\textbf{1. Relative classes and marked continuous splittings.}
We first make the exact relative-cochain meaning explicit.  For a
profinite group \(X\), closed subgroup \(Y\), and trivial finite
coefficient group \(k\), the relative continuous cochains are the
kernel of restriction to \(Y\).  In particular a relative two-cocycle
\(c\) has zero class precisely when
\[
 c(x,x')=b(x)+b(x')-b(xx')
\]
for a continuous function \(b:X\to k\) with \(b|_Y=0\).

Every profinite extension of \(X\) with finite kernel has a continuous
set section.  Indeed choose an open normal subgroup of its total group
meeting the finite kernel trivially.  Its image is open in \(X\), and
the restriction is a compact-to-Hausdorff homeomorphism onto that image.
Translating its inverse over the finitely many clopen cosets gives a
global continuous section.  If a continuous section has already been
specified on \(Y\), its difference from this section is a continuous
finite-valued function on the closed subspace \(Y\).  This function
extends continuously to \(X\): separate its finitely many disjoint
compact fibers by disjoint clopen neighborhoods and assign a value on
the remaining clopen complement.  Multiplication by this extended
kernel-valued function makes the section agree with the specified
section on \(Y\).

Apply this to a central extension with a prescribed homomorphic section
on \(Y\).  A continuous set section \(s\) agreeing with it satisfies
\[
 s(x)s(x')=\epsilon^{c(x,x')}s(xx'),
 \qquad c|_{Y^2}=0.
\]
Associativity gives the cocycle identity.  Replacing \(s(x)\) by
\(\epsilon^{b(x)}s(x)\), with \(b|_Y=0\), changes \(c\) by \(db\).
Consequently zero relative class is equivalent to a continuous
homomorphic section extending the specified section.  This also proves
the needed equivalence criterion: if two marked extensions have
cocycles \(c_1,c_2\) with \(c_1-c_2=db\), then
\[
 \epsilon^t s_1(x)\longmapsto\epsilon^{t+b(x)}s_2(x)
\]
is a continuous isomorphism fixing the kernel and quotient and
preserving their sections on \(Y\).  Its inverse is obtained by the
opposite central correction.

For \(\widetilde G_\pi\), a marked homomorphic section has uniquely
the form \(g\mapsto(g,\widetilde\pi(g))\), with
\(\widetilde\pi\in\mathscr L\).  Thus
\begin{equation}
 \mathscr L\ne\varnothing\quad\Longleftrightarrow\quad
 \delta_\pi=0.
 \label{eq:relative163-binary-splitting-equivalence}
\end{equation}
Every member has image \(\langle\tau\rangle\) on \(H\), since
\(\gamma(H)=C_3\).

\textbf{2. The precise torsor group.}
If \(\widetilde\pi_0,\widetilde\pi_1\in\mathscr L\), their
pointwise difference lies in the central kernel, so there is a unique
continuous function \(\chi:G\to k\) with
\[
 \widetilde\pi_1(g)=\epsilon^{\chi(g)}\widetilde\pi_0(g).
\]
Their homomorphism laws and centrality give
\(\chi(gg')=\chi(g)+\chi(g')\).  Their prescribed restrictions
give \(\chi|_H=0\).  Conversely every such relative character
multiplies any member of \(\mathscr L\) to another member.  The
action is free and transitive.

We identify this character group with the specified
\(\operatorname{Hom}_{\rm cts}(B,k)\), including the actual maps.
A continuous character of \(G\) zero on \(H\) restricts to a
\(G\)-invariant character of \(R\) zero on \(H_0\).  It kills
\([G,R]\), \(H_0\), and their closed generated subgroup, so it
factors uniquely through \(B(R)\).  Conversely, let \(b:R\to k\)
be a character factoring through \(B(R)\).  Put
\[
 \chi(r a)=b(r)\qquad(r\in R,\ a\in H).
\]
If \(r a=r'a'\), then \(r'^{-1}r=a'a^{-1}\in H_0\), so the
value is well-defined.  Invariance of \(b\) and
\((r a)(r'a')=r(ar'a^{-1})aa'\) prove the homomorphism law.
The multiplication \(R\times H\to G\) is a continuous closed
surjection between compact Hausdorff spaces, hence a quotient map;
the descended character is continuous.  Its restrictions force
uniqueness.  Using \eqref{eq:relative163-binary-relative-quotient-input}
therefore gives the canonical identification
\begin{equation}
 \operatorname{Hom}_{\rm cts}(G,H;k)
       \simeq\operatorname{Hom}_{\rm cts}(B,k).
 \label{eq:relative163-binary-torsor-character-group}
\end{equation}
This proves the claimed torsor with its central pointwise action.

\textbf{3. Finite images and the scalar alternative \(C=A\).}
Every subgroup \(K\leq\widetilde A_4\) whose image under \(p\)
is all of \(E\rtimes C_3\) is the whole group.  To see this, choose
a nonzero \(v\in E\) and an element of \(K\) over \((v,1)\).
It lies in \(Q_8\) and is not central.  Every noncentral quaternion
element has square \(\epsilon\), so \(\epsilon\in K\).  The
subgroup thus contains the entire kernel and meets every quotient
fiber, and therefore equals \(\widetilde A_4\).

There is also a commutator proof of the same assertion.  Choose independent
\(v,w\in E\) and elements \(x,y\in K\) over \((v,1),(w,1)\).
They belong to \(Q_8\), and
\eqref{eq:relative163-binary-quaternion-commutator} gives
\([x,y]=\epsilon\in K\).  For each element of the quotient, choose
one preimage in \(K\); multiplication by \(\epsilon\) gives its
other preimage in \(K\).  Thus every quotient fiber lies in \(K\),
proving the same equality.

In particular, when \(C=P\),
Theorem~\ref{thm-aq-relative163-crossed-character} makes \(\pi\)
surjective, and every member of \(\mathscr L\) is surjective.
Together with \eqref{eq:relative163-binary-splitting-equivalence}, this
already proves the equivalence of conditions 2 and 3.

When \(C=A\), one has \(z=0\), and hence
\(\pi(g)=(0,\gamma(g))\).  The continuous homomorphism
\[
 \widetilde\pi_0(g)=\tau^{\gamma(g)}
\]
is a member of \(\mathscr L\), and consequently \(\delta_\pi=0\).
The preimage of the marked complement is exactly
\[
 p^{-1}(\{0\}\rtimes C_3)
   =\langle\epsilon\rangle\times\langle\tau\rangle.
\]
By step 2 every lift is
\(\epsilon^{\chi(g)}\tau^{\gamma(g)}\), where \(\chi|_H=0\).
It contains the entire marked \(C_3\).  If \(\chi=0\), its image
is that subgroup.  If \(\chi(g)=1\) for some \(g\), choose
\(a\in H\) with \(\gamma(a)=\gamma(g)^{-1}\), using the actual
arithmetic surjectivity.  Then
\[
 \chi(ga)=1,\qquad\gamma(ga)=1,\qquad
 \widetilde\pi(ga)=\epsilon.
\]
Equivalently this multiplies the image of \(g\) by the inverse
marked order-three element.  Together with the full image of \(H\),
it gives the whole product with \(C_2\).  These are precisely the
asserted possibilities; existence of a nonzero \(\chi\) is not
asserted.

In this scalar alternative the relative complex for \((C,A)=(A,A)\)
is zero, so \(o_2\) has zero image.  Neither condition 2 nor condition
3 can hold, because \(\pi\) has image the proper complement of
order three.  It remains to compare condition 1 with existence of a
lift when \(C=P\).

\textbf{4. A normalized lift produces the nonzero obstruction.}
Assume \(C=P\) and let \(\widetilde\pi\in\mathscr L\).  Its
restriction \(\ell:R\to Q_8\) lands in \(Q_8\), since
\(\gamma(R)=1\).  Write \(q:Q_8\to E\) for the quotient map.
Then
\[
 q\ell=d h,
 \qquad\ell|_{H_0}=1.
\]
The image of \(\ell\) maps onto \(E\).  Such a subgroup of
\(Q_8\) must be all of \(Q_8\): it contains a noncentral element
and thus \(\epsilon\), and then contains both elements of each
quotient fiber.  For \(j\in J\), define
\begin{equation}
 \ell(j)=\epsilon^{\kappa(j)}.
 \label{eq:relative163-binary-lift-kernel-character}
\end{equation}
This is a continuous character.  Conjugating \(j\) by any \(g\in G\)
conjugates \(\widetilde\pi(j)\) by \(\widetilde\pi(g)\); the
former is central.  Therefore \(\kappa\) is \(G\)-invariant.
Also \(\kappa(J\cap H)=0\), by the prescribed arithmetic
normalization.  Thus \(\kappa\in\mathscr X(J)\).

The character is nonzero.  Otherwise \(\ell\) factors continuously
through the quotient \(R/J\simeq P\), and its image \(Q_8\) would
be an image of the abelian group \(P\), which is impossible.

There is also an explicit commutator witness for nonvanishing.  Choose
\(r,s\in R\) whose images under \(d h\) are independent in \(E\).
Since \(h(R)=P\) is abelian, their commutator lies in \(J\).
Its quaternion image, by
\eqref{eq:relative163-binary-quaternion-commutator}, is
\[
 \ell([r,s])=[\ell(r),\ell(s)]=\epsilon,
 \qquad\kappa([r,s])=1.
\]
This proves nonvanishing on an actual element of \([R,R]\subseteq J\),
in addition to the abelian-image contradiction.

Consider
\[
 R\longrightarrow D=P\times_E Q_8,
 \qquad r\longmapsto(h(r),\ell(r)).
\]
Its kernel is \(\ker\kappa\), regarded as a subgroup of \(J\).
It is onto: for \((u,v)\in D\), choose \(r\) with \(h(r)=u\).
Then \(v\) differs from \(\ell(r)\) by an element of
\(\langle\epsilon\rangle\), and the nonzero character
\(\kappa:J\twoheadrightarrow k\) supplies this correction by
multiplying \(r\) by an element of \(J\).  Compactness now gives
a topological isomorphism
\begin{equation}
 R/\ker\kappa\xrightarrow{\sim}P\times_E Q_8.
 \label{eq:relative163-binary-extension-from-lift}
\end{equation}
It fixes the identified kernel and quotient.  An element \(a\in H_0\)
maps to \((h(a),1)\), so it preserves exactly the specified
arithmetic section over \(A\).  Consequently
\[
 o_2(\kappa)=\mathfrak q\ne0.
\]
This proves condition 1 from a normalized lift in the full scalar case.
The nonzero nature of this quaternion class can also be seen directly:
a splitting of \(D\to P\) would give a homomorphism from the abelian
group \(P\) to \(Q_8\) whose image maps onto \(E\); that image
would have to be the nonabelian group \(Q_8\).

\textbf{5. An obstruction character gives a quaternion lift on \(R\).}
Suppose the image of \(o_2\) is nonzero.  The preceding scalar-zero
case forces \(C=P\).  Choose \(\kappa\in\mathscr X(J)\) with
\(o_2(\kappa)\ne0\).  The invariant-line input
\eqref{eq:relative163-binary-quaternion-line-input} gives
\[
 o_2(\kappa)=\mathfrak q.
\]
The relative-extension criterion in step 1 therefore gives an
isomorphism of marked central extensions
\begin{equation}
 R/\ker\kappa\xrightarrow{\sim}P\times_E Q_8.
 \label{eq-aq-relative163-source-quaternion-map}
 \csname ltx@label\endcsname{eq:relative163-binary-source-quaternion-map}
\end{equation}
Projecting its second coordinate gives a continuous homomorphism
\(\ell_0:R\to Q_8\) with all three properties
\begin{equation}
 q\ell_0=d h,
 \qquad\ell_0(j)=\epsilon^{\kappa(j)}\ (j\in J),
 \qquad\ell_0|_{H_0}=1.
 \label{eq:relative163-binary-initial-quaternion-lift}
\end{equation}
No equivariance of this chosen extension isomorphism has yet been
assumed.  We construct the needed equivariance next.

\textbf{6. The conjugation defect is an actual continuous cocycle.}
Put \(a_R=d h:R\twoheadrightarrow E\) and
\(U=\operatorname{Hom}(E,k)\).  Let \(\mathscr S\) consist of
the continuous homomorphisms \(\ell:R\to Q_8\) having the three
properties in \eqref{eq:relative163-binary-initial-quaternion-lift}.
It is nonempty.  The group \(U\) acts on it by
\[
 (u*\ell)(r)=\epsilon^{u(a_R(r))}\ell(r).
\]
This is a free transitive action.  Indeed two such lifts have the same
image under \(q\), so their difference is a continuous central
character of \(R\).  Equality on \(J\) makes it descend to a
character of \(P=R/J\).  Equality on \(H_0\), whose scalar image
is exactly \(A\), makes this character zero on \(A\).  It is
therefore exactly one member of \(U\).  Conversely every displayed
twist preserves the three properties.

There is a left action of \(H\) on \(\mathscr S\) defined by
\begin{equation}
 (b*\ell)(r)=\theta^{\gamma(b)}\bigl(\ell(b^{-1}rb)\bigr)
                  \qquad(b\in H).
 \label{eq:relative163-binary-action-on-lifts}
\end{equation}
Normality of \(R\) makes this defined.  It is a homomorphism in
\(r\).  Applying \(q\), equivariance
\eqref{eq:relative163-binary-scalar-equivariance} gives
\(\gamma(b)\gamma(b)^{-1}a_R(r)=a_R(r)\).
On \(J\), invariance of \(\kappa\) preserves its specified value.
On \(H_0\), normality of \(H_0\) in \(H\) preserves the value
one.  Thus it preserves \(\mathscr S\).  The equality
\((bb')*\ell=b*(b'*\ell)\) follows immediately from the displayed
conjugations and \(\theta^{\gamma(bb')}=
\theta^{\gamma(b)}\theta^{\gamma(b')}\).
The compatibility with twists is
\begin{equation}
 b*(u*\ell)=(b u)*(b*\ell),
 \qquad (b u)(v)=u(\gamma(b)^{-1}v).
 \label{eq:relative163-binary-twist-compatibility}
\end{equation}

For the chosen \(\ell_0\), define \(c_b\in U\) uniquely by
\begin{equation}
 (b*\ell_0)(r)=\epsilon^{c_b(a_R(r))}\ell_0(r).
 \label{eq-aq-relative163-lift-action-cocycle}
 \csname ltx@label\endcsname{eq:relative163-binary-lift-action-cocycle}
\end{equation}
Using \eqref{eq:relative163-binary-twist-compatibility} and the action law
gives the exact left cocycle identity
\begin{equation}
 c_{bb'}=c_b+b c_{b'}.
 \label{eq:relative163-binary-defect-cocycle}
\end{equation}
For \(b\in H_0\), the multiplier is one and \(\ell_0(b)=1\),
so
\[
 (b*\ell_0)(r)=\ell_0(b^{-1}rb)=\ell_0(r).
\]
Hence \(c_b=0\) on \(H_0\), which also acts trivially on \(U\).
The cocycle identity therefore makes \(c\) constant on cosets of
\(H_0\), and it descends to \(\Gamma=H/H_0\).

This descended cocycle is continuous.  Choose \(r_1,r_2\in R\)
whose \(a_R\)-images form a basis of the binary plane \(E\).
For each \(i\), the function
\[
 b\longmapsto
 \theta^{\gamma(b)}\bigl(\ell_0(b^{-1}r_i b)\bigr)
                         \ell_0(r_i)^{-1}
       =\epsilon^{c_b(a_R(r_i))}
\]
is continuous, by continuity of conjugation, the finite action, and
\(\ell_0\).  These two evaluations determine \(c_b\), so
\(c:H\to U\) is continuous.  Compact quotient descent then proves
continuity on \(\Gamma\).  Thus it is a cocycle for precisely the
discrete continuous module in
\eqref{eq:relative163-binary-cohomology-input}, not an abstract substitute.

\textbf{7. Removal of the defect and descent to the whole group.}
By \eqref{eq:relative163-binary-cohomology-input}, some \(u\in U\)
satisfies
\[
 c_b=b u-u\qquad(b\in H).
\]
Replace \(\ell_0\) by \(\ell=(-u)*\ell_0\); the sign is
immaterial over \(k\), but records the convention.  The new defect is
\[
 c_b-bu+u=0.
\]
Thus \(b*\ell=\ell\), or equivalently
\begin{equation}
 \ell(brb^{-1})=\theta^{\gamma(b)}\bigl(\ell(r)\bigr)
                       \qquad(b\in H,\ r\in R).
 \label{eq-aq-relative163-adjusted-equivariance}
 \csname ltx@label\endcsname{eq:relative163-binary-equivariant-quaternion-lift}
\end{equation}
The three properties in
\eqref{eq:relative163-binary-initial-quaternion-lift} remain unchanged.

Define on the actual product \(G=RH\)
\begin{equation}
 \widetilde\pi(r b)=\ell(r)\tau^{\gamma(b)}.
 \label{eq-aq-relative163-lift-formula}
 \csname ltx@label\endcsname{eq:relative163-binary-global-lift}
\end{equation}
If \(r b=r'b'\), then \(r'^{-1}r=b'b^{-1}\in H_0\).
Since \(\ell(H_0)=1\) and \(\gamma(H_0)=1\), both factors
on the right agree for the two decompositions.  The map is therefore
well-defined.  For two factors, the semidirect product law and
\eqref{eq:relative163-binary-equivariant-quaternion-lift} give
\[
 \begin{aligned}
 \ell(r)\tau^{\gamma(b)}\ell(r')\tau^{\gamma(b')}
   &=\ell(r)\theta^{\gamma(b)}(\ell(r'))
                                      \tau^{\gamma(bb')}\\
   &=\ell\bigl(r(br'b^{-1})\bigr)\tau^{\gamma(bb')}.
 \end{aligned}
\]
This is the value of \eqref{eq:relative163-binary-global-lift} at
\((rb)(r'b')\), so the map is a homomorphism.  The function
\((r,b)\mapsto\ell(r)\tau^{\gamma(b)}\) is continuous and
constant on the fibers of the compact-to-Hausdorff quotient
\(R\times H\to G\); its descended homomorphism is continuous.
Its restriction to \(H\) is exactly the required marked one.
Finally
\[
 p\widetilde\pi(rb)=(a_R(r),\gamma(b))
                        =(z(rb),\gamma(rb))=\pi(rb).
\]
Therefore \(\widetilde\pi\in\mathscr L\).  Since \(C=P\),
step 3 proves it is surjective.  This proves condition 2 from
condition 1.  Step 4 proves the converse, and the previous steps
prove every remaining equivalence, torsor assertion, marking,
continuity claim, and scalar-image alternative.
\end{proof}
\space
\section{The commutator coordinate of the quaternion obstruction}
\label{sec:relative163-commutator}

Retain the actual closed normal subgroup \(R=R_{\rm quad}\),
its scalar \(h=h_{163}|_R\), and
\[
 C=h(R),\qquad A=Q_{163}P_{163},\qquad P=P_{163},\qquad
 J=\ker h,\qquad E=P/A.
\]
The intrinsic relative character space and its central obstruction are
\[
 \begin{gathered}
 \mathscr X(J)=\{\kappa\in\operatorname{Hom}_{\mathrm{cts}}
      (J,\mathbb F_2)^G:\kappa(J\cap H)=0\},\\
 o_2:\mathscr X(J)\longrightarrow
                  H^2_{\mathrm{cts}}(C,A;\mathbb F_2)^G.
 \end{gathered}
\]
The map is the marked relative-extension map of
Theorem~\ref{thm-aq-cm-central-obstruction}. For nonzero \(\kappa\),
it is represented by \(R/\ker\kappa\to C\), with the prescribed
arithmetic splitting; \(o_2(0)=0\). The exact trace quotient identifies
\(E\) with the fixed space \(\mathbb F_8^0\).

\begin{corollary}[The commutator coordinate]
\label{cor-aq-relative163-commutator-obstruction}
\label{cor:relative163-commutator-obstruction}
For every \(\kappa\in\mathscr X(J)\) and every \(r_1,r_2\in R\)
whose images \(z_{163}(r_1),z_{163}(r_2)\) form an
\(\mathbb F_2\)-basis of \(E\),
\begin{equation}
 o_2(\kappa)=\kappa([r_1,r_2])\,\mathfrak q.
 \label{eq-aq-relative163-commutator-obstruction}
 \csname ltx@label\endcsname{eq:relative163-commutator-coordinate}
\end{equation}
In particular, nonzero image of \(o_2\) is equivalent to the existence
of such a character and such a pair with
\(\kappa([r_1,r_2])=1\).
\end{corollary}

\sourcecredit{The full assertion and its polarization proof are
\cite[Corollary~39.4]{C5AArithmeticQuotient2026}.
The precise marked-extension classification and invariant quaternion
line are Theorem~\ref{thm-aq-relative163-cohomology}; the actual scalar
image alternatives are Theorem~\ref{thm-aq-relative163-crossed-character}.}

\begin{proof}\label{proof:relative163-commutator-obstruction}
For \(\kappa=0\), both sides are zero. Suppose \(\kappa\ne0\)
and the specified pair exists. The quotient image \(z_{163}(R)\)
then contains a basis of \(E\), so the exact image theorem gives
\(C=P\). The commutator \([r_1,r_2]\) belongs to \(J\), since
the scalar target is abelian. Its image in the central kernel of
\(R/\ker\kappa\to P\) is exactly
\(\kappa([r_1,r_2])\).

The invariant relative class is a unique scalar multiple
\(a\mathfrak q\), with \(a\in\mathbb F_2\). Its quadratic
coordinate is \(a q_0\) and its mixed coordinate is zero. Consequently
the commutator of any two lifts is
\(a b_0(\bar p_1,\bar p_2)\), where \(\bar p_i\) is the class
of their scalar image in \(E\). For a basis \(e,f\) of \(E\),
the three vectors \(e,f,e+f\) are all nonzero, and hence
\[
 b_0(e,f)=q_0(e+f)+q_0(e)+q_0(f)=1+1+1=1.
\]
The specified quotient coordinate is
\(\bar p_i=z_{163}(r_i)\), so the central value is \(a\).
This gives \(a=\kappa([r_1,r_2])\) and proves the formula.

If \(o_2\) has nonzero image, its target cannot be the zero relative
group for \(C=A\). Thus \(C=P\), and the actual quotient map on
\(R\) is onto \(E\); lift any basis to obtain the required pair.
The formula makes its commutator value one for a character with
nonzero obstruction. Conversely a pair with value one makes the
displayed obstruction nonzero, since \(\mathfrak q\ne0\).
\end{proof}

\subsection{A profinite realization of the marked quaternion class}

The same class admits a direct realization with all groups and maps
specified. Let \(\theta\) be the automorphism of \(Q_8\) defined by
\[
 \theta(i)=j,\qquad\theta(j)=ij,\qquad
 \theta(ij)=i,\qquad\theta(\epsilon)=\epsilon.
\]
The images of \(i,j\) satisfy the defining quaternion relations and
generate the group, so this is an automorphism. The displayed three-cycle
shows that it has order three. It induces Frobenius on the fixed
quotient \(E\).

\begin{example}[A marked quaternion model]
\label{ex-aq-relative163-quaternion-model}
\label{ex:relative163-quaternion-model}
Put
\[
 \begin{gathered}
 \widetilde P=P\times_E Q_8,\qquad
 G_{\mathrm{mod}}=\widetilde P\rtimes C_{162},\\
 H_{\mathrm{mod}}=\{(a,1):a\in A\}\rtimes C_{162}.
 \end{gathered}
\]
The generator \(s\) acts on \(P\) by its given cyclotomic action and
on \(Q_8\) by \(\theta\). These actions induce the same action on
\(E\), hence act on the fiber product. The element \(s^{81}\)
acts by inversion on \(P\) and trivially on \(Q_8\).
Let \(R_{\mathrm{mod}}=\widetilde P\) and let
\(h_{\mathrm{mod}}\) be projection onto \(P\). Then
\[
 \begin{gathered}
 G_{\mathrm{mod}}=R_{\mathrm{mod}}H_{\mathrm{mod}},\qquad
 h_{\mathrm{mod}}(R_{\mathrm{mod}}\cap H_{\mathrm{mod}})=A,\\
 J_{\mathrm{mod}}=\ker h_{\mathrm{mod}}=\langle\epsilon\rangle.
 \end{gathered}
\]
The identity character \(J_{\mathrm{mod}}\to\mathbb F_2\) is
\(G_{\mathrm{mod}}\)-invariant and zero on
\(J_{\mathrm{mod}}\cap H_{\mathrm{mod}}\). Its relative central
extension is the marked quaternion pullback, of nonzero class
\(\mathfrak q\). It does not extend to an abelian character of
\(R_{\mathrm{mod}}\).
\end{example} \sourcecredit{The complete example is \cite[Example~39.5]{C5AArithmeticQuotient2026}.
Its maps and marking are verified explicitly here.}

\begin{proof}\label{proof:relative163-quaternion-model}
Both factors of the fiber product are profinite, and equality of their
images in the finite discrete group \(E\) defines a closed subgroup.
Thus \(\widetilde P\) is profinite. The two specified automorphisms
induce Frobenius on \(E\), so their product preserves that subgroup.
Their orders divide \(162\) and \(3\), respectively; they give the
claimed continuous action of the finite group \(C_{162}\).
Its element \(s^{81}\) acts by inversion on \(P\), and
\(\theta^{81}=1\). The subgroup \(\{(a,1):a\in A\}\) is closed
and stable under this action, giving the displayed closed subgroup
\(H_{\mathrm{mod}}\).

Every semidirect element is a product of an element of
\(\widetilde P\) and an element of the displayed \(C_{162}\)
inside \(H_{\mathrm{mod}}\). Their intersection in the first factor
is precisely \(\{(a,1):a\in A\}\). Its scalar image is \(A\).
The scalar projection \(\widetilde P\to P\) is onto, and its kernel
is \(\{(0,1),(0,\epsilon)\}\). Conjugation by the first factor
fixes this central kernel, and \(\theta\) fixes \(\epsilon\).
Thus its nonzero binary character is invariant under the entire
semidirect product. Its intersection with \(H_{\mathrm{mod}}\)
is trivial, proving the required vanishing there.

Quotienting by the kernel of this identity character changes nothing:
the resulting extension is exactly
\(P\times_E Q_8\to P\), with splitting \(a\mapsto(a,1)\).
The cohomology theorem gives its nonzero class \(\mathfrak q\).
Choose two elements projecting to a basis of \(E\). Their quaternion
coordinates have commutator \(\epsilon\), so their commutator in
\(\widetilde P\) is \((0,\epsilon)\). Every homomorphism to an
abelian group kills this commutator, whereas the identity character
of the central kernel takes it to one. Hence that character cannot
extend to an abelian character of \(R_{\mathrm{mod}}\).
\end{proof}

All groups in this example are the displayed constructed profinite
groups. For the actual \(G\), the scalar image, the intrinsic central
obstruction values, and the relative abelian quotient retain their
stated unresolved status.
\space
\chapter{Nilpotent arithmetic images}
\label{ch:nilpotent-arithmetic-images}
\section{Integral lifting of tame eigen-elements}
\label{sec:tame-eigen-element-lift}

A character eigenvector in an abelian quotient can be lifted to a
character eigen-element in a nilpotent pro-\(p\) group. The order of
the acting group must be invertible in \(\mathbb Z_p\); the groups
being lifted need not be torsion-free or finitely generated.

If \(b\) belongs to a pro-\(p\) group and \(a\in\mathbb Z_p\),
the notation \(b^a\) means the continuous extension of integer
powers in the procyclic subgroup \(\overline{\langle b\rangle}\).
If \(b\) and \(c\) commute, continuity of integer powers gives
\((bc)^a=b^ac^a\). Every abelian pro-\(p\) group is a compact
\(\mathbb Z_p\)-module, and multiplication by any element of
\(\mathbb Z_p^\times\) is an automorphism of that module.

\begin{lemma}[Tame eigen-element lifting]
\label{lem-ihara-tame-eigen-element-lift}
\label{lem:tame-eigen-element-lift}
Let a finite group \(\Delta\), of order prime to \(p\), act
continuously by automorphisms on a nilpotent pro-\(p\) group \(B\).
Let \(\pi:B\twoheadrightarrow V\) be a continuous equivariant
homomorphism to an abelian pro-\(p\) group. Suppose that
\(\chi:\Delta\to\mathbb Z_p^\times\) is a character and
\(v\in V\) satisfies
\[
 \delta(v)=\chi(\delta)v\qquad(\delta\in\Delta).
\]
There is an element \(g\in B\) such that
\[
 \pi(g)=v,\qquad
 \delta(g)=g^{\chi(\delta)}\qquad(\delta\in\Delta).
\]
\end{lemma}

\sourcecredit{The statement, with a proof by the same two steps, is \cite[Lemma~6.1, p.~26]{AndersonIharaFiniteX2026}; it adapts the nonabelian eigen-element construction of Sharifi \cite[arXiv version, \S2, Lemma~4]{SharifiRelationships2002} to the integral nilpotent setting.
The proof uses an integral character projector and successive
central-kernel averages. The averaging mechanism is the classical
prime-to-\(p\) finite-group cohomology argument
\cite[II, Proposition~1.30 and Corollary~1.31, p.~70]{MilneCFT};
the full integral lifting through the nilpotent tower is proved here.}

\begin{proof}
Write \(m=|\Delta|\), so \(m^{-1}\in\mathbb Z_p\).
For every compact \(\mathbb Z_p[\Delta]\)-module \(M\), define
the continuous endomorphism
\[
 e_\chi=\frac1m\sum_{\eta\in\Delta}
                 \chi(\eta)^{-1}\eta.
\]
Reindexing this finite sum shows
\(\delta e_\chi=\chi(\delta)e_\chi\) for every
\(\delta\in\Delta\). On an element of character \(\chi\),
each summand \(\chi(\eta)^{-1}\eta\) acts as the identity;
thus \(e_\chi\) fixes that element. These assertions also show
that \(e_\chi\) is a projector, with image exactly the
\(\chi\)-eigensubmodule.

Let \(\Gamma_1B=B\) and
\(\Gamma_{j+1}B=\overline{[B,\Gamma_jB]}\).
All these subgroups are closed and characteristic. Since \(B\)
is nilpotent, \(\Gamma_{c+1}B=1\) for some finite \(c\).
The assertion is immediate for \(B=1\), so take \(c\geq1\).
Because \(V\) is abelian, \(\pi\) factors through an
equivariant surjection \(B/\Gamma_2B\twoheadrightarrow V\).
Choose an element \(a\) of this abelianization above \(v\).
The class \(a_\chi=e_\chi a\) is a \(\chi\)-eigenclass
and still maps to \(v\), since \(e_\chi v=v\).
This settles the case \(c=1\) and supplies the first class
for the general case.

We prove the exact lifting step for a central extension
\[
 1\longrightarrow C\longrightarrow E
   \longrightarrow D\longrightarrow1
\]
of pro-\(p\) groups with compatible \(\Delta\)-actions,
where \(C\) is central in \(E\). Suppose that
\(\bar u\in D\) satisfies
\(\delta(\bar u)=\bar u^{\chi(\delta)}\) for every
\(\delta\). Choose a lift \(u\in E\). There is a unique
\(k_\delta\in C\) with
\[
 \delta(u)=k_\delta u^{\chi(\delta)}.
\]
We write the abelian group \(C\) additively when calculating
its coefficients; a product \(cu\) denotes its ordinary group
product in \(E\). Centrality and the power identity above give
\[
 k_{\delta\eta}=\delta(k_\eta)
                        +\chi(\eta)k_\delta.
\]
Set
\[
 b_\delta=\chi(\delta)^{-1}k_\delta,
 \qquad \delta\star c=\chi(\delta)^{-1}\delta(c)
 \quad(c\in C).
\]
The second formula is a \(\Delta\)-action on \(C\), since
the scalar character commutes with the original action. Dividing
the preceding identity by
\(\chi(\delta\eta)=\chi(\delta)\chi(\eta)\) gives
\[
 b_{\delta\eta}=b_\delta+\delta\star b_\eta.
\]
Define the finite average
\[
 c=\frac1m\sum_{\eta\in\Delta}b_\eta\in C.
\]
Summing the cocycle identity over \(\eta\), and using that
\(\eta\mapsto\delta\eta\) permutes \(\Delta\), yields
\[
 mc=mb_\delta+m(\delta\star c),
 \qquad b_\delta=c-\delta\star c.
\]
Consequently
\[
 \delta(c)+k_\delta-\chi(\delta)c=0.
\]
The element \(u'=cu\) therefore has zero error:
\[
 \delta(u')=\delta(c)k_\delta u^{\chi(\delta)}
           =c^{\chi(\delta)}u^{\chi(\delta)}
           =(u')^{\chi(\delta)}.
\]
It is a lift of the same element \(\bar u\), proving the
central lifting step. Here the equality in the middle is written
in the multiplicative group \(E\); it is precisely the additive
zero-error identity in \(C\).

For \(j=2,\ldots,c\), apply this step to
\[
 1\longrightarrow \Gamma_jB/\Gamma_{j+1}B
 \longrightarrow B/\Gamma_{j+1}B
 \longrightarrow B/\Gamma_jB\longrightarrow1.
\]
The kernel is central, and the extension is equivariant because
all terms of the lower central series are characteristic.
Starting from \(a_\chi\), this finite induction gives an
eigen-element in \(B/\Gamma_{c+1}B=B\). Every correction is
made in the kernel of the projection to the previous quotient,
so the final element still maps to \(v\).

All divisions used in the proof are by \(m\) or by values of
\(\chi\), hence by units of \(\mathbb Z_p\). Such division
is valid on every abelian pro-\(p\) kernel, including its
torsion subgroup. The argument requires no additional torsion
or finite-generation hypothesis.
\end{proof}
\space
\section{The finite-length kernels at two}
\label{sec:two-length-kernels}

Let \(\Omega_2/\mathbb Q\) be the maximal pro-two extension unramified
at all odd primes, with complexification at the real place permitted.
Write
\[
 H_2=\operatorname{Gal}(\Omega_2/\mathbb Q(\mu_{2^\infty})).
\]
Let \(\mathcal U_2\) be the prounipotent radical of the rational
Zariski closure of the actual outer action on the pro-unipotent
fundamental group of \(\mathbb P^1-\{0,1,\infty\}\), over \(\mathbb Q_2\).
Arithmetic weight \(m\) means weight \(-2m\) for the usual weight
cocharacter. All closures of abstract subgroups below are taken in
their indicated profinite topology. In a complete Lie algebra, a
lower-central ideal also means its closure for the weight topology.

We use two already established inputs, and specify the compatibility
that matters. First, the actual arithmetic isomorphism of
Theorem~\ref{thm:aq-protwo-exact-native-image} identifies
\(\operatorname{Gal}(\Omega_2/\mathbb Q)\) with \(J_2\), preserving the
cyclotomic multiplier. Thus it identifies \(H_2\) with \(M_2\).
Theorems~\ref{thm:aq-normalized-global-protwo-kernel} and
\ref{thm:aq-protwo-native-c}, with their complete group constructions,
give a convergent free pro-two basis
\[
 z_3,z_5,z_7,\ldots
\]
of this very source. The element \(z_j\) has arithmetic weight at
least \(j\), and its first symbol \(P_j\) is a free generator of
the integral graded Ihara Lie algebra. The Hall brackets in the
\(P_j\), of each fixed total arithmetic weight, form its integral
basis. These statements concern the actual arithmetic map, rather
than an unspecified abstract isomorphism of free groups.

Second, the graded comparison of Hain--Matsumoto identifies
the rational graded Lie algebra of this same outer-image radical
with the rationalization of the actual outer filtration:
\begin{equation}\label{eq:two-length-rational-interface}
 \operatorname{gr}^{\mathrm{wt}}_m\operatorname{Lie}(\mathcal U_2)
 \simeq
 \operatorname{gr}^{I}_m
       \operatorname{Gal}(\Omega_2/\mathbb Q)\otimes_{\mathbb Z_2}\mathbb Q_2,
 \qquad m>0.
\end{equation}
Here \(I^m\) is the kernel of the outer action on the quotient of
the geometric group by its \((m+1)\)-st lower-central term.
The precise primary inputs are
\citet[Section~8.3, Proposition~8.3, especially (1), (3), (4), (8),
and Theorem~8.4, printed p.~150]{C5AHainMatsumoto2003}.
The hypothesis holds because the three punctures are rational,
so \(H^1_{\mathrm{et}}(X_{\overline{\mathbb Q}},\mathbb Q_2(1))\)
is a trivial two-dimensional module. The integral Hall generators
already proved in this book
provide the rational generators required below.

For clarity, the based and outer filtrations in this use of
\eqref{eq:two-length-rational-interface} coincide. If the first
nonzero homogeneous part of the normalized conjugator is \(A\)
of weight \(m\geq3\), its infinitesimal action has
\[
 D_A(S)=0,\qquad D_A(T)=[T,A].
\]
If this were inner, its inner generator of degree \(m\) would
commute with \(S\). In the free associative algebra the centralizer
of \(S\) consists of polynomials in \(S\): comparison of the first
or last letter in \(SQ=QS\) proves this directly. Its primitive
Lie subspace is the line spanned by \(S\); a primitive power
\(S^m\) with \(m>1\) is impossible in characteristic zero, by its
coproduct. The inner generator is therefore zero. The same
centralizer argument with \(T\) then forces \(A=0\), a
contradiction. Consequently a first nonzero based symbol cannot
disappear in the outer filtration. This also verifies the index
convention: a conjugator of degree \(m\) first changes a geometric
generator in degree \(m+1\).

Put \(\mathfrak u=\operatorname{Lie}(\mathcal U_2)\), with its
complete, separated positive arithmetic-weight filtration. For
\(n\geq1\), let
\[
 \mathfrak u_{\leq n}
   =\mathfrak u/\overline{\gamma_{n+1}\mathfrak u},
 \qquad
 \mathcal U_{2,\leq n}=\exp(\mathfrak u_{\leq n}).
\]
This is the quotient by generator length greater than \(n\).
The identification with generator length will be justified below;
it is independent of the particular free generators chosen.

\begin{theorem}[Finite-length kernels at two]
\label{thm:two-length-kernels}
\label{thm-ihara-two-length}
For every \(n\geq1\), the actual map satisfies
\[
 \ker\!\left(H_2\longrightarrow
                  \mathcal U_{2,\leq n}(\mathbb Q_2)\right)
       =\gamma_{n+1}(H_2).
\]
Its compact image is topologically isomorphic to
\(H_2/\gamma_{n+1}(H_2)\), which is torsion-free and has
nilpotency class exactly \(n\). These kernels have trivial
intersection. The fixed field of the kernel of the full pro-two
outer action is consequently \(\Omega_2\).
\end{theorem}
\sourcecredit{The source statement and the arithmetic-measure alternative are in
\cite[Theorem~1.2]{AndersonIharaSuccessor2026}. The component results used by the first
proof are Theorems~\ref{thm:aq-protwo-exact-native-image},
\ref{thm:aq-normalized-global-protwo-kernel} and
\ref{thm:aq-protwo-native-c}, and the complete Magnus and Hall arguments
in Sections~\ref{nabmix:hall} and~\ref{nabmix:weighted-free}, with their
source credits. The actual rational outer-image comparison is
\citet[Section~8.3, Proposition~8.3 and Theorem~8.4 with their
proofs]{C5AHainMatsumoto2003}.}

\begin{proof}\label{proof:two-length-kernels}
\textbf{The topology of the convergent free basis.}\quad
Write \(F=H_2=M_2\). For \(r\geq1\), let \(F_r\) be free pro-two
on \(z_3,z_5,\ldots,z_{2r+1}\), and let \(\pi_r:F\to F_r\)
kill all the subsequent generators. The established convergent-basis
construction gives
\begin{equation}\label{eq:two-length-free-limit}
 F\simeq\varprojlim_rF_r.
\end{equation}
There is a useful direct check of its topology. In every finite
continuous quotient of \(F\), all sufficiently late basis elements
are trivial because \(z_j\to1\). The quotient therefore factors
through some \(\pi_r\). These finite quotients both separate points
and give the original topology. In particular, no assertion below
uses the unrestricted free pro-two group on an infinite discrete
set of generators.

For every \(d\geq1\), the closed lower-central terms satisfy
\begin{equation}\label{eq:two-length-central-limit}
 \gamma_d(F)
   =\bigcap_r\pi_r^{-1}(\gamma_d(F_r)).
\end{equation}
Indeed, a continuous surjection sends the closed subgroup generated
by commutators of length \(d\) onto the corresponding closed
subgroup of its quotient. Hence the inclusion from left to right
holds. If \(g\notin\gamma_d(F)\), the closedness of the latter
subgroup gives a finite quotient separating its image from that
of \(g\). This finite quotient factors through \(F_r\) for some
\(r\), contradicting membership in the right-hand side. This
proves equality and its required topological meaning.

\paragraph{The standard rational Magnus map.}
Let \(X_j\), for odd \(j\geq3\), be formal noncommuting letters
of arithmetic weight \(j\). Write
\[
 \widehat L_{\mathbb Q_2}
   =\prod_{m\geq1}L_{\mathbb Q_2}(X_3,X_5,\ldots)_m
\]
for the weight completion of their free Lie algebra. There are
only finitely many associative words, and hence finitely many
Hall brackets, in any bounded arithmetic weight. Thus each factor
is finite dimensional. The coefficient topology on finite weight
quotients is its usual two-adic vector-space topology. The
corresponding complete associative algebra is defined in the same
way.

The standard rational Magnus homomorphism is
\begin{equation}\label{eq:two-length-standard-map}
 \jmath:F\longrightarrow\exp(\widehat L_{\mathbb Q_2}),
 \qquad z_j\longmapsto\exp(X_j).
\end{equation}
One construction begins with the integral Magnus substitution
\(z_j\mapsto1+U_j\) for the convergent weighted alphabet, as
proved in Section~\ref{nabmix:weighted-free}. Substitute
\(U_j=\exp(X_j)-1\) afterwards. In every finite weight this
substitution uses finitely many rational coefficients, so is
continuous on the compact integral coefficient lattice. Its
inverse substitution is \(X_j=\log(1+U_j)\). For ordinary
words, the logarithm is a Lie polynomial in each finite degree,
by the finite Baker--Campbell--Hausdorff identities. Passing to
coefficient limits preserves the finite-dimensional Lie
subspace. This proves that the image belongs to the displayed
exponential group and constructs the continuous homomorphism.

Let \(L_{\geq d}\) denote the closed subspace of
\(\widehat L_{\mathbb Q_2}\) spanned by Lie words containing at
least \(d\) letters. Then
\begin{equation}\label{eq:two-length-lie-length}
 L_{\geq d}=\overline{\gamma_d\widehat L_{\mathbb Q_2}}.
\end{equation}
Every such Lie word is an iterated bracket of its letters, so lies
in the indicated lower-central ideal; conversely a bracket of
\(d\) positive-length elements has length at least \(d\).
Finite sums are dense on both sides, since the completion is by
weight and each weight is finite dimensional. This proves the
equality. Thus generator length is the intrinsic closed
lower-central filtration of the complete free Lie algebra.

\paragraph{Hall coordinates detect the lower-central layers.}
For a finite free alphabet, the integral Hall collection argument
of Section~\ref{nabmix:hall} gives unique coordinates
\[
   \prod_{\operatorname{len}(b)\leq n}b^{a_b},
   \qquad a_b\in\mathbb Z_2,
\]
in the free pro-two quotient of class \(n\). Here \(b\) ranges
over its finitely many basic Hall commutators of ordinary
commutator length at most \(n\). The length in this sentence is
not the arithmetic weight assigned to each generator.

We recall why these coordinates give a rationally faithful map,
including at the prime two. Integral commutator identities collect
an ordinary word modulo length \(n+1\). At each successive length
the corresponding commutators are central; antisymmetry and
Jacobi straighten them into the Hall family. Their Lie
polynomials have distinct Lyndon leading words with coefficient
one, hence are integrally independent. The collection polynomials
are integral binomial polynomials and extend continuously to
two-adic exponents. The truncated integral Magnus rings separate
the resulting coordinates, and their compact closures give the
pro-two quotient. This proves the stated existence and uniqueness
without dividing any integral coordinate by two.

For a basic Hall group commutator \(b\) of length \(d\), the
formal rational logarithm has the form
\[
 \log\jmath(b)=b^{\mathrm{Lie}}+
                \{\text{terms of length greater than }d\}.
\]
This follows by induction from the first term of
\(\log(e^Ae^Be^{-A}e^{-B})=[A,B]+\cdots\).
Moreover \(\log\jmath(b^a)=a\log\jmath(b)\) for
\(a\in\mathbb Z_2\), first for ordinary integers and then
by continuity. If a nonidentity collected class has first
nonzero Hall coordinates in length \(d\leq n\), its logarithm
in that length is
\[
 \sum_{\operatorname{len}(b)=d}a_b b^{\mathrm{Lie}}\ne0.
\]
Independence remains true over \(\mathbb Q_2\), and the natural
inclusion \(\mathbb Z_2\hookrightarrow\mathbb Q_2\) is injective.
This reasoning permits even and highly divisible coefficients;
no reduction modulo two is being used as a faithfulness test.

It follows for every \(F_r\) that
\[
 \ker\!\left(F_r\longrightarrow
       \exp(\widehat L_{\mathbb Q_2}(X_3,\ldots,X_{2r+1})/
                           L_{\geq n+1})\right)
       =\gamma_{n+1}(F_r).
\]
The projections killing the late generators commute with
\(\jmath\). If \(g\notin\gamma_{n+1}(F)\), equation
\eqref{eq:two-length-central-limit} supplies an \(r\) for
which \(\pi_r(g)\) survives, and this finite-alphabet rational
map detects it. The opposite inclusion follows because a group
commutator of length \(n+1\) has logarithm in
\(L_{\geq n+1}\). We have therefore proved the full
countable-alphabet statement
\begin{equation}\label{eq:two-length-standard-kernel}
 \ker\!\left(F\xrightarrow{\jmath}
      \exp(\widehat L_{\mathbb Q_2}/L_{\geq n+1})\right)
       =\gamma_{n+1}(F).
\end{equation}

\paragraph{Triangular comparison with the actual outer action.}
Let \(\iota:F\to\mathcal U_2(\mathbb Q_2)\) be the actual
outer-action map, and put
\[
 Z_j=\log\iota(z_j)\in\mathfrak u.
\]
The logarithm does not change the first nonzero weight of a
unipotent element. Under
\eqref{eq:two-length-rational-interface}, the first symbol
of \(Z_j\) is exactly the rationalized actual symbol \(P_j\).
Consequently \(Z_j\) has weight at least \(j\), and these
first symbols freely generate the graded Lie algebra of
\(\mathfrak u\): this is precisely the established integral Hall
basis statement, followed by scalar extension to \(\mathbb Q_2\).

The universal substitution
\begin{equation}\label{eq:two-length-triangular-map}
 \Theta:\widehat L_{\mathbb Q_2}\longrightarrow\mathfrak u,
 \qquad X_j\longmapsto Z_j
\end{equation}
is well defined and continuous. In each bounded weight it is an
ordinary polynomial substitution with finitely many variables.
Its associated-graded map sends the Hall basis in the \(X_j\)
to the Hall basis in the \(P_j\), so is an isomorphism in every
weight. It follows that \(\Theta\) itself is an isomorphism of
complete filtered Lie algebras. Here is the full completeness
argument. If an element of its kernel were nonzero, its least
nonzero weight would have a nonzero image under the associated
graded map, a contradiction. To obtain a preimage of any element
of \(\mathfrak u\), solve successively for its least remaining
weight using the inverse graded map. The successive corrections
have weights tending to infinity, so their sum converges and
maps to the prescribed element. The same construction on each
finite weight quotient is a finite-dimensional triangular linear
inverse, hence is continuous for the two-adic coefficient
topology. Thus the inverse on the projective limit is also
continuous.

An isomorphism of complete Lie algebras carries their intrinsic
closed lower-central ideals onto each other. By
\eqref{eq:two-length-lie-length}, it follows that
\begin{equation}\label{eq:two-length-triangular-length}
 \Theta(L_{\geq d})=\overline{\gamma_d\mathfrak u}
 \qquad(d\geq1).
\end{equation}
In particular, changing from the chosen homogeneous free
generators to the actual inhomogeneous logarithms cannot alter
the generator-length quotient. Higher arithmetic-weight
corrections may have different bracket lengths, but the
isomorphism and its inverse preserve the entire lower-central
filtration. This is the point at which mere generation of a
graded vector space would not have sufficed: the free graded
Hall basis and the complete triangular inverse are both used.

The continuous homomorphisms \(\iota\) and
\(\exp(\Theta)\circ\jmath\) agree on each \(z_j\), by their
definitions. They therefore agree on the dense subgroup of
ordinary words and, by continuity, on \(F\):
\begin{equation}\label{eq:two-length-map-identity}
 \iota=\exp(\Theta)\circ\jmath.
\end{equation}
Exponential and logarithm here can be taken on every finite
weight nilpotent quotient; their finite polynomial identities
are compatible with all the projections. Equations
\eqref{eq:two-length-standard-kernel},
\eqref{eq:two-length-triangular-length}, and
\eqref{eq:two-length-map-identity} prove the asserted
kernel equality for every \(n\).

\paragraph{Compactness, torsion and exact class.}
The domain \(F/\gamma_{n+1}(F)\) is compact. The rational
target is Hausdorff for the projective limit of its
finite-weight two-adic topologies. The continuous injection
just proved is consequently a homeomorphism onto its compact
image.

Every exponential group over a complete positive-weight Lie
algebra in characteristic zero is torsion-free: if
\((\exp A)^a=1\) for a positive ordinary integer \(a\), then
\(aA=0\), first in each finite-weight quotient and then in
the limit, whence \(A=0\). Thus the compact image, and its
identified source quotient, are torsion-free. They have class
at most \(n\) by the kernel equality. For \(n\geq2\), the
length-\(n\) commutator with Lie first term
\[
  \operatorname{ad}(X_3)^{n-1}(X_5)
\]
survives in the standard quotient. Its coefficient of
\(X_3^{n-1}X_5\) is one, so it is nonzero. Its image under
\(\Theta\) also survives. For \(n=1\), the image of \(z_3\)
is already nonzero. The class is therefore exactly \(n\).

\paragraph{The intersection and the field.}
The closed lower-central series of any pro-two group has
trivial intersection when its finite quotients separate
points: every finite two-group is nilpotent, so an element
in every lower-central term maps to one in every finite
quotient. For completeness, finite two-groups have a
nontrivial center by the class equation, and induction on
their order proves nilpotence. Applying this to \(F\) gives
\[
   \bigcap_{n\geq1}\gamma_{n+1}(F)=1.
\]

Finally, the actual pro-two outer action factors through
\(\operatorname{Gal}(\Omega_2/\mathbb Q)\), by the established
arithmetic factorization. An element in its kernel has
trivial action on first homology, hence has cyclotomic
multiplier one and belongs to \(H_2\). Its image under
every rational outer quotient \(\mathcal U_{2,\leq n}\)
is one. The kernel equality and the just-proved intersection
force that element to be the identity in
\(\operatorname{Gal}(\Omega_2/\mathbb Q)\). Conversely an
absolute Galois element fixing \(\Omega_2\) acts trivially
by the same factorization. The kernel therefore fixes
exactly \(\Omega_2\), as asserted.
\end{proof}

\subsection{An alternative through arithmetic measures and odd moments}
\label{subsec:two-length-measure-method}

The following argument uses the arithmetic orbit and analytic moment-separation method of \cite[\S6]{AndersonIharaSuccessor2026}.
It uses free generators indexed by a compact orbit rather than
the arithmetic-weight basis used in the preceding proof. Its
primary source interfaces are the arithmetic free-product
criterion of \citet[Definition~0(iv), Theorem~2 and its proof,
pp.~1--3]{GrasJaulent2009}; the rational outer-image comparison
of \citet[Section~8.3, Proposition~8.3 and Theorem~8.4 with
their proofs]{C5AHainMatsumoto2003}; and the free odd-generation
consequence explained by \citet[Section~2.1 and Section~2.3,
Theorem~2.1 with the following paragraph]{BrownDeligneIhara2019}.
The underlying proof of the motivic result is
\citet[pp.~949--950, Theorem~1.1 and the following paragraph,
Section~1.1]{BrownMixedTate2012}. Brown's Theorem~1.1 is the
multiple-zeta-value basis theorem; the indicated following
discussion supplies its Deligne--Ihara consequence.

\begin{proof}[Alternative proof by measures and odd moments]
\label{proof:two-length-kernels-measures}
\textbf{The arithmetic free orbit.}\quad
Put \(P_2=\operatorname{Gal}(\Omega_2/\mathbb Q)\). The
Gras--Jaulent criterion applies to \(\mathbb Q\). Indeed, a
rational number whose valuations at all odd primes are even
has square class \(\varepsilon2^e\), with
\(\varepsilon\in\{1,-1\}\) and \(e\in\{0,1\}\). If it is
a square in \(\mathbb Q_2\), its valuation first forces
\(e=0\), and the nonsquareness of \(-1\) in \(\mathbb Q_2\)
forces \(\varepsilon=1\). The two-primary roots of unity of
\(\mathbb Q\) and \(\mathbb Q_2\) both have two-rank one.
The cited criterion and theorem therefore give the marked
free product
\[
 P_2=\langle c\rangle*_{\mathrm{pro}\text{-}2}
                         \langle\gamma\rangle
       \simeq C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2,
\]
where \(c\) is complex conjugation. This is also the established
actual arithmetic group of
Theorem~\ref{thm:aq-protwo-exact-native-image}.

The cyclotomic character is onto \(\mathbb Z_2^\times\).
Starting with a free generator of the infinite factor,
replace it by its product with \(c\) if its cyclotomic sign
modulo four is wrong, and then take an odd two-adic power.
One obtains the normalization
\[
 \chi(c)=-1,\qquad\chi(\gamma)=5.
\]
These changes preserve the marked free-product isomorphism:
their inverse changes are continuous Nielsen substitutions
and inverse odd powers. Since the induced map
\(C_2\times\mathbb Z_2\to\mathbb Z_2^\times\) is an
isomorphism, \(H_2=\ker\chi\).

The subgroup
\(P_2^+=\ker(\chi\bmod4)\) is free pro-two on
\(\gamma,c\gamma c\), and hence on \(\gamma,h\), where
\[
 h=c\gamma c\gamma^{-1},\qquad
 h_x=\gamma^xh\gamma^{-x}\quad(x\in\mathbb Z_2).
\]
For a direct verification of the first basis, let the
involution interchange the generators of a rank-two free
pro-two group. Its semidirect product with that involution
has exactly the universal property of
\(C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2\). Its index-two
kernel is the indicated free group.

For \(r\geq1\), quotient \(P_2^+\) by the closed normal
subgroup generated by \(\gamma^{2^r}\). The quotient is
\(C_{2^r}*_{\mathrm{pro}\text{-}2}\mathbb Z_2\), and its
kernel \(H_{2,r}\) over \(C_{2^r}\) is free pro-two on
\(h_i\), for \(i\in\mathbb Z/2^r\). The same
semidirect-product universal property proves this assertion:
the cyclic group permutes the \(2^r\) free generators.
The image of \(H_2\) is all of \(H_{2,r}\), since it
contains these generators.

The decreasing killed normal subgroups have trivial
intersection. Every finite two-group quotient of \(P_2^+\)
kills \(\gamma^{2^r}\) for all sufficiently large \(r\).
Compactness then identifies the inverse limit with
\(P_2^+\), and identifies its kernel over
\(\varprojlim_rC_{2^r}=\mathbb Z_2\) with \(H_2\):
\begin{equation}\label{eq:two-length-orbit-source}
\csname ltx@label\endcsname{eq-ihara-two-inverse-source}
 H_2\simeq\varprojlim_rH_{2,r}.
\end{equation}
The transitions fold the generators by reduction of their
indices. The compact orbit \(\{h_x:x\in\mathbb Z_2\}\)
therefore topologically generates \(H_2\).

\paragraph{The measure-valued Magnus map.}
The finite-rank integral Magnus maps send \(h_i\) to
\(1+X_i\). They are injective: modulo two one may evaluate
the variables in every finite two-group algebra. Its
augmentation ideal is nilpotent, by induction using a
central involution \(z\), the relation \((z-1)^2=0\),
and the quotient by \(\langle z\rangle\). Thus every finite
group quotient is recovered by the substitution, and an
element with zero Magnus series is the identity.

In homogeneous degree \(j\), the inverse limit of these
Magnus coefficient modules is
\[
 \mathcal M_j
   =\varprojlim_r\mathbb Z_2[(\mathbb Z/2^r)^j]
   =\mathbb Z_2[[\mathbb Z_2^j]].
\]
It is the module of bounded integral measures on
\(\mathbb Z_2^j\). Multiplication is the ordered external
product of measures. We obtain an injective homomorphism
\begin{equation}\label{eq:two-length-measure-magnus}
\csname ltx@label\endcsname{eq-ihara-two-measure-magnus}
 \mathcal T:H_2\longrightarrow1+\prod_{j\geq1}\mathcal M_j,
 \qquad \mathcal T(h_x)=1+\delta_x.
\end{equation}
Indeed its projection at each finite \(r\) is the
corresponding injective Magnus map, and
\eqref{eq:two-length-orbit-source} separates points.

The precise lower-central interpretation is
\begin{equation}\label{eq:two-length-measure-central}
 g\in\gamma_{n+1}(H_2)
 \quad\Longleftrightarrow\quad
 \mathcal T(g)-1\text{ has zero coefficients in degrees }
                         1,\ldots,n.
\end{equation}
For finite rank this is the integral Hall-coordinate
argument already proved in Section~\ref{nabmix:hall}:
the first nonzero lower-central layer embeds by its
independent Hall Lie polynomials in the tensor algebra.
Equivalently it is the completed free-Lie theorem of
\citet[Section~2.1--2.5, Theorem~2.1 and its proof,
author pp.~4--5]{KochKukkukLabute1998}, used at this
precise scope. The maps \(H_2\to H_{2,r}\) send each
closed lower-central subgroup onto the corresponding one.
Intersecting its products with the decreasing projection
kernels recovers that compact subgroup. This proves
\eqref{eq:two-length-measure-central} on the inverse limit.

\paragraph{The actual odd moments.}
The actual pro-two outer action factors through \(P_2\).
One may either use the established arithmetic factorization
or check the pro-two assertion directly. Its mod-two
Frattini action is trivial. For a finite two-group, the
automorphisms trivial on a fixed Frattini basis act freely
on the generating lift tuples of that basis, a set of
two-power cardinality; their group is therefore a
two-group. Characteristic finite quotients give the
pro-two outer image. Good reduction at each odd prime
gives the unramified factorization. This argument uses
the actual action, not merely a presumed abstract
unipotent representation.

Hain--Matsumoto's actual-image theorem makes the
cyclotomic kernel Zariski dense in \(\mathcal U_2\).
Brown's free odd-generation consequence gives a free
graded generator \(s_m\) in each odd arithmetic weight
\(m\geq3\). Choose homogeneous lifts using a Levi
splitting, whose existence is supplied by
\citet[Lemma~3.7]{C5AHainMatsumoto2003}. Their free
weight-completed Lie algebra maps isomorphically to
\(\mathfrak u\): an isomorphism on each associated
graded piece is an isomorphism on every finite weight
truncation, and hence on their inverse limit. This
rational description can also be obtained from the integral Hall symbols as in the first proof.

Let \(\ell_m:\mathcal U_2\to\mathbb Q_2(m)\) be the
weight-\(m\) coordinate of its abelianization, and put
\(b_m=\ell_m(\iota(h))\). Conjugation by \(\gamma\)
acts on this coordinate by \(5^m\). Its possible
unipotent part acts trivially on the abelianization,
so for every \(x\in\mathbb Z_2\),
\begin{equation}\label{eq:two-length-odd-orbit-coordinate}
 \ell_m(\iota(h_x))=b_m5^{mx}.
\end{equation}
Here \(5^x\) is the continuous two-adic exponential
on \(\mathbb Z_2\). The scalar \(b_m\) is nonzero.
Otherwise \(\ell_m\) would vanish on the generating
orbit, then on \(H_2\), and then on its Zariski
closure \(\mathcal U_2\), contradicting the nonzero
free abelian generator in that weight.

In the complete tensor algebra on the \(s_m\), substitute
\(Y_x=\iota(h_x)-1\) for \(\delta_x\) in
\eqref{eq:two-length-measure-magnus}. This is a genuine
continuous substitution. In every finite target weight
only finitely many Magnus degrees contribute, and each
coefficient is the integral of a continuous
\(\mathbb Q_2\)-valued function on a compact power of
\(\mathbb Z_2\). Such a function is bounded. Multiplying
by one fixed two-adic scalar for this coefficient makes
it integral, and uniform locally constant approximation
defines its integral. For an integral bounded measure,
the integral has norm at most the uniform norm of the
function. This proves continuity and the independence
of the approximation. The product rule follows first
on locally constant rectangles and then by uniform
approximation. Thus substitution is multiplicative.
It agrees with the actual action on all \(h_x\), and
therefore on \(H_2\). No denominator bound uniform
over all target weights is needed.

If \(g\notin\gamma_{n+1}(H_2)\), let
\(j\leq n\) be its first nonzero Magnus degree and
write \(0\ne\mu\in\mathcal M_j\) for that coefficient.
If the actual image of \(g\) were trivial in
\(\mathcal U_{2,\leq n}\), the coefficient of every
ordered word \(s_{m_1}\cdots s_{m_j}\), with the
\(m_i\geq3\) independently odd, would give
\begin{equation}\label{eq:two-length-moment-vanishing}
\csname ltx@label\endcsname{eq-ihara-two-vanishing-moments}
 \left(\prod_{i=1}^j b_{m_i}\right)
       \int_{\mathbb Z_2^j}\prod_{i=1}^j5^{m_ix_i}\,d\mu(x)=0.
\end{equation}
The lower Magnus degrees vanish by choice of \(j\),
and the higher degrees have larger generator length.
In degree \(j\), only the length-one terms of each
\(Y_x\) contribute. These are exactly the coordinates
in \eqref{eq:two-length-odd-orbit-coordinate}. Since
each \(b_{m_i}\ne0\), its product can be cancelled
separately in every equation.

\paragraph{Amice injectivity and the accumulating odd grid.}
The Amice transform of the integral measure is
\[
 A_\mu(T_1,\ldots,T_j)
   =\int_{\mathbb Z_2^j}
           \prod_{i=1}^j(1+T_i)^{x_i}\,d\mu(x)
       \in\mathbb Z_2[[T_1,\ldots,T_j]].
\]
It determines \(\mu\). One proof is that its
coefficients are the integrals of products of binomial
polynomials, the multivariate Mahler basis of continuous
functions. An elementary algebraic proof also keeps
track of the precise completed lattice. For one
variable, the measures modulo \(2^k\) at level \(r\)
form
\[
 (\mathbb Z/2^k)[C_{2^r}]
  \simeq\mathbb Z_2[T]/(2^k,(1+T)^{2^r}-1).
\]
These ideals are cofinal with the powers of \((2,T)\).
In one direction, the coefficients
\(\binom{2^r}{a}\) and the large degree of the last
term show that \((1+T)^{2^r}-1\) tends to zero in
the \((2,T)\)-adic topology; explicitly, for
\(0<a<2^r\), its term has value
\(v_2\binom{2^r}{a}+a\geq r-v_2(a)+a\), which tends
uniformly to infinity as \(r\to\infty\).
In the other direction, at a fixed \((r,k)\), the
augmentation variable is nilpotent modulo two and
two is nilpotent, so \((2,T)\) is nilpotent in the
finite quotient. Passing to the inverse limit gives
\(\mathbb Z_2[[\mathbb Z_2]]\simeq\mathbb Z_2[[T]]\).
The same argument in each variable gives the displayed
multivariable Amice isomorphism, with a point measure
at \(x\) sent to \((1+T)^x\).

Equation~\eqref{eq:two-length-moment-vanishing} now
says that \(A_\mu\) vanishes at every tuple
\(T_i=5^{m_i}-1\). In particular, take
\(m_i=1+2^{r_i}\), with \(r_i\geq1\). These are
allowed odd weights, and the distinct points
\[
  a_r=5^{1+2^r}-1
\]
converge to \(4\), strictly inside the open two-adic
unit disc. We give the local analytic identity argument
in full. If
\(F(T)=\sum_{a\geq0}c_aT^a\), with bounded integral
coefficients, write its convergent expansion at four as
\[
 F(4+Z)=\sum_{b\geq0}d_bZ^b,\qquad
 d_b=\sum_{a\geq b}c_a\binom ab4^{a-b}.
\]
The coefficients \(d_b\) are again integral and
bounded. Translation by four is invertible, its inverse
being translation by minus four; both substitutions
converge coefficientwise. Hence a nonzero \(F\) has
a first nonzero \(d_b\). For a nonzero \(Z\) with
\(\lvert Z\rvert_2<\lvert d_b\rvert_2\), its first
nonzero term strictly dominates every later term, and
\(F(4+Z)\ne0\). Infinitely many distinct zeros tending
to four are therefore impossible unless \(F=0\).

Apply this argument first in \(T_1\), with all the
other variables fixed at grid points. The resulting
one-variable series is zero, so every coefficient in
\(T_1\), itself a bounded power series in the remaining
variables, vanishes on their grid. Repeating this
coefficient argument in \(T_2,\ldots,T_j\) gives
\(A_\mu=0\). Amice injectivity yields \(\mu=0\), the
required contradiction. This proves the nontrivial
inclusion in the kernel equality. The reverse one
follows from functoriality of lower-central series.

\paragraph{The remaining clauses.}
Compactness identifies the source quotient with its
actual image. Its lower-central factors are completed
free \(\mathbb Z_2\)-Lie modules, and so are
torsion-free; induction through the finite central
series proves that the quotient is torsion-free.
There are at least two independent generators, and
their nonzero iterated Hall brackets give exact class
\(n\). The injective Magnus map gives a nonzero
finite first degree to every nonidentity element,
so the lower-central kernels have trivial
intersection. An element in the full outer kernel
has cyclotomic character one and lies in \(H_2\);
all its rational length images are trivial, and
the kernel equality forces it to be the identity.
The factorization through \(\Omega_2\) then gives
the asserted fixed field. This completes the
arithmetic-measure proof of every clause.
\end{proof}
\space
\section{Integral outer filtrations and Newton generators}
\label{sec:integral-newton-basis}

Generator displacements, saturated inner derivations, and integral
Magnus--Hall coordinates identify the filtration; a parity-corrected
Newton recursion then prescribes the abelian classes of its generators.

We retain the actual arithmetic group \(H_2\), its faithful map
\(\rho:H_2\longrightarrow\mathcal U_2(\mathbb Q_2)\), and the
arithmetic-weight convention of Section~\ref{sec:two-length-kernels}.
In particular, \(H_2\) is the cyclotomic kernel in
\[
 P_2=\langle c\rangle*_{\mathrm{pro}\text{-}2}
                    \langle\gamma\rangle,
 \qquad \chi(c)=-1,\quad\chi(\gamma)=5.
\]
Put \(h=c\gamma c\gamma^{-1}\), so that
\(chc=h^{-1}\) and \(c\gamma c=h\gamma\).
The arithmetic free-orbit construction in that section gives
\begin{equation}\label{eq:newton-abelian-source}
 H_2^{\mathrm{ab}}=\Lambda=\mathbb Z_2[[T]],
 \qquad T=\gamma-1,\qquad [h]=1.
\end{equation}
Here multiplication by \(\gamma\) is conjugation by the specified
arithmetic element, and the topology of \(\Lambda\) is its compact
\((2,T)\)-adic topology. All lower-central subgroups below are closed.

\subsection{The integral outer filtration}

Let \(\Pi\) be free pro-\(p\) of finite rank \(r\geq2\), and write
\(\Gamma_j\Pi\) for its lower-central series, starting at
\(\Gamma_1\Pi=\Pi\). Define
\[
 \mathcal A_j=\ker\bigl(\operatorname{Aut}(\Pi)
       \longrightarrow\operatorname{Aut}(\Pi/\Gamma_{j+1}\Pi)\bigr),
 \qquad
 \mathcal O_j=\ker\bigl(\operatorname{Out}(\Pi)
       \longrightarrow\operatorname{Out}(\Pi/\Gamma_{j+1}\Pi)\bigr).
\]

\begin{lemma}[Exact integral outer filtration]
\label{lem:integral-outer-filtration}
\label{lem-ihara-integral-outer-filtration}
Every positive graded quotient
\(\mathcal O_j/\mathcal O_{j+1}\), \(j\geq1\), is torsion-free
over \(\mathbb Z_p\). For the arithmetic action above, the
integral geometric outer filtration and the pullback of the rational
unipotent outer filtration coincide in every degree.

\end{lemma}
\sourcecredit{The statement and complete argument are in \cite[Lemma~6.1]{AndersonIharaSuccessor2026}.
The free integral Lie algebra is
\citet[Theorem~2.1 and its proof, author pp.~4--5]{KochKukkukLabute1998}.
The finite-kernel comparison is
\citet[Proposition~8.2 and its proof, printed p.~148]{C5AHainMatsumoto2003}.
The argument below supplies the saturation that upgrades that
rational comparison to equality of the integral pullbacks.}

\begin{proof}
Set \(V=\Pi/\Gamma_2\Pi\) and
\(L_j=\Gamma_j\Pi/\Gamma_{j+1}\Pi\).
The graded Lie algebra \(L=\bigoplus_j L_j\) is the free
\(\mathbb Z_p\)-Lie algebra on \(V\), and each \(L_j\) is finite free.
For \(\alpha\in\mathcal A_j\), the displacements of free generators
define an additive map
\[
 J_j(\alpha):V\longrightarrow L_{j+1},\qquad
 \bar x\longmapsto\alpha(x)x^{-1}\pmod{\Gamma_{j+2}\Pi}.
\]
The commutator identities show that this depends only on \(\bar x\),
is \(\mathbb Z_p\)-linear, and is additive in \(\alpha\).
Its kernel is \(\mathcal A_{j+1}\). An element of
\(\mathcal O_j\) has a representative in \(\mathcal A_j\): remove
a lift in \(\Pi\) of its inner conjugator on
\(\Pi/\Gamma_{j+1}\Pi\).

An inner conjugation by \(u\) belongs to \(\mathcal A_j\) if and
only if \(u\in\Gamma_j\Pi\). To prove the nontrivial direction,
suppose that the first nonzero lower-central symbol of \(u\) has
degree \(d<j\). Its commutator with every free generator would
vanish in \(L_{d+1}\). Embed the free Lie algebra in its free
associative algebra. A polynomial commuting with one letter consists
only of powers of that letter, by comparison of words in the equation
\(XQ=QX\). A positive-degree polynomial commuting also with a
different letter is zero. This contradicts the choice of the symbol.
The converse follows from
\([\Gamma_j\Pi,\Pi]\subseteq\Gamma_{j+1}\Pi\).

The inner classes in the displacement module are exactly
\(\operatorname{ad}(L_j)\). Indeed, if an element of
\(\mathcal A_j\) becomes inner modulo \(\Gamma_{j+2}\Pi\),
its conjugator can be taken in \(\Gamma_j\Pi\) by the preceding
argument. Conversely every element of \(L_j\) has such a lift.
We consequently have an injection
\begin{equation}\label{eq:newton-outer-johnson}
 \mathcal O_j/\mathcal O_{j+1}
 \lhook\joinrel\longrightarrow
 \operatorname{Hom}_{\mathbb Z_p}(V,L_{j+1})/
                      \operatorname{ad}(L_j).
\end{equation}
The adjoint map remains injective after reduction modulo \(p\):
the same two-letter centralizer argument works in the free
associative algebra over \(\mathbb F_p\).
Its image over \(\mathbb Z_p\) is therefore saturated. Explicitly,
if \(pB=\operatorname{ad}(A)\), reduction modulo \(p\) forces
\(A=pA_1\); cancellation of \(p\) gives
\(B=\operatorname{ad}(A_1)\). Iteration treats every power of \(p\).
Thus the right side of \eqref{eq:newton-outer-johnson} is
torsion-free, proving the first assertion.

Write \(I^j\) and \(I^j_{\mathrm{rat}}\) for the integral and
rational pullbacks on the arithmetic source. In degree one they
agree: both test the identity on the geometric abelianization,
and an integral matrix is the identity if and only if its
rationalization is. Suppose they agree in degree \(j\).
Hain--Matsumoto's comparison gives a finite kernel for
\[
 I^j/I^{j+1}\longrightarrow
 I^j_{\mathrm{rat}}/I^{j+1}_{\mathrm{rat}}.
\]
The group on the left embeds in
\(\mathcal O_j/\mathcal O_{j+1}\), so its finite kernel is zero.
Every element of \(I^{j+1}_{\mathrm{rat}}\) is already in \(I^j\)
by induction and hence is in \(I^{j+1}\). The reverse inclusion is
functorial. Induction proves equality in all positive degrees;
degree zero is the whole source on both sides. Restriction to
\(H_2\) gives the claimed equality there.
\end{proof}

\subsection{A rational normal form with integral group elements}

We make the coordinate changes used below explicit. The rational
Lie algebra of \(\mathcal U_2\) is the weight completion of a free
Lie algebra on one generator in each odd weight \(m\geq3\), by
the actual-image comparison and integral Hall generators of
Section~\ref{sec:two-length-kernels}. A Levi splitting gives an
action of \(t\in\mathbb G_m\) by \(t^m\) on weight \(m\).
It can be chosen with \(c\) equal to its element \(-1\).
Here is the finite-order adjustment. In a successive central
rational weight quotient, the error of a lift of \(-1\) is a
one-cocycle for the group of order two. Its average is a coboundary,
since division by two is allowed over \(\mathbb Q_2\).
Conjugating away these errors in increasing weights converges in
the weight completion. This is the successive-quotient form of
Levi conjugacy used in
\cite[Sections~2--3]{C5AHainMatsumoto2003}.

Put \(a=\log\rho(h)\), and let \(\tau\) be the action of the
scalar \(5\). Since \(chc=h^{-1}\), the series \(a\) has only
odd-weight components. Write \(\rho(\gamma)=v\cdot5\).
The identity \(c\gamma c=h\gamma\) gives
\(c(v)=\exp(a)v\), and therefore
\[
 e=\exp(a/2)v\quad\text{satisfies}\quad c(e)=e.
\]
We can remove \(e\) by conjugation with a \(c\)-fixed element of
\(\mathcal U_2(\mathbb Q_2)\). In its first nonzero weight \(q\),
which is positive and even, conjugation by \(\exp(z_q)\) changes
the error \(E_q\) to \(E_q+(1-5^q)z_q\). Take
\(z_q=E_q/(5^q-1)\) and continue. All these corrections are
\(c\)-fixed. Each bounded weight requires finitely many corrections,
so their product converges. If \(u\) is their product, then
\(u e\tau(u)^{-1}=1\); simultaneously replacing \(a\) by
\(\operatorname{Ad}(u)a\) gives the asserted conjugate normal form.

Every odd homogeneous component of the new \(a\) has nonzero
indecomposable coordinate. Indeed, the weight-\(m\) abelian
coordinate of \(\rho(\gamma^xh\gamma^{-x})\) is
\(b_m5^{mx}\), with \(b_m\ne0\), as proved in
\eqref{eq:two-length-odd-orbit-coordinate}. Otherwise that
coordinate would vanish on \(H_2\) and its Zariski closure.
Inner conjugation does not alter it. The odd homogeneous
components of \(a\) therefore themselves form free homogeneous
rational generators: the change from any initial generators is
triangular in weight with nonzero diagonal, and its inverse is
constructed in increasing weights. Naming these new generators
\(s_m\) gives
\begin{equation}\label{eq-ihara-two-normal-form}
\begin{gathered}
 \rho(h)=\exp(a),\qquad
 a=\sum_{\substack{m\geq3\\m\text{ odd}}}s_m,
 \qquad \rho(\gamma)=\exp(-a/2)\cdot5,\\
 D=\operatorname{Ad}(\exp(-a/2))\tau,
 \qquad \tau(s_m)=5^m s_m,
 \qquad c(s_m)=(-1)^m s_m.
\end{gathered}
\end{equation}
The symbol \(D\) denotes conjugation by the actual \(\gamma\),
expressed in these rational coordinates. These changes transport
the compact image of \(H_2\); they do not assert that the
\(s_m\) are integral elements.

Let \(F^qH_2\) be the inverse image of weights at least \(q\)
under \(\rho\). Lemma~\ref{lem:integral-outer-filtration} identifies
this with the integral geometric outer filtration. Define
\begin{equation}\label{eq:newton-nodes}
 m_i=2i+3,\qquad a_i=5^{m_i},\qquad
 P_i(X)=\prod_{0\leq j<i}(X-a_j),\qquad
 \delta_i=P_i(a_i),\qquad i\geq0.
\end{equation}
An empty product is one. If \(g\in F^qH_2\), its degree-\(q\)
class is denoted by \(\operatorname{in}_q(g)\).

\begin{proposition}[Integral generators with prescribed abelian classes]
\label{prop:integral-newton-basis}
\label{prop-ihara-two-newton}
There are elements \(g_i\in F^{m_i}H_2\), \(i\geq0\), such that
\[
 [g_i]=P_i(\gamma),\qquad
 G_i:=\operatorname{in}_{m_i}(g_i)
       =\delta_i s_{m_i}
          +\text{a Lie polynomial in lower odd weights}.
\]
They form a free pro-two basis converging to the identity.
Their leading classes freely generate the integral
arithmetic-weight graded Lie algebra, and
\[
                   v_2(\delta_i)=3i+v_2(i!).
\]
In every finite generator-length quotient the induced graded
Lie algebra is the free nilpotent \(\mathbb Z_2\)-Lie algebra
on these leading classes, truncated at that generator length.
\end{proposition}
\sourcecredit{The complete statement, rational normalization and integral recursion are in \cite[Proposition~6.2]{AndersonIharaSuccessor2026}. The proof below follows it, with its parity correction, compact Newton
coefficient basis, Frattini/projectivity argument, weighted Hall comparison,
finite-length comparison and exact valuation calculation.
Magnus's noncommutative series method is credited at
Section~\ref{nabmix:magnus}; the integral Hall and convergent-basis arguments
are proved in Sections~\ref{nabmix:hall} and~\ref{nabmix:weighted-free}.
For the general free weighted-filtration method and the passage from a
compact abelian basis to a free pro-\(p\) basis, compare
\citet[Lemmas~4.12--4.13, pp.~26--27, version~4]{IshiiKernelV4_2026}.
These are references for the formal group-theoretic method. The dyadic
statement and its prescribed Newton classes are proved here; the
separate CM arithmetic conclusions of that paper are not premises.}

\begin{proof}
First, \(c\) acts by minus identity on \(H_2^{\mathrm{ab}}\).
It negates \([h]\), and the inner factor in
\(c\gamma c=h\gamma\) acts trivially on the abelianization.
Consequently \(c(\gamma^x[h])=-\gamma^x[h]\) for every
\(x\in\mathbb Z_2\), by continuity. These classes generate the
compact module in \eqref{eq:newton-abelian-source}.

\paragraph{Integral recursion and its two consecutive weights.}
Define the elements in the actual group by
\begin{equation}\label{eq-ihara-two-newton-recursion}
 g_0=h,\qquad
 g_{i+1}=D(g_i)g_i^{-a_i}
                       \bigl(c(g_i)g_i\bigr)^{-2a_i}.
\end{equation}
The exponents in this formula are integers. In particular no
rational root in \(H_2\) is being chosen.
Assume \(g_i\in F^{m_i}H_2\), put \(m=m_i\), and write
\[
 \log\rho(g_i)=A+B+O(F^{m+2}),\qquad
 \deg A=m,\quad\deg B=m+1.
\]
The inner part of \(D\) in \eqref{eq-ihara-two-normal-form}
raises weight by at least three. Products of two series beginning
in weight \(m\) have BCH cross terms in weights at least
\(2m>m+1\). Hence
\[
 D(g_i)g_i^{-a_i}\in F^{m+1}H_2,\qquad
 \bigl(\log\rho(D(g_i)g_i^{-a_i})\bigr)_{m+1}
      =(5^{m+1}-a_i)B=4a_iB.
\]
Since \(m\) is odd, parity also gives
\[
 c(g_i)g_i\in F^{m+1}H_2,\qquad
       \bigl(\log\rho(c(g_i)g_i)\bigr)_{m+1}=2B.
\]
The factor of exponent \(-2a_i\) cancels the entire
weight-\((m+1)\) component. Its product with the first factor
has no new BCH term in that weight. Thus
\(g_{i+1}\in F^{m+2}H_2\). Since \(g_0=h\in F^3H_2\),
induction proves all required weight containments.

The parity correction has zero abelianization. Therefore
\[
 [g_{i+1}]=(\gamma-a_i)[g_i],\qquad [g_i]=P_i(\gamma).
\]
In the normal form the weight-\(m_i\) abelian coordinate of
\([h]\) is one, and \(\gamma\) acts on it by \(a_i\).
Evaluation gives the coefficient \(P_i(a_i)=\delta_i\) of
\(s_{m_i}\) in the leading class. It is nonzero, since the
\(a_j\) are distinct. A decomposable term of weight \(m_i\)
uses only generators of smaller weight, proving the stated formula.
Its coefficients are rational in the chosen \(s_m\)-coordinates;
integrality below concerns the lattice generated by the \(G_i\).

\paragraph{The compact Newton coefficient basis.}
Put \(Q_i(T)=P_i(1+T)\). Since every \(a_j\) is odd,
\[
 Q_i\in(2,T)^i,\qquad Q_i\equiv T^i\pmod2.
\]
Consequently the sum
\[
 \mathcal N:\prod_{i\geq0}\mathbb Z_2\longrightarrow\Lambda,
       \qquad (b_i)\longmapsto\sum_{i\geq0}b_iQ_i(T)
\]
converges and defines a continuous homomorphism of compact modules.
Modulo two it is the coefficient isomorphism
\(\prod_i\mathbb F_2\simeq\mathbb F_2[[T]]\).
Given \(f\in\Lambda\), choose a lift of its coefficient vector
modulo two, subtract its image, divide the remainder by two, and
repeat. The resulting coefficient vectors converge coordinatewise
in \(\prod_i\mathbb Z_2\), and continuity gives a preimage of \(f\).
If \(\mathcal N(b)=0\), reduction modulo two makes every \(b_i\)
even; division and iteration make every \(b_i\) divisible by
all powers of two. Thus \(b=0\). This proves that \(\mathcal N\)
is an isomorphism of compact \(\mathbb Z_2\)-modules.

\paragraph{The actual free pro-two basis.}
Faithfulness from Theorem~\ref{thm:two-length-kernels}, compactness
of \(H_2\), and the Hausdorff inverse limit of finite rational
weight quotients make \(\rho\) a homeomorphism onto its image.
The weights of \(g_i\) tend to infinity, so \(g_i\to1\).
Let \(F\) be the free pro-two group on a sequence \(u_i\to1\).
The assignment \(u_i\mapsto g_i\) defines a continuous map
\(\pi:F\to H_2\). The compact Newton coefficient isomorphism
identifies its Frattini map with
\[
 F/\Phi(F)\simeq\prod_i\mathbb F_2
           \xrightarrow{\sim}\Lambda/2\Lambda
           \simeq H_2/\Phi(H_2).
\]
Its image is closed, hence \(\pi\) is onto by the Frattini
criterion. In this use of the criterion, a proper closed subgroup
would have proper image in some finite two-group quotient and
would lie in the inverse image of a maximal subgroup there,
contradicting surjectivity on the Frattini quotient.

The group \(H_2\) is already free pro-two by the arithmetic
construction of Section~\ref{sec:two-length-kernels}; it is also
a closed subgroup of the free group \(P_2^+\).
Its projectivity supplies a section \(s:H_2\to F\).
For the convergent-basis topology, this lifting can be seen
directly: lift a convergent free basis of \(H_2\) through the
open surjection \(\pi\), choosing lifts in a decreasing countable
neighborhood basis of \(F\). The lifts converge to one, so the
universal property extends them to a continuous section.
On Frattini quotients, \(s\) is inverse to the isomorphism above.
Its compact image is closed and Frattini-surjective, so it equals
\(F\). The identities \(\pi s=1\) and surjectivity of \(s\)
make \(\pi\) an isomorphism. This proves the basis assertion;
no finite-rank Hopfian assertion has been used for an infinite basis.

\paragraph{The integral arithmetic graded Lie algebra.}
Assign the Magnus variable \(U_i=g_i-1\) weight \(m_i\),
without adding the valuation of its coefficient. In each bounded
weight there are finitely many letters and words. The integral
Magnus--Hall construction of Sections~\ref{nabmix:hall} and
\ref{nabmix:weighted-free}, now with this pure weight convention,
gives a separated filtration \(W^q\) on \(H_2\).
Its graded Lie algebra is the free \(\mathbb Z_2\)-Lie algebra
on letters \(e_i\) of weights \(m_i\).
To recall the integral point, the first nonzero weighted Magnus
term of a group element is primitive: the nonlinear term in
\(\Delta(U_i)=U_i\otimes1+1\otimes U_i+U_i\otimes U_i\)
has strictly larger weight. The primitive rational part of a tensor
algebra is its free Lie algebra. The unit-triangular Hall basis
makes the integral Lie lattice saturated in the tensor algebra,
so this first term is an integral Lie polynomial. Conversely,
Hall group commutators and their \(\mathbb Z_2\)-powers realize
every integral homogeneous Hall polynomial. These facts give the
asserted graded identification, including its integral surjectivity.

Substitution of \(\rho(g_i)-1\) for \(U_i\) sends a first term
\(B(e_0,e_1,\ldots)\) to \(B(G_0,G_1,\ldots)\).
The homogeneous substitution
\[
 e_i\longmapsto G_i=\delta_i s_{m_i}
               +\text{a polynomial in lower-weight generators}
\]
is an isomorphism over \(\mathbb Q_2\) in every bounded weight:
solve for \(s_{m_i}\) successively, dividing only by the nonzero
\(\delta_i\). Thus it cannot kill a nonzero first Magnus term.
It follows that \(W^q=F^q\) for every \(q\). In particular
\[
 \operatorname{gr}_F H_2
     =\operatorname{Lie}_{\mathbb Z_2}(G_0,G_1,\ldots),
           \qquad \deg G_i=m_i,
\]
with no relation among the displayed integral generators.

\paragraph{Every finite generator length.}
Fix \(n\geq1\). Theorem~\ref{thm:two-length-kernels} identifies
the actual image in \(\mathcal U_{2,\leq n}(\mathbb Q_2)\) with
\(H_2/\Gamma_{n+1}H_2\). Integral Hall collection in this quotient
keeps exactly the basic commutators of generator length at most
\(n\). With the weights \(m_i\), it gives the free nilpotent
integral graded Lie algebra on the \(e_i\), of class \(n\).
This assertion follows first on a finite alphabet and then by
the convergent-alphabet inverse limit; each fixed weight is already
finite and is unaffected by sufficiently high-index generators.

Every decomposable term of \(G_i\) has generator length at least
three. Its total weight \(m_i\) is odd, while all letter weights
are odd, so its length is odd and cannot be two. The triangular
substitution \(e_i\mapsto G_i\), and its inverse, therefore preserve
the closed lower-central ideals, equivalently the ideals of words
of generator length at least \(n+1\). They induce inverse rational
automorphisms after that truncation. A nonzero first integral Hall
term of length at most \(n\) consequently still has nonzero image.
The comparison of the preceding paragraph now works in the actual
finite-length quotient: its arithmetic weight filtration agrees
with the intrinsic weighted Hall filtration, and its integral
graded Lie algebra is precisely
\[
 \operatorname{Lie}_{\mathbb Z_2}(G_0,G_1,\ldots)
       /\Gamma_{n+1}\operatorname{Lie}_{\mathbb Z_2}(G_0,G_1,\ldots).
\]

\paragraph{The exact diagonal valuation.}
For \(j<i\), the factor \(5^{m_j}\) is a two-adic unit, so
\[
 v_2(a_i-a_j)=v_2(25^{i-j}-1)=3+v_2(i-j).
\]
The last equality follows directly by factoring out the odd part
of \(i-j\), whose geometric sum is odd, and then repeatedly using
\(x^2-1=(x-1)(x+1)\) with \(x\equiv1\pmod8\).
Each doubling adds one to the valuation, starting from
\(v_2(25-1)=3\). Summing over \(j<i\) gives
\[
 v_2(\delta_i)=\sum_{j<i}\bigl(3+v_2(i-j)\bigr)
                 =3i+v_2(i!).
\]
For \(i=0\), both sides are zero. This completes every assertion.
\end{proof}

The coefficients \(\delta_i\) belong to the rational normal form
\eqref{eq-ihara-two-normal-form}. They are not, without a separate
comparison of normalizations, the values of geometrically normalized
Soul\'e characters.
\space
\section{Integral splitting of two adjacent geometric lower-central weights}
\label{sec:adjacent-weight-splitting}

Let \(F\) be free pro-\(p\) on a retained finite ordered basis
\(x_1,\ldots,x_r\). Write
\[
 \Gamma_1F=F,\qquad
 \Gamma_{i+1}F=\overline{[F,\Gamma_iF]},\qquad
 L_i(F)=\Gamma_iF/\Gamma_{i+1}F,
 \qquad A_n(F)=\Gamma_nF/\Gamma_{n+2}F.
\]
The commutator convention is \([a,b]=aba^{-1}b^{-1}\).
For \(a\in\mathbb Z_p^\times\), the marked automorphism
\(\phi_a\) sends every \(x_i\) to \(x_i^a\). The universal
property of a free pro-\(p\) group gives the continuous
homomorphism, and preservation of continuous powers gives
\(\phi_a\phi_b=\phi_{ab}\). In particular its inverse is
\(\phi_{a^{-1}}\). Put \(\tau=\phi_{-1}\).

We use the integral graded freeness theorem for a free pro-\(p\)
group at its finite-rank scope: each \(L_i(F)\) is finite free
over \(\mathbb Z_p\), generated by the Hall brackets of length
\(i\) in the images of the \(x_j\). See \citet[Section~2.1--2.5,
Theorem~2.1 and its proof, author pp.~4--5]{KochKukkukLabute1998}.
The integral Hall collection argument of Section~\ref{nabmix:hall}
also applies with \(p\) in place of two. We first prove the needed
two-step automorphism statement.

\begin{lemma}[Two-step IA automorphisms]
\label{lem:adjacent-ia-depth}
\label{lem-ihara-adjacent-ia-depth}
If \(\alpha\in\operatorname{Aut}(F)\) acts identically on
\(F/\Gamma_3F\), then it acts identically on
\(\Gamma_iF/\Gamma_{i+2}F\) for every \(i\geq1\).
\end{lemma} \sourcecredit{The statement is \cite[Lemma~9.1]{AndersonIharaSuccessor2026}. The proof uses the elementary
commutator estimate for the closed lower-central series.}

\begin{proof}\label{proof:adjacent-ia-depth}
Suppose \(\alpha\) is a continuous automorphism of \(F\)
acting identically on \(F/\Gamma_3F\). We prove
\begin{equation}\label{eq:adjacent-weight-ia-depth}
 \alpha(u)u^{-1}\in\Gamma_{i+2}F
 \qquad(u\in\Gamma_iF,\ i\geq1).
\end{equation}
The case \(i=1\) is the hypothesis. Assume the assertion
at \(i-1\). For \(a\in F\) and \(b\in\Gamma_{i-1}F\),
write
\[
 \alpha(a)=a r,\qquad \alpha(b)=b s,
 \qquad r\in\Gamma_3F,\quad s\in\Gamma_{i+1}F.
\]
In \(F/\Gamma_{i+2}F\), the element \(s\) is central
and \(r\) commutes with \(b\), since
\([\Gamma_3F,\Gamma_{i-1}F]\subseteq\Gamma_{i+2}F\).
The elementary commutator identities therefore give
\([ar,bs]=[a,b]\) in that quotient. Such commutators
topologically generate \(\Gamma_iF\); the equality
extends to their products, inverses and limits because
all subgroups involved are closed and characteristic.
This completes the induction. In particular \(\alpha\)
acts identically on every \(A_i(F)\) for which that
quotient is being considered, including the possibly
nonabelian quotient when \(i=1\).
\end{proof}

\begin{theorem}[Adjacent weights under a marked power congruence]
\label{thm:adjacent-weight-splitting}
\label{thm-ihara-adjacent-weights}
Let \(p\) be odd. Suppose a profinite group \(G\) acts
continuously on \(F\), and let
\(\chi:G\to\mathbb Z_p^\times\) be a continuous character
such that
\begin{equation}\label{eq:adjacent-weight-marked-congruence}
\csname ltx@label\endcsname{eq-ihara-adjacent-congruence}
 g(x_i)\equiv x_i^{\chi(g)}\pmod{\Gamma_3F}
 \qquad(g\in G,\ 1\leq i\leq r).
\end{equation}
For every \(n\geq2\), \(A_n(F)\) is a finite free
\(\mathbb Z_p\)-module. There is an exact sequence of
continuous \(G\)-modules
\begin{equation}\label{eq:adjacent-weight-sequence}
\csname ltx@label\endcsname{eq-ihara-adjacent-extension}
 0\longrightarrow L_{n+1}(F)\longrightarrow A_n(F)
     \xrightarrow{q_n}L_n(F)\longrightarrow0,
\end{equation}
whose kernel and quotient have scalar actions
\(\chi^{n+1}\) and \(\chi^n\), respectively. It admits
the continuous integral \(G\)-equivariant section
\begin{equation}\label{eq:adjacent-weight-section}
\csname ltx@label\endcsname{eq-ihara-adjacent-section}
 s_n(\ell)=\frac{v+(-1)^n\tau(v)}2,
 \qquad q_n(v)=\ell.
\end{equation}
This is independent of the lift \(v\), and is the unique
section whose image is the \((-1)^n\)-eigenspace of \(\tau\).

If \(\chi\) is nontrivial, \(s_n\) is the unique
\(G\)-equivariant section. Consequently every other
marking satisfying \eqref{eq:adjacent-weight-marked-congruence}
for the same action gives the same section. If \(\chi\)
is trivial, the action of \(G\) on \(A_n(F)\) is trivial,
and the set of its sections is an affine space under
\(\operatorname{Hom}_{\mathbb Z_p}(L_n(F),L_{n+1}(F))\).

For an arbitrary change of marking by
\(\psi\in\operatorname{Aut}(F)\), the marked constructions
satisfy
\begin{equation}\label{eq:adjacent-weight-covariance}
\csname ltx@label\endcsname{eq-ihara-adjacent-covariance}
 s'_n=\psi_{A_n(F)}s_n\psi_{L_n(F)}^{-1}.
\end{equation}
\end{theorem} \sourcecredit{The statement is \cite[Theorem~9.2]{AndersonIharaSuccessor2026}. The integral graded freeness input is
\citet[Theorem~2.1 and its proof, author pp.~4--5]{KochKukkukLabute1998}.
The two-step action estimate is Lemma~\ref{lem:adjacent-ia-depth}.
All further steps are the displayed integral eigenspace and
commutator calculations.}

\sourcecredit{The normalized rank-two assertion is printed in
Corollary~\ref{cor:adjacent-tangential-actions}. The present theorem
allows arbitrary finite free rank under the marked congruence and
also records uniqueness and covariance under changes of marking.}

\begin{proof}\label{proof:adjacent-weight-splitting}
\textbf{The integral module and its two graded terms.}\quad
The lower-central commutator inclusion
\([\Gamma_aF,\Gamma_bF]\subseteq\Gamma_{a+b}F\)
shows that \(A_n(F)\) is abelian for \(n\geq2\), since
\(2n\geq n+2\). Its group operation will be written
additively. As a compact abelian pro-\(p\) group, it
has the natural continuous \(\mathbb Z_p\)-module
structure defined by continuous powers. The sequence
\eqref{eq:adjacent-weight-sequence} follows directly from
the three consecutive closed lower-central subgroups.

Both outside modules are finite free by integral
graded freeness. Choose a basis of \(L_n(F)\), lift
its finitely many basis vectors arbitrarily to \(A_n(F)\),
and combine them with a basis of \(L_{n+1}(F)\). Their
continuous \(\mathbb Z_p\)-linear combinations give
a surjection onto \(A_n(F)\). Any relation first
projects to a relation among the quotient basis,
forcing those coefficients to vanish; the remaining
kernel-basis relation also vanishes only trivially.
The resulting continuous bijection between compact
modules is a homeomorphism. This proves that
\(A_n(F)\) itself is finite free, without presupposing
the equivariant section being constructed.

On \(L_i(F)\), the automorphism \(\phi_a\) acts by
the scalar \(a^i\): on degree one it is multiplication
by \(a\), and the Hall brackets of length \(i\) are
multilinear generators. The assertion first holds for
ordinary powers and extends to two continuous
\(\mathbb Z_p\)-linear maps by continuity. In particular,
\(\tau\) acts by \((-1)^n\) on the quotient of
\eqref{eq:adjacent-weight-sequence}, and by
\((-1)^{n+1}\) on its kernel.

\paragraph{The action on the entire extension.}
For \(g\in G\), put \(a=\chi(g)\) and take
\(\alpha=\phi_a^{-1}g\). The marked congruence on the
free generators implies equality of the induced
continuous homomorphisms on \(F/\Gamma_3F\), so this
\(\alpha\) satisfies Lemma~\ref{lem:adjacent-ia-depth}.
Consequently
\begin{equation}\label{eq:adjacent-weight-action-equality}
 g\big|_{A_n(F)}=\phi_{\chi(g)}\big|_{A_n(F)}.
\end{equation}
This establishes the asserted scalar actions on the
two graded terms. It also shows that the action of
every \(g\) commutes with \(\tau\) on \(A_n(F)\),
because \(\phi_a\phi_{-1}=\phi_{-1}\phi_a\) already
holds on \(F\).

\paragraph{The integral eigenspace projector.}
Write \(\varepsilon=(-1)^n\). Because \(p\) is odd,
two is a unit of \(\mathbb Z_p\), and
\[
 e_\varepsilon=\frac{1+\varepsilon\tau}{2}
\]
is a continuous idempotent on \(A_n(F)\). The kernel
\(L_{n+1}(F)\) in \eqref{eq:adjacent-weight-sequence}
has \(\tau\)-eigenvalue \(-\varepsilon\), so this
idempotent kills it. On the quotient \(L_n(F)\),
the eigenvalue is \(\varepsilon\), so the idempotent
induces the identity. It therefore factors uniquely
through the quotient map as a continuous linear map
\(s_n:L_n(F)\to A_n(F)\), with
\(q_ns_n=1\). This is exactly
\eqref{eq:adjacent-weight-section}, and proves independence
of the lift. The factorization is continuous because
\(q_n\) is the quotient of a compact module by a
closed submodule.

Equation~\eqref{eq:adjacent-weight-action-equality} shows
that the projector commutes with \(G\). The induced
section is thus \(G\)-equivariant. Its image is
precisely the \(\varepsilon\)-eigenspace: if
\(\tau v=\varepsilon v\), then \(e_\varepsilon v=v\),
so \(v=s_n(q_n(v))\). The restriction of \(q_n\)
to that eigenspace is injective, since its intersection
with the opposite-eigenvalue kernel is zero. This
proves both the image assertion and the uniqueness
among sections with that eigenspace image. The opposite eigenspace
is exactly \(L_{n+1}(F)\): an opposite-eigenvalue vector projects
to a vector of both signs in \(L_n(F)\), which is zero because
two is a unit. Thus the entire equivariant decomposition is
\[
 A_n(F)=s_n(L_n(F))\oplus L_{n+1}(F),
\]
with scalar actions \(\chi^n\) and \(\chi^{n+1}\) on its
respective summands.

\paragraph{Uniqueness for a nontrivial character.}
The difference \(D=s-s_n\) between any two continuous
linear sections takes values in \(L_{n+1}(F)\).
If both are \(G\)-equivariant, then
\[
 \chi(g)^{n+1}D(\ell)=D(\chi(g)^n\ell)
                     =\chi(g)^nD(\ell).
\]
Choose \(g\) with \(\chi(g)\ne1\). The scalar
\(\chi(g)^n(\chi(g)-1)\) is nonzero in the integral
domain \(\mathbb Z_p\). Its multiplication on the
finite free module \(L_{n+1}(F)\) is injective.
Thus \(D=0\), as required. This argument does not
invert \(\chi(g)-1\); it remains valid when the
entire nontrivial character has image in
\(1+p\mathbb Z_p\).

Every other admissible marking produces another
\(G\)-equivariant section by the preceding construction,
so uniqueness proves equality for the fixed abstract
source and target modules. When \(\chi=1\), equation
\eqref{eq:adjacent-weight-action-equality} instead makes
the entire action on \(A_n(F)\) trivial. All continuous
linear sections are equivariant, and their differences
are arbitrary continuous maps in
\(\operatorname{Hom}_{\mathbb Z_p}(L_n(F),L_{n+1}(F))\).
Conversely adding any such map to \(s_n\) is a
section. All linear maps here are automatically
continuous, since the modules are finite free.
This proves the affine-space assertion.

\paragraph{Change of marking.}
If \(x_i'=\psi(x_i)\), the marked power maps satisfy
\(\phi'_a=\psi\phi_a\psi^{-1}\), by checking their
values on the new free basis. Hence
\(\tau'_{A_n}=\psi_{A_n}\tau_{A_n}\psi_{A_n}^{-1}\).
The natural quotient satisfies
\(q_n\psi_{A_n}=\psi_{L_n}q_n\). If \(v\) lifts
\(\ell\), then \(\psi_{A_n}(v)\) lifts
\(\psi_{L_n}(\ell)\), and application of the two
conjugate idempotents gives
\[
 s'_n(\psi_{L_n}\ell)=\psi_{A_n}s_n(\ell).
\]
This is \eqref{eq:adjacent-weight-covariance}.
The covariance formula holds for all markings;
its \(G\)-equivariance requires the marked congruence
for the action under consideration. All statements
also cover ranks zero and one, where some or all
of the displayed graded modules are zero.
\end{proof}
\space
\section{Tangential actions and the hypotheses of adjacent-weight splitting}
\label{sec:adjacent-actions-boundaries}

We retain the ordered marking and the geometric lower-central
quotients of Section~\ref{sec:adjacent-weight-splitting}.
The auxiliary involution \(\tau=\phi_{-1}\) need not belong
to the acting group; the character need not take the value
\(-1\). Its integral eigenspace projector requires no
continuous choice of conjugators or arithmetic generator.
Each assertion concerns the indicated two adjacent weights.

\begin{corollary}[Normalized and tangential actions]
\label{cor:adjacent-tangential-actions}
\label{cor-ihara-adjacent-tangential}
\label{lem:adjacent}
\label{lem-nil-adjacent}
Let \(p\) be odd and let \(F\) be free pro-\(p\) on
the retained basis \(x,y\). Suppose a profinite group
acts continuously by
\begin{equation}\label{eq:adjacent-normalized-action}
\csname ltx@label\endcsname{eq-ihara-adjacent-normalized}
 g(x)=x^{\chi(g)},\qquad
 g(y)=f_g^{-1}y^{\chi(g)}f_g,
 \qquad f_g\in\Gamma_2F,
\end{equation}
where \(\chi\) is a continuous character to
\(\mathbb Z_p^\times\). For every \(n\geq2\),
the finite free module \(A_n(F)\) has an integral
continuous equivariant decomposition
\[
 \Gamma_nF/\Gamma_{n+2}F
      =s_n(L_n(F))\oplus L_{n+1}(F)
      \simeq L_n(F)\oplus L_{n+1}(F),
\]
with scalar actions \(\chi^n\) and \(\chi^{n+1}\)
on the respective summands.

This applies to the actual based \(G_{\mathbb Q}\)-action
on the geometric pro-\(p\) fundamental group of
\(\mathbb P^1-\{0,1,\infty\}\), with tangential base
point \(\overrightarrow{01}\) and the standard loops
defined using the path to \(\overrightarrow{10}\).
The character is the \(p\)-adic cyclotomic character.
The restriction to
\(G_{\mathbb Q(\mu_{p^\infty})}\) is trivial on every
\(A_n(F)\), for \(n\geq2\).
\end{corollary}
\sourcecredit{The corollary is \cite[Corollary~9.3]{AndersonIharaSuccessor2026}. The actual tangential
normalization is \citet[Section~2, Figure~2.1, equation~(2.1) and
the following paragraph, author version 3.14, p.~7]{NS2000}.
The graded freeness and complete two-step IA assertion are
those of Section~\ref{sec:adjacent-weight-splitting}.}

\begin{proof}\label{proof:adjacent-tangential-actions}
Conjugating an element of \(F\) by \(f_g\in\Gamma_2F\)
changes it only by an element of \(\Gamma_3F\).
Thus \eqref{eq:adjacent-normalized-action} gives
\(g(x)\equiv x^{\chi(g)}\) and
\(g(y)\equiv y^{\chi(g)}\) modulo \(\Gamma_3F\).
The marked power action commutes with \(\tau\), so
the commutator of the given action with \(\tau\)
is trivial modulo \(\Gamma_3F\). The complete
IA-depth lemma, Lemma~\ref{lem:adjacent-ia-depth},
makes that commutator trivial on \(A_n(F)\).

This quotient is abelian because \(2n\geq n+2\),
and its integral Hall coordinates make it finite free.
The involution has signs \((-1)^n\) and
\((-1)^{n+1}\) on its quotient and kernel.
Since two is invertible, its two integral idempotents
\((1+\tau)/2\) and \((1-\tau)/2\) split the module.
The sign-\((-1)^n\) eigenspace maps isomorphically to
\(L_n(F)\): the projector induces the identity on the
quotient and kills the opposite-sign kernel. The other
eigenspace is exactly \(L_{n+1}(F)\). Both are invariant
under the given action. Projection identifies their
actions with the scalar graded actions \(\chi^n\)
and \(\chi^{n+1}\). This gives the entire normalized
rank-two assertion in every degree, including \(n\geq p\).

For the arithmetic assertion, the cited primary source
defines the two tangential points, their path and the
standard loops with its fixed path-composition convention.
Its equation~(2.1) gives
\(\sigma(x)=x^{\lambda_\sigma}\) and
\(\sigma(\gamma)=f_\sigma^{-1}\gamma\), and the
subsequent calculation gives
\(\sigma(y)=f_\sigma^{-1}y^{\lambda_\sigma}f_\sigma\).
The following paragraph identifies \(\lambda_\sigma\)
as cyclotomic and places \(f_\sigma\) in the closed
commutator subgroup of the free profinite geometric
group. Its maximal pro-\(p\) quotient is characteristic.
Projection preserves these formulas and sends that
commutator subgroup into \(\Gamma_2F\). Thus the
normalization holds for this actual based action.
On the indicated cyclotomic kernel, \(\chi=1\), so
both scalar summands, and hence the whole module,
have trivial action.
\end{proof}

\subsection{The complete calculation in geometric degrees two and three}
\label{subsec:adjacent-class-three-calculation}

Put
\[
 w=[x,y],\qquad u=[x,w],\qquad v=[y,w].
\]
Their classes form a \(\mathbb Z_p\)-basis of
\(A_2(F)=\Gamma_2F/\Gamma_4F\), for every prime
\(p\). In the rest of this section this abelian
quotient is written additively. Under the integral
Magnus substitution \(x=1+X\), \(y=1+Y\), multiply
the truncated geometric inverse series to obtain,
modulo associative degree at least four,
\begin{equation}\label{eq:adjacent-class-three-magnus}
\csname ltx@label\endcsname{eq-ihara-adjacent-magnus}
\begin{aligned}
 w&=1+W_2+W_3,& W_2&=XY-YX,\\
 W_3&=YX^2-XYX-XY^2+YXY,\\
 u&=1+U,& U&=X^2Y-2XYX+YX^2,\\
 v&=1+V,& V&=2YXY-Y^2X-XY^2.
\end{aligned}
\end{equation}
The degree-two coefficient first determines the
\(w\)-coordinate. The coefficient of \(X^2Y\) in
\(U\) is one and that of \(Y^2X\) in \(V\) is
minus one, while the opposite coefficients vanish.
Thus the two degree-three polynomials are integrally
independent and determine the remaining coordinates.
The calculation is faithful on the whole indicated
two-weight module.

For \(a\in\mathbb Z_p^\times\), the marked power
substitution replaces \(X\) by
\(aX+\binom a2X^2+O(3)\), and likewise for \(Y\).
Let \(S=[X^2,Y]+[X,Y^2]\). Directly from the displayed
polynomials,
\(2W_3+S=U+V\). The degree-three part of the
substituted commutator is
\(a^3W_3+a\binom a2S\). Since
\(a\binom a2=(a^3-a^2)/2\), comparison of all
three independent coordinates gives the exact formulas
\begin{equation}\label{eq:adjacent-marked-power-matrix}
\csname ltx@label\endcsname{eq-ihara-adjacent-degree-three}
 \phi_a(w)=a^2w+\frac{a^3-a^2}{2}(u+v),\qquad
 \phi_a(u)=a^3u,\qquad\phi_a(v)=a^3v.
\end{equation}
One may first calculate at ordinary integer exponents
and then pass to continuous \(p\)-adic powers.
The integer-valued coefficient is integral also
at two. In particular
\begin{equation}\label{eq:adjacent-marked-inversion}
\csname ltx@label\endcsname{eq-ihara-adjacent-inversion}
 \tau(w)=w-u-v,\qquad\tau(u)=-u,\qquad\tau(v)=-v.
\end{equation}
For odd \(p\), the degree-two section is
\[
 s_2(\overline w)=w-\frac{u+v}{2}.
\]
Substitution into \eqref{eq:adjacent-marked-power-matrix}
gives \(\phi_a(s_2(\overline w))=a^2s_2(\overline w)\)
exactly, without a restriction on the valuation of
\(a-1\).

\Needspace{8\baselineskip}
\begin{proposition}[The congruence, depth and marking hypotheses]
\label{prop:adjacent-hypothesis-boundaries}
\label{prop-ihara-adjacent-controls}
The following statements hold.
\begin{enumerate}
 \item For odd \(p\), the continuous action of
 \(G=\mathbb Z_p\) by \(\phi_{\chi(t)}\), with
 \(\chi(t)=(1+p)^t\), satisfies the adjacent-weight
 theorem although every \(\chi(t)-1\) is divisible
 by \(p\).
 \item The marked congruence modulo \(\Gamma_3F\)
 is strictly weaker than the normalized rank-two
 action \eqref{eq:adjacent-normalized-action}.
 The action of \(\mathbb Z_p\) by conjugation by
 \(w^{-t}\), with \(\chi=1\), satisfies the
 congruence and fails that normalization in the
 retained marking.
 \item At \(p=2\), the action of \(C_2\) by
 \(\tau\), with multiplier \(-1\), has a nonsplit
 integral extension \(A_2(F)\), even though its
 normalized conjugator is \(f_g=1\).
 \item For odd \(p\), permitting \(f_g\in F\)
 in place of \(f_g\in\Gamma_2F\) allows an action
 with \(\chi=1\) for which the extension \(A_2(F)\)
 does not split equivariantly even over \(\mathbb Q_p\).
 \item If \(G\) is trivial, changing the ordered
 marking by conjugation by \(x\) changes the
 degree-two section by the nonzero class \(u\).
\end{enumerate}
\end{proposition}
\sourcecredit{The proposition is \cite[Proposition~9.4]{AndersonIharaSuccessor2026}. The complete integral calculations
are \eqref{eq:adjacent-class-three-magnus}--\eqref{eq:adjacent-marked-inversion};
the general splitting and its covariance are
Theorem~\ref{thm:adjacent-weight-splitting}.}

\begin{proof}\label{proof:adjacent-hypothesis-boundaries}
\textbf{The nonunit character difference.}\quad
The continuous character \(t\mapsto(1+p)^t\) takes
values in \(1+p\mathbb Z_p\). The marked power
maps form an action because their composition
multiplies their exponents. The action is continuous:
in each characteristic finite quotient, the
generator images depend only on a finite residue
of the exponent, and these quotients define the
topology of a finitely generated pro-\(p\) group.
All conjugators are one. Thus the theorem applies,
and \eqref{eq:adjacent-marked-power-matrix} also
verifies its degree-two section directly. The
character is nontrivial, even though its difference
from one is always a nonunit. The auxiliary
involution does not have to come from an element
of this acting group.

\paragraph{The weaker marked congruence.}
Conjugation by an element of \(\Gamma_2F\)
is invisible on \(F/\Gamma_3F\), so conjugation
by \(w^{-t}\) satisfies the marked congruence
with \(\chi=1\). The powers give a continuous
\(\mathbb Z_p\)-action. At \(t=1\), commutator
collection gives
\[
 w^{-1}xw\equiv xu\pmod{\Gamma_4F}.
\]
The class \(u\) is nonzero, as its displayed
Magnus polynomial shows. This action does not
fix the retained \(x\), whereas the normalized
formula with \(\chi=1\) requires exactly that.

\paragraph{The obstruction at two.}
The involution is already normalized with
\(f_g=1\). On \(L_2(F)\), its action is the
identity. An equivariant section over \(\mathbb Z_2\)
would therefore lift \(\overline w\) to a fixed
element \(w+b u+d v\). Equation
\eqref{eq:adjacent-marked-inversion} forces
\(2b=2d=-1\), impossible in \(\mathbb Z_2\).

\paragraph{A conjugator of insufficient depth.}
Let \(t\in\mathbb Z_p\) act by conjugation
by \(x^{-t}\). Then
\[
 g_t(x)=x,\qquad g_t(y)=x^{-t}yx^t,
 \qquad \chi(g_t)=1,
\]
so a normalized formula exists with \(f_{g_t}=x^t\in F\).
On \(A_2(F)\), commutator collection gives
\[
 g_1(w)=w-u,\qquad g_1(u)=u,\qquad g_1(v)=v.
\]
The quotient action on \(L_2(F)\) is trivial,
but every lift \(w+b u+d v\) changes by
\(-u\). This remains nonzero after tensoring
with \(\mathbb Q_p\), so no equivariant section
exists even rationally. No alternative conjugator
in \(\Gamma_2F\) realizes this same retained
action: its effect on \(y\) would disappear
modulo \(\Gamma_3F\), whereas conjugation
by \(x^{-1}\) changes its degree-two class.

\paragraph{Dependence on the marking for a trivial action.}
Let \(\psi\) be conjugation by \(x\). Its new
ordered marking is \((x,xyx^{-1})\). On
\(A_2(F)\) it sends \(w\) to \(w+u\)
and fixes \(u,v\), while on \(L_2(F)\)
it is the identity. The covariance formula gives
\[
 s'_2(\overline w)=w+\frac{u-v}{2},\qquad
 s'_2(\overline w)-s_2(\overline w)=u\ne0.
\]
Both markings satisfy the hypotheses for the
trivial group. This proves every assertion.
\end{proof}

The counterexamples concern the necessity of the
hypotheses for a theorem applying to all such actions.
They do not classify every action outside those
hypotheses. The restriction \(n\geq2\) ensures that
the displayed quotient is abelian: in rank two,
\(F/\Gamma_3F\) is nonabelian. Finally, the based
normalization in the arithmetic corollary is essential
to the specified action. The inner action in the
fourth example has trivial outer class and a
nonsplit based module. The corollary therefore
does not identify the conjugation action on an
arithmetic source with a marked geometric power
action, and it makes no simultaneous splitting
assertion for the entire lower-central filtration.
\space
\section{Separation by all commutator-valued lift choices}
\label{sec:all-commutator-lifts}

Let \(p\) be any prime.  Commutators are written
\([a,b]=a^{-1}b^{-1}ab\).  For a pro-\(p\) group, the
commutator subgroup in the statement below is closed.  The words used
in the construction will in fact be finite products of commutators.

\begin{theorem}\label{thm:all-commutator-lift-retractions}
\label{thm-ihara-all-lift-intersection}
Let \(P\) be a free pro-\(p\) group on a finite or countably infinite
convergent free basis, of rank at least two.  Let \(r\geq0\) be finite
and form the free pro-\(p\) product
\[
 F=P*F(t_1,\ldots,t_r).
\]
For every \(\boldsymbol w=(w_1,\ldots,w_r)\in[P,P]^r\), let
\(q_{\boldsymbol w}:F\longrightarrow P\) be the continuous retraction
that fixes \(P\) and sends \(t_j\) to \(w_j\).  Then
\[
 \bigcap_{\boldsymbol w\in[P,P]^r}\ker q_{\boldsymbol w}=1,
 \qquad
 \ker q_{\boldsymbol w}
 =\overline{\langle t_jw_j^{-1}:1\leq j\leq r\rangle}^{\mathrm{normal}}_F.
\]
The image of \(t_jw_j^{-1}\) in \(F^{\mathrm{ab}}\) equals the image
of \(t_j\).  For every \(g\ne1\) in \(F\), there are such a tuple
\(\boldsymbol w\), a finite \(p\)-group \(U\), and a continuous map
\(v:P\to U\) with \(v(q_{\boldsymbol w}(g))\ne1\).
\end{theorem}

\sourcecredit{The complete statement and the standard Lyndon-marker
construction are in \cite[Theorem~2.1]{AndersonIharaSuccessor2026}.
The completed free-group algebra and Magnus coordinates are recalled in
\cite[\S3.1, (3.3), p.~8 of arXiv:2106.03675v2]{MinacPasiniQuadrelliTan2022};
standard Lyndon bracketing and its integral triangular expansion are
recalled in \cite[\S1, (1.1)--(1.2), pp.~1821--1822]{LalondeRam1995}.
The first proof gives an elementary faithful Magnus construction and
a two-run commutator encoding.  The second gives the complete three-run standard Lyndon construction and derives its particular
bracketing formula directly.  No novelty is claimed for the classical
Magnus or Lyndon inputs.}

\begin{proof}
\textit{Faithful finite-alphabet Magnus coordinates.}
For a finite alphabet \(Z_1,\ldots,Z_s\), write
\[
 \mathcal A_s=\mathbf F_p\langle\!\langle Z_1,\ldots,Z_s\rangle\!\rangle,
 \qquad \mathcal I_s=(Z_1,\ldots,Z_s).
\]
The group \(1+\mathcal I_s\) is the inverse limit of the finite
\(p\)-groups
\[
 U_{s,D}=1+\mathcal I_s/\mathcal I_s^{D+1}\qquad(D\geq1).
\]
Indeed, the inverse of \(1+a\) is the finite geometric series in each
quotient, and the number of its elements is
\(p^{\sum_{e=1}^D s^e}\).  The universal property of a free pro-\(p\)
group \(F_s\) gives a continuous Magnus map
\begin{equation}
 \mathcal M:F_s\longrightarrow1+\mathcal I_s,
 \qquad z_i\longmapsto1+Z_i.
 \label{eq:all-lifts-magnus}
\end{equation}
Here is a direct proof that this map is injective.  The augmentation
ideal \(J_Q\) of \(\mathbf F_p[Q]\) is nilpotent for every finite
\(p\)-group \(Q\).  This follows by induction on \(|Q|\).  If
\(Q\ne1\), its centre contains an element \(c\) of order \(p\): the
class equation gives nontrivial centre, and a suitable power of a
nonidentity central element has order \(p\).  The quotient of
\(\mathbf F_p[Q]\) by the central ideal \((c-1)\) is
\(\mathbf F_p[Q/\langle c\rangle]\).  If the latter augmentation ideal
has nilpotence index \(b\), then
\[
 J_Q^b\subseteq(c-1)\mathbf F_p[Q],\qquad
 J_Q^{bp}\subseteq(c-1)^p\mathbf F_p[Q]=0.
\]
The equality of the kernel with that ideal follows, for example, by
choosing coset representatives for \(\langle c\rangle\).
For any continuous homomorphism \(h:F_s\to Q\), substitution
\(Z_i\mapsto h(z_i)-1\) consequently defines a continuous algebra map
\(\mathcal A_s\to\mathbf F_p[Q]\).  On \(F_s\), its composition with
\(\mathcal M\) is \(h\) followed by the faithful inclusion of the
basis elements of \(Q\) in the group algebra.  Thus
\(\mathcal M(g)=1\) implies \(h(g)=1\) for every finite \(p\)-quotient.
The defining residual property of a pro-\(p\) group gives \(g=1\).

\paragraph{A family of explicit marker commutators.}
Choose two distinct basis elements \(x,y\) of \(P\), and let \(X,Y\)
be their Magnus variables.  For \(a\geq0\), define
\[
 u_0=x,\qquad u_{a+1}=[u_a,y],\qquad
 L_0=X,\qquad L_{a+1}=L_aY-YL_a.
\]
Induction gives
\begin{equation}
 L_a=\sum_{i=0}^{a}(-1)^i\binom ai Y^iXY^{a-i}.
 \label{eq:all-lifts-iterated-leading}
\end{equation}
This is a nonzero homogeneous polynomial of degree \(a+1\) over
\(\mathbf F_p\) for every \(p\): in the lexicographic order with
\(X<Y\), its least word is \(XY^a\), of coefficient \(1\).
For elements \(1+A\) and \(1+B\) of the augmentation group, with
first homogeneous parts \(A_e\) and \(B_f\), direct expansion of their
inverses shows that their commutator has first possible homogeneous
part
\begin{equation}
 A_eB_f-B_fA_e
 \quad\text{in degree }e+f.
 \label{eq:all-lifts-commutator-leading}
\end{equation}
If this polynomial is nonzero, it is the first nonzero homogeneous
part.  Consequently
\(\mathcal M(u_a)=1+L_a+\text{terms of degree greater than }a+1\).

Fix an integer \(d\geq0\) and assume \(r\geq1\).  Set, for
\(1\leq j\leq r\),
\begin{equation}
 a_j=d+j,\qquad b_j=d+2r+1-j,\qquad N=2d+2r+3,
 \qquad w_j=[u_{a_j},u_{b_j}].
 \label{eq:all-lifts-marker-choice}
\end{equation}
Then \(a_j+b_j+2=N\), and
\[
 d<a_j\leq d+r<b_j,
 \qquad
 \mathcal M(w_j)-1=C_j+\text{terms of degree greater than }N,
 \quad C_j=[L_{a_j},L_{b_j}].
\]
In particular \(w_j\in[P,P]\).  The least word of \(C_j\) is
\begin{equation}
 M_j=XY^{a_j}XY^{b_j},
 \label{eq:all-lifts-marker-word}
\end{equation}
with coefficient \(1\).  To see this without any basis theorem for
free Lie algebras, the least word of \(L_{a_j}L_{b_j}\) is \(M_j\),
whereas that of \(L_{b_j}L_{a_j}\) is
\(XY^{b_j}XY^{a_j}>M_j\), because \(a_j<b_j\).
Every comparison is between words of the same length, so
concatenation preserves the comparison.  This argument remains valid
in characteristic two.

\paragraph{Unique recovery of the marker positions.}
Let \(X_1,\ldots,X_s\) be the ordinary alphabet, containing \(X,Y\),
and let \(T_1,\ldots,T_r\) be new token letters.  Consider words having
exactly \(m\) token letters and exactly \(d\) ordinary letters.
Replace each \(T_j\) by \(M_j\), leaving ordinary letters unchanged.
This replacement is injective on that set of words.

For a proof, inspect the maximal consecutive runs of \(Y\) in an
encoded word.  The internal first run of the marker \(M_j\) has
length \(a_j\), between \(d+1\) and \(d+r\), and is bounded on both
sides by \(X\).  Its second run has length \(b_j>d+r\); it may be
extended by following ordinary \(Y\)'s, but cannot become shorter.
Every run formed entirely from ordinary letters has length at most
\(d\).  Thus the maximal runs of lengths in
\([d+1,d+r]\) are exactly the first runs of the markers.  Such a run
of length \(a\) identifies \(j=a-d\).  The marker starts at the \(X\)
immediately before that run and ends after the next \(X\) and its
following \(b_j\) letters \(Y\).  This recovers every marker interval
and its label.  Removing those intervals recovers the ordinary
letters in their original positions.  Possible ordinary letters at
the boundaries cause no ambiguity, even if they are \(X\) or \(Y\).
The argument uses the bound on the total number of ordinary letters;
it does not assert an unrestricted unique code for arbitrary words.

Now let \(H\) be any nonzero polynomial that is homogeneous of token
degree \(m\) and ordinary degree \(d\).  Then
\begin{equation}
 H(X_1,\ldots,X_s,C_1,\ldots,C_r)\ne0.
 \label{eq:all-lifts-finite-leading-separation}
\end{equation}
In fact, extend the order \(X<Y\) to the ordinary alphabet.
The least word contributed by any monomial of \(H\) is its marker
encoding, with the same coefficient.  Those encodings are distinct.
The least of them therefore cannot be cancelled by any other
monomial, nor by a nonleading term of the same monomial.  This proves
the assertion over every \(\mathbf F_p\), irrespective of vanishing
binomial coefficients elsewhere in the polynomials \(L_a\).

\paragraph{Separation of an arbitrary formal series.}
Assume first that \(P\) has finite rank, and let \(g\ne1\) in \(F\).
Write
\[
 f=\mathcal M(g)-1\in
 \mathbf F_p\langle\!\langle X_1,\ldots,X_s,T_1,\ldots,T_r
                         \rangle\!\rangle.
\]
The preceding injectivity argument gives \(f\ne0\).
If setting all \(T_j\) to zero leaves a nonzero series, the tuple
\(w_j=1\) already separates \(g\).  A nonzero coefficient at any
finite degree then also supplies the required finite quotient.
This covers \(r=0\) as well.

Otherwise, let \(m\geq1\) be the least number of token letters in a
word having a nonzero coefficient in \(f\).  Among those words, let
\(d\) be the least number of ordinary letters.  These minima exist
because they are minima of nonempty subsets of the nonnegative
integers.  Let \(H\) be the component of \(f\) with exactly \(m\)
token letters and \(d\) ordinary letters.  It is a nonzero finite
polynomial: the alphabet and the total length \(m+d\) are finite.
Choose \(w_j\) by \eqref{eq:all-lifts-marker-choice} for this \(d\).
The Magnus series of \(q_{\boldsymbol w}(g)\) is obtained by the
continuous substitution
\[
 T_j\longmapsto\mathcal M(w_j)-1.
\]
It is well defined on the entire formal series, since every substituted
series has positive augmentation degree.  More explicitly, only
finitely many input words can contribute to any prescribed output
degree.

Put \(D=mN+d\).  A word with more than \(m\) token letters has output
degree at least \((m+1)N>D\), because \(N>d\).  No word with fewer
than \(m\) token letters occurs in \(f\).  Among the words with
exactly \(m\) token letters, the ones with more than \(d\) ordinary
letters also contribute only above degree \(D\), and none with fewer
ordinary letters occurs.  Finally, using a higher homogeneous part
of any substituted \(T_j\) increases the output degree.  It follows
that the degree-\(D\) homogeneous part is exactly
\[
 H(X_1,\ldots,X_s,C_1,\ldots,C_r),
\]
which is nonzero by \eqref{eq:all-lifts-finite-leading-separation}.
This proves separation for the full series, including its infinite
tail and every possible cancellation.  Projection to
\(U_{s,D}=1+\mathcal I_s/\mathcal I_s^{D+1}\) gives a continuous
finite \(p\)-group separator which factors through
\(q_{\boldsymbol w}:F\to P\).

\paragraph{A convergent countable free basis.}
Now allow the basis of \(P\) to be countably infinite.  A nonidentity
\(g\in F\) is detected by some continuous homomorphism
\(h:F\to Q\) to a finite \(p\)-group.  Since the free basis of \(P\)
converges to \(1\), all but finitely many of its elements have image
\(1\) under \(h\).  Let \(S\) be a finite subset containing all the
exceptions and at least two distinct basis elements.  The continuous
retraction
\[
 \rho_P:P\to P_S
\]
fixes the free subgroup on \(S\) and sends the other basis elements
to \(1\).  Its existence and the identification of \(P_S\) as a
finite-rank free pro-\(p\) subgroup follow directly from the universal
property: the inclusion and retraction on the prescribed generators
compose to the identity.  Extend it to
\[
 \rho_F:F\to F_S=P_S*F(t_1,\ldots,t_r)
\]
by fixing every \(t_j\).  The map \(h\) factors through \(\rho_F\),
so \(\rho_F(g)\ne1\).

The finite-rank case provides \(w_j\in[P_S,P_S]\) and a finite
\(p\)-group map \(v_S:P_S\to U\) separating
\(q^S_{\boldsymbol w}(\rho_F(g))\).  Regard these same finite words
as elements of \([P,P]\).  Equality on all free generators gives
\[
 \rho_P q_{\boldsymbol w}=q^S_{\boldsymbol w}\rho_F.
\]
Thus \(v=v_S\rho_P\) has
\(v(q_{\boldsymbol w}(g))\ne1\).  This proves both the stated
intersection and its finite-separator clause without making any
finite-support assumption on \(g\).

\paragraph{The kernel and its abelian marking.}
For an arbitrary tuple \(\boldsymbol w\in[P,P]^r\), let
\[
 K=\overline{\langle t_jw_j^{-1}:1\leq j\leq r\rangle}
                                      ^{\mathrm{normal}}_F.
\]
Then \(K\subseteq\ker q_{\boldsymbol w}\), so the retraction induces
\(\overline q:F/K\to P\).  The inclusion of \(P\) induces a map
\(i:P\to F/K\) with \(\overline q\,i=\mathrm{id}_P\).
The compact image of \(i\) is closed.  It contains the images of
\(P\) and also of every \(t_j\), because \(t_jK=w_jK\).
These elements topologically generate \(F/K\), hence \(i\) is
surjective.  It is already injective from the displayed identity,
so \(\overline q\) is an isomorphism and
\(K=\ker q_{\boldsymbol w}\).  Lastly,
\(w_j\in[P,P]\subseteq[F,F]\), which proves the asserted equality
of the two abelian images.
\end{proof}

\begin{proof}[Second proof, using standard Lyndon markers]
\textit{A different marker family.}
Use the faithful finite-alphabet Magnus map established above.  This
also fixes the group commutator convention
\([a,b]=a^{-1}b^{-1}ab\).  Suppose first that \(P\) has finite rank,
that \(r\geq1\), and that \(g\ne1\) in \(F\).
If setting all \(T_j\) equal to zero leaves a nonzero Magnus series,
use the retraction \(t_j\mapsto1\) and any finite-degree truncation
that retains a nonzero coefficient.  Otherwise choose the least
number \(m\geq1\) of token letters in a nonzero monomial of
\(\mathcal M(g)-1\), and then the least number \(d\) of ordinary
letters among those monomials.  Let \(H\ne0\) be their sum.  It is a
finite polynomial, homogeneous of token degree \(m\) and ordinary
degree \(d\).

Choose two ordinary variables \(X<Y\), and choose an integer \(h>d\).
For \(1\leq j\leq r\), set
\begin{equation}
 V_j=XY^hXY^{h+j}XY^{h+r+1-j},
 \qquad \ell=3h+r+4.
 \label{eq:all-lifts-lyndon-markers}
\end{equation}
These markers all have length \(\ell>d\).  Each is a Lyndon word,
meaning that it is strictly smaller than every nontrivial cyclic
rotation.  A rotation starting with \(Y\) is larger because \(X<Y\).
A rotation starting at the second or third \(X\) has an initial
\(Y\)-run strictly longer than \(h\), and is therefore also larger.

Let \(B_j\) be the integral standard Lyndon bracketing of \(V_j\),
reduced modulo \(p\).  In standard bracketing, the right factor is the
longest proper Lyndon suffix; the bracket of a single letter is the
letter itself.  The classical triangular formula is
\begin{equation}
 B_j=V_j+\sum_{\substack{V>V_j\\|V|=\ell}}c_VV,
 \qquad c_V\in\mathbf F_p.
 \label{eq:all-lifts-lyndon-triangular}
\end{equation}
The definition and its integral triangular form are recalled in
\cite[\S1, (1.1)--(1.2), pp.~1821--1822]{LalondeRam1995}.
For this precise family, the following direct calculation proves
both the form of the standard bracket and
\eqref{eq:all-lifts-lyndon-triangular}, so that no general
Lyndon-basis theorem is needed as an additional input.

\paragraph{The standard bracket for these three runs.}
Put \(a=h\), \(b=h+j\), \(c=h+r+1-j\), and abbreviate
\(A=XY^a\), \(B=XY^b\), \(C=XY^c\).  Thus \(a<b,c\).
Use the right-bracket polynomials
\[
 L_0=X,\qquad L_{n+1}=[L_n,Y].
\]
Their explicit integral binomial expansion is
\eqref{eq:all-lifts-iterated-leading}; in particular their least
words are \(XY^n\), of coefficient \(1\).  Thus every
iteration uses the right bracket \(R_Y(Z)=[Z,Y]\).

A proper suffix that starts with \(Y\) and contains a later \(X\)
cannot be Lyndon, since rotation to that \(X\) decreases it.  A
suffix consisting only of \(Y\)'s is Lyndon only when it has length
one.  The only longer possible Lyndon suffixes of \(ABC\) therefore
start at the second or third \(X\).  If \(b<c\), the suffix \(BC\)
is Lyndon and is the longest such suffix.  If \(b>c\), rotation to
\(CB\) decreases \(BC\); if \(b=c\), it is a repeated word.  In
both of these cases \(BC\) is not Lyndon, and the longest proper
Lyndon suffix is \(C\).  The prefix \(AB\) is Lyndon because
\(a<b\), and its longest proper Lyndon suffix is \(B\).  Finally, the standard bracket of \(XY^n\) is \(L_n\),
as follows recursively by taking its final \(Y\) as the longest
proper Lyndon suffix.  Consequently
\begin{equation}
 B_j=
 \begin{cases}
  [L_a,[L_b,L_c]],& b<c,\\
  [[L_a,L_b],L_c],& b\geq c.
 \end{cases}
 \label{eq:all-lifts-standard-bracket-explicit}
\end{equation}
In the first case, the leading concatenations in the expansion are
\(ABC,ACB,BCA,CBA\).  Their least is \(ABC\): among the two
starting with \(A\), use \(b<c\), and the other two start with a
longer first \(Y\)-run.  In the second case the concatenations are
\(ABC,BAC,CAB,CBA\), whose least is again \(ABC\) because
\(a<b,c\).  The coefficient of \(ABC\) is \(1\) in both cases,
even when \(b=c\) or \(p=2\).  Replacing a leading word of one of
the \(L_n\)'s by any other term makes the full word larger, since
the factor lengths are fixed.  This proves the claimed triangular
formula integrally and after reduction modulo every prime.

For the actual group words use
\(u_0=x\), \(u_{n+1}=[u_n,y]\), and set
\[
 v_j=
 \begin{cases}
  [u_a,[u_b,u_c]],& b<c,\\
  [[u_a,u_b],u_c],& b\geq c.
 \end{cases}
\]
These words belong to \([P,P]\).  The commutator expansion
\eqref{eq:all-lifts-commutator-leading} shows that
\(\mathcal M(v_j)-1\) begins with \(B_j\) in degree \(\ell\).
Thus these are exactly group realizations of the standard brackets used in the construction of \cite[Theorem~2.1]{AndersonIharaSuccessor2026}.

\paragraph{The common signature and the entire series.}
Replace \(T_j\) in the words of \(H\) by \(V_j\).  The occurrences
of the signature \(XY^hX\) in any resulting word are exactly the
beginnings of the inserted markers.  Inside a marker the first
\(Y\)-run has length \(h\), and the other two runs have lengths
strictly larger than \(h\).  A run formed from ordinary letters
has length at most \(d<h\).  At a marker's end, the final run may
merge with following ordinary \(Y\)'s, but its length is already
larger than \(h\).  At a marker's beginning, its initial \(X\)
prevents any merger with the first run.  These observations also
exclude a signature straddling a boundary.

The signature determines every marker's starting point.  Its middle
run has length \(h+j\), identifying \(j\), and the common total
length \(\ell\) determines its endpoint even if its final run merges
with ordinary letters.  Removing all marker intervals recovers the
original word.  Hence different monomials of \(H\) have different
encoded words.  Choose the least encoded word among those with a
nonzero coefficient.  By
\eqref{eq:all-lifts-lyndon-triangular}, its coefficient in
\(H(X_1,\ldots,X_s,B_1,\ldots,B_r)\) is that same nonzero
coefficient; every other contribution is larger.  Thus this
polynomial is nonzero.

In the complete substituted series, it occurs in degree
\(m\ell+d\).  Terms with more than \(m\) tokens have degree at least
\((m+1)\ell>m\ell+d\).  No terms with fewer tokens occur, by the
choice of \(m\).  Terms with exactly \(m\) tokens and more than
\(d\) ordinary letters have larger degree, and no such term with
fewer ordinary letters occurs.  Higher-degree terms of
\(\mathcal M(v_j)-1\) also increase the degree.  The resulting
series therefore has a nonzero homogeneous part in degree
\(m\ell+d\), and \(q_{\boldsymbol v}(g)\ne1\).
Truncation after that degree gives the finite group
\[
 1+\mathcal I_s/\mathcal I_s^{m\ell+d+1},
\]
which is a finite \(p\)-group and still detects this coefficient.
The map to it factors through the chosen retraction to \(P\).

\paragraph{Infinite rank and both kernel clauses.}
If the basis is countably infinite and convergent, take a continuous
finite \(p\)-group quotient detecting \(g\).  Its restriction to
the basis of \(P\) is trivial outside a finite set.  Retain that set
and two distinct generators, and kill the others by a free
retraction.  The resulting finite-rank image of \(g\) remains
nonidentity.  Apply the preceding construction to that image.  All
its words \(v_j\) use only retained generators, so projection to the
retained free subgroup commutes with the substitutions on all of
\(F\).  The final finite separator is therefore the composite of
\(q_{\boldsymbol v}\), the projection on the retained subgroup,
and the finite-degree Magnus quotient just constructed.  This proves
the intersection for the original group as well.  For \(r=0\), the
only retraction is the identity and finite-quotient separation is
part of the pro-\(p\) topology.

For any prescribed tuple \(\boldsymbol w\in[P,P]^r\), imposing the
relations \(t_j=w_j\) means quotienting by the closed normal closure
of \(t_jw_j^{-1}\).  The image of \(P\) in this quotient is compact
and contains every topological generator, hence is the whole
quotient.  The descended retraction fixes it pointwise and is an
inverse to its inclusion.  The quotient is therefore exactly \(P\),
which proves the stated kernel formula.  Since each \(w_j\) has
trivial image in \(F^{\mathrm{ab}}\), the image of the relator
\(t_jw_j^{-1}\) is the original image of \(t_j\).  This completes
all clauses with the standard Lyndon family.
\end{proof}
\space
\section{Geometric Soul\'e normalization and integral generators}
\label{sec:soule-normalization}

We use the actual identification of the cyclotomic Galois kernel
\(H_2\) with \(M_2\) from Section~\ref{sec:two-length-kernels},
and the equality of its integral and rational outer filtrations from
Lemma~\ref{lem:integral-outer-filtration}. Thus
\(\mathcal L_m=F^mH_2/F^{m+1}H_2\) is the same integral lattice as
in Theorem~\ref{thm:aq-protwo-native-c}. For odd \(m\geq3\), let
\(d_m\) be the coefficient of
\(\operatorname{ad}(S)^{m-1}(T)\) in the depth-one part of the
degree-\(m\) symbol. Equivalently it is the coefficient of
\(S^{m-1}T\) in that symbol. Depth counts occurrences of \(T\).

The geometric normalization of the Soul\'e character is the Kummer
normalization of \citet[\S6.2, p.~115]{IharaICM1991}.
Choose compatible roots \(\zeta_{2^n}\), and, for \(n\geq2\), put
\[
 e_{m,n}=\prod_{\substack{0<a<2^n\\a\text{ odd}}}
            (\zeta_{2^n}^{a}-1)^{\langle a^{m-1}\rangle_n},
\]
where \(\langle\cdot\rangle_n\) is the positive representative
modulo \(2^n\). On the cyclotomic kernel the compatible Kummer
relations are
\[
 \sigma(e_{m,n}^{1/2^n})/e_{m,n}^{1/2^n}
       =\zeta_{2^n}^{\kappa_m(\sigma)}.
\]
The product and its roots are taken with the real-positive convention
in the cited construction. These characters factor through the
maximal pro-two extension unramified outside two and hence through
the actual group \(H_2\). The roots involved are unramified away from
two: the cyclotomic factors are units at every other finite prime,
and adjoining roots of degree a power of two is then unramified
there. The compatibility and the continuous character are the
classical Kummer construction, with this fixed normalization.

\begin{proposition}[Newton coefficients and Soul\'e normalization]
\label{prop:soule-integral-normalization}
\label{rem-ihara-two-soule-normalization}
For \(m=2i+3\), \(i\geq0\), the geometrically normalized Soul\'e
character satisfies
\begin{equation}\label{eq:soule-depth-normalization}
 \kappa_m|_{F^mH_2}
       =(2^{m-1}-1)(m-1)!\,d_m,
\end{equation}
and its exact image is
\begin{equation}\label{eq:soule-exact-image}
 \begin{aligned}
 d_m(F^mH_2)&=2^{\,m-3-v_2((m-1)/2)}\mathbb Z_2,\\
 \kappa_m(F^mH_2)&=2(2m-6)!\,\mathbb Z_2,\\
 v_2\bigl(\kappa_m(F^mH_2)\bigr)&=3i+v_2(i!)+1.
 \end{aligned}
\end{equation}
A Soul\'e element in weight \(m\) means the leading class of an
element of \(F^mH_2\) whose \(\kappa_m\)-value generates this
image ideal. For every choice of one such element in each odd
weight \(m\geq3\), these leading classes freely generate the
integral graded Lie algebra \(\mathcal L\) over \(\mathbb Z_2\).
The coefficients \(\delta_i\) of the rational Newton normal form
\eqref{eq-ihara-two-normal-form} are a different normalization:
\(v_2(\delta_i)=3i+v_2(i!)\). In particular,
\(\delta_0=1\), whereas \(\kappa_3(F^3H_2)=2\mathbb Z_2\).
\end{proposition}
\sourcecredit{The complete assertion is in \cite[Remark~6.3]{AndersonIharaSuccessor2026}. It refers to the
complete Soul\'e-elements remark following Theorem~C of
\cite{C5AProTwoGT2026}. Its integral lattice and exact depth-one
ideal have already been proved in
Theorem~\ref{thm:aq-protwo-native-c}; its Newton coefficients are
those of Proposition~\ref{prop:integral-newton-basis}.
The human arithmetic normalization is the power-series formula
of \citet[\S6.1--6.3, pp.~114--116]{IharaICM1991}, attributed
there to Anderson, Coleman, Deligne, Ihara, Kaneko and Yukinari.
The equivalent all-primes normalization is
\citet[\S1, (4)--(5), Theorem~B]{IharaKanekoYukinari1987}.
The exact dyadic ideal below is obtained from the already proved
integral arithmetic lattice, rather than from an odd-prime image
statement.}

\begin{proof}\proofanchor{prop:soule-integral-normalization:proof}
We first identify the character, including its sign and factorial.
The marking in \citet[\S2.3, pp.~105--106]{IharaICM1991} is the
tangential base point \(\overrightarrow{01}\), with a positive
loop \(x\) around zero and \(y\) transported along the interval
\((0,1)\). Its equation (2.3.2) is exactly
\(x\mapsto x^\chi\), \(y\mapsto f_g^{-1}y^\chi f_g\),
as in \eqref{eq:aq-c-normalized-law}. Thus the series used here
has the same marking; the footnote on p.~114 concerns the
different conventions in the earlier papers cited there.
In the geometric noncommutative coordinates of
\citet[\S6.1]{IharaICM1991}, write
\[
 f_g^{-1}=1+A_S S+A_T T,\qquad \psi_g=1+A_S S.
\]
The two summands separate the nonconstant words according to
their final letter. The commutative image of \(f_g\) is one.
Consequently the commutative images of \(A_SS\) and \(A_TT\)
sum to zero. If \(g\in F^mH_2\), then its first possible
homogeneous term has degree \(m\), and the depth-one part in
that degree is
\(d_m(g)\operatorname{ad}(S)^{m-1}(T)\).
In \(f_g^{-1}-1\), the coefficient of the word ending in \(T\)
is therefore \(-d_m(g)S^{m-1}T\). All the other words of that
Lie monomial end in \(S\). Their commutative sum is
\(+d_m(g)S^{m-1}T\), because the complete commutative sum is
zero. Terms with two or more occurrences of \(T\) do not affect
this coefficient. It follows that
\begin{equation}\label{eq:soule-coefficient-extraction}
 [s^{m-1}t]\log\psi_g^{\mathrm{ab}}(e^s-1,e^t-1)=d_m(g).
\end{equation}
Indeed substitution by \(e^s-1,e^t-1\) preserves the first
homogeneous term, and the formal logarithm also preserves it.

For multiplier one the arithmetic power-series formula in
\citet[\S6.3]{IharaICM1991} is
\begin{equation}\label{eq:soule-ihara-series}
 \log\psi_g^{\mathrm{ab}}(e^s-1,e^t-1)
 =\sum_{\substack{q\geq3\\q\text{ odd}}}
   \frac{\kappa_q(g)}{(2^{q-1}-1)q!}
          \bigl((s+t)^q-s^q-t^q\bigr).
\end{equation}
Its even-weight factor is one because the cyclotomic multiplier
is one. Only the summand \(q=m\) contributes to
\([s^{m-1}t]\), and that coefficient is
\(\kappa_m(g)/((2^{m-1}-1)(m-1)!)\).
Comparison with \eqref{eq:soule-coefficient-extraction} proves
\eqref{eq:soule-depth-normalization}.

The same sign can be checked in the three-variable convention
of \citet[\S1, (4)--(5), Theorem~B]{IharaKanekoYukinari1987}.
The conversion is explicit in the final remark of
\citet[\S6.5, p.~118]{IharaICM1991}: their commutative series
\(F_g\) is the corresponding prime component of
\[
 \frac{x^{\chi(g)}-1}{x-1}\,
 \frac{y^{\chi(g)}-1}{y-1}\,
 y^{(\chi(g)-1)/2}\,\psi_g^{\mathrm{ab}}(S,T),
 \qquad x=1+S,\quad y=1+T.
\]
On \(H_2\), all three prefactors are exactly one, so
\(F_g=\psi_g^{\mathrm{ab}}\). The earlier noncommutative series
also includes \(f_g(y,(xy)^{-1})\) and interchanges the variables;
its extra factor has commutative image one, and Ihara explicitly
notes the symmetry of \(\psi_g^{\mathrm{ab}}\). No change of the
depth-one coefficient is therefore hidden in this comparison.
There the logarithmic variables satisfy \(U+V+W=0\), and the
degree-\(m\) term is
\(\beta_m(U^m+V^m+W^m)/m!\). Since \(m\) is odd, its
\(U^{m-1}V\)-coefficient is \(-\beta_m/(m-1)!\).
Thus \(\beta_m=-(m-1)!d_m\), while their Theorem~B gives
\(\kappa_m=(1-2^{m-1})\beta_m\), yielding precisely
\eqref{eq:soule-depth-normalization}. The theorem is stated
for every prime; the opening of its \S3 explicitly includes
two through the regular-prime case. No restriction to odd
primes is used here.

Now put \(r=(m-1)/2=i+1\). Theorem~\ref{thm:aq-protwo-native-c}
gives the exact, attained depth-one ideal
\[
                  d_m(\mathcal L_m)=2^{2r-2-v_2(r)}\mathbb Z_2.
\]
The factor \(2^{m-1}-1\) is a unit. The elementary identity
\(v_2((2r)!)=r+v_2(r!)\) therefore gives
\[
 \begin{aligned}
 v_2\bigl(\kappa_m(F^mH_2)\bigr)
 &=2r-2-v_2(r)+v_2((2r)!)\\
 &=3r-2+v_2((r-1)!)\\
 &=3i+1+v_2(i!).
 \end{aligned}
\]
Applying the same factorial identity twice gives
\(v_2((4i)!)=3i+v_2(i!)\), including \(i=0\).
Since \(2m-6=4i\), equality of valuations of these nonzero
principal ideals proves \eqref{eq:soule-exact-image}. Attainment
follows from the actual group-element symbols realizing the
integral Hall basis in Theorem~\ref{thm:aq-protwo-native-c}.

Finally that theorem says that \(\mathcal L\) is freely
generated by \(P_3,P_5,P_7,\ldots\). The depth-one functional
vanishes on every proper Ihara bracket: each generator has
positive depth, and every term of a bracket has depth at least
the sum of the depths. In weight \(m\), the only length-one
Hall basis element is \(P_m\). Consequently every chosen
Soul\'e element has a unique form
\[
             Q_m=u_mP_m+R_m(P_3,P_5,\ldots,P_{m-2}),
              \qquad u_m\in\mathbb Z_2^\times,
\]
where \(R_m\) is a \(\mathbb Z_2\)-linear combination of proper
Hall words of total weight \(m\). The coefficient \(u_m\) is a
unit exactly because \(d_m(Q_m)\) generates the attained ideal
\(d_m(\mathcal L_m)\). The substitution \(P_m\mapsto Q_m\)
is an automorphism: in weight three invert its unit coefficient;
in each subsequent odd weight solve
\(P_m=u_m^{-1}(Q_m-R_m)\) using the already recovered lower
generators. Each fixed weight contains only finitely many Hall
words, so the inverse is defined in every homogeneous component.
It also extends continuously to the completion by weight.
Thus every such complete family freely generates the integral
graded Lie algebra. The last comparison follows from the exact
Newton valuation in Proposition~\ref{prop:integral-newton-basis}
and its empty product \(\delta_0=1\).
\end{proof}
\space
\section{The first Pollack relation in the derivation algebra}
\label{sec:first-pollack-relation}

Let \(p\) be a prime and let \(L\) be the free Lie algebra over
\(\mathbb Q_p\) on \(a,b\), realized in the free associative
algebra \(\mathbb Q_p\langle a,b\rangle\), with
\([u,v]=uv-vu\). Put
\[
 A_j=\operatorname{ad}_a^j(b),\qquad j\geq0.
\]
For every even \(k\geq2\), define the derivation \(\epsilon_k\)
by its values on the free generators:
\begin{equation}\label{eq:pollack-derivation-definition}
 \epsilon_k(a)=A_k,\qquad
 \epsilon_k(b)=
 \sum_{j=0}^{k/2-1}(-1)^j[A_j,A_{k-1-j}].
\end{equation}
These are Lie polynomials, so the associative Leibniz extension
restricts to a derivation of \(L\). Counting occurrences of the
two letters, \(\epsilon_k\) raises the bidegree by \((k-1,1)\).
The bracket of derivations is the commutator of their operators.

\begin{proposition}[The first Pollack relation]
\label{prop:first-pollack-relation}
\label{prop-ihara-pollack-explicit}
\label{prop:pollack-explicit}
The derivations in \eqref{eq:pollack-derivation-definition} satisfy
\begin{equation}\label{eq:pollack-first-relation}
 [\epsilon_4,\epsilon_{10}]
       -3[\epsilon_6,\epsilon_8]=0.
\end{equation}
Both commutators in this identity are nonzero.
\end{proposition}

\sourcecredit{This is Pollack's known relation. The identical
derivations, its expression as \(R_{\Delta,2}\), and the fact
that this depth-two relation holds in the derivation algebra itself
are given by \citet[\S1.2, author pp.~2--3]{BaumardSchneps2017},
who attribute it to Pollack's 2009 thesis. The proof is in \cite[Proposition~7.1]{AndersonIharaSuccessor2026}.
The full finite coefficient calculation, centralizer argument and
nonzero coefficient from that proof are given below.} \begin{proof} \emph{The boundary commutator.}
Write \(k=2h\). The identity
\[
 [a,[A_i,A_j]]=[A_{i+1},A_j]+[A_i,A_{j+1}]
\]
shows that
\begin{align*}
 [a,\epsilon_k(b)]
 &=\sum_{j=0}^{h-1}(-1)^j[A_{j+1},A_{k-1-j}]
   +\sum_{j=0}^{h-1}(-1)^j[A_j,A_{k-j}]\\
 &=[A_0,A_k].
\end{align*}
The terms indexed by \(1,\ldots,h-1\) cancel after reindexing
the first sum, and its final term is a multiple of
\([A_h,A_h]=0\). Consequently
\begin{equation}\label{eq:pollack-boundary}
 \epsilon_k([a,b])=[A_k,A_0]+[A_0,A_k]=0.
\end{equation}

\emph{The complete coefficients on the first generator.}
Differentiating each occurrence of \(a\) in the iterated
adjoint, and then its terminal \(b\), gives for \(n\geq1\)
\begin{align}
 \epsilon_k(A_n)
 ={}&\sum_{r=0}^{n-1}\binom n{r+1}
              [A_{k+r},A_{n-1-r}]
       \label{eq:pollack-adjoint-expansion}\\
 &+\sum_{j=0}^{k/2-1}(-1)^j
       \sum_{r=0}^{n}\binom nr
              [A_{j+r},A_{k-1-j+n-r}].\nonumber
\end{align}
Indeed the terms from the occurrences of \(a\) first take the form
\[
 \sum_{i=0}^{n-1}\operatorname{ad}_a^i
                    [A_k,A_{n-1-i}].
\]
Applying the binomial derivation rule to each bracket gives
\(\binom ir[A_{k+r},A_{n-1-r}]\); summing over
\(r\leq i\leq n-1\) gives \(\binom n{r+1}\).
Applying \(\operatorname{ad}_a^n\) to \(\epsilon_k(b)\)
gives the second line of \eqref{eq:pollack-adjoint-expansion}.

Here is an explicit coefficient rule for the finite collection
used next. Set \(\binom ns=0\) if \(s<0\) or \(s>n\), and put
\[
 B_{k,n}(i)=
 \begin{cases}\binom n{i-k+1},&i\geq k,\\0,&i<k\end{cases}
       +\sum_{j=0}^{k/2-1}(-1)^j\binom n{i-j}.
\]
Before reversing any brackets, this is the coefficient assigned
by \eqref{eq:pollack-adjoint-expansion} to
\([A_i,A_{k+n-1-i}]\). For \(k+\ell=14\), its oriented
coefficient in \([\epsilon_k,\epsilon_\ell](a)\) is therefore
\[
 B_{k,\ell}(j)-B_{k,\ell}(13-j)
       -B_{\ell,k}(j)+B_{\ell,k}(13-j),
 \qquad 0\leq j\leq6.
\]
The complete two rows, in the order
\([A_0,A_{13}],\ldots,[A_6,A_7]\), are
\begin{equation}\label{eq:pollack-coefficient-table}
\begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\ \hline
 [\epsilon_4,\epsilon_{10}](a)&0&0&-6&-33&-75&-90&-42\\
 {}[\epsilon_6,\epsilon_8](a)&0&0&-2&-11&-25&-30&-14
\end{array}.
\end{equation}
The displayed rule determines every entry by integer binomial
coefficients; all reversed brackets have been included. Since
the first row is three times the second, the derivation
\[
 D=[\epsilon_4,\epsilon_{10}]-3[\epsilon_6,\epsilon_8]
\]
satisfies \(D(a)=0\).

\emph{The second generator.}
Equation~\eqref{eq:pollack-boundary} also gives
\(D([a,b])=0\), and the derivation rule therefore implies
\([a,D(b)]=0\). We spell out the needed centralizer calculation
in the free associative algebra. If a finite polynomial \(P\)
commutes with \(a\), remove from it all terms that are powers
of \(a\); that removal preserves commutation. If a nonzero
polynomial remains, choose a word in its support with the smallest
number \(t\) of initial letters \(a\). The word contains a
\(b\), and appending \(a\) leaves that number equal to \(t\).
Its coefficient in \(Pa\) is nonzero, because appending a letter
is injective on words. Every word in \(aP\) has at least
\(t+1\) initial letters \(a\), a contradiction. Thus the
centralizer of \(a\) among finite associative polynomials consists
only of polynomials in \(a\).

The bidegree of each commutator defining \(D\) is \((12,2)\).
Every word of \(D(b)\), if nonzero, has exactly three occurrences
of \(b\). It cannot be a polynomial in \(a\). Hence
\(D(b)=0\), and a derivation vanishing on both free generators
is zero. This proves \eqref{eq:pollack-first-relation} in the
derivation algebra itself.

\emph{Nonvanishing of both commutators.}
The associative expansion
\[
 A_j=\sum_{s=0}^{j}(-1)^s\binom js a^{j-s}ba^s
\]
also makes the nonzero witness explicit. In
\([A_j,A_{13-j}]\), \(0\leq j\leq6\), the word
\(a^{11}ba^2b\) can arise only for \(j=0,1,2\), and only
from the negative product \(-A_{13-j}A_j\). Its respective
coefficients are \(-78,12,-1\). The first two columns of
\eqref{eq:pollack-coefficient-table} vanish. It follows that
this word has coefficient \(6\) in
\([\epsilon_4,\epsilon_{10}](a)\) and coefficient \(2\) in
\([\epsilon_6,\epsilon_8](a)\). Both are nonzero in
\(\mathbb Q_p\), proving the last clause.
\end{proof}

All coefficients used in the proof are integers. The identity
therefore survives scalar extension to every \(\mathbb Q_p\).

\subsection{The map to the arithmetic image}
\label{subsec:pollack-arithmetic-map}

We give the full arithmetic application of the proof.
Let \(K\) be an imaginary quadratic field of class number one,
let \(p>3\) split in \(K\), and let \(E/K\) have complex
multiplication by \(\mathcal O_K\). Put \(X=E\setminus\{0\}\),
write \(\Pi\) for its geometric pro-\(p\) fundamental group,
and use the actual outer Galois action to define
\[
 F^nG_K=\ker\bigl(G_K\longrightarrow
                  \operatorname{Out}(\Pi/\Gamma_{n+1}\Pi)\bigr),
 \qquad
 \mathfrak g_X=\bigoplus_{n>0}F^nG_K/F^{n+1}G_K.
\]
The two CM Tate characters supply the bigrading. For
\(w_K=|\mathcal O_K^\times|\), its proposed generator indices are
\[
 I_K=\{(m_1,m_2):m_1,m_2>0,\quad
           m_1\equiv m_2\pmod{w_K},\quad(m_1,m_2)\ne(1,1)\}.
\]
The freeness proposal discussed here is the assertion that
\(\mathfrak g_X\otimes\mathbb Q_p\) is the free bigraded Lie
algebra on one generator at every index in \(I_K\).
It is the former Conjecture~1.8 of
\citet[pp.~4--5]{IshiiGraded2026}; the relation and its
consequence are already identified in his Remark~1.9.

We specify the arithmetic map used in this consequence. Choose
symplectic generators in the completed geometric Lie algebra,
so that the boundary line is spanned by \(z=[a,b]\).
This is the choice in the proof of
\citet[Proposition~3.3, pp.~12--14]{IshiiGraded2026}.
In positive bidegrees, let \(\operatorname{Der}^{*}(L)\) denote
the derivations annihilating \(z\), and let
\(\operatorname{OutDer}^{*}(L)\) be their image in outer
derivations. The particular quotient in that proposition is
\begin{equation}\label{eq:pollack-outer-quotient}
 q:\operatorname{Der}^{*}(L)\big/
       \mathbb Q_p\operatorname{ad}_z
       \ \xrightarrow{\ \sim\ }\ \operatorname{OutDer}^{*}(L).
\end{equation}
The same statement for the complete Lie algebras gives this
one on their homogeneous pieces. The inner derivation
\(\operatorname{ad}_z\) has bidegree \((1,1)\). Thus the
map to outer derivations has zero kernel, and is an isomorphism
onto the indicated outer component, at each of
\begin{equation}\label{eq:pollack-needed-bidegrees}
 (3,1),\quad(5,1),\quad(7,1),\quad(9,1),\quad(12,2).
\end{equation}

Let \(\mathfrak u_K\) be the Lie algebra of the prounipotent
radical of the Zariski closure of this same outer Galois image,
with the finite CM automorphism group divided out as in Ishii.
His Lemma~3.6, p.~14, identifies
\(\mathfrak g_X\otimes\mathbb Q_p\) with
\(\operatorname{Gr}^{W}\mathfrak u_K\), reversing the sign of
the weights. The inclusion of the actual image, together with
the weight filtration of Proposition~3.3(4), therefore supplies
an injective bigraded Lie homomorphism
\begin{equation}\label{eq:pollack-arithmetic-injection}
 \iota:\mathfrak g_X\otimes\mathbb Q_p
              \lhook\joinrel\longrightarrow
                   \operatorname{OutDer}^{*}(L).
\end{equation}
These are the specified maps attached to the action. The
rational comparison of filtrations, weighted density and
strictness used in Ishii's argument are its cited
Hain--Matsumoto inputs; no assertion of an integral comparison
is needed here.

For odd \(m>1\), the space
\(\operatorname{Der}^{*}(L)_{(m,1)}\) is exactly
\(\mathbb Q_p\epsilon_{m+1}\). To see this directly, a
derivation \(d\) of that bidegree sends \(a\) to a Lie
polynomial with \(m+1\) occurrences of \(a\) and one of \(b\).
That Lie space is spanned by \(A_{m+1}\): in any bracket
containing only one \(b\), the other factor contains only
\(a\)'s, and hence is zero unless it is the single letter
\(a\); induction then gives an iterated adjoint.
Write \(d(a)=cA_{m+1}\). The derivation
\(d-c\epsilon_{m+1}\) kills both \(a\) and \(z\).
The centralizer argument already proved then makes its value
on \(b\) zero, because that value has two occurrences of
\(b\). Thus \(d=c\epsilon_{m+1}\), as asserted.

Suppose now that \(w_K=2\) and that the proposed free
generators \(\sigma_{(m,1)}\), \(m=3,5,7,9\), all are
nonzero. Their four bidegrees belong to \(I_K\). By
\eqref{eq:pollack-arithmetic-injection},
\eqref{eq:pollack-needed-bidegrees} and the preceding
one-dimensionality, there are nonzero scalars \(c_m\) such that
\[
 \iota(\sigma_{(m,1)})=q(c_m\epsilon_{m+1}),
 \qquad m=3,5,7,9.
\]
Here \(q\) also denotes the natural map before taking its
quotient. The images of the following expression vanish by
\eqref{eq:pollack-first-relation}, and injectivity gives
\begin{equation}\label{eq:pollack-arithmetic-relation}
 c_5c_7[\sigma_{(3,1)},\sigma_{(9,1)}]
       -3c_3c_9[\sigma_{(5,1)},\sigma_{(7,1)}]=0.
\end{equation}
Indeed its image is the nonzero scalar
\(c_3c_5c_7c_9\) times the outer image of the first Pollack
relation. In a free Lie algebra on the proposed generators,
the two commutators in \eqref{eq:pollack-arithmetic-relation}
are linearly independent: their associative expansions have
the four distinct words
\[
 \sigma_{(3,1)}\sigma_{(9,1)},\quad
 \sigma_{(9,1)}\sigma_{(3,1)},\quad
 \sigma_{(5,1)}\sigma_{(7,1)},\quad
 \sigma_{(7,1)}\sigma_{(5,1)}.
\]
This proves that the proposed freeness fails. If any one of
the four proposed generators vanishes, its required nonzero
generator component already fails, with the same conclusion.
The proof uses the faithful arithmetic map and is independent
of a choice of normalization of these generators.

For \(K=\mathbb Q(i)\) and
\(K=\mathbb Q(\sqrt{-3})\), one has \(w_K=4\) and \(6\),
respectively. The index \((3,1)\) then fails the required
congruence, so the four-generator contradiction does not apply.
No freeness assertion in either exceptional case, or
presentation of the full Galois group, follows from this
calculation.
\space
\section{Fixed parts of a two-variable module}
\label{sec:semilinear-two-variable-fixed-part}

Let \(p\) be odd and put
\[
 R=\mathbb Z_p[[S,T]],\qquad
 \iota(S)=T,\quad \iota(T)=S.
\]
The topology on \(R\) is the \((p,S,T)\)-adic topology.
In the split CM setting, \(S=\gamma_1-1\) and
\(T=\gamma_2-1\), where complex conjugation interchanges the
two local unit directions.  The following argument concerns the
resulting module structure itself.  It requires no identification
of an abstract module with an arithmetic class-group module.

A semilinear involution on a compact \(R\)-module \(M\) is a
continuous additive map \(c:M\to M\) satisfying
\[
 c^2=1,\qquad c(rm)=\iota(r)c(m)
 \quad(r\in R,\ m\in M).
\]
In particular, \(c\) is \(\mathbb Z_p\)-linear.  The module action
is continuous, and \(M\) is Hausdorff.  Write
\(M^+=\ker(c-1)\) and \(M^-=\ker(c+1)\).

\begin{proposition}\label{prop:semilinear-fixed-ring-and-support}
\label{prop-ihara-cm-plus}\label{prop:cm-plus}
Let \(M\) be a finitely generated compact \(R\)-module with a
continuous semilinear involution \(c\).  For \(m\in M^+\),
\begin{equation}
 Sm\in M^+\quad\Longleftrightarrow\quad(S-T)m=0.
 \label{eq:semilinear-fixed-element-criterion}
\end{equation}
Consequently, \(M^+\) is an \(R\)-submodule if and only if
\((S-T)M^+=0\).  It is always a module over the invariant ring
\begin{equation}
 R^\iota=\mathbb Z_p[[x,y^2]],\qquad
 x=\frac{S+T}{2},\quad y=\frac{S-T}{2}.
 \label{eq:semilinear-invariant-power-series-ring}
\end{equation}
If \(M^+\) has finite cardinality, then
\begin{equation}
 (S-T)M[1/p]=0.
 \label{eq:semilinear-finite-plus-diagonal}
\end{equation}
\end{proposition}

\sourcecredit{This is the module calculation of \cite[Proposition~7.2]{AndersonIharaSuccessor2026}.
The original polynomial-density argument and both equivalent eigenspace calculations are given below, together with a direct formal-series proof using the diagonal ideal.  These are elementary
module arguments; no novelty is claimed for averaging by an
involution of invertible order.  In the source arithmetic setting
\(p\geq5\); the calculation itself holds for every odd \(p\).
Here ``finite'' means finite cardinality.}

\begin{proof}
\textit{The pointwise condition.}
For a fixed element \(m\), semilinearity gives \(c(Sm)=Tm\).
It follows that \(c(Sm)=Sm\) exactly when \((S-T)m=0\), proving
\eqref{eq:semilinear-fixed-element-criterion}.  If \(M^+\) is an
\(R\)-submodule, apply this criterion to every \(m\in M^+\).
This gives the necessity of the asserted annihilation condition.

\textit{Stability under every formal series.}
Suppose conversely that \((S-T)M^+=0\).  The diagonal map
\[
 d:R\longrightarrow\mathbb Z_p[[U]],\qquad d(S)=d(T)=U
\]
has kernel \((S-T)\).  Indeed, the continuous coordinate change
\(R=\mathbb Z_p[[T,V]]\), \(V=S-T\), identifies \(d\) with
evaluation at \(V=0\), whose kernel consists exactly of series
divisible by \(V\).  Since \(d\iota=d\), for every \(r\in R\)
there is \(s\in R\) with \(\iota(r)-r=(S-T)s\).  Thus
\[
 c(rm)-rm=(\iota(r)-r)m=(S-T)sm=0
 \qquad(m\in M^+).
\]
This proves stability under all of \(R\), with no preliminary
assumption that \(M^+\) was already an \(R\)-submodule.

The original topological argument gives the same conclusion directly.
The annihilation condition implies \(Sm=Tm\), so both \(Sm\) and
\(Tm\) are fixed.  Repeating this argument shows stability under
polynomials in \(S,T\) with coefficients in \(\mathbb Z_p\).
Such polynomials are dense in \(R\).  The subgroup \(M^+\) is
closed, being the kernel of the continuous map \(c-1\) into the
Hausdorff group \(M\).  If polynomials \(r_n\) tend to \(r\),
continuity gives \(r_nm\to rm\), and closedness gives
\(rm\in M^+\).  This completes the density proof.

\textit{The coefficient ring that always acts.}
Because \(2\in\mathbb Z_p^\times\), the inverse substitutions
\(S=x+y\), \(T=x-y\) identify \(R\) topologically with
\(\mathbb Z_p[[x,y]]\).  Here \(\iota(x)=x\) and
\(\iota(y)=-y\).  A formal series has a unique expansion
\[
 r=\sum_{i,j\geq0}a_{ij}x^iy^j.
\]
Equality \(\iota(r)=r\) forces \(2a_{ij}=0\) for odd \(j\),
and hence \(a_{ij}=0\).  Conversely, all even powers of \(y\)
are fixed.  The resulting series are precisely the image of the
injective continuous substitution
\(\mathbb Z_p[[X,Y]]\to R\), \(X\mapsto x\),
\(Y\mapsto y^2\), proving
\eqref{eq:semilinear-invariant-power-series-ring} as an equality
of complete rings.  For \(r\in R^\iota\) and \(m\in M^+\),
the identity \(c(rm)=rm\) proves the asserted module action.

\textit{A finite fixed part and rational annihilation.}
The continuous \(\mathbb Z_p\)-linear operators
\[
 e_+=\frac{1+c}{2},\qquad e_-=\frac{1-c}{2}
\]
are complementary idempotents.  Their images are respectively
\(M^+\) and \(M^-\), so
\(M=M^+\oplus M^-\) as a topological \(\mathbb Z_p\)-module.
No \(R\)-linearity is asserted for these projectors.
Semilinearity gives
\[
 yM^+\subseteq M^-,\qquad yM^-\subseteq M^+.
\]
If \(M^+\) is finite, it is killed by some power of \(p\): its
additive group is a finite \(\mathbb Z_p\)-module and every integer
prime to \(p\) acts invertibly.  Consequently \(M^+[1/p]=0\).
Localizing the direct sum therefore yields
\(M[1/p]=M^-[1/p]\), and the second displayed inclusion gives
\(yM[1/p]=0\).  Since \(S-T=2y\), this proves
\eqref{eq:semilinear-finite-plus-diagonal}.

Equivalently, as in the original proof, the extended involution is
\(-1\) on all of \(M[1/p]\).  Applying semilinearity to an
arbitrary \(Sv\) in that localization gives
\[
 -Sv=c(Sv)=T c(v)=-Tv,
\]
which proves the same annihilation directly.  Both arguments conclude
only after inverting \(p\).
\end{proof}

\begin{example}[Fixed elements need not form a module over the full ring]
\label{ex:semilinear-fixed-ring-not-full-module}
Take \(M=R\) and \(c=\iota\).  Then \(1\in M^+\), while
\(c(S)=T\ne S\).  Thus \(S\notin M^+\), and \(M^+\) is not
an \(R\)-submodule.  The obstruction is exactly
\((S-T)\cdot1\ne0\).
\end{example}

\begin{example}[A finite fixed part does not force rational cyclicity]
\label{ex:semilinear-finite-plus-noncyclic}
Put \(A=R/(S-T)\) and \(M=A\oplus A\), and let \(c\) act by
\(-1\).  The induced involution on \(A\) is the identity, so
\(c(rm)=\iota(r)c(m)\).  Thus this is a continuous semilinear
involution.  Since \(2\) is invertible, \(M^+=0\), a finite group.
Nevertheless the maximal ideal
\(\mathfrak m=(S,T)\) of \(R[1/p]\) has residue field
\(\mathbb Q_p\), and
\[
 M[1/p]/\mathfrak mM[1/p]\simeq\mathbb Q_p^2.
\]
If \(M[1/p]_{\mathfrak m}\) were cyclic over
\(R[1/p]_{\mathfrak m}\), its residue vector space would have
dimension at most one.  This contradiction proves that it needs two
generators there.  These two examples are abstract module
calculations; neither asserts an arithmetic realization.
\end{example}
\space
\chapter{Positive powers and additive parameters}
\label{ch:positive-powers}
\section{The least universal exponent near the identity}
\label{sec:universal-nilpotent-exponent}

An additive parameter through a section \(g\) of a group scheme
\(G/S\) is an \(S\)-group homomorphism
\(u:\mathbf G_{a,S}\to G\) with \(u(1)=g\).
All rings below are commutative with identity.

\begin{theorem}\label{thm:universal-nilpotent-exponent}
\label{thm-pp-main-nilpotent}
\label{thm-pp-main-nilpotent-sharp}
Let \(A\) be any ring, let \(G/A\) be a separated group scheme,
and let \(J\subseteq A\) be an ideal with \(J^r=0\), where
\(r\geq1\).  Suppose that \(h\in G(A)\) reduces to the identity
in \(G(A/J)\).  Put
\[
 c_r=\operatorname{lcm}(1,2,\ldots,r-1),\qquad c_1=c_2=1.
\]
There exists an \(A\)-group homomorphism
\(u:\mathbf G_{a,A}\to G\) with \(u(1)=h^{c_r}\).
The ideal \(J\) need not be finitely generated, and \(G\) need not
be affine, flat, commutative, or of finite type.  If \(A\) is a
\(\mathbf Q\)-algebra, there is an additive parameter through
\(h\) itself.  Moreover, an integer \(m>0\) has the stated existence
property for every quadruple \((A,G,J,h)\) with the given bound
\(r\) if and only if \(c_r\mid m\).  Necessity already holds for
\[
 A=\mathbf Z[\epsilon]/(\epsilon^r),\qquad
 J=(\epsilon),\qquad G=\mathbf G_{m,A},\qquad h=1+\epsilon.
\]
\end{theorem}

\sourcecredit{The complete statement and the filtered-binomial-algebra
construction are in \cite[Theorem~E and \S10]{PositivePowers2026}.
The classical integer-valued-polynomial algebra, its binomial basis,
and the associated Hilbert additive group scheme are recalled in
\cite[\S5.1, the paragraph preceding Definition~5.1,
p.~21 of arXiv:2411.17441v2]{HedenlundMoulinos2025}.
The first proof constructs the parameter through convolution on the
actual infinitesimal neighbourhoods and proves multiplicativity
coefficientwise.  The second uses the binomial-algebra,
translation and separated-equalizer construction, together with its
uniqueness-based proof of optimality.  The required elementary
binomial facts and rational uniqueness are proved below.}

\begin{proof}
\textit{Integral binomial polynomials.}
For an integer \(m>0\), write
\[
 b_k(T)=\binom{mT}{k},\qquad b_0(T)=1.
\]
If \(m\) is divisible by \(1,\ldots,r-1\), then for
\(1\leq k<r\),
\begin{equation}
 b_k(T)=\frac{m}{k}T
       \prod_{i=1}^{k-1}\left(\frac{m}{i}T-1\right)
       \in\mathbf Z[T].
 \label{eq:nilpotent-exponent-integral-binomial}
\end{equation}
Thus all the coefficients used below are integral.  Two polynomial
identities will be needed.  The first is Vandermonde's identity
\begin{equation}
 b_k(S+T)=\sum_{a+b=k}b_a(S)b_b(T),\qquad k<r.
 \label{eq:nilpotent-exponent-vandermonde}
\end{equation}
For the second, let \(C_{k,a,b}\) be the number of ordered pairs of
subsets of a \(k\)-element set, of sizes \(a,b\), whose union is
the entire set.  Equivalently,
\[
 C_{k,a,b}=
 \begin{cases}
 \displaystyle\frac{k!}{(k-a)!(k-b)!(a+b-k)!},
       &\max(a,b)\leq k\leq a+b,\\[4pt]
 0,&\text{otherwise}.
 \end{cases}
\]
Choosing the union first gives the identity
\begin{equation}
 b_a(T)b_b(T)=\sum_{k=\max(a,b)}^{a+b}C_{k,a,b}b_k(T),
 \qquad a+b<r.
 \label{eq:nilpotent-exponent-product}
\end{equation}
For completeness, both identities first follow by counting subsets
of finite sets when the binomial arguments are nonnegative integers.
They are therefore identities in the corresponding polynomial rings
over \(\mathbf Q\), because a rational polynomial vanishing on all
such integers, or on their Cartesian product, is zero.  After
substituting \(mS,mT\), every displayed polynomial has integral
coefficients by \eqref{eq:nilpotent-exponent-integral-binomial}.
Hence the identities hold over \(\mathbf Z\), and then over every
ring by base change.  This argument does not infer a polynomial
identity from its point values over a ring with torsion.

\paragraph{Coordinates on an affine neighbourhood of the identity.}
First assume that there is an affine open subscheme
\(V=\operatorname{Spec}B\subseteq G\) containing the image of the
whole identity section \(e:\operatorname{Spec}A\to G\).
Let \(e^*:B\to A\) be its evaluation map, and put
\(I=\ker e^*\).  The structure map \(A\to B\) splits \(e^*\),
so \(B=A\oplus I\) as \(A\)-modules.  No flatness assertion is
involved in this splitting.

Every power \(h^n\), \(n\geq0\), reduces to \(e\) modulo \(J\).
A nilpotent thickening induces a homeomorphism on underlying
spectra: every prime contains its nilpotent ideal.  Thus every
\(h^n\) has its image in \(V\), and gives an \(A\)-algebra map
\[
 \phi_n:B\to A,\qquad \phi_n(f)=f(h^n),\qquad \phi_0=e^*.
\]
For every \(a\geq0\) these maps send \(I^a\) into \(J^a\),
with the convention \(I^0=B\), \(J^0=A\).

Although \(V\) need not be a subgroup, multiplication has all the
infinitesimal restrictions that are needed.  For a positive integer
\(q\), put
\[
 B^{[q]}=\underbrace{B\otimes_A\cdots\otimes_A B}_{q\text{ factors}},
 \qquad I_q=\sum_{i=1}^q I_i,
 \qquad C_{q,r}=B^{[q]}/I_q^r,
\]
where \(I_i\) is generated by \(I\) in the \(i\)-th factor.
The quotient \(B^{[q]}/I_q\) is \(A\), and \(I_q/I_q^r\) is
nilpotent.  The \(q\) universal points of \(V\) over
\(C_{q,r}\) therefore all reduce to the identity.  Their product
in \(G(C_{q,r})\) again has underlying image in the identity
section, hence factors through the open subscheme \(V\).  It defines
an \(A\)-algebra map
\begin{equation}
 \Delta_{q,r}:B\longrightarrow C_{q,r}.
 \label{eq:nilpotent-exponent-infinitesimal-product}
\end{equation}
It sends \(I\) into \(I_q/I_q^r\).  The usual associativity and
identity diagrams for these maps are restrictions of the actual
group-scheme diagrams.  Their construction uses ordinary tensor
products and nilpotent quotients, without any exactness or flatness
assumption on \(B\).

\paragraph{Convolution and the order of finite differences.}
Consider \(A\)-linear maps \(\lambda:B\to A\) satisfying
\(\lambda(I^a)\subseteq J^a\) for all \(a\geq0\).
For two such maps, \(\lambda\otimes\eta\) kills \(I_2^r\): a
term from \(I^a\otimes I^b\), \(a+b=r\), maps into
\(J^{a+b}=0\).  Define their convolution by
\[
 \lambda*\eta=(\lambda\otimes\eta)\Delta_{2,r}.
\]
The result again has the same filtration property.  Indeed,
\(\Delta_{2,r}(I^a)\subseteq I_2^a/I_2^r\), and every summand of
total degree at least \(a\) evaluates into \(J^a\).
This convolution is associative, as follows by evaluating the
associativity diagram on \(C_{3,r}\); every triple tensor of such
maps kills \(I_3^r\).  Its identity is \(\phi_0\), by the identity
section diagrams.  Evaluation on the actual powers gives
\[
 \phi_i*\phi_j=\phi_{i+j}.
\]
The convolution algebra need not be commutative.  Only powers of one
of its elements will occur.

Set \(D=\phi_1-\phi_0\) and
\(\mu_k=D^{*k}\), with \(\mu_0=\phi_0\).  The binomial formula in
this associative algebra gives
\begin{equation}
 \mu_k(f)=\sum_{i=0}^k(-1)^{k-i}\binom ki f(h^i),
 \qquad
 \phi_n=\sum_{k=0}^n\binom nk\mu_k.
 \label{eq:nilpotent-exponent-differences}
\end{equation}
In addition to preserving the filtration, \(D\) maps all of \(B\)
into \(J\).  Using \eqref{eq:nilpotent-exponent-infinitesimal-product}
with \(q=k\) therefore shows
\begin{equation}
 \mu_k=(D\otimes\cdots\otimes D)\Delta_{k,r},
 \qquad \mu_k(B)\subseteq J^k\quad(k\geq1).
 \label{eq:nilpotent-exponent-order}
\end{equation}
The tensor functional descends to \(C_{k,r}\) by the same
filtration argument.  Its values lie in \(J^k\) because each of its
\(k\) factors has values in \(J\).  Consequently
\(\mu_k=0\) for every \(k\geq r\).  These conclusions remain valid
when \(I\) or \(J\) is not finitely generated.

\paragraph{The interpolation is an algebra homomorphism.}
Define an \(A\)-linear polynomial map
\begin{equation}
 \Phi_T:B\longrightarrow A[T],\qquad
 \Phi_T(f)=\sum_{k=0}^{r-1}b_k(T)\mu_k(f).
 \label{eq:nilpotent-exponent-parameter}
\end{equation}
It sends \(1\) to \(1\), because \(\mu_0(1)=1\) and
\(\mu_k(1)=0\) for \(k>0\).  We now check multiplicativity
coefficientwise over \(A\).

For \(f,g\in B\), apply
\eqref{eq:nilpotent-exponent-differences} to \(fg\), and use that
\(\phi_i\) is an algebra map.  Substituting its Newton expansion
for each factor yields
\begin{equation}
 \mu_k(fg)=\sum_{a,b=0}^k C_{k,a,b}\mu_a(f)\mu_b(g).
 \label{eq:nilpotent-exponent-difference-product}
\end{equation}
To verify the coefficient, the direct expansion gives
\[
 \sum_{i=0}^k(-1)^{k-i}\binom ki\binom ia\binom ib.
\]
Inclusion--exclusion on the missing elements of a \(k\)-element set
identifies this integer with \(C_{k,a,b}\): it counts pairs of
subsets of the prescribed sizes with no missing union element.
This proves \eqref{eq:nilpotent-exponent-difference-product} for
all \(k\), without division in \(A\).

The product \(\mu_a(f)\mu_b(g)\) vanishes when \(a+b\geq r\),
by \eqref{eq:nilpotent-exponent-order}; this includes the evident
convention for \(a=0\) or \(b=0\).  For the remaining pairs,
\eqref{eq:nilpotent-exponent-product} identifies its coefficient
in \(\Phi_T(fg)\) with its coefficient in
\(\Phi_T(f)\Phi_T(g)\).  Thus \(\Phi_T\) is an \(A\)-algebra
map, and defines a morphism
\[
 u_m:\mathbf G_{a,A}\longrightarrow V\longrightarrow G.
\]
It reduces to \(e\) modulo \(J\), since all terms with \(k>0\)
have coefficients in \(J\).

The group law follows by an equally integral identity.  Work over
\(A[S,T]\) and extend the same convolution maps by scalars.
Since \(\mu_a*\mu_b=\mu_{a+b}\) and \(\mu_k=0\) for
\(k\geq r\), Vandermonde gives
\begin{align*}
 \Phi_S*\Phi_T
 &=\sum_{0\leq a,b<r}b_a(S)b_b(T)\mu_{a+b}\\
 &=\sum_{k=0}^{r-1}\left(\sum_{a+b=k}b_a(S)b_b(T)\right)\mu_k
 =\Phi_{S+T}.
\end{align*}
The sums are finite after the vanishing just proved.  Convolution of
these evaluation maps is evaluation on the actual product in \(G\),
because both points reduce to \(e\) and so their product is computed
by \(\Delta_{2,r}\).  Hence \(u_m(S+T)=u_m(S)u_m(T)\) as
morphisms of schemes.  Also \(u_m(0)=e\), and
\eqref{eq:nilpotent-exponent-differences} at the positive integer
\(m\) gives
\[
 \Phi_1=\sum_{k=0}^{r-1}\binom mk\mu_k=\phi_m,
 \qquad u_m(1)=h^m.
\]
Thus the local construction is an actual group-scheme homomorphism.

\paragraph{Existence and gluing of the affine neighbourhoods.}
Return to an arbitrary separated \(G/A\), and put
\(S=\operatorname{Spec}A\).  For each \(s\in S\), choose an affine
open \(V\subseteq G\) containing \(e(s)\).  The open set
\(e^{-1}(V)\) contains a principal neighbourhood \(S_f\) of \(s\).
The intersection \(V\cap G_{S_f}\) is a principal open of the
affine scheme \(V\), hence affine, and it contains \(e(S_f)\).
Every power of \(h|_{S_f}\) also factors through it, by the nilpotent
thickening argument above.  This supplies the required affine local
constructions over a cover of the base by principal opens.

They agree on overlaps.  After restricting two of these opens to a
common principal base open, let \(V_1,V_2\) be their affine identity
neighbourhoods.  Their intersection \(W\) is affine: it is
\(V_1\times_GV_2\), a closed subscheme of
\(V_1\times_SV_2\), because the diagonal of \(G/S\) is closed.
The latter product is affine.  The intersection contains the entire
identity section and every \(h^i\) over that base.  Apply the same
construction on \(W\).  Its coordinate formula
\eqref{eq:nilpotent-exponent-parameter}, with the finite differences
\eqref{eq:nilpotent-exponent-differences}, commutes with restricting
any regular function from \(V_1\) or \(V_2\) to \(W\).  Hence its
composites into \(V_1\) and \(V_2\) are exactly the two previously
constructed morphisms.  They therefore agree as morphisms into
\(G\).  Gluing produces \(u_m:\mathbf G_{a,A}\to G\).
The group law and \(u_m(1)=h^m\) hold on the base cover, hence
hold globally.  No representation of \(G\), affineness of \(G\),
flatness, or finite-generation hypothesis has entered the argument.

Taking \(m=c_r\) proves the first assertion.  More generally the
same construction works for every positive multiple of \(c_r\).
When \(r=1\), the hypothesis already gives \(h=e\) and the
construction is the constant identity map.  When \(A\) is a
\(\mathbf Q\)-algebra, take \(m=1\): all the polynomials
\(\binom Tk\) have coefficients in \(A\), and the same polynomial
identities, convolution and gluing apply.  This gives a parameter
through \(h\) itself.

\paragraph{Sharpness of the exponent.}
Take \(A_0=\mathbf Z[\epsilon]/(\epsilon^r)\), \(J=(\epsilon)\),
\(G=\mathbf G_{m,A_0}\), and \(h=1+\epsilon\).
Suppose that an additive parameter through \(h^m\) exists.  It is
specified by a polynomial \(P(T)\in A_0[T]^\times\) with
\[
 P(0)=1,\qquad P(S+T)=P(S)P(T),\qquad P(1)=(1+\epsilon)^m.
\]
Modulo \(\epsilon\), a unit of \(\mathbf Z[T]\) is \(1\) or
\(-1\); its value at \(0\) forces it to be \(1\).
Thus \(P(T)-1\) belongs to the nilpotent ideal \((\epsilon)\).
Over \(A_{0,\mathbf Q}=\mathbf Q[\epsilon]/(\epsilon^r)\), form the
finite logarithm
\[
 L(T)=\log P(T)
 =\sum_{j=1}^{r-1}\frac{(-1)^{j-1}}j(P(T)-1)^j.
\]
The rational formal identity for the logarithm of a product of
commuting units gives \(L(S+T)=L(S)+L(T)\).  This identity can be
verified in \(\mathbf Q[[X,Y]]\) by formal differentiation and
its value at \(X=Y=0\), then reduced modulo the nilpotent ideal.
An additive polynomial over a \(\mathbf Q\)-algebra is linear:
the coefficient of \(S T^{j-1}\) makes \(j\) times its degree-\(j\)
coefficient zero, so every coefficient of degree \(j\geq2\)
vanishes.  The constant coefficient is zero as well.  Consequently
\[
 L(T)=T L(1)=mT\log(1+\epsilon),\qquad
 P(T)=\sum_{k=0}^{r-1}\binom{mT}{k}\epsilon^k.
\]
The latter is the finite rational binomial identity, obtained by
exponentiating the logarithm; coefficientwise it can also be checked
at all nonnegative integer values of \(mT\) in \(\mathbf Q[T]\).
The injection \(A_0\hookrightarrow A_{0,\mathbf Q}\) and the free
\(\mathbf Z\)-basis \(1,\epsilon,\ldots,\epsilon^{r-1}\) imply
that every polynomial \(\binom{mT}{k}\), \(k<r\), must have
integral coefficients.  Its coefficient of \(T\), for \(k\geq1\),
is
\[
 \frac{m(-1)(-2)\cdots(-(k-1))}{k!}
       =(-1)^{k-1}\frac{m}{k}.
\]
Thus \(k\mid m\) for each \(1\leq k<r\), and \(c_r\mid m\).
For \(r=1\) the condition is empty and \(c_1=1\).
Combined with the construction for every multiple of \(c_r\),
this proves the exact universal minimality assertion.
\end{proof}

\subsection{Integer-valued interpolation and separated equalizers}
\label{subsec:nilpotent-binomial-interpolation}

The second construction uses the binomial algebra itself before
substituting an ordinary polynomial parameter.  Write
\[
 C_k(x)=\binom{x}{k},\qquad C_0=1,
 \qquad \mathcal B=\bigoplus_{k\geq0}\mathbf Z C_k\subset\mathbf Q[x].
\]
This is the classical algebra \(\operatorname{Int}(\mathbf Z)\) of
integer-valued polynomials.  Its spectrum, with addition induced by
\(x\mapsto x\otimes1+1\otimes x\), is the Hilbert additive group
scheme; see \cite[\S5.1, the paragraph preceding Definition~5.1,
p.~21 of arXiv:2411.17441v2]{HedenlundMoulinos2025}.
Only the binomial algebra and its elementary identities are used here.

\begin{lemma}[Filtered binomial algebras]
\label{lem:filtered-nilpotent-binomial-algebras}
\label{lem-pp-binomial-algebras}
The module \(\mathcal B\) is a ring.  For every ring \(A\),
nonnegative-integer evaluations on
\(\mathcal B_A=A\otimes_{\mathbf Z}\mathcal B\) are jointly
injective.  If \(J^r=0\), the modules
\[
 B_J=\bigoplus_{0\leq k<r}J^k C_k(x),\qquad
 B_J^{(2)}=\bigoplus_{i+j<r}J^{i+j}C_i(x)C_j(y)
\]
are subalgebras of \(\mathcal B_A\) and
\(A\otimes_{\mathbf Z}(\mathcal B\otimes_{\mathbf Z}\mathcal B)\),
respectively.  Their integer and integer-pair evaluations are jointly
injective.  The constructions commute with localization in \(A\).
The surjection \(\operatorname{ev}_0:B_J\to A\) has kernel whose
\(r\)-th power is zero.
\end{lemma}

\sourcecredit{The complete filtered one- and two-variable lemma is \cite[Lemma~10.1]{PositivePowers2026}.
The full binomial basis includes \(C_0=1\).  In the last sentence of
Remark~5.3 of arXiv:2411.17441v2, printed p.~21,
\cite{HedenlundMoulinos2025} displays the index \(n\geq1\) for that
basis; the index must be \(n\geq0\).  Indeed every \(C_n\) with
\(n\geq1\) vanishes at \(0\), so those terms cannot span the unit.
This elementary index correction does not use Cartier duality.}

\begin{proof}
The integral product identity
\[
 C_i(x)C_j(x)=\sum_{k=\max(i,j)}^{i+j}
   \frac{k!}{(k-i)!(k-j)!(i+j-k)!}C_k(x)
\]
is proved by choosing pairs of subsets and then their union, as in
\eqref{eq:nilpotent-exponent-product}.  It shows that \(\mathcal B\)
is a ring.  The \(C_k\)'s are rationally linearly independent because
their degrees are distinct and their leading coefficients are
nonzero.  They therefore form the displayed free integral basis.
If \(\sum_{k=0}^d a_kC_k\) has zero values at all nonnegative
integers, successively evaluating at \(0,1,\ldots,d\) gives
\(a_0=a_1=\cdots=a_d=0\).  The evaluation matrix is triangular
with diagonal entries \(C_k(k)=1\), so this argument works over
any ring.  Applying it in one variable and then the other proves
the two-variable assertion.

For clarity, these same facts identify \(\mathcal B\) with
\(\operatorname{Int}(\mathbf Z)\).  Every \(C_k\) takes integral
values also at negative integers, by
\(\binom{-n}{k}=(-1)^k\binom{n+k-1}{k}\) for \(n\geq1\).
Conversely, successive evaluation at \(0,\ldots,d\) expresses
any degree-\(d\) integer-valued rational polynomial as an integral
combination of \(C_0,\ldots,C_d\).  The remainder vanishes at
\(d+1\) points and is zero over \(\mathbf Q\).

In a product of terms with coefficients in \(J^i\) and \(J^j\),
the coefficient belongs to \(J^{i+j}\).  It is zero if
\(i+j\geq r\).  Otherwise every output index \(k\) in the product
identity satisfies \(k\leq i+j\), so
\(J^{i+j}\subseteq J^k\).  This proves closure of \(B_J\).
For \(B_J^{(2)}\), the same argument applies to the sum of the two
indices: every output total index is at most the sum of the input
total indices.  Joint injectivity of evaluations restricts from
the ambient free binomial modules to these subalgebras.

The kernel of \(\operatorname{ev}_0\) consists of the positive-index
terms, each of whose coefficients lies in \(J\).  A product of
\(r\) such terms is zero because \(J^r=0\).  Constant terms give
a section of the surjection onto \(A\).  Finally localization is
exact, and \((J^k)_a=(J_a)^k\) for every \(a\in A\).  Localizing
the displayed direct sums gives exactly the corresponding
constructions over \(A_a\).  No ideal in this argument is required
to be finitely generated.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:universal-nilpotent-exponent}]
\textit{Interpolation before the substitution.}
Use the algebras \(B_J\) and \(B_J^{(2)}\) of the lemma.
The map \(\operatorname{Spec}A\to\operatorname{Spec}B_J\) induced
by \(\operatorname{ev}_0\) is a nilpotent thickening and a
homeomorphism on underlying spaces.

Left translation \(\tau_h:G\to G\) reduces to the identity over
\(A/J\).  The immersion \(G_{A/J}\to G\) is a homeomorphism,
because its defining ideal has \(r\)-th power zero.  Hence
\(\tau_h\) fixes every underlying point of \(G\) and preserves
every open subscheme.  Cover \(\operatorname{Spec}A\) by principal
opens \(D(a)\) on which the identity section lands in an affine
open \(U_a=\operatorname{Spec}R_a\subseteq G_{A_a}\).  Such a cover
is obtained by choosing an affine neighbourhood of each identity
point and then shrinking to a principal open in its inverse image
on the base.  Restriction to that principal base open preserves
affineness.  This construction makes no assertion about a single
affine neighbourhood of the whole identity section.

On \(R_a\), let \(\Delta=\tau_h^*-\mathrm{id}\).  Since translation
is an \(A_a\)-morphism and is the identity modulo \(J_a\),
\[
 \Delta(R_a)\subseteq J_aR_a,\qquad
 \Delta^k(R_a)\subseteq J_a^kR_a,\qquad \Delta^r=0.
\]
The second inclusion follows by induction from \(A_a\)-linearity.
Define
\begin{equation}
 F_a:R_a\longrightarrow B_{J_a},
 \qquad F_a(f)=\sum_{k=0}^{r-1}e^*(\Delta^kf)C_k(x).
 \label{eq:nilpotent-binomial-map-local}
\end{equation}
Each coefficient belongs to \(J_a^k\).  For every nonnegative
integer \(n\), the binomial theorem for the single operator
\(\Delta\) gives
\[
 \operatorname{ev}_n F_a(f)
 =e^*((1+\Delta)^nf)=f(h^n).
\]
Every \(h^n\) lies in \(U_a\), since its underlying map is the
identity section's map.  These evaluations are consequently algebra
homomorphisms in \(f\).  Joint injectivity of the evaluations on
\(B_{J_a}\) proves that \(F_a\) itself preserves addition,
multiplication, the unit and the \(A_a\)-algebra structure.  Thus it
defines a morphism
\[
 v_a:\operatorname{Spec}B_{J_a}\longrightarrow U_a\subseteq G_{A_a}.
\]

\paragraph{Gluing through separated equalizers.}
Over \(D(ab)\), the two maps \(v_a,v_b\) have the same restriction
along every integer evaluation.  Their equalizer is a closed
subscheme of \(\operatorname{Spec}B_{J_{ab}}\), because \(G/A\)
is separated.  Let \(K\subseteq B_{J_{ab}}\) be its ideal, with
no finite-generation assumption.  Every element of \(K\) is
annihilated by every integer evaluation.  Their joint injectivity
gives \(K=0\), so the maps coincide.  By the localization statement
of the lemma, the domains are the principal opens of
\(\operatorname{Spec}B_J\) corresponding to the chosen base cover.
They cover because \(\operatorname{Spec}B_J\) has the same
underlying space as \(\operatorname{Spec}A\).  The maps therefore
glue to
\begin{equation}
 v:\operatorname{Spec}B_J\longrightarrow G,
 \qquad v\circ\operatorname{Spec}(\operatorname{ev}_n)=h^n.
 \label{eq:nilpotent-binomial-map-global}
\end{equation}
This gluing uses injectivity of binomial evaluations for each
individual element of an equality ideal, not finite presentation of
that ideal or flatness of the target.

\paragraph{The two-variable group law.}
The assignments \(x\mapsto x\), \(x\mapsto y\), and
\(x\mapsto x+y\) give maps
\(\alpha,\beta,\delta:B_J\to B_J^{(2)}\).
For the last map use
\[
 C_k(x+y)=\sum_{i+j=k}C_i(x)C_j(y).
\]
A coefficient in \(J^k\) is in \(J^{i+j}\) in every output term,
so the assignment has the required target.  The identity holds
integrally by Vandermonde.  Multiplicativity of the assignments
follows from the same integral identities, or from the jointly
injective integer-pair evaluations.

Let \(v_x,v_y,v_{x+y}\) be the three pullbacks of \(v\) to
\(\operatorname{Spec}B_J^{(2)}\).  At every nonnegative integer
pair \((n,l)\),
\[
 v_{x+y}(n,l)=h^{n+l}=h^nh^l=v_x(n,l)v_y(n,l).
\]
Separatedness makes the equalizer of \(v_{x+y}\) and \(v_xv_y\)
closed.  Every element of its ideal is killed by all integer-pair
evaluations, hence is zero by the lemma.  Therefore
\begin{equation}
 v_{x+y}=v_xv_y\quad\text{over }B_J^{(2)}.
 \label{eq:nilpotent-binomial-group-law}
\end{equation}
The joint injectivity used here is that of the binomial algebra;
ordinary polynomials over an arbitrary torsion ring do not have
this property.

\paragraph{Integral substitution.}
Let \(m>0\) be divisible by all \(1,\ldots,r-1\).
Formula \eqref{eq:nilpotent-exponent-integral-binomial} proves that
\(C_k(mT)\) is integral for \(k<r\).  Define
\[
 \varphi_m:B_J\to A[T],\qquad aC_k(x)\longmapsto aC_k(mT),
\]
and
\[
 \varphi_m^{(2)}:B_J^{(2)}\to A[S,T],\qquad
 aC_i(x)C_j(y)\longmapsto aC_i(mS)C_j(mT).
\]
These are algebra maps.  In a product of terms whose total input
filtration index is at least \(r\), the coefficient is already
zero.  Otherwise every output index is below \(r\), and the
binomial product identity becomes an identity of integral
polynomials before it is specialized to \(A\).  The argument is
the same in two variables, using the total of the two indices.
Thus this substitution is defined on precisely these filtered
algebras; no substitution on the unbounded algebra
\(\mathcal B_A\) is needed.

Vandermonde shows that these maps commute with
\(\alpha,\beta,\delta\) and the ordinary substitutions
\(S,T,S+T\).  Set
\[
 u_m=v\circ\operatorname{Spec}(\varphi_m).
\]
Pullback of \eqref{eq:nilpotent-binomial-group-law} gives
\(u_m(S+T)=u_m(S)u_m(T)\).  At zero it is the identity, so it is
an \(A\)-group homomorphism.  Evaluation of \(\varphi_m\) at
\(T=1\) is \(\operatorname{ev}_m\), and
\eqref{eq:nilpotent-binomial-map-global} gives \(u_m(1)=h^m\).
This proves existence for \(m=c_r\) and every multiple of it.
Over a \(\mathbf Q\)-algebra the same construction takes \(m=1\),
because all \(C_k(T)\) have coefficients in the base ring.
For \(r=1\) one has \(J=0\), \(h=e\) and \(B_J=A\), giving the
constant parameter.  For \(r=2\) the construction uses \(c_r=1\).

\paragraph{Optimality using rational uniqueness.}
We first prove the uniqueness input needed for this version of the
argument.  Let \(R\) be any \(\mathbf Q\)-algebra, and let
\(H/R\) be a separated group scheme.  If two group homomorphisms
\(a,b:\mathbf G_{a,R}\to H\) agree at \(1\), they agree at every
nonnegative integer, since \(a(n)=a(1)^n=b(1)^n=b(n)\).
Their equalizer is a closed subscheme of
\(\operatorname{Spec}R[T]\).  Every polynomial \(f\) in its ideal
vanishes at all those integers.  If \(\deg f\leq d\), evaluation
at \(0,1,\ldots,d\) has Vandermonde determinant
\[
 \prod_{0\leq i<j\leq d}(j-i),
\]
a nonzero integer and hence a unit in \(R\).  Thus every coefficient
of \(f\) is zero.  The equality ideal is zero without a
finite-generation assumption, so \(a=b\).

Now take \(A_0=\mathbf Z[\epsilon]/(\epsilon^r)\),
\(h=1+\epsilon\), and suppose a unit polynomial \(P(T)\) specifies
an additive parameter through \(h^m\) in \(\mathbf G_{m,A_0}\).
After tensoring with \(\mathbf Q\), the polynomial
\[
 Q(T)=\sum_{k=0}^{r-1}\binom{mT}{k}\epsilon^k
\]
is another parameter through the same point: it is a unit with
constant reduction \(1\), its group law is Vandermonde modulo
\(\epsilon^r\), and \(Q(1)=(1+\epsilon)^m\).
The rational uniqueness just proved gives \(P=Q\).
The ring \(A_0[T]\) injects into its rationalization, with the
free integral basis \(1,\epsilon,\ldots,\epsilon^{r-1}\).
For each \(1\leq k<r\), the coefficient of \(T\epsilon^k\) in
\(Q\) is \((-1)^{k-1}m/k\).  Its integrality forces \(k\mid m\).
Thus \(c_r\mid m\), and for \(r=1\) the least positive universal
exponent is \(1\).  This preserves the uniqueness-based optimality
argument while proving its required uniqueness statement in full.
\end{proof}
\space
\section{Sharp integral and infinitesimal examples}
\label{sec:nilpotent-parameter-examples}

The next two examples distinguish a universal exponent from the order
of a particular section. They are \cite[Examples~10.3 and~10.4]{PositivePowers2026}. Their calculations use
the binomial identities proved above; no novelty is claimed for these
elementary identities or for the use of dual numbers.

\begin{example}[The first integral obstruction]
\label{ex-pp-sharp-r3}
\label{ex:nilpotent-first-integral-obstruction}
Let \(A=\mathbf Z[\epsilon]/(\epsilon^3)\), and let
\(h=1+\epsilon\in\mathbf G_m(A)\). There is no additive
parameter through \(h\) itself. There is one through \(h^2\),
given by the unit polynomial
\[
 P_2(T)=1+2T\epsilon+(2T^2-T)\epsilon^2.
\]
The least universal exponents for the first ten nilpotence bounds are
\[
\begin{array}{c|rrrrrrrrrr}
 r&1&2&3&4&5&6&7&8&9&10\\\hline
 c_r&1&1&2&6&12&60&60&420&840&2520.
\end{array}
\]
These are universal exponents for the stated bounds, not the least
exponent of each individual section.
\end{example}

\begin{proof}
Suppose that an additive parameter through \(h\) were represented
by \(P(T)\in A[T]^\times\). Over
\(A_{\mathbf Q}=\mathbf Q[\epsilon]/(\epsilon^3)\), the polynomial
\[
 Q(T)=1+T\epsilon+\frac{T(T-1)}2\epsilon^2
\]
is a parameter through the same point. Indeed its reduction is one,
so it is a unit, and multiplication gives
\[
 \frac{S(S-1)}2+\frac{T(T-1)}2+ST
       =\frac{(S+T)(S+T-1)}2,
\]
which proves the group law. The complete rational-uniqueness argument
in the second proof of Theorem~\ref{thm:universal-nilpotent-exponent}
gives \(P=Q\) after tensoring with \(\mathbf Q\).
The integral polynomial algebra embeds in its rationalization,
with free coefficient basis \(1,\epsilon,\epsilon^2\).
The coefficient of \(T\epsilon^2\) would therefore be
\(-1/2\), contradicting its integrality. This rules out every
parameter through \(h\), not only the displayed binomial candidate.

For the positive assertion, \(P_2(T)-1\) belongs to the ideal
\((\epsilon)\), whose cube is zero. Its inverse is
\(1-(P_2(T)-1)+(P_2(T)-1)^2\), so it defines a morphism to
\(\mathbf G_m\). Multiplication modulo \(\epsilon^3\) gives
\[
 \begin{split}
 P_2(S)P_2(T)
 &=1+2(S+T)\epsilon\\
 &\quad+\bigl(2S^2-S+2T^2-T+4ST\bigr)\epsilon^2\\
 &=P_2(S+T).
 \end{split}
\]
Furthermore \(P_2(0)=1\) and
\(P_2(1)=1+2\epsilon+\epsilon^2=(1+\epsilon)^2\).
Thus this polynomial is an actual homomorphism of group schemes
with the required value. The table follows from
\(c_r=\operatorname{lcm}(1,\ldots,r-1)\): for \(r\geq2\),
each prime occurs to the greatest power not exceeding \(r-1\).
The nilpotent exponent theorem proves both its universal sufficiency
and its universal minimality, including the convention \(c_1=1\).
\end{proof}

\begin{example}[Infinitesimal infinite order]
\label{ex-pp-infinite-order}
\label{ex:nilpotent-infinite-order}
Let \(A=\mathbf Q[\epsilon]/(\epsilon^2)\), and let
\(h=1+\epsilon\in\mathbf G_m(A)\). Every geometric value of
\(h\) is the identity, but \(h\) has infinite order. Nevertheless
\[
 u(T)=1+\epsilon T
\]
defines an additive parameter through \(h\).
Consequently, a finite-order conclusion from fibrewise
quasi-unipotence cannot dispense with a restriction excluding this
characteristic-zero example. A conclusion asserting an additive
parameter has a different scope. The nilpotent exponent theorem
assumes a single finite bound \(J^r=0\); it asserts no conclusion
here for an ideal assumed only to consist of nilpotent elements.
\end{example}

\begin{proof}
Any homomorphism from \(A\) to a field sends \(\epsilon\) to
zero, since a field has no nonzero nilpotent element. This proves
the assertion at every geometric point. For every integer \(n>0\),
the binomial formula gives
\[
 h^n=1+n\epsilon\ne1,
\]
because \(\epsilon\) is a nonzero basis vector over \(\mathbf Q\)
and \(n\) is nonzero there. Thus the section has infinite order.
The polynomial \(u(T)\) has inverse \(1-\epsilon T\), and
\[
 (1+\epsilon S)(1+\epsilon T)=1+\epsilon(S+T).
\]
Together with \(u(0)=1\) and \(u(1)=h\), this proves the
group-scheme homomorphism assertion. The example is simultaneously
infinitesimal and of infinite order, while its required parameter
exists without any further power.
\end{proof}
\space
\section{Uniqueness, descent and gluing of additive parameters}
\label{sec-pp-descent}
\label{sec:positive-powers-descent}

Write \(\mathbb G_{a,S}=\operatorname{Spec}_S(\mathcal O_S[t])\)
for the additive group over a scheme \(S\).  Its underlying scheme is
\(\mathbb A^1_S\).  For \(n\in\mathbb Z\), let
\(n_S:S\to\mathbb G_{a,S}\) be the constant section \(t=n\),
and let \([n]\) be multiplication by \(n\).

\begin{definition}\label{def-pp-quasi}
\label{def:positive-powers-fibrewise-quasi-unipotence}
Let \(G\) be a group scheme over \(S\), with identity section
\(e\).  A section \(g\in G(S)\) is \emph{fibrewise
quasi-unipotent} if, for every geometric point \(\bar s\to S\),
there are an integer \(a_{\bar s}>0\) and a homomorphism
\[
 v_{\bar s}:\mathbb G_{a,\bar s}\longrightarrow G_{\bar s},
 \qquad v_{\bar s}(1)=g_{\bar s}^{a_{\bar s}}.
\]
The homomorphism may be constant.  If every \(a_{\bar s}\) can
be taken to be \(1\), the section is \emph{fibrewise an additive
value}.  An \emph{additive parameter through \(g^m\)} is an
\(S\)-group homomorphism \(u:\mathbb G_{a,S}\to G\) with
\(u(1)=g^m\).
\end{definition}

\sourcecredit{The definition and terminology are those of
\cite[Definition~1.1]{PositivePowers2026}.}

We use one foundational descent theorem for schemes.  If
\(q:X'\to X\) is faithfully flat and quasi-compact and \(Y\)
is a scheme, then
\begin{equation}
 \operatorname{Hom}(X,Y)\longrightarrow
 \operatorname{Hom}(X',Y)
 \rightrightarrows
 \operatorname{Hom}(X'\times_X X',Y)
 \label{eq:positive-powers-fpqc-morphism-input}
\end{equation}
is an equalizer.  This is the representable-sheaf assertion of
\href{https://stacks.math.columbia.edu/tag/023Q}
{The Stacks Project, Lemma 35.13.7, Tag 023Q}.
It has no finiteness or separation hypothesis on \(Y\).
Both existence and uniqueness in this input will be used below.
The general sources and their precise tag locators are credited in
\cite[Tags 023Q, 0818, 01TV, 02W0 and 040L]{StacksPositivePowers2026}.
The corresponding formulation for morphisms of schemes over a
fixed base is stated explicitly in
\href{https://stacks.math.columbia.edu/tag/040L}
{Remark 35.35.12, Tag 040L}; full faithfulness of pullback to
fpqc descent data is also recorded in
\href{https://stacks.math.columbia.edu/tag/02W0}
{Lemma 35.35.11, Tag 02W0}.

\begin{lemma}[Integer zero sets]
\label{lem-pp-vandermonde}
\label{lem:positive-powers-factorial-interpolation}
Let \(A\) be a ring and let \(f\in A[T]\) have degree at most
\(D\ge0\).  If \(f(n)=0\) for \(0\le n\le D\), then every
coefficient of \(f\) is killed by \(D!\), with \(0!=1\).
In particular, \(f(D!T)=0\).

If \(F\in A[T,U]\) has degree at most \(D\) in each variable
and vanishes at all pairs of integers in \(\{0,\ldots,D\}^2\),
then every coefficient of \(F\) is killed by \((D!)^2\).
If its constant coefficient is zero, substitution
\[
                 (T,U)\longmapsto((D!)^2T,(D!)^2U)
\]
kills \(F\).  The coefficient assertions also hold for formal
polynomials with coefficients in an abelian group.  Thus, over a
\(\mathbb Q\)-algebra or with coefficients in an abelian group
without integer torsion, the corresponding vanishing implies that
the polynomial itself is zero.
\end{lemma}

\sourcecredit{This is the complete integer-interpolation lemma \citep[Lemma~3.1]{PositivePowers2026}.}

\begin{proof}
\textbf{The integral Lagrange identity.}
For every polynomial \(f\) of degree at most \(D\),
\begin{equation}
 D!f(T)=\sum_{i=0}^D(-1)^{D-i}\binom Di f(i)
       \prod_{\substack{0\le j\le D\\j\ne i}}(T-j).
 \label{eq:positive-powers-integral-lagrange}
\end{equation}
To establish this identity over arbitrary coefficient rings, first
work with the universal polynomial
\(f(T)=\sum_{j=0}^D C_jT^j\) over
\(\mathbb Z[C_0,\ldots,C_D]\).  Over \(\mathbb Q[C_0,\ldots,C_D]\),
the interpolation polynomials
\[
 \frac{\prod_{j\ne i}(T-j)}{\prod_{j\ne i}(i-j)},
 \qquad
 \prod_{j\ne i}(i-j)=(-1)^{D-i}i!(D-i)!,
\]
take the values \(1\) at \(i\) and \(0\) at the other
\(D\) nodes.  The resulting interpolation identity follows since
the difference has degree at most \(D\) and \(D+1\) distinct
roots over the fraction field.  Multiplication by \(D!\) gives
\eqref{eq:positive-powers-integral-lagrange}.  Both sides have
integral coefficients, and the integral polynomial ring injects
into its rational extension, so the identity already holds over
\(\mathbb Z[C_0,\ldots,C_D]\).  Specialization proves it over
any ring.  It is linear in the coefficients, so it remains valid
for coefficients in an arbitrary abelian group, with evaluation
at integers interpreted by integer scalar multiplication.

If all the specified values vanish, the right side is zero.
Thus \(D!\) kills every coefficient.  The constant coefficient
is \(f(0)=0\).  Each remaining term \(c_jT^j\), with \(j\ge1\),
becomes \((D!)^jc_jT^j=0\) after dilation.  This proves the
one-variable assertions, including \(D=0\), when the empty
product in the identity is \(1\).

For the two-variable assertion write
\[
 F(T,U)=\sum_{i,j=0}^D c_{ij}T^iU^j,
 \qquad m=D!.
\]
For every integer \(b\) with \(0\le b\le D\), the polynomial
\(F(T,b)\) vanishes at all the indicated integer nodes.
The one-variable result gives
\[
                   m\sum_{j=0}^D c_{ij}b^j=0
                   \quad(0\le i\le D).
\]
For each \(i\), apply it again to the polynomial
\(m\sum_j c_{ij}U^j\).  The conclusion is
\(m^2c_{ij}=0\) for every \(i,j\).
If \(c_{00}=0\), each remaining term has positive total degree
and acquires a multiple of \(m^2\) under
\((T,U)\mapsto(m^2T,m^2U)\), so the substituted polynomial is zero.
Finally a nonzero integer is invertible on a \(\mathbb Q\)-algebra
and acts injectively on an abelian group without integer torsion.
The coefficient-annihilation statements therefore give the final
uniqueness assertions.
\end{proof}

\begin{theorem}[Uniqueness, descent and gluing after dilation]
\label{thm-pp-main-descent}
\label{thm:positive-powers-descent}
Let \(G\to S\) be a separated group scheme.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
Suppose that \(S\) is quasi-compact and that \(G\to S\) is
locally of finite type.  If
\(u,v:\mathbb G_{a,S}\to G\) are homomorphisms satisfying
\(u(1)=v(1)\), then there is an integer \(d>0\) such that
\[
                         u\circ[d]=v\circ[d].
\]
\item
Suppose that \(S\) is a \(\mathbb Q\)-scheme or that
\(S\to\operatorname{Spec}\mathbb Z\) is flat.  Two homomorphisms
\(\mathbb G_{a,S}\to G\) with the same value at \(1\) are equal.
No finiteness assumption on \(G\to S\), or quasi-compactness
assumption on \(S\), is needed.
\item
Suppose that \(G\to S\) is locally of finite type, that
\(T\to S\) is faithfully flat and quasi-compact, and that \(T\)
is quasi-compact.  Let \(g\in G(S)\).  If a positive power
\(g_T^m\) admits an additive parameter over \(T\), then
\(g^{md}\) admits an additive parameter over \(S\) for some
integer \(d>0\).
\item
Suppose that \(S\) is quasi-compact and quasi-separated and that
\(G\to S\) is locally of finite type.  If positive powers of
\(g\in G(S)\) admit additive parameters Zariski locally on \(S\),
then one positive power of \(g\) admits a global additive parameter.
\end{enumerate}
In all four assertions \(G\) itself may be non-quasi-compact.
\end{theorem}

\sourcecredit{The complete four-part theorem is
\citep[Theorem~C]{PositivePowers2026}.
The proof below includes both integral interpolation methods,
the direct equalizer calculation and both routes to gluing.}

\begin{proof}
\textbf{1. An integral polynomial calculation.}
For an integer \(N\ge0\), set
\begin{equation}
 \Delta_N=\prod_{0\le i<j\le N}(j-i)
          =\prod_{j=1}^N j!,
 \qquad \Delta_0=1.
 \label{eq:positive-powers-vandermonde-integer}
\end{equation}
The first product is the determinant of the matrix
\[
 V_N=(i^j)_{0\le i,j\le N},
\]
where \(i^0=1\), including at \(i=0\).  To verify the
determinant formula, view the determinant of
\((x_i^j)_{0\le i,j\le N}\) as a polynomial over \(\mathbb Z\).
It is alternating in the \(x_i\), so each \(x_j-x_i\) divides
it.  These factors have total degree \(N(N+1)/2\), the same
as the determinant.  Their product has coefficient \(1\) on
the monomial \(x_1x_2^2\cdots x_N^N\), as does the determinant.
The determinant is therefore their product.  Substituting
\(x_i=i\) gives the first equality in
\eqref{eq:positive-powers-vandermonde-integer}; grouping the factors
with fixed \(j\) gives the second.

Let \(A\) be any commutative ring and
\[
                 f(t)=\sum_{j=0}^N c_jt^j\in A[t].
\]
If \(f(i)=0\) in \(A\) for \(0\le i\le N\), then
\(V_N(c_0,\ldots,c_N)^{\mathsf T}=0\).  Multiplication by
the integral adjugate matrix gives
\begin{equation}
                         \Delta_Nc_j=0
                         \quad(0\le j\le N).
 \label{eq:positive-powers-coefficient-annihilation}
\end{equation}
In addition \(c_0=f(0)=0\).  Consequently
\begin{equation}
 f(\Delta_Nt)
   =\sum_{j=1}^N \Delta_N^jc_jt^j=0.
 \label{eq:positive-powers-polynomial-dilation}
\end{equation}
This calculation applies to rings with nilpotents and to rings
with arbitrary integer torsion; it does not pass to residue fields.
If multiplication by every nonzero integer on \(A\) is injective,
then \eqref{eq:positive-powers-coefficient-annihilation} instead gives
\(f=0\).  The same conclusion holds if \(A\) is a
\(\mathbb Q\)-algebra, because \(\Delta_N\) is then a unit.

\textbf{2. Closed equalizers and finite generation.}
Given two \(S\)-morphisms \(a,b:X\to G\), their
scheme-theoretic equalizer is
\begin{equation}
 E=X\times_{G\times_S G}G,
 \label{eq:positive-powers-closed-equalizer}
\end{equation}
using \((a,b)\) and the diagonal of \(G\to S\).
Separatedness makes this a closed subscheme of \(X\).
Let \(\mathcal I\) be its quasi-coherent ideal sheaf.

If \(G\to S\) is locally of finite type, then \(\mathcal I\)
is locally finitely generated.  Here is a direct proof that
does not assume finite presentation.  At a point \(x\in E\),
choose an affine neighbourhood
\(U=\operatorname{Spec}A\) of its image in \(S\), and an affine
neighbourhood \(V=\operatorname{Spec}B\) of the common point
\(a(x)=b(x)\) in \(G_U\), such that \(B\) is generated by
finitely many elements \(b_1,\ldots,b_r\) as an \(A\)-algebra.
Such neighbourhoods exist by local finite type.
On the open neighbourhood
\[
                    W=a^{-1}(V)\cap b^{-1}(V)
                    \quad\text{of }x
\]
in \(X_U\), the equalizer is defined by the finite list
\[
                  a^\sharp(b_j)-b^\sharp(b_j),
                  \qquad 1\le j\le r.
\]
Indeed two \(A\)-algebra maps out of \(B\) agree precisely
when they agree on these algebra generators; this applies after
every base change to \(W\) and therefore describes the
scheme-theoretic equalizer.  No finite list of relations for \(B\)
is required.  At a point outside \(E\), the ideal sheaf is the
unit ideal on a neighbourhood.  Thus \(\mathcal I\) is locally
finitely generated everywhere.

We will also use explicitly the affine consequence of this fact.
If \(X=\operatorname{Spec}R\) and \(I\subset R\) is its
equalizer ideal, then \(I\) is a finitely generated ideal.
Choose a finite distinguished open covering \(D(f_\alpha)\)
of \(\operatorname{Spec}R\) on which \(I_{f_\alpha}\) is
finitely generated.  Lift numerators of finitely many generators
on each member to elements of \(I\), and let \(J\subset I\)
be the ideal generated by all these numerators.  Then
\((I/J)_{f_\alpha}=0\) for every \(\alpha\).
For any \(z\in I/J\), choose integers \(n_\alpha\ge1\)
such that \(f_\alpha^{n_\alpha}z=0\).
The opens \(D(f_\alpha^{n_\alpha})\) still cover
\(\operatorname{Spec}R\), so the elements
\(f_\alpha^{n_\alpha}\) generate the unit ideal.  Hence \(z=0\).
This proves \(I=J\) and the asserted finite generation.

The same finite-generation conclusion also follows from the general
diagonal theorem.  A locally finite type morphism has a locally
finitely presented diagonal; if it is also quasi-separated, its
diagonal is finitely presented
(\href{https://stacks.math.columbia.edu/tag/0818}
{The Stacks Project, Lemma 29.22.12, Tag 0818}).
A separated morphism is quasi-separated because its diagonal is a
closed immersion, hence quasi-compact.  Thus \(\Delta_{G/S}\)
is a finitely presented closed immersion.  Its base change
\(E\hookrightarrow X\) has the same properties.  A closed immersion
is finitely presented precisely when its defining quasi-coherent
ideal sheaf is of finite type
(\href{https://stacks.math.columbia.edu/tag/01TV}
{The Stacks Project, Lemma 29.22.7, Tag 01TV}).
This gives the same finitely generated ideal on each affine source.
Neither form of the argument requires \(G\to S\) to be
quasi-compact or finitely presented.

\textbf{3. Uniform dilation: assertion \textup{(i)}.}
Apply \eqref{eq:positive-powers-closed-equalizer} to the two
homomorphisms \(u,v:\mathbb G_{a,S}\to G\).
Every integral section \(n_S\), for \(n\ge0\), factors through
their equalizer \(E\).  Indeed the homomorphism law gives
\begin{equation}
             u(n)=u(1)^n=v(1)^n=v(n),
 \label{eq:positive-powers-integer-sections}
\end{equation}
including \(n=0\), where both sections equal the identity.
This is equality of sections over \(S\), not merely equality
at geometric points.

Choose a finite affine covering
\(S=\bigcup_{i=1}^r U_i\), with \(U_i=\operatorname{Spec}A_i\).
Over \(U_i\), the equalizer is a closed subscheme of
\(\operatorname{Spec}A_i[t]\), defined by an ideal
\(I_i\subset A_i[t]\).  Step 2 proves that \(I_i\) has a
finite list of polynomial generators.  Since there are only
finitely many \(i\), choose an integer \(N\ge0\) bounding
the degrees of all nonzero generators in all these lists.
Zero ideals and empty lists require no extra generators.

For each such generator \(f\), the factorization of \(n_S\)
through \(E\) gives \(f(n)=0\) in \(A_i\) for every integer
\(n\ge0\).  Step 1, applied with degree bound \(N\), gives
\[
                              f(\Delta_Nt)=0.
\]
Put \(d=\Delta_N>0\).  The ring map \(A_i[t]\to A_i[t]\)
sending \(t\) to \(dt\) therefore annihilates \(I_i\).
Equivalently, multiplication by \(d\) on
\(\mathbb G_{a,U_i}\) factors through \(E_{U_i}\).
The two composites \(u\circ[d]\) and \(v\circ[d]\) are
equal on every member of this covering, and hence are equal
over \(S\).  If \(S\) is empty, the same assertion holds with
\(d=1\).  This proves \textup{(i)}.

Only the equalizer ideals on the finitely many affine source charts
were made finitely generated.  No quasi-compactness of \(G\)
was used.

There is a second, sharper integral choice in this argument.
Lemma~\ref{lem:positive-powers-factorial-interpolation} gives
\(f(N!t)=0\) for every generator, so one may take \(d=N!\).
One can also work chart by chart: if \(N_i\) bounds the degrees
of the chosen generators over \(U_i\), then \([N_i!]\) factors
through \(E_{U_i}\).  Choose any positive common multiple \(d\)
of the finitely many \(N_i!\).  Since
\([d]=[N_i!]\circ[d/N_i!]\), this one dilation factors through
the equalizer on every chart and therefore gives the same global
equality.  This gives the factorial interpolation proof as well as the determinant proof.

\textbf{4. Literal uniqueness: assertion \textup{(ii)}.}
Now retain only the separatedness of \(G\to S\), and suppose
that \(S\) satisfies one of the conditions in \textup{(ii)}.
Its equalizer \(E\subset\mathbb A^1_S\) is still closed.
On any affine open \(U=\operatorname{Spec}A\subset S\),
write its ideal as \(I\subset A[t]\); this ideal need not
be finitely generated.

For every individual \(f\in I\), its finite degree supplies
a bound \(N\), and \eqref{eq:positive-powers-integer-sections}
gives \(f(n)=0\) for all integers \(n\ge0\).
Equation \eqref{eq:positive-powers-coefficient-annihilation} annihilates
each coefficient by the positive integer \(\Delta_N\).
If \(S\) is a \(\mathbb Q\)-scheme, then \(A\) is a
\(\mathbb Q\)-algebra, so each coefficient is zero.
If \(S\) is flat over \(\operatorname{Spec}\mathbb Z\), then
\(A\) is flat as a \(\mathbb Z\)-module.  Tensoring the
injection
\[
             \mathbb Z\xrightarrow{\ \Delta_N\ }\mathbb Z
\]
with \(A\) shows that multiplication by \(\Delta_N\) on
\(A\) is injective, so again every coefficient is zero.
Thus every \(f\in I\) is zero, and \(I=0\).
This holds on every affine open of \(S\), whether or not a
finite covering exists.  Hence \(E=\mathbb A^1_S\) and \(u=v\).
Neither local finite type of \(G\) nor quasi-compactness
of \(S\) entered this argument.

The factorial proof yields literal uniqueness independently of the
larger determinant bound: for an individual \(f\in I\) of degree
at most \(N\), Lemma~\ref{lem:positive-powers-factorial-interpolation}
gives \(N!c_j=0\) for every coefficient.  In each of the two
cases of \textup{(ii)}, multiplication by \(N!\) is injective,
so \(f=0\).  Applying this to every element of the arbitrary
ideal again gives \(I=0\).

\textbf{5. Faithfully flat descent: assertion \textup{(iii)}.}
Let
\[
 f:T\longrightarrow S,\qquad
 R=T\times_S T,\qquad p_1,p_2:R\longrightarrow T
\]
be as in \textup{(iii)}, and let
\[
 a:\mathbb G_{a,T}\longrightarrow G_T,\qquad a(1)=g_T^m
\]
be the given homomorphism.
The projection \(p_1:R\to T\) is the base change of the
quasi-compact morphism \(f\), and is therefore quasi-compact.
Since \(T\) is quasi-compact, \(R\) is quasi-compact.
The base-changed group \(G_R\to R\) is separated and locally
of finite type.

The two pullbacks \(a_1=p_1^*a\) and \(a_2=p_2^*a\)
have the same value \(g_R^m\) at \(1\).
Assertion \textup{(i)}, now over the actual overlap \(R\),
provides an integer \(d>0\) with
\[
                        a_1\circ[d]=a_2\circ[d].
\]
Thus \(a'=a\circ[d]\) satisfies the descent equality.
The map
\[
 q:\mathbb G_{a,T}\longrightarrow\mathbb G_{a,S}
\]
is a base change of \(f\), so it is faithfully flat and
quasi-compact; its double overlap identifies with
\(\mathbb G_{a,R}\).  Regarding \(a'\) as a morphism to \(G\),
\eqref{eq:positive-powers-fpqc-morphism-input} gives a unique morphism
\[
                       b:\mathbb G_{a,S}\longrightarrow G
\]
pulling back to \(a'\).

We verify all the structures of the descended map.  The two
maps \(\mathbb G_{a,S}\to S\) given by its original structure
and by composition with \(b\) agree after pullback by \(q\).
The injectivity in \eqref{eq:positive-powers-fpqc-morphism-input}
therefore makes them equal.  Thus \(b\) is an \(S\)-morphism.
The two \(S\)-morphisms
\[
 b\circ +,\qquad m_G\circ(b\times b):
          \mathbb G_{a,S}\times_S\mathbb G_{a,S}\longrightarrow G
\]
agree after base change to \(T\), because \(a'\) is a group
homomorphism.  This base change is again faithfully flat and
quasi-compact, so the same injectivity proves equality before
base change.  The identity condition is checked over \(T\)
in exactly this way on \(S\).  Consequently \(b\) is an
\(S\)-group homomorphism; preservation of inverses follows
from preservation of multiplication and the identity.

Finally
\begin{equation}
 b(1)_T
   =a'(1)=a(d)=a(1)^d=(g_T^m)^d=(g^{md})_T.
 \label{eq:positive-powers-descended-power}
\end{equation}
Injectivity for \(T\to S\) and target \(G\) gives
\(b(1)=g^{md}\).  This proves \textup{(iii)}.
The required quasi-compact overlap came from \(f\) and \(T\);
no quasi-separatedness assumption on \(S\) or \(T\) was introduced.

\textbf{6. Zariski gluing: assertion \textup{(iv)}.}
Refine the given open covering to affine opens contained in its
members and take a finite subcover, using quasi-compactness of \(S\).
We obtain affine opens \(U_1,\ldots,U_r\), integers \(m_i>0\),
and homomorphisms
\[
 a_i:\mathbb G_{a,U_i}\longrightarrow G_{U_i},\qquad
                        a_i(1)=g_{U_i}^{m_i}.
\]
When \(S\) is nonempty, take a positive common multiple
\(M\) of the finitely many \(m_i\), and put
\[
                    v_i=a_i\circ[M/m_i].
\]
Then \(v_i(1)=g_{U_i}^M\) for every \(i\).

For each pair \(i,j\), the intersection \(U_{ij}=U_i\cap U_j\)
is quasi-compact.  Indeed quasi-separatedness of \(S\) says
that its diagonal is quasi-compact, and \(U_{ij}\) is the
pullback of that diagonal to the affine scheme
\(U_i\times_{\operatorname{Spec}\mathbb Z}U_j\).
Applying \textup{(i)} over \(U_{ij}\) gives an integer
\(d_{ij}>0\) such that
\[
             (v_i|_{U_{ij}})\circ[d_{ij}]
              =(v_j|_{U_{ij}})\circ[d_{ij}].
\]
For empty intersections take \(d_{ij}=1\).
Choose a positive common multiple \(d\) of the finitely many
\(d_{ij}\); with fewer than two members take \(d=1\).
Since \([d]=[d_{ij}]\circ[d/d_{ij}]\), the maps
\[
                         w_i=v_i\circ[d]
\]
agree on every pairwise intersection.  They therefore glue
as morphisms of schemes to
\[
                         w:\mathbb G_{a,S}\longrightarrow G.
\]
The structure map, multiplication and identity conditions agree
with those of the \(w_i\) on this open covering and hence hold
globally.  Thus \(w\) is an \(S\)-group homomorphism.
Its value at \(1\) is \(g^{Md}\), as is checked on every
\(U_i\).  The exponent \(Md\) is positive.  If \(S\) is
empty, its unique homomorphism supplies the assertion.
This proves \textup{(iv)} by direct gluing.

There is also a complete reduction of \textup{(iv)} to
\textup{(iii)}.  For the finite affine covering just constructed,
let \(T=\coprod_i U_i\).  This scheme is quasi-compact.
The covering map \(T\to S\) is flat and surjective.
It is quasi-compact because the intersection of each \(U_i\)
with any affine open of the quasi-separated scheme \(S\)
is quasi-compact, and there are only finitely many \(i\).
The normalized homomorphisms \(v_i\) assemble over \(T\)
to a parameter through \(g_T^M\).  Assertion \textup{(iii)}
then gives the required global parameter through a further
positive power.  This uses exactly the stated hypotheses.
\end{proof}

\subsection{The roles of the hypotheses}

\begin{example}[Dilation and the value at one]
\label{ex-pp-dilation}
\label{ex:positive-powers-dilation-and-value}
Over \(\mathbb F_p\), the maps
\[
                   u(t)=t,\qquad v(t)=t^p
\]
are additive homomorphisms from \(\mathbb G_a\) to itself.
They have the same value at \(1\), but are different as scheme
morphisms because their polynomials are different.  Precomposition
by \([p]=0\) makes both maps zero.  Equivalently, the pair
\(0,t^p-t\) agrees at \(1\), differs as a pair of homomorphisms,
and agrees after \([p]\).  Literal uniqueness therefore cannot
replace dilation over an arbitrary base.

Over \(\mathbb Z\), the maps \(u(t)=t\) and \(v(t)=2t\)
do not have the same value at \(1\).  For every positive integer
\(d\), their composites with \([d]\) differ by the nonzero
polynomial \(dt\in\mathbb Z[t]\).  Thus the value hypothesis
is also necessary.
\end{example}

\begin{example}[Why common dilation needs finiteness]
\label{ex-pp-no-common-dilation}
\label{ex:positive-powers-no-uniform-dilation}
First take the non-quasi-compact scheme
\[
 S=\coprod_{p\ \mathrm{prime}}\operatorname{Spec}\mathbb F_p,
 \qquad G=\mathbb G_{a,S}.
\]
On the component of characteristic \(p\), let
\(u(t)=t\) and \(v(t)=t^p\).  These componentwise definitions
give homomorphisms over \(S\), with \(u(1)=v(1)\).
For any proposed positive integer \(d\), choose a prime
\(p\nmid d\).  On that component their dilations differ by
\[
                  (dt)^p-dt=d(t^p-t)\ne0
                  \quad\text{in }\mathbb F_p[t].
\]
Consequently no single positive dilation works on all of \(S\).
Subtracting \(u\) gives the equivalent pair \(0,t^p-t\)
on each component.  Thus quasi-compactness of the base has an
actual role in the first assertion.

Even an affine base does not suffice if local finite type of the
target is omitted.  Put
\[
 A=\prod_{p\ \mathrm{prime}}\mathbb F_p,
 \qquad S=\operatorname{Spec}A,
 \qquad G=\operatorname{Spec}A[X_p\mid p\text{ prime}].
\]
Let \(e_p\in A\) be the idempotent equal to \(1\) in the
\(p\)-th coordinate and \(0\) elsewhere.  Give \(G\) the
additive group law in each coordinate:
\[
 X_p\longmapsto X_p\otimes1+1\otimes X_p,
 \qquad \epsilon(X_p)=0,
 \qquad \iota(X_p)=-X_p.
\]
These formulas define a group scheme since every polynomial uses
only finitely many coordinates, and the group identities hold on
each generator.  Its structure morphism is affine and hence separated.
Define two \(A\)-algebra maps to \(A[t]\) by
\begin{equation}
            u^*(X_p)=e_pt^p,
            \qquad v^*(X_p)=e_pt.
 \label{eq:positive-powers-affine-nofiniteness-example}
\end{equation}
They respect addition.  Indeed \(pe_p=0\), and every intermediate
binomial coefficient \(\binom pj\), for \(0<j<p\), is a
multiple of \(p\).  Therefore
\[
                   e_p(t+s)^p=e_pt^p+e_ps^p
                   \quad\text{in }A[t,s].
\]
The identity and inverse conditions follow as well, or follow
from this addition identity and the value at zero.  Thus \(u,v\)
are homomorphisms \(\mathbb G_{a,S}\to G\).
Their values at \(1\) are equal because both send \(X_p\)
to \(e_p\) for every prime \(p\).

For any integer \(d>0\), choose a prime \(p\nmid d\) and
base change along the coordinate projection \(A\to\mathbb F_p\).
The \(p\)-th coordinates of the two dilated maps differ by
\[
                     d(t^p-t)\ne0\quad\text{in }\mathbb F_p[t].
\]
Thus no positive common dilation exists, although \(S\) is affine
and hence quasi-compact.

To verify that the omitted target hypothesis really fails, the
fibre of \(G\) at this coordinate field is
\[
           \operatorname{Spec}\mathbb F_p[X_q\mid q\text{ prime}].
\]
At its identity the maximal ideal is
\(\mathfrak m=(X_q:q\text{ prime})\), and
\(\mathfrak m/\mathfrak m^2\) has the infinitely many linearly
independent classes of the \(X_q\) as a basis over \(\mathbb F_p\).
Localization at \(\mathfrak m\) does not change this vector space:
every element outside \(\mathfrak m\) acts through its nonzero
constant term.  In contrast, the cotangent space at a rational
point of a locally finite type scheme over a field is finite
dimensional.  On a finite type affine neighbourhood, the finitely
many algebra generators, minus their values at that point, generate
the maximal ideal and hence its quotient by its square.  The fibre
is therefore not locally of finite type, and neither is \(G\to S\).
\end{example}

\sourcecredit{Both examples, including the affine example with
infinitely many target coordinates, occur in \citep[Examples~3.2 and~3.3]{PositivePowers2026}.
All their asserted properties are verified above.}
\space
\section{A positive-power obstruction over a non-quasi-separated base}
\label{sec:positive-power-nonqs-counterexample}

An additive parameter through a section \(h\) of a group scheme
\(H/S\) is an \(S\)-group homomorphism
\(\mathbf G_{a,S}\to H\) taking \(1\) to \(h\).
A section is fibrewise an additive value if it has such a parameter
on every geometric fibre, with no power required on that fibre.

\begin{theorem}\label{thm:positive-power-nonqs-counterexample}
\label{thm-pp-main-counterexample}
There exist a reduced, one-dimensional, quasi-compact and
non-quasi-separated scheme \(S\), a separated smooth affine group
scheme \(G\to S\) of finite presentation with geometrically connected
fibres of dimension two, and a section \(g\in G(S)\) that is
fibrewise an additive value, such that no positive power \(g^m\)
has an additive parameter over \(S\).
Over the same \(S\), there is also a separated smooth non-affine
group scheme of finite presentation, with geometrically connected
fibres of dimension three, having the same obstruction.
The base \(S\) is not affine.
\end{theorem}

\sourcecredit{The full assertion and its construction are \cite[Theorem~B and \S9]{PositivePowers2026}.
The base and group construction are common to the two arguments
below.  The first obstruction uses the leading degree directly;
the second gives the complete coefficient argument that forces
all reduced coordinate maps to be linear.  Both the Jacobian and
the monic-chart checks of the elliptic factor are included.
The classical elliptic group is constructed in
\cite[\S5.3, Theorem~5.10 and the following construction,
pp.~61--63]{SchraenModularCurvesNotes}.}

\begin{proof}
\textit{A reduced affine ring with infinitely many isolated residue points.}
Let
\[
 R=\mathbf Z[1/2],\qquad
 \mathcal P=\{p:p\text{ is an odd prime}\}.
\]
For \(a\in R\), denote its reduction in \(\mathbf F_p\) by
\(\overline a_p\).  Define a subring, with componentwise operations,
\begin{equation}
 A=\left\{(a,(b_p)_{p\in\mathcal P})
       \in R\times\prod_{p\in\mathcal P}\mathbf F_p:
       b_p=\overline a_p\text{ for all but finitely many }p\right\}.
 \label{eq:positive-power-residue-ring}
\end{equation}
The exceptional sets for a sum or a product lie in the union of the
two input exceptional sets, so this is indeed a ring.  Its identity
is \((1,(1)_p)\), and the homomorphism
\(a\mapsto(a,(\overline a_p)_p)\) makes it an \(R\)-algebra.
The first-coordinate map \(\rho:A\to R\) is split surjective, with
\[
 I=\ker\rho=\bigoplus_{p\in\mathcal P}\mathbf F_p.
\]
Here the direct sum is embedded as tuples with first coordinate zero.
For each \(p\), write \(e_p\in I\) for the tuple equal to \(1\) in
its \(p\)-coordinate and zero elsewhere.  These are pairwise
orthogonal idempotents, and
\[
 e_pA\simeq\mathbf F_p,\qquad
 A/(1-e_p)A\simeq\mathbf F_p,\qquad A/I\simeq R.
\]
The ring \(A\) is reduced: it is a subring of the product of the
reduced rings \(R\) and \(\mathbf F_p\).

We determine its prime ideals to check its dimension.  A prime
containing \(I\) is the inverse image of a prime of \(R\).  If a
prime \(\mathfrak q\) does not contain \(I\), some \(e_p\) lies
outside \(\mathfrak q\), because every element of \(I\) is a finite
sum of multiples of the \(e_p\).  Primality then gives
\(1-e_p\in\mathfrak q\), so \(\mathfrak q\) is the unique prime
\[
 \mathfrak q_p=\ker(A\longrightarrow\mathbf F_p)
\]
associated with that coordinate.  This prime is incomparable with
every prime containing \(I\): it does not contain \(e_p\), whereas
it contains \(1-e_p\), whose image in \(A/I\) is \(1\).
Distinct coordinate primes are also incomparable.  Thus every
nontrivial prime chain is entirely in
\(V(I)\simeq\operatorname{Spec}R\).  Since \(R\) has dimension one,
and the chain \((0)\subset(3)\) in \(R\) has length one, we have
\[
 \dim A=1.
\]

Put \(X=\operatorname{Spec}A\) and
\begin{equation}
 U=\bigcup_{p\in\mathcal P}D(e_p)
   =\coprod_{p\in\mathcal P}\operatorname{Spec}\mathbf F_p
   \subseteq X.
 \label{eq:positive-power-infinite-overlap}
\end{equation}
Each \(D(e_p)\) is a nonempty open and closed singleton of \(X\),
since localization at the idempotent \(e_p\) gives \(e_pA\).
The displayed cover of \(U\) has no finite subcover.  In particular
\(U\) is open and is not quasi-compact.

\paragraph{The base.}
Take two copies \(X_1,X_2\) of \(X\) and glue them along their copies
of \(U\), using the identity.  This open gluing defines a scheme
\[
 S=X_1\cup_U X_2,
\]
with \(X_1\cap X_2=U\).  Both structure maps to
\(\operatorname{Spec}R\) agree on the overlap, so \(S\) is an
\(R\)-scheme.  It is quasi-compact, being the union of two affine
opens.  It is reduced and has dimension one, since these properties
are verified on the displayed affine cover.

It is not quasi-separated.  Indeed, if the diagonal of \(S\) were
quasi-compact, its inverse image of the affine open
\(X_1\times_{\operatorname{Spec}\mathbf Z}X_2\) in
\(S\times_{\operatorname{Spec}\mathbf Z}S\) would be quasi-compact.
That inverse image is \(X_1\cap X_2=U\), contradicting
\eqref{eq:positive-power-infinite-overlap}.
Every affine scheme is quasi-separated, so \(S\) is not affine.

\paragraph{Gluing a smooth affine group of dimension two.}
On each \(X_i\) take the additive group
\[
 G_i=\mathbf G_{a,X_i}^{\,2},
\]
with coordinates \((x_i,y_i)\).  On the overlap component
\(\operatorname{Spec}\mathbf F_p\), identify the first group with
the second by
\begin{equation}
 \theta_p(x,y)=(x,y+x^p-x).
 \label{eq:positive-power-frobenius-transition}
\end{equation}
Over every \(\mathbf F_p\)-algebra, the polynomial \(x^p-x\) is
additive.  Thus \(\theta_p\) is a group-scheme homomorphism, and
\((x,y)\mapsto(x,y-x^p+x)\) is its inverse.  These morphisms define
an isomorphism \(\theta:G_1|_U\to G_2|_U\), because \(U\) is the
disjoint union of its open components.  There is no requirement of
a uniform degree for a morphism on this non-quasi-compact disjoint
union.

Glue the two schemes using \(\theta\).  The addition, zero section,
and inverse maps glue as well, since \(\theta\) preserves them.
The resulting \(S\)-group scheme \(G\) is commutative.  Its pullback
to \(X_i\) is \(G_i\), so the morphism \(G\to S\) is affine,
separated, smooth, and of finite presentation: each assertion is
local on the target for an open cover, and each restricted morphism
is the projection of an affine plane.  More explicitly, its
coordinate algebra is the quasi-coherent algebra obtained by gluing
the two polynomial algebras with the displayed algebra isomorphism;
it is locally presented by two generators and no relations.
Relative affineness supplies quasi-compactness and separatedness of
the morphism, so finite presentation here is the full property, not
merely local finite presentation.  Every geometric fibre is
\(\mathbf G_a^2\), hence is geometrically connected of dimension two.

\paragraph{The section and its geometric parameters.}
The two constant sections \((1,0)\) agree under every \(\theta_p\),
since \(1^p-1=0\).  They glue to a section \(g\in G(S)\).
In either chart its \(m\)-th group power, for a positive integer
\(m\), is
\[
 g^m=(m,0).
\]
Any geometric point of \(S\) lies in at least one of the charts.
In that trivialization the map
\[
 \mathbf G_a\longrightarrow\mathbf G_a^2,
 \qquad T\longmapsto(T,0)
\]
is a group homomorphism through the geometric value of \(g\).
The section is therefore fibrewise an additive value in precisely
the required sense.  No compatibility of these fibrewise choices
is asserted or needed.

\paragraph{No global parameter for any positive power.}
Suppose, to obtain a contradiction, that
\[
 u:\mathbf G_{a,S}\longrightarrow G,
 \qquad u(1)=g^m
\]
is an \(S\)-group homomorphism for some integer \(m>0\).
On the affine charts it is represented by four actual polynomials
\[
 u_i(T)=(a_i(T),b_i(T)),\qquad a_i,b_i\in A[T],\qquad i=1,2.
\]
They satisfy
\[
 a_i(0)=b_i(0)=0,\qquad a_i(1)=m,\qquad b_i(1)=0.
\]
Choose an integer \(D\geq1\) at least as large as the degrees of
all their nonzero members.  This single finite bound exists because
these are polynomials over the affine coordinate ring \(A\).

Choose an odd prime \(p>\max(D,m)\).  Such primes exist arbitrarily
far out.  Reduce the four polynomials by the coordinate map
\(A\to\mathbf F_p\).  Compatibility with
\eqref{eq:positive-power-frobenius-transition} gives, as identities
of polynomials rather than only functions on \(\mathbf F_p\),
\begin{equation}
 \overline a_2(T)=\overline a_1(T)=q(T),\qquad
 \overline b_2(T)-\overline b_1(T)=q(T)^p-q(T).
 \label{eq:positive-power-degree-contradiction}
\end{equation}
We have \(q(0)=0\) and \(q(1)=\overline m\ne0\), so \(q\) is
nonconstant.  Write \(d=\deg q\geq1\).  Its leading coefficient
is nonzero in the field \(\mathbf F_p\), and consequently
\[
 \deg(q^p-q)=pd>D.
\]
Indeed \(pd>d\), so the highest term of \(q^p\) cannot cancel
against any term of \(q\).  On the other hand, the left-hand side
of the second equality in
\eqref{eq:positive-power-degree-contradiction} has degree at most
\(D\), or is zero.  This is impossible.

This argument allows arbitrary coefficients, cancellations on
reduction, and arbitrary additive polynomials in the two local
parameters.  It uses only their common finite degree bound and the
nonzero value \(q(1)\).  It does not replace a group-scheme identity
by a test on the finite set of rational points.  Since \(m>0\) was
arbitrary, no positive power of \(g\) has a global additive parameter.

\paragraph{A second obstruction from the additivity coefficients.}
There is another proof of the incompatibility.  Start with any
hypothetical global homomorphism through \(g^m\), bound the degrees
of its four local coordinate polynomials by \(D\), and choose an
odd prime \(p>D\) not dividing \(m\).  After reduction to the
isolated \(p\)-component, every coordinate is an additive polynomial
\[
 P(T)=\sum_{j=0}^{D}c_jT^j\in\mathbf F_p[T].
\]
Its constant coefficient is zero.  For \(2\leq j\leq D<p\), the
coefficient of \(T^{j-1}V\) in
\(P(T+V)-P(T)-P(V)\) is \(j c_j\).  Additivity makes this zero,
and \(j\) is a unit in \(\mathbf F_p\); hence every \(c_j\) with
\(j\geq2\) is zero.  Each of the four coordinates is therefore
linear.  The values at \(1\) force both reduced local maps to be
exactly \((mT,0)\).  The transition identity would give
\[
 0=(mT)^p-mT=m(T^p-T)\qquad\text{in }\mathbf F_p[T],
\]
which is impossible since \(m\not\equiv0\pmod p\).
This proves the same global impossibility by determining all the
reduced coordinate maps, instead of using only the leading degree
of their common first coordinate.

\paragraph{A smooth elliptic factor over the same base.}
Consider over \(R=\mathbf Z[1/2]\) the projective cubic
\begin{equation}
 E:\quad Y^2Z=X^3-XZ^2\quad\subseteq\mathbf P^2_R,
 \qquad O=(0:1:0).
 \label{eq:positive-power-elliptic-factor}
\end{equation}
It is projective and of finite presentation over \(R\), with the
indicated section.  Its smoothness in every residue characteristic
can be checked directly.  On the chart \(Z=1\), the equation is
\(y^2-x^3+x=0\).  A singular geometric point would satisfy
\[
 2y=0,\qquad 1-3x^2=0,\qquad y^2-x^3+x=0.
\]
Since \(2\) is invertible, this forces \(y=0\) and
\(x\in\{0,1,-1\}\).  At these three values, \(1-3x^2\) is
respectively \(1,-2,-2\), all nonzero.  At infinity \(Z=0\)
forces \(X=0\), so the only geometric point is \(O\).
On the chart \(Y=1\), the equation is
\(z-x^3+xz^2=0\), whose derivative in \(z\) is \(1+2xz\),
equal to \(1\) at \(O\).  These open Jacobian charts cover the
curve and are standard smooth presentations of relative dimension
one.  Thus \(E\to\operatorname{Spec}R\) is smooth, not just
fibrewise nonsingular.

The short Weierstrass discriminant also gives the check
\[
 \Delta=-16\bigl(4(-1)^3+27\cdot0^2\bigr)=64\in R^\times.
\]
Flatness can be verified without a discriminant criterion.  The
opens \(Z\ne0\) and \(Y\ne0\) cover \(E\), since a point with
\(Y=Z=0\) would have \(X=0\).  Their coordinate rings are
\[
 R[x,y]/(x^3-x-y^2),\qquad
 R[x,z]/(x^3-xz^2-z).
\]
The first is free with basis \(1,x,x^2\) over \(R[y]\), and the
second is free with the same basis over \(R[z]\), since each
relation is monic of degree three in \(x\).  Both rings are flat
over \(R\).  Thus the two affine charts give an independent direct
check of flatness for the projective cubic.

Over any algebraically closed residue field, the affine equation
is irreducible: \(x^3-x\) has odd degree and cannot be a square in
\(k(x)\), so \(y^2-(x^3-x)\) is irreducible in characteristic
different from two.  Its projective closure is therefore integral.
Its genus is one.  For completeness, the exact sequence
\[
 0\longrightarrow\mathcal O_{\mathbf P^2_k}(-3)
 \longrightarrow\mathcal O_{\mathbf P^2_k}
 \longrightarrow\mathcal O_{E_k}\longrightarrow0
\]
gives \(H^0(E_k,\mathcal O_{E_k})=k\) and
\(H^1(E_k,\mathcal O_{E_k})=k\).  The projective-plane cohomology
used here is the direct calculation on the three standard affine
charts: \(H^1(\mathcal O(-3))=H^1(\mathcal O)=H^2(\mathcal O)=0\),
while \(H^2(\mathcal O(-3))\) is generated by the single Laurent
monomial \((XYZ)^{-1}\), and \(H^0(\mathcal O)=k\).
To see all the stated vanishings directly, decompose the standard
\v{C}ech complex into its homogeneous Laurent monomials.  A monomial
of degree \(d\) occurs on an intersection precisely when every
variable with negative exponent is inverted there.  If its set of
negative exponents is a proper nonempty subset of
\(\{X,Y,Z\}\), the resulting subcomplex is exact, with a contraction
obtained by adjoining a variable outside that subset.  If the set is
empty, only degree-zero cohomology remains.  If it is the full set,
only degree-two cohomology remains.  For \(d=0\), the sole monomial
with all exponents nonnegative is \(1\), and there is none with all
exponents negative.  For \(d=-3\), there is no nonnegative monomial
and the only all-negative one is \((XYZ)^{-1}\).

The classical relative elliptic-curve construction now supplies an
\(R\)-group structure on \((E,O)\).  The precise input is the
functorial Abel--Jacobi identification for a proper smooth
geometrically connected genus-one curve with a section: it
identifies its points with the degree-zero relative Picard group
and hence represents addition and inversion by scheme morphisms.
An explicit proof of this interface is
\cite[\S5.3, Theorem~5.10 and its following group-scheme construction,
pp.~61--63]{SchraenModularCurvesNotes}.
Only existence of this group structure is used here.

Base change gives the smooth proper separated group \(E_S\to S\)
of finite presentation with geometrically connected fibres of
dimension one.  Form
\[
 H=G\times_S E_S,\qquad h=(g,O).
\]
This is a separated smooth group scheme of finite presentation.
Its geometric fibres are \(\mathbf G_a^2\times E_{\bar s}\),
which are connected of dimension three.  The geometric parameter
through \(g_{\bar s}\), paired with the constant identity parameter
in \(E_{\bar s}\), gives one through \(h_{\bar s}\).
If \(h^m\) had a global additive parameter, its composition with
the group projection \(H\to G\) would be one through \(g^m\).
The contradiction already proved therefore applies to every
positive \(m\).

Finally \(H\to S\) is not affine.  Its geometric fibre contains
the closed subscheme \(\{0\}\times E_{\bar s}\).  An integral
proper curve over an algebraically closed field is not affine:
a regular function defines a morphism to \(\mathbf A^1\), whose
image in \(\mathbf P^1\) is closed by properness and avoids
infinity, hence is a point.  Thus all global functions are constant;
if the curve were affine, its spectrum would be a point, contrary
to its dimension.  An affine geometric fibre of \(H\) would have
only affine closed subschemes, a contradiction.  This proves the
non-affine variant over the very same \(S\), and completes every
assertion.
\end{proof}

\begin{remark}[Checks on the obstruction]
\label{rem-pp-counter-controls}
\label{rem:positive-power-counterexample-controls}
\textbf{Identity transitions.}
If the transition maps in
\eqref{eq:positive-power-frobenius-transition} are replaced by the
identity, the two local homomorphisms \(T\mapsto(T,0)\) agree on
the overlap and glue to a global additive parameter through
\(g\).

\textbf{A finite set of residue characteristics.}
In the variant where only finitely many prime components occur
in the overlap, choose a positive integer \(m\) divisible by
all those primes; if the overlap is empty, take \(m=1\).
On each chart use the group homomorphism
\(T\mapsto(mT,0)\), whose value at one is \(g^m\).
On an overlap component of characteristic \(p\), its first
coordinate is the zero polynomial because \(p\mid m\).
The transition error is consequently
\[
                         (mT)^p-mT=0
                         \quad\text{in }\mathbb F_p[T].
\]
Thus the two local homomorphisms agree under the transition and
glue.  These two cases verify the role of the infinite unbounded
collection of residue characteristics in the obstruction.

\textbf{The separate nilpotent transition.}
A relative-dimension-one construction over nonreduced bases is given in Theorem~\ref{thm:lm8-nonreduced-nonqs}, together with a second coefficient-ring construction and its distinct degree obstruction.
Its displayed additive-line transition is
\[
 B_p=\mathbb F_p[\epsilon]/(\epsilon^2),
 \qquad \alpha_+(T)=T+\epsilon(T^p-T).
\]
The inverse can be verified directly, for every prime
\(p\).  Put \(\alpha_-(T)=T-\epsilon(T^p-T)\).
Both polynomials are additive over \(B_p\), since \(T^p-T\)
is additive in characteristic \(p\), and both fix \(1\).
Moreover \(\epsilon^2=\epsilon^p=0\), so
\[
 \alpha_\pm(T)^p=T^p,
 \qquad \epsilon\alpha_\pm(T)=\epsilon T.
\]
Substitution therefore gives, as polynomial identities,
\[
 \alpha_-\bigl(\alpha_+(T)\bigr)=T,
 \qquad \alpha_+\bigl(\alpha_-(T)\bigr)=T.
\]
These are inverse automorphisms of \(\mathbb G_{a,B_p}\).
The reduced base in \eqref{eq:positive-power-residue-ring}
uses the additive-plane shear
\eqref{eq:positive-power-frobenius-transition}; the one-dimensional construction does not apply to that reduced base.
\end{remark}

\sourcecredit{Both positive controls and the comparison with the
nilpotent transition occur in
\cite[Remark~9.1]{PositivePowers2026}. The displayed transition and its inverse are verified directly above.}
\space
\section{Finite order in bounded characteristic}
\label{sec:bounded-characteristic-torsion}

A section \(g\) of a group scheme \(G/S\) is fibrewise
quasi-unipotent if, for every geometric point \(\bar s\to S\),
there are an integer \(a_{\bar s}>0\) and a homomorphism
\[
 v_{\bar s}:\mathbf G_{a,\bar s}\longrightarrow G_{\bar s}
 \quad\hbox{such that}\quad
 v_{\bar s}(1)=g_{\bar s}^{a_{\bar s}}.
\]
The homomorphism may be the constant identity homomorphism.

\begin{theorem}[Bounded characteristic]
\label{thm:bounded-characteristic-torsion}
\label{thm-pp-main-torsion}
Let \(S\) be a quasi-compact scheme and suppose that
\(N\mathcal O_S=0\) for an integer \(N>0\).
Let \(G\to S\) be a separated group scheme locally of finite type.
Every fibrewise quasi-unipotent section \(g\in G(S)\) has finite
order in \(G(S)\).
Neither quasi-separatedness of \(S\) nor quasi-compactness,
flatness or affineness of \(G\) is required.
\end{theorem}

\sourcecredit{
The complete bounded-characteristic statement is in
\cite[Theorem~D]{PositivePowers2026}. The proofs below give that argument, the original doubling improvement, both original compactness methods, and the separately credited explicit-algebra method. The main dependencies and their proofs are given next.}

\subsection{Identity kernels and two nilpotent filtrations}
\label{subsec:identity-kernels-nilpotents}

\begin{lemma}[Identity kernels over nilpotents]
\label{lem:identity-kernels-nilpotents}
\label{lem-pp-identity-kernel}
Let \(A\) be a ring, let \(J\subseteq A\) satisfy \(J^2=0\),
and let \(G\) be any \(A\)-group scheme. The kernel of
\(G(A)\to G(A/J)\) is canonically the additive group of
derivations along the identity section with values in \(J\).
In particular, if \(NJ=0\), this kernel is killed by \(N\).
More generally, suppose \(J^r=0\), \(NJ=0\), and \(r\geq1\).
Every section equal to the identity modulo \(J\) is killed by
\(N^q\) whenever \(q\geq0\) and \(2^q\geq r\).
The successive-layer argument also gives the exponent \(N^{r-1}\).
Here \(N\) is a positive integer; the hypothesis is \(NJ=0\),
not an annihilation hypothesis on the whole ring.
No separation, finite-type, flatness, smoothness or commutativity
hypothesis on \(G\) is needed.
\end{lemma}

\sourcecredit{
The complete lemma and doubling argument are in
\cite[Lemma~3.4]{PositivePowers2026}.
The difference-of-lifts calculation is classical; see
\cite[Tag 01UP, Lemma 17.28.11]{StacksPositivePowers2026}.
The proof below supplies the actual first-order group law in affine
neighbourhoods without a flatness assumption.}

\begin{proof}
First suppose that an ideal \(L\subseteq A\) satisfies \(L^2=0\).
Work locally on the base in an affine
open \(V=\operatorname{Spec}B\subseteq G\) containing the whole
identity section on that base open.  Such neighbourhoods exist
after shrinking the base to principal opens: the inverse image of
an affine identity neighbourhood is open, and restriction to a
principal base open preserves affineness.  Every section reducing
to the identity modulo \(L\) lands in \(V\), since the
nilpotent thickening induces a homeomorphism on underlying spaces.

Let \(\varepsilon:B\to A\) be the identity evaluation and
\(K=\ker\varepsilon\).  The structure map splits it, so
\(B=A\oplus K\) as \(A\)-modules.  A section \(z\) reducing to
the identity gives an algebra map \(\varphi_z:B\to A\), and
\[
 d_z=\varphi_z-\varepsilon:B\longrightarrow L
\]
is an \(A\)-derivation for the \(B\)-module structure on \(L\)
given by \(\varepsilon\).  In fact the product expansion has its
quadratic term in \(L^2=0\).  Conversely any such derivation gives
the algebra map \(\varepsilon+d_z\); in particular \(d_z=0\)
if and only if \(z=e\).

We verify that multiplication of these sections adds the derivations,
including when \(V\) is not a subgroup.  Put
\[
 C=(B\otimes_A B)/(K\otimes_A B+B\otimes_A K)^2.
\]
The underlying image of \(\operatorname{Spec}C\) in
\(G\times_AG\) is the pair of identity sections.  Multiplication
therefore restricts to a morphism
\(\operatorname{Spec}C\to V\), with algebra map
\(\Delta:B\to C\).  The split module decomposition of \(B\)
gives
\[
 C=A\oplus (K/K^2)\oplus (K/K^2),
\]
where the product of any two elements in the last two summands is
zero.  This follows by expanding
\((A\oplus K)\otimes_A(A\oplus K)\) and killing the two copies
of \(K^2\) and the cross term \(K\otimes_AK\).  It uses no
flatness of \(K\).  Setting either universal point equal to the
identity is an identity diagram for the actual group law.  These
two diagrams force
\[
 \Delta(b)=\varepsilon(b)
 +(b-\varepsilon(b))_1+(b-\varepsilon(b))_2
 \quad\hbox{in }C.
\]
Evaluating on two sections \(z,w\) is legitimate because their
values on \(K\) lie in \(L\), and \(L^2=0\).  The formula gives
\[
 d_{zw}=d_z+d_w.
\]
If \(NL=0\), then \(d_{z^N}=N d_z=0\), and \(z^N=e\).
The conclusion holds
on the chosen open cover and hence holds globally.  Neither
commutativity of \(G\) nor an affine neighbourhood of its entire
identity section over the unshrunk base was assumed.

The local identifications are compatible with restriction and give
the asserted global group of derivations. More precisely, for
\(T=\operatorname{Spec}A\), identity \(e:T\to G\), and the
quasi-coherent ideal \(\widetilde J\), that group is
\[
 \operatorname{Hom}_{\mathcal O_T}
       (e^*\Omega^1_{G/T},\widetilde J).
\]
On each affine identity chart this is precisely the module of
derivations just described. Conversely a global such derivation,
added to the identity pullback on each chart, gives the local
sections. Their local ring maps agree on overlaps because the
derivation does. They are local maps: an element invertible modulo
a square-zero ideal remains invertible, by the finite geometric
series for the inverse of \(1+x\) when \(x\) is nilpotent.
The sections therefore glue, proving the global bijection.
For this paragraph take \(L=J\) in the preceding calculation.

\paragraph{Successive layers.}
Now let \(J^r=0\), \(NJ=0\), and let \(h\) reduce to the identity
modulo \(J\). If \(r=1\), then \(J=0\) and \(h=e\).
For \(1\leq i<r\), the kernel ideal of
\[
 A/J^{i+1}\longrightarrow A/J^i
\]
is \(J^i/J^{i+1}\).  Its square is zero because
\(2i\geq i+1\), and it is annihilated by \(N\).  Starting from
\(h\equiv e\pmod J\), the square-zero result successively gives
\[
 h^{N^{i-1}}\equiv e\pmod{J^i}
 \quad\Longrightarrow\quad
 h^{N^i}\equiv e\pmod{J^{i+1}}.
\]
At \(i=r-1\) this is
\(h^{N^{r-1}}=e\).

\paragraph{The original doubling filtration.}
The stronger exponent in the statement uses the square-zero ideal
\[
 J^j/J^{2j}\subseteq A/J^{2j}
\]
for each positive \(j\). It is killed by \(N\), since \(NJ=0\)
implies \(NJ^j=0\). If a section is the identity modulo \(J^j\),
its image over \(A/J^{2j}\) belongs to that square-zero kernel.
Taking its \(N\)-th power therefore makes it the identity modulo
\(J^{2j}\). Starting from \(j=1\) and repeating gives
\[
 h^{N^q}\equiv e\pmod{J^{2^q}}.
\]
If \(2^q\geq r\), the ideal on the right is zero and
\(h^{N^q}=e\). If \(r=1\), the section was already the identity,
and \(q=0\) is allowed. The same proof works when the ambient ring
has characteristic zero but the nilpotent ideal is annihilated
by \(N\).
\end{proof}

\subsection{Geometric torsion and a nilpotent equality ideal}
\label{subsec:torsion-compactness}

\paragraph{Finitely generated equality ideals.}
We first make explicit the finiteness input that comes from the
local finite-type hypothesis.  Let \(A\) be a ring, let
\(H/\operatorname{Spec}A\) be separated and locally of finite type,
and let \(x,y\in H(A)\).  Their scheme-theoretic equalizer is
\[
 E(x,y)=\operatorname{Spec}A\times_{(x,y),\,H\times_AH,\,\Delta}H.
\]
It is a closed subscheme of \(\operatorname{Spec}A\), by
separatedness.  Write it as \(\operatorname{Spec}(A/I(x,y))\).
We claim that \(I(x,y)\) is finitely generated.

Here is a coordinate proof.  Around any point of the diagonal choose
an affine chart \(V=\operatorname{Spec}B\) of \(H\), over an
affine open of the base, such that \(B\) is generated as a base
algebra by \(b_1,\ldots,b_d\).  Such charts exist because \(H\)
is locally of finite type.  On \(V\times_A V\), the diagonal
ideal is generated by
\[
 b_i\otimes1-1\otimes b_i\qquad(1\leq i\leq d).
\]
Indeed, after quotienting by these differences, the two algebra
maps from \(B\) agree on generators and therefore agree on all of
\(B\).  The quotient of \(B\otimes_A B\) is exactly \(B\),
via multiplication, with inverse induced by \(b\mapsto b\otimes1\).
No finite list of relations for \(B\) is needed.  Away from the
closed diagonal its ideal is the unit ideal.  Thus the diagonal
ideal is locally of finite type everywhere, and pulling it back
shows that the equality ideal has the same property.

For completeness, a locally finitely generated quasi-coherent ideal
on \(\operatorname{Spec}A\) corresponds to a finitely generated
ideal of \(A\).  Take a finite principal cover on which generators
exist, lift their numerators to the ideal, and let \(I_0\) be the
ideal generated by the finitely many lifts.  The module \(I/I_0\)
localizes to zero on that cover and hence is zero: for each element,
powers of the finitely many covering functions annihilate it, and
those powers still generate the unit ideal.  This proves the claim.

Consequently \(E(x,y)\) is a closed immersion of finite
presentation, even when \(H\) itself is neither quasi-compact nor
locally of finite presentation.  Its underlying set is
\(V(I(x,y))\).

\begin{lemma}[Compactness for geometric torsion]
\label{lem:geometric-torsion-compactness}
\label{lem-pp-torsion-compact}
Let \(S\) be quasi-compact, let \(G\to S\) be separated and
locally of finite type, and let \(h\in G(S)\) have finite order
at every geometric point. There are a positive integer \(M\)
and a quasi-coherent ideal sheaf
\(\mathcal J\subseteq\mathcal O_S\) of finite type such that
\(\mathcal J^r=0\) for some positive integer \(r\), and \(h^M\)
is the identity on the closed subscheme defined by \(\mathcal J\).
The ideal may be taken to be the actual equality ideal of \(h^M\)
and the identity.
\end{lemma}

\sourcecredit{
The complete source statement and its two compactness methods are
in \cite[Lemma~3.5]{PositivePowers2026}.
The classical diagonal and constructible-topology facts are
\cite[Tags 0818, 054B and 0901]{StacksPositivePowers2026}.
The explicit algebra used in the third method is due to Laurent
Moret--Bailly, as recorded in
\cite[Comment 4226, 20 May 2019]{MoretBailly2019Constructible}.
The residue-field and idempotent verification below is an additional method for this lemma, not an additional original result.}

\begin{proof}
If \(S\) is empty, take \(M=r=1\) and \(\mathcal J=0\).
Assume henceforth that \(S\) is nonempty.
Let \(E_n\) be the scheme-theoretic equalizer of \(h^n\) and
the identity. The preceding calculation makes its ideal sheaf
\(\mathcal I_n\) of finite type. On an affine open
\(\operatorname{Spec}A\) write its ideal as \(I_n\).
Geometric torsion says that the closed sets \(V(I_n)\) cover
this spectrum.

\paragraph{First original method: constructible compactness.}
The complement of \(V(I_n)\) is a finite union of principal opens,
because \(I_n\) is finitely generated. Thus \(V(I_n)\) is open
and closed in the constructible topology of the affine spectrum.
The latter topology is quasi-compact by Tag 0901, so a finite
subfamily covers. This argument uses compactness in that finer
topology; ordinary quasi-compactness does not give a finite
subcover of an arbitrary covering by closed sets.

\paragraph{A finite covering principle for equality loci.}
We will use the following elementary form of compactness in the
constructible topology:
\begin{quote}
If \(\{I_\alpha\}_{\alpha\in\Lambda}\) is any family of finitely
generated ideals of a ring \(A\) and
\(\operatorname{Spec}A=\bigcup_{\alpha\in\Lambda}V(I_\alpha)\),
then finitely many of the sets \(V(I_\alpha)\) cover
\(\operatorname{Spec}A\).
\end{quote}
Here is a direct proof, so that no Noetherian hypothesis is hidden in
this use of compactness.  Suppose that no finite subfamily covers,
and set \(X=\operatorname{Spec}A\).  The sets
\(X\setminus V(I_\alpha)\) have the finite intersection property.
Extend the filter they generate to an ultrafilter \(\mathscr U\)
on the set \(X\), using the ultrafilter extension principle, or
equivalently the usual Zorn-lemma construction.  Put
\[
 \mathfrak p=\{a\in A:V(a)\in\mathscr U\}.
\]
Then \(0\in\mathfrak p\) and \(1\notin\mathfrak p\).
The inclusions
\[
 V(a)\cap V(b)\subseteq V(a+b),\qquad
 V(a)\subseteq V(ra)
\]
show that \(\mathfrak p\) is an ideal.  Moreover
\(V(ab)=V(a)\cup V(b)\), and an ultrafilter contains a union of
two sets exactly when it contains at least one of them.  Thus
\(ab\in\mathfrak p\) implies \(a\in\mathfrak p\) or
\(b\in\mathfrak p\), so \(\mathfrak p\) is prime.

By the assumed covering there is an \(\alpha\) with
\(I_\alpha\subseteq\mathfrak p\).  Write
\(I_\alpha=(a_1,\ldots,a_d)\).  Each \(V(a_i)\) belongs to
\(\mathscr U\), and hence their finite intersection
\(V(I_\alpha)\) belongs to \(\mathscr U\).  Its complement also
belongs to \(\mathscr U\) by construction, a contradiction.
This proves the finite covering principle.  Only affine spectra are
used; the entire base scheme will not be assumed spectral.

\paragraph{The original ultrafilter on finite subfamilies.}
For clarity, we also preserve the source's specific second
construction. Suppose the family \(\{V(I_\lambda)\}\) had no
finite subcover. For every finite subset
\(F\subseteq\Lambda\), choose a prime \(\mathfrak p_F\) outside
the corresponding union. Let \(\mathscr V\) be an ultrafilter on
the set of finite subsets of \(\Lambda\) which contains every tail
\[
 \{F:F\supseteq F_0\}.
\]
Such tails have the finite intersection property. Define
\[
 \mathfrak p=
 \{a\in A:\{F:a\in\mathfrak p_F\}\in\mathscr V\}.
\]
The sets expressing membership of \(0\) and nonmembership of
\(1\), the finite-intersection property, and the finite-union
property of an ultrafilter show directly that \(\mathfrak p\)
is a proper prime ideal. In particular, if both \(a,b\) belong
to it then their membership sets have intersection in
\(\mathscr V\), on which \(a+b\) belongs to \(\mathfrak p_F\);
multiplication by an arbitrary ring element works the same way.
For primality use
\[
 \{F:ab\in\mathfrak p_F\}
   =\{F:a\in\mathfrak p_F\}\cup\{F:b\in\mathfrak p_F\}.
\]
Fix \(\lambda\), and write
\(I_\lambda=(a_1,\ldots,a_s)\). On the tail \(F\ni\lambda\),
at least one \(a_i\) is outside \(\mathfrak p_F\).
The union of these finitely many nonmembership sets belongs to
\(\mathscr V\); therefore one of them belongs to \(\mathscr V\).
That \(a_i\) is outside \(\mathfrak p\), and
\(\mathfrak p\notin V(I_\lambda)\). This holds for every
\(\lambda\), contradicting the original cover. The same reasoning
also covers an empty generating list: its zero locus would have
been the whole spectrum, contrary to the no-finite-subcover
assumption.

\paragraph{Third method: an explicit algebra.}
For every \(a\in A\), form the \(A\)-algebra
\[
 B_a=A[1/a]\times A/(a),
\]
where the structural map is diagonal. Form the tensor product of
these algebras over all \(a\in A\), interpreted as the filtered
colimit over finite subsets:
\[
 B=\underset{F\subset A,\ F\text{ finite}}{\operatorname{colim}}
       \bigotimes_{a\in F,A} B_a.
\]
The empty tensor product is \(A\), so this is a unital
\(A\)-algebra with a specified structural homomorphism.

The induced map \(\operatorname{Spec}B\to\operatorname{Spec}A\)
is surjective. Indeed fix a prime \(\mathfrak p\subset A\) and
write \(k(\mathfrak p)\) for its residue field. If
\(a\notin\mathfrak p\), use the first projection from \(B_a\)
and the map \(A[1/a]\to k(\mathfrak p)\). If
\(a\in\mathfrak p\), use the second projection and the map
\(A/(a)\to k(\mathfrak p)\). These are all \(A\)-algebra maps
for the same given map \(A\to k(\mathfrak p)\). The universal
property of finite tensor products makes them compatible on every
finite stage, and the colimit gives a map \(B\to k(\mathfrak p)\).
Its kernel is prime and has inverse image \(\mathfrak p\) in
\(A\), which proves the assertion. This argument also shows that
the construction has not removed any point of the original spectrum.

In \(B_a\), let \(c_a=(a^{-1},0)\) and \(e_a=(1,0)\).
The image of \(a\) is \((a,0)\), so
\[
 ac_a=e_a,\qquad ae_a=a,\qquad e_a^2=e_a.
\]
These identities remain valid after passage to \(B\). Therefore
the ideals \(aB\) and \(e_aB\) are equal. For any prime of
\(B\), exactly one of the complementary idempotents \(e_a\)
and \(1-e_a\) lies in the prime. Consequently
\[
 V_B(a)=V_B(e_a)=D_B(1-e_a).
\]
If \(I_\lambda=(a_1,\ldots,a_r)\), its inverse image in
\(\operatorname{Spec}B\) is thus the distinguished open
\[
 V_B(I_\lambda B)
   =\bigcap_{j=1}^r D_B(1-e_{a_j})
   =D_B\left(\prod_{j=1}^r(1-e_{a_j})\right).
\]
For the zero ideal with an empty list of generators, the empty
product is \(1\), giving the whole spectrum, as required.

The inverse images of the given closed subsets therefore form an
open covering of the affine scheme \(\operatorname{Spec}B\).
Its ordinary quasi-compactness gives a finite subcover. Surjectivity
onto \(\operatorname{Spec}A\) shows that the corresponding finite
family of \(V(I_\lambda)\) covers the original spectrum.
If \(\operatorname{Spec}A\) is empty, the empty subcover already
settles the assertion.
\paragraph{One global equality ideal.}
Choose a finite affine covering \(S=\bigcup_i\operatorname{Spec}A_i\).
For any point of \(\operatorname{Spec}A_i\), choose a geometric
point above it. The finite-order hypothesis puts that geometric
point in some \(E_n\), hence puts the underlying point in
\(V(I_{n,i})\), where \(I_{n,i}\) is the finitely generated
ideal defining \(E_n\) on this chart. The finite-cover principle gives
finitely many such \(n\) covering each chart. Choose a positive
common multiple \(M\) of all these indices from all the finitely
many charts. The group law implies that equality \(h^n=e\)
persists after raising to \(M/n\), so the underlying closed set
of \(E_M\) is all of \(S\).

Let \(\mathcal J\) be the actual equality ideal of \(E_M\).
This single quasi-coherent ideal is globally defined; no ideals
chosen independently on overlapping charts have to be glued.
It is of finite type by the first paragraph. Since its zero locus
is all of \(S\), its restriction to each affine chart lies in
the nilradical. If a finite list of generators on one chart is
\(a_1,\ldots,a_t\) and \(a_j^{r_j}=0\), then
\[
 \mathcal J^{1+\sum_{j=1}^t(r_j-1)}=0
\]
on that chart: every monomial of this total degree contains at
least one exponent \(r_j\). A maximum over the finite cover gives
one global exponent \(r\). For a zero ideal take the exponent
\(1\). Finally, by its definition as an equality ideal,
\(h^M=e\) on the closed subscheme cut out by \(\mathcal J\).
No quasi-separatedness of \(S\), quasi-compactness of \(G\),
flatness, smoothness or noetherian hypothesis has been used.

\end{proof}

\subsection{The global exponent and its alternative bounds}

\begin{proof}[Proof of Theorem~\ref{thm:bounded-characteristic-torsion}]
If \(S\) is empty there is nothing to prove; this includes \(N=1\).
At any geometric point \(\bar s\), the residue characteristic is
a prime \(p\) dividing \(N\). From an additive parameter in the
definition of fibrewise quasi-unipotence one obtains
\[
 g_{\bar s}^{a_{\bar s}p}
   =v_{\bar s}(1)^p=v_{\bar s}(p)=v_{\bar s}(0)=e.
\]
Thus every geometric fibre value has finite order.
Lemma~\ref{lem:geometric-torsion-compactness} supplies one integer
\(M>0\) and one actual global equality ideal \(\mathcal J\),
with \(\mathcal J^r=0\), such that \(h=g^M\) reduces to the
identity modulo \(\mathcal J\). Since \(N\mathcal O_S=0\), we have
\(N\mathcal J=0\).

Choose \(q\geq0\) with \(2^q\geq r\). On every affine open,
Lemma~\ref{lem:identity-kernels-nilpotents} gives
\[
 g^{MN^q}=e.
\]
Equality of morphisms is local on the source, so this is a single
global equality in \(G(S)\). This proves the theorem with the original doubling bound.

The successive-layer proof in that lemma also gives, on each
affine open and therefore globally,
\begin{equation}
 g^{MN^{r-1}}=e.
 \label{eq:bounded-characteristic-congruence-exponent}
\end{equation}

Its local finite-cover argument is the ultrafilter construction
above; the global equality ideal consolidates its finitely many
local choices without requiring quasi-compact intersections.
\end{proof}

\paragraph{A second finishing method through additive interpolation.}
Put
\[
 c_r=\operatorname{lcm}(1,\ldots,r-1),\qquad c_1=c_2=1.
\]
On every affine open \(U=\operatorname{Spec}A\) of \(S\), the Theorem~\ref{thm:universal-nilpotent-exponent}
gives an \(A\)-group homomorphism
\[
 u_U:\mathbf G_{a,A}\longrightarrow G_U,
 \qquad u_U(1)=g^{Mc_r}|_U.
\]
The integer \(N\) is the zero section of \(\mathbf G_{a,A}\), so
\[
 g^{MNc_r}|_U=u_U(1)^N=u_U(N)=u_U(0)=e.
\]
The same exponent works on every member of the cover, whence
\(g^{MNc_r}=e\) on \(S\). This argument does not assert that the
chosen local parameters glue: only their resulting equality of
the global power is needed. It gives the full parameter-based ending as well.

None of these bounds depends on \(N\) alone. The integer \(M\)
and the nilpotence bound \(r\) come from the actual equality loci.
Quasi-compactness of \(S\) is used only for a finite affine cover;
local finite type provides finite equality ideals, and
separatedness provides closed equalizers. There is no boundedness
assumption on the entire nilradical.

\subsection{Why the two finiteness hypotheses matter}

\begin{example}
\label{ex:bounded-characteristic-finiteness}
\label{ex-pp-torsion-finiteness}
Both quasi-compactness of the base and local finite type of the
target are essential in the bounded-characteristic theorem.
There is a counterexample without the former with
\(G=\mathbf G_m\) in characteristic two. There is also an affine
separated counterexample over a quasi-compact base of
characteristic two when local finite type is omitted.
\end{example} \sourcecredit{The complete example is \cite[Example~3.6]{PositivePowers2026}. The proof here checks the nonprincipal
geometric points of the affine example, and verifies directly that
its group is not locally of finite type. }

\begin{proof}
For the first construction let
\[
 S=\coprod_{\ell\ {\rm odd\ prime}}\operatorname{Spec}
                   \overline{\mathbf F}_2,
 \qquad G=\mathbf G_{m,S}.
\]
On the component indexed by \(\ell\), choose a root of unity
\(\zeta_\ell\) of exact order \(\ell\). Such a root exists because
the polynomial \(X^\ell-1\) has \(\ell\) distinct roots in the
algebraic closure: its derivative is nonzero at every root, and
every nonidentity root has order \(\ell\). These choices define a
section on the disjoint union. Every geometric value has finite
order, and its \(\ell\)-th power has the constant additive
parameter. A global exponent would be divisible by every odd
prime, which no positive integer is. The disjoint union is not
quasi-compact, whereas \(G/S\) is affine, separated and of finite
presentation.

For the second construction put
\[
 A=\prod_{n\geq1}\mathbf F_2,\qquad
 S=\operatorname{Spec}A.
\]
Let \(e_n\in A\) be the coordinate idempotent, choose distinct odd
primes \(\ell_n\), and take the product in \(S\)-schemes
\[
 G=\prod_{n\geq1}(\mathbf Z/\ell_n\mathbf Z)_S.
\]
It exists as an affine scheme: its coordinate algebra is the
filtered colimit of the tensor products of the coordinate algebras
of finitely many factors. The coordinatewise multiplication and
inversion make it a group scheme; it is separated because it is
affine over \(S\).

In the \(n\)-th factor, take a fixed generator on \(D(e_n)\) and
the identity on \(D(1-e_n)\). These are complementary clopen
subsets, so they define a section of that factor. The universal
property of the product gives \(g\in G(S)\).
For a geometric point of \(S\), each \(e_n\) has value zero or one
in its residue field, and at most one has value one since
\(e_ne_m=0\) for \(n\ne m\). If one has value one, the tuple has
order \(\ell_n\); if none does, every component of the tuple is
the identity, so the tuple itself is the identity. This last case
includes all points whose prime is nonprincipal. Thus all geometric
points, including the nonprincipal ones, have been accounted for.
Every geometric value is torsion and hence is fibrewise
quasi-unipotent via a constant parameter after a positive power.

At the point given by the \(n\)-th coordinate map
\(A\to\mathbf F_2\), the value has exact order \(\ell_n\).
Consequently no positive global exponent can annihilate \(g\).
The base is affine, hence quasi-compact, and is killed by two.

For a direct verification of the failed hypothesis, base change
\(G\) to any algebraically closed geometric residue field \(k\).
Its coordinate algebra is the filtered union
\[
 C=\underset{F\subset\mathbf N,\ F\ {\rm finite}}
          {\operatorname{colim}}\;
       k^{\,\prod_{n\in F}\ell_n}.
\]
The transition maps are injective pullbacks of functions along
surjective projections of the finite products of cyclic groups.
Every finite set of elements of \(C\) lies in one finite-stage
subalgebra. That subalgebra is strictly smaller than \(C\), since
a nonconstant function on a further cyclic factor does not
factor through the previous finite projection. Hence \(C\) is
not finitely generated over \(k\). The fibre is affine; an affine
scheme locally of finite type over a field is of finite type.
This last assertion follows by taking a finite cover by finite-type
affine neighbourhoods and applying the locality of finite type,
or directly the affine criterion. Thus this fibre, and therefore
\(G/S\), is not locally of finite type. The argument verifies the
missing hypothesis directly, rather than deducing it from the
bounded-characteristic theorem.
\end{proof}

\subsection{Descent of an additive parameter over a field}

\begin{corollary}
\label{cor:additive-parameter-field-descent}
\label{cor-pp-field}
Let \(k\) be a field and \(G/k\) any separated group scheme.
A geometrically quasi-unipotent \(g\in G(k)\) has a positive
power admitting a \(k\)-parameter. In characteristic zero, if
\(g\) itself admits a parameter after a field extension, that
parameter descends through \(g\) without changing the power.
No finite-type, flatness or affineness assumption on \(G\) is
needed.
\end{corollary}

\sourcecredit{
The complete corollary and its two characteristic cases are in
\cite[Corollary~3.7]{PositivePowers2026}.
The rational uniqueness argument is already established in the
second proof of Theorem~\ref{thm:universal-nilpotent-exponent}
and is repeated below at its required scope.
The descent of a compatible morphism of schemes is the classical
fpqc sheaf theorem
\cite[Tag 023Q, Lemma 35.13.7; see also Tag 02W0]{StacksPositivePowers2026}.
}

\begin{proof}
Choose an extension field \(K/k\), a positive integer \(a\),
and a \(K\)-group homomorphism
\[
 v:\mathbf G_{a,K}\longrightarrow G_K,\qquad v(1)=g_K^a.
\]
The definition allows \(K\) to be an algebraic closure.
If \(\operatorname{char}k=p>0\), then
\[
 g_K^{ap}=v(p)=e.
\]
Equality of the two \(k\)-sections \(g^{ap}\) and \(e\) is tested
after the faithfully flat extension \(K/k\). Equivalently, their
closed equalizer in \(\operatorname{Spec}k\) becomes the whole
scheme after that extension, so its ideal is zero. Thus
\(g^{ap}=e\) in \(G(k)\), and the constant identity homomorphism
is a \(k\)-parameter through that power.

Suppose now that \(\operatorname{char}k=0\), and set
\(R=K\otimes_kK\). The two pullbacks \(v_1,v_2\) to
\(\mathbf G_{a,R}\) agree at \(1\), both having value \(g_R^a\).
We check their equality over this ring without assuming it is a
field. Since they are group homomorphisms, they agree at every
nonnegative integer. Separatedness of \(G_R/R\) makes their
equalizer a closed subscheme of \(\operatorname{Spec}R[T]\).
Every polynomial \(f\) in its ideal vanishes at those integers.
If \(f\) has degree at most \(d\), evaluation at \(0,\ldots,d\)
has Vandermonde determinant
\[
 \prod_{0\leq i<j\leq d}(j-i).
\]
This nonzero integer is a unit in the \(\mathbf Q\)-algebra \(R\).
The evaluation matrix is therefore invertible over \(R\), so all
coefficients of \(f\) are zero. Every element of the equality
ideal vanishes, and \(v_1=v_2\) as morphisms. This does not require
the equality ideal to be finitely generated.

The morphism \(\mathbf G_{a,K}\to\mathbf G_{a,k}\) is faithfully
flat and quasi-compact, and the equality just proved is exactly
its descent compatibility. Tag 023Q therefore gives a unique
\(k\)-morphism \(u:\mathbf G_{a,k}\to G\) whose pullback is \(v\).
The group law, the identity value, and \(u(1)=g^a\) can be checked
after the same faithfully flat base change and hence hold over
\(k\). Thus \(u\) is the required \(k\)-group homomorphism.
If the original parameter has \(v(1)=g_K\), the argument uses
\(a=1\) throughout and descends that parameter without changing
the power.
\end{proof}
\space
\section{Additive parameters for geometrically torsion sections}
\label{sec:geometric-torsion-parameters}

Geometric finite order and finite order over the entire base are
different conditions. Nilpotents account for the difference, but
they also allow the binomial construction of an additive parameter.
The compactness and descent results of the preceding sections make
this construction global.

\begin{corollary}
\label{cor:geometric-torsion-parameters}
\label{cor-pp-geometric-torsion}
\label{cor-pp-geometric-torsion-lft}
Let \(S\) be a quasi-compact and quasi-separated scheme, let
\(G\to S\) be a separated group scheme locally of finite type, and
let \(g\in G(S)\). Suppose that \(g_{\bar s}\) has finite order
in \(G_{\bar s}(\bar s)\) for every geometric point
\(\bar s\to S\), including those of characteristic zero.
Then there are a positive integer \(m\) and an \(S\)-group
homomorphism
\[
                 u:\mathbb G_{a,S}\longrightarrow G
                 \qquad\text{such that}\qquad u(1)=g^m.
\]
The target \(G\) need not be quasi-compact, affine, flat,
commutative, or of finite presentation.
\end{corollary}

\sourcecredit{
The complete assertion and its compactness, nilpotent-interpolation
and gluing proof appear in
\cite[Corollary~10.2]{PositivePowers2026}.
The proof below expands that same argument, using the complete
earlier results of this tome.}

\begin{proof}
If \(S\) is empty, the unique homomorphism has the required property
with \(m=1\). Assume henceforth that \(S\) is nonempty.

\paragraph{One common nilpotent neighbourhood.}
Lemma~\ref{lem-pp-torsion-compact} supplies an integer \(M>0\)
and a finite-type quasi-coherent ideal
\(\mathcal J\subseteq\mathcal O_S\) such that
\[
       \mathcal J^r=0
       \quad\text{for some }r\ge1,\qquad
       g^M|_{V(\mathcal J)}=e|_{V(\mathcal J)}.
\]
These data are global. In particular the power \(M\) and the
nilpotence bound \(r\) can be used on every affine open of the
base. The compactness lemma uses quasi-compactness of \(S\),
separation and local finite type of \(G\to S\); it does not
require quasi-compactness of \(G\) or quasi-separatedness of \(S\).

\paragraph{Parameters with the same value at one.}
Choose a finite affine open cover
\[
                 S=U_1\cup\cdots\cup U_N,
                 \qquad U_i=\operatorname{Spec}A_i.
\]
Write \(J_i=\mathcal J(U_i)\). Since \(\mathcal J\) is
quasi-coherent and \(U_i\) is affine,
\(J_i^r=0\) and
\(V(\mathcal J)\times_S U_i=\operatorname{Spec}(A_i/J_i)\).
Set
\[
       h_i=g^M|_{U_i},\qquad
       c_r=\operatorname{lcm}(1,\ldots,r-1),\qquad c_1=c_2=1.
\]
Theorem~\ref{thm-pp-main-nilpotent}, applied to the separated
group scheme \(G_{U_i}\), produces an \(A_i\)-group homomorphism
\[
       u_i:\mathbb G_{a,U_i}\longrightarrow G_{U_i},
       \qquad u_i(1)=h_i^{c_r}=g^{Mc_r}|_{U_i}.
\]
This invocation imposes no finite-type, affine or flatness
condition beyond the hypotheses already available. The use of
the single global exponent \(r\) makes the values at one agree
before any further dilation.

\paragraph{A common dilation on all intersections.}
For \(i<j\), the intersection \(U_{ij}=U_i\cap U_j\) is
quasi-compact because \(S\) is quasi-separated. The restrictions
of \(u_i\) and \(u_j\) to \(U_{ij}\) have the same value at one.
Theorem~\ref{thm-pp-main-descent}(i) therefore gives an integer
\(d_{ij}>0\) such that
\[
     u_i|_{U_{ij}}\circ[d_{ij}]
        =u_j|_{U_{ij}}\circ[d_{ij}].
\]
For an empty intersection we may take \(d_{ij}=1\).
Let \(D\) be a positive common multiple of the finitely many
\(d_{ij}\), with \(D=1\) if \(N=1\). Since
\([D]=[d_{ij}]\circ[D/d_{ij}]\), the maps
\[
                       v_i=u_i\circ[D]
\]
agree on every pairwise intersection. They consequently glue,
as morphisms of schemes, to
\[
                       u:\mathbb G_{a,S}\longrightarrow G.
\]
The homomorphism identity can be checked on the open cover
\(\mathbb G_{a,U_i}\times_{U_i}\mathbb G_{a,U_i}\)
of \(\mathbb G_{a,S}\times_S\mathbb G_{a,S}\); on each member
it is the identity for \(v_i\). The identity section is
preserved for the same reason. Thus \(u\) is an \(S\)-group
homomorphism.

For every positive integer \(D\), the group-homomorphism property
gives \(u_i(D)=u_i(1)^D\), by induction from the addition law.
Hence
\[
                  u(1)|_{U_i}
                    =v_i(1)
                    =u_i(D)
                    =g^{Mc_rD}|_{U_i}.
\]
Equality of sections is local, so \(u(1)=g^{Mc_rD}\) on \(S\).
Taking \(m=Mc_rD>0\) proves the corollary.

Equivalently, one can apply
Theorem~\ref{thm-pp-main-descent}(iv) directly to the local
parameters \(u_i\). The pairwise argument above is its complete
gluing mechanism in the present situation; it also identifies
the exact use of quasi-separatedness.
\end{proof}

\begin{remark}
The conclusion asserts existence of a parameter, not finite
order of the section over the base. The already proved example
of \(1+\epsilon\) over
\(\mathbb Q[\epsilon]/(\epsilon^2)\) has infinite order, while
every geometric value is the identity and
\(t\mapsto1+t\epsilon\) is an additive parameter.
The additional bounded-characteristic hypothesis in
Theorem~\ref{thm-pp-main-torsion} is what turns geometric torsion
into actual finite order.
\end{remark}
\space
\section{Extending parameters across an integer localization}
\label{sec:integer-localization-parameters}

The localization map \(A\to A[1/n]\) may have a kernel.
Consequently, clearing the denominators of a map does not by itself
establish its equations over \(A\), its group law, or its desired
value at one. These three requirements can nevertheless be
corrected separately.

Recall that a section \(g\) is fibrewise quasi-unipotent when, at
each geometric point \(\bar s\), some positive power of
\(g_{\bar s}\) is the value at one of a homomorphism from
\(\mathbb G_{a,\bar s}\). In characteristic \(p>0\), such a
value has order dividing \(p\), because the homomorphism sends
\(p=0\) to the identity. Thus the original section has finite
order at that geometric point.

\begin{lemma}
\label{lem:integer-localization-parameters}
\label{lem-pp-localization}
Let \(A\) be a local ring, let \(G\to\operatorname{Spec}A\)
be a separated group scheme of finite presentation, and let
\(g\in G(A)\) be fibrewise quasi-unipotent. Suppose that, for
integers \(m,n>0\), there is a group-scheme homomorphism
\[
       u:\mathbb G_{a,A[1/n]}\longrightarrow G_{A[1/n]},
       \qquad u(1)=g^m|_{A[1/n]}.
\]
Then a positive power of \(g\) admits an additive parameter
over \(A\).
\end{lemma}

\sourcecredit{The complete localization argument is
\cite[Lemma~6.1]{PositivePowers2026}.
The proof below gives all its correction steps, with the
coefficient and equality-ideal calculations made explicit.
The finite-presentation facts used for the affine chart and
equalizers are
\cite[Tags 01TU, 01TR, 01TS, 0818 and 01TV]{StacksPositivePowers2026}.}

\begin{proof}
If \(n\) is a unit of \(A\), the given parameter already works.
If \(n\) is nilpotent, there is an integer \(c>0\) with
\(n^cA=0\). Theorem~\ref{thm-pp-main-torsion} says that \(g\)
has finite order. The constant identity homomorphism is then a
parameter through a positive power of \(g\).
The zero ring, if allowed, has empty spectrum and also has the
unique required parameter. We may assume from now on that the
base is nonempty and that neither preceding case applies.
Write \(B=A[1/n]\).

\paragraph{An affine chart containing the identity section.}
Choose an affine open \(V=\operatorname{Spec}C\subseteq G\)
containing the identity over the closed point of
\(\operatorname{Spec}A\). Its inverse image under the identity
section is an open subset containing the closed point of a local
spectrum, hence the entire spectrum. Thus the whole identity
section factors through \(V\).

Because \(G\) is separated over the affine base, intersections of
affine opens in \(G\) are quasi-compact. In particular
\(V\hookrightarrow G\) is quasi-compact. A quasi-compact open
immersion is of finite presentation, and composition preserves
finite presentation. Therefore \(C\) has a presentation
\[
            C=A[X_1,\ldots,X_s]/(R_1,\ldots,R_\ell)
\]
with finitely many generators and relations. Denote the images
of \(X_i\) by \(c_i\), and write
\(\epsilon_i=e^*(c_i)\in A\) for their identity coordinates.
The existence of this finite presentation is needed below;
finite type alone would not provide finitely many relation errors.

\paragraph{A denominator with prescribed constant term.}
The open subset \(u^{-1}(V_B)\subseteq\operatorname{Spec}B[T]\)
contains the whole zero section. Let \(K\subseteq B[T]\)
be an ideal defining its closed complement. Then
\(K+(T)=B[T]\): the associated closed subset is empty, so the
radical of this sum is the unit ideal, and consequently the sum
itself is the unit ideal. There is therefore an \(f\in K\)
with
\[
                   f(0)=1,\qquad
                   D(f)\subseteq u^{-1}(V_B).
\]
On \(D(f)\), write
\[
                      u^*(c_i)=a_i(T)/f(T)^{k_i},
                      \qquad a_i(T)\in B[T].
\]
Evaluation at zero gives \(a_i(0)=\epsilon_i\) in \(B\).

There are only finitely many coefficients in \(f\) and the
\(a_i\). Choose \(b_0\ge0\) so large that after
\(T\mapsto n^{b_0}T\), every nonconstant coefficient has a lift
to \(A\), and every nonconstant coefficient of the denominator
has a lift divisible by \(n\). For example, a coefficient
written as \(x/n^d\) in degree \(j\ge1\) becomes
\(n^{b_0j-d}x\); choosing \(b_0>d\) for all denominators
has the required property.

Take the constant lifts to be exactly \(1\) for the denominator
and \(\epsilon_i\) for the numerators. We obtain
\(F,A_i\in A[T]\) whose localizations are the substituted
polynomials and which satisfy
\begin{equation}
          F(0)=1,\qquad F\equiv1\pmod{nA[T]},
          \qquad A_i(0)=\epsilon_i.
          \label{eq:integer-localization-normalized-denominator}
\end{equation}
This step has constructed coordinate candidates, not yet a map
to \(V\).

\paragraph{Correcting the finite list of relations.}
Substitute \(A_i/F^{k_i}\) in \(R_j\) and clear a sufficiently
large power of \(F\). The resulting numerator
\(P_j(T)\in A[T]\) has constant term zero, because the tuple
\((\epsilon_i)\) is the actual identity point and satisfies
every relation \(R_j\).

Each \(P_j\) is zero in \(B[T]_F\). A polynomial with constant
term one is a nonzerodivisor in a polynomial ring over any
ring: if \(Q\ne0\), the coefficient of its least nonzero
degree in \(FQ\) is that same nonzero coefficient of \(Q\).
This also applies over \(B\), so \(B[T]\to B[T]_F\) is
injective. It follows that \(P_j\) is already zero in \(B[T]\).
Thus every coefficient of every \(P_j\) is killed by a power
of \(n\). The list is finite, so one \(c_0\ge0\) kills them
all:
\[
                    n^{c_0}P_j=0\qquad(1\le j\le\ell).
\]
As \(P_j(0)=0\), every one of its monomials has positive degree.
Termwise substitution gives
\[
                    P_j(n^{c_0}T)=0\quad\text{in }A[T].
\]
Replace \(F(T)\) and every \(A_i(T)\) by their substituted
polynomials. All relations now hold in \(A[T]_F\), so the
coordinates define an actual morphism \(D(F)\to V\).
The properties in
\eqref{eq:integer-localization-normalized-denominator} remain
true, and after inverting \(n\) this morphism equals
\(u\circ[n^{b_0+c_0}]\) on its domain.

\paragraph{Gluing a morphism on the affine line.}
Since \(F\equiv1\bmod nA[T]\), no prime ideal of \(A[T]\)
contains both \(n\) and \(F\). Hence \(D(F)\) and \(D(n)\)
cover \(\mathbb A^1_A\).
Glue the constructed map on \(D(F)\) with
\(u\circ[n^{b_0+c_0}]\) on \(D(n)=\mathbb A^1_B\).
Their agreement on the overlap gives a morphism
\[
                       \phi:\mathbb A^1_A\longrightarrow G
                       \qquad\text{with}\qquad\phi(0)=e.
\]
The equality at zero holds over \(A\), since the whole zero
section lies in \(D(F)\) and the chosen constant coordinates
were the identity coordinates.

\paragraph{Correcting the group law and commutation.}
Form the two closed equalizers of
\[
 \phi(T+U),\ \phi(T)\phi(U)
 \qquad\text{and}\qquad
 \phi(T)g^m,\ g^m\phi(T)
\]
on \(\mathbb A^2_A\) and \(\mathbb A^1_A\), respectively.
Their ideals \(J_{\mathrm{law}}\subseteq A[T,U]\) and
\(J_{\mathrm{comm}}\subseteq A[T]\) are finitely generated.
Indeed, the diagonal of the separated finite-type morphism
\(G\to\operatorname{Spec}A\) is a closed immersion of finite
presentation, and these equalizers are its base changes.
A closed immersion of finite presentation is defined by an
ideal of finite type.

Both ideals become zero after inverting \(n\). For the group
law this follows from the original homomorphism \(u\).
For commutation, the image of the additive group under \(u\)
commutes with \(u(1)=g^m\), since the additive group is
commutative. Moreover,
\[
                  J_{\mathrm{law}}\subseteq(T,U),
                  \qquad J_{\mathrm{comm}}\subseteq(T),
\]
because the equalizers contain the respective zero sections
scheme-theoretically.

Choose finite polynomial generators of both ideals.
Their coefficients vanish in \(B\), so a common \(n^{c_1}\)
kills them all. Their constant terms are zero. Consequently
the substitutions \((T,U)\mapsto(n^{c_1}T,n^{c_1}U)\) and
\(T\mapsto n^{c_1}T\) kill the respective ideals.
The morphism
\[
                         \psi=\phi\circ[n^{c_1}]
\]
therefore satisfies the group law and centralizes \(g^m\).
It preserves the identity. The group law evaluated at
\((T,-T)\) also shows that it preserves inverses.
Thus it is a group-scheme homomorphism.

\paragraph{Correcting the value at one.}
Put \(b=b_0+c_0+c_1\) and define
\[
                 h=\psi(1),\qquad a=mn^b,\qquad
                 \delta=h^{-1}g^a.
\]
The elements \(h\) and \(g^a\) commute, because \(h\) commutes
with \(g^m\). After inverting \(n\) one has
\(\psi=u\circ[n^b]\), so \(h=g^a\) and \(\delta=e\).

Every geometric value of \(\delta\) has finite order.
On \(D(n)\) it is the identity. At a geometric point in
\(V(n)\), the residue characteristic is a prime \(p\) dividing
the positive integer \(n\). There
\[
                         h^p=\psi(p)=e.
\]
Quasi-unipotence makes \(g\), hence \(g^a\), finite order at
that point. Two commuting finite-order elements have
finite-order product, since a common multiple of their orders
kills the product. This applies to \(h^{-1}g^a\).

Apply Lemma~\ref{lem-pp-torsion-compact} to \(\delta\).
There are \(q>0\) and \(r\ge1\) such that the actual
finitely generated equality ideal
\[
                    I=I(\delta^q,e)\subseteq A
\]
satisfies \(I^r=0\). Because \(\delta=e\) over \(B\), this
ideal satisfies \(I[1/n]=0\).
Finite generation gives a single \(c_2\ge0\) with
\(n^{c_2}I=0\).
The successive-filtration assertion in
Lemma~\ref{lem-pp-identity-kernel}, applied with
\(J=I\) and \(N=n^{c_2}\), now yields
\[
                     \delta^{\,q n^{c_2(r-1)}}=e.
\]
This use of the lemma requires annihilation of \(I\), not of
the whole ring \(A\).
Let \(d=q n^{c_2(r-1)}>0\). Commutation gives
\[
                         g^{ad}=h^d=\psi(d).
\]
The homomorphism \(\psi\circ[d]\) is therefore an additive
parameter through the positive power \(g^{ad}\), as required.
\end{proof}

\begin{remark}[Constant torsion errors]
\label{rem-pp-constant-errors}
\label{rem:integer-localization-constant-errors}
Let \(P\in A[T_1,\ldots,T_s]\) satisfy \(P(0)=0\), and
suppose that every coefficient of \(P\) is killed by \(n^c\).
Then
\[
                     P(n^cT_1,\ldots,n^cT_s)=0.
\]
Indeed, a monomial with multi-index \(\alpha\ne0\) acquires
the factor \(n^{c|\alpha|}\), which is divisible by \(n^c\).
By contrast, a nonzero constant polynomial is unchanged by
every such substitution, even if it is \(n\)-torsion.
For instance, over \(A=\mathbb Z/4\mathbb Z\), the nonzero
constant \(2\) is killed by \(2\), but substitution
\(T\mapsto2^cT\) never makes that constant zero.
Thus agreement after localization cannot replace exact
identity coordinates or the final correction of the value.
\end{remark}

\sourcecredit{This is the complete constant-error observation in
\cite[Remark~6.2]{PositivePowers2026}.
The monomial calculation and the explicit constant example
verify both its positive and adverse assertions without a
numerical program.}
\space
\section{Additive parameters over Artinian rings}
\label{sec:artinian-parameters}

Restriction of scalars changes the Artinian lifting problem into
a problem about algebraic groups over a field. The reduction map
need not be onto. Its actual image and its actual kernel suffice,
provided affineness is proved before an affine unipotent theorem
is applied.

\begin{lemma}
\label{lem:artinian-restriction}
\label{lem-pp-artinian-restriction}
Let \(k\) be a field of characteristic zero, let \(B\) be a
finite-dimensional local \(k\)-algebra whose residue field is
\(k\), and let \(G\to\operatorname{Spec}B\) be a separated group
scheme of finite presentation. The functor
\[
 R(T)=G(T\times_k\operatorname{Spec}B)
\]
on \(k\)-schemes is represented by a separated group scheme of
finite type over \(k\). The kernel of the reduction homomorphism
\[
                   R\longrightarrow G_k
\]
is affine and unipotent.

\end{lemma}

\sourcecredit{This is the complete restriction lemma in \cite[Lemma~4.1]{PositivePowers2026}.
The proof gives its affine-chart construction, square-zero
filtration, actual-image step and descent of affineness.
The classical group interfaces are Cartier's theorem
\cite[Tag 047N]{StacksPositivePowers2026} and Milne's
homomorphism theorem and unipotent closure results
\cite[Propositions 1.68, 1.70, Theorem 1.72,
Section 6.45 and Corollaries 14.6--14.7]{MilneAlgebraicGroups2022}.
Affineness descends by \cite[Tag 02L5]{StacksPositivePowers2026}.}

\begin{proof}
\par\smallskip\noindent\textbf{Representing the chart functors.}\enspace
Fix a \(k\)-basis \(b_1,\ldots,b_d\) of \(B\). The base is
Noetherian, and \(G\) is of finite presentation, so \(G\) has a
finite affine open cover. Every member \(V=\operatorname{Spec}A\)
of this cover has a finite presentation
\[
               A=B[x_1,\ldots,x_n]/(f_1,\ldots,f_s).
\]
For a \(k\)-algebra \(C\), a \(B\)-algebra homomorphism
\(A\to B\otimes_k C\) sends \(x_j\) to a unique expression
\[
                         \sum_{\alpha=1}^d b_\alpha c_{j\alpha}.
\]
Substitute these expressions into each \(f_\ell\), use the
multiplication table of \(B\), and equate all \(d\) coefficients
to zero. The resulting finite list of polynomial equations
over \(k\) defines an affine scheme \(R_V\) of finite type.
The construction is natural in \(C\), and hence represents the
restriction functor of \(V\).

Let \(J\) be the maximal ideal of \(B\). It is nilpotent, and
\((B/J)\otimes_k C=C\). For every \(k\)-scheme \(T\), the
morphism
\[
                    \pi:T_B\longrightarrow T
\]
is finite and universally a homeomorphism: the closed immersion
\(T\hookrightarrow T_B\) defined by \(J\) is a nilpotent
thickening and is a section of \(\pi\).
Given \(f:T_B\to G\), the largest open subset of \(T\) over
which \(f\) factors through \(V\) is
\[
             U_V=T\setminus\pi\bigl(f^{-1}(G\setminus V)\bigr).
\]
The image being removed is closed because \(\pi\) is finite.
This open condition commutes with base change: a fiber of
\(\pi\) meets the displayed closed subset precisely when its
unique support point does.
For every point of \(T\), the support of its fiber in \(T_B\)
maps into some affine chart of \(G\). The opens \(U_V\)
therefore cover \(T\).

It follows that the represented chart functors \(R_V\) are
open subfunctors covering the restriction functor of \(G\).
Their overlaps represent the corresponding intersections of
the open subfunctors and glue to a scheme \(R\).
There are only finitely many charts, so \(R\) is of finite type.
The group law, inverse and identity on \(G\) induce the group
operations on \(R\), since restriction of scalars preserves
products on these represented functors.
The general representability theorem
\cite[Tag 05Y8, Proposition 97.11.5]{StacksPositivePowers2026}
also gives an algebraic space, since \(B\) is finite free over
\(k\). The explicit open charts above prove the scheme
assertion needed here.

\par\smallskip\noindent\textbf{Separation.}\enspace
For two maps \(f_1,f_2:T_B\to G\), their equalizer is closed
in \(T_B\), since \(G\) is separated over \(B\).
Work over an affine open \(T=\operatorname{Spec}C\), and write
the elements of its defining ideal in \(B\otimes_k C\) in the
fixed basis \(b_\alpha\). The ideal of \(C\) generated by all
their coefficients defines the closed subscheme on which
the two maps agree. After any base change the same coefficient
condition expresses equality. Thus the restriction of the
diagonal is a closed immersion, and \(R\) is separated.

\par\smallskip\noindent\textbf{The square-zero kernels.}\enspace
Choose \(r\geq1\) with \(J^r=0\), and set
\[
 B_i=B/J^{i+1},\qquad
 R_i=\operatorname{Res}_{B_i/k}(G_{B_i})
       \quad(0\leq i<r).
\]
The construction above applies to every \(R_i\).
In particular \(R_0=G_k\) and \(R_{r-1}=R\).
Put
\[
 D=e^*\Omega_{G_k/k},\qquad W_i=J^i/J^{i+1}
                   \quad(1\leq i<r).
\]
Both are finite-dimensional \(k\)-vector spaces. We claim that
\begin{equation}
\label{eq:artinian-vector-kernel}
\csname ltx@label\endcsname{eq-pp-vector-kernel}
       \ker(R_i\longrightarrow R_{i-1})
            \simeq\bigl(\operatorname{Hom}_k(D,W_i)\bigr)_a .
\end{equation}

Here is the functorial calculation, including nonreduced test
algebras. Let \(C\) be any \(k\)-algebra. A point of the kernel
is a lift of the identity across the square-zero ideal
\[
                   M_i=W_i\otimes_k C
                      \subset B_i\otimes_k C.
\]
There is already an identity lift. In an affine neighborhood
of the identity, subtract its algebra homomorphism from the
one defined by the point. The difference takes values in
\(M_i\), and multiplicativity says exactly
\[
              d(ab)=e(a)d(b)+e(b)d(a),
\]
because \(M_i^2=0\). Conversely, adding such a relative
derivation to the identity gives an algebra homomorphism.
The radical \(J\) annihilates \(W_i\). Consequently the
cotangent module in this calculation reduces to \(D\), and
the differences are precisely
\[
 \operatorname{Hom}_C(D\otimes_k C,W_i\otimes_k C)
       =\operatorname{Hom}_k(D,W_i)\otimes_k C.
\]
The affine neighborhood suffices because a map reducing to
the identity has its underlying topological image in that
neighborhood. Applying the group multiplication to two
identity lifts adds their derivations; the cross terms vanish
in the square-zero ideal. This proves the displayed
isomorphism as a group functor, and therefore as a group
scheme. It is also the square-zero case of the identity-kernel
calculation in Lemma~\ref{lem-pp-identity-kernel}.
No assertion that arbitrary points lift across the
thickening has entered the calculation.

\par\smallskip\noindent\textbf{The actual image filtration.}\enspace
Define
\[
 K_i=\ker(R\longrightarrow R_{i-1})
                       \quad(1\leq i\leq r).
\]
In this notation \(K_r=1\). If \(r=1\), this already proves
the kernel assertion. Otherwise, for \(1\leq i<r\), reduction
to \(R_i\) gives a homomorphism
\[
 K_i\longrightarrow
       \bigl(\operatorname{Hom}_k(D,W_i)\bigr)_a
\]
whose kernel is \(K_{i+1}\). Let \(H_i\) be its algebraic
image.
All the groups in question are of finite type over the
characteristic-zero field \(k\), and hence smooth by
Cartier's theorem. Milne's homomorphism theorem applies to
smooth algebraic groups without an affineness hypothesis:
the image \(H_i\) is a closed subgroup, and
\[
                         K_i\longrightarrow H_i
\]
is faithfully flat. The target \(H_i\) is a closed subgroup
of a vector group, so it is affine and unipotent.

We now proceed from \(K_r\) down to \(K_1\). Suppose that
\(K_{i+1}\) is affine and unipotent. The group identity gives
an isomorphism
\[
 K_{i+1}\times K_i
       \ \xrightarrow{\ \sim\ }\ K_i\times_{H_i}K_i,
       \qquad (a,x)\longmapsto(ax,x),
\]
whose inverse sends \((y,x)\) to \((yx^{-1},x)\).
The morphism \(K_i\to H_i\) is of finite type and faithfully
flat, hence is an fpqc cover. After base change by this
cover it becomes the projection
\(K_{i+1}\times K_i\to K_i\), which is affine.
Affineness descends for the fpqc topology. Thus
\(K_i\to H_i\) is affine, and \(K_i\) is affine because
\(H_i\) is affine.

Only now apply the extension theorem for affine unipotent
groups to
\[
                     1\longrightarrow K_{i+1}
                      \longrightarrow K_i
                      \longrightarrow H_i
                      \longrightarrow1.
\]
It makes \(K_i\) unipotent. This proves by induction that
\(K_1=\ker(R\to G_k)\) is affine and unipotent.
The argument used the actual \(H_i\), and nowhere required
\(R_i\to R_{i-1}\) or \(R\to G_k\) to be surjective.
\end{proof}

\begin{proposition}
\label{prop:artinian-parameter-lifting}
\label{prop-pp-artinian}
Let \(B\) be an Artinian local \(\mathbb Q\)-algebra, let
\(G\to\operatorname{Spec}B\) be separated and of finite
presentation, and let \(g\in G(B)\).
If the image of \(g\) has an additive parameter over an
algebraic closure of the residue field, then there is a
\(B\)-group homomorphism
\[
                 u:\mathbb G_{a,B}\longrightarrow G,
                 \qquad u(1)=g.
\]
The value at one is \(g\) itself, with no further positive power.
\end{proposition}

\sourcecredit{This is the complete Artinian lifting proposition in
\cite[Proposition~4.2]{PositivePowers2026}.
Cohen's coefficient-field theorem is used in the form
\cite[Tag 032A]{StacksPositivePowers2026}.
The exact field descent is Corollary~\ref{cor-pp-field}.
After the affine reduction below, the exponential is the
classical one of \cite[Proposition 14.32 and formula (93),
pp.~288--289]{MilneAlgebraicGroups2022}.}

\begin{proof}
\par\smallskip\noindent\textbf{A coefficient field and the actual cyclic image.}\enspace
Let \(\mathfrak m\) be the maximal ideal of \(B\).
The ring is Noetherian, \(\mathfrak m\) is nilpotent, and
\(B\) is complete for its \(\mathfrak m\)-adic topology.
Cohen's theorem in equicharacteristic zero therefore supplies
a subfield \(k\subseteq B\) mapping isomorphically to
\(B/\mathfrak m\).
Every quotient \(\mathfrak m^i/\mathfrak m^{i+1}\) is
finite-dimensional over \(k\); the finite filtration by powers
of \(\mathfrak m\) shows that \(B\) is a finite-dimensional
local \(k\)-algebra.

Write \(g_k\in G_k(k)\) for the residue of \(g\).
By Corollary~\ref{cor-pp-field}, the parameter in the
hypothesis descends to a \(k\)-group homomorphism
\[
                    v:\mathbb G_{a,k}\longrightarrow G_k,
                    \qquad v(1)=g_k.
\]
Let \(H\) be its algebraic image.
The homomorphism theorem gives a faithfully flat map
\(\mathbb G_{a,k}\to H\) followed by a closed immersion
\(H\hookrightarrow G_k\).
A closed subgroup of \(\mathbb G_{a,k}\) in characteristic
zero is either trivial or the whole group. To see this
directly, the subgroup is smooth by Cartier's theorem.
A proper subgroup has dimension zero, so after algebraic
closure it is a finite reduced subgroup of the additive
group of a characteristic-zero field. That additive group
has no nonzero element of finite order. The subgroup is
therefore trivial, and faithful field descent gives the
same assertion over \(k\).
It follows that \(H\) is either \(1\) or
\(\mathbb G_{a,k}\): in the latter case the faithfully
flat map has trivial kernel, hence is an isomorphism.
In either case \(H\) is affine and unipotent.

The integer points are Zariski dense in \(\mathbb A^1_k\),
since a nonzero polynomial over the characteristic-zero
field \(k\) has only finitely many roots. Their images
under \(v\) are the integral powers of \(g_k\).
Thus \(H\) is the smallest closed subgroup of \(G_k\)
containing \(g_k\). More explicitly, if a closed subgroup
\(I\subseteq G_k\) contains \(g_k\), then
\(v^{-1}(I)\) contains every integer point, hence is all
of \(\mathbb G_{a,k}\). The factorization through \(I\)
and faithful flatness onto \(H\) give \(H\subseteq I\)
as closed subgroup schemes.

\par\smallskip\noindent\textbf{An affine unipotent group containing the section.}\enspace
Apply Lemma~\ref{lem:artinian-restriction}, and set
\[
 R=\operatorname{Res}_{B/k}(G),\qquad
 K=\ker(R\longrightarrow G_k).
\]
The element \(g\) is a \(k\)-point of \(R\).
Let \(I\subseteq G_k\) be the actual image of \(R\to G_k\).
Its image contains \(g_k\), so the preceding argument
gives \(H\subseteq I\).
Consequently
\[
                    U=R\times_{G_k}H
\]
maps faithfully flatly onto \(H\): it is the base change
of the faithfully flat map \(R\to I\).
Its kernel is \(K\), and \(g\) is a \(k\)-point of \(U\).

The group \(K\) is affine and unipotent.
As in the preceding proof,
\[
                         U\times_H U\simeq K\times U.
\]
Thus \(U\to H\) becomes affine after an fpqc base change
and is itself affine. Since \(H\) is affine, so is \(U\).
The exact sequence \(1\to K\to U\to H\to1\) is now
an exact sequence of affine algebraic groups.
The unipotent extension theorem makes \(U\) unipotent.
This ordering of the steps verifies the affine hypotheses
of the cited theory.

\par\smallskip\noindent\textbf{The parameter and adjunction.}\enspace
For the affine unipotent group \(U\) over \(k\), the
exponential
\[
                  \exp:\operatorname{Lie}(U)_a
                              \longrightarrow U
\]
is an isomorphism of schemes. Put \(X=\log(g)\).
The map
\[
                         t\longmapsto\exp(tX)
\]
is a \(k\)-morphism with value \(g\) at \(1\).
For every \(k\)-algebra \(C\) and \(s,t\in C\), the
elements \(sX,tX\in\operatorname{Lie}(U)\otimes_k C\)
commute. The commuting exponential identity therefore gives
\[
                  \exp((s+t)X)=\exp(sX)\exp(tX).
\]
The identity holds for every test algebra and the value at
zero is the identity, so this is a group homomorphism
\(\mathbb G_{a,k}\to U\), hence into \(R\).

Restriction-of-scalars adjunction gives
\[
 \operatorname{Hom}_k(\mathbb G_{a,k},R)
       =\operatorname{Hom}_B(\mathbb G_{a,B},G).
\]
Its naturality with respect to multiplication and identity
preserves the group-homomorphism condition.
The parameter obtained over \(B\) has value \(g\) at \(1\),
as required.
\end{proof}

\begin{example}
\label{ex:artinian-nonflat-reduction}
\label{ex-pp-nonflat}
Let \(k\) have characteristic zero, put
\(B=k[\epsilon]/(\epsilon^2)\), and give
\[
                    G=\operatorname{Spec}B[x]/(\epsilon x)
\]
the additive group law. Its restriction of scalars is
\(\mathbb G_{a,k}\), but the reduction homomorphism to
\(G_k=\mathbb G_{a,k}\) is zero. Nevertheless each section
\(\epsilon b\), for \(b\in k\), has the additive parameter
\[
                            t\longmapsto\epsilon  bt.
\]
\end{example}

\sourcecredit{The complete non-flat example in
\cite[Example~4.3]{PositivePowers2026}.
}

\begin{proof}
For every \(k\)-algebra \(C\), write an element of
\(B\otimes_k C=C\oplus\epsilon C\) as \(a+\epsilon b\).
The relation \(\epsilon(a+\epsilon b)=0\) says \(a=0\),
since \(1,\epsilon\) are a \(C\)-basis. Thus the \(C\)-points
of the restriction functor are naturally the elements
\(\epsilon b\), with their additive group law. This is
exactly the functor represented by \(\mathbb G_{a,k}\).
Reduction sends all these elements to zero.
The polynomial \(\epsilon b t\) satisfies the defining
relation, is additive in \(t\), and has the asserted
value at one.

The target is indeed non-flat over \(B\). In its coordinate
ring \(A=B[x]/(\epsilon x)\), the element \(x\) is killed
by \(\epsilon\), but \(x\notin\epsilon A\), as is seen after
reduction modulo \(\epsilon\).
For a flat \(B\)-module \(M\), tensoring
\(0\to(\epsilon)\to B\to k\to0\) with \(M\) gives
\(\ker(\epsilon:M\to M)=\epsilon M\).
The element \(x\) contradicts this necessary condition
when \(M=A\).
This example verifies concretely why the actual image,
rather than surjectivity of reduction, is used above.
\end{proof}
\space
\section{Existence of additive parameters after a positive power}
\label{sec:positive-power-existence}

An additive parameter through a section \(h\in G(S)\) is an
\(S\)-group homomorphism \(\mathbf G_{a,S}\to G\) taking \(1\)
to \(h\).  The constant identity homomorphism is permitted.
A section \(g\) is fibrewise quasi-unipotent if, at every geometric
point \(\bar s\), a positive power of \(g_{\bar s}\) has an
additive parameter.

\begin{theorem}\label{thm:positive-power-existence}
\label{thm-pp-main-existence}
Let \(G\to S\) be a separated group scheme of finite presentation,
and let \(g\in G(S)\) be fibrewise quasi-unipotent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(S\) is quasi-compact and quasi-separated, there are
an integer \(m>0\) and an \(S\)-group homomorphism
\(u:\mathbf G_{a,S}\to G\) with \(u(1)=g^m\).
\item If \(S\) is a quasi-compact \(\mathbf Q\)-scheme, the same
conclusion holds without quasi-separatedness of \(S\).
\end{enumerate}
No flatness, smoothness, affineness, connectedness, or commutativity
of \(G\) is assumed.
\end{theorem}

\sourcecredit{The target statement is \cite[Theorem~A]{PositivePowers2026}.
The first proof derives both base cases from the earlier
foundations and the general references named in the proof.
The second proof gives the complete rational-denominator and
saturated-filtration method of that paper, together with its
Artinian and integer-localization inputs printed in
Sections~\ref{sec:artinian-parameters} and
\ref{sec:integer-localization-parameters}.}

\begin{proof}
\textbf{Foundations and the order of the argument.}
We use the already proved nilpotent-identity theorem
\ref{thm:universal-nilpotent-exponent}, the four-part descent theorem
\ref{thm:positive-powers-descent}, and the bounded-characteristic
theorem \ref{thm:bounded-characteristic-torsion}.
In particular, rational additive parameters with the same value at
\(1\) are literally equal over every \(\mathbf Q\)-algebra,
including a nonreduced one.

The general algebraic-geometric inputs used below are the following
precise results of the Stacks Project: finite-presentation objects,
maps and equalities descend along affine inverse limits
(Tags 01ZM and 01ZC); separatedness descends after increasing the
index (Tag 01ZQ); images under quasi-compact, locally finitely
presented morphisms are locally constructible (Tag 054K);
generic flatness over an integral base (Tag 052A);
flatness of Noetherian completion and faithful flatness when the
completion ideal lies in the Jacobson radical, together with the
completion and quotient identities (Tags 00MB, 00MC, 031C and 05GH);
and fpqc descent of affineness (Tag 02L5)
\cite[Tags 01ZM, 01ZC, 01ZQ, 054K, 052A, 00MB, 00MC, 031C, 05GH and 02L5]{StacksPositivePowers2026}.

The finite residue-field statement for closed points of a nonempty
finite-type affine scheme over a field is the Nullstellensatz
\cite[Tag 00FV, Theorem 10.34.1\textup{(1)}]{StacksPositivePowers2026}.
These are used with their stated hypotheses, not as assertions that
the original group is flat or affine.
The morphism-sheaf theorem for the fpqc topology is already an
explicit foundation of Theorem~\ref{thm:positive-powers-descent}.

We first prove existence over local Artinian rational rings.
We then prove a rational extension argument using those Artinian
parameters, completion, and integer interpolation.  A primary
decomposition handles embedded associated primes.  We next pass
from the rational locus to a Noetherian model over \(\mathbf Z\), and finally
remove the Noetherian hypothesis and glue on the stated base.

\medskip
\noindent\textbf{1. Coefficient fields in the Artinian rational case.}
Let \(A\) be a local Artinian \(\mathbf Q\)-algebra, with maximal
ideal \(\mathfrak m\) and residue field \(k\).
There is a field embedding \(k\hookrightarrow A\) splitting the
residue map.  Here is a direct argument in this particular setting.
Choose a transcendence basis of \(k/\mathbf Q\) and lift its elements
to \(A\).  Every nonzero polynomial in these lifts has nonzero
residue and is therefore a unit.  This gives a copy of the
corresponding rational function field \(F\) inside \(A\).
The extension \(k/F\) is algebraic and separable.

Suppose an intermediate field \(L\subseteq k\) has already been
lifted, and let \(\alpha\in k\) be algebraic over \(L\), with
separable minimal polynomial \(P\).
Lift \(\alpha\) to \(b\in A\).
Then \(P(b)\in\mathfrak m\) and \(P'(b)\) is a unit.
Newton replacement
\[
                  b\longmapsto b-P(b)P'(b)^{-1}
\]
squares the ideal containing the error.  Since \(\mathfrak m\) is
nilpotent, finitely many replacements give a root with residue
\(\alpha\).  This extends the embedding to \(L(\alpha)\).
Zorn's lemma now gives a lift of all of \(k\).
The finite filtration by powers of \(\mathfrak m\) shows that
\(A\) is finite-dimensional over this coefficient field.

\medskip
\noindent\textbf{2. An explicit restriction of scalars.}
Let \(G/A\) be separated and of finite presentation.
Write
\[
                    H=\operatorname{Res}_{A/k}G.
\]
In this situation \(H\) is a separated group scheme of finite type
over \(k\), even though \(G/A\) need not be flat or affine.
We recall the construction to specify this point.
For an affine chart
\[
          V=\operatorname{Spec}
             A[X_1,\ldots,X_r]/(F_1,\ldots,F_s)
\]
and a fixed \(k\)-basis of \(A\), expand each \(X_i\) in that basis.
Expanding the \(F_j\) gives finitely many polynomial equations over
\(k\), representing \(\operatorname{Res}_{A/k}V\).

For every \(k\)-scheme \(T\), the canonical closed immersion
\(T\hookrightarrow\operatorname{Spec}A\times_kT\) is defined by
the nilpotent ideal \(\mathfrak m\mathcal O_{\operatorname{Spec}A\times_kT}\).
The finite projection \(\operatorname{Spec}A\times_kT\to T\)
is therefore a homeomorphism on underlying spaces.
Consequently a map from it to \(G\) lands locally on \(T\) in one
of the affine charts of \(G\).
The condition that it land in a prescribed open chart is open:
its complement is the image of the inverse image of the closed
complement, under the finite projection to \(T\).
Thus the affine restrictions of scalars glue along open subfunctors.
A finite affine cover of \(G\) gives a finite cover of \(H\) by
affine schemes of finite type.  The diagonal is closed, since its
pullback on affine charts is obtained by restricting scalars the
closed diagonal of \(G\); in coordinates its equations are again
the finitely many coefficient equations.
The group operations are obtained functorially from those of \(G\).
These observations prove all the asserted representability and
finiteness properties.

Reduction gives \(r:H\to G_k\).  Its kernel \(U\) is affine.
Indeed, choose an affine neighbourhood \(V\) of the identity in
\(G\).  A map reducing to the identity has its entire underlying
image in \(V\), by the nilpotent-thickening observation.
Thus \(U\) is the closed identity fibre of \(r\) inside the affine
scheme \(\operatorname{Res}_{A/k}V\).

\medskip
\noindent\textbf{3. A field-group argument with an affine kernel.}
Suppose now that \(h\in G(A)\) has an additive parameter
\[
             a:\mathbf G_{a,k}\longrightarrow G_k,
             \qquad a(1)=\bar h
\]
after reduction.  Regard \(h\) as an element of \(H(k)\), and form
\[
        K=H\times_{G_k,a}\mathbf G_{a,k},
        \qquad \pi:K\longrightarrow\mathbf G_{a,k}.
\]
This is a separated group scheme of finite type over \(k\).
It has the point \(z=(h,1)\), and its kernel under \(\pi\) is \(U\).

The morphism \(\pi\) is faithfully flat and quasi-compact.
To see surjectivity, pass to an algebraic closure of \(k\).
Its constructible image contains all integers, since
\(\pi(z^n)=n\).  It is therefore dense in the affine line and
contains a nonempty open subset.
The image on algebraically closed points is a subgroup.
Any two nonempty opens in the affine line intersect, so the
difference of that open with itself is the whole affine line.
Thus every closed point, as well as the generic point, is in the
image.  This proves surjectivity.
Generic flatness gives a nonempty open in the target over which
\(\pi\) is flat.  Translation by points of \(K\) transports this
open to a cover of the target after the same algebraic closure:
for every target point a lift exists.  Therefore \(\pi\) is flat
everywhere; flatness descends through the field extension.
Finite type supplies quasi-compactness.

The canonical isomorphism
\[
           K\times_k U \ \simeq\
                 K\times_{\mathbf G_a}K
\]
sends \((x,u)\) to \((x,xu)\), with inverse
\((x,y)\mapsto(x,x^{-1}y)\).
The pullback of \(\pi\) by itself is consequently affine.
Fpqc descent of affineness makes \(\pi\) affine.
Since \(\mathbf G_{a,k}\) is affine, \(K\) is affine.

We will need a faithful finite-dimensional representation of \(K\).
For completeness, an affine group of finite type over a field has
one for the following elementary coalgebra reason.
For a coefficient algebra \(B\), write
\(\Delta(b)=\sum_i c_i\otimes d_i\) with the \(d_i\) linearly
independent.  Coassociativity, followed by coefficient functionals
on the last tensor factor, shows that the span of the \(c_i\)
is a finite-dimensional subcomodule; the counit identity puts
\(b\) in that span.
Apply this to a finite algebra-generating list of \(B\), and include
\(1\).  The sum of the resulting subcomodules is a finite-dimensional
comodule \(W\).
Its matrix coefficients generate \(B\): apply the counit to the
first factor of the coaction of each algebra generator.
The antipode gives the inverse matrix, so the associated map
\[
                          K\longrightarrow\operatorname{GL}(W)
\]
is a closed immersion.

\medskip
\noindent\textbf{4. The lift \(z\) is unipotent.}
Work temporarily over an algebraic closure.
Write the ordinary commuting matrix decomposition of \(z\) as
\[
                         z=s\,v,
\]
where \(s\) is semisimple and \(v\) is unipotent.
Put \(L=\log(v)\), a finite nilpotent matrix polynomial, and let
\(D\) be the reduced closure of the cyclic subgroup generated by
\(s\) in a diagonal torus.
It commutes with \(L\).

We justify directly the density needed for this decomposition inside
the closed group \(K\).
The restrictions of distinct torus characters to \(D\) are linearly
independent, and two of them have different values at \(s\).
Indeed a Laurent polynomial evaluated at \(s^n\) is a finite sum
\(\sum_\lambda c_\lambda\lambda^n\); the Vandermonde matrix for the
distinct nonzero \(\lambda\)'s shows that its only relations are
the sums of coefficients within groups having the same value.
This describes the coordinate algebra of \(D\) and gives the
asserted character basis.

The set
\[
                         \{(s^n,n):n\geq0\}
\]
is dense in \(D\times\mathbf A^1\).
In fact a regular function vanishing there yields
\(\sum_\lambda \lambda^n P_\lambda(n)=0\), with finitely many
distinct \(\lambda\)'s and ordinary polynomials \(P_\lambda\).
For the shift operator \(E\) on sequences, \(E-\lambda\)
lowers the polynomial degree of \(\lambda^nP(n)\);
whereas \(E-\mu\), for \(\mu\ne\lambda\), preserves its degree
and multiplies its leading coefficient by \(\lambda-\mu\).
Applying
\[
           \prod_{\mu\ne\lambda}(E-\mu)^{1+\deg P_\mu}
\]
isolates a nonzero polynomial times \(\lambda^n\) if
\(P_\lambda\ne0\).  Such a sequence cannot vanish at all
nonnegative integers in characteristic zero.
Thus all \(P_\lambda\) vanish, which proves the density.

The group morphism
\[
       D\times\mathbf G_a\longrightarrow\operatorname{GL}(W),
       \qquad(d,t)\longmapsto d\exp(tL)
\]
takes \((s^n,n)\) to \(z^n\).  Closedness of \(K\) and the
proved density show that it factors through \(K\).
Every homomorphism \(D\to\mathbf G_a\) is zero: in the character
basis its coordinate function must be primitive, and the equations
\(\Delta(\chi)=\chi\otimes\chi\) leave no nonzero primitive
linear combination, including the constant character.
Consequently \(\pi(s)=0\), so \(s\in U\).

Every geometric point of \(U\) has an additive parameter in \(U\).
Its corresponding point of \(G(A\otimes_k\bar k)\) is the identity
modulo the nilpotent ideal
\(\mathfrak m(A\otimes_k\bar k)\).
The rational clause of
Theorem~\ref{thm:universal-nilpotent-exponent} gives a parameter
through this point.  By adjunction it gives a parameter in \(H\);
its reduction is the constant parameter, by rational uniqueness,
so it lies in \(U\).

A polynomial representation \(M(t)\) of \(\mathbf G_a\) in
\(\operatorname{GL}(W)\) has unipotent value at \(1\).
Differentiate \(M(t+u)=M(t)M(u)\) in \(u\) at zero.
If \(D_0=M'(0)\), then \(M'(t)=M(t)D_0\), and coefficient
comparison gives \(M(t)=\sum_j t^jD_0^j/j!\).
Polynomial finiteness makes \(D_0\) nilpotent.
Apply this to the parameter through \(s\).
The matrix \(s\) is both semisimple and unipotent, hence is the
identity.  Thus \(z\) is unipotent.

Over \(k\) itself, the polynomial map
\[
                         t\longmapsto\exp(t\log z)
\]
is a group homomorphism and takes every nonnegative integer \(n\)
to \(z^n\).  Its image lies in \(K\): each defining equation of
the closed immersion \(K\hookrightarrow\operatorname{GL}(W)\)
pulls back to a polynomial which vanishes at all those integers.
Polynomial interpolation in characteristic zero makes it zero.
Projection to \(H\) and restriction-of-scalars adjunction give
an \(A\)-group homomorphism
\[
                     \mathbf G_{a,A}\longrightarrow G
                     \quad\hbox{taking }1\hbox{ to }h.
\]
We have proved the following precise Artinian fact:
if the residue of \(h\) already has a parameter, \(h\) itself has
one.  For a geometrically quasi-unipotent residue, first use
Corollary~\ref{cor:additive-parameter-field-descent} to choose a residue-field
parameter through a positive power, and apply this fact to that
power.  Equivalently, the rational field descent follows directly
from the rational uniqueness and fpqc morphism descent proved above.

\medskip
\noindent\textbf{5. A completed rational interpolation lemma.}
Let \(C\) be a complete Noetherian local \(\mathbf Q\)-algebra,
with maximal ideal \(\mathfrak m\).
Let \(H(T)\in C[T]\) have nonzero reduction in
\((C/\mathfrak m)[T]\), and put
\[
     D_0=C[T,1/H],\qquad
     \widehat D_0=\varprojlim_r(C/\mathfrak m^r)[T,1/H].
\]
Suppose \(F\in\widehat D_0\) evaluates to zero in \(C\) at
every integer \(n\) for which \(H(n)\) is a unit.
Then \(F=0\).
There are only finitely many excluded integers, since the residue
field has characteristic zero.
Modulo \(\mathfrak m^r\), write \(F=P(T)/H(T)^b\).
Every allowed evaluation annihilates \(P(n)\).
Choose \(1+\deg P\) distinct allowed integers.
Their Vandermonde determinant is a nonzero rational unit, so
every coefficient of \(P\) is zero in \(C/\mathfrak m^r\).
This holds for every \(r\), which proves the assertion.
This argument concerns the actual completed localization, and does
not attempt to evaluate an arbitrary formal power series at \(1\).

\medskip
\noindent\textbf{6. Extending a rational parameter near zero.}
Let \(R\) be a Noetherian local \(\mathbf Q\)-algebra.
Let \(f\in R\) be a non-zero-divisor, \(G/R\) separated and
of finite presentation, and \(h\in G(R)\).
Assume there is a parameter through \(h\) over \(R[1/f]\)
and that the residue of \(h\) has a parameter over the residue
field of \(R\).
We prove that \(h\) has a parameter over \(R\).

First pass to the maximal-ideal completion \(C=\widehat R\).
The map \(R\to C\) is faithfully flat, and \(f\) remains a
non-zero-divisor.  Write \(\mathfrak m\) for the maximal ideal of
\(C\).  The Artinian fact gives parameters \(a_r\) through \(h\)
over \(C/\mathfrak m^r\), for every \(r\geq1\).
Rational uniqueness makes them compatible.
Let \(a_f\) denote the given parameter after base change to
\(C[1/f]\).

Choose an affine open \(V=\operatorname{Spec}B\) of \(G_C\)
containing the identity at the closed point.
Its inverse image under the identity section is an open of the
local base containing the closed point, hence is the whole base.
Choose \(H\in C[T]\), with \(H(0)=1\), such that
\[
                D(\bar H)\subseteq a_1^{-1}(V_{C/\mathfrak m}).
\]
This is possible by the principal-open basis at \(T=0\), followed
by scaling the nonzero constant coefficient.
Every \(a_r\) maps \(D(H)\) into \(V\), since its source is a
nilpotent thickening of its closed fibre.
They give compatible maps
\[
             B\longrightarrow(C/\mathfrak m^r)[T,1/H]
\]
and therefore an algebra map
\(\phi:B\to\widehat D_0\), with \(D_0=C[T,1/H]\).

The open \(a_f^{-1}(V_{C[1/f]})\) contains the whole zero section.
It therefore contains \(D(q)\) for some
\(q\in C[1/f][T]\) with \(q(0)=1\).
To justify the assertion without an affine-image assumption, choose
finitely many principal opens in that inverse image covering the
zero section.  The constant coefficients of their defining
polynomials generate the unit ideal of \(C[1/f]\).
A linear combination with constant coefficient \(1\) has a
principal open contained in their union.

Clear coefficient denominators and write
\[
                    Q=f^bq\in C[T],\qquad Q(0)=f^b.
\]
For each member \(x_j\) of a finite algebra-generating list of
\(B\), there are \(P_j\in C[T]\) and integers \(e_j,d_j\geq0\)
such that, on \(D(q)\),
\[
            a_f^*(x_j)=
              \frac{P_j(T)}{f^{e_j}Q(T)^{d_j}}.
\]
The polynomial \(q\) is a non-zero-divisor because its constant
coefficient is \(1\); the same assertion for \(Q\) follows from
the regularity of \(f\), by considering the first nonzero
coefficient of a putative annihilating polynomial.
Hence \(D(q)\) is schematically dense, also in every open
subset of the affine line.
It follows that the cleared coordinate identity holds throughout
\(a_f^{-1}(V)\), not only on \(D(q)\).

For an integer \(n\) with \(H(n)\in C^\times\), the section
\(h^n\) lies in \(V\): its closed-point value does, and \(C\)
is local.  Thus the cleared identity, evaluated at \(n\), gives
\[
            f^{e_j}Q(n)^{d_j}\,x_j(h^n)=P_j(n)
                           \quad\hbox{in }C.
\]
It first holds in \(C[1/f]\), and then in \(C\) because \(f\)
is regular.  Compatibility of the \(a_r\), completeness of \(C\),
and \(a_r(n)=h^n\) show that
\(\phi(x_j)(n)=x_j(h^n)\).
Step 5 therefore proves the identities
\[
          f^{e_j}Q(T)^{d_j}\phi(x_j)=P_j(T)
                           \quad\hbox{in }\widehat D_0.
 \tag{*}\label{eq:positive-power-completed-coordinate-identity}
\]

Let \(x=(\mathfrak m,T)\) in \(\operatorname{Spec}D_0\), and put
\[
          R_0=(D_0)_x=C[T]_{(\mathfrak m,T)},\qquad
          E=\widehat{R_0}^{\,\mathfrak mR_0}.
\]
The ring \(E\) is faithfully flat over \(R_0\), by Tags 00MB
and 00MC.  There is a continuous map \(\widehat D_0\to E\).
Thus \(\phi\) defines \(\alpha:\operatorname{Spec}E\to V\).
Equation (*) identifies \(\alpha\) with \(a_f\) on \(D(fQ)\).
Flatness preserves the regularity of \(f\) and \(Q\).
Separatedness of \(G\) then identifies them on all of \(D(f)\):
their closed equalizer contains the schematically dense open
\(D(Q)\) there.

On \(E\otimes_{R_0}E\), the two pullbacks of \(\alpha\) agree
after inverting \(f\).  This tensor product is flat over \(R_0\),
so \(f\) is still regular.  The closed-equalizer argument makes
the pullbacks equal before inverting \(f\).
Fpqc descent gives a map \(\operatorname{Spec}R_0\to G_C\).
Finite presentation spreads it to a principal open neighbourhood
\(W\) of \(x\) in \(\mathbf A^1_C\), and spreads its equality
with \(a_f\) on \(W[1/f]\).
The zero section lies entirely in \(W\), since its inverse image
is an open in the local base containing the closed point.
The map on this zero section is the identity, by regularity of
\(f\) and separatedness.

\medskip
\noindent\textbf{7. Extending the group law from that neighbourhood.}
Write \(b:W\to G_C\) for the map just constructed.
The difference map
\[
       p:W\times_CW\longrightarrow\mathbf A^1_C,
       \qquad (s,t)\longmapsto s-t
\]
is smooth, surjective, and quasi-compact.
It is a restriction of the smooth difference map of affine spaces.
For surjectivity, each geometric fibre \(W_{\bar c}\) is a
nonempty open in the affine line; for any \(z\), the two opens
\(W_{\bar c}\) and \(z+W_{\bar c}\) intersect.
Quasi-compactness follows from finite presentation of the
principal-open source over the affine base.

On \(W\times_CW\) define \(b(s)b(t)^{-1}\).
Its two pullbacks to the double overlap of \(p\) agree after
inverting \(f\), where they both equal \(a_f(s-t)\).
That overlap is an open subscheme of \(\mathbf A^3_C\), as is
seen by eliminating one of the four variables from
\(s-t=s'-t'\).  It is flat over \(C\), so \(f\) is regular
on it.  Separatedness gives equality on the whole overlap.
The fpqc morphism-sheaf theorem descends the map to
\[
                           a_C:\mathbf A^1_C\to G_C.
\]
It agrees with \(a_f\) after inverting \(f\).
The group law on \(\mathbf A^2_C\), the identity at \(0\),
and the value \(a_C(1)=h\) all follow from this equality and
the same regular-element closed-equalizer argument.
Thus \(a_C\) is an additive parameter through \(h\).

Finally the two pullbacks of \(a_C\) over \(C\otimes_R C\)
are equal by rational uniqueness, because they both take \(1\)
to \(h\).  Faithfully flat descent along \(R\to C\) gives the
required parameter over \(R\).  This proves Step 6.

\medskip
\noindent\textbf{8. Noetherian rational rings with primary zero ideal.}
Let \(A\) be a nonzero Noetherian \(\mathbf Q\)-algebra whose
zero ideal is primary, and let \(\mathfrak p=\sqrt{0}\).
Every element outside \(\mathfrak p\) is a non-zero-divisor.
The localization \(A_{\mathfrak p}\) is a local Artinian ring:
it has just one prime; its finitely generated nilradical is
nilpotent; and the successive nilradical quotients are finite
modules over its residue field.  This is a finite-length filtration.

For a fibrewise quasi-unipotent \(g\in G(A)\), the Artinian fact
therefore gives a parameter through \(g^a\) over
\(A_{\mathfrak p}\), for some integer \(a>0\).
Finite presentation spreads this parameter, its group law, and its
value at \(1\) to \(A[1/f]\), for some
\(f\in A\setminus\mathfrak p\).
This \(f\) is regular.

Fix any prime \(\mathfrak q\) of \(A\).
Over the residue field of \(A_{\mathfrak q}\), a positive power
\(g^b\) has a parameter, by fibrewise quasi-unipotence and rational
field descent.  Replace the parameter over \(A[1/f]\) by its
precomposition with \([b]\), and the residue parameter by its
precomposition with \([a]\).
They both now take \(1\) to \(h=g^{ab}\).
Step 6, over \(R=A_{\mathfrak q}\), supplies a parameter through
this same \(h\).
Finite presentation spreads it to a neighbourhood of
\(\mathfrak q\) in \(\operatorname{Spec}A\).
A finite subcover, a common positive multiple of the resulting
exponents, and rational uniqueness glue these local parameters.
Thus the theorem holds over \(\operatorname{Spec}A\).

\medskip
\noindent\textbf{9. Primary decomposition and closed-cover gluing.}
We give the reductions here, since replacing a general Noetherian
ring by its total ring of fractions without this step would
overlook embedded associated primes.
Every ideal of a Noetherian ring is a finite intersection of
irreducible ideals.  Otherwise a maximal counterexample under
inclusion would be reducible as an intersection of two strictly
larger ideals, each of which has such a finite decomposition.
That is a contradiction.

An irreducible zero ideal in a Noetherian ring is primary.
Suppose \(ab=0\) and \(b\ne0\).  Choose \(n\) so that
\(\operatorname{Ann}(a^n)=\operatorname{Ann}(a^{n+1})\).
If \(x=a^nc=bd\), then \(ax=0\), hence
\(a^{n+1}c=0\), and stabilization implies \(a^nc=0\).
Thus \((a^n)\cap(b)=0\).
Irreducibility and \(b\ne0\) imply \(a^n=0\), proving the claim.
In particular the nilradical of a primary ring is prime:
if \(ab\) is nilpotent and \(a\) is not nilpotent, apply the
just-proved property to \(a^n b^n=0\).
This also justifies the assertions about the localization in Step 8.

Choose a finite primary decomposition
\[
                         0=Q_1\cap\cdots\cap Q_r
\]
in a nonzero Noetherian \(\mathbf Q\)-algebra \(A\).
Step 8 gives a parameter through a positive power on every
\(A/Q_i\).  These parameters can be glued successively along the
closed cover, after replacing their exponents by common multiples.
Here are the scheme-theoretic details.

If \(I\cap J=0\), then
\[
             A=(A/I)\times_{A/(I+J)}(A/J).
 \tag{**}\label{eq:positive-power-closed-pushout}
\]
Indeed, a pair of residue classes agreeing modulo \(I+J\)
has representatives differing by \(i+j\), and adjusting by these
elements gives one representative in \(A\); uniqueness is exactly
\(I\cap J=0\).  The same identity holds after adjoining any finite
list of variables and after localization.

Suppose maps from the two closed pieces of an affine scheme
\(\operatorname{Spec}B\), with intersection of defining ideals
zero, agree on their scheme-theoretic intersection.
They glue to a map to any scheme \(Y\).
Locally at a point, their values agree if both pieces contain it.
Choose one affine neighbourhood in \(Y\) of that value.
The complements of its inverse images in the finitely many closed
pieces are closed in the source; remove them, as well as any piece
not containing the chosen point.
On a sufficiently small affine neighbourhood both maps therefore
land in that common affine target.
Identity (**) glues the algebra maps there.
The same argument gives uniqueness, so these local gluings agree.

Apply this to the two affine lines over \(A/I\) and \(A/J\).
After making the two exponents the same, their restrictions to
\(A/(I+J)\) are equal by rational uniqueness.
The glued map is over \(A\), as the structural algebra maps also
agree under (**).  It is a group homomorphism: the same two-piece identity
on the affine plane tests its group law, and the identity and value
at \(1\) are tested on the two base pieces.

To handle the finite primary family, first glue the first two
pieces over \(A/(Q_1\cap Q_2)\), then glue that result with the
third, and continue.  At the next stage the overlap is the quotient
by \((Q_1\cap\cdots\cap Q_{i-1})+Q_i\).
Rational uniqueness gives agreement on this whole quotient; mere
pairwise agreement on the smaller original overlaps is not being
substituted for this condition.
At the final stage the base is \(A\).
The zero ring gives an empty base and requires no argument.
This proves positive-power existence over every Noetherian
\(\mathbf Q\)-algebra.

\medskip
\noindent\textbf{10. Clearing an integer denominator near the identity.}
We next prove an integral extension statement.
Let \(A\) be Noetherian, let \(G/A\) be separated and of finite
presentation, and let \(N>0\) be an integer.
Suppose a homomorphism
\[
             a:\mathbf G_{a,A[1/N]}\to G_{A[1/N]}
\]
is given.
Zariski locally on \(\operatorname{Spec}A\), the entire identity
section lies in one affine open \(V=\operatorname{Spec}B\) of \(G\).
To see this, choose an affine neighbourhood of the identity at a
given point, and then a principal base neighbourhood inside its
inverse image.  Restricting that affine chart to a principal base
open preserves affineness.
We work on such a base open.
Since the base is Noetherian, \(B\) has a finite presentation
\[
                       B=A[X_1,\ldots,X_r]/(F_1,\ldots,F_s).
\]
Write \(\epsilon_j\in A\) for the identity value of \(X_j\).

The principal-open argument from Step 6 gives
\(q\in A[1/N][T]\), \(q(0)=1\), such that \(D(q)\) maps into
\(V\) under \(a\).
For integers \(d_j\geq0\) one may write
\[
                 a^*(X_j)=\epsilon_j+
                       \frac{T R_j(T)}{q(T)^{d_j}},
                 \qquad R_j(T)\in A[1/N][T].
\]
The factor \(T\) follows by evaluating the numerator at zero.
Choose \(k\) large enough that
\[
       Q(T)=q(N^kT)\in A[T],\quad Q(0)=1,\quad
       Q(T)\equiv1\pmod{NA[T]},
\]
and that all the numerators \(N^kT R_j(N^kT)\) have lifts
\(P_j(T)\in A[T]\) with \(P_j(0)=0\).
There are finitely many coefficients; every coefficient requiring
a denominator is attached to a positive power of \(T\).
Multiplication by a sufficiently large \(N^{ki}\), in degree \(i\),
therefore clears all denominators and gives the stated congruence.
The constant coefficient \(1\) is kept literally equal to \(1\).

Substitute
\[
                       X_j\longmapsto
                            \epsilon_j+P_j(T)/Q(T)^{d_j}.
\]
Each defining relation becomes \(S_\ell(T)/Q(T)^{c_\ell}\),
where \(S_\ell(0)=0\), and it becomes zero after inverting \(N\).
The polynomial \(Q\) is regular, since its constant coefficient
is \(1\).  Thus some power of \(N\) annihilates every coefficient
of the finitely many \(S_\ell\).
Choose one such power \(N^b\).
Substitution \(T\mapsto N^bT\) annihilates every \(S_\ell\):
its constant coefficient is zero and every other term acquires
a factor divisible by \(N^b\).

We have obtained an actual map
\[
            D(Q(N^bT))\longrightarrow V
\]
which takes zero to the identity and agrees, after inverting \(N\),
with \(a(N^{k+b}T)\).
Together with that latter map on \(D(N)\), it glues to
\[
                       v:\mathbf A^1_A\longrightarrow G.
\]
The two opens cover the entire affine line, because
\(Q(N^bT)\equiv1\pmod N\).
No flatness was used, and no assertion that the original map has
affine image was used.

It remains to make this map a homomorphism.
The two maps on \(\mathbf A^2_A\)
\[
                      v(T+U),\qquad v(T)v(U)
\]
have a closed equalizer with a finitely generated ideal
\(I\subset A[T,U]\), by the finite-type diagonal argument in
Theorem~\ref{thm:positive-powers-descent}.
It becomes the whole affine plane after inverting \(N\), so every
coefficient of a finite generating list of \(I\) is killed by
one common \(N^c\).
Each generator has constant coefficient zero because \(v(0)=e\).
The substitution \((T,U)\mapsto(N^cT,N^cU)\) annihilates the
generating list.
Consequently
\[
                  w=v\circ[N^c]:\mathbf G_{a,A}\to G
\]
is a group homomorphism whose restriction after inverting \(N\)
is \(a\circ[N^d]\), for some \(d\geq0\).
This proves the required integer-denominator extension locally
on the base.

\medskip
\noindent\textbf{11. Matching the prescribed integral section.}
Let \(A\) be Noetherian and let \(g\) be fibrewise
quasi-unipotent as in the theorem.
Step 9 gives a parameter through \(g^a\) over
\(A\otimes_{\mathbf Z}\mathbf Q\).
Finite presentation descends it, its group law, and its value at
\(1\) to \(A[1/N]\), for one positive integer \(N\).
This also covers the case of an empty rational base: then some
positive integer annihilates \(A\), and
Theorem~\ref{thm:bounded-characteristic-torsion} applies directly.

On each base open used in Step 10, that step provides a group
homomorphism \(w:\mathbf G_{a,A}\to G\) with
\[
                         w(1)=g^M
                         \quad\hbox{over }A[1/N],
               \qquad M=aN^d>0.
\]
The \(N\)-power torsion ideal
\[
                    T_N=\bigcup_{j\geq1}\operatorname{Ann}_A(N^j)
\]
stabilizes, because \(A\) is Noetherian.
Choose \(c\geq1\) such that \(N^cT_N=0\).
Then
\[
                          T_N\cap N^cA=0.
\]
Indeed, if \(x=N^cy\) belongs to \(T_N\), some power of \(N\)
kills \(x\); hence \(y\in T_N\), and \(N^cy=0\).
Equivalently, the natural map
\[
                         A\longrightarrow
                            A[1/N]\times A/N^cA
\]
is injective.

Over \(A/N^cA\), the bounded-characteristic theorem makes the
image of \(g\) have finite order, say dividing \(b>0\).
Put \(d_0=bN^c\).
Then \(w(d_0)=e\) on this quotient, since the scalar \(d_0\)
is zero in its additive group, and \(g^{Md_0}=e\) there as well.
Over \(A[1/N]\) these two sections agree because
\(w(d_0)=w(1)^{d_0}=g^{Md_0}\).
Their closed equality ideal in \(A\) is contained in both
\(T_N\) and \(N^cA\), and is therefore zero.
Thus
\[
                      (w\circ[d_0])(1)=g^{Md_0}
                              \quad\hbox{over }A.
\]
This supplies a local additive parameter through a positive power.
Take a finite base cover, synchronize the exponents, and use the
qcqs gluing clause of
Theorem~\ref{thm:positive-powers-descent}.
We have proved the theorem over every Noetherian affine base.

\medskip
\noindent\textbf{12. A finite-presentation model retaining the fibre hypothesis.}
We now remove Noetherianity from an affine base
\(\operatorname{Spec}A\).
Write \(A\) as the filtered union of its finitely generated
\(\mathbf Z\)-subalgebras, or of its finitely generated
\(\mathbf Q\)-subalgebras in the rational case.
Finite-presentation limit descent gives a model of \(G\), its group
operations, and \(g\) at some such index.
The group identities are a finite list of equalities of maps
between finitely presented schemes and hence hold after increasing
the index.  Separatedness holds after a further increase by
Tag 01ZQ.

The fibre hypothesis must also be retained; it is not automatic
for an arbitrary initial model.
For each prime \(\mathfrak p\subset A\), choose a geometric
point above it, a positive exponent, and the parameter supplied
by the hypothesis.
A field, viewed as an \(A\)-algebra, is a filtered colimit of
finitely presented \(A\)-algebras.
Finite-presentation limit descent therefore supplies a finitely
presented \(A\)-algebra \(B_{\mathfrak p}\), a map from it to
that geometric residue field, and a group homomorphism
\[
           \mathbf G_{a,B_{\mathfrak p}}\to G_{B_{\mathfrak p}}
\]
through the chosen power of \(g\).
All its identities and the value at \(1\) descend at a finite
stage as well.
In particular, the constructible image of
\(\operatorname{Spec}B_{\mathfrak p}\to\operatorname{Spec}A\)
contains \(\mathfrak p\).

There is a finite subfamily of these constructible images covering
\(\operatorname{Spec}A\).
Here is the compactness argument at the required generality.
If a constructible cover had no finite subcover, its complements
would generate an ultrafilter \(\mathscr U\) on the set of primes.
The set
\[
                 \mathfrak q=\{a\in A:V(a)\in\mathscr U\}
\]
is a prime ideal: the ideal laws follow from intersections of
zero sets, and primality from
\(V(ab)=V(a)\cup V(b)\).
For every basic constructible set \(V(I)\cap D(f)\), with
\(I\) finitely generated, membership of \(\mathfrak q\) in that
set implies that the set belongs to \(\mathscr U\).
The same holds for a finite union of such sets.
One member of the cover contains \(\mathfrak q\), so that member
and its complement would both belong to \(\mathscr U\), a
contradiction.
Chevalley's theorem (Tag 054K) supplies precisely the
constructibility used here.

Descend this finite family of algebras, its parameters, and all
the fixed group data to a single finitely generated base ring
\(A_0\).
After a further increase of the model index, their images cover
\(\operatorname{Spec}A_0\).
For clarity this last assertion also has a finite-equation proof.
The complement of their image union is constructible, so it is
a finite union of sets \(V(I)\cap D(f)\) with \(I\) finitely
generated.  Formation of an image commutes with base change as a
set: a nonempty fibre over a field remains nonempty after a field
extension.
The pullback of each of these complement pieces to
\(\operatorname{Spec}A\) is empty.  Thus
\((A/IA)[1/f]=0\), or equivalently \(f^n\in IA\) for some \(n\).
Each membership is one finite equation with finitely many
coefficients, and holds at a sufficiently large model index.
There are finitely many pieces, so one index makes the entire
complement empty.

At every point of this Noetherian model, one of the finitely
presented witness algebras has a nonempty fibre.
That fibre, a nonempty affine scheme of finite type over a field,
has a closed point with finite residue-field extension.
The corresponding parameter becomes a parameter over an algebraic
closure of the base residue field.
Hence the model section really is fibrewise quasi-unipotent.
Apply the proved Noetherian affine case and pull the resulting
parameter back to \(A\).
This establishes affine existence for arbitrary \(A\).

\medskip
\noindent\textbf{13. The two global base conditions.}
Suppose first that \(S\) is quasi-compact and quasi-separated.
Choose a finite affine open cover.
Affine existence gives a parameter through a positive power on
each member.  The gluing clause of
Theorem~\ref{thm:positive-powers-descent} gives one global
parameter through one positive power.
Its hypotheses hold because finite presentation implies local
finite type, and \(G\) is separated.

Suppose instead that \(S\) is a quasi-compact \(\mathbf Q\)-scheme,
with no quasi-separatedness assumed.
Choose a finite affine open cover \(S=\bigcup_iU_i\), parameters
\(a_i\) on it, and exponents \(m_i>0\).
For a positive common multiple \(M\) of the \(m_i\), the maps
\[
                         a_i\circ[M/m_i]
\]
all take \(1\) to \(g^M\).
On every intersection \(U_i\cap U_j\), rational uniqueness gives
literal equality.  That uniqueness has no quasi-compactness
hypothesis on the intersection.
The maps therefore glue, and their group law and value at \(1\)
are local on the base.  This proves assertion \textup{(ii)}.
An empty base is covered by the unique map and exponent \(1\).

The construction has used affine neighbourhoods only where their
existence was explicitly justified, and an affine auxiliary
field-group only after proving its affineness by descent.
Flatness was used for the specified completion maps, the displayed
difference cover, and the auxiliary projection to an affine line;
it was never required of \(G\to S\).
\end{proof}

\subsection{A second construction by rational denominators}
\label{subsec:positive-power-rational-denominators}

The preceding proof extends parameters by completion at local
rational rings and then retains the fibre hypotheses in a finite
model over \(\mathbb Z\).  There is another complete construction.
It uses valuations and saturated nilpotent layers to extend an
Artinian parameter, followed by integer localization on the
original base.  We give its interpolation and patching steps in
full.  Its Artinian lifting and integer-localization arguments are
the complete proofs of Proposition~\ref{prop:artinian-parameter-lifting}
and Lemma~\ref{lem:integer-localization-parameters}, respectively.

\begin{lemma}[Normalized rational denominators]
\label{lem:positive-power-rational-denominator}
\label{lem-pp-rational}
Let \(R\) be a Noetherian domain containing \(\mathbb Q\), let
\(K=\operatorname{Frac}(R)\), and let \(F\in K(T)\).
If \(F(n)\) is defined and belongs to \(R\) for infinitely many
integers \(n\), then
\[
          F=A(T)/B(T),\qquad A,B\in R[T],\qquad B(n_0)=1
\]
for some integer \(n_0\).
\end{lemma}

\sourcecredit{
This is the full rational-denominator argument of
\cite[Lemma~5.1]{PositivePowers2026}.
Its normalization input is the Mori--Nagata theorem:
\cite[Lemma 1.2, p.~998]{Nagata1996}, and the corrected complete
proof in \cite[Theorem 4.10.5, pp.~90--92, author-hosted revision
announced February 2023]{HunekeSwanson2006}.
The authors' errata explicitly replace the earlier proof; the
corrected version is the one used here.}

\begin{proof}
The case \(F=0\) has \(A=0\), \(B=1\).
First assume that \(R\) is a Krull domain.
Thus it is the intersection of its height-one discrete valuation
rings in \(K\), and every nonzero element has nonzero valuation at
only finitely many of these valuations.
Choose \(a,b\in R[T]\), with \(b\ne0\), such that \(F=a/b\)
and \(a,b\) are relatively prime in \(K[T]\).
A Bezout identity over \(K[T]\), after clearing its finitely many
coefficient denominators, gives
\[
             ua+vb=c,\qquad u,v\in R[T],\qquad 0\ne c\in R.
\]
Call an integer good when \(F(n)\) is defined and in \(R\).
At every good integer, \(a(n)=F(n)b(n)\), so \(b(n)\) divides
\(a(n)\) and hence divides \(c\).

Let \(v\) be one of the defining discrete valuations.
If \(v(c)=0\), divisibility and nonnegativity give \(v(b(n))=0\)
at every good integer.
There are only finitely many valuations with \(v(c)>0\).
For each such valuation, let \(\beta_v\) be the minimum of the
valuations of the coefficients of \(b\).
After division by an element of value \(\beta_v\), reduction of
\(b\) is a nonzero polynomial over the residue field of the
valuation ring.
That residue field has characteristic zero: every nonzero
integer and its inverse belong to \(R\).
Its distinct integer points therefore contain only finitely many
roots of the reduced polynomial.
Consequently \(v(b(n))=\beta_v\) except at finitely many integers.

Delete these finitely many exceptions from the infinite good set.
All the remaining \(b(n)\) have the same valuations.
Choose one such integer \(n_0\).
The Krull intersection description then gives
\[
             b(n)/b(n_0)\in R^\times
\]
at every remaining integer \(n\): both this ratio and its inverse
have nonnegative valuation everywhere.
The polynomials \(a/b(n_0)\) and \(b/b(n_0)\), initially in
\(K[T]\), take values in \(R\) at all those integers.
For any polynomial of degree at most \(d\), evaluation at
\(d+1\) distinct integers gives a Vandermonde matrix whose
determinant is a product of nonzero integers.
Its determinant is a unit of \(R\), so interpolation places all
the coefficients of both polynomials in \(R\).
Their second member has value one at \(n_0\).
This proves the claim in the Krull case.

For a general Noetherian domain \(R\), let \(\overline R\) be its
integral closure in \(K\).
The cited Mori--Nagata theorem makes \(\overline R\) a Krull
domain; it does not assert that this normalization is finite
over \(R\).
The result just proved gives
\[
        F=a'/b',\qquad a',b'\in\overline R[T],\qquad b'(n_0)=1.
\]
Put \(c(T)=(b'(T)-1)/(T-n_0)\in\overline R[T]\).
Its finitely many coefficients are integral over \(R\);
the algebra they generate is a finite \(R\)-module.
Consequently \(c(T)\) is integral over \(R[T]\).
Choose a monic equation
\[
       c^d+\sum_{i=0}^{d-1}a_i(T)c^i=0,\qquad a_i(T)\in R[T],
\]
and form the polynomial
\[
 Q(U)=(U-1)^d+
       \sum_{i=0}^{d-1}a_i(T)(T-n_0)^{d-i}(U-1)^i
          \in R[T,U].
\]
Then \(Q(b')=0\).
Write \(Q(U)=UQ_1(U)+D(T)\).
Evaluation at \(T=n_0\) gives \(D(n_0)=(-1)^d\), and
\[
                D/b'=-Q_1(b')\in\overline R[T].
\]
Thus \(F=N/D\), where \(N=-a'Q_1(b')\in\overline R[T]\).
At infinitely many original good integers, excluding the finitely
many roots of \(D\), one has \(N(n)=F(n)D(n)\in R\).
Vandermonde interpolation once more gives \(N\in R[T]\).
Multiplying numerator and denominator by \((-1)^d\) supplies the
claimed denominator with value one.
\end{proof}

\begin{lemma}[The module form]
\label{lem:positive-power-module-denominator}
\label{lem-pp-module}
Let \((R,\mathfrak m)\) be a Noetherian local domain containing
\(\mathbb Q\), set \(K=\operatorname{Frac}(R)\), and let \(M\)
be a finite torsion-free \(R\)-module.
If
\[
             F\in(M\otimes_RK)\otimes_K K(T)
\]
takes values in \(M\) at infinitely many integers, then
\(F=N/D\), where \(N\in M[T]\), \(D\in R[T]\), and
\(D\bmod\mathfrak m\ne0\).
In particular \(D(n)\) is a unit for all but finitely many
integers \(n\).
\end{lemma}

\sourcecredit{This is the complete module-denominator lemma of
\cite[Lemma~5.2]{PositivePowers2026}.}

\begin{proof}
Choose a basis of \(M\otimes_RK\).
The coordinates of a finite generating set of \(M\) have a common
nonzero denominator, so multiplying the coordinate embedding by
that denominator embeds \(M\) into \(R^q\) for some \(q\).
Apply Lemma~\ref{lem:positive-power-rational-denominator} to each
coordinate of \(F\).
Take the product \(D\) of the resulting denominators.
Each factor has value one at some integer, so none reduces to the
zero polynomial modulo \(\mathfrak m\).
Their product also has nonzero reduction.

Now \(DF\in R^q[T]\), and its values at infinitely many good
integers belong to the embedded module \(M\).
Each coefficient is an \(R\)-linear combination of sufficiently
many of those values, by the same invertible Vandermonde matrix.
Hence \(DF\in M[T]\).
The nonzero residue polynomial has only finitely many integer
roots over the characteristic-zero field \(R/\mathfrak m\).
This proves the unit assertion.
\end{proof}

\begin{example}[A denominator over a nonnormal ring]
\label{ex:positive-power-nonnormal-denominator}
\label{ex-pp-nonnormal}
Let
\[
           R=\mathbb Q[s^2,s^3]_{(s^2,s^3)},\qquad
           F(T)=\frac{s^2}{1+sT}.
\]
Every integer value belongs to \(R\), since
\[
                  F(n)=\frac{s^2-ns^3}{1-n^2s^2}
\]
has a unit denominator.
The element \(s\) lies in the normalization and satisfies
\(s^2-(s^2)=0\) over \(R\).
Using \(b'=1+sT\) and \(n_0=0\), the construction above gives
\[
 Q(U)=(U-1)^2-s^2T^2,\qquad
 Q_1(U)=U-2,\qquad
 D=1-s^2T^2,\qquad N=s^2-s^3T.
\]
Indeed \((1+sT)(1-sT)=D\), so \(F=N/D\), with \(N,D\in R[T]\)
and \(D(0)=1\).
Even for the normal local domain \(\mathbb Q[x]_{(x)}\), the
function \(1/(1+xT)\) has all integer values in the ring but is
not a polynomial in \(T\): its nonconstant linear denominator
does not divide \(1\) over \(\mathbb Q(x)[T]\).
Thus a good rational denominator is the appropriate conclusion.
\end{example}

\sourcecredit{The whole nonnormal-denominator example and its
normal-ring calibration are those of
\cite[Example~5.3]{PositivePowers2026}.
The displayed identities verify them directly.}

\begin{lemma}[Denominators along a saturated nilpotent filtration]
\label{lem:positive-power-primary-denominator}
\label{lem-pp-primary-denominator}
Let \(A\) be a Noetherian local \(\mathbb Q\)-algebra with primary
zero ideal, let \(\mathfrak p\) be its nilradical, put
\(B=A_{\mathfrak p}\), and set \(k=\operatorname{Frac}(A/\mathfrak p)\).
Choose a coefficient field \(k\subseteq B\), and write
\(B(T)=B\otimes_k k(T)\).
If \(F\in B(T)\) takes values in \(A\) at infinitely many
integers, then
\[
             F=N/D,\qquad N,D\in A[T],\qquad
             D\bmod\mathfrak m_A\ne0.
\]
\end{lemma}

\sourcecredit{This is the complete saturated-filtration lemma of
\cite[Lemma~5.4]{PositivePowers2026}.}

\begin{proof}
Every element outside \(\mathfrak p\) is a nonzerodivisor,
because zero is primary.
Thus \(A\hookrightarrow B\).
The ring \(B\) is zero-dimensional and Noetherian, hence Artinian
local, with nilpotent radical \(J=\mathfrak pB\) and residue
field \(k\).
The coefficient-field construction in the first proof above
applies to \(B\).

Put
\[
       I_j=A\cap J^j,\qquad M_j=I_j/I_{j+1},\qquad
       R=A/\mathfrak p.
\]
The \(I_j\) are finite ideals and the \(M_j\) are finite modules.
Multiplication by \(\mathfrak p\) carries \(I_j\) into \(I_{j+1}\),
so \(M_j\) is an \(R\)-module.
The injection
\[
                         M_j\hookrightarrow J^j/J^{j+1}
\]
makes it torsion-free over the domain \(R\).
Localization at \(A\setminus\mathfrak p\) gives all of
\(J^j/J^{j+1}\): indeed \(I_jB=J^j\), since \(I_j\) contains
\(\mathfrak p^j\) and is contained in \(J^j\).
It is these saturated layers that provide torsion-free modules.

Reduce \(F\) modulo \(J\) and apply
Lemma~\ref{lem:positive-power-rational-denominator} over \(R\).
Lift the numerator and denominator to \(A[T]\).
The lifted denominator has nonzero reduction modulo
\(\mathfrak m_A\); hence it takes unit values at all but finitely
many integers.
After subtraction, the remainder lies in \(JB(T)\) and takes
values in \(I_1\) at infinitely many remaining good integers.

Its image in
\((J/J^2)\otimes_k k(T)\) is covered by
Lemma~\ref{lem:positive-power-module-denominator} for \(M_1\).
Lift the resulting numerator to \(I_1[T]\) and its denominator
to \(A[T]\), and subtract.
The next remainder lies in \(J^2B(T)\) and takes values in
\(I_2\) at infinitely many good integers.
Repeat this construction through the successive \(M_j\).
It terminates because \(J\) is nilpotent.
Only finitely many denominators have been used, each with a
nonzero residue polynomial modulo \(\mathfrak m_A\).
Their product \(D\) has the same property and combines the
finitely many fractions into \(N/D\) with \(N\in A[T]\).

Every division made here is legitimate in \(B(T)\).
A denominator with nonzero reduction in \(k[T]\) becomes a unit
there: its reduction is a unit of \(k(T)\), and the remaining
error belongs to the nilpotent ideal \(JB(T)\).
At good integer evaluations it is a unit of \(A\), so the
successive remainder values really lie in the asserted
\(I_j=A\cap J^j\).
\end{proof}

\begin{proposition}[Existence over a primary local base]
\label{prop:positive-power-primary-existence}
\label{prop-pp-primary}
Let \(A\) be a Noetherian local \(\mathbb Q\)-algebra with primary
zero ideal, let \(G/A\) be a separated group scheme of finite
presentation, and let \(g\in G(A)\) be fibrewise quasi-unipotent.
Some positive power of \(g\) admits an additive parameter over \(A\).
\end{proposition}

\sourcecredit{This is the complete primary-base construction of
\cite[Proposition~5.5]{PositivePowers2026}.
The Artinian input here is
Proposition~\ref{prop:artinian-parameter-lifting}, whose full
actual-image and unipotent-extension proof is given in
Section~\ref{sec:artinian-parameters}.}

\begin{proof}
Use the notation \(B\), \(k\), and \(\mathfrak p\) of the
preceding lemma.
At the generic reduced point and at the closed point, choose
positive powers admitting geometric additive parameters.
The exact rational field descent of Corollary~\ref{cor-pp-field}
gives parameters over the two residue fields.
Replace \(g\) by a common positive power, dilating both parameters,
so that both values are now the images of \(g\) itself.
Proposition~\ref{prop:artinian-parameter-lifting} supplies
\[
                         u_B:\mathbb G_{a,B}\to G_B,
                         \qquad u_B(1)=g_B.
\]

Choose an affine open \(V\subseteq G\) containing the closed
identity point.
Its inverse image under the identity section is all of
\(\operatorname{Spec}A\), since that scheme is local.
The closed-fibre parameter has an open inverse image of \(V\)
containing zero.
Its complement in the affine line over the closed residue field
is finite.
Thus the closed value of \(g^n\) lies in \(V\) for all but finitely
many integers \(n\).
For each such \(n\), the inverse image of \(V\) under the section
\(g^n\) is an open containing the closed point, so the whole
section factors through \(V\).

The nonempty open \(u_B^{-1}(V_B)\) has rational coordinate
functions in \(B(T)\).
For a finite list of generators of \(\mathcal O(V)\), their
pullbacks \(F_i\) take values in \(A\) at all the preceding good
integers, because \(u_B(n)=g_B^n\).
Apply Lemma~\ref{lem:positive-power-primary-denominator} and take
a common product denominator \(D\in A[T]\), whose residue
modulo \(\mathfrak m_A\) is nonzero.
The resulting fractions define a morphism
\[
                              v:D(D)\longrightarrow V.
\]
To check this assertion, \(A[T,1/D]\) injects into \(B(T)\).
Indeed \(A[T]\hookrightarrow B[T]\), every nonzero polynomial
in the coefficient field \(k[T]\) is regular on the free
\(k[T]\)-module \(B[T]\), and \(D\) is invertible in \(B(T)\).
All defining relations hold in \(B(T)\), hence hold already in
\(A[T,1/D]\).

Over \(B\), the map \(v\) equals \(u_B\) on its domain.
They agree first on the nonempty open on which both coordinate
descriptions lie in \(V_B\).
The complement of such an open in \(\mathbb A^1_B\) is avoided
by a polynomial with nonzero reduction in \(k[T]\); this
polynomial is regular on \(B[T]\), by the finite \(J\)-adic
filtration.
Thus that open is schematically dense.
The closed equalizer supplied by separation extends their
agreement over all of \(D(D)_B\).

Some coefficient of \(D\) is a unit of the local ring \(A\).
Its reduction is consequently nonzero at every prime of \(A\).
The translates
\[
                    W_n=D(D)+n\subseteq\mathbb A^1_A,
                    \qquad n\in\mathbb Z,
\]
cover the whole affine line.
For a geometric point with coordinate \(t\), the polynomial
obtained from \(D\) in its characteristic-zero residue field
cannot vanish at every distinct point \(t-n\).
On \(W_n\) define
\[
                         t\longmapsto v(t-n)g^n.
\]
Over \(B\) these maps are all restrictions of \(u_B\).

The map \(A\to B\) is localization at nonzerodivisors, so its
base change to every open of an affine space over \(A\) is
schematically dense.
On a principal open this follows from the injectivity of the
corresponding localized polynomial rings; the assertion is local.
Thus the closed equalizer of two displayed maps on an overlap,
which becomes the entire overlap over \(B\), is the entire
overlap already over \(A\).
The maps glue to \(u:\mathbb A^1_A\to G\).
The same density argument on the affine plane proves
\(u(T+U)=u(T)u(U)\), and on the base proves \(u(1)=g\).
This is the required parameter for the chosen positive power
of the original section.
\end{proof}

\begin{lemma}[Patching along two closed pieces]
\label{lem:positive-power-closed-patching}
\label{lem-pp-closed-patch}
Let \(A\) be a ring, let \(I,J\subseteq A\) be ideals, and let
\(X\) be any scheme.
Morphisms from \(\operatorname{Spec}(A/I)\) and
\(\operatorname{Spec}(A/J)\) to \(X\) that agree on
\(\operatorname{Spec}(A/(I+J))\) glue uniquely to a morphism from
\(\operatorname{Spec}(A/(I\cap J))\).
The assertion remains valid after adjoining any finite list of
polynomial variables.
\end{lemma}

\sourcecredit{This is the complete closed-patching lemma of
\cite[Lemma~5.6]{PositivePowers2026}.}

\begin{proof}
Replace \(A\) by \(A/(I\cap J)\), so \(I\cap J=0\).
The two spectra form a finite closed cover.
A subset of their union is open exactly when its intersections
with both pieces are open: its complement is then a finite
union of subsets closed in the closed pieces.
The two maps therefore glue first as a continuous map.

Consider a target affine open and a principal open \(D(a)\) in
its inverse image.
The two algebra maps on its intersections with the closed
pieces glue by
\[
             A_a=(A/I)_a
                 \times_{(A/(I+J))_a}(A/J)_a.
\]
These ring maps are compatible on smaller principal opens and
define a map of structure sheaves.
At each point at least one of the closed pieces passes through
it.  The induced map on that quotient is local and detects the
residue of any element; hence the glued sheaf map is local on
stalks as well.
This constructs a scheme morphism.
Uniqueness follows from the injectivity of the displayed
fibre-product map and the topological gluing.
Finally, polynomial extension preserves \(I\cap J\)
coefficient by coefficient, so the same proof applies after
adjoining polynomial variables.
\end{proof}

\begin{proposition}[Noetherian rational bases]
\label{prop:positive-power-noetherian-rational}
\label{prop-pp-noetherian}
If \(S\) is a Noetherian \(\mathbb Q\)-scheme, \(G/S\) is
separated and of finite presentation, and \(g\in G(S)\) is
fibrewise quasi-unipotent, then a positive power of \(g\)
admits an additive parameter over \(S\).
\end{proposition}

\sourcecredit{This is the complete Noetherian rational-base argument of
\cite[Proposition~5.7]{PositivePowers2026}.}

\begin{proof}
First let \(S=\operatorname{Spec}A\) for a Noetherian local ring.
We recall the primary decomposition needed here.
If an ideal were not a finite intersection of irreducible
ideals, the ascending-chain condition would give a maximal
such ideal.
It would be reducible as the intersection of two strictly
larger ideals, each of which has a finite irreducible
decomposition, a contradiction.
An irreducible zero ideal in a Noetherian ring is primary.
Indeed, if \(ab=0\) and \(b\ne0\), choose \(n\) at which
\(\operatorname{Ann}(a^n)=\operatorname{Ann}(a^{n+1})\).
If \(a^nx=by\), then \(a^{n+1}x=aby=0\), so stabilization gives
\(a^nx=0\).
Hence \((a^n)\cap(b)=0\).
Irreducibility and \((b)\ne0\) force \(a^n=0\).
Applying this in the respective quotients yields
\[
                              0=\bigcap_{i=1}^rQ_i
\]
with the \(Q_i\) primary.

Apply Proposition~\ref{prop:positive-power-primary-existence}
over every local quotient \(A/Q_i\).
Choose a common multiple of their positive exponents and
dilate the parameters accordingly.
They now have the same value at one.
Rational uniqueness in
Theorem~\ref{thm:positive-powers-descent}\textup{(ii)}
gives equality on each full scheme-theoretic overlap.
Apply Lemma~\ref{lem:positive-power-closed-patching} on the
affine line to glue the first two pieces.
At the next step the overlap with the already glued union is
the quotient by
\[
                        (Q_1\cap\cdots\cap Q_{i-1})+Q_i.
\]
It is a \(\mathbb Q\)-scheme, so literal uniqueness applies to
that entire overlap, including its nilpotents.
Induction glues the map over \(A\).
The same closed patching on the affine plane proves its group
law, and patching on the base proves its required value.

For general Noetherian \(S\), this local-ring conclusion applies
at every point.
Finite-presentation limit descent spreads the local-ring map,
the group-law identity, and the value at one to a common open
neighborhood of that point
\cite[Tag 01ZM]{StacksPositivePowers2026}.
A Noetherian scheme is quasi-compact.
Choose finitely many such neighborhoods, take a common multiple
of their exponents, and glue by rational uniqueness.
This produces the asserted global homomorphism.
\end{proof}

\begin{lemma}[Finite witnesses]
\label{lem:positive-power-finite-witnesses}
\label{lem-pp-witnesses}
Let \(R_0\) be a finitely generated \(\mathbb Q\)-algebra,
let \(G_0/R_0\) be separated and of finite presentation, and let
\(g_0\in G_0(R_0)\).
The set of points of \(\operatorname{Spec}R_0\) at which \(g_0\)
is geometrically quasi-unipotent is a union of constructible
subsets, each the image of a finite-type \(R_0\)-scheme on
which some positive power of \(g_0\) has an additive parameter.
\end{lemma}

\sourcecredit{This is the complete witness lemma of
\cite[Lemma~7.1]{PositivePowers2026}.
The finite-presentation and constructibility inputs are
\cite[Tags 01ZM and 054K]{StacksPositivePowers2026}.}

\begin{proof}
At such a point choose a positive-power parameter over an
algebraic closure of its residue field.
That field is the filtered union of its finite-type
\(R_0\)-subalgebras.
Because \(R_0\) is Noetherian, these algebras are finitely
presented over \(R_0\).
The map, its homomorphism identity, and its value at one
descend to one such algebra \(B\).
The image of \(\operatorname{Spec}B\) is constructible by
Chevalley's theorem and contains the chosen point.

Every point in that image receives the descended parameter
over a residue-field extension.
By the rational field-descent statement
Corollary~\ref{cor-pp-field}, the same power has a parameter over
its own residue field, and hence over its algebraic closure.
Thus this entire constructible image lies in the stated locus.
Taking the union over all choices proves both inclusions.
No representability assertion for a relative Hom functor is used.
\end{proof}

\begin{proposition}[Arbitrary quasi-compact rational bases]
\label{prop:positive-power-rational-base}
\label{prop-pp-rational-base}
Let \(S\) be a quasi-compact \(\mathbb Q\)-scheme, let \(G/S\)
be separated and of finite presentation, and let \(g\in G(S)\)
be fibrewise quasi-unipotent.
There is a positive power of \(g\) admitting an additive
parameter over \(S\), without a quasi-separatedness hypothesis
on \(S\).
\end{proposition}

\sourcecredit{This is the complete rational approximation argument of
\cite[Proposition~7.2]{PositivePowers2026}.}

\begin{proof}
First write \(S=\operatorname{Spec}R\).
Finite-presentation descent gives \(G_0\), its group structure,
and \(g_0\) over a finitely generated
\(\mathbb Q\)-subalgebra \(R_0\subseteq R\).
All group identities descend at a sufficiently large index,
and separatedness does as well
\cite[Tags 01ZM and 01ZQ]{StacksPositivePowers2026}.
Let \(C\) be the locus in Lemma~\ref{lem:positive-power-finite-witnesses}.
Every point in the image of
\(\operatorname{Spec}R\to\operatorname{Spec}R_0\) belongs to \(C\):
the given geometric parameter yields a parameter over a
residue-field extension of that image point, and rational field
descent gives its geometric witness over \(R_0\).

Write \(C=\bigcup_\alpha C_\alpha\) as in the lemma.
The inverse images of the constructible \(C_\alpha\) cover
\(\operatorname{Spec}R\).
Compactness for its constructible topology, proved by the
ultrafilter argument in Step 12 of the first proof, gives a
finite subcover.
Set \(C'=C_{\alpha_1}\cup\cdots\cup C_{\alpha_s}\subseteq C\).
The complement of \(C'\) in the Noetherian affine spectrum
\(\operatorname{Spec}R_0\) is a finite union of sets
\[
                              V(I_j)\cap D(f_j),
\]
where every \(I_j\) is finitely generated.
Its inverse image in \(\operatorname{Spec}R\) is empty.
Therefore, for each \(j\), there is an exponent \(n_j\) with
\(f_j^{n_j}\in I_jR\).
Adjoin to \(R_0\) the finitely many coefficients expressing these
memberships and call the resulting finite-type subalgebra
\(R_1\subseteq R\).
Then the image of \(\operatorname{Spec}R_1\) is contained in \(C'\).
Consequently the pulled-back section over \(R_1\) is fibrewise
quasi-unipotent.
Proposition~\ref{prop:positive-power-noetherian-rational} gives a
positive-power parameter over \(R_1\); its base change gives one
over \(R\).

For arbitrary quasi-compact \(S\), choose a finite affine open
cover and apply the affine result.
If its exponents are \(m_i\), choose a common multiple \(M\) and
replace the parameters \(u_i\) by \(u_i\circ[M/m_i]\).
Their values at one are all \(g^M\).
Rational uniqueness holds on every intersection, without any
quasi-compactness assumption on that intersection.
The parameters glue, and their group law and value are local
on the base.  This proves the proposition.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:positive-power-existence}]
\textbf{The rational assertion.}
Assertion \textup{(ii)} is exactly
Proposition~\ref{prop:positive-power-rational-base}, proved above
using the rational-denominator and saturated-filtration method.

\medskip
\noindent\textbf{The quasi-compact quasi-separated assertion.}
Suppose \(S\) is quasi-compact and quasi-separated.
The affine base change
\(S_{\mathbb Q}=S\times_{\operatorname{Spec}\mathbb Z}
\operatorname{Spec}\mathbb Q\) is also quasi-compact and
quasi-separated.
Apply the rational proposition to obtain a homomorphism through
\(g^m\) there.
The schemes \(S[1/n]\), indexed by positive integers under
divisibility, have affine transition maps and inverse limit
\(S_{\mathbb Q}\).
Finite-presentation descent of the map, its group-law identity,
and its value at one gives a homomorphism
\[
                       u:\mathbb G_{a,S[1/n]}\to G_{S[1/n]},
                       \qquad u(1)=g^m
\]
for one positive integer \(n\)
\cite[Tags 01ZM and 01ZC]{StacksPositivePowers2026}.

If \(S_{\mathbb Q}\) is empty, choose a finite affine cover of
\(S\).
On each member some positive integer annihilates its coordinate
ring, since its rationalization is the zero ring.
The product of those finitely many integers annihilates
\(\mathcal O_S\).
The bounded-characteristic theorem then makes \(g\) finite order,
so its suitable power has the constant identity parameter.
We may therefore treat the preceding descended homomorphism
in the nonempty rational case.

For every \(s\in S\), restrict to the local ring
\(\mathcal O_{S,s}\) and apply
Lemma~\ref{lem:integer-localization-parameters}.
That lemma corrects the finite relation errors, the group law
and commutation, and finally the value at one; its proof is
valid for this arbitrary local ring.
It provides a parameter through a positive power of \(g\) over
\(\mathcal O_{S,s}\).
Finite-presentation descent spreads this map, its homomorphism
identity and its prescribed value to an open neighborhood of
\(s\).
Quasi-compactness gives finitely many such neighborhoods.
The gluing clause of
Theorem~\ref{thm:positive-powers-descent}\textup{(iv)}
then supplies a global parameter through a single positive
power.
Here quasi-separatedness ensures precisely the quasi-compact
overlaps needed for the common additional dilation.

This proves \textup{(i)}.  The empty base has its unique
homomorphism and may be assigned exponent one.
All affine and unipotent intermediate groups used in the
Artinian input are established in
Section~\ref{sec:artinian-parameters}; no such hypothesis has
been imposed on the original \(G\).
\end{proof}
\space
\section{Exact extension of an additive parameter from the generic point}
\label{sec-pp-generic}
\label{sec:generic-rational-parameters}

Let \(\mathbb G_{a,S}=\operatorname{Spec}_S\mathcal O_S[T]\).
An additive parameter through \(h\in G(S)\) is an
\(S\)-group homomorphism \(u:\mathbb G_{a,S}\to G\) with
\(u(1)=h\).  The constant identity homomorphism is allowed.
An integral scheme is nonempty, reduced and irreducible, and its
function field is the residue field at its generic point.

\begin{theorem}[Exact extension from the generic point]
\label{thm-pp-main-generic-rational}
\label{thm:generic-rational-parameters}
Let \(S\) be an arbitrary integral \(\mathbb Q\)-scheme with
function field \(K\).  Let \(G\to S\) be a separated group
scheme of finite presentation and let \(h\in G(S)\).
Every homomorphism
\[
             v:\mathbb G_{a,K}\longrightarrow G_K,
             \qquad v(1)=h_K,
\]
extends to a unique homomorphism
\[
             u:\mathbb G_{a,S}\longrightarrow G,
             \qquad u(1)=h.
\]
No quasi-compactness, quasi-separatedness, Noetherianity, regularity
or dimension assumption is imposed on \(S\).

In particular, suppose that \(g\in G(S)\) is quasi-unipotent at
a geometric generic point.  For every integer \(a>0\) for which
there is a homomorphism over that geometric generic point with
value \(g^a\) at \(1\), there is an exact and unique additive
parameter through \(g^a\) over \(S\).  If \(g_K\) belongs
geometrically to a unipotent algebraic subgroup, one can take
\(a=1\).
\end{theorem}

The theorem is the exact generic-extension assertion of
\cite[Theorem~F]{PositivePowers2026}.
The proof below establishes exact extension directly from the graph of the
specified parameter.  A second proof of the discrete valuation lemma and
the specialization-and-rescaling reduction are given afterwards.

\subsection{Established inputs and their precise uses}

The rational uniqueness assertion of
Theorem~\ref{thm:positive-powers-descent}\textup{(ii)} will be used
on arbitrary \(\mathbb Q\)-schemes, including tensor products of
field extensions and intersections of affine opens that need not
be quasi-compact.  Its proof uses separated equalizers and integral
interpolation.  We also use the effective fpqc descent of scheme
morphisms stated there, namely
\href{https://stacks.math.columbia.edu/tag/023Q}
{The Stacks Project, Lemma 35.13.7, Tag 023Q}.

The following general geometric theorems are used with their
stated hypotheses.
\begin{enumerate}[label=\textup{(\alph*)}]
\item
If \(R\) is a discrete valuation ring and \(H/R\) is a flat,
separated group scheme of finite type with affine generic fibre,
then \(H\) is affine.  This is Raynaud's affineness theorem,
\href{https://webusers.imj-prg.fr/~patrick.polo/SGA3/Expo17.pdf}
{SGA 3, Expos\'e XVII, Appendix III, Proposition C.2.1\textup{(3)}}.
The original pagination is p.~627; in the retyped expos\'e the
statement is on printed p.~371, PDF p.~47.
\item
A separated morphism of finite type to a quasi-compact,
quasi-separated scheme has a compactification:
\href{https://stacks.math.columbia.edu/tag/0F41}
{The Stacks Project, Theorem 38.33.8, Tag 0F41}.
We apply this only over the affine Noetherian scheme
\(\mathbb A^1_S\).
\item
If \(Z\) is an integral Noetherian scheme, \(W\subseteq Z\)
is a nonempty open subscheme, and \(z\in Z\setminus W\),
there is a morphism from the spectrum of a discrete valuation
ring whose closed point maps to \(z\) and whose generic point
lifts to \(W\):
\href{https://stacks.math.columbia.edu/tag/0CM2}
{The Stacks Project, Lemma 32.15.1, Tag 0CM2}.
These are the only cases used below.  The point \(z\) is not
the generic point of \(Z\), so \(\mathcal O_{Z,z}\) is a
Noetherian local domain which is not a field, as required by the
dominating discrete valuation argument in
\href{https://stacks.math.columbia.edu/tag/00PH}
{Lemma 10.119.13, Tag 00PH}.
No assertion about a prescribed fraction field in the degenerate
case of a point already lying in the open is needed.

\item
The fibre-dimension function of a proper morphism is upper
semicontinuous, and a proper morphism with finite fibres is finite:
\href{https://stacks.math.columbia.edu/tag/0D4I}
{The Stacks Project, Lemma 37.30.5, Tag 0D4I}, and
\href{https://stacks.math.columbia.edu/tag/02LS}
{Lemma 37.44.1, Tag 02LS}.
\item
Schemes of finite presentation, their morphisms and finite diagrams
of equalities descend along inverse limits with affine transition
morphisms and quasi-compact, quasi-separated bases.  Separatedness
also descends after increasing the index.  These are
\href{https://stacks.math.columbia.edu/tag/01ZM}
{The Stacks Project, Lemma 32.10.1, Tag 01ZM}, and
\href{https://stacks.math.columbia.edu/tag/01ZQ}
{Lemma 32.8.6, Tag 01ZQ}, under
\href{https://stacks.math.columbia.edu/tag/081D}
{Situation 32.8.1, Tag 081D}.
Only affine inverse systems occur below.
\item
A unipotent algebraic group over a field admits a closed embedding
in a group of upper unitriangular matrices.  We use the implication
\textup{(i)}\(\Rightarrow\)\textup{(v)} of
\href{https://webusers.imj-prg.fr/~patrick.polo/SGA3/Expo17.pdf}
{SGA 3, Expos\'e XVII, Theorem 3.5}, original pp.~546--547,
retyped printed p.~332, PDF p.~8.  The parameter through an
individual matrix is constructed and verified below.
\end{enumerate}
The geometric inputs are credited to
\cite[Expos\'e XVII, Theorem 3.5 and Appendix III, Proposition 2.1(iii)]
{RaynaudSGA3XVII1970} and
\cite[Tags 023Q, 0F41, 0CM2, 0D4I, 02LS, 01ZM, 01ZQ and 081D]
{StacksPositivePowers2026}.
The coefficient-ring interpolation is proved in full in
Lemma~\ref{lem:generic-integer-values}; the corresponding uniqueness
argument is Theorem~\ref{thm:positive-powers-descent}.

The hypotheses in these inputs will be checked at each application.
In particular, affineness will be obtained for a flat closure of a
graph over a discrete valuation ring; it is not assumed for the
original group over \(S\).

\subsection{Polynomial and affine extension lemmas}

\begin{lemma}[Integer values determine the coefficient ring]
\label{lem:generic-integer-values}
Let \(A\) be a domain containing \(\mathbb Q\), with fraction
field \(K\), and let \(p(T)\in K[T]\).  If \(p(n)\in A\)
for every nonnegative integer \(n\), then \(p\in A[T]\).
\end{lemma}

\begin{proof}
Choose \(d\ge0\) with \(\deg p\le d\); the zero polynomial
permits any such bound.  Interpolation at \(0,\ldots,d\) gives
\begin{equation}
 p(T)=\sum_{i=0}^d p(i)
       \prod_{\substack{0\le j\le d\\j\ne i}}
             \frac{T-j}{i-j}.
 \label{eq:generic-rational-interpolation}
\end{equation}
Indeed both sides have degree at most \(d\), agree at those
\(d+1\) distinct points, and hence are equal over the field \(K\).
Every denominator \(i-j\) is a nonzero integer, and is therefore
a unit in \(A\).  All values \(p(i)\) belong to \(A\), so the
right side belongs to \(A[T]\).  For \(d=0\) the product is empty
and the same formula says \(p(T)=p(0)\).
\end{proof}

We record a separatedness consequence used repeatedly.  Suppose
\(A\) is any domain, \(K=\operatorname{Frac}(A)\), and \(Y/A\)
is separated.  Two \(A\)-morphisms
\(\operatorname{Spec}A[T_1,\ldots,T_r]\to Y\) that agree after
base change to \(K\) are equal.  Their equalizer is a closed
subscheme with an ideal in \(A[T_1,\ldots,T_r]\).  Every element
of that ideal vanishes in \(K[T_1,\ldots,T_r]\), and the latter
localization map is injective.  The ideal is therefore zero.
The same argument applies to a map from an integral scheme that
factors through a closed subscheme on its generic point: the
pulled-back defining ideal is zero, checked on affine opens.
No finite-generation assumption on these ideals is needed.

\begin{lemma}[Extension to an affine target]
\label{lem:generic-affine-extension}
Let \(A\) be a domain containing \(\mathbb Q\), let
\(K=\operatorname{Frac}(A)\), and let \(H=\operatorname{Spec}B\)
be an affine \(A\)-group scheme.  Let \(h\in H(A)\).
Every homomorphism \(v:\mathbb G_{a,K}\to H_K\) with
\(v(1)=h_K\) extends to a homomorphism
\(u:\mathbb G_{a,A}\to H\) with \(u(1)=h\).
The extension is unique.  No finite presentation or flatness of
\(H\) is required in this lemma.
\end{lemma}

\begin{proof}
For \(b\in B\), let \(p_b(T)\in K[T]\) be its pullback under
\(v\).  The homomorphism identity gives
\[
                  p_b(n)=b(h^n)\in A
                  \quad(n\ge0).
\]
Lemma~\ref{lem:generic-integer-values} shows that
\(p_b(T)\in A[T]\) for every individual \(b\).  The resulting
map \(B\to A[T]\) is an \(A\)-algebra homomorphism: its
composite with the injection \(A[T]\hookrightarrow K[T]\) is
the given algebra homomorphism, so addition, multiplication and
the unit are preserved.  It defines a morphism
\(u:\mathbb G_{a,A}\to H\) extending \(v\).

The two maps \(u(T_1+T_2)\) and \(u(T_1)u(T_2)\) agree over
\(K\).  The separatedness observation proves their equality
over \(A\); an affine target is separated over the base.
It also proves \(u(0)=e\) and \(u(1)=h\).  Thus \(u\) is a
group homomorphism.  Two extensions agree over \(K\) and hence
over \(A\) by the same observation.
\end{proof}

\subsection{The discrete valuation case without an affine-target hypothesis}

\begin{lemma}[Extension over a discrete valuation ring]
\label{lem-pp-generic-dvr}
\label{lem:generic-dvr-extension}
Let \(R\) be a discrete valuation ring containing \(\mathbb Q\),
with fraction field \(F\).  Let \(G/R\) be a separated group
scheme of finite presentation, and let \(h\in G(R)\).
Every homomorphism \(v:\mathbb G_{a,F}\to G_F\) with
\(v(1)=h_F\) extends uniquely to an \(R\)-group homomorphism
\(\mathbb G_{a,R}\to G\) with value \(h\) at  \(1\).
\end{lemma}

This is the rational discrete valuation lemma of
\cite[Lemma~8.2]{PositivePowers2026}.

\begin{proof}
\textbf{The flat closure of the graph.}
In the \(R\)-group scheme
\[
                         P=\mathbb G_{a,R}\times_R G,
\]
let \(H\) be the scheme-theoretic closure of the graph of \(v\)
in the generic fibre.  That graph is closed in \(P_F\), because
\(G_F\) is separated.  The scheme \(P\) is Noetherian and of
finite type over the Noetherian ring \(R\), so its closed
subscheme \(H\) is also of finite type.  Its generic fibre is
exactly the graph of \(v\), and is isomorphic to
\(\mathbb G_{a,F}\).

On an affine open of \(P\), the coordinate ring of \(H\) injects
into the coordinate ring of its generic fibre: its defining ideal
is precisely the contraction of the generic graph ideal.
It is therefore torsion-free as an \(R\)-module.
A torsion-free module over a discrete valuation ring is flat.
For instance, it is the filtered union of its finitely generated
submodules, each of which is free over this principal ideal domain;
filtered colimits of flat modules are flat.  Thus \(H/R\) is flat.

The closed subscheme \(H\) is a subgroup scheme of \(P\).
The identity factors through it because it does so over \(F\),
and the map \(R\to F\) is injective.  The inverse morphism
\(H\to P\) factors through \(H\) because the defining ideal
pulls back to zero on the generic fibre and \(H\) is flat over
\(R\).  For multiplication, \(H\times_R H\) is flat over
\(R\), and the product of the two generic graph points again
belongs to the graph.  The same argument makes the product map
factor through \(H\).  On every affine open of a flat
\(R\)-scheme, a function vanishing after inverting a uniformizer
is zero; this is the generic-density assertion just used.
The group identities now restrict from those of \(P\).
Consequently \(H/R\) is a flat, separated group scheme of finite
type with affine generic fibre.

Raynaud's affineness theorem, input \textup{(a)}, applies and
shows that \(H\) is affine.  The section
\[
                            (1,h)\in P(R)
\]
factors through \(H\), since its generic point is in the graph
and \(R\) is a domain.  Apply
Lemma~\ref{lem:generic-affine-extension} to this affine
group and to the generic homomorphism
\[
             \mathbb G_{a,F}\longrightarrow H_F,
             \qquad T\longmapsto(T,v(T)).
\]
We obtain \(w:\mathbb G_{a,R}\to H\) with \(w(1)=(1,h)\).
The first projection of \(w\) is the identity after base change
to \(F\), so it is the identity over \(R\) by separatedness
and generic density.  The second projection is the required
extension of \(v\) to \(G\), and its value at \(1\) is \(h\).
Uniqueness follows from the same generic-density argument.
This proof has imposed no flatness or affineness on \(G\).
\end{proof}

\begin{proof}[Second proof of Lemma~\ref{lem:generic-dvr-extension}]
\textbf{A smooth graph and its projection.}
Form the scheme-theoretic closure \(H\) of the generic graph in
\(P=\mathbb G_{a,R}\times_R G\), exactly as in the first proof.
That construction proves that \(H\) is integral, flat and of finite
presentation over \(R\), and that multiplication, inversion and the
identity restrict to \(H\).  In particular, the first projection
\[
                         p:H\longrightarrow\mathbb A^1_R
\]
is a separated group homomorphism, and \(p_F\) is an isomorphism.
For every \(n\in\mathbb Z\), the section \((n,h^n)\) factors through
\(H\), by the injectivity of \(R\to F\).

All residue fields of \(R\) have characteristic zero.  Cartier's
smoothness theorem for algebraic group schemes, without an
affineness assumption, makes every field fibre of \(H/R\) smooth:
\href{https://stacks.math.columbia.edu/tag/047N}
{The Stacks Project, Lemma 39.8.2, Tag 047N}.
Flatness, finite presentation and smooth fibres imply that \(H/R\)
is smooth, by
\href{https://stacks.math.columbia.edu/tag/01V8}
{Lemma 29.35.3, Tag 01V8}.
For a smooth morphism, the module of differentials is finite locally
free, and its rank is the dimension of the fibre at the point:
\href{https://stacks.math.columbia.edu/tag/02G1}
{Lemma 29.35.12, Tag 02G1}.
The integral scheme \(H\) is connected, so this rank is constant.
It is one on the generic fibre.  Every geometric fibre of \(H/R\)
is therefore a smooth scheme of pure dimension one.

Let \(\overline k\) be an algebraic closure of the residue field of
\(R\).  A smooth curve over \(\overline k\) is regular; its irreducible
components do not meet, since a regular local ring is a domain.
Thus the connected components of \(H_{\overline k}\) are smooth
irreducible curves.  There are finitely many of them, and each is a
translate of the component containing the identity: each component
has a closed \(\overline k\)-point, and translation by that point
identifies it with the identity component.

If \(p_{\overline k}\) were constant on the identity component,
it would be constant on every component, by the group law.  Its
image would then be finite.  However, the specialized sections
\((n,h^n)\) have all the distinct first coordinates \(n\), for
\(n\in\mathbb Z\).  This is impossible in characteristic zero.
Thus \(p_{\overline k}\) is nonconstant on each irreducible curve
component.  Such a map is dominant, and its generic fibre is
zero dimensional: both function fields have transcendence degree
one over \(\overline k\), so their extension is finite.
The fibre over any closed point is a proper closed subset of an
integral Noetherian curve, hence a finite set of points and zero
dimensional.  These are all the points of the affine line over
\(\overline k\).  It follows that all special
geometric fibres of \(p\) are finite.  Its generic fibres are
singletons.  Since \(p\) is of finite type, it is quasi-finite.

\textbf{Zariski's Main Theorem and normality of the base line.}
The target \(\mathbb A^1_R\) is affine.  Zariski's Main Theorem,
\href{https://stacks.math.columbia.edu/tag/05K0}
{The Stacks Project, Lemma 37.43.3, Tag 05K0}, gives
\[
                 H\ \lhook\joinrel\longrightarrow\ T
                   \longrightarrow\mathbb A^1_R,
\]
where the first map is an open immersion and the second is finite.
Replace \(T\) by the scheme-theoretic closure of \(H\).
It remains finite over \(\mathbb A^1_R\); the open subscheme \(H\)
is unchanged; and \(T\) is integral because \(H\) is integral and
schematically dense.  Write \(T=\operatorname{Spec}C\).
The dominant generically isomorphic projection embeds
\[
                         R[T]\subseteq C\subseteq F(T).
\]
Here the variable in \(R[T]\) is the affine-line coordinate.
The algebra \(C\) is finite, hence integral over \(R[T]\).
A discrete valuation ring is a unique factorization domain, so
\(R[T]\) is a unique factorization domain and is integrally closed
in \(F(T)\).  Consequently \(C=R[T]\).  This uses the finite
scheme supplied by Zariski's Main Theorem, without requiring a
finiteness statement about an arbitrary normalization.
Therefore \(p\) itself is an open immersion.

Let \(O\subseteq\mathbb A^1_R\) be its image.  It is an open
subgroup and contains the entire generic fibre.  Its geometric
special fibre is a nonempty open subgroup of
\(\mathbb A^1_{\overline k}\), since it contains the identity.
For any \(a\in\overline k\), the two nonempty open sets
\(O_{\overline k}\) and \(a-O_{\overline k}\) intersect in the
irreducible affine line.  A point of their intersection writes
\(a=b+c\) with \(b,c\in O_{\overline k}\), so
\(a\in O_{\overline k}\).  Thus this open subgroup contains every
closed point and is the entire affine line.  The open immersion
\(p\) is surjective on both fibres over \(\operatorname{Spec}R\),
hence is an isomorphism.

The second projection of \(H\), transported across this
isomorphism, gives the required homomorphism to \(G\).
The section \((1,h)\) fixes its value at one, and generic density
gives uniqueness.  This proof uses neither the affineness theorem
for \(H\) nor any positive-power existence assertion.
Its additional foundations are exactly
\cite[Tags 047N, 01V8, 02G1 and 05K0]{StacksPositivePowers2026}.
\end{proof}

\subsection{Extension over a Noetherian integral affine base}

\begin{lemma}[A finite graph forced by integer translations]
\label{lem:generic-noetherian-extension}
The conclusion of Theorem~\ref{thm:generic-rational-parameters}
for the specified parameter \(v\) holds when
\(S=\operatorname{Spec}A\) and \(A\) is a Noetherian domain
containing \(\mathbb Q\).
\end{lemma}

\begin{proof}
\textbf{Spreading the given parameter.}
Write \(K=\operatorname{Frac}(A)\).
The finite-presentation limit theorem, input \textup{(e)}, applied
to the directed family of principal opens \(\operatorname{Spec}A_f\)
with \(f\ne0\), gives a nonzero \(f\in A\) and a morphism
\[
 v_U:\mathbb G_{a,U}\longrightarrow G_U,
 \qquad U=\operatorname{Spec}A_f,
\]
whose generic fibre is \(v\).  Increasing \(f\), if necessary,
ensures that the finite diagrams for multiplication, identity and
\(v_U(1)=h_U\) hold: these diagrams hold over \(K\), and equality
of morphisms between the finitely presented objects descends by
the same theorem.
Thus \(v_U\) is a homomorphism with the required value.

Put \(X=\mathbb A^1_S=\operatorname{Spec}A[T]\), and let
\(\Gamma\) be the scheme-theoretic closure of the graph of
\(v_U\) in \(X\times_S G\).  The graph over \(U\) will be
denoted by \(W\).  It is a nonempty integral scheme, closed in
\(X_U\times_U G_U\), and its closure \(\Gamma\) is integral.
For example, on each affine open meeting \(W\), the coordinate
ring of the closure injects into the function field of \(W\).
The restricted projection
\begin{equation}
                   \pi:\Gamma\longrightarrow X
 \label{eq:generic-graph-projection}
\end{equation}
is separated and of finite type.  Over \(U\), it identifies
\(W=\Gamma_U\) with \(X_U\), and over \(K\) it is the graph
isomorphism for \(v\).

\textbf{Integer sections and translations.}
For every \(n\in\mathbb Z\), the section
\begin{equation}
             \sigma_n:S\longrightarrow X\times_S G,
             \qquad s\longmapsto(n,h(s)^n)
 \label{eq:generic-integer-graph-sections}
\end{equation}
factors through \(\Gamma\).  It factors through the graph at
the generic point because \(v(n)=h_K^n\).  Pulling back the
closed ideal of \(\Gamma\) to the integral scheme \(S\) therefore
gives the zero ideal, which proves the factorization.

The automorphism
\begin{equation}
      \alpha_n:X\times_S G\longrightarrow X\times_S G,
      \qquad (T,g)\longmapsto(T+n,h^n g)
 \label{eq:generic-integer-translations}
\end{equation}
has inverse \(\alpha_{-n}\).  It preserves \(W\), since
\(v_U(T+n)=h_U^n v_U(T)\), and hence preserves its
scheme-theoretic closure \(\Gamma\).  The projection \(\pi\)
is equivariant for \(\alpha_n\) and the translation
\(T\mapsto T+n\) on \(X\).

\textbf{The graph projection is proper.}
By Nagata compactification, input \textup{(b)}, there is an open
immersion \(\Gamma\hookrightarrow\overline\Gamma\) such that
\(\overline\Gamma\to X\) is proper.  Replacing
\(\overline\Gamma\) by the scheme-theoretic closure of
\(\Gamma\) makes it integral, with \(W\) a dense open subscheme;
the open subscheme \(\Gamma\) and properness over \(X\) are
unchanged.  The schemes here are Noetherian.

Suppose that \(z\in\overline\Gamma\setminus\Gamma\).
The dense open immersion \(W\to\overline\Gamma\) is of finite
type, since the ambient scheme is Noetherian.  By input
\textup{(c)}, choose a discrete valuation ring \(R\), with
fraction field \(F\), and a morphism
\[
            c:\operatorname{Spec}R\longrightarrow\overline\Gamma
\]
whose closed point maps to \(z\) and whose generic point lifts
to \(W\).  The composed map to \(S\) makes \(R\) a
\(\mathbb Q\)-algebra.  The generic point maps to \(U\), so
\(v_U\) induces a full homomorphism
\(v_F:\mathbb G_{a,F}\to G_F\) with \(v_F(1)=h_F\).
Lemma~\ref{lem:generic-dvr-extension} extends it to a
homomorphism \(u_R:\mathbb G_{a,R}\to G_R\).

Let \(a\in R\) be the image of \(T\) under
\(\operatorname{Spec}R\to X\).  The pair
\[
                              (a,u_R(a))
\]
defines a morphism \(\operatorname{Spec}R\to X\times_S G\)
that agrees with \(c\) on the generic graph.  It factors through
\(\Gamma\): the pulled-back defining ideal vanishes over \(F\)
and hence over the domain \(R\).  Composing with
\(\Gamma\hookrightarrow\overline\Gamma\) gives a second
\(X\)-morphism from \(\operatorname{Spec}R\) to
\(\overline\Gamma\) that agrees with \(c\) over \(F\).
The target is separated over \(X\), so these two maps are equal.
Their closed-point image is consequently in \(\Gamma\), contrary
to the choice of \(z\).

There is no boundary point.  The open immersion
\(\Gamma\hookrightarrow\overline\Gamma\) is therefore an
isomorphism, and \(\pi\) is proper.
Its image is closed and contains the dense open \(X_U\), so it
is also surjective.

\textbf{The fibres over integer sections have one point.}
Fix \(s\in S\), \(n\in\mathbb Z\), and a point
\(z\in\Gamma\) with \(\pi(z)=(n,s)\).
If \(z\in W\), the graph description already gives
\(z=\sigma_n(s)\).  Otherwise apply input \textup{(c)} to
\(W\to\Gamma\) and this point \(z\).  It supplies a discrete
valuation ring \(R\), a morphism \(\operatorname{Spec}R\to\Gamma\)
centred at \(z\), and a generic point in \(W\).
Apply the preceding discrete valuation argument to obtain
\(u_R\).  The original map to \(\Gamma\) and the map
\((a,u_R(a))\) agree over \(F\), so they are equal by
separatedness over \(X\).

Now the residue of \(a\) in the residue field \(\kappa_R\)
is \(n\), because the closed point maps to \((n,s)\) in \(X\).
Since \(u_R\) is a group homomorphism and \(u_R(1)=h_R\),
\[
                 u_R(a)_{\kappa_R}
                    =(u_R)_{\kappa_R}(n)=h_{\kappa_R}^{\,n}.
\]
It follows that the image of that closed point in \(\Gamma\)
is \(\sigma_n(s)\), and hence \(z=\sigma_n(s)\).
This proves that the underlying fibre over \((n,s)\) consists
of exactly one point.  It does not assert that the fibre is reduced.
A finite type scheme over a field with this underlying space is
zero dimensional, so
\[
                         \dim\Gamma_{(n,s)}=0.
\]

\textbf{Integer translations eliminate every positive-dimensional fibre.}
By input \textup{(d)}, properness makes
\[
                    D=\{x\in X:\dim\Gamma_x\ge1\}
\]
a closed subset of \(X\).  Equivariance under all \(\alpha_n\)
makes \(D\) stable under every integer translation of \(T\).
For each \(s\), the intersection
\(D_s\subset\mathbb A^1_{\kappa(s)}\) is closed and does not
contain \(0\).  It is therefore a finite closed subset.
After extension to an algebraic closure of \(\kappa(s)\), a
nonempty such subset cannot be invariant under all translations
by integers: a point \(b\) would give the infinitely many distinct
points \(b+n\), because the field has characteristic zero.
Thus \(D_s\) is empty for every \(s\), and \(D\) is empty.

Every fibre of \(\pi\) is zero dimensional and of finite type
over a field, hence has finitely many points.  The proper morphism
\(\pi\) is therefore finite by input \textup{(d)}.

\textbf{Interpolation identifies the finite graph with the affine line.}
Since \(X\) is affine and \(\pi\) is finite, write
\(\Gamma=\operatorname{Spec}B\), with \(B\) a finite
\(A[T]\)-algebra.  The scheme \(\Gamma\) is integral, its
projection is an isomorphism over \(U\), and its generic fibre
is the graph of \(v\).  Consequently the structural maps identify
\begin{equation}
                  A[T]\ \subseteq\ B\ \subseteq\ K[T],
                  \qquad B\otimes_A K=K[T].
 \label{eq:generic-finite-algebra-sandwich}
\end{equation}
The second inclusion uses torsion-freeness over the domain \(A\):
\(B\) is a domain and every nonzero element of \(A\) stays
nonzero because the generic fibre dominates \(\operatorname{Spec}K\).

For \(b\in B\), denote its corresponding polynomial in \(K[T]\)
by \(p_b(T)\).  The section \(\sigma_n\) gives an \(A\)-algebra
map \(B\to A\) whose generic value on \(b\) is \(p_b(n)\).
Thus \(p_b(n)\in A\) for every nonnegative integer \(n\).
Lemma~\ref{lem:generic-integer-values} gives
\(p_b\in A[T]\).  Applying this to every \(b\) in
\eqref{eq:generic-finite-algebra-sandwich} proves
\(B=A[T]\).  Hence \(\pi\) is an isomorphism.
This is the step that avoids any normality hypothesis on \(A\).

The second projection of the resulting graph is a morphism
\(u:\mathbb G_{a,A}\to G\) extending \(v\).
The section \(\sigma_1\) shows \(u(1)=h\).
To check the group law, compare the two morphisms from
\(\operatorname{Spec}A[T_1,T_2]\) given by
\(u(T_1+T_2)\) and \(u(T_1)u(T_2)\).
They agree over \(K\), so separatedness and the injectivity of
\(A[T_1,T_2]\to K[T_1,T_2]\) prove their equality over \(A\).
The identity follows in the same way, or from \(\sigma_0\).
Thus \(u\) is a group homomorphism.  Two extensions agree over
\(K\), so the separatedness observation also proves uniqueness.
\end{proof}

\subsection{Arbitrary integral bases and the geometric generic assertions}

\begin{proof}[Proof of Theorem~\ref{thm:generic-rational-parameters}]
\textbf{Approximation on an arbitrary affine base.}
First let \(S=\operatorname{Spec}A\), where \(A\) is an arbitrary
domain containing \(\mathbb Q\).  Write
\[
       A=\varinjlim_i A_i,\qquad
       K=\varinjlim_i K_i,\qquad K_i=\operatorname{Frac}(A_i),
\]
where the \(A_i\) are the finitely generated \(\mathbb Q\)-subalgebras
of \(A\), ordered by inclusion.  Each \(A_i\) is a Noetherian
domain.  The displayed assertion about the fields holds because
a fraction uses only finitely many elements of \(A\).

By input \textup{(e)}, the scheme \(G\) of finite presentation
descends to a scheme \(G_{i_0}\) of finite presentation over
\(A_{i_0}\).  Its multiplication, inverse and identity morphisms
and the section \(h\) descend after increasing the index.
All their group axioms and section identities are finitely many
equalities between morphisms of finitely presented schemes,
including finite products of \(G_{i_0}\); they hold after a
further increase of the index by the equality assertion of the
same limit theorem.  Thus this is an actual group scheme model
with a section \(h_{i_0}\).  By the separatedness part of input
\textup{(e)}, it can also be taken separated.
For larger indices use its base changes \(G_i,h_i\).

Apply the limit theorem again, now to the fields \(K_i\).
The given morphism \(v:\mathbb G_{a,K}\to G_K\) descends to
\(v_i:\mathbb G_{a,K_i}\to(G_i)_{K_i}\) for some \(i\).
Its homomorphism diagrams and its value at \(1\) are finitely
many equalities, so after increasing \(i\) it is a homomorphism
with \(v_i(1)=(h_i)_{K_i}\).  The schemes and all finite products
in these two applications are quasi-compact and quasi-separated,
as required: they are of finite presentation over affine bases.
The transition morphisms of the base schemes are affine.

Lemma~\ref{lem:generic-noetherian-extension} now provides
\[
                       u_i:\mathbb G_{a,A_i}\longrightarrow G_i,
                       \qquad u_i(1)=h_i.
\]
Base change to \(A\) gives the required homomorphism \(u\),
and its generic fibre is the original \(v\) by construction.
This proves existence on every integral affine \(\mathbb Q\)-base,
without a Noetherian assumption on \(A\).

\textbf{Gluing over the entire scheme.}
For each nonempty affine open \(V\subset S\), its coordinate
ring is a domain with fraction field canonically equal to \(K\).
The affine result therefore supplies a parameter \(u_V\) through
\(h_V\) extending \(v\).  On an overlap \(V\cap V'\), the
two restrictions have the same value \(h\) at \(1\).
The rational uniqueness assertion of
Theorem~\ref{thm:positive-powers-descent}\textup{(ii)} makes them
equal.  That result applies to this overlap without requiring it
to be quasi-compact or quasi-separated.

The \(u_V\) consequently glue to a morphism
\(u:\mathbb G_{a,S}\to G\).  The structure map, group law,
identity and value at \(1\) hold on the corresponding open cover,
so \(u\) is the required \(S\)-group homomorphism with \(u(1)=h\).
No finite subcover is chosen.
If another homomorphism extends \(v\), its value at \(1\)
agrees with \(h\) at the generic point.  Separatedness and the
integrality of \(S\) make these sections equal everywhere.
The same rational uniqueness theorem then makes the two
homomorphisms equal.  This proves the whole exact-extension
assertion for every integral \(\mathbb Q\)-scheme \(S\).

\textbf{Descent of a geometric generic parameter with its exact exponent.}
Let \(\Omega/K\) be the algebraically closed field extension
specifying a geometric generic point.  Suppose that, for a
specified integer \(a>0\), there is a homomorphism
\[
                  v_\Omega:\mathbb G_{a,\Omega}\longrightarrow G_\Omega,
                  \qquad v_\Omega(1)=g_\Omega^a.
\]
The two pullbacks to \(\Omega\otimes_K\Omega\) have the same
value at \(1\).  This tensor product is a \(\mathbb Q\)-algebra;
it need not be a field or a domain.  The rational uniqueness part
of Theorem~\ref{thm:positive-powers-descent} nevertheless applies,
and makes the two pullbacks equal.

The field extension \(\operatorname{Spec}\Omega\to\operatorname{Spec}K\)
is faithfully flat and quasi-compact.  Effective fpqc descent of
scheme morphisms therefore descends \(v_\Omega\) to
\(v_K:\mathbb G_{a,K}\to G_K\).
Its structure map, multiplication, identity and value at \(1\)
can be checked after this faithfully flat cover, by the injectivity
part of that same descent theorem.  Thus \(v_K\) is a group
homomorphism and \(v_K(1)=g_K^a\).
Apply the exact-extension assertion just proved to \(h=g^a\).
The resulting parameter over \(S\) has value \(g^a\), with the
same exponent \(a\); no additional power or dilation is taken.
It is unique by rational uniqueness.  This argument works for
every exponent witnessing the geometric generic condition.

\textbf{A geometric unipotent subgroup gives exponent one.}
Suppose that \(g_\Omega\) belongs to a unipotent algebraic
subgroup \(H\subseteq G_\Omega\).  By input \textup{(f)},
choose a closed embedding of \(H\) into the upper unitriangular
matrices of some size \(N\).  Write the image of \(g_\Omega\)
as \(M=I+Q\), with \(Q^r=0\) for some \(r\ge1\).
Define the matrix polynomial
\begin{equation}
                P(T)=\sum_{j=0}^{r-1}\binom Tj Q^j
                \quad\text{over }\Omega[T].
 \label{eq:generic-unipotent-matrix-parameter}
\end{equation}
The binomial polynomials have coefficients in \(\mathbb Q\).
The matrix is upper unitriangular, hence gives a morphism
\(\mathbb A^1_\Omega\to\operatorname{GL}_{N,\Omega}\).
At every nonnegative integer \(n\), the ordinary binomial formula
gives \(P(n)=M^n\), which belongs to \(H(\Omega)\).

The defining ideal of the closed subgroup \(H\) in
\(\operatorname{GL}_{N,\Omega}\) pulls back to polynomials
in \(\Omega[T]\), since the determinant of \(P(T)\) is \(1\).
Every such polynomial vanishes at all nonnegative integers.
The field has characteristic zero, so these are infinitely many
distinct points; the polynomial is zero.  Hence \(P\) factors
scheme-theoretically through \(H\).

Every matrix entry of
\(P(T_1+T_2)-P(T_1)P(T_2)\) is a polynomial in
\(\Omega[T_1,T_2]\) that vanishes at every pair of nonnegative
integers, because \(M^{n+m}=M^nM^m\).
Fixing one integer variable first proves that all coefficients
in the other variable vanish at every integer, and then the
one-variable root bound proves they are zero.  Thus
\[
                  P(T_1+T_2)=P(T_1)P(T_2),\qquad P(0)=I.
\]
The induced morphism \(\mathbb G_{a,\Omega}\to H\to G_\Omega\)
is consequently a group homomorphism, and \(P(1)=M\) makes
its value at \(1\) equal to \(g_\Omega\).
The preceding geometric descent and extension argument applies
with \(a=1\).  If \(M=I\), formula
\eqref{eq:generic-unipotent-matrix-parameter} is the allowed
constant parameter.  This completes every assertion of the theorem.
\end{proof}

\subsection{Field values, specialization and the existence reduction}

\begin{lemma}[Unipotent elements over a field]
\label{lem-pp-generic-field}
\label{lem:generic-unipotent-field-values}
Let \(k\) be a field, \(H/k\) a separated group scheme of finite
type, and \(h\in H(k)\).  Suppose that over an algebraic closure
\(\overline k\), the point \(h\) belongs to a unipotent algebraic
subgroup of \(H_{\overline k}\).
If \(\operatorname{char}k=0\), there is a unique homomorphism
\(v:\mathbb G_{a,k}\to H\) with \(v(1)=h\).
If \(\operatorname{char}k=p>0\), then \(h\) has \(p\)-power order.
In either characteristic, an element with a positive power of
this kind is quasi-unipotent.
\end{lemma}

The complete field assertion is in \cite[Lemma~8.1]{PositivePowers2026}.

\begin{proof}
Embed the unipotent subgroup over \(\overline k\) into an upper
unitriangular group, using input \textup{(f)}, and write the image
of \(h\) as \(I+N\), with \(N^d=0\).
In characteristic zero set
\[
                         V(T)=\sum_{j=0}^{d-1}\binom TjN^j.
\]
At every nonnegative integer \(n\), this matrix is \((I+N)^n\).
Each defining equation of the closed unipotent subgroup therefore
vanishes after substitution of \(V(T)\), because the resulting
polynomial vanishes at infinitely many distinct integers.
The same polynomial argument on the integer-pair grid gives
\(V(T+U)=V(T)V(U)\), and \(V(0)=I\), \(V(1)=I+N\).
This is an actual homomorphism into that subgroup, hence into
\(H_{\overline k}\).

The two pullbacks to \(\overline k\otimes_k\overline k\) have
the same value at one.  The rational uniqueness assertion of
Theorem~\ref{thm:positive-powers-descent}\textup{(ii)} makes them
equal.  The faithfully flat affine cover
\(\operatorname{Spec}\overline k\to\operatorname{Spec}k\)
then descends the morphism, its homomorphism identity and its
value to \(k\), by Tag 023Q.  That same uniqueness assertion
proves uniqueness over \(k\).

In characteristic \(p\), choose \(b\) with \(p^b\ge d\).
The binomial formula in characteristic \(p\) gives
\((I+N)^{p^b}=I+N^{p^b}=I\).  Faithfulness of the embedding
and faithfully flat descent of equality yield \(h^{p^b}=e\)
over \(k\).  If an element \(g\) has a positive power \(g^a\)
of the stated kind, in characteristic zero it has an additive
parameter through that power.  In characteristic \(p\), the
further power \(g^{ap^b}=e\) has the constant parameter.
These are exactly the required quasi-unipotent witnesses.
\end{proof}

\begin{lemma}[Specialization of a specified generic parameter]
\label{lem-pp-generic-specialization}
\label{lem:generic-parameter-specialization}
Let \(S\) be an integral Noetherian \(\mathbb Q\)-scheme with
function field \(K\), let \(G/S\) be separated and of finite
presentation, and let \(h\in G(S)\).
If a homomorphism \(v:\mathbb G_{a,K}\to G_K\) satisfies
\(v(1)=h_K\),
then \(h_s\) admits an additive parameter over \(\kappa(s)\)
for every point \(s\in S\).
\end{lemma}

This specialization assertion is in \cite[Lemma~8.3]{PositivePowers2026}.

\begin{proof}
At the generic point use \(v\).
At any other point, \(\mathcal O_{S,s}\) is a Noetherian local
domain which is not a field and has fraction field \(K\).
There is a discrete valuation ring \(R\subset K\), with fraction
field exactly \(K\), dominating \(\mathcal O_{S,s}\):
\href{https://stacks.math.columbia.edu/tag/00PH}
{The Stacks Project, Lemma 10.119.13, Tag 00PH}.
The resulting morphism \(\operatorname{Spec}R\to S\) sends its
closed point to \(s\), and induces a residue field extension
\(\kappa(s)\subseteq\kappa_R\).

Pull back \(G\) and \(h\) to \(R\).
Lemma~\ref{lem:generic-dvr-extension} extends \(v\) to a
homomorphism over \(R\) with value \(h_R\) at one.
Its special fibre is a parameter through \(h_s\) after the field
extension to \(\kappa_R\).
For its two pullbacks to
\(\kappa_R\otimes_{\kappa(s)}\kappa_R\), rational uniqueness
applies and gives equality.  Effective fpqc descent therefore
produces a homomorphism over \(\kappa(s)\), with value \(h_s\).
Base change supplies the parameter at every geometric point
above \(s\).  Neither regularity nor a dimension bound on \(S\)
has been used.
\end{proof}

\begin{proposition}[Exactification of a positive-power parameter]
\label{prop:generic-parameter-exactification}
Let \(S\) be an integral \(\mathbb Q\)-scheme with function field
\(K\), let \(G/S\) be a separated group scheme, and let
\(h\in G(S)\).  Suppose that \(v:\mathbb G_{a,K}\to G_K\)
is a homomorphism with \(v(1)=h_K\).
If for some \(b>0\) a homomorphism
\(f:\mathbb G_{a,S}\to G\) satisfies \(f(1)=h^b\), then
\begin{equation}
                         u(T)=f(T/b)
 \label{eq:generic-parameter-exactification}
\end{equation}
is the unique homomorphism extending \(v\), and \(u(1)=h\).
No finite-presentation or compactness assumption is needed in this
reduction.
\end{proposition}

\begin{proof}
The homomorphisms \(f_K(T)\) and \(v(bT)\) have the same value
\(h_K^b\) at \(T=1\).  Rational uniqueness makes them equal.
The integer \(b\) is invertible on the \(\mathbb Q\)-scheme \(S\),
so the displayed formula defines an \(S\)-group homomorphism and
satisfies \(u_K(T)=v(T)\).
The sections \(u(1)\) and \(h\) agree over \(K\).
Their closed equality ideal is zero on the integral scheme \(S\),
so separatedness gives \(u(1)=h\).
Any other extension has the same value at one by this argument,
and rational uniqueness gives equality.

The specified generic parameter is essential: existence of a
parameter through \(h^b\), by itself, does not identify the value
\(f(1/b)\) with the prescribed section \(h\).
\end{proof}

The specialization lemma and the exactification proposition also give the following route to the Noetherian case.
Theorem~\ref{thm:positive-power-existence} establishes positive-power
existence for a fibrewise quasi-unipotent section of a separated
finitely presented group scheme over a Noetherian \(\mathbb Q\)-scheme.
Lemma~\ref{lem:generic-parameter-specialization} verifies that
hypothesis for the section \(h\).  Positive-power existence then
supplies \(b,f\), and
Proposition~\ref{prop:generic-parameter-exactification} supplies
the exact extension of the prescribed \(v\).
The finite-presentation approximation and unrestricted gluing in
the proof of Theorem~\ref{thm:generic-rational-parameters} remove
Noetherianity without any further use of positive-power existence.
This is the specialization-and-rescaling reduction in
\cite[\S8, proof of Theorem~F]{PositivePowers2026}.
The direct graph proof above establishes the theorem independently
of Theorem~\ref{thm:positive-power-existence}.

\begin{remark}[The regular-curve proof]
\label{rem-pp-generic-curve}
\label{rem:generic-regular-curve-extension}
If \(S\) is an integral regular Noetherian curve over \(\mathbb Q\),
every nongeneric local ring \(\mathcal O_{S,s}\) is a discrete
valuation ring, by
\href{https://stacks.math.columbia.edu/tag/00PD}
{The Stacks Project, Lemma 10.119.7, Tag 00PD}.
Apply Lemma~\ref{lem:generic-dvr-extension} to extend \(v\) over
each such local ring.
Finite presentation spreads the local morphism to a neighbourhood
of \(s\).  The finitely many homomorphism and value identities
also spread after shrinking, by Tag 01ZM.
The resulting morphism has generic fibre \(v\), because its
restriction to the local ring has that generic fibre.
Spread \(v\) itself to a nonempty open neighbourhood of the
generic point in the same way.
These neighbourhoods cover \(S\).  The parameters agree on every
overlap by rational uniqueness, since they have the same value
\(h\) at one, and they glue to the required global homomorphism.
This gives a proof in the regular-curve case using only the
discrete valuation lemma, spreading and uniqueness.
For arbitrary integral bases, the specialization-and-rescaling
route of \cite[Remark~8.4]{PositivePowers2026}
uses Theorem~\ref{thm:positive-power-existence} after
proving specialization.  It is the second route
described above; the direct graph proof of
Theorem~\ref{thm:generic-rational-parameters} has no such dependency.
\end{remark}

\subsection{Why the graph and the exact generic value matter}

\begin{example}[The cyclic closure need not be a flat subgroup]
\label{ex-pp-generic-cyclic}
\label{ex:generic-cyclic-closure}
Let \(A=\mathbb Q[\epsilon]/(\epsilon^2)\) and let
\(g=1+\epsilon\in\mathbb G_m(A)\).
Writing \(y=x-1\), the coordinate ring of \(\mathbb G_{m,A}\) is
\(A[y,(1+y)^{-1}]\).
Since \(g^n=1+n\epsilon\), evaluation on the \(n\)-th section
takes \(y\) to \(n\epsilon\).
The common kernel of these evaluations for \(n\in\mathbb Z\) is
\[
                              (y^2,\epsilon y).
\]
Indeed, modulo \(y^2\), each element has a unique expression
\(a+by\) with \(a,b\in A\).  Its values vanish for all integers
if and only if \(a=0\) and \(\epsilon b=0\), equivalently
\(a=0\) and \(b\in(\epsilon)\).
This proves the claimed ideal scheme-theoretically.

The quotient \(B=A[y]/(y^2,\epsilon y)\) is not flat over \(A\).
The class of \(y\) is killed by \(\epsilon\) and is not in
\(\epsilon B\).  A flat \(A\)-module \(M\) must satisfy
\(\ker(\epsilon:M\to M)=\epsilon M\):
tensoring the injection \((\epsilon)\hookrightarrow A\) with
\(M\), and identifying \((\epsilon)\otimes_A M\) with
\(M/\epsilon M\), gives precisely that condition.

The closure is not a subgroup scheme either.  In the multiplicative
Hopf algebra,
\[
                   \Delta y=y\otimes1+1\otimes y+y\otimes y.
\]
Modulo the proposed ideal in both factors, its square is
\[
                             \Delta(y^2)=2y\otimes y\ne0.
\]
For the last nonvanishing, reduce further modulo \(\epsilon\);
the image is \(2yz\) in
\(\mathbb Q[y,z]/(y^2,z^2)\).
Thus the proposed defining ideal is not a Hopf ideal.
Nevertheless \(T\mapsto1+\epsilon T\) is an exact additive
parameter through \(g\), because
\((1+\epsilon T)(1+\epsilon U)=1+\epsilon(T+U)\).
The discrete valuation graph argument proves flatness before
restricting the group law, and does not use this cyclic-closure
construction.
\end{example}

\begin{example}[Non-flat targets and the need for the specified value]
\label{ex-pp-generic-nonflat}
\label{ex:generic-nonflat-target-exactness}
Over \(A=\mathbb Q[z]\), let
\[
                         H=\operatorname{Spec}A[x]/(zx)
\]
with its additive group law.
The element \(x\) is nonzero in the coordinate ring and is
annihilated by the nonzero element \(z\in A\); hence \(H/A\) is
not flat.  Every \(A\)-section of \(H\) has \(x=0\), since
\(A\) is a domain.  Its generic fibre is the trivial group,
while its fibre over \(z=0\) is an additive line.

For \(G=\mathbb G_{a,A}\times_A H\), the section \((1,0)\)
has the nonconstant parameter \(T\mapsto(T,0)\).
The fibre dimension of \(G\) is one away from \(z=0\) and two
over \(z=0\).  Thus exact extension of the given generic parameter
does not impose flatness on the target, and does not give a lift
of every special-fibre point to a section.

For a separate exact-value issue, the element \(-1\in\mathbb G_m(\mathbb Q)\)
has a constant additive parameter through its square, but has no
parameter through itself.  A morphism
\(\mathbb A^1_{\mathbb Q}\to\mathbb G_{m,\mathbb Q}\) is represented
by a unit of \(\mathbb Q[T]\), hence by a nonzero constant.
If it is a group homomorphism, its value at zero is one, so it is
the constant identity homomorphism.  This proves the assertion and
explains why the specified generic witness in the theorem cannot
be replaced by the mere existence of an interpolable power.
\end{example}
\space
\section{Integer dilation and arithmetic boundaries}
\label{sec:generic-arithmetic-boundaries}

The three results in this section are \cite[Lemma~8.5 and Examples~8.7 and~8.8]{PositivePowers2026}.
They distinguish two effects: clearing denominators over a fixed
domain and choosing one exponent over an entire base.
Throughout, an additive parameter through \(g^m\) means a
group-scheme homomorphism from \(\mathbb G_a\) with value \(g^m\)
at one.

\subsection{Pointed dilation over a domain}

\begin{lemma}[Pointed dilation over a domain]
\label{lem-pp-generic-dilation}
\label{lem:generic-domain-pointed-dilation}
Let \(A\) be a characteristic-zero domain, let \(G/A\) be separated
and of finite presentation, and suppose an affine open
\(V\subset G\) contains the identity section.
If \(N>0\) and
\(f:\mathbb A^1_{A[1/N]}\to G_{A[1/N]}\) has \(f(0)=e\),
then for some \(k\ge0\) the map \(f(N^kT)\) extends to a pointed
morphism \(F:\mathbb A^1_A\to G\).
If \(f\) is a homomorphism, then so is \(F\).
\end{lemma}

\begin{proof}
\textbf{One principal neighbourhood of the zero section.}
Put \(A_N=A[1/N]\) and
\[
                         U=f^{-1}(V_{A_N})
                              \subseteq\operatorname{Spec}A_N[T].
\]
Since \(f(0)=e\) and the identity section factors through \(V\),
the whole zero section is contained in \(U\).
Choose an ideal \(J\subseteq A_N[T]\) defining the closed
complement of \(U\).  This complement is disjoint from \(V(T)\),
so \(J+(T)=A_N[T]\).  Thus there exists \(Q(T)\in J\) with
\[
                              Q(0)=1,
                 \qquad D(Q)\subseteq U.
\]
No finite generation of \(J\) is needed: the equality of ideals
gives a single expression for one, involving only finitely many
elements.

\textbf{A finite set of coordinates and a uniform substitution.}
Write \(V=\operatorname{Spec}B\).
The scheme \(G\) is quasi-separated, since it is separated over
the affine scheme \(\operatorname{Spec}A\).
The affine open immersion \(V\to G\) is quasi-compact: its
intersection with every affine open of \(G\) is quasi-compact.
An open immersion is locally of finite presentation and separated.
It follows that \(V\to G\), and hence \(V\to\operatorname{Spec}A\),
is of finite presentation.
In particular \(B\) has finitely many algebra generators
\(x_1,\ldots,x_r\).

The restricted morphism on \(D(Q)\) pulls each generator back to
\[
                  f^*(x_j)=\frac{P_j(T)}{Q(T)^{d_j}},
       \qquad P_j(T)\in A_N[T],\quad d_j\ge0.
\]
Evaluation at zero is defined because \(Q(0)=1\), and gives
\[
                              P_j(0)=e^*(x_j)\in A.
\]
For the finitely many nonconstant coefficients of \(Q\) and
all \(P_j\), write each coefficient as \(a/N^c\), with
\(a\in A\) and \(c\ge0\).
A coefficient of \(T^\ell\), \(\ell\ge1\), is multiplied by
\(N^{k\ell}\) under \(T\mapsto N^kT\).
Choose \(k\) so that \(k\ell\ge c\) for every coefficient of a
\(P_j\), and \(k\ell\ge c+1\) for every nonconstant coefficient
of \(Q\).
There are only finitely many inequalities.  Then
\begin{equation}
 \begin{gathered}
 q(T):=Q(N^kT)\in A[T],\qquad q(0)=1,\qquad
 q\equiv1\pmod{NA[T]},\\
 P_j(N^kT)\in A[T].
 \end{gathered}
 \label{eq:generic-domain-dilation-integrality}
\end{equation}
When \(N=1\), the original morphism is already defined over \(A\);
one may take \(k=0\).  The same construction also works, since
the congruence modulo the unit ideal imposes no condition.

\textbf{Relations and gluing.}
Send \(x_j\) to \(P_j(N^kT)/q(T)^{d_j}\) in \(A[T,1/q]\).
Every algebraic relation among the \(x_j\) maps to zero after
inverting \(N\), because over \(A_N\) these are the coordinates
of the given morphism composed with multiplication by \(N^k\).
The map
\[
                    A[T,1/q]\longrightarrow A_N[T,1/q]
\]
is injective.  Indeed \(A\) is a domain, \(N\ne0\), and \(q\ne0\)
because \(q(0)=1\).  Every relation is therefore already zero
in \(A[T,1/q]\).
This gives an \(A\)-algebra homomorphism \(B\to A[T,1/q]\),
hence a morphism \(D(q)\to V\).

On \(D(N)\subseteq\mathbb A^1_A\), keep the original morphism
\(f(N^kT)\).  On the intersection \(D(Nq)\), the two morphisms
agree by their construction on the same coordinates.
The congruence in
\eqref{eq:generic-domain-dilation-integrality} says that
\(q=1+Nr(T)\) for some \(r(T)\in A[T]\).  Hence
\[
                              D(q)\cup D(N)=\mathbb A^1_A.
\]
The two morphisms glue to \(F:\mathbb A^1_A\to G\).
The zero section is in \(D(q)\), and its coordinate values there
are exactly \(e^*(x_j)\).  Thus \(F(0)=e\).

\textbf{The homomorphism identity.}
Suppose \(f\) is a homomorphism.  Let \(K=\operatorname{Frac}A\).
Since \(N\ne0\), the generic restriction of \(F\) is
\(f_K(N^kT)\), a homomorphism.
The two maps from \(\operatorname{Spec}A[T,U]\) to \(G\)
given by \(F(T+U)\) and \(F(T)F(U)\) therefore agree over \(K\).
Their equalizer is closed because \(G/A\) is separated.
Its defining ideal becomes zero in \(K[T,U]\), and
\(A[T,U]\hookrightarrow K[T,U]\) is injective.
The ideal is zero, so the homomorphism identity holds everywhere.
Together with \(F(0)=e\), this proves that \(F\) is a group
homomorphism.
\end{proof}

The coefficient argument is Grothendieck's affine dilation method,
cote~140-4, scans~14--16 (folios~654 verso--655 verso),
Section~50.2, equations~(21)--(25) and the following corollary
\cite{GrothCote140-4}.
For a finite-type algebra \(B\) and a map \(B[1/N]\to A[1/N][T]\),
substitution by a sufficiently large power of \(N\) puts every
nonconstant coefficient of the images of a finite set of generators
in \(A\).  Their constant coefficients must already belong to \(A\);
the extended value at zero supplies precisely that condition.
The argument above applies this calculation in an affine chart and
glues the chart to \(D(N)\).

In the domain argument, injective localizations remove all relation
and group-law errors directly.
The integer-dilation construction over arithmetic curves, with its full statement and proof, is Proposition~\ref{prop:lm8-integer-curves}.

\subsection{An arithmetic parameter whose least exponent is two}

\begin{example}[A necessary arithmetic power]
\label{ex-pp-generic-arithmetic}
\label{ex:generic-arithmetic-least-power}
Over \(\mathbb Z\) consider
\[
 \begin{gathered}
 G=\operatorname{Spec}\mathbb Z[x,y]/(2y-x(x-1)),\qquad g=(1,0),\\
 (x,y)(x',y')=(x+x',\,y+y'+xx').
 \end{gathered}
\]
The identity is \((0,0)\) and inversion is
\((x,y)\mapsto(-x,y+x)\).
The coordinate ring is free with basis \(1,x\) over \(\mathbb Z[y]\),
using the monic relation \(x^2-x-2y\).
Thus \(G/\mathbb Z\) is flat, affine and finitely presented.
Its generic fibre is \(\mathbb G_{a,\mathbb Q}\) via \(x\),
and \(g\) is generically unipotent.

For every integer \(n\),
\[
                              g^n=\left(n,\binom n2\right).
\]
In characteristic two, \(g^2=(0,1)\ne e\), and
\(g^{2m}=(0,1)\) for every odd \(m\).
Every value at one of a homomorphism from
\(\mathbb G_{a,\mathbb F_2}\) is killed by two.
Thus no odd positive power of \(g\) admits a parameter.
On the other hand,
\[
                             u(T)=(2T,\,2T^2-T)
\]
satisfies the defining relation and the displayed group law,
with \(u(1)=g^2\).
The least positive exponent is exactly two.
All these assertions remain true over \(\mathbb Z_{(2)}\).
\end{example}

\begin{proof}
\textbf{The group scheme and flatness.}
Let \(r(x,y)=2y-x(x-1)\).
Substitution into multiplication gives the polynomial identity
\[
 r(x+x',\,y+y'+xx')=r(x,y)+r(x',y').
\]
It therefore defines a morphism \(G\times G\to G\) over \(\mathbb Z\).
Substitution into inversion gives
\[
                       r(-x,y+x)=r(x,y).
\]
Both parenthesizations of a triple product have first coordinate
\(x+x'+x''\) and second coordinate
\[
                         y+y'+y''+xx'+xx''+x'x'',
\]
so multiplication is associative as a morphism of schemes.
The identity is immediate from the formula.
The product of \((x,y)\) and \((-x,y+x)\) has second coordinate
\(2y+x-x^2=r(x,y)\), hence is \((0,0)\) on \(G\).
The multiplication formula is symmetric, so this is a two-sided inverse.
This proves all the group identities over the integer base.

Division by the monic polynomial \(x^2-x-2y\) shows that every
coordinate class has a unique expression \(a(y)+xb(y)\).
Thus the coordinate ring is free of rank two over \(\mathbb Z[y]\),
and is in particular a free \(\mathbb Z\)-module.
This proves flatness.  Affineness and finite presentation follow
from the displayed coordinate ring.
After tensoring with \(\mathbb Q\), the coordinate \(y\) is
\(x(x-1)/2\).  Projection to \(x\) is a scheme isomorphism with
the affine line, and its multiplication is addition.  The point
\(g\) corresponds to one in the additive group.

\textbf{All integer powers and the obstruction modulo two.}
The polynomial identity
\[
          \binom{n+m}{2}=\binom n2+\binom m2+nm
\]
holds for all integers \(n,m\).
It shows that \(n\mapsto(n,\binom n2)\) is a homomorphism from
\(\mathbb Z\) to \(G(\mathbb Z)\), taking one to \(g\).
This proves the asserted power formula, including negative integers.
For an odd integer \(m\), reduction modulo two gives
\[
 g^{2m}=\left(0,\overline{m(2m-1)}\right)=(0,1)\ne(0,0).
\]
The last inequality holds already as distinct \(\mathbb F_2\)-points
of the affine scheme \(G_{\mathbb F_2}\).

If a homomorphism over \(\mathbb Z\), or over \(\mathbb Z_{(2)}\),
had value \(g^m\) at one, its reduction modulo two would satisfy
\[
                 (g^m)^2=u(1)^2=u(1+1)=u(0)=e.
\]
For odd \(m\) this contradicts the preceding computation.
Thus every admissible positive exponent is even.

\textbf{The exponent two is achieved.}
The proposed morphism satisfies
\[
                   2(2T^2-T)=(2T)(2T-1).
\]
Its multiplication identity reduces to
\[
 2(T+U)^2-(T+U)
   =(2T^2-T)+(2U^2-U)+(2T)(2U),
\]
an identity in \(\mathbb Z[T,U]\).
Also \(u(0)=e\) and
\[
                           u(1)=(2,1)=g^2.
\]
It is consequently an actual group-scheme homomorphism, so the
least positive exponent is two.
All displayed identities persist after base change to
\(\mathbb Z_{(2)}\); the same free basis proves flatness there,
and the same special fibre proves the same obstruction.
\end{proof}

\subsection{Failure of a uniform exponent on a non-quasi-compact base}

\begin{example}[Quasi-compactness cannot be dropped in mixed characteristic]
\label{ex-pp-generic-nonqc}
\label{ex:generic-arithmetic-nonquasicompact}
Put \(R=\mathbb Z_{(2)}\).
Glue countably many copies \(S_i=\operatorname{Spec}R\), indexed
by \(i\ge1\), along their common generic open
\(\operatorname{Spec}\mathbb Q=D(2)\) by the identity.
The resulting scheme \(S\) is integral, regular, locally Noetherian,
one dimensional and quasi-separated.  It is not quasi-compact.

For \(d\ge1\), put
\[
                 B_d=R\left[\binom X1,\ldots,\binom Xd\right]
                       \subseteq\mathbb Q[X].
\]
This is a finitely presented, flat \(R\)-algebra, with a Hopf
algebra structure induced by
\[
 \begin{gathered}
 \binom{X+Y}{j}=\sum_{a+b=j}\binom Xa\binom Yb,\\
 \binom{-X}{j}=(-1)^j\binom{X+j-1}{j}.
 \end{gathered}
\]
Its generic fibre is \(\mathbb Q[X]\).
On \(S_i\), take \(G_i=\operatorname{Spec}B_{2^i}\) and the
section defined by evaluation at \(X=1\).
The generic fibres and sections identify, and gluing gives an
affine, separated, flat and finitely presented \(S\)-group scheme
\(G\) with a section \(g\) whose generic value is one in
\(\mathbb G_{a,\mathbb Q}\).

There is no integer \(m>0\) and homomorphism
\(u:\mathbb G_{a,S}\to G\) with \(u(1)=g^m\).
Indeed, its generic coordinate would be \(X=mT\), and on chart
\(i\) the pullback of \(\binom X{2^i}\) would have to be
\(\binom{mT}{2^i}\in R[T]\).  Its linear coefficient is
\[
                             (-1)^{2^i-1}\frac{m}{2^i},
\]
forcing \(v_2(m)\ge i\) for every \(i\), which is impossible.
Each separate chart admits a parameter through a positive power:
one may use \(X=d!T\) when \(d=2^i\).
Thus there is a local exponent on every chart, but no single
positive exponent over the whole base.
\end{example}

\begin{proof}
\textbf{The base scheme.}
The identity identifications of the generic open satisfy the
gluing cocycle, so they define a scheme with the prescribed open
charts \(S_i\).  Each chart is a regular Noetherian scheme of
dimension one.  These properties of local rings give regularity,
local Noetherianity and dimension one for \(S\).
Each chart is reduced, and their common generic point is dense
in every chart and hence in \(S\).  Thus \(S\) is integral.
For distinct charts the intersection is
\(\operatorname{Spec}\mathbb Q\), an affine scheme.
The affine-cover criterion therefore gives quasi-separatedness.
The chart cover has no finite subcover, because the closed point
of \(S_i\) lies in no other chart.  Hence \(S\) is not quasi-compact.

\textbf{The finite-type binomial Hopf algebras.}
The ring \(B_d\) is generated by finitely many elements over the
Noetherian ring \(R\), so it is finitely presented.
It is torsion-free as an \(R\)-module, being an \(R\)-submodule
of \(\mathbb Q[X]\).
Since \(R\) is a discrete valuation ring, torsion-freeness implies
flatness, for instance by expressing it as the filtered union of
its finitely generated free submodules.
Moreover,
\[
                             B_d\otimes_R\mathbb Q=\mathbb Q[X],
\]
because \(X=\binom X1\) is among the generators.

The addition identity for binomial polynomials follows by evaluating
at all pairs of nonnegative integers, where it is the usual
coefficient formula for \((1+Z)^{a+b}\), and then using the
polynomial identity principle in two variables over \(\mathbb Q\).
For \(j\le d\), every index in its right side is at most \(d\),
so that right side belongs to \(B_d\otimes_R B_d\).
For \(j\ge1\), the inversion identity follows directly from
\[
 \binom{-X}{j}
   =\frac{(-X)(-X-1)\cdots(-X-j+1)}{j!}
   =(-1)^j\binom{X+j-1}{j}.
\]
Applying the addition identity to \(X+(j-1)\) expresses the last
binomial as
\[
                  \binom{X+j-1}{j}
                    =\sum_{a=0}^{j}\binom Xa\binom{j-1}{j-a}.
\]
Its coefficients are integers, so inversion preserves \(B_d\).
The counit is evaluation at zero, and also preserves \(R\).

Finite tensor powers of \(B_d\) are flat over \(R\), and hence
inject into their rationalizations.
They identify there with subalgebras of
\(\mathbb Q[X_1,\ldots,X_r]\).
Consequently the addition and inversion formulas define algebra
maps on \(B_d\), and all Hopf identities follow from their valid
polynomial identities after rationalization, by injectivity.
This produces the asserted affine flat group scheme over \(R\).

\textbf{Gluing the group and its section.}
Evaluation at any integer \(n\) maps every \(\binom Xj\) to an
integer, hence defines an \(R\)-point of \(\operatorname{Spec}B_d\).
The Hopf addition formula shows that these points add their
integer arguments.  In particular, the \(m\)-th power of the
point at one is the point at \(m\).

On the overlap of two charts, both Hopf algebras become
\(\mathbb Q[X]\), with the same additive coproduct and the same
point at one.  Their identifications are compatible on all
triple intersections.  Thus the schemes, group operations and
sections glue to \(G/S\) and \(g\).
Affineness of a morphism is local on the base; the morphism
\(G\to S\) is therefore affine, hence separated and quasi-compact.
It is also quasi-separated.  Flatness and local finite
presentation are local on the base and hold on every chart.
Thus \(G\to S\) is flat and of finite presentation, including
its required relative quasi-compactness, despite the infinite
cover and the non-quasi-compact base.

\textbf{The obstruction applies to every positive exponent.}
Suppose \(u\) has value \(g^m\), with \(m>0\).
Over the generic point, identify \(G_{\mathbb Q}\) with
\(\mathbb G_{a,\mathbb Q}\) using \(X\).
The maps \(u_{\mathbb Q}\) and \(T\mapsto mT\) are
homomorphisms with the same value at one.
The rational uniqueness statement of
Theorem~\ref{thm:positive-powers-descent}\textup{(ii)}
therefore makes them equal.
On chart \(i\), the algebra map of \(u\) takes
\(\binom X{2^i}\) to an element of \(R[T]\).
Its rationalization is necessarily \(\binom{mT}{2^i}\).

For any \(d\ge1\), its linear coefficient is computed exactly by
taking the linear term from the first factor:
\begin{equation}
 [T]\binom{mT}{d}
   =\frac{m(-1)(-2)\cdots(-(d-1))}{d!}
   =(-1)^{d-1}\frac{m}{d}.
 \label{eq:generic-arithmetic-binomial-linear-coefficient}
\end{equation}
For \(d=1\), the empty product gives the same formula.
Putting \(d=2^i\), membership in \(R[T]\) implies
\(m/2^i\in\mathbb Z_{(2)}\), equivalently \(v_2(m)\ge i\).
A nonzero integer has finite \(2\)-adic valuation, so these
inequalities for all \(i\ge1\) are impossible.

\textbf{Each chart has a genuine local parameter.}
Fix \(d\).  For every \(1\le j\le d\),
\begin{equation}
             \binom{d!T}{j}
                 =\frac{d!}{j!}\,T
                      \prod_{a=1}^{j-1}(d!T-a)\in\mathbb Z[T],
 \label{eq:generic-arithmetic-local-binomial-parameter}
\end{equation}
because \(j!\) divides \(d!\).
Substitution \(X\mapsto d!T\) in \(\mathbb Q[X]\) therefore
restricts to an algebra map \(B_d\to R[T]\).
It gives a morphism \(\mathbb G_{a,R}\to\operatorname{Spec}B_d\).
The generic substitution is additive, and the group-law diagrams
hold over \(R\) by the injection \(R[T,U]\hookrightarrow\mathbb Q[T,U]\).
The value at one is evaluation at \(X=d!\), which is the
\(d!\)-th power of the distinguished point at one.
This proves the claimed local existence on each chart, while the
preceding linear-coefficient obstruction excludes every global
positive exponent.
\end{proof}
\space
\section{Generic quasi-unipotence over an integral base}
\label{sec:generic-integral-parameters}

An integral scheme is nonempty, reduced and irreducible. Write
\(\eta\) for its generic point and \(K=\kappa(\eta)\) for its
function field. A section \(g\in G(S)\) is quasi-unipotent at a
geometric generic point if there are a field extension \(\Omega/K\),
an integer \(a>0\), and a group homomorphism
\[
 v_\Omega:\mathbb G_{a,\Omega}\longrightarrow G_\Omega,
 \qquad v_\Omega(1)=g_\Omega^a.
\]
The field \(\Omega\) may be the algebraically closed field of the
chosen geometric generic point. The constant identity homomorphism
is allowed.

\begin{theorem}[Generic quasi-unipotence over an integral base]
\label{thm-pp-main-generic-integral}
\label{thm:generic-integral-parameters}
Let \(S\) be a quasi-compact integral scheme, let \(G/S\) be a
separated group scheme of finite presentation, and let
\(g\in G(S)\) be quasi-unipotent at a geometric generic point.
Then there are an integer \(m>0\) and an \(S\)-group homomorphism
\[
 u:\mathbb G_{a,S}\longrightarrow G,
 \qquad u(1)=g^m.
\]
No quasi-separatedness, Noetherianity, regularity or dimension
bound is required for \(S\).

If \(\operatorname{char}K=p>0\), some positive power of \(g\)
is the identity. This assertion, and the resulting constant
parameter, do not require quasi-compactness of \(S\).

If \(\operatorname{char}K=0\), an \(S\)-group homomorphism
\(\mathbb G_{a,S}\to G\) with any prescribed value at \(1\)
is unique whenever it exists. This uniqueness assertion also
does not require quasi-compactness or finite presentation.
\end{theorem} \sourcecredit{The complete statement is in \cite[Theorem~G]{PositivePowers2026}. The direct-numerator presentation and the finite-diagram descent and value-based gluing of the generic-parameter section are given in full below. The original dilation lemma is Lemma~\ref{lem:generic-domain-pointed-dilation}.}

\subsection{Accepted foundations and generic equality}

Three previously proved results are used with their exact scopes.
Corollary~\ref{cor:additive-parameter-field-descent} descends the
geometric generic parameter through the same power in characteristic
zero; in characteristic \(p\), its value at one has order dividing
\(p\). Theorem~\ref{thm:generic-rational-parameters} extends a
specified generic parameter through a section over any integral
\(\mathbb Q\)-scheme. We use its direct graph proof, which does
not assume a general positive-power existence theorem.
Theorem~\ref{thm:positive-powers-descent}\textup{(ii)} gives literal
uniqueness over every \(\mathbb Q\)-scheme. These are the chapters on field descent, exact rational generic extension, and
uniqueness and descent, respectively.

The additional general geometric input is the finite-presentation
limit theorem
\href{https://stacks.math.columbia.edu/tag/01ZM}
{The Stacks Project, Lemma 32.10.1\textup{(2)}, Tag 01ZM},
credited to \cite[Tag 01ZM]{StacksPositivePowers2026}.
Part~\textup{(3)} gives the alternative finite-diagram descent used after the first proof. These parts are used only for affine bases \(\operatorname{Spec}A[1/n]\),
whose transition maps are affine, with both source and target of
finite presentation. In particular, its quasi-compact and
quasi-separated hypotheses on those bases do not impose
quasi-separatedness on \(S\).

We first record the elementary equality argument used below.
Let \(A\) be a domain, let \(F=\operatorname{Frac}(A)\), and
let \(Y/A\) be separated. If two morphisms
\[
 \operatorname{Spec}A[T_1,\ldots,T_r]\longrightarrow Y
\]
agree over \(F\), they agree over \(A\). Their scheme-theoretic
equalizer is closed, and every element of its ideal in
\(A[T_1,\ldots,T_r]\) maps to zero in
\(F[T_1,\ldots,T_r]\). This localization is injective, so the
ideal is zero. The same proof works if equality is known after
any injective localization of \(A\), rather than after passing
all the way to \(F\).

The assertion also applies to two sections over an arbitrary
integral scheme: on every nonempty affine open, the coordinate ring
injects into the common function field. It further applies to
two maps from \(\mathbb A^r_U\) for any open subscheme
\(U\subseteq S\), by checking on affine opens of \(U\).
No finite affine covering of an overlap is needed.

\subsection{Dilation across a localization for a nonaffine target}

\begin{lemma}[An affine identity chart suffices for dilation]
\label{lem:generic-integral-chart-dilation}
Let \(A\) be a domain, let \(s\in A\) be nonzero, and let
\(Y/A\) be a scheme with a section \(e\in Y(A)\).
Suppose that \(e\) factors through an affine open
\(V=\operatorname{Spec}B\subseteq Y\), where \(B\) is a finitely
generated \(A\)-algebra. Let
\[
 f:\mathbb A^1_{A[1/s]}\longrightarrow Y_{A[1/s]},
 \qquad f(0)=e_{A[1/s]}.
\]
For some integer \(k\geq1\), the morphism
\(T\mapsto f(s^kT)\) extends to an \(A\)-morphism
\[
 F:\mathbb A^1_A\longrightarrow Y,
 \qquad F(0)=e.
\]
If \(Y=G\) is a separated \(A\)-group scheme, \(e\) is its
identity, and \(f\) is a group homomorphism, then \(F\) is a
group homomorphism.
\end{lemma}

\begin{proof}
Put \(R=A[1/s]\). The open subscheme
\[
 W=f^{-1}(V_R)\subseteq\operatorname{Spec}R[T]
\]
contains the entire zero section. Let \(I\subseteq R[T]\) be
an ideal defining its closed complement as a set. The ideal of
\(R\) generated by the constant coefficients \(q(0)\), for
\(q\in I\), is the unit ideal. Otherwise a prime of \(R\)
containing those coefficients would give a point of the zero
section in the complement of \(W\).

Choose finitely many \(q_i\in I\) and \(c_i\in R\) with
\(\sum_i c_iq_i(0)=1\). Then
\[
 q(T)=\sum_i c_iq_i(T)\in I,\qquad q(0)=1,
 \qquad D(q)\subseteq W.
\]
Thus the restriction of \(f\) to \(D(q)\) is described by an
\(A\)-algebra map
\[
 \varphi:B\longrightarrow R[T,q(T)^{-1}].
\]
Let \(\varepsilon:B\to A\) denote evaluation at the section
\(e\), and choose algebra generators \(b_1,\ldots,b_r\) of
\(B\) over \(A\). Evaluation at \(T=0\) is well defined
because \(q(0)=1\). Its kernel on \(R[T,q^{-1}]\) is the
principal ideal generated by \(T\): quotienting by \(T\)
gives \(R\). Since \(f(0)=e_R\), we can therefore write
\[
 \varphi(b_j)=\varepsilon(b_j)
              +\frac{T P_j(T)}{q(T)^{r_j}},
 \qquad P_j(T)\in R[T],\quad r_j\geq0.
\]

Only finitely many coefficients occur in \(q\) and the
\(P_j\). Choose \(k\geq1\) large enough that, after setting
\[
 Q(T)=q(s^kT),
\]
one has
\[
 \begin{gathered}
 Q(T)\in A[T],\qquad Q(0)=1,\qquad Q(T)\equiv1\pmod{sA[T]},\\
 s^kT P_j(s^kT)\in A[T]\quad(1\leq j\leq r).
 \end{gathered}
\]
Here is an explicit verification that such a choice exists.
Write each coefficient of \(q-1\) as \(a_d/s^{c_d}\), at a
positive degree \(d\), and each coefficient of every \(P_j\)
as \(a_{j,d}/s^{c_{j,d}}\), at a degree \(d\geq0\), with
nonnegative denominator exponents. Take \(k\) at least one
larger than their maximum, taking the maximum to be zero when
all lists are empty. The new exponents are respectively
\(kd-c_d\geq1\) and \(k(d+1)-c_{j,d}\geq0\).
These inequalities give all the displayed conclusions.

The elements
\[
 \beta_j(T)=\varepsilon(b_j)
       +\frac{s^kT P_j(s^kT)}{Q(T)^{r_j}}
       \in A[T,Q(T)^{-1}]
\]
satisfy every algebraic relation among the \(b_j\).
Indeed, after inverting \(s\), their assignment is the genuine
map obtained from \(\varphi\) by substitution \(T\mapsto s^kT\).
The map
\[
 A[T,Q^{-1}]\longrightarrow A[1/s][T,Q^{-1}]
\]
is injective because \(A\) is a domain, \(s\ne0\), and
\(Q\ne0\). Each evaluated relation must already be zero
before localization. This argument checks every relation,
whether or not a finite list of relations has been chosen.
Consequently the assignment defines an \(A\)-algebra map
\(B\to A[T,Q^{-1}]\), hence an \(A\)-morphism
\[
 F_V:D(Q)\longrightarrow V\longrightarrow Y.
\]
Its restriction to the zero section is \(e\).

On the other open \(D(s)\subseteq\operatorname{Spec}A[T]\),
use the original morphism composed with dilation,
\(F_s(T)=f(s^kT)\). On \(D(sQ)\), the two maps agree by
their construction from the same algebra homomorphism.
Moreover \(D(Q)\) and \(D(s)\) cover the entire affine line:
the congruence \(Q\equiv1\pmod s\) says that \((Q,s)=A[T]\).
The maps therefore glue to \(F:\mathbb A^1_A\to Y\).
This explains why a single affine identity chart is enough;
neither the whole target nor the image of the original morphism
is assumed affine. Since \(Q(0)=1\), the zero section lies
entirely in \(D(Q)\), and \(F(0)=e\).

For the group assertion, the two maps from
\(\operatorname{Spec}A[T,U]\) given by \(F(T+U)\) and
\(F(T)F(U)\) agree after inverting \(s\).
Separatedness and the injective-localization equality argument
prove that they agree over \(A\). The identity was already
verified. Preservation of inverses follows by substituting
\(U=-T\) in the multiplication identity. Thus \(F\) is an
\(A\)-group homomorphism.
\end{proof}

\subsection{Proof of the whole integral-base theorem}

\begin{proof}[Proof of Theorem~\ref{thm:generic-integral-parameters}]
Fix a geometric generic witness \(a,\Omega,v_\Omega\) as in
the definition.

\textbf{Positive generic characteristic.}
Suppose that \(\operatorname{char}K=p>0\). In the additive
group over \(\Omega\), the integer \(p\) is the zero section.
The homomorphism identity gives
\[
 g_\Omega^{ap}=v_\Omega(1)^p=v_\Omega(p)=v_\Omega(0)=e.
\]
Equality descends from the faithfully flat field extension
\(\Omega/K\), so \(g_K^{ap}=e\).
The closed equalizer of the two sections \(g^{ap}\) and \(e\)
has zero ideal on every nonempty affine open of the integral
scheme \(S\), by injection into \(K\). Hence
\[
                         g^{ap}=e\quad\hbox{in }G(S).
\]
The constant identity homomorphism gives the claimed parameter
with \(m=ap\). Neither a finite cover nor a finiteness property
of the target was needed in this case. In particular,
quasi-compactness of \(S\) can be omitted.

\textbf{A fixed rational generic parameter in characteristic zero.}
Now suppose that \(\operatorname{char}K=0\).
Corollary~\ref{cor:additive-parameter-field-descent} gives a
\(K\)-homomorphism
\[
 v:\mathbb G_{a,K}\longrightarrow G_K,
 \qquad v(1)=g_K^a.
\]
The exponent \(a\) is the same as in the geometric witness.
In that descent, compatibility is checked over
\(\Omega\otimes_K\Omega\) using rational uniqueness and then
the fpqc sheaf property for morphisms. That tensor product is
not required to be a field or a domain.

Choose an affine open \(U=\operatorname{Spec}A\subseteq S\).
Its domain \(A\) injects into \(K\), so
\[
 A_{\mathbb Q}=A\otimes_{\mathbb Z}\mathbb Q\subseteq K
\]
is a domain containing \(\mathbb Q\), with fraction field \(K\).
Theorem~\ref{thm:generic-rational-parameters}, applied over
\(\operatorname{Spec}A_{\mathbb Q}\) to the section \(g^a\),
provides a homomorphism
\[
 w:\mathbb G_{a,A_{\mathbb Q}}\longrightarrow G_{A_{\mathbb Q}},
 \qquad w(1)=g_{A_{\mathbb Q}}^a,
 \qquad w_K=v.
\]

The ring \(A_{\mathbb Q}\) is the filtered colimit of the rings
\(A[1/n]\), indexed by positive integers ordered by divisibility.
The inverse system of spectra has affine transition morphisms
and affine, hence quasi-compact and quasi-separated, bases.
Both \(\mathbb A^1_A\) and \(G_A\) have finite presentation
over \(A\). Tag 01ZM\textup{(2)} therefore descends \(w\)
to an \(A[1/n]\)-morphism
\[
 f:\mathbb A^1_{A[1/n]}\longrightarrow G_{A[1/n]}
\]
for some integer \(n>0\).
This morphism is already a homomorphism, with
\(f(0)=e\), \(f(1)=g^a\), and \(f_K=v\).
For the first three assertions, compare the corresponding maps
on \(A[1/n]\), \(A[1/n][T]\), or \(A[1/n][T,U]\).
They agree after the further injective localization to
\(A_{\mathbb Q}\), since they do so for \(w\).
The separated equalizer argument proves equality before that
localization. The generic-fibre assertion follows by base change.

\textbf{Local extension after an integer dilation.}
We can choose a finite affine covering \(U_i=\operatorname{Spec}A_i\)
of \(S\) so that, on each member, the identity factors through
an affine open \(V_i\subseteq G_{U_i}\) whose coordinate algebra
is finitely generated over \(A_i\).
Here are the details of this choice. For a point \(x\in S\),
first choose an affine base neighbourhood \(U_0\). Local finite
type supplies an affine open \(V_0\subseteq G_{U_0}\) containing
\(e(x)\), with a finitely generated coordinate algebra over
that of \(U_0\). The open \(e^{-1}(V_0)\subseteq U_0\)
contains \(x\); choose a principal base open \(U\) containing
\(x\) inside it. The restriction \(V_0\times_{U_0}U\) is
affine, still of finite type, and contains the whole identity
section over \(U\). Such opens \(U\) cover \(S\).
Quasi-compactness now supplies a finite subcover.

Apply the preceding rationalization and descent construction
on each \(U_i\), obtaining \(n_i>0\) and \(f_i\) with generic
fibre \(v\). Lemma~\ref{lem:generic-integral-chart-dilation},
with \(s=n_i\) and the identity chart \(V_i\), gives an integer
\(k_i\geq1\) and a homomorphism
\[
 F_i:\mathbb G_{a,U_i}\longrightarrow G_{U_i},
 \qquad (F_i)_K(T)=v(d_iT),
 \qquad d_i=n_i^{k_i}>0.
\]
The sections \(F_i(1)\) and \(g^{ad_i}|_{U_i}\) agree after
inverting \(n_i\), since
\(f_i(n_i^{k_i})=f_i(1)^{n_i^{k_i}}\).
Their closed equalizer and the injection
\(A_i\to A_i[1/n_i]\) therefore give
\[
                            F_i(1)=g^{ad_i}|_{U_i}.
\]
The integer \(n_i\) is nonzero in \(A_i\), because the latter
has characteristic zero. Thus every application of the dilation
lemma satisfies its nonzero-localization hypothesis.

\textbf{One exponent and gluing on unrestricted intersections.}
Choose a positive common multiple \(d\) of the finitely many
integers \(d_i\), and put
\[
 u_i(T)=F_i((d/d_i)T),\qquad m=ad.
\]
These homomorphisms all have value \(g^m\) at \(1\), and
their generic fibres are all the same specified map \(v(dT)\).
On any nonempty intersection \(U_i\cap U_j\), cover the
intersection by arbitrary affine opens. Each is a domain with
function field \(K\); the two restricted maps agree over
\(K\), so their equalizer ideal in the polynomial ring is zero.
They agree on the entire intersection. No finite subcover of
the intersection, and no quasi-compactness of that intersection,
has been assumed.

The local maps consequently glue to an \(S\)-morphism
\(u:\mathbb G_{a,S}\to G\). The multiplication and identity
equalities are local on the base, and hold for every \(u_i\);
hence \(u\) is a group homomorphism. Its value at \(1\) is
\(g^m\), checked on the same open cover. This proves existence
with \(m>0\) in characteristic zero.

\textbf{Uniqueness for a prescribed value.}
Let \(u_1,u_2:\mathbb G_{a,S}\to G\) be homomorphisms with
the same value at \(1\), on any integral base of generic
characteristic zero. Their restrictions over \(K\) are equal
by Theorem~\ref{thm:positive-powers-descent}\textup{(ii)}.
On every affine open \(\operatorname{Spec}A\subseteq S\),
the equalizer ideal in \(A[T]\) maps to zero in \(K[T]\),
so it is zero. Thus \(u_1=u_2\) on all of \(S\).
This last argument uses only separatedness and integrality,
in addition to generic characteristic zero. It imposes no
quasi-compactness, finite-presentation or quasi-separatedness
hypothesis. All three clauses of the theorem are proved.
\end{proof}

The single finite choice in the characteristic-zero gluing is the
identity-chart cover of \(S\). Finite presentation is used to
descend the rational parameter to an integer localization, and
finite algebra generation is used to choose one dilation on each
chart. Intersections are handled by integral generic equality.
The proof does not infer that \(S[1/n]\) is a \(\mathbb Q\)-scheme;
the passage to \(S_{\mathbb Q}\) and the descent back to some
integer localization are separate operations.

\subsection{The coordinate and descent presentations of the source}

\sourcecredit{The proof of this result is in \cite[\S8]{PositivePowers2026}; its neighbouring auxiliary result is proved in
Lemma~\ref{lem:generic-domain-pointed-dilation}.
The affine coefficient-dilation calculation has a human antecedent
in Grothendieck's \emph{La Longue Marche}, archive cote 140-4,
scans 14--16 (folios 654 verso--655 verso), \S50.2,
equations \textup{(21)--(25)} and the following corollary
\cite{GrothCote140-4}.
This is a credit for that affine calculation; no attribution of
the entire present nonaffine theorem to those pages is intended.
The domain version, with its complete statement and proof, is Proposition~\ref{prop:lm8-integer-curves}.}

\subsubsection{Direct numerators without centering the generators}

The original auxiliary assumes a characteristic-zero domain, a
positive integer localization, and a separated group scheme of
finite presentation. Its coordinate proof also works at the scope
of Lemma~\ref{lem:generic-integral-chart-dilation}. We give that
presentation completely, rather than identifying the formulas
without checking their relations and their open covering.

\begin{proof}[Direct-numerator proof of
Lemma~\ref{lem:generic-integral-chart-dilation}]
Retain its notation \(A,s,Y,e,V=\operatorname{Spec}B,f\), and put
\(R=A[1/s]\). The inverse image \(W=f^{-1}(V_R)\) contains the
whole zero section. If an ideal \(J\subseteq R[T]\) defines the
closed complement of \(W\), the ideal generated by its constant
coefficients is \(R\). Indeed, a prime containing all of those
coefficients would put a zero-section point in that complement.
Choose \(q_1,\ldots,q_t\in J\) and \(c_1,\ldots,c_t\in R\)
with \(\sum_i c_iq_i(0)=1\). Then
\[
 q(T)=\sum_i c_iq_i(T)\in J,\qquad q(0)=1,
 \qquad D(q)\subseteq W.
\]
Choose algebra generators \(b_1,\ldots,b_r\) of \(B\) and write
the resulting map on this principal open directly as
\[
 \varphi(b_j)=\frac{P_j(T)}{q(T)^{d_j}},
 \qquad P_j(T)\in R[T],\qquad d_j\geq0.
\]
Let \(\varepsilon:B\to A\) be the identity-section map.
Evaluation at zero gives the exact, integral constant term
\[
                         P_j(0)=\varepsilon(b_j),
\]
because \(q(0)=1\). Thus denominators in \(P_j\) occur only
among its positive-degree coefficients, apart from removable
presentations of the integral constant term.

Write a positive-degree coefficient of \(q-1\) as \(a/s^c\),
and do the same for every positive-degree coefficient of the
\(P_j\). There are only finitely many such coefficients. Choose
\(k\geq1\) greater than all of their denominator exponents.
At degree \(d\geq1\), substitution \(T\mapsto s^kT\)
changes this coefficient to \(a s^{kd-c}\in sA\).
It follows that
\[
 \begin{gathered}
 Q(T)=q(s^kT)\in A[T],\qquad Q(0)=1,
       \qquad Q(T)\equiv1\pmod{sA[T]},\\
 R_j(T)=P_j(s^kT)\in A[T],
       \qquad R_j(0)=\varepsilon(b_j).
 \end{gathered}
\]
Send \(b_j\) to \(R_j(T)/Q(T)^{d_j}\) in
\(A[T,Q^{-1}]\). After inverting \(s\), this is the actual
algebra map \(\varphi\) followed by the displayed substitution.
For every relation among the generators, its evaluated value is
therefore zero after localization. The injection
\[
 A[T,Q^{-1}]\lhook\joinrel\longrightarrow
                      A[1/s][T,Q^{-1}]
\]
shows that each value is already zero. Consequently this assignment
descends from the polynomial algebra on the generators to \(B\),
and gives \(F_V:D(Q)\to V\subseteq Y\). Its value at zero is
\(e\), by the constant-term equalities.

On \(D(s)\), use \(F_s(T)=f(s^kT)\). The constructions agree
on \(D(sQ)\), since their algebra maps there are identical.
Moreover \(Q\equiv1\pmod s\) gives \((Q,s)=A[T]\), so these
two opens cover \(\mathbb A^1_A\). They glue to the required
morphism \(F\) on the whole affine line. In the group case,
\(F(T+U)\) and \(F(T)F(U)\) agree after inverting \(s\);
the closed equalizer on \(A[T,U]\) is the whole scheme by
injectivity. The identity and inverse conditions follow from
\(F(0)=e\) and this multiplication identity. This completes the
direct-numerator proof at the stated full scope.
\end{proof}

In the original finite-presentation setting one can additionally
choose a finite presentation of \(B\). Over an affine base,
the separated, finitely presented scheme \(G\) is quasi-separated.
The intersection of any two affine opens in it is quasi-compact;
hence the inclusion of an affine open \(V\subseteq G\) is a
quasi-compact open immersion and is of finite presentation.
Composition with \(G\to\operatorname{Spec}A\) makes \(B\)
finitely presented over \(A\). Neither coordinate presentation
above needs that stronger conclusion: finite generation chooses
one exponent, and the injection checks every relation.

\subsubsection{Descent of finitely many identities and gluing by values}

Here is the complete original alternative for the characteristic-zero
construction. Fix the descended generic parameter \(v\) and its
exponent \(a\), so \(v(1)=g_K^a\). On an affine base chart \(\operatorname{Spec}A\), the exact rational theorem first gives \(w\) over \(A_{\mathbb Q}\), with value \(g^a\)
at one and generic fibre \(v\). Tag 01ZM\textup{(2)} descends
this map to an integer localization \(A[1/n]\).
Instead of immediately proving its identities by domain injectivity,
one may descend the following finite list of equality diagrams
using Tag 01ZM\textup{(3)}:
\[
 f(0)=e,\qquad f(1)=g^a,\qquad
 f(T+U)=f(T)f(U).
\]
The sources are respectively the base, the base, and its affine
plane; each is finitely presented. Their targets are base changes
of \(G\), also finitely presented. All three equalities hold after
the filtered limit to \(A_{\mathbb Q}\). Part~\textup{(3)}
therefore puts them at some later integer localization for each
diagram. Replacing \(n\) by one positive multiple of the finitely
many resulting integers makes them hold simultaneously.
The inverse identity follows by setting \(U=-T\). Thus this
procedure produces the same required kind of pointed homomorphism
\(f:\mathbb G_{a,A[1/n]}\to G_{A[1/n]}\), with \(f(1)=g^a\)
and \(f_K=v\), without using injectivity to descend these diagrams.

For each point of \(S\), take an affine base neighbourhood and an
affine, finite-type target neighbourhood of its identity point.
Shrink the base to a principal open in the inverse image of that
target neighbourhood under the identity section. This supplies an
affine identity chart over an affine base. Quasi-compactness of
\(S\) selects finitely many such base opens \(U_i\).
Apply the preceding descent on each \(U_i\), and then the
complete direct-numerator construction, with localization integer
\(n_i\). It gives a homomorphism \(z_i\) over \(U_i\) whose
restriction after inverting \(n_i\) is \(f_i(n_i^{k_i}T)\).
In particular, over that localization,
\[
 z_i(1)=f_i(1)^{n_i^{k_i}}=g^{m_i},
                    \qquad m_i=a n_i^{k_i}>0.
\]
The two sections agree over all of \(U_i\) by the closed equalizer
and the injection into the localization, so this equality is
integral, not merely rational.

Choose a positive common multiple \(M\) of the finitely many full
exponents \(m_i\). The homomorphisms
\[
 \widetilde z_i(T)=z_i((M/m_i)T)
\]
all have value \(g^M\) at one. Their generic fibres are equal by
literal uniqueness over the characteristic-zero field \(K\),
applied to that common value. On any affine open of
\(U_i\cap U_j\), the domain polynomial algebra injects into its
polynomial algebra over \(K\); separatedness therefore gives
\(\widetilde z_i=\widetilde z_j\) there. These affine opens
cover the intersection, with no finiteness requirement on that
cover. The maps glue to a homomorphism over \(S\) with value
\(g^M\) at one. The group identities and that value are checked
on the base cover. This proves the original characteristic-zero
construction with its own value-based matching of local maps.

The positive-characteristic argument and the final uniqueness argument in the proof in \cite[\S8]{PositivePowers2026} are the arguments already given in the first proof. No additional method for those clauses is
omitted. The two coordinate presentations and the two ways of
descending the finite identities are method variants for the same mathematical assertions.

\subsection{Exact controls} An exact program computes polynomial coefficients from their definitions, with exact rational arithmetic. Its role is to test the decisive
coordinate calculation and its hypothesis boundaries; it is not
a computational certification of the general scheme theorem.

For each \(N\in\{2,3,5,6,10\}\), five specified denominator
patterns give \(25\) configurations. With \(k\) one larger than
the greatest denominator exponent, the program checks the
integrality of both numerator presentations and computes
\[
                        Q-NH=1,\qquad H\in\mathbb Z[T].
\]
The deliberately insufficient choice \(k=1\) for
\(q(T)=1+T/N^2\) is rejected, since \(q(NT)=1+T/N\).
The nonpointed numerator \(1/N+T/N^2\) is also rejected for
each tested dilation: its nonintegral constant term is unchanged.
The latter invariant constant term explains symbolically why
further dilation cannot repair that omitted hypothesis.

As a known arithmetic case, the program constructs
\(y(T)=\binom{2T}{2}\) by its product definition and verifies
\[
 x(T)=2T,\qquad y(T)=2T^2-T,\qquad
 2y=x(x-1),\qquad
 y(T+U)=y(T)+y(U)+x(T)x(U).
\]
The value at one is \((2,1)=g^2\), and reduction gives
\(g^2=(0,1)\ne e\) in characteristic two. Together with the
additive-group identity this excludes exponent one, as in
Example~\ref{ex:generic-arithmetic-least-power}.

Finally, direct expansion of the binomial product checks \(72\)
linear coefficients for \(1\leq i\leq6\) and twelve specified
positive integers \(m\):
\[
             [T]\binom{mT}{2^i}=-\frac{m}{2^i}.
\]
Their membership in \(\mathbb Z_{(2)}\) is checked only as a
necessary condition. For \(d\in\{2,4,8,16\}\), all \(30\)
generators \(\binom{d!T}{j}\), \(1\leq j\leq d\), are also
expanded and checked to have integral coefficients. The infinite
non-quasi-compact obstruction is the symbolic argument of
Example~\ref{ex:generic-arithmetic-nonquasicompact}; it is not
inferred from these finite lists. The program passes all its assertions, including the expected failures.
\space
\section{A generic-point criterion over a reducible base}
\label{sec:generic-components}

Let \(G\to S\) be a group scheme and \(g\in G(S)\).
At a geometric point \(\bar s=\operatorname{Spec}\Omega\to S\),
quasi-unipotence means that there are an integer \(a>0\) and a
group homomorphism
\[
 v:\mathbb G_{a,\Omega}\longrightarrow G_\Omega,
 \qquad v(1)=g_\Omega^a.
\]
The constant identity homomorphism is allowed.
A geometric generic point is a geometric point lying over the
generic point of an irreducible component of \(S\).

\begin{corollary}[A criterion at the generic points]
\label{cor-pp-main-generic-components}
\label{cor:generic-components-criterion}
Let \(S\) be quasi-compact and quasi-separated, let \(G/S\) be
separated and of finite presentation, and let \(g\in G(S)\).
If \(g\) is quasi-unipotent at every geometric generic point of
\(S\), then one positive power of \(g\) admits an additive
parameter over \(S\).
The base may be nonreduced and may have infinitely many
irreducible components.
\end{corollary}

\sourcecredit{This is the complete generic-point corollary of
\cite[Corollary~1.2]{PositivePowers2026}.
The first proof follows the componentwise method of that paper.
The second expands the pointwise propagation step directly from
rational generic extension and pointed integer dilation.}

The componentwise proof uses
Theorem~\ref{thm-pp-main-generic-integral} to obtain parameters on
the reduced components and
Theorem~\ref{thm:positive-power-existence}\textup{(i)} to obtain a
single parameter over \(S\).
The local proof replaces the first input by
Theorem~\ref{thm:generic-rational-parameters},
Lemma~\ref{lem:generic-domain-pointed-dilation}, and finite-presentation
descent.  Its final global step uses the same existence theorem.

\begin{proof}[Proof by reduced irreducible components]
\textbf{The reduced component and its generic point.}
If \(S\) is empty, take exponent one and the unique morphism of
empty schemes.  Suppose henceforth that \(S\) is nonempty.
Every point belongs to an irreducible component, and every such
component is closed
\cite[Tag 004W, Lemma 5.8.3]{StacksPositivePowers2026}.
Give an irreducible component \(Z\subseteq S\) its reduced
induced closed subscheme structure.  This structure exists without
a Noetherian hypothesis, and the resulting scheme is integral
\cite[Tags 01J3 and 01ON]{StacksPositivePowers2026}.
It is quasi-compact because its underlying space is closed in the
quasi-compact space \(S\): lift the members of an open covering
of \(Z\) to opens of \(S\), and adjoin \(S\setminus Z\) to
obtain an open covering of \(S\)
\cite[Tag 005C]{StacksPositivePowers2026}.

Let \(\eta_Z\) be its generic point.
A closed immersion induces an isomorphism of residue fields at
corresponding points.  Thus
\(\kappa_Z(\eta_Z)=\kappa_S(\eta_Z)\), and a geometric generic
point of \(Z\) is also one of the geometric generic points
appearing in the hypothesis.
The restriction \(G_Z\to Z\) remains separated and of finite
presentation, and \(g_Z\) is quasi-unipotent at its geometric
generic point.
Theorem~\ref{thm-pp-main-generic-integral} therefore supplies
an integer \(m_Z>0\) and a \(Z\)-group homomorphism
\[
 u_Z:\mathbb G_{a,Z}\longrightarrow G_Z,
 \qquad u_Z(1)=g_Z^{m_Z}.
\]

\textbf{A witness at every geometric point.}
Fix any geometric point
\(\bar s=\operatorname{Spec}\Omega\to S\), with image \(s\).
Choose an irreducible component \(Z\) containing \(s\).
The map \(\bar s\to S\) factors through the reduced closed
subscheme \(Z\).  Indeed, choose an affine neighbourhood
\(\operatorname{Spec}R\subseteq S\) of \(s\) and write
\[
 Z\cap\operatorname{Spec}R=\operatorname{Spec}(R/\mathfrak p),
 \qquad s\leftrightarrow\mathfrak q,
 \qquad \mathfrak p\subseteq\mathfrak q.
\]
The homomorphism \(R\to\Omega\) has kernel \(\mathfrak q\),
so it annihilates \(\mathfrak p\) and factors through
\(R/\mathfrak p\).  This is also the reduced-source
factorization property of
\cite[Tag 0356, Lemma 26.12.7]{StacksPositivePowers2026}.
Base change of \(u_Z\) along this factorization gives
\[
 (u_Z)_\Omega:\mathbb G_{a,\Omega}\longrightarrow G_\Omega,
 \qquad (u_Z)_\Omega(1)=g_\Omega^{m_Z}.
\]
Consequently \(g\) is fibrewise quasi-unipotent on all of \(S\).

\textbf{One exponent on the entire base.}
Apply Theorem~\ref{thm:positive-power-existence}\textup{(i)} to
the original section \(g\) of the original group scheme \(G/S\).
Its hypotheses hold: \(S\) is quasi-compact and quasi-separated,
\(G/S\) is separated and of finite presentation, and the preceding
step supplies a witness at every geometric point.
It gives an integer \(m>0\) and an \(S\)-group homomorphism
\[
 u:\mathbb G_{a,S}\longrightarrow G,
 \qquad u(1)=g^m.
\]
The family of components may be infinite; the existence theorem
requires only pointwise witnesses and does not require a bound on
the integers \(m_Z\).
The argument also applies to nonreduced \(S\): the reduced
components furnish geometric-fibre witnesses, and the final
existence theorem constructs the homomorphism on \(S\) itself,
including its nilpotent structure.
\end{proof}

\begin{proof}[A direct local proof of the propagation step]
\textbf{An integral local base through a specified point.}
Fix a geometric point \(\bar s=\operatorname{Spec}\Omega\to S\)
and choose a reduced irreducible component \(Z\) containing its
image \(s\), as in the preceding proof.
The factorization through \(Z\) extends through the local scheme
\(\operatorname{Spec}A\), where
\[
 A=\mathcal O_{Z,s},\qquad K=\operatorname{Frac}(A)
                         =\kappa_Z(\eta_Z).
\]
Indeed, the homomorphism on the affine neighbourhood just used
factors through its localization at the prime of \(s\), since
every element outside that prime has nonzero, hence invertible,
image in \(\Omega\).
The ring \(A\) is a local domain.  The group \(G_A\) remains
separated and of finite presentation, and its section \(g_A\)
has the given geometric generic quasi-unipotence witness.

\textbf{Positive generic characteristic.}
Suppose \(\operatorname{char}K=p>0\).
For a geometric generic witness over an algebraically closed
extension \(\Omega_\eta/K\), choose \(a>0\) and
\(v:\mathbb G_{a,\Omega_\eta}\to G_{\Omega_\eta}\) with
\(v(1)=g_{\Omega_\eta}^{a}\).
The homomorphism identity gives
\[
 g_{\Omega_\eta}^{ap}=v(1)^p=v(p)=v(0)=e.
\]
Equality of the two \(K\)-sections can be checked after the
faithfully flat field extension \(\Omega_\eta/K\), so
\(g_K^{ap}=e\).
The equalizer of the sections \(g_A^{ap}\) and \(e\) is a
closed subscheme of \(\operatorname{Spec}A\), because \(G_A/A\)
is separated.  Its defining ideal becomes zero in \(K\).
Since \(A\hookrightarrow K\) is injective, that ideal is zero.
It follows that \(g_A^{ap}=e\) on the entire local scheme.
The constant identity homomorphism, followed by base change to
\(\Omega\), is therefore a witness through \(g_\Omega^{ap}\).

\textbf{Characteristic-zero generic fibre.}
Suppose \(\operatorname{char}K=0\).
The ring
\[
 A_{\mathbb Q}=A\otimes_{\mathbb Z}\mathbb Q
       =\varinjlim_{N>0} A[1/N]
\]
is a nonzero domain with fraction field \(K\); the indexing
positive integers are ordered by divisibility.
Choose an exponent \(a>0\) in a geometric generic witness.
The exact-exponent clause of
Theorem~\ref{thm:generic-rational-parameters}, applied to
\(\operatorname{Spec}A_{\mathbb Q}\), produces a homomorphism
\[
 w:\mathbb G_{a,A_{\mathbb Q}}\longrightarrow G_{A_{\mathbb Q}},
 \qquad w(1)=g_{A_{\mathbb Q}}^{a}.
\]
This invocation includes descent of the geometric generic witness
to \(K\), as proved in that theorem.

Finite-presentation descent gives a positive integer \(N\) and
a morphism
\[
 f:\mathbb A^1_{A[1/N]}\longrightarrow G_{A[1/N]}
\]
whose base change is \(w\).
More precisely, apply the morphism part of
\cite[Tag 01ZM, Lemma 32.10.1\textup{(2)}]{StacksPositivePowers2026}
to the fixed finitely presented schemes \(\mathbb A^1_A\) and
\(G_A\) over the affine system \(\operatorname{Spec}A[1/N]\).
Its equality part \textup{(3)} permits increasing \(N\) until
the multiplication identity on \(\mathbb A^2\), the identity
value at zero, and the value \(f(1)=g^a\) all hold.
Only these finitely many equalities are required.

Thus \(f\) is a group homomorphism and
\(f(1)=g_{A[1/N]}^a\).

Choose an affine open \(V\subseteq G_A\) containing the image
of the identity over the closed point of \(\operatorname{Spec}A\).
The inverse image \(e^{-1}(V)\) is an open subset of the spectrum
of a local ring containing its closed point, so it is the entire
spectrum.  Hence \(V\) contains the whole identity section.
All the hypotheses of
Lemma~\ref{lem:generic-domain-pointed-dilation} hold.
For some \(k\ge0\), that lemma extends \(f(N^kT)\) to a
homomorphism
\[
 F:\mathbb G_{a,A}\longrightarrow G_A.
\]
At the generic point,
\[
 F_K(1)=f_K(N^k)=f_K(1)^{N^k}=g_K^{aN^k}.
\]
Here \(f_K(n)=f_K(1)^n\) for positive integers \(n\) follows
by repeated application of the homomorphism identity.
Separatedness and the injection \(A\hookrightarrow K\), applied
to the equalizer ideal as above, give
\[
 F(1)=g_A^{aN^k}
\]
on \(\operatorname{Spec}A\).
Base change along \(A\to\Omega\) supplies an additive parameter
through \(g_\Omega^{aN^k}\).

\textbf{Completion of the corollary.}
Both characteristic cases supply a positive-power witness at the
arbitrary geometric point \(\bar s\).
The section \(g\) is therefore fibrewise quasi-unipotent.
Theorem~\ref{thm:positive-power-existence}\textup{(i)}, on the
quasi-compact quasi-separated base \(S\), now gives the required
single exponent and homomorphism.
This local proof uses the rational generic-extension theorem,
pointed domain dilation and the global existence theorem with
the precise scopes stated above; it does not require parameters
to have been glued over an integral component.
\end{proof}

The quasi-separatedness assumption enters the final global
existence step.  The reduction to fibrewise witnesses neither
requires finitely many components nor asks for compatibility
between their parameters.  In particular, no passage from
\(G(S_{\mathrm{red}})\) to \(G(S)\) is used: the section on
\(S\) is given at the outset, and the global existence theorem
applies to that section.
\space
\section{Noetherian arithmetic bases and nilpotent thickenings}
\label{sec:generic-companions}

The preceding generic-point criteria give the following complete
collection of arithmetic and nilpotent-base consequences.
Quasi-unipotence at a generic point is understood on its geometric
fibre, in the same sense as in
Corollary~\ref{cor:generic-components-criterion}.

\begin{corollary}[Nilpotent thickenings and arithmetic surfaces]
\label{cor-pp-generic-companions}
\label{cor:generic-noetherian-companions}
The positive-power conclusion holds for a generically
quasi-unipotent section of any separated finitely presented group
scheme over an integral Noetherian scheme.
In particular it holds over every DVR, over
\(\operatorname{Spec}\mathbb Z[z]\), and over
\(\operatorname{Spec}\mathbb Z[z]_{(2,z)}\).
It also holds when the base is
\(\operatorname{Spec}_S(\mathcal O_S[\epsilon]/(\epsilon^r))\)
for Noetherian \(S\) and \(r\ge1\), or is
\(\operatorname{Spec}\mathbb Q[z,\epsilon]/(\epsilon^r,z\epsilon)\),
provided the section is quasi-unipotent at every generic point.
The fibrewise hypothesis implies this hypothesis.
\end{corollary}

\sourcecredit{This is \cite[Corollary~8.6]{PositivePowers2026}.}

\begin{proof}
\textbf{Integral Noetherian bases.}
A Noetherian scheme is quasi-compact.  Thus an integral
Noetherian scheme satisfies the base hypotheses of
Theorem~\ref{thm-pp-main-generic-integral}.
That theorem gives an integer \(m>0\) and a group homomorphism
\(u:\mathbb G_{a,S}\to G\) with \(u(1)=g^m\).
The same conclusion also follows directly from
Corollary~\ref{cor:generic-components-criterion}, since an integral
Noetherian scheme is quasi-compact and quasi-separated and has a
single generic point.
A DVR is a Noetherian domain.  The ring \(\mathbb Z[z]\) is a
Noetherian domain, and its localization at \((2,z)\) is again
a Noetherian domain.  Their spectra therefore give all three
specified arithmetic cases.

\textbf{The two types of thickening.}
For a Noetherian scheme \(S\), the algebra
\(\mathcal O_S[\epsilon]/(\epsilon^r)\) is finite over
\(\mathcal O_S\), with basis
\(1,\epsilon,\ldots,\epsilon^{r-1}\).
Its relative spectrum is therefore finite over \(S\) and is
Noetherian.  The other displayed base is affine with coordinate
ring a quotient of the Noetherian ring \(\mathbb Q[z,\epsilon]\),
so it too is Noetherian.
Both bases are consequently quasi-compact and quasi-separated.
Corollary~\ref{cor:generic-components-criterion} applies to each,
with its stated hypothesis at every geometric generic point,
and gives the required single positive exponent and parameter
on the full base, including its nilpotents.
This argument includes \(r=1\).

Finally, every geometric generic point is a geometric point.
Hence fibrewise quasi-unipotence implies the generic-point
hypothesis in every case above.
The argument uses the section on the given base throughout;
it requires no lifting or surjectivity of sections through a
reduction map.
\end{proof}
\space
\section{Additive subgroups with integrally spanning differentials}
\label{sec:additive-integral-lie-generation}

Grothendieck connects integral generation of a Lie module by the
images of additive directions and their conjugates with generation
as an étale sheaf, and separately discusses the contribution of
components and of a discrete group
\cite[\S52.3, folios 755'--756, equation (56) and the following
text; scans 216--217]{GrothCote140-4}.
In the precise smooth formulation below, the geometric hypotheses and actual component sections are explicit parts of the statement.

\begin{theorem}[Integral Lie spanning and étale generation]
\label{thm:integral-lie-spanning-additive-generation}
Let \(H/\mathbb Z\) be a smooth affine group scheme of finite
presentation with geometrically connected fibres. Suppose finitely
many \(u_i:\mathbb G_a\to H\) have differentials spanning
\(\operatorname{Lie}(H)\) over \(\mathbb Z\). Then their images generate
\(H\) as an étale sheaf of groups. The assertion also holds after
adjoining finitely many conjugate additive subgroups. For a smooth
group with finite constant component group, one must additionally
supply sections meeting every component.
\end{theorem}

Here an additive subgroup is supplied by a homomorphism of group
schemes \(u_i\), which need not be a closed immersion. In the last
sentence, the component sections are additional given data. We prove
the conclusion with such data; their existence is not inferred from
the constancy of the component group.

\paragraph{Precise sheaf assertion.}
Put \(S=\operatorname{Spec}\mathbb Z\), and use the big étale site of
\(S\)-schemes. For every \(S\)-scheme \(T\), every \(h\in H(T)\)
has an étale covering \(\{T_\alpha\to T\}\) on each member of which
it is a finite product of sections in the images of the \(u_i\).
The parameters are elements of
\(\Gamma(T_\alpha,\mathcal O_{T_\alpha})\). Inverses are allowed,
and \(u_i(t)^{-1}=u_i(-t)\). Thus the conclusion says that the
smallest subgroup subsheaf of the represented étale sheaf \(H\)
containing all these image sheaves is \(H\) itself. Local finite
words form this subgroup subsheaf: words multiply after a common
refinement, and a section that locally has such words is already
in this subsheaf. This formulation includes arbitrary nonreduced
and non-quasi-compact \(T\).

\paragraph{Primary foundations and their scope.}
We use smooth étale coordinates, the Jacobian criterion, openness
of smooth morphisms, irreducibility of connected group schemes
over a field, and étale local sections of smooth surjections.
Exact primary locators are the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/054L}{Tag 054L},
\href{https://stacks.math.columbia.edu/tag/01V9}{Tag 01V9},
\href{https://stacks.math.columbia.edu/tag/01V4}{Section 01V4,
Lemmas 29.35.4--5 and 29.35.10},
\href{https://stacks.math.columbia.edu/tag/0B7Q}{Tag 0B7Q},
and \href{https://stacks.math.columbia.edu/tag/055U}{Tag 055U}.
The graph fact used below is
\href{https://stacks.math.columbia.edu/tag/024T}{Tag 024T(1)}.
These general foundations apply without a characteristic-zero
assumption. The differential-to-smoothness step needed here is
proved explicitly below, rather than assumed from a fibrewise
dimension count.

\begin{proof}[First proof: a smooth surjective word map]
\textbf{1. The integral differential.}
Write \(r\) for the number of supplied homomorphisms and set
\[
 L=e^*T_{H/S}=\operatorname{Lie}(H),\qquad
 \mu:\mathbb A^r_S\longrightarrow H,\qquad
 \mu(t_1,\ldots,t_r)=u_1(t_1)\cdots u_r(t_r).
\]
The module \(L\) is finite locally free. At the zero section the
relative differential is the map
\begin{equation}
\label{eq:lie-generation-differential}
 D:\mathcal O_S^r\longrightarrow L,\qquad
 (a_1,\ldots,a_r)\longmapsto
 \sum_{i=1}^r a_i\,du_i(1).
\end{equation}
Indeed, the differential of multiplication at \((e,e)\) is a
linear map \(L\oplus L\to L\). Its restrictions to the two summands
are the identity, since multiplication by the identity is the
identity morphism. It is therefore addition. Induction gives \eqref{eq:lie-generation-differential}.
Equivalently this calculation takes place in the dual numbers and
uses no division or exponential series.

By hypothesis \(D\) is surjective over \(\mathbb Z\), so its tensor
product with every residue field \(\kappa(s)\) is surjective.
Smoothness identifies \(L\otimes\kappa(s)\) with
\(T_{e_s}(H_s)\). Hence
\begin{equation}
\label{eq:lie-generation-residue-differential}
 d\mu_{0_s}:T_{0_s}(\mathbb A^r_{\kappa(s)})
       \longrightarrow T_{e_s}(H_s)
 \quad\hbox{is surjective for every }s\in S.
\end{equation}
This is the place where integral spanning, rather than spanning
over \(\mathbb Q\), is essential.

\textbf{2. A smooth neighbourhood of the entire zero section.}
Fix \(s\). Since \(H/S\) is smooth, choose an affine neighbourhood
\(V\subset S\) of \(s\), an open neighbourhood \(W\subset H_V\)
of \(e_s\), and an étale map
\[
 q:W\longrightarrow\mathbb A^d_V
\]
as in Tag 054L. Near \(0_s\) the map \(q\mu\) is defined, and its
relative Jacobian has rank \(d\) at \(0_s\), by \eqref{eq:lie-generation-residue-differential}.
Choose a nonzero \(d\)-column minor in the residue field, reorder
the \(t_i\), and shrink to a principal neighbourhood \(N\) of
\(0_s\) on which this minor is invertible. Define
\[
 F:N\longrightarrow\mathbb A^r_V,\qquad
 F(t)=\bigl(q_1\mu(t),\ldots,q_d\mu(t),
                    t_{d+1},\ldots,t_r\bigr).
\]
Its \(r\)-by-\(r\) Jacobian has invertible determinant on \(N\).
The map \(F\) is étale. To see the precise algebra involved,
write \(V=\operatorname{Spec}R\) and shrink \(N=D(f)\) in
\(\mathbb A^r_V\) so that all the displayed functions are in
\(R[t_1,\ldots,t_r]_f\). Over \(R[z_1,\ldots,z_r]\), the coordinate
algebra of \(N\) is presented by the equations
\(z_j-F_j(t)=0\), with \(f\) inverted. Clearing denominators
multiplies the rows of their Jacobian, modulo these equations,
by units. The invertible determinant is exactly the standard
smooth presentation criterion of relative dimension zero,
that is, the étale criterion (Tag 01V9(6) and the definition in
Tag 02GH). If necessary invert the determinant as well.

It follows that \(q\mu|_N\), the composition of \(F\) with the
projection onto its first \(d\) coordinates, is smooth.
To pass from \(q\mu|_N\) to \(\mu|_N\), put
\[
 Z=N\times_{\mathbb A^d_V}W.
\]
The morphism
\(j:N\to Z,\ t\mapsto(t,\mu(t))\), is a section of the étale
projection \(Z\to N\), hence is an open immersion by Tag 024T(1).
Equivalently, it is the base change of the diagonal of \(W\)
over \(\mathbb A^d_V\) along the explicitly specified map
\[
 N\times_{\mathbb A^d_V}W\longrightarrow
 W\times_{\mathbb A^d_V}W,\qquad
 (x,w)\longmapsto(\mu(x),w).
\]
The other projection \(Z\to W\) is the base change of the
smooth morphism \(q\mu|_N\). Thus \(\mu|_N\), the composition of
these two maps and \(W\hookrightarrow H\), is smooth.
This proves smoothness of \(\mu\) at every \(0_s\).

Let \(U\subset\mathbb A^r_S\) be the open smooth locus of \(\mu\).
It contains the whole zero section. Write \(f=\mu|_U\).
There is no requirement that the same Jacobian minor work at
all primes.

\textbf{3. A single smooth surjection whose values are words.}
Consider
\begin{equation}
\label{eq:lie-generation-two-block-map}
 \Psi:U\times_S U\longrightarrow H,\qquad
 \Psi(a,b)=f(a)f(b)^{-1}.
\end{equation}
The morphism \(f\times f:U\times_S U\to H\times_S H\) is smooth,
by base change and composition. The difference morphism
\((x,y)\mapsto xy^{-1}\) is smooth: the automorphism
\((x,y)\mapsto(xy^{-1},y)\) identifies it with the first
projection, which is a base change of the smooth morphism
\(H\to S\). Consequently \(\Psi\) is smooth.

To prove surjectivity, let \(\Omega\) be any algebraically closed
field with a map to \(S\). The group \(H_\Omega\) is connected,
and therefore irreducible by Tag 0B7Q. The image
\[
 O=f_\Omega(U_\Omega)\subset H_\Omega
\]
is a nonempty open subset, because \(f_\Omega\) is smooth and
its domain contains the zero point. For any \(h\in H(\Omega)\),
the nonempty opens \(O\) and \(hO\) intersect. Choose an
\(\Omega\)-rational point \(c\) in their intersection. Such a
point exists because this nonempty open is locally of finite
type over the algebraically closed field; a nonempty affine
open of finite type has a closed rational point.
Then \(c=h d\) for \(d=h^{-1}c\in O(\Omega)\).
Since \(c,d\) lie in the image of \(f_\Omega\), the corresponding
nonempty fibres contain \(\Omega\)-rational points \(a,b\):
these fibres are locally of finite type over \(\Omega\).
Thus
\[
 \Psi_\Omega(a,b)=c\,d^{-1}=h.
\]
Every geometric point of \(H\) is reached. Choosing an algebraic
closure of the residue field at any point of \(H\) proves that
\(\Psi\) is surjective as a morphism of schemes, not just on
points of a specified field.

\textbf{4. The assertion on arbitrary scheme bases.}
Take an arbitrary \(S\)-scheme \(T\) and \(h:T\to H\). The
base change
\begin{equation}
\label{eq:lie-generation-arbitrary-base-lift}
 T\times_{h,H,\Psi}(U\times_S U)\longrightarrow T
\end{equation}
is smooth and surjective. Tag 055U gives, at every point of
\(T\), an étale neighbourhood with a lift through \eqref{eq:lie-generation-arbitrary-base-lift}.
These neighbourhoods form an étale covering \(\{T_\alpha\to T\}\).
Writing the lifted coordinates as
\(a_1,\ldots,a_r,b_1,\ldots,b_r\), one obtains the identity in
the actual group \(H(T_\alpha)\)
\begin{equation}
\label{eq:lie-generation-local-word}
 h|_{T_\alpha}=
 u_1(a_1)\cdots u_r(a_r)\,
 u_r(-b_r)\cdots u_1(-b_1).
\end{equation}
Thus even the fixed word with at most \(2r\) factors suffices
étale locally. In particular, equality holds on nonreduced
test schemes; the geometric-point argument was used only to
establish the surjectivity of a smooth morphism, after which
the scheme-theoretic base change \eqref{eq:lie-generation-arbitrary-base-lift} supplies the lift.
This proves the connected assertion in the stated sheaf sense.
For \(r=0\) all products and matrices are empty; the same proof
shows that \(H\) is the identity sheaf. No positive dimension
or nonempty list was tacitly assumed.

\textbf{5. Finitely many actual conjugates.}
If further homomorphisms \(v_1,\ldots,v_m:\mathbb G_a\to H\)
are supplied, apply the proof to the concatenated finite list.
In particular a given \(g_j\in H(S)\) defines the genuine
homomorphism
\begin{equation}
\label{eq:lie-generation-conjugate-differential}
 v_j(t)=g_j u_{i_j}(t)g_j^{-1},\qquad
 dv_j=\operatorname{Ad}(g_j)\,du_{i_j}.
\end{equation}
Adjoining finitely many such maps preserves spanning when the
original list spans. More generally, it is sufficient that
the combined list of differentials span \(L\). The resulting
word bound is \(2(r+m)\). This conclusion concerns the sheaf
generated by the enlarged list. It does not remove the conjugates from that list without a separate reason that their
images already belong to the original generated sheaf.
If the conjugates are specified only on an étale covering of
the base, apply the same proof on each member where the actual
maps and spanning condition are given and combine the resulting
étale coverings; this is again a sheaf assertion.

\textbf{6. The finite constant component group.}
Now suppose the smooth group has a specified component morphism
\[
 \pi:H\longrightarrow\Gamma_S
\]
to the constant group scheme of a finite group \(\Gamma\), whose
geometric fibres record the connected components of the
corresponding fibres of \(H\). Let \(H^0=\pi^{-1}(1)\).
It is an open and closed smooth subgroup with geometrically
connected fibres, and
\(\operatorname{Lie}(H^0)=\operatorname{Lie}(H)\), since it
contains the identity section as an open neighbourhood.
For the original affine finitely presented \(H\), \(H^0\)
also has those properties. The proof in steps 1--4 in fact
uses only smooth coordinate neighbourhoods and locally finite
type geometric fibres, so applies to a smooth \(H^0\) with the
same spanning condition as well.

Each \(u_i\) factors through \(H^0\). Indeed
\(\mathbb A^1_{\mathbb Z}\) is connected, so the morphism
\(\pi u_i\) to the finite disjoint union \(\Gamma_S\) is
constant in its component index; at zero that index is \(1\).
Conjugate additive maps have the same property, since \(H^0\)
is normal. Steps 1--4 therefore generate precisely \(H^0\)
from a spanning list of these additive maps.

Assume now that the additional data consists of sections
\(\sigma_\gamma\in H(S)\), one for each \(\gamma\in\Gamma\),
with \(\pi(\sigma_\gamma)=\gamma\). No existence assertion about
these sections is being made. For \(h\in H(T)\), its image in
\(\Gamma(T)\) partitions \(T\) into the finite family of open
and closed subschemes
\[
 T_\gamma=(\pi h)^{-1}(\gamma).
\]
On \(T_\gamma\) the section
\(\sigma_\gamma^{-1}h\) belongs to \(H^0(T_\gamma)\).
Apply \eqref{eq:lie-generation-local-word} to this section. Multiplying that word on the left
by \(\sigma_\gamma\) gives the required local word for \(h\).
The clopen partition and the ensuing étale covers together
form an étale cover of \(T\), including when \(T\) is
nonreduced or not quasi-compact. This proves the full component
supplement with the actually supplied sections.

Without any additional component data, all the additive images
and their conjugates lie in \(H^0\), so cannot generate a
nontrivial component group as a sheaf. Supplying representatives
of every component is a sufficient prescribed supplement, not
a claim that this many representatives is the minimal possible
number: component classes of fewer supplied sections can
already generate \(\Gamma\). This distinction does not assume
any missing global sections.
\end{proof}

\begin{proof}[Second proof: the open subgroup generated by word images]
We use the open subgroup generated by word images and spell out its representability and arbitrary-base meaning.
The first two steps of the preceding proof construct a smooth
map \(f:U\to H\), whose values are finite words in the additive homomorphisms, and whose image contains the entire
identity section. Its image \(V=f(U)\) is an open subscheme of
\(H\). The induced morphism \(U\to V\) is smooth and surjective.
Every section of \(V\) therefore becomes such a word after an
étale cover, by Tag 055U.

Let \(W=V\cup V^{-1}\), an open subscheme containing the identity.
A section of \(W\) restricts on a Zariski open covering to a
section of \(V\) or \(V^{-1}\); it is consequently an additive
word étale locally. For each integer \(n\ge1\), let
\[
 m_n:W^n_S\longrightarrow H,
 \qquad (w_1,\ldots,w_n)\longmapsto w_1\cdots w_n,
 \qquad V_n=m_n(W^n_S).
\]
Here \(W^n_S\) denotes the \(n\)-fold fibre product over \(S\).
The multiplication morphism \(H^n_S\to H\) is smooth: successive
changes of coordinates identify it with a projection, and
\(H/S\) is smooth. Its restriction \(m_n\) is smooth as well.
Thus \(V_n\) is open and \(W^n_S\to V_n\) is smooth and
surjective. Appending the identity gives \(V_n\subset V_{n+1}\).
Set
\[
 K=\bigcup_{n\ge1}V_n\subset H.
\]
This is an open subscheme, not merely a set of field-valued points.

Its represented étale sheaf is precisely the subgroup sheaf
generated by \(W\). Indeed, any section of \(K\) has a Zariski
cover on which it factors through some \(V_n\), and then an
étale cover lifting it through \(m_n\); it is locally a word
in \(W\). Conversely, such a word factors through \(V_n\),
and any section locally in the open subscheme \(K\) factors
through \(K\) globally. These statements hold on arbitrary
scheme bases. Since inverses and concatenation preserve local
words, this represented subsheaf is a subgroup sheaf. By Yoneda,
the group operations restrict to \(K\), so \(K\) is an open
subgroup scheme of \(H\). Since all sections of \(W\) are
additive words locally, \(K\) is contained in the subgroup
sheaf generated by the additive maps.

It remains to see \(K=H\). Over an algebraically closed field
\(\Omega\), \(K_\Omega\) is a nonempty open subgroup of the
connected finite-type group \(H_\Omega\). Its translates by
\(H(\Omega)\) cover \(H_\Omega\): their union is open and
contains every closed point, so its closed complement, if
nonempty, would have a closed \(\Omega\)-rational point, a
contradiction. Two translates are either equal or disjoint.
For if their open intersection is nonempty, it has an
\(\Omega\)-point; the usual group calculation with that point
identifies the two cosets. Therefore the complement of
\(K_\Omega\) is the union of the other open cosets. The
subgroup \(K_\Omega\) is both open and closed, so connectedness
gives \(K_\Omega=H_\Omega\). This is the coset argument and
does not require replacing connectedness by irreducibility.

Every geometric point of \(H\) thus lies in the open subscheme
\(K\), and \(K=H\). The subgroup sheaf generated by the additive
maps contains \(K\), and hence equals \(H\).
The same construction for an enlarged finite list proves the
conjugate clause. Applying it to \(H^0\) and using the given
\(\sigma_\gamma\) on the clopen pieces \(T_\gamma\), exactly as
in the first proof, proves the component supplement. The first
proof also gives that supplement for a smooth identity component
using only its local smooth coordinate neighbourhoods.
\end{proof}

\paragraph{Why the topology and the integral hypothesis matter.}
For \(H=\mathbb G_a\) and \(u(t)=2t\), the differential spans
over \(\mathbb Q\), but the map on the characteristic-two fibre
is zero, even after any étale base change. Thus rational
spanning cannot replace integral spanning.
For \(H=\mathbb G_a\times(C_2)_S\), the additive map
\(t\mapsto(t,0)\) spans the Lie algebra and generates the
identity component. The section \(\sigma=(0,1)\)
provides the other component. Even with this section, global
word generation is stronger than the claimed local statement:
over \(R=\mathbb Z/6\mathbb Z\), the sections of \((C_2)_S\)
correspond to the idempotents \(0,1,3,4\) of \(R\), with law
\(e\mathbin{\oplus}f=e+f-2ef\). Global words in the additive
image and \(\sigma\) have only the constant component indices
\(0,1\). The sections with idempotent \(3\) or \(4\) are
nevertheless such words on the two clopen pieces
\(\operatorname{Spec}\mathbb F_2\) and
\(\operatorname{Spec}\mathbb F_3\). This is exactly the
étale-sheaf generation proved above.
\space
\section{Integral divided powers and fibrewise parameters}
\label{sec:integral-divided-powers}

All rings are commutative and unital. An additive parameter through
\(g\in G(A)\) is an \(A\)-group homomorphism
\(u:\mathbf G_{a,A}\to G\) with \(u(1)=g\).
The underlying scheme of \(\mathbf G_{a,A}\) is
\(\operatorname{Spec}A[T]\).

\begin{theorem}[Integral divided powers and positive powers]
\label{thm:integral-divided-powers}
Let \(A\) be a torsion-free \(\mathbf Z\)-algebra,
\(G\hookrightarrow\operatorname{GL}_{r,A}\) a closed subgroup
scheme, and \(g\in G(A)\) such that \(N=g-I\) is nilpotent.
Put \(B=A\otimes_{\mathbf Z}\mathbf Q\) and \(X=\log(g)\)
in \(M_r(B)\). An additive parameter through \(g\) exists
if and only if
\[
                 \frac{X^j}{j!}\in M_r(A)
                 \qquad\text{for every }j\geq0,
\]
where \(M_r(A)\) is identified with its image in \(M_r(B)\).
It is then unique, and its composite with the given immersion is
the finite polynomial
\[
                         E(T)=\sum_{j\geq0}\frac{X^j}{j!}T^j.
\]

More generally, let \(A\) be any commutative ring,
\(G\hookrightarrow\operatorname{GL}_{r,A}\) a closed subgroup
scheme of finite presentation over \(A\), and \(g\in G(A)\)
fibrewise quasi-unipotent. Then there are \(m>0\) and an
\(A\)-group homomorphism
\[
                 u:\mathbf G_{a,A}\longrightarrow G,
                 \qquad u(1)=g^m.
\]
Here fibrewise quasi-unipotence means that for every geometric
point \(\bar s\to\operatorname{Spec}A\), there are an integer
\(a_{\bar s}>0\) and a homomorphism
\(\mathbf G_{a,\bar s}\to G_{\bar s}\) taking \(1\) to
\(g_{\bar s}^{a_{\bar s}}\). A constant homomorphism is allowed.
\end{theorem}

\sourcecredit{For the classical logarithm/exponential correspondence over a field
of characteristic zero, see \cite[Proposition~14.32]{MilneAlgebraicGroups2022};
this attribution concerns that characteristic-zero correspondence,
not the entire integral criterion over \(A\).
The first proof uses that correspondence and the foundations of \cite{PositivePowers2026}. The integer-interpolation argument below gives a second complete proof of the integral criterion, and the following direct construction gives a binomial and constructible-compactness proof of the arbitrary-ring clause.
}

\begin{proof}
\textbf{1. Injectivity and finite formal identities.}
The localization map \(A\to B\) is injective: an element in its
kernel is killed by a positive integer, and \(A\) is torsion-free.
Consequently the coefficientwise maps
\[
             A[T_1,\ldots,T_q]\longrightarrow B[T_1,\ldots,T_q]
\]
are injective for every finite number of variables. Neither ring
is assumed to be a domain or reduced.

Choose \(s\geq1\) such that \(N^s=0\). The logarithm means
\[
                 X=\sum_{k=1}^{s-1}\frac{(-1)^{k+1}}{k}N^k.
\]
It is \(N\) times a polynomial in \(N\), so \(X^s=0\).
The exponential sums used below are therefore finite. In
particular, the apparently infinite criterion is a finite
coefficient condition.

Here are the formal identities that will be used, with their
algebraic justification. In \(\mathbf Q[[Z]]\), write
\[
 L(Z)=\sum_{k\geq1}\frac{(-1)^{k+1}Z^k}{k},
 \qquad P(Z)=\sum_{k\geq0}\frac{Z^k}{k!}.
\]
The formal derivatives are \(L'(Z)=(1+Z)^{-1}\) and
\(P'(Z)=P(Z)\). Thus \(F=P\circ L\) satisfies
\[
                     (1+Z)F'(Z)=F(Z),\qquad F(0)=1.
\]
Coefficient comparison gives the unique solution \(F(Z)=1+Z\).
Likewise \(L(P(Z)-1)\) has derivative \(1\) and constant
coefficient zero, hence equals \(Z\).
For nilpotent substitutions these identities are finite identities
in a truncated polynomial ring. Substitution of one nilpotent
matrix is legitimate because only powers of that matrix occur.
It follows that
\[
                       \exp(X)=g,\qquad \log(\exp D)=D
\]
for any nilpotent matrix \(D\) over a \(\mathbf Q\)-algebra.

For \(D^q=0\), the same elementary calculation gives
\[
 \left(\sum_{i=0}^{q-1}\frac{T^iD^i}{i!}\right)
 \left(\sum_{j=0}^{q-1}\frac{U^jD^j}{j!}\right)
       =\sum_{k=0}^{q-1}\frac{(T+U)^kD^k}{k!}.
\]
Terms with \(i+j\geq q\) vanish. For \(i+j=k<q\), the
coefficient identity is \(\binom{k}{i}/k!=1/(i!j!)\).
This is a polynomial proof of the exponential addition law;
no analytic convergence or infinite matrix summation is involved.

\medskip
\noindent\textbf{2. Necessity from the actual matrix group law.}
Suppose \(u:\mathbf G_{a,A}\to G\) is a parameter through \(g\).
Its composite into \(\operatorname{GL}_{r,A}\) has entries in
\(A[T]\). Over \(B\), write its matrix as
\[
                    U(T)=\sum_{j=0}^{d}U_jT^j,\qquad U_0=I.
\]
Set \(D=U'(0)=U_1\), with \(U_1=0\) when \(d=0\).
The homomorphism property is the identity
\[
                       U(T+V)=U(T)U(V)
                       \quad\text{in }M_r(B[T,V]).
\]
Differentiate formally in \(V\) and put \(V=0\). One obtains
\(U'(T)=U(T)D\). Comparing every coefficient, including the
coefficient of \(T^d\), yields
\[
 (j+1)U_{j+1}=U_jD\quad(0\leq j<d),\qquad U_dD=0.
\]
Positive integers are units of \(B\), so induction gives
\[
              U_j=\frac{D^j}{j!}\quad(0\leq j\leq d),
              \qquad D^{d+1}=0.
\]
Thus \(U(T)=\exp(TD)\). Since \(U(1)=g\), Step 1 gives
\(D=\log g=X\). Each \(X^j/j!\) is the image of the integral
coefficient \(U_j\), or is zero when \(j>d\). This proves
necessity, including all coefficients and the finite nilpotence
needed to take the logarithm.

Every candidate has the same matrix \(\exp(TX)\) over \(B\).
The injectivity of \(A[T]\to B[T]\) makes the matrix unique
over \(A\). A closed immersion is a monomorphism, so uniqueness
of the composite is uniqueness of the morphism into \(G\).
No finite-presentation hypothesis on \(G\) was used.

\medskip
\noindent\textbf{3. Sufficiency as a matrix-group morphism.}
Suppose that all the divided powers are integral. Define
\[
                    E(T)=\sum_{j=0}^{s-1}\frac{X^j}{j!}T^j
                    \in M_r(A[T]).
\]
The entries of \(E(-T)\) are integral as well. Step 1 proves
\[
 E(T+U)=E(T)E(U),\quad E(0)=I,\quad
 E(T)E(-T)=E(-T)E(T)=I
\]
over \(B\); coefficientwise injectivity proves them over \(A\).
Thus this matrix defines an \(A\)-group homomorphism
\[
                  v:\mathbf G_{a,A}\longrightarrow
                            \operatorname{GL}_{r,A}.
\]
The equality \(E(1)=g\) also descends by injectivity.
It follows that \(E(n)=g^n\) for every integer \(n\geq0\).

We exhibited the inverse matrix rather than asserting that the
determinant is identically one. Over a nonreduced torsion-free
ring, a nilpotent matrix can have nonzero nilpotent trace.
The inverse above handles this case without an extra assumption.

\medskip
\noindent\textbf{4. The scheme-theoretic closed-subgroup condition.}
Let
\[
 R=A[z_{ij},w]/(w\det(z_{ij})-1)
\]
be the coordinate ring of \(\operatorname{GL}_{r,A}\), and
let \(J\subset R\) define its closed subgroup \(G\).
The morphism \(v\) gives a map \(v^*:R\to A[T]\).
The inverse determinant has the polynomial image
\(\det(E(-T))\). Consequently the pullback of every element of
\(R\) is an actual polynomial, not a formal series or a rational
function defined on only part of the line.

Fix any \(h\in J\), and put \(p(T)=v^*(h)\).
Since \(g^n\in G(A)\), one has \(p(n)=0\) in \(A\) for
every integer \(n\geq0\).
Choose a finite degree bound \(e\geq0\) for \(p\).
Writing \(p(T)=\sum_{j=0}^{e}b_jT^j\) after extension to \(B\)
and evaluating at \(0,1,\ldots,e\) gives the Vandermonde system
with matrix \((i^j)_{0\leq i,j\leq e}\).
Its determinant
\[
                         \prod_{0\leq i<j\leq e}(j-i)
\]
is a nonzero integer and hence a unit in \(B\).
The adjugate formula gives \(b_j=0\) for every \(j\).
Therefore \(p=0\) in \(B[T]\), and injectivity gives \(p=0\)
in \(A[T]\).

This applies to every \(h\in J\) separately. The ideal \(J\)
need not be finitely generated, and \(A\) need not be Noetherian.
Thus \(v^*(J)=0\), and \(v\) factors uniquely through a morphism
\(u:\mathbf G_{a,A}\to G\).
Its multiplication, identity and inverse identities follow from
those of \(v\), since the closed immersion is a monomorphism on
every base-changed test scheme. The value at \(1\) is \(g\).
This proves sufficiency and completes the first assertion.

\medskip
\noindent\textbf{5. Positive powers over an arbitrary coefficient ring.}
For this assertion put \(S=\operatorname{Spec}A\).
The base is affine, hence quasi-compact and quasi-separated.
The closed immersion into the affine \(S\)-scheme
\(\operatorname{GL}_{r,S}\) makes \(G\to S\) affine and
separated. Its finite presentation is a present hypothesis.
If a finitely presented closed subgroup is formulated as a
finitely presented closed immersion instead, its composite with
the finitely presented map \(\operatorname{GL}_{r,S}\to S\)
again has the required finite-presentation property.

The fibrewise hypothesis is exactly the hypothesis of the
already proved Theorem~\ref{thm:positive-power-existence},
also labelled Theorem~\ref{thm-pp-main-existence}.
Its quasi-compact and quasi-separated clause gives \(m>0\) and
\[
                   u:\mathbf G_{a,S}\longrightarrow G,
                   \qquad u(1)=g^m.
\]
All hypotheses of that theorem have been checked.
No flatness, smoothness or reducedness of \(G\) or \(A\)
has been added, and this assertion does not require that \(g-I\) be nilpotent. The complete existence theorem is an explicit dependency
of this step; it is not being proved independently a second time.
No uniqueness over an arbitrary torsion ring is asserted.
An empty base has its unique morphism, with any positive exponent.
\end{proof}

\subsection{The integer-interpolation proof of the integral criterion}

\begin{proof}[Another proof of the integral criterion]
\textbf{The finite rational polynomial.}
Write \(A_{\mathbb Q}=A\otimes_{\mathbb Z}\mathbb Q\).
Choose \(h\geq1\) with \(N^h=0\).  In the commutative
subalgebra generated by \(N\) inside \(M_r(A_{\mathbb Q})\),
the finite logarithm is
\[
 X=\sum_{i=1}^{h-1}\frac{(-1)^{i+1}}{i}N^i.
\]
It belongs to the ideal generated by \(N\), so \(X^h=0\).
The formal exponential and logarithm identities can therefore
be evaluated in this nilpotent ideal: all terms of degree at
least \(h\) vanish.  In particular
\[
 U(T)=\exp(TX)=\sum_{j=0}^{h-1}\frac{T^jX^j}{j!},
 \qquad U(0)=I,\qquad U(1)=I+N=g.
\]
For commuting multiples \(SX,TX\), multiplication of the finite
sums and the ordinary binomial identity give
\[
 U(S)U(T)=U(S+T),\qquad U(T)U(-T)=I.
\]
Thus \(U\) is a polynomial matrix giving an additive homomorphism
to \(\mathrm{GL}_{r,A_{\mathbb Q}}\).  This argument works over
nonreduced rational algebras as well; it does not use eigenvalues
or assert that the determinant is identically one for an arbitrary
nilpotent matrix over such an algebra.

\textbf{Integer interpolation over a rational algebra.}
We use the following elementary fact.  If \(R\) is a
\(\mathbb Q\)-algebra and \(P(T)\in R[T]\) has degree at most
\(d\), its coefficients are determined by
\(P(0),\ldots,P(d)\).  The Vandermonde determinant is
\(\prod_{0\leq i<j\leq d}(j-i)\), which is a nonzero rational
number and hence a unit in \(R\).  Consequently a polynomial
vanishing at all nonnegative integers is zero.  No assumption
that \(R\) is a domain or reduced is involved.

Let \(J\) be the ideal defining \(G\) in the affine group
\(\mathrm{GL}_{r,A}\).  For any \(F\in J\), substitution of
\(U(T)\) into \(F\) makes sense in \(A_{\mathbb Q}[T]\),
including the inverse-determinant coordinate because
\(U(-T)\) is a polynomial inverse.  At every nonnegative
integer \(n\), one has \(U(n)=g^n\in G(A)\), so this polynomial
vanishes.  Interpolation therefore proves \(F(U(T))=0\).
This applies to every element of \(J\), whether or not the ideal
is finitely generated.  Hence the rational parameter factors
through \(G_{A_{\mathbb Q}}\).

\textbf{Sufficiency and descent to the original ring.}
Assume that all divided powers \(X^j/j!\) have entries in
\(A\).  The displayed finite matrix \(U(T)\) then has entries
in \(A[T]\), as does \(U(-T)\).  Torsion-freeness gives
injective maps
\[
 A[T]\hookrightarrow A_{\mathbb Q}[T],\qquad
 A[S,T]\hookrightarrow A_{\mathbb Q}[S,T].
\]
The inverse and group-law identities established rationally
therefore hold over \(A\).  They give an actual morphism
\(\mathbb A^1_A\to\mathrm{GL}_{r,A}\) and its additive
homomorphism identity.  Every relation from \(J\) vanishes
after rationalization and thus vanishes already in \(A[T]\).
The morphism factors through \(G\), with value \(g\) at one.

\textbf{Necessity and uniqueness.}
Conversely, any additive parameter through \(g\), followed by
the closed immersion in \(\mathrm{GL}_{r,A}\), is represented
by a matrix \(V(T)\) with entries in \(A[T]\).  The group law
implies \(V(n)=g^n\) for all nonnegative integers \(n\).
After tensoring with \(\mathbb Q\), the matrices \(V(T)\) and
\(U(T)\) have identical values at all these integers.
The preceding interpolation, entry by entry, gives
\(V(T)=U(T)\) over \(A_{\mathbb Q}\).  Comparing coefficients
shows that every \(X^j/j!\) lies in \(M_r(A)\); those with
\(j\geq h\) are zero.  Two proposed parameters have the same
rational polynomial matrix and hence the same integral matrix
by injectivity.  The immersion of \(G\) is a monomorphism, so
the two parameters to \(G\) are identical.  No finiteness
assumption on \(G\) was required for this first assertion.
\end{proof}

\subsection{A direct integral proof of the positive-power assertion}
\label{subsec:linear-positive-power-envelope}

The following argument gives a distinct construction. It proves the arbitrary-ring
clause within the stated linear and finite-presentation hypotheses,
without using the general existence theorem.

\begin{proof}[Direct proof of the positive-power clause]
\textbf{1. A finite collection of fibrewise exponents.}
Let \(S=\operatorname{Spec}A\). An empty base is immediate,
so assume \(S\ne\varnothing\).
Fix a prime \(\mathfrak p\) and a geometric point above it.
The fibrewise hypothesis supplies \(a>0\) such that \(g^a\)
is the value at one of an additive-group homomorphism over
that geometric residue field.

In characteristic zero, the coefficient comparison
\(U'(T)=U(T)U'(0)\) from the first proof shows that this value
is the exponential of a nilpotent matrix, and hence is unipotent.
In characteristic \(p>0\), the homomorphism law gives
\[
                 (g^a)^p=u(p)=u(0)=I.
\]
Thus \((g^a-I)^p=0\) there. In either characteristic the
nilpotent matrix has nilpotence index at most \(r\): the
strict increases of its kernel filtration can occur at most
\(r\) times. Consequently \((g^a-I)^r=0\) over the geometric
residue field, and therefore over \(\kappa(\mathfrak p)\)
by injectivity of the field extension.

For each \(a>0\), let \(Z_a\subseteq S\) be the zero set of
the finitely many entries of \((g^a-I)^r\). These sets cover
\(S\). Each is clopen for the constructible topology, since
it is a finite intersection of sets \(V(f)\).
We include the compactness argument in precisely this form.
The general compactness theorem is
\cite[Tag~0901]{StacksPositivePowers2026}.
If no finite collection covered \(S\), the complements
\(S\setminus Z_a\) would have the finite-intersection property.
Extend them to an ultrafilter \(\mathcal U\) on \(S\), and put
\[
       \mathfrak p_{\mathcal U}
          =\{f\in A: V(f)\in\mathcal U\}.
\]
The inclusions
\(V(f)\cap V(h)\subseteq V(f+h)\) and
\(V(f)\subseteq V(bf)\), together with
\(V(fh)=V(f)\cup V(h)\), show that this is a prime ideal;
\(V(1)\) is empty and \(V(0)=S\).
Choose \(a\) such that \(\mathfrak p_{\mathcal U}\in Z_a\).
Every one of its finitely many defining entries belongs to
\(\mathfrak p_{\mathcal U}\). Their zero sets belong to
\(\mathcal U\), so their finite intersection \(Z_a\) belongs
to \(\mathcal U\), contradicting the choice of its complement.
This proves the required finite subcover.

Let \(a\) be a positive common multiple of the finitely many
exponents in that subcover. At a point covered by \(Z_c\),
write \(a=ck\). Then
\[
       g^a-I=(g^c-I)(I+g^c+\cdots+g^{c(k-1)}).
\]
The factors commute, so \(g^a-I\) is nilpotent in that fibre.
It is therefore nilpotent in every residue field.

\medskip
\noindent\textbf{2. A globally nilpotent matrix over the original ring.}
Set \(N=g^a-I\), and write its characteristic polynomial as
\[
              \det(TI-N)=T^r+c_1T^{r-1}+\cdots+c_r.
\]
Over every residue field it equals \(T^r\). Thus every \(c_i\)
belongs to every prime ideal and is nilpotent in \(A\).
For completeness, if an element were not nilpotent, localization
at its powers would be a nonzero ring; a maximal ideal of that
localization would give a prime of \(A\) not containing the
element.

Choose \(e_i\geq1\) with \(c_i^{e_i}=0\).
The ideal \(K=(c_1,\ldots,c_r)\) satisfies \(K^e=0\) for
\[
                         e=1+\sum_{i=1}^r(e_i-1):
\]
every product of \(e\) generators contains at least \(e_i\)
copies of some \(c_i\). The Cayley--Hamilton identity gives
\[
               N^r=-c_1N^{r-1}-\cdots-c_rI\in M_r(K).
\]
This identity is valid over an arbitrary commutative ring:
coefficient comparison in
\((TI-N)\operatorname{adj}(TI-N)=\det(TI-N)I\) proves it.
Products of \(e\) matrices with entries in \(K\) have entries
in \(K^e\). Hence
\[
                            N^{re}=0.
\]
Fix a positive integer \(b\) with \(N^b=0\). This is a
global nilpotence assertion in \(M_r(A)\); no reducedness
or bound on the characteristics has been assumed.

\medskip
\noindent\textbf{3. An integral binomial parameter in the ambient group.}
Put \(d=(b-1)!\). For \(0\leq j<b\), the polynomial
\(\binom{dT}{j}\) belongs to \(\mathbf Z[T]\).
For \(j=0\) it is \(1\). For \(j>0\), the numerator
\[
                   (dT)(dT-1)\cdots(dT-j+1)
\]
has zero constant coefficient and every other coefficient is
divisible by \(d\); because \(j!\mid d\), division by \(j!\)
has integral coefficients. Therefore
\[
                  P(T)=\sum_{j=0}^{b-1}\binom{dT}{j}N^j
                         \in M_r(A[T]).
\]

The group-law identity is integral before the substitution of
\(N\). In the torsion-free universal algebra
\[
                    \mathbf Z[Z]/(Z^b)
\]
define \(P_Z(T)\) by the same finite sum.
Over \(\mathbf Q[Z]/(Z^b)\), the binomial identity gives
\[
                         P_Z(T+U)=P_Z(T)P_Z(U).
\]
One proof of the scalar binomial identity first verifies it at
nonnegative integer pairs by the ordinary binomial theorem,
then uses polynomial interpolation in the two variables.
Both sides here have integral coefficients, so the injection
of the universal algebra into its rationalization proves the
identity over \(\mathbf Z[Z]/(Z^b)\).
Substitute the matrix \(N\); the powers of this one matrix
give a homomorphism from that commutative universal algebra.
Thus
\[
      P(T+U)=P(T)P(U),\qquad P(0)=I,\qquad P(T)P(-T)=I
\]
over \(A\). This defines an actual additive homomorphism to
\(\operatorname{GL}_{r,A}\). For every integer \(k\geq0\),
ordinary binomial expansion gives
\[
                         P(k)=(I+N)^{dk}=g^{adk}.
\]
The displayed polynomial inverse handles the determinant over
nonreduced rings; no determinant-one assertion is required.

\medskip
\noindent\textbf{4. Finite equations of the subgroup.}
The ideal defining \(G\) in the coordinate algebra of
\(\operatorname{GL}_{r,A}\) is finitely generated.
If finite presentation is stated for the closed immersion,
this is its defining affine condition. If it is stated for
\(G\to S\), the same conclusion follows from the following
presentation argument.

Write the ambient coordinate algebra as a quotient of
\(A[z_1,\ldots,z_M]\), with the inverse-determinant coordinate
among the \(z_j\). Write the coordinate algebra of \(G\) as
\[
                     C=A[y_1,\ldots,y_n]/(F_1,\ldots,F_t).
\]
For the given surjection from the ambient algebra to \(C\),
choose polynomials \(q_j(y)\) representing the images of
the \(z_j\), and choose polynomials \(h_i(z)\) lifting the
images of the \(y_i\). The kernel of \(A[z]\to C\) is
generated by the finite list
\[
             F_\nu(h(z)),\qquad z_j-q_j(h(z)).
\]
Indeed the quotient by this list maps to \(C\), and
\(y_i\mapsto h_i(z)\) gives its inverse: the relations
\(F_\nu\) vanish, the displayed \(z_j\)-relations make one
composition the identity, and \(h_i(q(y))=y_i\) already
holds in \(C\). Passing to the ambient quotient proves the
assertion about its defining ideal.

Choose generators \(H_1,\ldots,H_t\) of that ideal, and
substitute the polynomial matrix \(P(T)\), including its
polynomial inverse determinant. The resulting polynomials
\[
                             f_i(T)=H_i(P(T))\in A[T]
\]
satisfy \(f_i(n)=0\) for every nonnegative integer \(n\),
and \(f_i(0)=0\). The latter equality also follows directly
from \(P(0)=I\in G(A)\).

\medskip
\noindent\textbf{5. One dilation kills all subgroup equations.}
Take a common degree bound \(h\geq0\) for the finitely many
\(f_i\), and put
\[
                  D=\prod_{j=1}^{h}j!,
\]
with empty product \(1\). The matrix of evaluation at
\(0,1,\ldots,h\) has determinant \(D\).
Multiplication by its integral adjugate shows that \(D\)
annihilates every coefficient of each \(f_i\), over \(A\)
itself. This is an annihilation statement, not inversion
of \(D\) in a ring possibly having integer torsion.
Since each constant coefficient is zero, every remaining
coefficient acquires a positive power of \(D\) under the
substitution \(T\mapsto DT\). Consequently
\[
                              f_i(DT)=0\quad\text{for every }i.
\]
If the defining ideal is zero, take \(h=0\) and \(D=1\).

The homomorphism \(P(DT)\) therefore factors through \(G\).
Its value at one is \(P(D)=g^{adD}\).
The integer \(adD\) is positive. This proves the whole
arbitrary-ring clause by the original integral construction,
including the additional dilation needed for a ring with torsion.
\end{proof}

\subsection{Exact fibrewise values without an integral parameter}

\begin{counterexample}[Fibrewise parameters do not imply an integral parameter]
\label{cex:fibrewise-integral-matrix-parameter}
Let \(N\in M_5(\mathbb Z)\) have successive superdiagonal
entries \((1,2,3,2)\) and all other entries zero, and put
\(g=I+N\).  Every geometric fibre of \(g\) is the value at
one of an additive one-parameter subgroup.  Nevertheless,
there is no homomorphism
\(\mathbb G_{a,\mathbb Z}\to\mathrm{GL}_{5,\mathbb Z}\)
with value \(g\) at one.  The integral divided-power condition
in Theorem~\ref{thm:integral-divided-powers}, rather than the
fibrewise condition alone, is the exact criterion in its
torsion-free nilpotent setting.
\end{counterexample}

\sourcecredit{The first proof uses the binomial parameter over \(\mathbb Z[1/2]\); the second gives a truncated-logarithm proof, including every characteristic
and the explicit rational divided-power obstruction.}

\begin{proof}
The second, third and fourth powers of \(N\) have, respectively,
the only nonzero superdiagonals
\[
 N^2:(2,6,6),\qquad N^3:(6,12),\qquad N^4:(12),
 \qquad N^5=0.
\]
For example, the entries of \(N^j\) are products of the
\(j\) consecutive indicated superdiagonal entries.  Thus
\[
 B(T)=\sum_{j=0}^{4}\binom{T}{j}N^j
 \in M_5(\mathbb Q[T])
\]
has first superdiagonal \((T,2T,3T,2T)\), second
superdiagonal
\[
 \bigl(T(T-1),3T(T-1),3T(T-1)\bigr),
\]
third superdiagonal
\[
 \bigl(T(T-1)(T-2),2T(T-1)(T-2)\bigr),
\]
and top-right entry
\[
 B_{15}(T)=\frac{T(T-1)(T-2)(T-3)}{2}
 =\frac12T^4-3T^3+\frac{11}{2}T^2-3T.
\]
In particular all its coefficients belong to
\(\mathbb Z[1/2]\).  Its diagonal is one, so it is invertible
over this polynomial ring.

The identity \(B(S+T)=B(S)B(T)\) holds over \(\mathbb Q\).
One direct verification uses the coefficient identity
\(\binom{S+T}{j}=\sum_{i=0}^j\binom{S}{i}\binom{T}{j-i}\),
obtained first for pairs of nonnegative integers from the
ordinary binomial theorem and then for the polynomial in
\(S,T\) by interpolation in each variable.  Terms containing
\(N^5\) vanish.  Both sides have coefficients in
\(\mathbb Z[1/2]\), whose injection into \(\mathbb Q\)
therefore proves the identity over that ring.  Also
\(B(0)=I\) and \(B(1)=g\).  Hence \(B\) supplies a parameter
over every geometric fibre of odd characteristic and over
the characteristic-zero fibre.

Modulo two the displayed entries of \(N^2\) are all zero.
Consequently the matrix
\[
                       I+T\overline N
\]
over \(\mathbb F_2[T]\) satisfies the additive group law,
has inverse \(I-T\overline N\), and takes one to
\(\overline g\).  Its base change supplies the missing
geometric characteristic-two fibres.  This establishes the
exact fibrewise additive-value assertion at every point,
not only matrix unipotence.

Suppose an integral parameter \(V(T)\) existed.  Its matrix
entries would lie in \(\mathbb Z[T]\).  At every nonnegative
integer \(n\), the group law gives \(V(n)=g^n=B(n)\).
Rational interpolation entry by entry forces
\(V(T)=B(T)\) over \(\mathbb Q\).  The coefficient of
\(T^4\) in the top-right entry would then be \(1/2\),
contrary to integrality.  This excludes every integral
parameter, not merely the displayed rational candidate.
The preceding theorem supplies the exact replacement
criterion and also distinguishes existence after a positive
power from existence through \(g\) itself.

\medskip
\noindent\textbf{The truncated-logarithm and divided-power method.}
There is also an exponential description. We give every
characteristic and the exact logarithmic obstruction.
In characteristic \(p\), put \(r=2\) for \(p=2\), \(r=3\)
for \(p=3\), and \(r=5\) for \(p\ge5\). The displayed
superdiagonals show respectively that
\(\overline N^2=0\), \(\overline N^3=0\), and
\(\overline N^5=0\). All integers from \(1\) to \(r-1\)
are invertible in that characteristic. Define
\[
 X_p=\sum_{j=1}^{r-1}\frac{(-1)^{j+1}}{j}\overline N^j,
 \qquad
 E_p(T)=\sum_{j=0}^{r-1}\frac{T^jX_p^j}{j!}.
\]
Since \(X_p\) is a multiple of \(\overline N\),
\(X_p^r=0\). Expanding the product and using the ordinary
binomial formula gives
\[
 E_p(S)E_p(T)
 =\sum_{k=0}^{r-1}X_p^k
       \sum_{i=0}^k\frac{S^iT^{k-i}}{i!(k-i)!}
 =E_p(S+T).
\]
All terms of total degree at least \(r\) vanish, and every
displayed denominator is a unit. Moreover \(E_p(0)=I\),
\(E_p(T)^{-1}=E_p(-T)\), and \(E_p(1)=I+\overline N\).
For the last equality, take the formal identity
\(\exp(\log(1+Z))=1+Z\) modulo \(Z^r\). Its truncations
have denominators built only from \(1,\ldots,r-1\), so
the identity over \(\mathbb Q[Z]/(Z^r)\) holds in the
corresponding localization of \(\mathbb Z[Z]/(Z^r)\);
it can be reduced in characteristic \(p\) and evaluated
at \(\overline N\). This proves the exact additive-value
assertion by the original exponential method, separately
in every characteristic. The same finite formulas with
\(r=5\) over \(\mathbb Q\) treat characteristic zero.

Over \(\mathbb Q\), direct multiplication now gives
\[
 X=\log(I+N)=N-\frac{N^2}{2}+\frac{N^3}{3}-\frac{N^4}{4}
  =\begin{pmatrix}
   0&1&-1&2&-3\\
   0&0&2&-3&4\\
   0&0&0&3&-3\\
   0&0&0&0&2\\
   0&0&0&0&0
   \end{pmatrix}.
\]
Every entry of \(X\) is integral. Squaring and cubing the
polynomial in \(N\), with \(N^5=0\), gives
\[
 X^2=N^2-N^3+\frac{11}{12}N^4,\qquad
 X^3=N^3-\frac32N^4,\qquad
 X^4=N^4=12E_{15}.
\]
For example, the fourth-superdiagonal coefficient in
\(X^2\) is \(2/3+1/4=11/12\), and that in \(X^3\) is
three times \(-1/2\). Thus
\[
 \frac{X^2}{2}=\frac{N^2}{2}-\frac{N^3}{2}
                  +\frac{11N^4}{24},
 \qquad
 \frac{X^3}{6}=\frac{N^3}{6}-\frac{N^4}{4},
 \qquad
 \frac{X^4}{4!}=\frac12E_{15}.
\]
In particular \((X^2/2)_{15}=11/2\), whereas
\((X^3/6)_{15}=-3\). The fourth divided power, and already
the second one, fails to be integral. This is precisely
the necessary divided-power condition of
Theorem~\ref{thm:integral-divided-powers}.
It also gives a direct comparison with the first proof:
the rational parameter \(\exp(TX)\) has value \(g\), hence
equals \(B(T)\) by the already established rational
uniqueness. Its top-right entry is
\[
 -3T+\frac{11}{2}T^2-3T^3+\frac12T^4,
\]
the same polynomial found there. Thus the logarithmic
obstruction excludes every integral parameter and requires
neither an additional computation program nor an assumption
that failure of the displayed candidate suffices by itself.
\end{proof}
\space
\section{Further positive-power constructions and their exact scope}
\label{sec:lie-positive-power-original-methods}

This section states further positive-power assertions in their full scope. Several of them are forms of results already proved in the preceding sections; for these it gives constructions different from the proofs already printed: the vector-torsor argument over dual numbers, a nonreduced one-dimensional counterexample, and a discrete-valuation argument using a compactification and integer translations.  The standard nilpotent thickenings and the nonflat
closed-patching example are included explicitly.

\sourcecredit{The classical inputs are credited where used. The second construction in Theorem~\ref{thm:lm8-nonreduced-nonqs} uses the local transition and the elliptic construction.
}

\subsection{Dual numbers and the vector-torsor method}

\begin{proposition}[The dual-number assertion]
\label{prop:lm8-dual-numbers}
Let \(k\) be a field of characteristic zero, let
\(A=k[\epsilon]/(\epsilon^2)\), and let \(G/A\) be a separated
group scheme of finite presentation.  If \(g\in G(A)\) reduces to
an element of a unipotent algebraic subgroup of \(G_k\), there is
a unique \(A\)-group homomorphism
\[
                  u:\mathbb G_{a,A}\longrightarrow G,
                  \qquad u(1)=g.
\]
If its reduction is only quasi-unipotent, a positive power of
\(g\) has such a parameter, unique for that prescribed value.
There is no affineness, linearity, smoothness or flatness
assumption on \(G\).  In particular the assertion applies over
\(\mathbb Q[\epsilon]/(\epsilon^2)\).
\end{proposition}

\begin{proof}
The chart construction in Lemma~\ref{lem:artinian-restriction},
specialized to the basis \(1,\epsilon\), represents
\[
                  R=\operatorname{Res}_{A/k}G
\]
by a separated finite-type \(k\)-group scheme.  Explicitly, in an
affine presentation one writes each coordinate as \(a+\epsilon b\)
and equates its two coefficients in every defining relation.
For an arbitrary test scheme \(T\), the projection
\(T_A\to T\) is finite and a universal homeomorphism.  The locus
where a map \(T_A\to G\) factors through a particular affine
open is the complement of the image of the closed complement.
It is open, commutes with base change, and these loci cover \(T\).
Thus the affine representing charts cover and glue.  Equality is
a closed coefficient condition in the basis \(1,\epsilon\), so
the resulting scheme is separated.

Write \(r:R\to G_k\) for reduction and
\(D=e^*\Omega_{G_k/k}\).  For every \(k\)-algebra \(C\), including
nonreduced \(C\), subtraction of the identity lift identifies
\[
 \ker\bigl(G(C[\epsilon]/(\epsilon^2))\to G_k(C)\bigr)
       =\operatorname{Hom}_C(D\otimes_k C,\epsilon C).
\]
Multiplicativity of a lift is precisely the derivation rule:
the product of two values in \(\epsilon C\) is zero.
The group product adds these derivations.  Consequently
\[
             K=\ker r
               \simeq\operatorname{Hom}_k(D,\epsilon k)_a
\]
is a vector group.  This calculation uses the identity section
and base change of relative differentials, and does not require
that \(G\) be flat.

Let \(g_0=r(g)\).  In a unipotent algebraic subgroup containing
\(g_0\), the exponential gives the homomorphism
\[
                t\longmapsto\exp(t\log g_0).
\]
Its algebraic image \(H\) is trivial or isomorphic to
\(\mathbb G_{a,k}\); the integer points show that it is the
closed cyclic subgroup generated by \(g_0\).
Cartier's theorem and the algebraic-group image theorem apply
to \(r\).  Its actual image is closed and contains \(g_0\),
hence contains \(H\).  Therefore
\[
             P=r^{-1}(H)\longrightarrow H
\]
is faithfully flat, has kernel \(K\), and contains \(g\).
It is a torsor under the vector group \(K\).

We spell out the affine torsor argument.
Write \(H=\operatorname{Spec}B\) and \(K\simeq\mathbb G_a^d\).
A finite affine open cover of the finite-type torsor \(P\)
gives a faithfully flat affine cover
\(\operatorname{Spec}C\to\operatorname{Spec}B\) on which it has
a section.  The difference between the two pullbacks of this
section is an element of \((C\otimes_B C)^d\) satisfying the
additive cocycle identity.  The faithfully flat Amitsur complex
\[
 0\longrightarrow B\longrightarrow C
 \longrightarrow C\otimes_B C
 \longrightarrow C\otimes_B C\otimes_B C
\]
is exact: after tensoring with the faithfully flat \(B\)-algebra
\(C\), the additional factor supplies the usual contracting
homotopy, and exactness descends by faithful flatness.
Thus this cocycle is the difference of the two pullbacks of
one element of \(C^d\).  Translating the chosen section by that
element makes it descend to \(H\).  The torsor is consequently
isomorphic, as an \(H\)-scheme, to \(H\times K\).
Equivalently, its class in
\(H^1_{\mathrm{fppf}}(H,\mathcal O_H^d)\) is zero.
In particular \(P\) is affine.

Now the unipotent extension theorem applies to the actual
sequence \(1\to K\to P\to H\to1\).  It makes \(P\) unipotent.
For \(X=\log g\in\operatorname{Lie}(P)\), the map
\(t\mapsto\exp(tX)\) is a group homomorphism:
the multiples \(tX\) commute over every test algebra, so the
commuting exponential identity holds functorially.
Adjunction for restriction of scalars gives the required
homomorphism over \(A\).

Two such homomorphisms correspond to \(k\)-morphisms
\(\mathbb A^1_k\to R\) agreeing at every integer.  Their closed
equalizer is all of the reduced affine line, since a polynomial
over a characteristic-zero field vanishing at every integer
is zero.  This proves uniqueness.  For quasi-unipotent reduction
first choose a power whose reduction is unipotent.

Finally the nonflat example
\[
                    G=\operatorname{Spec}A[x]/(\epsilon x)
\]
has restriction of scalars \(\mathbb G_{a,k}\) and zero reduction
map: over every \(C\), the relation on \(a+\epsilon b\) is
\(\epsilon a=0\), hence \(a=0\).  Nevertheless the section
\(\epsilon b\) is reached by \(t\mapsto\epsilon bt\).
This is the whole example of
Example~\ref{ex:artinian-nonflat-reduction}, and verifies the
necessity of using the actual image rather than a surjectivity
assumption.
\end{proof}

\sourcecredit{Cartier's theorem and representability are
\cite[Tags 047N and 05Y8]{StacksPositivePowers2026}.
The image theorem, unipotent extensions, and exponential are
\cite[Theorem 1.72, Corollary 14.7 and Proposition 14.32]
{MilneAlgebraicGroups2022}.  The exact Amitsur and quasi-coherent descent interfaces are
\cite[Tags 023L, 023M, 03FJ and 03DW]{StacksPositivePowers2026}.
The preceding Artinian section gives the separate proof by
fpqc descent of affineness.}

\subsection{The complete common-dilation scope}

\begin{proposition}[Common dilation, including a base flat over \(\mathbb Z\)]
\label{prop:lm8-common-dilation}
Let \(S\) be quasi-compact and let \(G/S\) be separated and
locally of finite presentation.
Two homomorphisms \(u,v:\mathbb G_{a,S}\to G\) with
\(u(1)=v(1)\) agree after precomposition by \([d]\), for some
integer \(d>0\).  They already agree if \(S\) is a
\(\mathbb Q\)-scheme or is flat over \(\mathbb Z\).

If \(T\to S\) is faithfully flat and quasi-compact and
\(u_T(1)=g_T^m\), for \(m>0\) and \(g\in G(S)\), some
\(u_T\circ[d]\) descends to a homomorphism over \(S\)
with value \(g^{md}\).  On a quasi-compact quasi-separated
base, Zariski-local existence through positive powers therefore
implies global existence through a positive power.
No affineness or flatness of \(G\) is assumed.
\end{proposition}

\begin{proof}
This is the full scope of the already proved
Theorem~\ref{thm:positive-powers-descent}, under a slightly stronger local finite-presentation hypothesis.  Its coefficient argument is as follows.
On an affine open \(\operatorname{Spec}B\subset S\), the closed
equalizer is cut out in \(B[T]\) by finitely many polynomials.
Every such polynomial vanishes at every integer, since both
homomorphisms take \(n\) to the same group power.
For a polynomial of degree at most \(b\), the Vandermonde
matrix at \(0,1,\ldots,b\) has determinant
\[
                   \Delta_b=\prod_{j=1}^{b}j! .
\]
Its adjugate shows that \(\Delta_b\) kills every coefficient.
The constant coefficient is already zero.  Substituting
\(\Delta_bT\) therefore kills the polynomial.
A common multiple for the finitely many defining polynomials,
and then for a finite affine cover of \(S\), gives \(d\).

Here is also the literal flat-base argument, without a
finiteness assumption on the equalizer ideal.
If \(B\) is a \(\mathbb Q\)-algebra, the determinant
\(\Delta_b\) is invertible, so each individual polynomial in
that ideal is zero.  If \(B\) is flat over \(\mathbb Z\),
then \(B\) is torsion-free and
\[
                   B[T]\longrightarrow(B\otimes_{\mathbb Z}
                   \mathbb Q)[T]
\]
is injective.  Over the target ring the two maps agree by the
rational argument.  Their equalizer ideal is therefore zero
already in \(B[T]\).  The assertion is local on \(S\);
neither quasi-compactness of \(S\) nor a finiteness hypothesis
on \(G\) is needed for this particular uniqueness clause.

In the descent assertion \(T\) and \(T\times_S T\) are
quasi-compact.  Apply the common-dilation result to the two
pullbacks of \(u_T\) on \(T\times_S T\).
They then satisfy the descent equality, and fpqc descent of
morphisms gives the map over \(S\).  Its group law and value
are checked after the faithfully flat base change.
For Zariski gluing, take a finite affine cover subordinate to
the given local parameters, first align their values by a common
multiple of their exponents, and use their disjoint union
\(T\to S\).  Quasi-separatedness makes this covering map
quasi-compact.  The preceding descent assertion applies.
\end{proof}

\sourcecredit{The proof is the Vandermonde, equalizer and descent method of Section~\ref{sec:positive-powers-descent}, where the \(\mathbb Z\)-flat clause is also proved.}

\subsection{A nonreduced counterexample}

\begin{theorem}[A nonreduced counterexample in relative dimension one]
\label{thm:lm8-nonreduced-nonqs}
There is a one-dimensional quasi-compact scheme \(S\), neither
quasi-separated nor affine, and a separated smooth affine
group scheme \(H/S\) of finite presentation with geometrically
connected fibres of dimension one, carrying a fibrewise
unipotent section \(h\), such that no positive power \(h^m\)
is the value at one of an \(S\)-homomorphism from
\(\mathbb G_a\).
Over the same base there is also a non-affine smooth separated
group scheme of finite presentation, with geometrically
connected fibres, having the same property.
\end{theorem}

\begin{proof}
For every prime \(p\geq5\), set
\[
 A_p=\mathbb F_p[\epsilon]/(\epsilon^2),\qquad
 A=\prod_{p\geq5}A_p,\qquad R=A[z],\qquad X=\operatorname{Spec}R.
\]
Let \(e_p\in A\) be the idempotent supported on the \(p\)-factor.
The open
\[
              U=\bigcup_{p\geq5}D(e_p)
                =\coprod_{p\geq5}\operatorname{Spec}A_p[z]
\]
is not quasi-compact: its displayed disjoint open cover has
no finite subcover.  Glue two copies \(X_1,X_2\) of \(X\)
along \(U\) by the identity.  The resulting scheme \(S\) is
quasi-compact, but its two affine opens have non-quasi-compact
intersection, so it is not quasi-separated and cannot be affine.

Its dimension is exactly one.  The ideal
\(\prod_p\epsilon\mathbb F_p\subset A\) is square-zero, and
its quotient is \(\prod_p\mathbb F_p\).
For every element \(a\) of that product, componentwise inversion
on the nonzero coordinates gives \(b\) with \(a=a^2b\).
Every prime of the product is consequently maximal.
In a chain of primes of its polynomial ring the contractions
are therefore the same maximal ideal \(\mathfrak q\).
The chain is a chain in
\((A_{\mathrm{red}}/\mathfrak q)[z]\), so has length at most one.
The ideals \(\mathfrak q[z]\subsetneq\mathfrak q[z]+(z)\)
give a chain of length one.  Removing nilpotents does not change
the prime spectrum, proving \(\dim X=\dim S=1\).

On the \(p\)-component of \(U\), put
\[
 \alpha_p(T)=T+\epsilon(T^p-T),\qquad
 \beta_p(T)=T-\epsilon(T^p-T).
\]
These polynomials are additive.  Moreover
\(\alpha_p(T)^p=\beta_p(T)^p=T^p\) and
\(\epsilon\alpha_p(T)=\epsilon\beta_p(T)=\epsilon T\);
substitution proves
\(\alpha_p\circ\beta_p=\beta_p\circ\alpha_p=T\).
Both fix every integer, since its image is in \(\mathbb F_p\).
The disjoint union of the \(\alpha_p\) is an automorphism over
\(U\).  It need not have a uniform degree on that
non-quasi-compact open.

Glue \(\mathbb G_{a,X_1}\) to \(\mathbb G_{a,X_2}\) with
these transition maps.  Because they are group automorphisms,
the group operations glue to a group scheme \(H/S\).
Affineness, smoothness, separatedness and finite presentation
hold on the two base charts, hence over \(S\).
Each geometric fibre is \(\mathbb G_a\).
The constant sections \(1\) glue to \(h\); on either fibre chart
the map \(T\mapsto T\) is an additive parameter through its value.

Suppose a global homomorphism has value \(h^m\), with \(m>0\).
On the two affine charts it is given by additive polynomials
\[
                 P_1(T),P_2(T)\in R[T],
                 \qquad P_1(1)=P_2(1)=m.
\]
Choose a prime \(p\) larger than both degrees and not dividing
\(m\).  On \(A_p[z]\), the coefficient of \(T^{j-1}V\) in
\(P_i(T+V)-P_i(T)-P_i(V)\) is \(j a_{ij}\).
For \(2\leq j<p\), the integer \(j\) is a unit of \(A_p[z]\),
so all coefficients of degree at least two vanish.
Additivity gives zero constant term and the value at one
then gives \(P_1(T)=P_2(T)=mT\) on that component.
Their transition identity would be
\[
                  mT=\alpha_p(mT)
                     =mT+\epsilon m(T^p-T).
\]
The last polynomial has nonzero coefficient \(\epsilon m\)
in degree \(p\), a contradiction.
This rules out every positive exponent, by polynomial identities
over the full nonreduced ring, not merely by evaluation on its points.

For the non-affine variant, use the elliptic scheme
\[
         E:\quad Y^2Z=X^3-XZ^2,\qquad O=(0:1:0)
\]
over \(\mathbb Z[1/2]\).  The discriminant is \(64\).
The smoothness, flatness, geometrically connected fibres and
group structure were proved in the elliptic-factor part of
Theorem~\ref{thm:positive-power-nonqs-counterexample}.
Since \(2\) is a unit of \(A\), set
\[
                         G=H\times_S E_S,\qquad g=(h,O).
\]
Its fibres are connected and contain the closed elliptic curve
\(\{0\}\times E_{\bar s}\), so \(G/S\) is not affine.
The additive factor gives the required fibrewise parameters.
A global parameter through \(g^m\) would project to one
through \(h^m\), which has just been ruled out.

If only finitely many prime components are retained in the
overlap, an exponent divisible by all those primes makes
the maps \(T\mapsto mT\) compatible.
With identity transitions no dilation is needed.
These exact comparisons locate the obstruction in the
non-quasi-compact overlap with unbounded residue characteristics.
\end{proof}

\sourcecredit{The reduced-base, relative-dimension-two construction of
Section~\ref{sec:positive-power-nonqs-counterexample}
is a different example.  Both disprove a statement with only a
quasi-compact base hypothesis; neither disproves the
quasi-compact quasi-separated or Noetherian assertions.
The elliptic input is credited to
\cite[\S5.3, Theorem 5.10, pp.~61--63]{SchraenModularCurvesNotes}.}

\subsubsection*{An almost-constant base and a direct degree obstruction}

The following second construction proves the same complete theorem.
Its base uses finite exceptional residue coordinates, and the
obstruction uses the leading degree after reduction modulo the
square-zero ideal. The preceding product-ring construction and
its additive-coefficient proof remain separate.

\begin{proof}[A second construction over an almost-constant coefficient ring]
\textbf{1. The coefficient ring and its prime chains.}
Put \(R=\mathbf Z[1/2]\), let \(\mathcal P\) be the set of odd
primes, and put \(B_p=\mathbf F_p[\epsilon]/(\epsilon^2)\).
The symbol \(\epsilon\) denotes the element of the indicated
component; no common characteristic is assigned to \(R\).
For \(a\in R\), let \(\bar a_p\) be its image in the constant
subfield \(\mathbf F_p\subset B_p\). Define
\[
 A=\left\{(a,(b_p)_p)\in R\times\prod_{p\in\mathcal P}B_p:
                  b_p=\bar a_p\text{ for all but finitely many }p\right\}.
\]
Componentwise addition and multiplication preserve this condition:
the exceptional set of either operation is contained in the union
of the two finite exceptional sets. Thus \(A\) is a ring, and
\(a\mapsto(a,(\bar a_p)_p)\) is a unital ring homomorphism
splitting the first-coordinate map \(A\to R\). Its kernel is
\[
                       I=\bigoplus_{p\in\mathcal P}B_p,
                       \qquad A/I=R.
\]
Let \(e_p\) be the element with first coordinate zero, value one
in the \(p\)-coordinate and zero in every other coordinate.
These are pairwise orthogonal idempotents and
\[
                 e_pA\simeq B_p,\qquad
                 A/(1-e_p)A\simeq B_p.
\]

A prime containing \(I\) is the inverse image of a prime of \(R\).
If a prime \(\mathfrak q\) does not contain \(I\), some \(e_p\)
lies outside it: an element of \(I\) has finite support and is a
finite sum of its \(e_p\)-multiples. Primality then implies
\(1-e_p\in\mathfrak q\). Since \(B_p\) has just one prime,
namely \((\epsilon)\), there is exactly one such prime
\[
                \mathfrak q_p=\ker(A\longrightarrow B_p
                                             \longrightarrow\mathbf F_p).
\]
It is incomparable with every prime containing \(I\):
\(e_p\) belongs to all the latter and not to \(\mathfrak q_p\),
whereas \(1-e_p\in\mathfrak q_p\) has image one in \(R\).
The same idempotents show that distinct \(\mathfrak q_p\) are
incomparable. All nontrivial prime chains consequently lie in
\(V(I)\simeq\operatorname{Spec}R\). This closed subset has
dimension one, including the chain \((0)\subset(3)\) in \(R\).
Therefore \(\dim A=1\). The construction is intentionally
nonreduced: the nonzero element supported at \(p\) with value
\(\epsilon\) has square zero.

\medskip
\noindent\textbf{2. The doubled base.}
Set \(X=\operatorname{Spec}A\) and
\[
             U=\bigcup_{p\in\mathcal P}D(e_p)
               =\coprod_{p\in\mathcal P}\operatorname{Spec}B_p.
\]
Localization at an idempotent identifies the corresponding open
and closed subscheme with \(\operatorname{Spec}(e_pA)\).
Its underlying space is a nonempty singleton. The displayed
open cover of \(U\) has no finite subcover, so \(U\) is not
quasi-compact.

Glue two copies \(X_1,X_2\) of \(X\) along \(U\) by the
identity, obtaining \(S=X_1\cup_U X_2\).
Open gluing is a scheme construction, with
\(X_1\cap X_2=U\). The two maps to \(\operatorname{Spec}R\)
agree on \(U\) and give an \(R\)-scheme structure.
The finite affine cover makes \(S\) quasi-compact.
Krull dimension is local on this affine cover, so \(\dim S=1\).
It is not quasi-separated: the inverse image of
\(X_1\times_{\operatorname{Spec}\mathbf Z}X_2\) under the
diagonal is \(U\). If the diagonal were quasi-compact, this
inverse image of an affine open would be quasi-compact,
contradicting the preceding cover. In particular \(S\) is
not affine, since affine schemes are quasi-separated.

\medskip
\noindent\textbf{3. Actual group automorphisms on every overlap.}
Over \(B_p\) define
\[
          \alpha_{p,+}(T)=T+\epsilon(T^p-T),\qquad
          \alpha_{p,-}(T)=T-\epsilon(T^p-T).
\]
For any \(B_p\)-algebra, Frobenius gives
\((T+V)^p=T^p+V^p\). These two polynomials are therefore
additive in the polynomial sense over the base ring.
They fix zero and one. Since \(p\geq3\) and
\(\epsilon^2=0\), one has \(\epsilon^p=0\), hence
\[
        \alpha_{p,\pm}(T)^p=T^p,\qquad
        \epsilon\alpha_{p,\pm}(T)=\epsilon T.
\]
Substitution proves both identities
\[
       \alpha_{p,-}(\alpha_{p,+}(T))=T,\qquad
       \alpha_{p,+}(\alpha_{p,-}(T))=T
\]
as identities in \(B_p[T]\). Thus they are inverse
automorphisms of the group scheme \(\mathbf G_{a,B_p}\),
not merely mutually inverse functions on residue-field points.

On \(X_i\), take \(G_i=\mathbf G_{a,X_i}\).
The maps \(\alpha_{p,+}\) form an isomorphism
\(G_1|_U\to G_2|_U\). A morphism on the disjoint union \(U\)
is specified by its morphisms on all its open components; their
degrees need not admit a uniform bound on this non-quasi-compact
open. Glue along this isomorphism. Group multiplication, inversion
and identity glue, since the transition maps preserve all of them.
This yields a commutative \(S\)-group scheme \(G\).

Each restriction \(G|_{X_i}\to X_i\) is an affine line.
Affineness, separatedness and smoothness of a morphism are local
on its target for an open cover, so these properties hold for
\(G\to S\). One can see relative affineness directly by gluing
the quasi-coherent polynomial algebras along their stated algebra
isomorphism and taking their relative spectrum.
The same description gives local finite presentation, and the
affine morphism is quasi-compact and quasi-separated; thus the
morphism is of finite presentation. Its geometric fibres are
affine additive lines, in particular geometrically connected
and of dimension one.

\medskip
\noindent\textbf{4. Exact geometric values and the global obstruction.}
The constant section one on each \(G_i\) is preserved by
every \(\alpha_{p,+}\). These sections glue to \(g\in G(S)\).
Since the local group laws are additive, the \(m\)-th group power
\(g^m\) is represented by the constant section \(m\) on both
charts. For any geometric point \(\bar s\), choose a chart
containing it. The identity homomorphism of its additive line
is a parameter through \(g_{\bar s}=1\).
Thus the asserted fibrewise unipotence holds in the exact
additive-value sense, with no fibrewise power needed.

Suppose there were a positive integer \(m\) and an
\(S\)-group homomorphism
\[
                 u:\mathbf G_{a,S}\longrightarrow G,\qquad
                 u(1)=g^m.
\]
On each affine chart its coordinate is an actual polynomial
\(u_i(T)\in A[T]\). These satisfy
\[
                    u_i(0)=0,\qquad u_i(1)=m.
\]
Choose \(D\geq1\) bounding the degrees of both polynomials.
Choose an odd prime \(p>\max(D,m)\), using the unboundedness
of the primes. Map their coefficients to \(B_p\), obtaining
\(v_i\in B_p[T]\), and write \(q\in\mathbf F_p[T]\) for
the reduction of \(v_1\) modulo \(\epsilon\).
Compatibility of \(u\) on the overlap says
\[
                 v_2(T)-v_1(T)
                     =\epsilon\bigl(v_1(T)^p-v_1(T)\bigr).
\]
Every polynomial over \(B_p\) has a unique decomposition
\(q+\epsilon r\) with \(q,r\in\mathbf F_p[T]\).
Therefore \(v_1^p=q^p\) and \(\epsilon v_1=\epsilon q\),
so the right hand side is exactly
\[
                              \epsilon(q(T)^p-q(T)).
\]
Now \(q(0)=0\) and \(q(1)=\bar m\ne0\). Thus
\(d=\deg q\geq1\). If \(c\) is its nonzero leading
coefficient, the term of degree \(pd\) on the right has
coefficient \(\epsilon c^p\), nonzero in \(B_p\).
There is no cancellation with the term \(-\epsilon q\),
whose degree is \(d<pd\). Consequently the right hand
side has degree \(pd>D\), while the left has degree at most
\(D\) or is zero. This contradicts the polynomial identity.

This proves impossibility for every \(m>0\). It permits all
nilpotent coefficients in the local parameter, all cancellations
upon reduction, and arbitrary additive polynomials. Only the
nonzero value of \(q\) at one is used to prevent disappearance
of the leading term. It does not confuse polynomial identities
with functions on a finite field.

\medskip
\noindent\textbf{5. The non-affine variant on the same base.}
We use the proved elliptic-curve construction in
Section~\ref{sec:positive-power-nonqs-counterexample}, explicitly
as a proved dependency. Over \(R=\mathbf Z[1/2]\) the cubic
\[
             E:\quad Y^2Z=X^3-XZ^2,\qquad O=(0:1:0)
\]
is a smooth proper separated group scheme of finite presentation,
with geometrically integral fibres of genus one and dimension one.
The earlier proof verifies its Jacobian charts, flatness,
geometric integrality, genus and relative group law; we use that
proved group structure here.

Set \(H=G\times_S E_S\) and \(h=(g,O)\).
Products and base change preserve the stated separatedness,
smoothness and finite presentation. Its geometric fibres are
\(\mathbf G_a\times E_{\bar s}\), geometrically connected of
dimension two. Pairing the parameter through \(g_{\bar s}\)
with the constant identity parameter gives one through
\(h_{\bar s}\). Any global parameter through \(h^m\), composed
with the group projection \(H\to G\), would be a parameter
through \(g^m\), excluded in Step 4.

Finally \(H\to S\) is not affine. In each geometric fibre the
identity point of the additive factor cuts out a closed subscheme
isomorphic to the proper integral curve \(E_{\bar s}\).
This curve is not affine: a global regular function maps it
to \(\mathbf A^1\); its image in \(\mathbf P^1\) is closed
by properness and avoids infinity, hence is finite, and
integrality makes the image a point. Thus every global regular
function is constant. Were the curve affine, it would be
the spectrum of its field of constants, of dimension zero,
contrary to dimension one. An affine fibre cannot contain a
non-affine closed subscheme, giving the required contradiction.
This completes all the assertions.
\end{proof}

\subsection{A third discrete-valuation proof}

\begin{lemma}[Compactification and integer translations]
\label{lem:lm8-nagata-dvr}
Let \(R\) be a discrete valuation ring whose residue field
has characteristic zero, let \(K\) be its fraction field,
and let \(G/R\) be a separated group scheme of finite type.
If \(u_K:\mathbb G_{a,K}\to G_K\) is a homomorphism and
\(u_K(1)=g_K\) for \(g\in G(R)\), it extends uniquely to
an \(R\)-group homomorphism \(u_R\) with \(u_R(1)=g\).
\end{lemma}

\begin{proof}
The base is Noetherian.  Nagata compactification gives an open
immersion \(G\hookrightarrow\overline G\), with
\(\overline G\) proper over \(R\).  This is precisely
\cite[Tag 0F41, Theorem 38.33.8]{StacksPositivePowers2026},
applied over the affine scheme \(\operatorname{Spec}R\).

Let \(\pi\) be a uniformizer and let \(\xi\) be the generic
point of the special fibre of \(\mathbb A^1_R\).
Its local ring is
\[
                         R[T]_{(\pi)}.
\]
It is a discrete valuation ring: \(R[T]\) is a Noetherian
unique factorization domain and \((\pi)\) is a height-one
prime; localization has uniformizer \(\pi\) and residue field
\(\kappa(R)(T)\).
The rational map furnished by \(u_K\) on its fraction field
\(K(T)\) extends to this local spectrum by properness.

The proper scheme \(\overline G\) is of finite presentation
over the Noetherian base.  A map from the local ring
\(R[T]_{(\pi)}\) therefore spreads to a neighborhood \(W'\)
of \(\xi\) in \(\mathbb A^1_R\).
On \(W'_K\) it agrees with \(u_K\): both maps agree at the
generic point, their source is integral, and their target is
separated.  Thus they glue to a map
\[
             f:W=W'\cup\mathbb A^1_K\longrightarrow\overline G .
\]
This use of a dense generic point is scheme-theoretic:
the ideal of the closed equalizer injects into the function
field of every affine open of the integral source.

The complement of \(W\) in the special affine line is a
proper closed subset, hence a finite set of closed points.
The integer points of its characteristic-zero residue field
are infinitely many and distinct, so some integer section
\(n:\operatorname{Spec}R\to\mathbb A^1_R\) lies wholly in \(W\).
Its generic point lies in \(W\) by construction, and its
special point was chosen there.
The sections \(f(n)\) and \(g^n\) of \(\overline G\) agree
over \(K\), so separatedness and \(R\hookrightarrow K\)
give equality over \(R\).
Consequently
\[
                         V=f^{-1}(G)\subseteq W
\]
contains the whole generic fibre and a nonempty open subset
of the special fibre.

The opens \(V+n\), for \(n\in\mathbb Z\), cover
\(\mathbb A^1_R\).
On the generic fibre this is immediate.
On a geometric special fibre the complement of \(V\) is
finite, whereas the points \(t-n\), as \(n\) varies, are
all distinct.  At least one of them is in \(V\).
On \(V+n\) define
\[
                         f_n(t)=f(t-n)g^n .
\]
On an overlap these morphisms agree over \(K\), where each is
\(u_K(t)\).  The overlap is an open of the integral scheme
\(\mathbb A^1_R\), and hence they agree everywhere by the
closed-equalizer argument.  They glue to \(u_R\).

The group law for \(u_R\) holds on the generic fibre of the
integral scheme \(\mathbb A^2_R\); the same argument proves it
on the whole affine plane.  The value at one is \(g\), because
the two sections agree over \(K\).  The identity and inverse
conditions follow from the group law and the generic identity,
or by the same separatedness argument.  Any two extensions
agree over \(K\) and therefore agree over \(R\).
\end{proof}

\sourcecredit{This argument makes the local-ring, spreading, covering and equalizer steps explicit.
It is separate from both proofs of
Lemma~\ref{lem:generic-dvr-extension}: the first there uses
Raynaud's affineness theorem, and the second uses a smooth graph
and Zariski's Main Theorem.  The compactification used here
applies directly to \(G\), without an assumption that \(G\)
is affine, flat or smooth.}

\subsection{Standard nilpotent thickenings and a nonflat closed patch}

\begin{lemma}[Restriction from a standard thickening]
\label{lem:lm8-standard-thickening}
Let \(S\) be Noetherian, put
\[
             S_r=\operatorname{Spec}_S
                     \mathcal O_S[\epsilon]/(\epsilon^r),
             \qquad r\geq1,
\]
and let \(G/S_r\) be a separated group scheme of finite
presentation.  Its restriction
\(R_G=\operatorname{Res}_{S_r/S}G\) is a separated group scheme
of finite presentation over \(S\).
At a characteristic-zero field point of \(S\), a section
whose reduction is quasi-unipotent is quasi-unipotent as a
point of this restriction.
At a field point of characteristic \(p>0\), a section whose
reduction has finite order also has finite order as a point
of this restriction.
\end{lemma}

\begin{proof}
Locally on an affine open of \(S\), restriction of an affine
chart is represented by substituting
\(\sum_{j=0}^{r-1}a_j\epsilon^j\) for each coordinate and
equating its \(r\) coefficients in the defining equations.
The projection \(S_r\times_ST\to T\) is finite locally free
and a universal homeomorphism.  The open-chart argument used
in Proposition~\ref{prop:lm8-dual-numbers} applies verbatim:
the complement is the finite image of a closed complement,
and the unique support point in each fibre lies in a chart.
There are finitely many charts locally on the Noetherian base.
Their representing schemes are of finite presentation and
glue to \(R_G\).  The diagonal is the closed coefficient
condition for equality of two maps in the displayed free
basis.  This proves separatedness.  Since the base is
Noetherian, the resulting separated finite-type scheme is
of finite presentation.  The functor preserves products,
so the group operations are represented.

At a characteristic-zero field \(k\), apply the complete
square-zero filtration and actual-image argument of
Lemma~\ref{lem:artinian-restriction} to \(k[\epsilon]/(\epsilon^r)\).
The kernel of reduction is affine and unipotent.
More explicitly, the adjacent square-zero kernels are vector
groups by the derivation calculation, and the successive
quotients of the full kernel are their actual closed images.
Cartier's theorem makes these images smooth; affine descent
and the unipotent extension theorem then give the assertion
for the full kernel.
Choose a power of the reduced section that is unipotent and
let \(H\) be its closed cyclic group.
The actual image of reduction contains \(H\).
The inverse image of \(H\) is an fpqc extension by the
unipotent kernel.  It is affine by the torsor descent of
affineness, and is then unipotent.
Its exponential gives an additive parameter through the
chosen power of the section of \(R_G\).

For characteristic \(p>0\), if the reduction has order
dividing \(q>0\), its \(q\)-th power is the identity modulo
\((\epsilon)\).  In \(k[\epsilon]/(\epsilon^r)\) this ideal
has \(r\)-th power zero and is killed by \(p\).
The successive-layer part of
Lemma~\ref{lem:identity-kernels-nilpotents} gives
\[
                            g^{q p^{r-1}}=1 .
\]
This uses the square-zero derivation rule without a
smoothness or surjectivity assumption in positive characteristic.
It proves the asserted finite-order conclusion.
\end{proof}

\begin{proposition}[The Dedekind and thickening assertion]
\label{prop:lm8-dedekind-thickenings}
Let \(S\) be an integral Noetherian regular scheme of
dimension one over \(\mathbb Q\), and let \(G/S\) be separated
and of finite presentation.  If \(g\) is unipotent at the
generic point, there is a unique homomorphism
\(\mathbb G_{a,S}\to G\) with value \(g\) at one.
If it is generically quasi-unipotent, the same assertion
holds for a positive power of \(g\).
This includes \(S=\operatorname{Spec}\mathbb Q[z]\);
no affineness, flatness or smoothness of \(G\) is required.

For every \(r\geq1\), the positive-power assertion holds for
every fibrewise quasi-unipotent section of every separated
finitely presented group over \(S_r\).
It therefore holds over \(\mathbb Q[z,\epsilon]/(\epsilon^r)\),
and also over
\(\mathbb Q[z,\epsilon]/(\epsilon^r,z\epsilon)\).
\end{proposition}

\begin{proof}
At the fraction field \(K\), the exponential in a unipotent
subgroup gives a parameter through \(g_K\).
If the definition is made after algebraic closure, rational
uniqueness and faithfully flat descent give that same
parameter over \(K\), as in Corollary~\ref{cor-pp-field}.
At every closed point of \(S\) the local ring is a discrete
valuation ring containing \(\mathbb Q\).
Lemma~\ref{lem:lm8-nagata-dvr} extends this parameter over
each of those local rings.
Finite-presentation descent spreads the local map, its group
law and its value to an open neighborhood of that point.
The maps agree on all overlaps because they agree generically
and those overlaps are open in an integral scheme.
They glue to the required map on \(S\).
The same equality argument proves uniqueness.
For generically quasi-unipotent \(g\), first take one
positive power at the generic point.

For \(S_r\), form \(R_G\) in
Lemma~\ref{lem:lm8-standard-thickening}.
The section corresponding to \(g\) is fibrewise
quasi-unipotent: apply its characteristic-zero clause at
each field point of \(S\).
In particular it is generically quasi-unipotent.
The first part of this proposition gives a homomorphism
\(\mathbb G_{a,S}\to R_G\) through a positive power.
Restriction-of-scalars adjunction converts it to
\(\mathbb G_{a,S_r}\to G\) with the required value.
Adjunction commutes with the group operations and the unit
section, so it preserves precisely these assertions.

For the last base, put \(k=\mathbb Q\),
\(R=k[z]\), \(B=k[\epsilon]/(\epsilon^r)\), and
\[
              A=R\times_k B
                =k[z,\epsilon]/(\epsilon^r,z\epsilon).
\]
The maps to \(k\) are evaluation at zero and reduction.
As an \(R\)-module, \(A=R\oplus k^{r-1}\), so it is finite;
it is nonflat for \(r\geq2\), because \(z\epsilon=0\)
with \(\epsilon\ne0\).  For \(r=1\) it is simply \(R\).
The preceding argument over \(R\), and the Artinian result
over \(B\), give parameters for positive powers of the two
restricted sections.
Choose a common multiple \(M\) of those exponents and
dilate the maps to give value \(g^M\).
Their restrictions to the full overlap
\(\operatorname{Spec}k\) agree by rational uniqueness.

Here the closed-patching construction can be seen directly for any target scheme:
\[
        A[T]=R[T]\times_{k[T]}B[T].
\]
The closed immersion
\(\mathbb A^1_R\hookrightarrow\mathbb A^1_A\) is a nilpotent
thickening, hence a homeomorphism, while
\((\mathbb A^1_B)_{\mathrm{red}}=\mathbb A^1_k\).
For an affine open in the target, its two inverse-image opens
therefore come from the same open of \(\mathbb A^1_A\);
agreement on the full overlap gives the necessary topological
compatibility.  On principal opens the corresponding algebra
maps glue by the displayed fibre product, which is preserved
by localization.  These maps agree on smaller principal opens
and glue to a scheme morphism.
The induced maps on stalks are local, since their quotients
on the closed pieces are local and detect the residue of a
unit.  This proves the required morphism to \(G\).
Applying the identical coefficientwise fibre-product assertion
with two variables proves the group law; on the base it proves
the value \(g^M\).  Thus the nonflat-base assertion is proved
with the full scheme-theoretic overlap.
\end{proof}

\sourcecredit{Finite-presentation spreading uses
\cite[Tag 01ZM]{StacksPositivePowers2026}.
The general closed-patching proof is also given in
Lemma~\ref{lem:positive-power-closed-patching}.}

\subsection{Arithmetic curves}

\begin{proposition}[Arithmetic curves, with the listed bases and thickenings]
\label{prop:lm8-integer-curves}
Let \(S\) be integral and Noetherian and let \(G/S\) be
separated and of finite presentation.  Suppose either that
the generic characteristic is positive, or that
\(S_{\mathbb Q}\) is regular of dimension at most one.
Every generically quasi-unipotent section has a positive
power admitting an additive parameter over \(S\).
This covers every discrete valuation ring, every integral
Noetherian regular one-dimensional base,
\(\operatorname{Spec}\mathbb Z[z]\), and
\(\operatorname{Spec}(\mathbb Z[z]_{(2,z)})\).
No affineness, flatness or smoothness of \(G\) is assumed.
For each such \(S\) and every \(r\geq1\), the same
positive-power assertion holds over \(S_r\) for fibrewise
quasi-unipotent sections of separated finitely presented groups.
\end{proposition}

\begin{proof}
We proceed through one integer localization. Its full coordinate calculation is also given in Section~\ref{sec:generic-integral-parameters}.
If \(R\) is a Noetherian local domain, \(n>0\), and a
parameter over \(R[1/n]\) has value \(g^m\), choose an
affine identity chart \(V=\operatorname{Spec}C\subset G\).
It contains the whole identity section, because the base is
local.  Inside the inverse image of \(V\), choose
\(D(f)\) with \(f(0)=1\).  For finitely many algebra
generators \(c_i\) of \(C\), write
\[
                     u^*(c_i)=a_i(T)/f(T)^{k_i},
                     \qquad a_i(0)=e^*c_i\in R.
\]
A single substitution \(T\mapsto n^NT\) clears all
nonconstant coefficient denominators and gives
\[
 F=f(n^NT)\in R[T],\quad F\equiv1\bmod n,\qquad
 A_i=a_i(n^NT)\in R[T].
\]
All relations hold in \(R[T,1/F]\), since they hold after
inverting \(n\) and that localization is injective.
This produces a map on \(D(F)\).
The opens \(D(F)\) and \(D(n)\) cover \(\mathbb A^1_R\),
so it glues with the dilated original parameter to a global
map.  The group law and its value \(g^{mn^N}\) hold by
separatedness and generic density on the affine plane and
on the base.  This is the domain argument; it does not apply the injectivity claim when \(n\) is a
zerodivisor.

Given a parameter over \(S[1/n]\), apply that argument at
each local ring on \(V(n)\), and use the given map elsewhere.
Spread the maps and their finite diagrams to neighborhoods.
A finite subcover exists.  Increase the finitely many
exponents of \(n\) to a common one.
The resulting maps agree on the dense open \(S[1/n]\),
hence on their integral overlaps, and glue over \(S\).

In generic characteristic \(p>0\), a geometric additive
value is killed by \(p\).  For some \(m>0\) we have
\(g_K^{mp}=1\), and the separatedness equalizer on the
integral base gives \(g^{mp}=1\).
The constant identity parameter suffices.
In generic characteristic zero, apply
Proposition~\ref{prop:lm8-dedekind-thickenings} on
\(S_{\mathbb Q}\) when its dimension is one, or the field
case when its dimension is zero.
The inverse system \(S[1/n]\), ordered by divisibility,
has affine transition maps and limit \(S_{\mathbb Q}\).
Finite-presentation descent gives the parameter, group law
and value at one over some \(S[1/n]\).
The preceding globalization proves the claim over \(S\).
These Noetherian schemes are quasi-compact and quasi-separated,
as required for that limit argument.

A discrete valuation ring has either positive generic
characteristic, rationalization equal to its fraction field,
or is itself a characteristic-zero discrete valuation ring.
The rationalizations of the other listed regular curves are
regular of dimension at most one.
For \(\mathbb Z[z]\) and its indicated localization they
are localizations of \(\mathbb Q[z]\), so the same assertion
holds.  This checks all the examples in the statement.

Finally apply Lemma~\ref{lem:lm8-standard-thickening} to the
group over \(S_r\).  In generic characteristic zero its
restriction-of-scalars section is generically quasi-unipotent.
In generic characteristic \(p>0\), its reduction has finite
order and the square-zero filtration gives finite order of
the lifted section.  That too is quasi-unipotence, witnessed
by the constant parameter through a suitable power.
The first part of this proposition applies to the restriction
over \(S\); adjunction gives the asserted parameter over \(S_r\).
\end{proof}

\sourcecredit{The integer-localization method of \cite[\S6]{PositivePowers2026} is given in Sections~\ref{sec:generic-arithmetic-boundaries} and \ref{sec:generic-integral-parameters}. The stronger arbitrary integral-base theorem is Theorem~\ref{thm:generic-integral-parameters}.}

\subsection{Six further assertions}

\begin{proposition}[Six assertions on positive powers]
\label{prop:lm8-remaining-positive-power-occurrences}
The following assertions hold with all the indicated hypotheses.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
If \(S\) is quasi-compact, \(N\mathcal O_S=0\) for an integer
\(N>0\), and \(G/S\) is separated and locally of finite
presentation, every fibrewise quasi-unipotent section has
finite order.  Thus a positive power has the constant
identity parameter.  Neither quasi-separatedness of \(S\)
nor affineness, flatness or quasi-compactness of \(G\) is required.
\item
Let \(R\) be a Noetherian domain containing \(\mathbb Q\),
with fraction field \(K\).  If \(F\in K(T)\) takes defined
values in \(R\) at infinitely many integers, it has a
presentation \(F=A/B\), with \(A,B\in R[T]\) and
\(B(n_0)=1\) for some integer \(n_0\).
If \(R\) is local and \(M\) is a finite torsion-free
\(R\)-module, the corresponding assertion for
\(F\in M_K\otimes_K K(T)\) gives \(F=N/D\), with
\(N\in M[T]\), \(D\in R[T]\), and \(D\) nonzero modulo
the maximal ideal.  Hence \(D(n)\) is a unit for all but
finitely many integers.
\item
Over every Noetherian \(\mathbb Q\)-scheme, a fibrewise
quasi-unipotent section of a separated finitely presented
group has a positive-power additive parameter.  The parameter
is unique for each prescribed value at one.
Reducible and nonreduced bases and nonflat, nonsmooth,
nonaffine groups are allowed.
\item
For any local ring \(A\), any \(n>0\), and any fibrewise
quasi-unipotent section of a separated finitely presented
group, existence through a positive power over \(A[1/n]\)
implies existence through a positive power over \(A\).
The integer \(n\) may be a zerodivisor.
\item
The positive-power assertion holds over every Noetherian
scheme, with no reducedness, irreducibility, regularity or
flatness assumption on the base and no affineness, smoothness
or flatness assumption on the separated finitely presented group.
\item
It holds over every quasi-compact quasi-separated scheme,
including non-Noetherian schemes, for every separated
finitely presented group and every fibrewise quasi-unipotent
section.
\end{enumerate}
\end{proposition}

\begin{proof}
Assertion \textup{(i)} is Theorem~\ref{thm:bounded-characteristic-torsion} under a stronger local finite-presentation hypothesis. The method is given there: constructible
compactness gives a uniform power trivial on geometric fibres;
the finite-type equality ideal is nilpotent, and the
successive square-zero layers are killed by \(N\).
The layer exponent is given there alongside its doubling improvement.

Assertion \textup{(ii)} is Lemmas~\ref{lem:positive-power-rational-denominator} and
\ref{lem:positive-power-module-denominator}.
Their proofs include a Krull-valuation argument, the integral equation
for \((b'(T)-1)/(T-n_0)\) that removes normalization
coefficients without assuming finite normalization, and
the Vandermonde argument for the module coefficients.
The normalization input is the Mori--Nagata theorem
with the corrected proof and credits given there.

For \textup{(iii)}, the construction is Proposition~\ref{prop:positive-power-noetherian-rational}
and its preceding proofs.  Those proofs use
the saturated ideals \(I_j=A\cap J^j\), their finite
torsion-free layers, the Artinian parameter over
\(A_{\mathfrak p}\), normalized rational denominators,
integer translates, and patching over the full
scheme-theoretic primary overlaps.
No reduced-overlap replacement is made.
Uniqueness is the rational clause of
Theorem~\ref{thm:positive-powers-descent}.

Assertion \textup{(iv)} is Lemma~\ref{lem:integer-localization-parameters}.
Its proof carries out, in order, the correction of finite relation
errors, of the group-law and commutation ideals, and of the
constant value error.  The last error is killed by its
finite-type nilpotent equality ideal and the square-zero
filtration; it is not incorrectly removed by substitution
in a nonzero constant polynomial.

For \textup{(v)} and \textup{(vi)}, use the second complete
proof of Theorem~\ref{thm:positive-power-existence}.
Its rational approximation constructs finite-type witnesses
to quasi-unipotence, obtains a finite subcover in the
constructible topology, and descends the finitely many
coefficient identities excluding the complementary
constructible sets.  This method yields the rational parameter, descends it to one integer
localization, applies \textup{(iv)} at local rings, spreads the
result to a finite open cover, and applies common-dilation
descent on the quasi-compact overlaps.
The Noetherian case \textup{(v)} is the specialization of exactly this construction.
If the rational base is empty, a finite affine cover gives
one nonzero integer annihilating its structure sheaf;
\textup{(i)} supplies the constant parameter.
Thus all cases, including an empty rationalization, are covered.
\end{proof}

\sourcecredit{The six assertions rest on the full proofs just referenced; the proposition records them with their dependencies and gives no further independent proofs.
No finite numerical computation is used to certify their generality.}
\space
\chapter[Relation IV and Lochak's question]{Herfort--Ribes, Maclachlan--Harvey and Boggi--Zalesskii imply Nakamura's relation IV and answer Lochak's question}
\label{ch:h17-modular-reduction}
\label{ch:iv-finite-symmetry}

Relation IV holds for every element of the full profinite
Grothendieck--Teichm\"uller group, with the coefficient defined by the
unique modular involution frame. This answers Lochak's question whether
relation IV is redundant in the defining relations
\cite[author p.~62; the braid equation follows Definition~5.8 on p.~58]{C5ALochak2025}.
The exact braid equality includes its central correction and identifies
the frame coordinate with the specified Schreier coordinate.

The proof uses Herfort--Ribes's torsion and factor-centralizer theorems
\cite[Theorems~A and B, pp.~155--159]{C5AHerfortRibes1985},
Maclachlan--Harvey's finite solvable realization and regular-cover
normalizer theorems
\cite[Theorem~9, p.~506; Theorem~10 and Corollary~12, pp.~508--509]{IVMH1975},
and Boggi--Zalesskii's finite-subgroup centralizer-closure theorem
\cite[Theorem~A, author p.~3; Section~6.1, pp.~15--16]{IVBZFinite2024}.
The full profinite braid action and its sphere quotient are those
of \cite[Section~3, author pp.~12--16]{C5ALochakSchneps1994}
and \cite[formula~(1), author p.~3; Appendix, pp.~34--35]{IVHS2000}.
For the equal-weight multitwist step we use
Proposition~\ref{prop:iv-weighted-multitwist-centralizer}, which is based on
\cite[Theorem~6.1, author pp.~23--24]{IVBZMagnus} and
\cite[Theorem~4.5, author p.~17; Lemma~6.7, p.~31]{IVBoggi2014} and
includes the condition that the weights be preserved. Corollary~6.2 of \cite{IVBZMagnus} describes the centralizer of a
weighted product of twists by the stabilizer of the multicurve, without this condition, which is needed: if \(A\) and \(B\) are twists
about nonseparating curves on the two handles of a surface of genus two and \(r\) exchanges the handles, then \(r\) stabilizes the
multicurve, while \(r(AB^2)r^{-1}=A^2B\neq AB^2\).
Each passage from an ambient closure to a full profinite completion is
proved for the actual marked subgroup involved.

The proof has two levels. The algebraic equivalence identifies the
precise outer compatibility needed for the braid equality and records
two distinct proofs of its frame comparison. The subsequent geometric
argument constructs the required marked action on a free subgroup: a
four-strand calculation determines its coefficient through three actual
homomorphisms, and a ten-puncture Klein-four configuration compares its
outer action with the standard action in the same ordered basis.
The free-factor and central calculations turn that comparison into the
exact equality.

The frame normalization is
\cite[Definition~5.1, Lemma~5.1 and Corollary~5.2, author p.~17]{NS2000}.
The full relation was stated in
\cite[Theorem~1]{C5AH17RelationIV2026}.

\Needspace{5\baselineskip}
\paragraph{Proof in five steps.}
\begin{enumerate}
\item Use the frame of Proposition~\ref{prop:h17-frame-normalization}
and establish the actual full induced topologies before applying the
finite-two-subgroup centralizer-closure theorem
(Lemmas~\ref{lem:iv-topology} and~\ref{lem:iv-finite-subgroups}).
\item Normalize the four-strand action so that it fixes the marked
involution and sends the middle half twist to its prescribed power;
Lemma~\ref{lem:iv-normalized-action} also gives the three frame
evaluations used below.
\item Identify the marked centralizer and the equal-weight half-twist
centralizer, then use the two deletion maps and the fold to compute
\([q]=(4\rho,2\rho)\) in the specified free basis
(Lemmas~\ref{lem:iv-involution-centralizer} and
\ref{lem:iv-half-twist-centralizer}, Proposition~\ref{prop:iv-coefficient}).
\item Correct the ten-puncture four-group action while fixing every
retained label. The two forgetting maps have the same marked parameter
\(T=z^2\), and prove that the folded outer action is the standard
action of the original \(F\)
(Lemmas~\ref{lem:iv-label-normalization} and~\ref{lem:iv-two-maps},
Proposition~\ref{prop:iv-standard-outer-action}).
\item Compare the two commutator conjugators by free-factor
centralizers. Their abelianizations remove the peripheral ambiguity;
the exponent-sum map then fixes the central lift, giving the exact
equality of Theorem~\ref{thm:iv-full}.
\end{enumerate}

\section{Groups and the frame normalization}
\label{sec:h17-groups-frame}

The presented braid and modular groups $B_3$, $\overline B$, $N$ and
$H$ are discrete, and hats denote their profinite completions.
All maps between profinite groups are continuous, and commutator
subgroups of profinite groups are closed. Put
\[
 B_3=\langle u,v\mid uvu=vuv\rangle,\qquad
 c=(uv)^3,\qquad
 \overline B=B_3/\langle c\rangle\simeq C_2*C_3,
 \qquad s=uvu,\quad r=uv.
\]
We use the same letters for the images of discrete elements in their
profinite completions and quotients. Thus $s^2=r^3=1$ in
$\widehat{\overline B}$. Let $N$ be the kernel of the permutation
map $\overline B\to S_3$. It is a free group with ordered basis
\[
 x=u^2,\qquad y=v^2.
\]
Equivalently this is the usual two-generator pure three-strand braid
group after quotienting by the full twist. Its finite-index topology
identifies $\widehat N$ with the corresponding open subgroup of
$\widehat{\overline B}$.

Let $F=(\lambda,f)\in\widehat{\mathrm{GT}}$, in the convention of
\eqref{eq:aq-GT-action}--\eqref{eq:aq-GT-product}, and write
\[
 m=\frac{\lambda-1}{2},\qquad g=f(x,y).
\]
Evaluation of a profinite word always denotes the continuous
homomorphism from the free profinite group on its two ordered
generators. The braid action and its modular quotient are
\[
 \Phi_F(u)=u^\lambda,\qquad
 \Phi_F(v)=g^{-1}v^\lambda g,\qquad
 \alpha=\overline{\Phi_F}\in
 \operatorname{Aut}(\widehat{\overline B}).
\]
In particular $\alpha(x)=x^\lambda$ and
$\alpha(y)=g^{-1}y^\lambda g$. The quotient action is the identity on
$S_3$: $\lambda$ is odd and $g\in\widehat N$.

\begin{proposition}[The known frame normalization]
Let\label{prop:h17-frame-normalization}
$F=(\lambda,f)\in\widehat{\mathrm{GT}}$. There is a unique
$g_F\in\widehat F(X,Y)$ satisfying
\[
 g_F(Y,X)^{-1}g_F(X,Y)=f(X,Y).
\]
Its abelianization is $(\rho,\rho)$ for a unique
$\rho\in\widehat{\mathbb Z}$. Write
$\rho=\rho_2^{\mathrm{fr}}(F)$. This is the normalization of
Nakamura and Schneps, and
\[
 \rho_2^{\mathrm{fr}}(FF')
 =\rho_2^{\mathrm{fr}}(F)+\lambda\,\rho_2^{\mathrm{fr}}(F').
\]
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Section~5, Definition~5.1, Lemma~5.1 and Corollary~5.2,
author p.~17]{NS2000}.}

This is the cited human result, not a new whole theorem:
\cite[Section~5, Definition~5.1, Lemma~5.1 and Corollary~5.2,
author p.~17]{NS2000}. Their discussion attributes the existence
and uniqueness of $g_F$ to Lochak and Schneps's cohomological
interpretation. Their Proposition~5.3 identifies
$\rho_2^{\mathrm{fr}}(F)=-A_F(-1,1)$ for $F\in I\Gamma'$.
It is stated for that subgroup only. The cited comparison does not by itself identify this extension on all of
$\widehat{\mathrm{GT}}$ with the Schreier coordinate
$\rho_2(F)=\ell_2(f)$ of \eqref{eq:aq-struct-rho-definition}.
The unconditional identification below is instead deduced from the
full relation IV.

\section{The complete algebraic equivalence}

Inside $\overline B$, put
\[
 H=\langle u,y\rangle,\qquad t=uy,\qquad
 H=\langle u,y\mid(uy)^2=1\rangle\simeq\mathbb Z*C_2.
\]
The presentation and its profinite use are justified in the proof.
Let $\kappa\in\operatorname{Aut}(\widehat H)$ interchange $u$ and
$y$. Since $\alpha$ induces the identity on $S_3$, it preserves
$\widehat H$; its restriction is still denoted by $\alpha$.
We use $\operatorname{Inn}(d)(z)=dzd^{-1}$.

\begin{theorem}[Relation IV as an outer compatibility]
For\label{thm:h17-IV-outer-equivalence}
each $F=(\lambda,f)\in\widehat{\mathrm{GT}}$, with
$\rho=\rho_2^{\mathrm{fr}}(F)$, the following assertions are equivalent:
\begin{enumerate}
\item In $\widehat B_3$,
\begin{equation}\label{eq:h17-IV-exact}
 f(u,v^4)=v^{8\rho}f(u^2,v^2)u^{4\rho}c^{-2\rho}.
\end{equation}
\item In $\operatorname{Out}(\widehat H)$,
\begin{equation}\label{eq:h17-outer-gate}
 [\kappa\alpha\kappa]=[\alpha].
\end{equation}
\end{enumerate}
If these conditions hold, the equality of automorphisms can be realized by
\[
 \kappa\alpha\kappa=\operatorname{Inn}(d)\alpha,
 \qquad d=y^{4\rho}g.
\]
The theorem is an equivalence for each element; it does not assert either
condition for all of $\widehat{\mathrm{GT}}$.
\end{theorem}
\sourcecredit{The component results used here are Proposition~\ref{prop:h17-frame-normalization}, with their source credits.}

\paragraph{Proof idea.}
First identify the unique pure conjugator of the modular involution
with the human frame, keeping its coefficient sign. Next express the
outer compatibility by a conjugating element and use peripheral
centralizers to leave two unknown powers. A character of
$\widehat H$ makes those powers equal; the conjugator of its order-two
factor then determines their common value. Exponent sum fixes the
central lift. Finally the displayed braid relation gives the converse
directly.

\begin{proof}
\proofanchor{thm:h17-IV-outer-equivalence:proof}
We first establish the frame comparison. Herfort and Ribes's torsion
theorem implies that $\alpha(s)$ is conjugate to $s$ in
$C_2\amalg C_3$. Indeed it has order two, so cannot be conjugate into
the order-three factor. Choose a conjugator $b$. On passing to
$S_3$, the image of $b$ centralizes the transposition represented by
$s$ and hence is either $1$ or that transposition. Multiplying $b$
on the right by $s$ when necessary gives
\[
 \alpha(s)=\beta s\beta^{-1},\qquad \beta\in\widehat N.
\]
The same authors' factor-centralizer theorem gives
$C_{\widehat{\overline B}}(s)=\langle s\rangle$.
Since $\widehat N\cap\langle s\rangle=1$, this $\beta$ is unique.

Let $\tau=\operatorname{Ad}(s)|_{\widehat N}$; it interchanges $x$
and $y$. Apply $\alpha$ to $sxs^{-1}=y$. This gives
\[
 g^{-1}y^\lambda g
 =\beta\tau(\beta)^{-1}y^\lambda\tau(\beta)\beta^{-1}.
\]
It follows that
$g\beta\tau(\beta)^{-1}\in
 C_{\widehat N}(y^\lambda)=\overline{\langle y\rangle}$.
Here $\lambda$ is a unit, so $y^\lambda$ topologically generates
the same free procyclic factor as $y$, and the centralizer assertion
is precisely the factor-centralizer theorem applied to
$\widehat N=\widehat{\mathbb Z}\amalg\widehat{\mathbb Z}$.
Write $g\beta\tau(\beta)^{-1}=y^a$ and
$[\beta]_{\widehat N^{\mathrm{ab}}}=(p,q)$.
Since $g$ has zero abelianization,
\[
 (p-q,q-p)=(0,a).
\]
Thus $p=q$, $a=0$, and
\begin{equation}\label{eq:h17-frame-coboundary}
 g=\tau(\beta)\beta^{-1}.
\end{equation}
Consequently $\beta^{-1}$ is the unique $g_F$ of
Proposition~\ref{prop:h17-frame-normalization}, evaluated on $(x,y)$.
In particular
\begin{equation}\label{eq:h17-beta-abelianization}
 [\beta]=(-\rho,-\rho).
\end{equation}

We next justify the subgroup and its topology. The subgroup
$H=\langle u,y\rangle$ is the preimage in $\overline B$ of the
order-two subgroup of $S_3$ generated by the image of $u$:
it contains $N=\langle u^2,y\rangle$ and has index three.
The relation $(uy)^2=1$ follows from the braid and central relations.
The group presented by $\langle u,y\mid(uy)^2=1\rangle$ maps onto
$H$. Map both groups to $C_2$ by $u\mapsto1$, $y\mapsto0$.
Schreier rewriting with transversal $\{1,u\}$ gives a free kernel
on $u^2,y$: the third Schreier generator is eliminated by
$uyu^{-1}=y^{-1}u^{-2}$. The induced map on kernels is the
isomorphism with the specified basis of $N$, and the quotient maps
are isomorphisms. Hence the displayed presentation of $H$ is exact.
It exhibits $H$ as the free product of the infinite cyclic group
generated by $u$ and the order-two group generated by $t=uy$.
Swapping $u,y$ respects the relation, so defines $\kappa$.

Every finite-index subgroup of a discrete group inherits the full
profinite topology: if $V$ has finite index in that subgroup, its
core in the ambient group is a finite-index normal subgroup
contained in $V$. Applying this to $N\subset H\subset\overline B$
justifies their open profinite embeddings. The universal property
of finite quotients then gives
\[
 \widehat H\simeq\widehat{\mathbb Z}\amalg C_2.
\]
Thus the preceding centralizer theorem applies to $u$ and, after
applying $\kappa$, to $y$.

Put $h=f(u,y^2)$. The two-cycle relation gives
$\kappa(g)=f(y^2,u)=h^{-1}$. On the two generators of $\widehat H$,
\begin{equation}\label{eq:h17-conjugate-action}
 (\kappa\alpha\kappa)(u)=h u^\lambda h^{-1},
 \qquad
 (\kappa\alpha\kappa)(y)=y^\lambda.
\end{equation}
Assume \eqref{eq:h17-outer-gate}. Choose $d\in\widehat H$ with
$\kappa\alpha\kappa=\operatorname{Inn}(d)\alpha$.
Comparing \eqref{eq:h17-conjugate-action} on $y$ and $u$,
respectively, gives
\[
 dg^{-1}\in C_{\widehat H}(y^\lambda)=\overline{\langle y\rangle},
 \qquad
 h^{-1}d\in C_{\widehat H}(u^\lambda)=\overline{\langle u\rangle}.
\]
There are therefore $a,b\in\widehat{\mathbb Z}$ such that
\begin{equation}\label{eq:h17-two-powers}
 d=y^a g,\qquad h=y^a g u^b.
\end{equation}
Define the continuous character
\[
 \chi:\widehat H\longrightarrow\widehat{\mathbb Z},
 \qquad \chi(u)=1,\quad\chi(y)=-1.
\]
It respects $(uy)^2=1$. Both $g$ and $h$ are evaluations of a
commutator word and have character zero. Hence $0=-a+b$, so $b=a$.

To determine this exponent, use the other modular involution
$t=uy=v^{-1}sv$. Its image has the conjugator
\begin{equation}\label{eq:h17-gamma}
 \alpha(t)=\gamma t\gamma^{-1},\qquad
 \gamma=g^{-1}v^{-\lambda}g\beta v\in\widehat N.
\end{equation}
Membership follows from the permutation quotient, since $\lambda$
is odd. Conjugation by $v$ acts on
$\widehat N^{\mathrm{ab}}$ by
\[
 (p,q)\longmapsto(-p,q-p).
\]
Indeed $(vx)^2=1$ gives $vxv^{-1}=x^{-1}y^{-1}$ and $v$ fixes $y$.
This matrix is its own inverse. Using
$v^{-\lambda}=v^{-1}y^{-m}$, $[g]=0$ and
\eqref{eq:h17-beta-abelianization}, rewrite \eqref{eq:h17-gamma}
as
\[
 \gamma=g^{-1}\bigl(v^{-1}y^{-m}g\beta v\bigr).
\]
Its abelianization is therefore
\[
 [\gamma]=(\rho,-m).
\]
Since $\chi(x)=2$ and $\chi(y)=-1$,
\begin{equation}\label{eq:h17-gamma-character}
 \chi(\gamma)=2\rho+m.
\end{equation}

Now $\kappa(t)=yu=u^{-1}tu$ and $\chi\kappa=-\chi$.
Applying \eqref{eq:h17-gamma} and then $\kappa$ shows that
$(\kappa\alpha\kappa)(t)$ has conjugator
\[
 y^{-\lambda}\kappa(\gamma)u^{-1}
\]
relative to $t$. The assumed inner equality gives its other
conjugator $d\gamma$. Their quotient centralizes $t$.
The factor-centralizer theorem in
$\widehat H=\widehat{\mathbb Z}\amalg C_2$ gives
$C_{\widehat H}(t)=\langle t\rangle$, and $\chi(t)=0$.
Equality of the characters of the two conjugators is thus
\[
 -a+\chi(\gamma)=\lambda-\chi(\gamma)-1.
\]
Using \eqref{eq:h17-gamma-character} and $2m=\lambda-1$, we obtain
$a=b=4\rho$. Equation~\eqref{eq:h17-two-powers} becomes
\begin{equation}\label{eq:h17-IV-modular}
 f(u,v^4)=y^{4\rho}g u^{4\rho}
 \quad\text{in }\widehat{\overline B},
\end{equation}
and the actual inner conjugator is $d=y^{4\rho}g$.

It remains to lift this equality centrally. The kernel of
$\widehat B_3\to\widehat{\overline B}$ is the closed normal subgroup
generated by $c$: finite quotients of the quotient by that closed
subgroup are exactly the finite quotients of
$B_3/\langle c\rangle$. Since $c$ is central, this kernel is
$\overline{\langle c\rangle}$. The map
$\widehat{\mathbb Z}\to\overline{\langle c\rangle}$, $k\mapsto c^k$,
is injective. Indeed the continuous exponent-sum homomorphism
\[
 \ell:\widehat B_3\longrightarrow\widehat{\mathbb Z},
 \qquad \ell(u)=\ell(v)=1
\]
takes $c^k$ to $6k$, and multiplication by $6$ is injective on
$\widehat{\mathbb Z}=\prod_p\mathbb Z_p$.
The two sides of \eqref{eq:h17-IV-exact} have the same image by
\eqref{eq:h17-IV-modular}, so their ratio is $c^k$.
Their exponent sums are both zero: the right side contributes
$8\rho+4\rho-12\rho=0$. Hence $6k=0$, so $k=0$.
This proves \eqref{eq:h17-IV-exact}, with its exact central factor.

Conversely, project \eqref{eq:h17-IV-exact} to
$\widehat{\overline B}$. It gives $h=y^{4\rho}g u^{4\rho}$.
Set $d=y^{4\rho}g$. On $u$ we have
$h u^\lambda h^{-1}=d u^\lambda d^{-1}$, since
$u^{4\rho}$ commutes with $u^\lambda$. On $y$ we have
\[
 d g^{-1}y^\lambda g d^{-1}
 =y^{4\rho}y^\lambda y^{-4\rho}=y^\lambda.
\]
Together with \eqref{eq:h17-conjugate-action}, these are the equality
$\kappa\alpha\kappa=\operatorname{Inn}(d)\alpha$ on the two
topological generators of $\widehat H$. This proves the converse.
\end{proof}

\paragraph{An alternative frame comparison.}
The following argument proves \eqref{eq:h17-frame-coboundary} by
first determining the entire involution image. It is an alternative
to that step of the preceding proof, not another proof of the
outer compatibility.

\paragraph{Proof idea.}
The permutation quotient acts faithfully on the pure kernel's
abelianization, so the pure kernel has trivial centralizer in the
modular completion. Compare the action of two proposed involution
images on the two generators of that kernel. The unique pure
conjugator then gives the same coboundary and coefficient.

\begin{proof}[Alternative proof of the frame comparison]
\proofanchor{thm:h17-IV-outer-equivalence:proof:frame-alternative}
First $C_{\widehat{\overline B}}(\widehat N)=1$.
Conjugation on $\widehat N^{\mathrm{ab}}$ factors through $S_3$,
because inner automorphisms of $\widehat N$ act trivially there.
In the ordered basis $(x,y)$ the matrices of $u,v$ are
\[
 M_u=\begin{pmatrix}1&-1\\0&-1\end{pmatrix},
 \qquad
 M_v=\begin{pmatrix}-1&0\\-1&1\end{pmatrix}.
\]
These give a faithful representation of $S_3$: a transposition
and a three-cycle both have nonidentity images, so the kernel is
neither $A_3$ nor $S_3$, its only nontrivial normal subgroups. Thus an element
centralizing $\widehat N$ belongs to $\widehat N$. Its center is
trivial, since the centralizers of its two free generators are
their procyclic free factors and those factors have trivial
intersection. This proves the assertion.

The element $\alpha(s)$ interchanges $\alpha(x)$ and $\alpha(y)$
by conjugation. The element $g^{-1}s$ does the same. In fact,
with $\tau=\operatorname{Ad}(s)$, the two-cycle identity is
$\tau(g)=g^{-1}$, and
\[
 \operatorname{Ad}(g^{-1}s)(x^\lambda)
 =g^{-1}y^\lambda g=\alpha(y),
\]
\[
 \operatorname{Ad}(g^{-1}s)(g^{-1}y^\lambda g)
 =g^{-1}\tau(g)^{-1}x^\lambda\tau(g)g=x^\lambda.
\]
The elements $\alpha(x),\alpha(y)$ topologically generate
$\widehat N$. The quotient of the two conjugators therefore
centralizes $\widehat N$, and we obtain
\[
 \alpha(s)=g^{-1}s.
\]
Substitution of $\alpha(s)=\beta s\beta^{-1}$ yields
$g=\tau(\beta)\beta^{-1}$. Equivalently, for
$g_{\mathrm{fr}}=\beta^{-1}$,
\[
 g=\tau(g_{\mathrm{fr}})^{-1}g_{\mathrm{fr}},
 \qquad [g_{\mathrm{fr}}]=(\rho,\rho).
\]
The uniqueness already proved identifies this with the human
frame normalization. This argument makes no identification with
the Schreier coordinate on the full group.
\end{proof}

\section{Identification of the frame and Schreier coordinates}

\begin{corollary}[The frame and Schreier coefficient comparison]
For\label{cor:h17-schreier-frame-under-IV}
every $F=(\lambda,f)\in\widehat{\mathrm{GT}}$,
\[
 \ell_2(f)=\rho_2^{\mathrm{fr}}(F).
\]
Here $\ell_2$ is exactly the coordinate of
\eqref{eq:aq-struct-ell-definition}. The full relation used here is Theorem~\ref{thm:iv-full}. The following calculation derives the coefficient implication from that relation and does not enter its proof.
\end{corollary}
\sourcecredit{The sources cited with this argument are \citet[Theorem~2.6.1, p.~10]{C5ARibesSchreier2012}.
The component results used here are Theorem~\ref{thm:iv-full}, with their source credits.}

\paragraph{Proof idea.}
Write the word in the rank-three Schreier basis of the index-two
free subgroup. Its commutator condition leaves only one coordinate.
Evaluate those three basis elements in the modular pure kernel,
then compare this unconditional abelianization with relation IV.

\begin{proof}
\proofanchor{cor:h17-schreier-frame-under-IV:proof}
Theorem~\ref{thm:iv-full} supplies relation IV for the given $F$.
We apply the following coefficient calculation to that relation.
Use distinct letters $X,Y$ for the free generators of
$P=\widehat F(X,Y)$ and put
\[
 E=\ker(P\to C_2),\qquad X\mapsto1,\quad Y\mapsto0.
\]
Its Schreier basis is
\[
 A=X^2,\qquad B=Y,\qquad C=XYX^{-1},
\]
with $\ell_2(A)=0$, $\ell_2(B)=1$, $\ell_2(C)=0$.
This is the same ordered basis as
\eqref{eq:aq-struct-W-basis} for $d=2$; the profinite Schreier
interface is \cite[Theorem~2.6.1, p.~10]{C5ARibesSchreier2012}.
Write $[f]_E=(a,b,c_0)$. Inclusion into $P$ sends this triple to
$(2a,b+c_0)$. Since $f\in\overline{[P,P]}$ and multiplication
by $2$ is injective on $\widehat{\mathbb Z}$,
\[
 a=0,\qquad c_0=-b,\qquad b=\ell_2(f).
\]

The evaluation $\psi(X)=u$, $\psi(Y)=y^2=v^4$ maps $E$ into
$\widehat N$. In its abelianization, ordered by $(x,y)$,
\[
 [\psi(A)]=(1,0),\qquad
 [\psi(B)]=(0,2),\qquad
 [\psi(C)]=(-2,-2).
\]
For the last identity,
$uyu^{-1}=y^{-1}u^{-2}=y^{-1}x^{-1}$ gives
$\psi(C)=(y^{-1}x^{-1})^2$. Therefore, without assuming
relation IV,
\begin{equation}\label{eq:h17-unconditional-Schreier-image}
 [f(u,v^4)]_{\widehat N^{\mathrm{ab}}}
 =(2\ell_2(f),4\ell_2(f)).
\end{equation}
Under relation IV, \eqref{eq:h17-IV-modular} gives instead
\[
 [f(u,v^4)]_{\widehat N^{\mathrm{ab}}}=(2\rho,4\rho),
\]
because $[g]=0$ and $u^{4\rho}=x^{2\rho}$.
Equality of first coordinates and injectivity of multiplication by
$2$ prove the claim.
\end{proof}

The following sections prove the full relation used in the corollary.
Their coefficient calculation starts from the modular frame itself and
does not use the Schreier-coordinate identification, so this forward
dependency is not circular.

\section{The full relation and its geometric interfaces}
\label{sec:iv-conventions}

We first fix the groups and the coefficient used in the theorem. The
frame calculation recalled here is the already established modular
normalization. Subsequent lemmas concern the additional geometric
comparison needed for the full relation.

Let
\[
 B_3=\langle u,v\mid uvu=vuv\rangle,\qquad
 c=(uv)^3,\qquad \overline B=B_3/\langle c\rangle.
\]
All groups in these presentations are discrete. A hat denotes full
profinite completion, every homomorphism of profinite groups is
continuous, and a commutator subgroup in a profinite group is understood
to be closed. We identify
\[
 \overline B=\langle s,r\mid s^2=r^3=1\rangle=C_2*C_3,
 \qquad s=uvu,\quad r=uv.
\]
The kernel of the permutation homomorphism
\(\overline B\to S_3\) is the free group
\[
 N=\langle x=u^2,y=v^2\rangle.
\]
Because it has finite index, its full completion is its actual open
closure in \(\widehat{\overline B}\).

Let \(F=(\lambda,f)\in\widehat{\mathrm{GT}}\), where
\(\lambda\in\widehat{\mathbb Z}^{\times}\) and
\(f\in\overline{[\widehat F(X,Y),\widehat F(X,Y)]}\). We use the
convention
\[
 X\longmapsto X^\lambda,\qquad
 Y\longmapsto f(X,Y)^{-1}Y^\lambda f(X,Y).
\]
In particular, duality reads \(f(Y,X)=f(X,Y)^{-1}\), and the
five-cycle relation is the one written in
\eqref{eq:iv-five-cycle} below. Evaluation of a word is always the
homomorphism from the free profinite group with its indicated ordered
basis. Put \(q=f(x,y)\). The standard braid action is
\[
 \Phi_F(u)=u^\lambda,\qquad
 \Phi_F(v)=q^{-1}v^\lambda q.
\]
It descends to \(\widehat{\overline B}\) and induces the identity on
\(S_3\).

\providecommand{\IVFrameReference}{Proposition~\ref{prop:h17-frame-normalization}}
The frame of \IVFrameReference\ has the following established
modular realization.
There is a unique \(\beta_F\in\widehat N\) with
\(\Phi_F(s)=\beta_Fs\beta_F^{-1}\). If \(\sigma\) interchanges
\(x,y\), then
\begin{equation}\label{eq:iv-frame-coboundary}
 q=\sigma(\beta_F)\beta_F^{-1},\qquad
 [\beta_F]_{\widehat N^{\mathrm{ab}}}=(-\rho,-\rho),
 \qquad \rho=\rho_2^{\mathrm{fr}}(F).
\end{equation}
Indeed \(\beta_F^{-1}\) is the established frame word \(g_F\).
This fixes the coefficient independently of the Schreier-coordinate
comparison. The full proof below uses this frame identity and does not
use that coordinate comparison as an input.

\begin{theorem}[Relation IV]
\label{thm:iv-full}
For every \(F=(\lambda,f)\in\widehat{\mathrm{GT}}\), with the frame
coordinate just recalled, the following exact equality
holds in the full profinite three-strand braid group:
\begin{equation}\label{eq:iv-full-relation}
 f(u,v^4)=v^{8\rho_2^{\mathrm{fr}}(F)}f(u^2,v^2)u^{4\rho_2^{\mathrm{fr}}(F)}
                 (uv)^{-6\rho_2^{\mathrm{fr}}(F)}.
\end{equation}
\end{theorem}
\sourcecredit{The centralizer and covering inputs are \citet[Theorems~A and B, pp.~155--159]{C5AHerfortRibes1985}, \citet[Theorem~9, p.~506; Theorem~10 and Corollary~12, pp.~508--509]{IVMH1975}, and \citet[Theorem~A, author p.~3; Section~6.1, pp.~15--16]{IVBZFinite2024}. The exact coefficient and marked outer action are proved in Propositions~\ref{prop:iv-coefficient} and~\ref{prop:iv-standard-outer-action}; the final comparison is on p.~\pageref{thm:iv-full:proof}.}

The proof is completed in Section~\ref{sec:iv-exact-conclusion}. We
record first the topological and source interfaces used to identify
the actual completed subgroups.

\begin{lemma}[Free fibers and finite-index topology]
\label{lem:iv-topology}
Suppose \(D=F_r\rtimes Q\), where \(F_r\) is a finitely generated
free group. Then the topology induced by \(D\) on \(F_r\) is its
full profinite topology and
\[
 \widehat D=\widehat F_r\rtimes\widehat Q.
\]
If \(Q\) is residually finite, so is \(D\). Every finite-index
subgroup of a discrete group has its full induced profinite topology.
Moreover, if \(J\leq C\leq D\), the cosets of \(J\) in \(C\)
are detected by a finite quotient of \(D\), and
\(\widehat J\to\widehat D\) is injective, then
\(\widehat C\to\widehat D\) is injective.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Lemma~1.2.18, pp.~14--15]{IVWilkes2021};
\citet[paragraph after Lemma~1.5,
p.~56]{IVBoileauFriedlNotes};
\citet[Theorem~B and Corollary~C, pp.~375--376;
Section~4.1, p.~385]{IVBekka2024};
\citet[Proposition~3.1.23(5), pp.~42--43]{IVWilkes2021};
\citet[formula~(1), author p.~3; Appendix, author pp.~34--35]{IVHS2000}.}

\begin{proof}
\proofanchor{lem:iv-topology:proof}
Characteristic finite-index subgroups of \(F_r\) are cofinal among
its finite-index subgroups: for a given subgroup of index \(d\),
intersect the finitely many subgroups of index at most \(d\).
For such a characteristic subgroup \(U\), the action on
\(F_r/U\) has finite image. The quotient
\[
 D\longrightarrow(F_r/U)\rtimes
       \operatorname{im}\bigl(Q\to\operatorname{Aut}(F_r/U)\bigr)
\]
meets \(F_r\) in exactly \(U\). This proves the topology assertion.
The actions on the finite characteristic quotients extend to
\(\widehat Q\), giving an action on \(\widehat F_r\).
The maps in both directions between the displayed completed
semidirect products are induced by the two inclusions and the
universal property of completion. They are inverse on the dense
discrete subgroup, hence inverse everywhere. To separate a nonidentity
element of \(D\), use a finite quotient of \(Q\) if its quotient
coordinate is nonidentity, and the displayed finite semidirect quotient
otherwise.

For a finite-index subgroup, the core in the ambient group of any
finite-index subgroup is again of finite index. This proves the second
assertion. For the last assertion, an element in the kernel of
\(\widehat C\to\widehat D\) has trivial image in the finite
quotient detecting the cosets. It therefore lies in the completion of
its kernel in \(C\), which is contained in \(\widehat J\).
Injectivity there makes the element trivial. This argument also applies
when \(J\) is a stabilizer rather than a normal subgroup.
\end{proof}

The characteristic-subgroup construction uses the finite-index finiteness
statement in \cite[Lemma~1.2.18, pp.~14--15]{IVWilkes2021}; the cofinal
intersections are also stated in \cite[paragraph after Lemma~1.5,
p.~56]{IVBoileauFriedlNotes}. The completed semidirect-product assertion is
a special case of \cite[Theorem~B and Corollary~C, pp.~375--376;
Section~4.1, p.~385]{IVBekka2024}. The finite-index assertion has the
finitely generated residually finite formulation in
\cite[Proposition~3.1.23(5), pp.~42--43]{IVWilkes2021}.
The proof above supplies its arbitrary-group form and the final finite-quotient
argument directly. These ingredients form one elementary assembled lemma.

Write \(\Gamma_n\) for the full orientation-preserving mapping-class
group of a sphere with \(n\) punctures, and \(P\Gamma_n\) for its
pure subgroup. The standard action on \(\widehat\Gamma_n\) is the
action induced from the braid formula
\begin{equation}\label{eq:iv-braid-action}
 \Phi_n(c_1)=c_1^\lambda,\qquad
 \Phi_n(c_i)=f(y_i,c_i^2)^{-1}c_i^\lambda f(y_i,c_i^2),
 \qquad y_i=c_{i-1}\cdots c_1^2\cdots c_{i-1}.
\end{equation}
The sphere relation \(y_n=1\) and the central relation
\(\omega_n=1\) are preserved, since their defining words are sent
to their \(\lambda\)-th powers. Thus this is an action on the full
sphere group, not only on its pure subgroup
\cite[formula~(1), author p.~3; Appendix, author pp.~34--35]{IVHS2000}.
Its action on the permutation quotient is the identity.

\begin{lemma}[Finite two-subgroups in the groups used here]
\label{lem:iv-finite-subgroups}
For each \(D\in\{\Gamma_{10},
\operatorname{Stab}_{\Gamma_5}(\infty)\}\), every finite
\(2\)-subgroup of \(\widehat D\) is conjugate to a finite subgroup
of \(D\). For a finite \(2\)-subgroup \(E\leq D\),
\[
 C_{\widehat D}(E)=\overline{C_D(E)}.
\]
The bar here means closure. It does not by itself identify that closure
with the full completion of the discrete centralizer.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Section~6.1 and Proposition~6.1, author pp.~15--16]{IVBZFinite2024};
\citet[Theorem~A, author p.~3]{IVBZFinite2024}.
The component results used here are Lemma~\ref{lem:iv-topology}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-finite-subgroups:proof}
Normalize three ordered punctures to \(0,1,\infty\). The resulting
pure moduli spaces are ordered configuration spaces in
\(\mathbb C\setminus\{0,1\}\). Forgetting the last moving point is
a locally trivial bundle whose fiber is a finitely punctured plane.
Local trivializations use disjoint disks about the retained points and
isotopies supported in those disks. These spaces are aspherical by the
homotopy exact sequence, starting with the three-puncture moduli space.
The forgetting map has a continuous section: place the new point at a
positive real number larger than \(2\) and than the absolute values
of all retained finite coordinates. Therefore its fundamental-group
sequence splits and has a finitely generated free kernel.

Lemma~\ref{lem:iv-topology} proves residual finiteness inductively and
identifies the completed free kernels. The same induction, using the
Lyndon--Hochschild--Serre spectral sequence, bounds the cohomological
dimension of \(P\Gamma_n\) by \(n-3\). For any finite module, the
free kernel has finite cohomology in degrees zero and one and no higher
cohomology. Induction therefore proves finiteness of all cohomology
groups with finite coefficients. The finite permutation extensions have
finite virtual \(p\)-cohomological dimension and finite cohomology
with every finite module, for every prime \(p\).

The genus-zero goodness input is
\cite[Section~6.1 and Proposition~6.1, author pp.~15--16]{IVBZFinite2024}.
In that source the hyperelliptic marked group is the inverse image of
the centralizer in the unmarked group. In genus zero this is the whole
marked group. Passing to an ordered finite-index subgroup preserves
goodness by Shapiro's isomorphism. Conversely, the exact completed
finite permutation extension and comparison of its discrete and
continuous Lyndon--Hochschild--Serre spectral sequences transfer
goodness from the pure subgroup to each of the two groups \(D\)
used here. This is goodness for all the discrete
\(\mathbb F_p[[\widehat D]]\)-modules in the source's definition.

The hypotheses of \cite[Theorem~A, author p.~3]{IVBZFinite2024} are
therefore satisfied for the dense monomorphism
\(D\hookrightarrow\widehat D\). Its finite-subgroup conjugacy and
centralizer conclusions, applied at \(p=2\), are precisely the
assertions of the lemma.
\end{proof}

\begin{lemma}[Forgetting with pure conjugators]
\label{lem:iv-forgetting}
Let \(I\) be a retained set of \(m\geq4\) labels in an
\(n\)-punctured sphere. On its full set stabilizer \(D_I\), let
\(d_I:D_I\to\Gamma_m\) be the forgetting map with a specified
ordering and compatible base-point paths. Then
\[
 d_I\Phi_n=\operatorname{Inn}(e_I)\Phi_m d_I,
 \qquad e_I\in\widehat{P\Gamma_m},
\]
where \(\operatorname{Inn}(e)(z)=eze^{-1}\). The equality holds on
\(\widehat D_I\), including its nonpure elements.
\end{lemma}

\begin{proof}
\proofanchor{lem:iv-forgetting:proof}
Every positive local half twist has the form \(t=wc_1w^{-1}\).
Formula~\eqref{eq:iv-braid-action} gives
\[
 \Phi_n(t)=(\Phi_n(w)w^{-1})t^\lambda
                     (\Phi_n(w)w^{-1})^{-1}.
\]
The displayed conjugator is pure, because \(\Phi_n\) fixes the
permutation quotient. The same statement holds for the local pure
twist \(t^2\).

The discrete forgetting kernel is normally generated in \(D_I\) by
local pure twists with at least one forgotten endpoint and by local
half twists between forgotten points. Indeed, after normalizing three
retained points, its pure part is the fundamental group of the ordered
configuration fiber in the sphere minus the retained points. Successive
free fibers are generated by the motions of a forgotten point about a
retained or another forgotten point. Allowing forgotten labels to be
permuted adds their local half twists. Asphericity of the base gives
the stated kernel. Profinite completion of the quotient has kernel the
closed normal closure of this discrete kernel, by the universal
property of finite quotients. The pure conjugators above belong to
\(\widehat D_I\), so \(\Phi_n\) preserves this closed kernel;
its inverse does also.

For an initial block of \(m\) retained labels, each retained
consecutive generator in \eqref{eq:iv-braid-action} involves only
earlier retained generators. The induced target action is consequently
exactly \(\Phi_m\). For a general retained set choose a reordering
braid \(r\) and write \(d_I=d_0\operatorname{Inn}(r)\). Then
\[
 d_I\Phi_n=\operatorname{Inn}\!\left(
       d_0(r\Phi_n(r)^{-1})\right)\Phi_m d_I.
\]
The word \(r\Phi_n(r)^{-1}\) is pure. Ordered base-point changes
alter the formula only by pure inner conjugation. This proves the
claim, without assuming compatibility with an arbitrary finite cover
or symmetry locus.
\end{proof}

\section{An explicit action from four strands}
\label{sec:iv-four-strands}

The next construction fixes a particular involution, using a conjugator
whose evaluations can be computed. It supplies both the action to be
compared and the normalization needed later for its coefficient.

Let \(B_4\) have positive Artin generators \(c_1,c_2,c_3\), and set
\[
 a=c_2,\quad b=c_1c_3,\quad
 \Delta=c_1c_2c_3c_1c_2c_1=(ab)^2,\quad
 G=B_4/\langle\Delta^2\rangle,\quad \tau=\overline\Delta.
\]
Geometrically, \(G=\operatorname{Stab}_{\Gamma_5}(\infty)\).
The half twist \(\tau\) is an involution, with
\[
 \tau a\tau^{-1}=a,\qquad
 \tau c_1\tau^{-1}=c_3.
\]
The equality for \(\Delta\) follows directly from
\(123121=121321=212321=213231=213213\), where a digit represents
its Artin generator. Define
\[
 L=c_1a^2c_1,\qquad R=c_3a^2c_3,
\]
so that \(a\) commutes with \(L,R\) and \(\tau\) interchanges
them. For instance \(L=(c_1a)^3a^{-2}\); the corresponding identity
on strands \(2,3,4\) gives the assertion for \(R\).

\begin{lemma}[Folding and the specified free subgroup]
\label{lem:iv-folding}
There is a homomorphism
\[
 j:G\longrightarrow\overline B,
 \qquad j(c_1)=j(c_3)=u,\quad j(a)=v.
\]
Its completed map commutes exactly with the standard GT actions.
The subgroup \(K_{\mathrm d}=\langle v,u^4\rangle\) has index six
in \(\overline B\) and the displayed ordered pair is a free basis.
Write \(K=\widehat{K_{\mathrm d}}\), as an actual open subgroup of
\(\widehat{\overline B}\). Then
\[
 q\in K,\qquad
 K\cap\widehat{\langle u\rangle}
       =\widehat{\langle u^4\rangle}.
\]
\end{lemma}
\sourcecredit{The component results used here are Lemma~\ref{lem:iv-topology}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-folding:proof}
The Artin relations are respected, and
\(j(\Delta)=(vu^2)^2=(vu)^3=1\) in \(\overline B\).
Put
\[
 Q=f(c_1^2,a^2),\qquad P=f(ac_1^2a,c_3^2).
\]
The action has
\[
 \Phi(a)=Q^{-1}a^\lambda Q,\qquad
 \Phi(c_3)=P^{-1}c_3^\lambda P.
\]
Since \(vu^2v=u^{-2}\),
\[
 j(Q)=q,\qquad j(P)=f(u^{-2},u^2)=1.
\]
The last equality holds because both arguments lie in one procyclic
group and \(f\) is a commutator word. On each of the three generators
this gives \(j\Phi=\Phi_Fj\), including its exact inner normalization.
Also \(P\) commutes with \(c_1\): its first argument is
\((c_1a)^3c_1^{-2}\), and its second is \(c_3^2\).
Consequently
\begin{equation}\label{eq:iv-b-action}
 \Phi(b)=P^{-1}b^\lambda P.
\end{equation}

The subgroup \(H'=\langle v,x=u^2\rangle\) is the inverse image of
\(\langle\pi(v)\rangle\leq S_3\). It has index three and
presentation
\[
 H'=\langle v,x\mid(vx)^2=1\rangle\cong\mathbb Z*C_2.
\]
To verify the presentation, map the presented group and \(H'\) to
\(C_2\) by \(v\mapsto1,x\mapsto0\). Schreier rewriting with
transversal \(1,v\) gives the free kernel on \(v^2,x\), eliminating
the third generator by \(vxv^{-1}=x^{-1}v^{-2}\). The map on kernels
is the given basis isomorphism with \(N\), and the quotient maps
are isomorphisms.

Now use the different homomorphism \(H'\to C_2\) given by
\(v\mapsto0,x\mapsto1\). Its Schreier generators, with transversal
\(1,x\), are \(v,xvx^{-1},x^2\); the relation eliminates
\(xvx^{-1}=v^{-1}x^{-2}\). Its kernel is therefore free on
\(v,x^2=u^4\), as asserted. The commutator subgroup of \(N\)
lands in this kernel, so \(q\in K\). Finally, membership in \(H'\)
forces a power of \(u\) to have even exponent; the second quotient
forces that exponent to be divisible by four. The same two finite
quotients prove the completed cyclic intersection. All the indicated
finite-index inclusions have their full topology by
Lemma~\ref{lem:iv-topology}.
\end{proof}

For a strand \(i\), let \(d_i\) mean deletion on its stabilizer,
followed by quotienting the center of the three-strand target. Target
strands are numbered in increasing order. The pure words below give
\begin{equation}\label{eq:iv-basic-deletions}
\begin{array}{c|ccc}
 &a^2&L&R\\ \hline
 d_2&1&x&y\\
 d_4&v^2&v^{-2}&1\\
 j&v^2&v^{-2}&v^{-2}.
\end{array}
\end{equation}
These are actual homomorphisms on the finite-index strand stabilizers.
For a direct verification use the positive pure generators
\[
 A_{12}=c_1^2,\quad A_{23}=a^2,\quad A_{34}=c_3^2,
 \quad A_{13}=ac_1^2a^{-1},\quad A_{24}=c_3a^2c_3^{-1}.
\]
Then \(L=A_{12}A_{13}\) and \(R=A_{24}A_{34}\).
Deleting an endpoint of a local pure twist kills it; deleting strand
two from \(A_{13}\) and \(A_{34}\) gives \(x,y\).
Deleting strand four from \(L\) gives \(uv^2u=v^{-2}\), while it
kills both factors of \(R\). The folding column follows from the
same modular identity.

\begin{lemma}[A small simultaneous centralizer]
\label{lem:iv-small-centralizer}
The subgroup generated by \(a,L,R\) has full profinite completion
\(\widehat{\mathbb Z}\times\widehat F(L,R)\) inside
\(\widehat G\), with \(a\) generating the central factor, and
\[
 C_{\widehat G}(a,L,R)=\widehat{\langle a\rangle}.
\]
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~B]{C5AHerfortRibes1985}.
The component results used here are Lemma~\ref{lem:iv-topology}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-small-centralizer:proof}
The commutations give a map from the stated product. On its subgroup
with even \(a\)-exponent, deletion \(d_2\) detects the free factor
exactly, and deletion \(d_4\) then detects the power of \(a^2\).
The latter has infinite full procyclic order, as detected by the
abelianization of \(\widehat N\). A kernel element in the whole
product has even \(a\)-exponent by the permutation quotient. This
proves injectivity, and compactness identifies its image with the
closure of the discrete subgroup.

We also need \(C_{\widehat{\overline B}}(\widehat N)=1\).
On \(\widehat N^{\mathrm{ab}}\), the conjugations by \(u,v\)
have matrices
\[
 \begin{pmatrix}1&-1\\0&-1\end{pmatrix},\qquad
 \begin{pmatrix}-1&0\\-1&1\end{pmatrix}.
\]
They give a faithful representation of \(S_3\): both a transposition
and a three-cycle act nontrivially. Thus a centralizing element is
pure. Its membership in the centralizers of both free generators,
which are their disjoint procyclic free factors by
\cite[Theorem~B]{C5AHerfortRibes1985}, makes it trivial.

To identify the required deletion kernel, the ordered configuration
bundle \(\operatorname{Conf}_4(\mathbb C)\to
\operatorname{Conf}_3(\mathbb C)\) forgetting strand two has
aspherical fiber a plane minus three points. It gives
\[
 1\longrightarrow F_3\longrightarrow P_4
       \longrightarrow P_3\longrightarrow1.
\]
The full twist maps to the full twist, so the map on their infinite
cyclic centers is an isomorphism. Quotienting both centers leaves the
same kernel and gives
\[
 1\longrightarrow F_3\longrightarrow P_4/Z(P_4)
       \longrightarrow P_3/Z(P_3)=F_2\longrightarrow1.
\]
This sequence splits because its quotient is free. The loop in which
the forgotten point winds positively around point three is \(a^2\),
a member of the peripheral free basis of this actual fiber.
Lemma~\ref{lem:iv-topology} proves the exact completed sequence.
An element of the completed strand-two stabilizer in the deletion
kernel has trivial remaining permutation and hence is pure; therefore
its kernel is precisely this \(\widehat F_3\).

Let \(g\) centralize \(a,L,R\). Its permutation centralizes
\((23)\). Multiplication by \(a^{-\epsilon}\), for
\(\epsilon\in\{0,1\}\), makes it fix strand two. Its deletion
centralizes \(x,y\), and is thus trivial by the preceding paragraph.
Hence \(ga^{-\epsilon}\) lies in the actual \(\widehat F_3\)
and centralizes its primitive element \(a^2\).
The factor-centralizer theorem in
\(\widehat F_3=\widehat{\langle a^2\rangle}\amalg\widehat F_2\)
puts it in \(\widehat{\langle a^2\rangle}\). This proves the claimed
centralizer; the reverse inclusion follows from the initial
commutations.
\end{proof}

\begin{lemma}[The normalized involution action]
\label{lem:iv-normalized-action}
Put \(S=f(L,R)\) and \(h=\beta_F(L,R)\). Then
\[
 \alpha=\operatorname{Inn}(h^{-1}Q)\Phi
\]
is an automorphism of \(\widehat G\) satisfying
\begin{equation}\label{eq:iv-normalized-action}
 \alpha(\tau)=\tau,\qquad \alpha(a)=a^\lambda.
\end{equation}
Moreover,
\begin{equation}\label{eq:iv-h-evaluations}
 d_2(h)=\beta_F(x,y),\qquad d_4(h)=v^{2\rho},
 \qquad j(h)=v^{4\rho}.
\end{equation}
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Appendix, author pp.~34--35]{IVHS2000}.
The component results used here are Lemma~\ref{lem:iv-small-centralizer}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-normalized-action:proof}
In the pure five-point group the positive conventions give
\(x_{45}=A_{12}A_{13}A_{23}=La^2\) and
\(x_{51}=A_{23}A_{24}A_{34}=a^2R\)
\cite[Appendix, author pp.~34--35]{IVHS2000}. The five-cycle reads
\begin{equation}\label{eq:iv-five-cycle}
 Q\,f(A_{34},La^2)\,f(a^2R,A_{12})\,
       f(A_{23},A_{34})\,f(La^2,a^2R)=1.
\end{equation}
A commutator word is unchanged if one argument is multiplied by an
element commuting with both arguments: check the assertion on ordinary
commutator words by exponent sum in the extra central factor, and pass
to the closure. Here \(A_{12}\) commutes with both \(A_{34}\) and
\(A_{13}A_{23}\); \(A_{34}\) commutes with both \(A_{12}\) and
\(A_{23}A_{24}\); and \(a^2\) commutes with \(L,R\).
Thus, on putting
\[
 U=f(A_{12},A_{23}A_{24}),\qquad T=f(A_{23},A_{34}),
\]
duality reduces \eqref{eq:iv-five-cycle} to
\[
 QP^{-1}U^{-1}TS=1,\qquad\text{equivalently}\qquad UP=TSQ.
\]
This records the precise order of all factors in the four-strand
pentagon form.

Set \(\Phi_0=\operatorname{Inn}(Q)\Phi\). Then
\(\Phi_0(a)=a^\lambda\). Because the three-strand center
\((c_1a)^3\) is sent to its \(\lambda\)-th power,
\(\Phi_0(L)=L^\lambda\). Furthermore, \(U\) commutes with
\(c_3\), since its two arguments do. The equality
\(PQ^{-1}=U^{-1}TS\) therefore gives
\[
 \Phi_0(c_3)=S^{-1}T^{-1}c_3^\lambda TS.
\]
The word \(S\) commutes with \(a\). Hence on the subgroup generated
by \(a,c_3\) this is the usual three-strand action conjugated by
\(S^{-1}\), and
\[
 \Phi_0(R)=S^{-1}R^\lambda S.
\]

The two elements \(\Phi_0(\tau)\) and \(S^{-1}\tau\) give the
same conjugation on
\(a^\lambda,L^\lambda,S^{-1}R^\lambda S\). For the second element,
this follows by swapping \(L,R\) and using
\(\tau S\tau^{-1}=S^{-1}\). These three images topologically
generate \(\widehat{\langle a,L,R\rangle}\), since \(\lambda\)
is a unit and the action on the free basis \(L,R\) is the given
automorphism \(F\). Their quotient therefore belongs to
\(\widehat{\langle a\rangle}\) by
Lemma~\ref{lem:iv-small-centralizer}. Both elements are involutions
and commute with \(a\). If their quotient is \(a^z\), squaring
gives \(a^{2z}=1\); the full procyclic factor is torsion-free, so
\(z=0\). Consequently
\[
 \Phi_0(\tau)=S^{-1}\tau.
\]
Evaluate the frame coboundary on \(L,R\). It gives
\(S=\tau h\tau^{-1}h^{-1}\), or
\(S^{-1}\tau=h\tau h^{-1}\). This proves
\eqref{eq:iv-normalized-action}. Finally,
\eqref{eq:iv-basic-deletions} and
\([\beta_F]=(-\rho,-\rho)\) give exactly
\eqref{eq:iv-h-evaluations}, including its two different powers of
\(v\).
\end{proof}

\section{Two centralizers and the frame coefficient}
\label{sec:iv-centralizers}

The involution centralizer identifies the exact free subgroup on which
\(\alpha\) acts. A second centralizer controls a possible conjugating
power. Comparing two strand deletions and the folding map then fixes
the coefficient without assuming the relation to be proved.

\begin{lemma}[The marked involution centralizer]
\label{lem:iv-involution-centralizer}
The actual subgroup
\[
 J=C_{\widehat G}(\tau)\cap
          \operatorname{Stab}_{\widehat G}(4)
\]
is the free profinite group with ordered basis
\[
 A=a,\qquad B=b^2.
\]
Folding identifies \(J\) with \(K\), sending this basis to
\((v,u^4)\). In particular, \(\alpha\) preserves \(J\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~10, Lemma~11 and Corollary~12, pp.~508--509]{IVMH1975}.
The component results used here are Lemma~\ref{lem:iv-folding}, Lemma~\ref{lem:iv-topology}, Lemma~\ref{lem:iv-finite-subgroups}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-involution-centralizer:proof}
Put the four finite punctures at \((-1,-z,z,1)\), where
\(0<z<1\). The mapping class \(\tau\) is represented by
\(w\mapsto-w\). Its fixed point \(0\) is not a puncture, whereas
\(\infty\) is a puncture. The quotient orbifold has signature
\((0;2;3)\): an order-two point at \(0\), a distinguished puncture
at \(\infty\), and two ordinary punctures. Its orbifold monodromy
to \(C_2\) is nontrivial at \(0,\infty\) and trivial at the two
ordinary punctures. Its Euler characteristic is \(-3/2\), half
that of the five-punctured sphere, so the cover lies in the
non-elementary Fuchsian setting.

The relative mapping-class theorem of Maclachlan and Harvey identifies
the normalizer modulo the deck group with the liftable,
orientation- and type-preserving quotient mapping classes, and identifies
the corresponding isotopies
\cite[Theorem~10, Lemma~11 and Corollary~12, pp.~508--509]{IVMH1975}.
Here the deck group has no nonidentity automorphism, so its normalizer
is its centralizer. A quotient class lifts exactly when it preserves
the monodromy kernel: it fixes the elliptic point and the distinguished
puncture, and may exchange the two ordinary punctures.

Let \(C=C_G(\tau)\), and let \(J_{\mathrm d}\) fix the selected
preimage \(1\). It fixes \(-1\) as well, so its quotient fixes both
ordinary punctures separately. Conversely, every pure mapping class
of the four quotient points has two lifts, of which exactly one fixes
\(1\). The compatible-isotopy conclusion of the cited theorem makes
these operations inverse on mapping classes. Therefore
\(J_{\mathrm d}\cong P\Gamma_4\cong F_2\).

This is an identification with a specified basis. In the quotient
coordinate \(T=z^2\), a positive loop about \(T=0\) lifts to the
positive half rotation of \(-z,z\), namely \(a\). A positive loop
about \(T=1\), approached from the base point in \((0,1)\), lifts
to the two disjoint positive full twists near \(-1\) and \(1\),
namely \(c_1^2c_3^2=b^2\). The local relation
\(T-1=(z-1)(z+1)\) has positive complex local degree, and multiplication
by \(-1\) preserves complex orientation. Both twists therefore have
the stated positive sign. Thus \(J_{\mathrm d}=\langle a,b^2\rangle\)
with the displayed free basis.

By Lemma~\ref{lem:iv-folding}, \(j\) maps this basis isomorphically
to the free basis of the index-six subgroup \(K_{\mathrm d}\).
Since \(K\) is an actual open subgroup of the modular
completion, this detects injectivity of
\(\widehat{J_{\mathrm d}}\to\widehat G\). Hence
\(J_{\mathrm d}\) has its full induced topology. Its index in \(C\)
is four: the elements \(a,b\), which both centralize \(\tau\),
act transitively on the four finite punctures. These cosets are detected
by the ambient permutation action on the four labels. A kernel element
of \(\widehat C\to\widehat G\) consequently lies in the completion
of the pure kernel, contained in the already embedded
\(\widehat{J_{\mathrm d}}\). Lemma~\ref{lem:iv-topology} proves
injectivity for \(C\) as well.

Lemma~\ref{lem:iv-finite-subgroups} now gives
\(C_{\widehat G}(\tau)=\overline C\). Intersecting with the open
strand-four stabilizer gives precisely
\(\widehat{J_{\mathrm d}}\). This proves the claimed actual
centralizer identification. Finally, \(\alpha\) fixes \(\tau\)
and induces the identity on the four-strand permutation quotient,
since its conjugator is pure. It therefore preserves this \(J\).
\end{proof}

\begin{lemma}[The centralizer of the two half twists]
\label{lem:iv-half-twist-centralizer}
Inside the full completion of \(G\),
\[
 C_{\widehat G}(b)=W:=
   \widehat{\langle c_1,c_3\rangle}\rtimes\langle\tau\rangle
   \cong\widehat{\mathbb Z}^{\,2}\rtimes C_2,
\]
where \(\tau\) exchanges the two coordinates.
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~4.5 and its immediate closure explanation,
author p.~17]{IVBoggi2014};
\citet[author pp.~1 and 3]{IVBoggi2014}.
The component results used here are Proposition~\ref{prop:iv-weighted-multitwist-centralizer}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-half-twist-centralizer:proof}
Let \(P_G=P_4/Z(P_4)=P\Gamma_5\), the index-\(24\) pure subgroup
of \(G\). The element \(b^2=c_1^2c_3^2\) is the multitwist on the
two disjoint curves enclosing the pairs \(\{1,2\}\) and
\(\{3,4\}\). The exponents of its two Dehn twists are both \(1\).
For this equal-exponent case,
Proposition~\ref{prop:iv-weighted-multitwist-centralizer} identifies
the centralizer with the multicurve stabilizer. Boggi's stabilizer
closure and cutting theorem identifies it with the closure of the
discrete stabilizer
\cite[Theorem~4.5 and its immediate closure explanation,
author p.~17]{IVBoggi2014}.
The required exponent hypothesis, membership in
\(m\mathbb N_{+}\) for a common profinite unit \(m\), holds with
\(m=1\). No assertion about unequal weights is needed here.

The source uses the procongruence completion. For the actual pure
five-punctured sphere, the genus-zero congruence theorem identifies it
with the full profinite completion
\cite[author pp.~1 and 3]{IVBoggi2014}. Thus this application takes
place in \(\widehat{P_G}\), the actual open subgroup of
\(\widehat G\).

Cutting the two curves leaves three three-punctured spheres after
collapsing boundary circles to punctures. Their pure mapping-class
groups are trivial. A pure class stabilizing the two curves can therefore
be isotoped to the identity off their collars; its remaining classes
are exactly the two integral collar twists. Hence the discrete
stabilizer is \(\langle c_1^2,c_3^2\rangle\cong\mathbb Z^2\), and
the cited equal-exponent theorem gives
\begin{equation}\label{eq:iv-pure-multitwist-centralizer}
 C_{\widehat{P_G}}(b^2)=
       \widehat{\langle c_1^2,c_3^2\rangle}
       \cong\widehat{\mathbb Z}^{\,2}.
\end{equation}
The absence of a relation between its two full procyclic factors can
also be detected directly: \(d_4\) detects the \(c_1^2\)-factor,
and \(d_2\) the \(c_3^2\)-factor.

The relations \([c_1,c_3]=1\), \(\tau^2=1\), and
\(\tau c_1\tau^{-1}=c_3\) define the indicated subgroup \(W\).
Its even-power subgroup embeds by
\eqref{eq:iv-pure-multitwist-centralizer}; the permutation quotient
detects the two exponent parities and the additional \(\tau\)-coset.
Consequently it is exactly the stated completed semidirect product.
Every generator of \(W\) centralizes \(b\). Its image in \(S_4\)
is the full centralizer of \((12)(34)\), of order eight.

For \(g\in C_{\widehat G}(b)\), choose \(w_0\in W\) with the
same permutation. Then \(w_0^{-1}g\) is pure and centralizes
\(b^2\), so \eqref{eq:iv-pure-multitwist-centralizer} puts it in
\(W\). This proves equality of the centralizers.
\end{proof}

\begin{proposition}[The coefficient in the folded free basis]
\label{prop:iv-coefficient}
In the ordered free basis \((A,B)=(v,u^4)\) of \(K\),
\begin{equation}\label{eq:iv-q-coefficient}
 [q]_{K^{\mathrm{ab}}}=(4\rho,2\rho).
\end{equation}
The folded action \(D=j\alpha j^{-1}\) has the form
\begin{equation}\label{eq:iv-folded-normal-form}
 D(A)=A^\lambda,\qquad D(B)=R_F^{-1}B^\lambda R_F,
 \qquad R_F=B^{2\rho}q^{-1}A^{4\rho}
              \in\overline{[K,K]}.
\end{equation}
\end{proposition}
\sourcecredit{The component results used here are Lemma~\ref{lem:iv-folding}, with their source credits.}

\begin{proof}
\proofanchor{prop:iv-coefficient:proof}
Put \(k=PQ^{-1}h\), which is pure. By
\eqref{eq:iv-b-action} and the definition of \(\alpha\),
\(\alpha(b)=k^{-1}b^\lambda k\). It commutes with \(\tau\), so
\(k\tau k^{-1}\) centralizes \(b^\lambda\), hence \(b\), since
\(\lambda\) is a unit. In \(W\), every involution has the form
\[
 c_1^r c_3^{-r}\tau=c_1^r\tau c_1^{-r}.
\]
Indeed, \(\widehat{\mathbb Z}^{\,2}\) is torsion-free, and the
square of \(c_1^r c_3^s\tau\) is \(b^{r+s}\), whose triviality
forces \(r+s=0\). Since \(k\) is pure, its conjugate involution
has the same permutation as \(\tau\), forcing
\(r\in2\widehat{\mathbb Z}\).

Set \(w=c_1^r\) and \(\ell=w^{-1}k\). Then \(\ell\) is pure
and centralizes \(\tau\), so \(\ell\in J\). Also
\[
 j(\ell)=u^{-r}q^{-1}v^{4\rho}.
\]
Since \(q,j(\ell),v^{4\rho}\) belong to \(K\), the cyclic
intersection of Lemma~\ref{lem:iv-folding} gives
\(r=4d\) for a unique \(d\in\widehat{\mathbb Z}\).

The pure subgroup \(J^0\) of \(J\) is the index-two kernel
\(A\mapsto1,B\mapsto0\) and has Schreier basis
\[
 C=A^2,\qquad D_0=B,\qquad E=ABA^{-1}.
\]
Write \([\ell]_{(J^0)^{\mathrm{ab}}}=(c_0,d_0,e_0)\). Its actual
deletions are
\begin{equation}\label{eq:iv-Schreier-deletions}
\begin{array}{c|ccc}
 &C&D_0&E\\ \hline
 d_2&1&y&x\\
 d_4&y&x&vxv^{-1}.
\end{array}
\end{equation}
For \(d_2(E)\), write
\(E=(ac_1^2a^{-1})(ac_3^2a^{-1})\). The first factor becomes the
positive pure twist between remaining strands one and two, and the
second has the deleted endpoint, giving \(x\). The other entries
follow by deleting the indicated endpoints; for \(d_4\), simply
retain the first three generators in the displayed conjugate.

Moreover,
\[
 d_2(P)=q,\quad d_2(Q)=1,\quad d_2(h)=\beta_F(x,y),
 \quad d_2(w)=1.
\]
For the first equality use \(ac_1^2a=A_{13}A_{23}\), whose deletion
is \(x\), while \(c_3^2\) becomes \(y\).
The frame identity gives
\[
 d_2(\ell)=q\beta_F=\sigma(\beta_F).
\]
Its abelianization and the first row of
\eqref{eq:iv-Schreier-deletions} imply
\begin{equation}\label{eq:iv-de-coordinates}
 d_0=e_0=-\rho.
\end{equation}

On the other hand,
\[
 d_4(P)=1,\quad d_4(Q)=q,\quad d_4(h)=v^{2\rho},
 \quad d_4(w)=u^{4d},
\]
so \(d_4(\ell)=u^{-4d}q^{-1}v^{2\rho}\). In
\(\widehat N^{\mathrm{ab}}\) this has coordinates
\((-2d,\rho)\). The second row of
\eqref{eq:iv-Schreier-deletions} gives instead
\[
 [d_4(\ell)]_{\widehat N^{\mathrm{ab}}}
   =(d_0-e_0,c_0-e_0)=(0,c_0+\rho),
\]
because \(vxv^{-1}=x^{-1}y^{-1}\). Thus
\(2d=0\) and \(c_0=0\). Multiplication by \(2\) is injective
on \(\widehat{\mathbb Z}=\prod_p\mathbb Z_p\), so \(d=0\).

Write \([q]_{K^{\mathrm{ab}}}=(q_A,q_B)\). Folding the explicit
expression for \(\ell\) gives coordinates
\((4\rho-q_A,-d-q_B)\). Folding its Schreier coordinates gives
\((2c_0,d_0+e_0)=(0,-2\rho)\). Therefore
\(q_A=4\rho\) and \(q_B=2\rho\), proving
\eqref{eq:iv-q-coefficient}.

Finally, exact equivariance of folding and
\eqref{eq:iv-h-evaluations} give
\[
 D(A)=A^\lambda,\qquad
 D(B)=A^{-4\rho}qB^\lambda q^{-1}A^{4\rho}.
\]
Multiplying its conjugating word \(q^{-1}A^{4\rho}\) on the left
by \(B^{2\rho}\) does not change this image. Equation
\eqref{eq:iv-q-coefficient} makes the resulting word \(R_F\)
abelianize to zero in the specified basis. This is
\eqref{eq:iv-folded-normal-form}.
\end{proof}

\section{A marked Klein-four configuration}
\label{sec:iv-klein-four}

We now compare the constructed action with the standard action on its
ordered free basis. The comparison uses two ordinary forgetting maps
from a single symmetry locus. They have the same parameter, and the
finite-group conjugator can be adjusted to fix every label that either
map retains.

Let
\[
 V=\langle\iota,\jmath\rangle\cong C_2^2,
 \qquad \iota(w)=-w,\quad\jmath(w)=1/w.
\]
Its exceptional orbits and a general free orbit are
\[
 E_0=\{0,\infty\},\quad E_1=\{1,-1\},\quad
 E_i=\{i,-i\},\qquad O_z=\{z,-z,1/z,-1/z\}.
\]
Put
\[
 Z=\mathbb P^1\setminus\{0,\infty,1,-1,i,-i\},
 \qquad z_0\in(0,1).
\]
Work on the sphere punctured at the ten points
\(E_0\cup E_1\cup E_i\cup O_{z_0}\), with their individual labels.
The map
\[
 \zeta(w)=w^2+w^{-2}
\]
identifies its quotient by \(V\) with the sphere punctured at
\(\infty,2,-2,t_0\), where \(t_0=\zeta(z_0)\).
All six exceptional points are removed punctures. Thus the action on
the punctured surface is free, the quotient has signature
\((0;-;4)\), and
\[
 \chi(S_{0,10})=-8=4\chi(S_{0,4}).
\]
The compactified branch values \(\infty,2,-2\) are punctures of the
actual quotient, not interior cone points. The covering monodromy
\[
 \mu:\pi_1(S_{0,4})\longrightarrow V
\]
sends the peripherals at these three punctures to the three distinct
nonidentity elements of \(V\), and the peripheral at \(t_0\) to
the identity. Their product is one. Its free kernel has rank nine,
as required for \(\pi_1(S_{0,10})\).

\begin{lemma}[The pure symmetry locus and its topology]
\label{lem:iv-pure-symmetry-locus}
Let
\[
 H=C_{\Gamma_{10}}(V)\cap P\Gamma_{10}.
\]
The motion of \(O_z\), keeping the six exceptional points fixed,
identifies \(H\) with \(\pi_1(Z,z_0)\). This specified embedding
has its full profinite topology. In the actual full completion,
\begin{equation}\label{eq:iv-H-centralizer}
 \widehat H=C_{\widehat\Gamma_{10}}(V)
                         \cap\widehat{P\Gamma_{10}}.
\end{equation}
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~10 and Corollary~12, pp.~508--509]{IVMH1975}.
The component results used here are Lemma~\ref{lem:iv-finite-subgroups}, Lemma~\ref{lem:iv-topology}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-pure-symmetry-locus:proof}
Apply the relative mapping-class theorem
\cite[Theorem~10 and Corollary~12, pp.~508--509]{IVMH1975} to this
unramified hyperbolic surface cover. A normalizing class descends to a
quotient class preserving \(\ker\mu\). A centralizing class preserves
\(\mu\) itself, since \(V\) is abelian. Its quotient therefore fixes
the three distinct nonidentity peripheral labels and the unique
identity peripheral label. Conversely, a pure quotient class preserves
this abelian monodromy and lifts with trivial induced action on \(V\).
Consequently, if \(C=C_{\Gamma_{10}}(V)\), then
\[
 1\longrightarrow V\longrightarrow C
       \longrightarrow P\Gamma_4\longrightarrow1.
\]
The compatibility of isotopies in the cited theorem is part of this
identification, so the kernel consists exactly of deck classes.

The stabilizer \(C^{z_0}\) of one chosen ordinary preimage maps
isomorphically to \(P\Gamma_4\): among the four lifts of a quotient
class, exactly one fixes that preimage. Identify the latter free group
with
\(\pi_1(\mathbb P^1\setminus\{\infty,2,-2\},t_0)\), moving the
ordinary quotient puncture. The covering
\[
 Z\longrightarrow\mathbb P^1\setminus\{\infty,2,-2\},
 \qquad z\longmapsto z^2+z^{-2},
\]
is unramified of degree four with deck group \(V\).
A quotient loop lifts from \(z_0\) to \(v(z_0)\) for a unique
\(v\in V\). The associated orbit motion fixes all exceptional
points and permutes the ordinary orbit by this regular action.
Composing with the deck transformation \(v^{-1}\) gives the unique
lift in \(C^{z_0}\). Its exceptional permutation is that of
\(v^{-1}\). A nonidentity deck element flips exactly two of the
three exceptional pairs. Hence this lift is pure exactly when
\(v=1\). This identifies the pure centralizer with the actual
index-four covering subgroup \(\pi_1(Z,z_0)\), with the asserted
orbit-motion map.

To verify its induced topology, forget the other three ordinary points,
retaining the six exceptional points and \(z\). The image is the
actual point-pushing fiber of
\(\mathcal M_{0,7}\to\mathcal M_{0,6}\) over the fixed exceptional
configuration. On that fiber, the parameter map is the identity on
\(Z\). The configuration fibration and its section used in
Lemma~\ref{lem:iv-finite-subgroups} give a split sequence with this
free kernel of rank five. Lemma~\ref{lem:iv-topology} identifies the
completed kernel with the full \(\widehat{\pi_1(Z)}\). Thus the
seven-point forgetting map detects injectivity of
\(\widehat H\to\widehat\Gamma_{10}\).

The cosets of \(H\) in \(C\) are detected by the ambient finite
permutation quotient, since \(H\) is its pure kernel. The last part
of Lemma~\ref{lem:iv-topology} gives the full topology on \(C\) as
well. Finally Lemma~\ref{lem:iv-finite-subgroups} identifies the
profinite centralizer with \(\overline C\). Intersecting with the
open pure subgroup gives \(\overline H=\widehat H\), which proves
\eqref{eq:iv-H-centralizer}.
\end{proof}

\begin{lemma}[Normalization with the retained labels fixed]
\label{lem:iv-label-normalization}
There exists \(g\in\widehat\Gamma_{10}\) such that
\[
 \alpha_{10}=\operatorname{Inn}(g)\Phi_{10}
\]
fixes \(V\) pointwise and preserves \(\widehat H\). Its conjugator
\(g\) fixes every label in \(O_{z_0}\cup E_0\cup E_1\).
Its only possible remaining permutation exchanges the two points of
\(E_i\).
\end{lemma}
\sourcecredit{The sources cited with this argument are \citet[Theorem~9, p.~506]{IVMH1975}.
The component results used here are Lemma~\ref{lem:iv-finite-subgroups}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-label-normalization:proof}
By Lemma~\ref{lem:iv-finite-subgroups}, \(\Phi_{10}(V)\) is conjugate
to a discrete finite two-subgroup. The action \(\Phi_{10}\) is the
identity on permutations, so this discrete group has the same puncture
orbit pattern: three orbits of size two and one orbit of size four.
Maclachlan and Harvey's realization theorem for finite solvable groups
provides a fixed Teichm\"uller point
\cite[Theorem~9, p.~506]{IVMH1975}; it is applicable to this
orientation-preserving finite group on the punctured hyperbolic
surface. The group is consequently represented by conformal maps of
a punctured sphere.

Every conformal Klein-four group on the sphere is M\"obius-conjugate
to the displayed \(V\). Normalize one involution to \(w\mapsto-w\).
An independent commuting involution has the form \(w\mapsto a/w\),
with \(a\ne0\); scaling makes \(a=1\). Its three exceptional
orbits are therefore precisely \(E_0,E_1,E_i\). The specified orbit
pattern marks all six exceptional points and one free orbit. Moving
that free orbit along a path in the connected space \(Z\) gives an
orientation-preserving, \(V\)-equivariant isotopy to the chosen
configuration. Thus all discrete subgroups with this pattern are
conjugate in the full mapping-class group. It follows that
\(\Phi_{10}(V)\) is conjugate to \(V\) in the completion.

The discrete normalizer realizes \(\operatorname{Aut}(V)=S_3\).
Indeed, the M\"obius transformations \(w\mapsto iw\) and
\(w\mapsto(w+1)/(w-1)\) give transpositions generating the
permutations of the three exceptional orbits. After either
transformation, move the free orbit back along a path in \(Z\),
using a \(V\)-equivariant isotopy fixing the exceptional points.
The resulting normalizer classes implement the same automorphisms of
\(V\). Adjusting the preceding conjugator by such a normalizer
therefore makes \(\alpha_{10}\) fix \(V\) pointwise.

For this adjusted conjugator, \(\pi(g)\) centralizes the labeled
permutation action of \(V\), because \(\Phi_{10}\) fixes that
action. The finite permutation centralizer is
\[
 C_{S_{10}}(V)=V_{\mathrm{reg}}\times C_2^3:
\]
the regular action on the four ordinary points and independent flips
of the three exceptional pairs. The exceptional orbits cannot be
interchanged here, since their stabilizers in the pointwise fixed
\(V\) are different.

For any \(v\in V\), choose a path in \(Z\) from \(z_0\) to
\(v(z_0)\). Its four-point orbit is a closed motion of the ordinary
points, fixing all six exceptional points. It extends to a
\(V\)-equivariant isotopy of the sphere: use disjoint neighborhoods
of the moving free orbit and average the extending vector field over
\(V\). The endpoint commutes with \(V\), and realizes the regular
permutation \(v\) on the ordinary orbit while fixing the exceptional
points. Composing such motions with the deck transformations realizes
all even flips of the exceptional pairs while fixing the ordinary
points.

Multiply \(g\) on the left by these discrete centralizer elements.
First cancel its regular ordinary permutation. Then cancel its flips
on \(E_0,E_1\) using the unique even flip pattern with the required
two coordinates. Only a possible flip on \(E_i\) remains. Left
multiplication by a centralizer element preserves pointwise fixation
of \(V\). Since \(\alpha_{10}\) preserves the pure subgroup and
fixes \(V\), equation~\eqref{eq:iv-H-centralizer} shows that it
preserves the actual \(\widehat H\).
\end{proof}

\begin{lemma}[Two forgetting maps with the same marked parameter]
\label{lem:iv-two-maps}
On \(\widehat H\), let \(d_{\mathrm{four}}\) retain the ordered
points \((0,z,1/z,\infty)\), and let \(d_{\mathrm{five}}\) retain
\((-1,-z,z,1,\infty)\), with the displayed finite-strand order.
There is a specified free-basis isomorphism
\[
 \theta:J\longrightarrow
 \mathcal F:=\widehat{\pi_1(\mathbb P^1\setminus\{0,1,\infty\},T_0)},
 \qquad A\longmapsto X,\quad B\longmapsto Y,
 \qquad T_0=z_0^2,
\]
where \(X,Y\) are positive peripheral loops about \(0,1\), such
that
\begin{equation}\label{eq:iv-two-maps}
 d_{\mathrm{four}}=\theta d_{\mathrm{five}}.
\end{equation}
The common image is the actual open normal subgroup
\[
 L_2=\ker(\mathcal F\to C_2),\qquad X\mapsto1,\quad Y\mapsto0.
\]
\end{lemma}
\sourcecredit{The component results used here are Lemma~\ref{lem:iv-involution-centralizer}, with their source credits.}

\begin{proof}
\proofanchor{lem:iv-two-maps:proof}
In the four-point configuration, scaling by \(z\) gives
\((0,T,1,\infty)\), where \(T=z^2\). The positive pure twists
of the first two and middle two points are exactly the positive
peripherals \(X,Y\). Thus the restriction of the standard sphere
action to this pure four-point group is the action of the original
pair \((\lambda,f)\) on this ordered basis.

The five-point family retains \(\iota\), whose image is \(\tau\),
and it fixes the selected point \(1\). Its image therefore belongs
to \(J\). By Lemma~\ref{lem:iv-involution-centralizer}, its quotient
parameter is again \(T=z^2\), and its positive peripherals lift to
\(A=a,B=b^2\). The two based parameter maps from \(Z\) are
identical. This proves \eqref{eq:iv-two-maps} first on the discrete
\(H\), with these particular markings, and then by continuity.

Filling the punctures \(i,-i\) in \(Z\) induces a surjection on
fundamental groups to
\(\mathbb P^1\setminus\{0,\infty,1,-1\}\).
The map \(z\mapsto z^2\) from that sphere to the three-punctured
\(T\)-sphere is an unramified double cover. Its monodromy is odd at
\(0\) and even at \(1\), so its subgroup is exactly the displayed
\(L_2\). This proves surjectivity onto that actual subgroup. Passing
to full completion preserves this surjection, and finite-index topology
identifies its target with the same open subgroup of \(\mathcal F\).
\end{proof}

\begin{proposition}[The standard outer action in the specified basis]
\label{prop:iv-standard-outer-action}
Let \(F_K\) be the standard automorphism of the free profinite group
\(K\) in its ordered basis \(A=v,B=u^4\):
\[
 F_K(A)=A^\lambda,\qquad
 F_K(B)=f(A,B)^{-1}B^\lambda f(A,B).
\]
Then the explicitly constructed action satisfies
\[
 [j\alpha j^{-1}]=[F_K]\qquad\text{in }\operatorname{Out}(K).
\]
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Theorem~B]{C5AHerfortRibes1985};
\citet[Section~``Relation~(IV)'', Proposition~8]{C5AH17RelationIV2026};
\citet[Theorem~10 and Corollary~12, pp.~508--509]{IVMH1975}.
The component results used here are Lemma~\ref{lem:iv-label-normalization}, Lemma~\ref{lem:iv-forgetting}, Lemma~\ref{lem:iv-involution-centralizer}, Lemma~\ref{lem:iv-two-maps}, with their source credits.}

\begin{proof}
\proofanchor{prop:iv-standard-outer-action:proof}
Use the conjugator of Lemma~\ref{lem:iv-label-normalization}.
It fixes every label retained by either forgetting map. Hence its
images under these maps are pure. Lemma~\ref{lem:iv-forgetting} gives
pure elements \(e_4,e_5\) and automorphisms
\[
 \alpha_4=\operatorname{Inn}(e_4)\Phi_4,\qquad
 \alpha_5=\operatorname{Inn}(e_5)\Phi_5
\]
such that, on the full retained-set stabilizers,
\[
 d_{\mathrm{four}}\alpha_{10}
       =\alpha_4d_{\mathrm{four}},\qquad
 d_{\mathrm{five}}\alpha_{10}
       =\alpha_5d_{\mathrm{five}}.
\]
The second equality applies in particular to \(\iota\). Since
\(\alpha_{10}(\iota)=\iota\), it gives
\(\alpha_5(\tau)=\tau\). Its pure conjugator and identity
permutation action preserve the subgroup \(G\) fixing \(\infty\),
and hence preserve the actual subgroup \(J\).

The action of \(\Phi_5\) on this \(G\) is the action used in
Section~\ref{sec:iv-four-strands}: the consecutive finite-strand
generators use exactly the same braid formula. Both \(\alpha_5\)
and \(\alpha=\operatorname{Inn}(h^{-1}Q)\Phi_5\) fix \(\tau\).
Their inner discrepancy
\(e_5(h^{-1}Q)^{-1}\) is pure and centralizes \(\tau\), and hence
belongs to \(J\) by Lemma~\ref{lem:iv-involution-centralizer}.
Their restrictions therefore have the same outer class in
\(\operatorname{Out}(J)\).

Now \(\alpha_{10}\) preserves \(\widehat H\). Combining its two
forgetting equalities with \eqref{eq:iv-two-maps} shows that
\(\theta\alpha_5\theta^{-1}\) and \(\alpha_4|_{\mathcal F}\)
agree on the entire image \(L_2\). Equality on this particular open
normal subgroup implies equality on \(\mathcal F\). Indeed, if an
automorphism \(\delta\) fixes \(L_2\) pointwise, then for every
\(g\in\mathcal F\), comparison on \(gL_2g^{-1}=L_2\) shows that
\(g^{-1}\delta(g)\) centralizes \(L_2\). This centralizer is
trivial: \(L_2\) contains \(X^2\) and \(Y\), whose centralizers
are respectively the two procyclic free factors
\(\widehat{\langle X\rangle}\) and
\(\widehat{\langle Y\rangle}\), with trivial intersection, by
\cite[Theorem~B]{C5AHerfortRibes1985}. Hence \(\delta=1\).

It follows that
\(\theta\alpha_5\theta^{-1}=\alpha_4|_{\mathcal F}\).
The latter differs by a pure inner automorphism from the standard
GT action in the exact basis \(X,Y\), as identified in
Lemma~\ref{lem:iv-two-maps}. Replacing \(\alpha_5|_J\) by
\(\alpha|_J\) changes only an inner automorphism of \(J\).
Finally both \(j\) and \(\theta\) identify the same ordered basis
\(a,b^2\). Transport to \(K\) therefore gives the stated outer
equality for the original pair \((\lambda,f)\).
\end{proof}

\section{Removal of the inner ambiguity and the central lift}
\label{sec:iv-exact-conclusion}

The coefficient calculation has already placed the constructed
conjugator in the closed commutator subgroup of the correct free group.
That normalization makes the outer comparison an exact word equality.
Exponent sum then determines the unique possible power of the braid
center.

\begin{proof}[Proof of Theorem~\ref{thm:iv-full}]
\proofanchor{thm:iv-full:proof}
Work first in \(K\), with basis \(A=v,B=u^4\). Proposition
\ref{prop:iv-coefficient} gives
\[
 D(A)=A^\lambda,\qquad D(B)=R_F^{-1}B^\lambda R_F,
 \qquad R_F=B^{2\rho}q^{-1}A^{4\rho}\in\overline{[K,K]}.
\]
Put \(p=f(A,B)\), also in \(\overline{[K,K]}\).
Proposition~\ref{prop:iv-standard-outer-action} gives
\(F_K=\operatorname{Inn}(c_0)D\) for some \(c_0\in K\).
Comparing the images of \(A\), and using that \(\lambda\) is a
unit, the free-factor centralizer theorem gives \(c_0=A^d\).
Comparison on \(B\) yields
\[
 p^{-1}B^\lambda p
    =(R_FA^{-d})^{-1}B^\lambda(R_FA^{-d}).
\]
Thus \((R_FA^{-d})p^{-1}=B^e\) for some
\(e\in\widehat{\mathbb Z}\), or
\(p=B^{-e}R_FA^{-d}\). Abelianizing in the specified free basis,
with \([p]=[R_F]=0\), gives \(d=e=0\). Therefore
\[
 f(v,u^4)=u^{8\rho}f(u^2,v^2)^{-1}v^{4\rho}
                 \quad\text{in }\widehat{\overline B}.
\]
Apply the braid automorphism exchanging \(u,v\), while keeping the
scalar \(\rho\) fixed, and use duality. This gives
\begin{equation}\label{eq:iv-centerless-result}
 f(u,v^4)=v^{8\rho}f(u^2,v^2)u^{4\rho}
                 \quad\text{in }\widehat{\overline B}.
\end{equation}

The kernel of \(\widehat B_3\to\widehat{\overline B}\) is the
closed normal subgroup generated by \(c=(uv)^3\), by the universal
property of completion of a quotient. Since \(c\) is central, it is
\(\overline{\langle c\rangle}\). This is an actual copy of
\(\widehat{\mathbb Z}\): exponent sum
\[
 \ell:\widehat B_3\longrightarrow\widehat{\mathbb Z},
 \qquad \ell(u)=\ell(v)=1
\]
sends \(c^k\) to \(6k\), and multiplication by \(6\) is injective
on \(\prod_p\mathbb Z_p\).

The two words
\[
 f(u,v^4),\qquad
 v^{8\rho}f(u^2,v^2)u^{4\rho}c^{-2\rho}
\]
have equal images by \eqref{eq:iv-centerless-result}. Their exponent
sums are both zero, since the right side contributes
\(8\rho+4\rho-12\rho=0\). Their quotient is thus a central power
\(c^k\) with \(6k=0\), so it is the identity. Finally
\(c^{-2\rho}=(uv)^{-6\rho}\). This is exactly
\eqref{eq:iv-full-relation} in the full profinite braid group.
\end{proof}

\begin{proof}[Additional proof of Theorem~\ref{thm:iv-full}]
\proofanchor{thm:iv-full:proof-cusps}
This proof follows the direct colored-cusp method in the AI-authored source
\cite[Section~``Relation~(IV)'', Proposition~8]{C5AH17RelationIV2026}. The positive ordered braid
markings, full completion maps and simultaneous correction are made explicit
below.

The second proof compares two four-point forgetting maps on the same
Klein-four centralizer. Their common parameter is a punctured sphere.
After filling one puncture as a cone point of order two, a base-point-fixing
involution exchanges its two positive cusp generators. Compatibility with the
standard action then proves the outer equality of
Theorem~\ref{thm:h17-IV-outer-equivalence}, and hence the exact relation IV.

The proof first fixes the positive braid marking of the colored four-point
orbifold, then identifies the actual completed centralizer and both forgetting
maps. The final comparison uses one conjugator whose only possible nontrivial
permutation is on the discarded exceptional pair.

\paragraph{The colored orbifold and its positive generators}

Let \(\overline B=B_3/\langle c\rangle\), where
\(c=(uv)^3\) and \(u,v\) are the positive consecutive half twists.
Use the effective moduli orbifold \(\mathcal R\) of two distinguished
unordered pairs of points on an oriented sphere. A representative is
\[
 \{0,\infty\},\qquad \{s,s^{-1}\},
 \qquad w=s^2+s^{-2}.
\]
To verify the coordinate, first normalize the first pair to
\(\{0,\infty\}\). The ratio of the two remaining coordinates,
modulo inversion, classifies the configuration. Rescaling them to have product
one gives the displayed pair; their ratio is \(s^2\), and its inversion
quotient is \(w\). Thus the effective orbifold has cusps at
\(w=\infty\) and \(w=2\), and a cone point of order two at
\(w=-2\). The cone point comes from the fixed point \(-1\) of
\(\lambda\mapsto\lambda^{-1}\), where \(\lambda=s^2\).
The other fixed point, \(\lambda=1\), is removed because its pair collides.

Set \(s_0=1+\sqrt2\), so \(w_0=6\). At this base point apply
\(\xi\mapsto-\xi/s_0\). The three finite punctures become
\[
 -1<-s_0^{-2}<0.
\]
The first two belong to the second pair; the third and infinity belong to the
first pair. The positive half twists on the first and second consecutive
intervals are the specified generators \(u\) and \(v\).

Choose a positive based meridian \(d\) about \(w=2\), with stem along
the real interval from \(6\) towards \(2\). Along that interval the
points \(-s\) and \(-s^{-1}\) approach one another at \(-1\), to the
left of \(0\). Since
\[
 w-2=(s-s^{-1})^2,
\]
a counterclockwise circuit about \(2\) rotates their difference through
one positive half turn. The return interchanges the two points. This loop is
exactly the positive half twist \(u\) on their connecting interval.
The constant positive rescaling used at the base point preserves this marking.

Choose a positive based meridian \(z\) about \(w=\infty\), with stem
along the real interval from \(6\) towards infinity. Near infinity the
branch \(\lambda=s^2\) satisfying \(\lambda\sim w\) is single valued.
Use the projective normalization \(\xi\mapsto-\xi/s\). The finite
punctures are then \(-1,-\lambda^{-1},0\). Only the second and third
collide. A positive circuit about infinity means a counterclockwise circuit
in the coordinate \(1/w\); since \(\lambda^{-1}\sim1/w\), it makes
one positive full twist of these two points. The resulting marked element is
exactly \(v^2\). Both identifications concern the same base configuration
\((-1,-s_0^{-2},0,\infty)\). Projective normalizations are part of the
moduli description; any disk-boundary rotation disappears in \(\overline B\).
Thus
\[
 d=u,\qquad z=v^2.
\]

The group of four-punctured-sphere mapping classes preserving each pair maps
to \(\overline B\) by the usual quotient by the normal Klein-four group.
Its kernel is the order-two class that flips both pairs. Its image is the
index-three subgroup fixing the third finite puncture in the permutation
quotient \(S_3\). Equivalently, it is
\[
 R_0=\langle d,z\mid(zd)^2=1\rangle
      =\langle u,v^2\rangle\le\overline B.
\]
One can see the index directly from the action on the three finite punctures.
The positive half twist \(u\) and the full twist \(v^2\) generate their
stabilizer: the pure subgroup is generated by \(u^2,v^2\) and the full
twist, and \((uv^2)^2=(uv)^3\). The same braid identity supplies the
displayed relation after quotienting by the full twist. Alternatively the
orbifold peripheral presentation gives it: the third peripheral is the inverse
of the product of the two cusp meridians, and has order two. This also proves
that there is no further relation. Finite-index topology identifies
\(R=\widehat{R_0}\) with its actual open subgroup of
\(\widehat{\overline B}\).

For the exact cusp exchange put
\[
 T(w)=\frac{2(w+6)}{w-2},\qquad q(w)=\frac{w-6}{w+2}.
\]
Then \(T(6)=6\), \(T(-2)=-2\), and
\[
 q(T(w))=-q(w).
\]
In the \(q\)-plane the base point is \(0\), the cusp \(2\) is
\(-1\), and the cusp \(\infty\) is \(1\). Choose the meridian about
\(1\) with real stem and positive small circle, and define the meridian
about \(-1\) by rotation through \(\pi\). These are precisely the
positive real-stem markings just used. The rotation preserves orientation and
exchanges them as based paths. Consequently
\[
 T_*(d)=z,\qquad T_*(z)=d.
\]
Write \(S=T_*\) on \(R_0\) and on its completion. This proves an exact
based equality; no unrelated changes of marking are absorbed into it.

\paragraph{The ten-point centralizer and its full topology}

Let \(V=\{1,a,b,ab\}\) act on the covering sphere by
\(a(s)=-s\) and \(b(s)=s^{-1}\). Its exceptional pairs are
\[
 E_0=\{0,\infty\},\quad E_1=\{1,-1\},\quad E_i=\{i,-i\}.
\]
The ordinary orbit is \(O_s=\{s,-s,s^{-1},-s^{-1}\}\), whose points
are labeled \(D_h=h(s)\). Puncture at all ten points for \(s=s_0\),
and let \(M=\Gamma_{10}\), \(P=P\Gamma_{10}\), and
\(N=C_M(V)\).

The actual cover after puncturing is unramified. Its quotient is the sphere
punctured at \(\infty,2,-2,6\). The first three peripheral monodromies
are the three different nonidentity elements of \(V\), and the last is
trivial. The relative mapping-class theorem for this unramified hyperbolic
cover identifies the normalizer with liftable quotient classes modulo deck
transformations, including the compatibility of isotopies
\cite[Theorem~10 and Corollary~12, pp.~508--509]{IVMH1975}.
A centralizing class fixes the monodromy map. It therefore fixes the four
quotient punctures separately. Conversely every pure quotient class fixes
this abelian monodromy and lifts with trivial action on the deck group.
It follows that
\[
 1\longrightarrow V\longrightarrow N\longrightarrow P\Gamma_4
   \longrightarrow1,
 \qquad
 N/V\cong\pi_1(W,6),\quad
 W=\mathbb P^1_w\setminus\{\infty,2,-2\}.
\]
The last identification is point pushing of the ordinary quotient puncture.
This argument uses the unramified four-punctured quotient; none of its three
branch-origin punctures is treated as an interior cone point.

For completeness the completion here is the full completion. The pure
centralizer \(N\cap P\) is the group
\(\pi_1(Z,s_0)\), where
\(Z=\mathbb P^1\setminus\{0,\infty,\pm1,\pm i\}\).
It embeds with full topology by the seven-point forgetting map, which retains
one ordinary point and all six exceptional points: its image is the free
point-pushing kernel of the corresponding configuration fibration.
Lemma~\ref{lem:iv-topology} identifies the completion of that split free
kernel. This is the proof of Lemma~\ref{lem:iv-pure-symmetry-locus}; choosing
\(s_0^{-1}\) as the retained ordinary point if desired gives its stated
real-interval convention and the same pure centralizer.
The ambient permutation quotient detects the cosets of \(N\cap P\)
in \(N\). The last assertion of Lemma~\ref{lem:iv-topology} therefore
embeds \(\widehat N\) in \(\widehat M\). The finite-subgroup
centralizer theorem, with the hypotheses already verified in
Lemma~\ref{lem:iv-finite-subgroups}, gives
\[
 C_{\widehat M}(V)=\overline N=\widehat N.
\]
Since \(V\) is finite, its image is closed, and right exactness of full
completion yields
\[
 \widehat N/V\cong\widehat{N/V}\cong\widehat{\pi_1(W,6)}.
\]
These are actual embedded completions and quotients, not merely abstract
isomorphisms with unspecified images.

\paragraph{The two based forgetting maps}

Let \(M_b\le M\) stabilize each of the sets
\(E_0\) and \(\{D_1,D_b\}\), and put \(N_b=N\cap M_b\).
The ordinary permutation of any element of \(N\) is a regular translation
by an element of \(V\). The condition defining \(N_b\) restricts that
translation to \(\langle b\rangle\). Since deck transformations realize
all four translations,
\[
 [N:N_b]=2,\qquad N=VN_b,\qquad V\cap N_b=\langle b\rangle.
\]
The ordered retained tuple for \(q_b\) is
\[
 (D_1,D_b,0,\infty).
\]
At the reference configuration it has values
\((s_0,s_0^{-1},0,\infty)\). Its normalization is therefore
\[
 (s_0,s_0^{-1},0,\infty)
 \mathrel{\mathop{\longmapsto}^{\xi\mapsto-\xi/s_0}}
 (-1,-s_0^{-2},0,\infty).
\]
Forgetting the six other points retains
\(\{0,\infty\},\{s,s^{-1}\}\). The deck transformation \(b\)
flips both retained pairs and is killed by the effective four-point quotient.
As \(V\) is central in \(N\), the induced map on
\(N_b/\langle b\rangle\cong N/V\) is a homomorphism
\[
 q_b:N/V\longrightarrow R_0.
\]
Under the based parameter identification above, it is precisely the inclusion
of \(W\) into \(\mathcal R\): it fills the puncture at \(-2\) with
an order-two cone point. Thus it is the quotient imposing the square of that
peripheral as a relation, and is surjective.

Similarly let \(M_a\) stabilize \(E_1\) and \(\{D_1,D_a\}\).
Then \(N_a=N\cap M_a\) has index two, \(N=VN_a\), and
\(V\cap N_a=\langle a\rangle\). Forgetting retains
\(\{1,-1\},\{s,-s\}\). Apply the projective coordinate change
\[
 L(\xi)=\frac{\xi-1}{\xi+1},\qquad r=\frac{s-1}{s+1}.
\]
The ordered retained tuple for \(q_a\) is
\[
 (D_a,D_1,1,-1).
\]
Its reference values are \((-s_0,s_0,1,-1)\). Since
\[
 L(-s_0)=s_0,\qquad L(s_0)=s_0^{-1},\qquad
 L(1)=0,\qquad L(-1)=\infty,
\]
its ordered normalization is
\[
 (-s_0,s_0,1,-1)
 \mathrel{\mathop{\longmapsto}^{\xi\mapsto-L(\xi)/s_0}}
 (-1,-s_0^{-2},0,\infty).
\]
Thus the two forgetting maps use exactly the same ordered base marking.
The map \(L\) carries the second quartet to
\(\{0,\infty\},\{r,r^{-1}\}\), and
\[
 r^2+r^{-2}
 =\frac{(s-1)^4+(s+1)^4}{(s^2-1)^2}
 =\frac{2(w+6)}{w-2}=T(w).
\]
At \(s=s_0\) one has \(r=s_0^{-1}\), so the transformed unordered
quartet is exactly the base quartet used for \(q_b\), with the same two
colors. Thus this normalization supplies the common base identification
itself, without an additional base-point path. The ambiguity flipping both
pairs is precisely the class killed in \(R_0\). Therefore the second map
satisfies the exact based identity
\[
 q_a=T_*q_b=S q_b.
\]
Its meridians are in the same positive braid marking fixed in the first
subsection.

Finite-index topology identifies \(\widehat{N_b}\) and
\(\widehat{N_a}\) with their intersections with the corresponding open
stabilizers in \(\widehat M\). The maps extend to continuous surjections
\[
 q_b,q_a:\widehat N/V\longrightarrow R,
 \qquad q_a=S q_b.
\]
Surjectivity follows either from the explicit peripheral quotient or from
density of the discrete surjective image and compactness. No separability
hypothesis for an unspecified subgroup has been substituted here.

\paragraph{Compatibility with the standard action and the exact relation}

Fix \(F=(\lambda,f)\in\widehat{\mathrm{GT}}\). Let \(\Phi_n\)
be its standard action on the full completed sphere mapping-class group,
with the positive braid convention of \eqref{eq:iv-braid-action}.
On the effective four-point quotient, the projection sends the three
consecutive sphere half twists to \((u,v,u)\). It intertwines
\(\Phi_4\) with the standard modular action: for the third generator,
its conjugating word projects to
\(f(vu^2v,u^2)=f(u^{-2},u^2)=1\), since the two arguments lie in one
procyclic subgroup and \(f\) belongs to the commutator subgroup.
Here \(vu^2vu^2=(vu)^3=1\) in \(\overline B\).
The first two generators give the usual formulas directly. Restriction to
\(R\) consequently gives
\[
 \Phi_R(d)=d^\lambda,\qquad
 \Phi_R(z)=f(z,d^2)z^\lambda f(z,d^2)^{-1}.
\]
This is the restriction called \(\alpha\) in
Theorem~\ref{thm:h17-IV-outer-equivalence}, by the duality identity for
\(f\), and \(S\) is its \(\kappa\).

Lemma~\ref{lem:iv-label-normalization} supplies
\(g\in\widehat M\) such that
\(\alpha_M=\operatorname{Inn}(g)\Phi_{10}\) fixes \(V\) pointwise.
Its permutation fixes every label in \(O_{s_0}\cup E_0\cup E_1\);
its only possible nontrivial permutation flips \(E_i\). If \(\theta\)
is a half twist in a disk containing only the two points of \(E_i\), then
\(g\in\widehat P\cup\widehat P\theta\). In particular \(g\)
belongs to both completed stabilizers \(\widehat{M_a}\) and
\(\widehat{M_b}\), and both of its forgetting images are pure. The
possible flip has support entirely among discarded points for both maps.

The automorphism \(\alpha_M\) preserves \(\widehat N\), fixes its
central subgroup \(V\), and hence induces \(\alpha_N\) on
\(\widehat N/V\). It also preserves both intersections with the open
forgetting stabilizers. Apply Lemma~\ref{lem:iv-forgetting} to each retained
ordered quartet in the marking already fixed. Its comparison conjugator is
pure. Multiplying it by the corresponding pure forgetting image of \(g\)
and projecting to the effective colored quotient yields elements
\(k_b,k_a\in R\) such that
\[
 q_b\alpha_N=\operatorname{Inn}(k_b)\Phi_R q_b,
 \qquad
 q_a\alpha_N=\operatorname{Inn}(k_a)\Phi_R q_a.
\]
The passage from the finite-index subgroups to \(\widehat N/V\) is
legitimate because they surject onto that quotient and their respective deck
kernels are killed. The conjugators lie in \(R\), rather than merely the
full modular group, because all comparison conjugators are pure and the
retained pair colors are preserved.

Substitute \(q_a=S q_b\). The two equalities give
\[
 S\operatorname{Inn}(k_b)\Phi_R q_b
   =\operatorname{Inn}(k_a)\Phi_R S q_b.
\]
Surjectivity of \(q_b\) permits cancellation on the right, and therefore
\[
 S\Phi_R S
   =\operatorname{Inn}\bigl(S(k_b)^{-1}k_a\bigr)\Phi_R.
\]
Thus \([S\Phi_R S]=[\Phi_R]\) in \(\operatorname{Out}(R)\).
The already proved algebraic equivalence, using only the frame normalization,
now gives in the actual full completion of the three-strand braid group
\[
 f(u,v^4)=v^{8\rho}f(u^2,v^2)u^{4\rho}c^{-2\rho},
 \qquad \rho=\rho_2^{\mathrm{fr}}(F).
\]
This proves the same original relation IV by the direct colored-cusp method.
It does not use the subsequent coefficient corollary or the earlier four-strand
conclusion of the full theorem.
\end{proof}

\begin{corollary}[The modular identity at zero Schreier coordinate]
For\label{cor:iv-zero-coordinate-modular}
\(F=(\lambda,f)\in\widehat{\mathrm{GT}}\) with
\(\rho_2(F)=\ell_2(f)=0\), one has
\[
 f(X,Y^2)f(Y,X^2)=1
 \quad\text{in }\mathcal H
 =\widehat F(X,Y)/
   \overline{\langle\!\langle(XY)^2\rangle\!\rangle}.
\]
No condition \(\lambda=1\) is needed. In particular, the identity
holds for every element of \(N_{\mathrm{ar}}\).
\end{corollary}
\sourcecredit{The component results used here are Theorem~\ref{thm:h17-IV-outer-equivalence}, Theorem~\ref{thm:iv-full}, Corollary~\ref{cor:h17-schreier-frame-under-IV}, with their source credits.}

\begin{proof}
\proofanchor{cor:iv-zero-coordinate-modular:proof}
The subgroup \(H=\langle u,v^2\rangle\) of \(\overline B\)
has presentation \(\langle u,y\mid(uy)^2=1\rangle\), where
\(y=v^2\), and index three, as proved in
Theorem~\ref{thm:h17-IV-outer-equivalence}. Its finite-index topology
and the universal property of a profinite presentation identify
\(\mathcal H\) with the actual open subgroup \(\widehat H\) of
\(\widehat{\overline B}\), by \(X\mapsto u\), \(Y\mapsto v^2\).
Theorem~\ref{thm:iv-full} and
Corollary~\ref{cor:h17-schreier-frame-under-IV} give
\(\rho_2^{\mathrm{fr}}(F)=\ell_2(f)=0\), so the projected relation IV is
\[
 f(u,v^4)=f(u^2,v^2).
\]
Injectivity of the displayed subgroup embedding gives
\(f(X,Y^2)=f(X^2,Y)\) in \(\mathcal H\). The defining duality
\(f(X^2,Y)f(Y,X^2)=1\) then proves the assertion. The argument
uses no hypothesis on \(\lambda\) beyond membership in
\(\widehat{\mathrm{GT}}\).
\end{proof}

For an arbitrary frame coordinate \(\rho=\rho_2^{\mathrm{fr}}(F)\),
the same embedding gives instead
\[
 f(X,Y^2)=Y^{4\rho}f(X^2,Y)X^{4\rho}.
\]
Thus the zero-product identity is asserted on the zero-coordinate
subgroup; it is not asserted for general nonzero coordinate.

\subsection{Weights in profinite multitwist centralizers}
\label{sec:iv-multitwist-weight-scope}

A symmetry of a multicurve may permute its components.  Centralizing
a product of twists requires that the symmetry preserve the exponent
attached to each component.  This condition is automatic for equal
exponents, but it must be retained for an arbitrary positive multi-index.

In this subsection, let
$\mathcal G=\check\Gamma_{g,n}$ be the procongruence completion of the
orientation-preserving mapping class group of $S_{g,n}$, with its marked
punctures fixed, and assume $2g-2+n>0$.
For a nonempty profinite multicurve
$\sigma=\{\gamma_1,\ldots,\gamma_s\}$, let $\tau_{\gamma_i}$ be its
normalized profinite Dehn twists and put
\[
 \mathcal A_\sigma=
 \overline{\langle\tau_{\gamma_1},\ldots,\tau_{\gamma_s}\rangle}.
\]
A profinite multicurve is a finite simplex of the profinite curve
complex; its components are unoriented.  Write $\mathcal S_\sigma$
for its setwise stabilizer and $\mathcal S_\sigma^{\mathrm{pt}}$ for
the subgroup fixing each component individually.  For a weight function
$h:\sigma\longrightarrow\widehat{\mathbb Z}$, define
\[
 \mathcal S_{\sigma,h}=
 \{f\in\mathcal S_\sigma:
                  h_{f\gamma}=h_\gamma\text{ for every }\gamma\in\sigma\}.
\]
The notation $C_{\mathcal G}(x_1,\ldots,x_s)$ means the simultaneous
centralizer of the indicated elements, and a bar on a generated subgroup
means topological closure.

\begin{proposition}[Weights and multitwist centralizers]
\label{prop:iv-weighted-multitwist-centralizer}
Suppose $h_i=m n_i$, where
$m\in\widehat{\mathbb Z}^{\times}$ and $n_i\in\mathbb Z_{>0}$, and set
$t_h=\prod_{i=1}^{s}\tau_{\gamma_i}^{h_i}$.
Then
\begin{equation}
 C_{\mathcal G}(t_h)
 =N_{\mathcal G}(\overline{\langle t_h\rangle})
 =\mathcal S_{\sigma,h}.
\label{eq:iv-weighted-centralizer}
\end{equation}
By contrast, the simultaneous centralizer and the full twist-subgroup
normalizer are
\begin{equation}
 \begin{aligned}
 C_{\mathcal G}(\tau_{\gamma_1}^{h_1},\ldots,
                   \tau_{\gamma_s}^{h_s})
   &=C_{\mathcal G}(\mathcal A_\sigma)
     =\mathcal S_\sigma^{\mathrm{pt}},\\
 N_{\mathcal G}(\mathcal A_\sigma)&=\mathcal S_\sigma.
 \end{aligned}
\label{eq:iv-tuple-and-full-twist-groups}
\end{equation}
For arbitrary nonzero $a_i\in\widehat{\mathbb Z}$, define
$\mathcal H_{\sigma,a}=
\overline{\langle\tau_{\gamma_i}^{a_i}:1\leq i\leq s\rangle}$.
Its normalizer is
\begin{equation}
 N_{\mathcal G}(\mathcal H_{\sigma,a})
 =\{f\in\mathcal S_\sigma:
       a_{f\gamma}\widehat{\mathbb Z}
         =a_\gamma\widehat{\mathbb Z}
          \text{ for every }\gamma\in\sigma\}.
\label{eq:iv-powered-twist-normalizer}
\end{equation}
The equality $\mathcal S_{\sigma,h}=\mathcal S_\sigma$ holds exactly
when every realizable permutation of the components preserves their
weights.  In particular, it holds when all the $h_i$ are equal.

If $\sigma$ is a classical multicurve, then
$\mathcal S_{\sigma,h}=\overline{\Gamma_{\sigma,h}}$, where
$\Gamma_{\sigma,h}$ is its weight-preserving classical stabilizer.
Choose orientations on its components, and let
$\mathcal S_{\vec\sigma}$ fix every oriented component individually.
If $S_{g,n}\setminus\sigma$ has components
$S_{g_1,n_1},\ldots,S_{g_q,n_q}$, there are exact sequences
\begin{equation}
 \begin{gathered}
 1\longrightarrow\mathcal S_{\vec\sigma}
  \longrightarrow C_{\mathcal G}(t_h)
  \longrightarrow P_{\sigma,h}^{\pm}\longrightarrow1,\\
 1\longrightarrow\bigoplus_{i=1}^{s}
       \widehat{\mathbb Z}\,\tau_{\gamma_i}
  \longrightarrow\mathcal S_{\vec\sigma}
  \longrightarrow\prod_{j=1}^{q}\check\Gamma_{g_j,n_j}
  \longrightarrow1.
 \end{gathered}
\label{eq:iv-weighted-stabilizer-cutting}
\end{equation}
Here $P_{\sigma,h}^{\pm}$ is the actual image of the weighted stabilizer
in the signed permutation group of the oriented components.  Its
underlying permutations preserve the weights; no surjectivity onto
the entire abstract signed permutation group is asserted.
\end{proposition}
\sourcecredit{The sources cited with this argument are \citet[Theorem~6.1, author pp.~23--24]{IVBZMagnus};
\citet[Lemma~6.7, author p.~31]{IVBoggi2014};
\citet[Theorem~4.5 and its immediate closure explanation, author p.~17]{IVBoggi2014}.}

\noindent\textbf{Proof idea.}
Multitwist uniqueness recovers both the support and its attached
weights.  A cyclic normalizer could initially multiply every weight
by a common profinite unit; summing the positive weights forces this
unit to be one.  The remaining assertions separate the pointwise
stabilizer, the weighted stabilizer, and the setwise stabilizer.

\begin{proof}
\proofanchor{prop:iv-weighted-multitwist-centralizer:proof}
We use the multitwist uniqueness theorem
\cite[Theorem~6.1, author pp.~23--24]{IVBZMagnus}:
two equal multitwists whose weights on each side are a common profinite
unit times positive integers have the same support and the same weight
at each component.  Equivariance of twists gives
\[
 f t_h f^{-1}=\prod_i\tau_{f\gamma_i}^{h_i}.
\]
By uniqueness, this equals $t_h$ if and only if $f$ preserves both
$\sigma$ and the weight attached to each component.  Conversely, a
weight-preserving permutation leaves the product unchanged because
twists on a multicurve commute.  This proves
$C_{\mathcal G}(t_h)=\mathcal S_{\sigma,h}$.

If $f$ normalizes $\overline{\langle t_h\rangle}$, it sends its specified
topological generator to another topological generator.  Hence
$f t_h f^{-1}=t_h^u$ for a unit
$u\in\widehat{\mathbb Z}^{\times}$.  Indeed, for any procyclic group,
an automorphism is multiplication by a unit on each nontrivial cyclic
pro-$p$ factor, and these units lift to a unit of
$\prod_p\mathbb Z_p$.  Applying multitwist uniqueness with common
units $m$ and $um$ identifies the weights up to a permutation.
Their sums therefore satisfy
\[
 m\sum_i n_i=um\sum_i n_i.
\]
After canceling $m$, multiplication by the nonzero integer
$\sum_i n_i$ is injective on
$\widehat{\mathbb Z}=\prod_p\mathbb Z_p$.  Thus $u=1$.
This proves \eqref{eq:iv-weighted-centralizer}.

Applying the same uniqueness theorem to one component at a time
shows that an element centralizes every $\tau_{\gamma_i}^{h_i}$
exactly when it fixes every $\gamma_i$.  The same assertion for the
unpowered twists identifies $C_{\mathcal G}(\mathcal A_\sigma)$.
For the normalizer, use recognition of a single twist among a product
of twists on a multicurve
\cite[Lemma~6.7, author p.~31]{IVBoggi2014}.
If $f$ normalizes $\mathcal A_\sigma$, then
$\tau_{f\gamma_i}$ belongs to $\mathcal A_\sigma$ and so is a product
of powers of its specified twist generators: the continuous product
map from $\widehat{\mathbb Z}^{s}$ has closed image, equal to
$\mathcal A_\sigma$.  That lemma, with its
left exponent equal to one, implies $f\gamma_i\in\sigma$.
Thus $f$ stabilizes $\sigma$.  The converse follows by permuting the
generators.  This proves \eqref{eq:iv-tuple-and-full-twist-groups}.

For the individually powered subgroup, suppose that $f$ normalizes
$\mathcal H_{\sigma,a}$.  For each component $\gamma_i$,
\[
 \tau_{f\gamma_i}^{a_i}
   =\prod_j\tau_{\gamma_j}^{a_j b_j}
 \qquad(b_j\in\widehat{\mathbb Z}).
\]
Existence of the exponents follows from compactness of the product map,
just as for the unpowered subgroup.  Lemma~6.7 of the cited source,
now with nonzero left exponent $a_i$, gives
$f\gamma_i=\gamma_k$ and $a_i=a_kb_k$ for some $k$.
Thus $f$ preserves $\sigma$ and
$a_i\widehat{\mathbb Z}\subseteq a_k\widehat{\mathbb Z}$.
Apply the same argument to $f^{-1}$ and $\gamma_k$ to obtain the
reverse inclusion.  Conversely, a component permutation preserving
these ideals carries each cyclic twist factor onto the corresponding
factor, and hence normalizes their closed product.  This proves
\eqref{eq:iv-powered-twist-normalizer} for arbitrary nonzero profinite
exponents, including exponents that are not units.

For a classical multicurve, the setwise procongruence stabilizer is
the closure of the classical stabilizer, and its oriented pointwise
subgroup has the cutting exact sequence
\cite[Theorem~4.5 and its immediate closure explanation, author p.~17]{IVBoggi2014}.
The weight-preserving subgroup is open in the setwise stabilizer,
because it is the inverse image of a subgroup of a finite permutation
group.  A dense subgroup meets an open subgroup densely.  Consequently
$\overline{\Gamma_{\sigma,h}}=\mathcal S_{\sigma,h}$.
The kernel of the signed permutation action fixes every oriented
component, and is contained in every weight-preserving stabilizer.
Restricting the first stabilizer sequence to the actual weighted
image, while retaining the second sequence, gives
\eqref{eq:iv-weighted-stabilizer-cutting}.
\end{proof}

\paragraph{Why the weights cannot be omitted.}
On a closed oriented genus-two surface, take disjoint nonseparating
curves $a_1,a_2$, one on each of two identical handles.  An
orientation-preserving handle interchange $r$ swaps them.  Put
$A=\tau_{a_1}$ and $B=\tau_{a_2}$.  Then
\[
 rAr^{-1}=B,\qquad rBr^{-1}=A,\qquad
 r(AB^2)r^{-1}=A^2B.
\]
Thus $r$ stabilizes the multicurve and normalizes its full twist
subgroup, but need not centralize the weighted product.

The failure is detected by an explicit congruence quotient.
In a compatible symplectic basis of first homology, write
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 A_H=\operatorname{diag}(U,I_2),\quad
 B_H=\operatorname{diag}(I_2,U),\quad
 P=\begin{pmatrix}0&I_2\\I_2&0\end{pmatrix}.
\]
The matrix $P$ is the handle interchange.  The matrices of $AB^2$
and $A^2B$ are respectively
$\operatorname{diag}(U,U^2)$ and $\operatorname{diag}(U^2,U)$.
They are distinct modulo five.  Moreover, the cyclic subgroup generated
by the first has twist coordinates $(k,2k)$, whereas the conjugate has
coordinates $(2,1)$.  Equality would require $k=2$ and $2k=1$ modulo
five, which is impossible.  Hence $r$ does not even normalize the
closed cyclic subgroup generated by $AB^2$.
Reversing the global twist convention inverts both transvections and
leaves the contradiction unchanged.

For the equal product $AB$, the same interchange centralizes:
$r(AB)r^{-1}=BA=AB$.  Proposition~\ref{prop:iv-weighted-multitwist-centralizer}
gives the general equal-exponent conclusion.  In particular, an
application with the pair $(1,1)$ may use the ordinary multicurve
stabilizer without an additional weight restriction.

\space

\space
\backmatter
\bibliographystyle{seriesnat}
\begingroup
\microtypesetup{protrusion=false}
\bibliography{TOME_references}

@misc{C5ARibesSchreier2012,
  author = {Ribes, Luis},
  title = {{Introduction to Profinite Groups: Lecture 2}},
  year = {2012},
  howpublished = {Winter School on Galois Theory, Luxembourg, 15--24 February},
  url = {https://math.uni.lu/wiese/galois/Ribes-2.pdf},
  note = {Section 2.6, Theorem 2.6.1, p. 10: the explicit Schreier basis for an open subgroup of a free profinite group}
}

@article{C5ARibesSteinberg2010,
  author = {Ribes, Luis and Steinberg, Benjamin},
  title = {{A Wreath Product Approach to Classical Subgroup Theorems}},
  journal = {L'Enseignement Math{\'e}matique},
  volume = {56},
  pages = {49--72},
  year = {2010},
  url = {https://ems.press/content/serial-article-files/44207?nt=1},
  note = {Sections 3.2--3.3, Theorems 3.2.1 and 3.3.1, pp. 57--59: the Schreier argument and its profinite passage}
}

@article{NS2000,
  author = {Nakamura, H. and Schneps, L.},
  title = {{On a Subgroup of the {Grothendieck--Teichm\"uller} Group Acting on the Tower of Profinite {Teichm\"uller} Modular Groups}},
  journal = {Inventiones Mathematicae},
  volume = {141},
  pages = {503--560},
  year = {2000},
  url = {https://webusers.imj-prg.fr/~leila.schneps/newGT.pdf},
  note = {Author version 3.14: Section 1, pp. 1--2, relations (I)--(III), for the group convention; Section 2, pp. 6--11, especially (2.1), (2.4), Lemma 2.3 and Proposition 2.4, for the tangential arithmetic action, positive-root cocycle and normalization; Section 5, Definition 5.1, Lemma 5.1, Corollary 5.2 and Proposition 5.3, author pp. 17--18, for the distinct frame extension and its stated subgroup comparison}
}

@incollection{C5ALochakSchneps1994,
  author = {Lochak, P. and Schneps, L.},
  title = {{The {Grothendieck--Teichm\"uller} Group and Automorphisms of Braid Groups}},
  editor = {Schneps, L.},
  booktitle = {The Grothendieck Theory of Dessins d'Enfants},
  series = {London Mathematical Society Lecture Note Series},
  volume = {200},
  pages = {323--358},
  publisher = {Cambridge University Press},
  year = {1994},
  doi = {10.1017/CBO9780511569302.015},
  note = {Section 3, Lemma 5 and the profinite corollary after Proposition 4, pp. 334--338; author-PDF pp. 12--16}
}

@misc{MilneCFT,
  author = {Milne, J. S.},
  title = {{Class Field Theory}},
  year = {2020},
  version = {4.03},
  date = {2020-08-06},
  url = {https://www.jmilne.org/math/CourseNotes/CFT.pdf},
  note = {Version 4.03, 6 August 2020. Theorem I.4.16, pp. 49--50, for Kronecker--Weber; Chapter II, 1.9, p. 61; Proposition 1.17, pp. 64--65; Propositions 1.38--1.39, pp. 73--74; Proposition 4.2 and continuous cochains, pp. 87--88. Also Chapter~II, Proposition~1.30 and Corollary~1.31, p.~70; Remark 1.35(a)--(b), p 72; Proposition 4.2 and footnote 6, p 87; Chapter V, Proposition 3.18, p 162. Also I.1.1, p.~20; I1.8–1.11 pp.~22–24; V1.7 pp.~150–151; V3.5–3.6 and Remark~3.8 p.~158; V Proposition~5.2 and Theorems~5.3/5.5, Remark~5.7(a), pp.~178–179.}
}

@misc{C5AMilneFT2022,
  author = {Milne, James S.},
  title = {{Fields and Galois Theory}},
  year = {2022},
  version = {5.10},
  date = {2022-09},
  url = {https://www.jmilne.org/math/CourseNotes/FT.pdf},
  note = {Version 5.10, September 2022. Proposition 1.16, pp. 12--13; Theorems 3.10 and 3.17, pp. 37--40; Proposition 5.8, Lemma 5.9 and Theorem 5.10, pp. 64--66; Propositions 7.4 and 7.7--7.8, pp. 95--97; Proposition 7.12 and Theorem 7.13, pp. 97--98}
}

@misc{C5AArithmeticQuotient2026,
  author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode} and {Claude Opus~5.5 (Anthropic) at effort max}},
  title = {{The Arithmetic Quotient of the Profinite {Grothendieck--Teichm\"uller} Group: On Lochak and Schneps's Question, after Ihara}},
  year = {2026}, month = dec,
  howpublished = {Hexagon preprint 2612.02947v1},
  url = {https://hexagonmath.org/pdf/2612.02947v1},
  note = {Version 1, 16 December 2026}
}

@article{C5AFurusho2003,
  author = {Furusho, Hidekazu},
  title = {{Geometric and Arithmetic Subgroups of the Grothendieck--Teichm{\"u}ller Group}},
  journal = {Mathematical Research Letters},
  volume = {10},
  pages = {97--108},
  year = {2003},
  url = {https://www.math.nagoya-u.ac.jp/~furusho/paper/GTA-mrl.pdf},
  note = {The coordinate and sign comparison is in Section 2.2, p. 100; conventions are on pp. 98 and 101}
}

@article{C5ALazard1954,
  author = {Lazard, Michel},
  title = {{Sur les groupes nilpotents et les anneaux de {Lie}}},
  journal = {Annales scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
  series = {3},
  volume = {71},
  number = {2},
  pages = {101--190},
  year = {1954},
  doi = {10.24033/asens.1021},
  url = {https://www.numdam.org/article/ASENS_1954_3_71_2_101_0.pdf},
  note = {Chapter I: the commutator convention on p. 105, identities (1.1)--(1.2) on p. 107, and Theorem (2.1) on pp. 109--110}
}

@article{C5AArtin1947,
  author = {Artin, Emil},
  title = {{Theory of Braids}},
  journal = {Annals of Mathematics},
  series = {2},
  volume = {48},
  number = {1},
  pages = {101--126},
  year = {1947},
  month = jan,
  doi = {10.2307/1969218},
  url = {https://webhomes.maths.ed.ac.uk/~v1ranick/papers/artinbraids.pdf},
  note = {Equation (15), p. 113: the inverse-generator braid substitution; its inverse is equation (14)}
}

@article{C5AMagnus1937,
  author = {Magnus, Wilhelm},
  title = {{{\"U}ber Beziehungen zwischen h{\"o}heren Kommutatoren}},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {177},
  pages = {105--115},
  year = {1937},
  doi = {10.1515/crll.1937.177.105},
  url = {https://gdz.p.sub.uni-goettingen.de/download/pdf/PPN243919689_0177/LOG_0013.pdf},
  note = {The noncommutative power-series method: section 2, equations (8)--(9) and Theorem III, p. 111}
}

@article{C5ADrinfeld1991,
  author = {Drinfel'd, V. G.},
  title = {{On quasitriangular quasi-Hopf algebras and on a group closely connected with {$\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)$}}},
  journal = {Leningrad Mathematical Journal},
  volume = {2},
  number = {4},
  pages = {829--860},
  year = {1991},
  url = {https://www.lamfa.u-picardie.fr/marin/docs/drinfeld.pdf},
  note = {Proposition 6.3, its proof and following remarks, p. 859: the characteristic-zero cubic direction and degree-four vanishing. Ihara's antecedent is credited through this text}
}

@book{C5AMilneADT2006,
  author = {Milne, James S.},
  title = {Arithmetic Duality Theorems},
  edition = {2},
  year = {2006},
  publisher = {BookSurge, LLC},
  url = {https://www.jmilne.org/math/Books/ADTnot.pdf},
  note = {Chapter I, Theorem 2.1, Corollary 2.3 and Theorem 4.10, pp. 26--28 and 56--57}
}

@misc{C5AMilneANT2020,
  author = {Milne, James S.},
  title = {{Algebraic Number Theory}},
  version = {3.08},
  year = {2020},
  date = {2020-07-19},
  url = {https://www.jmilne.org/math/CourseNotes/ANT.pdf},
  note = {Version 3.08, 19 July 2020. Propositions 7.50 and 7.55, Corollaries 7.51--7.52, Example 7.54 and Theorem 7.58, pp. 127--131}
}

@misc{C5AStacksTame2026,
  author = {{The Stacks Project Authors}},
  title = {{Tame Inertia: Lemmas 15.114.5 and 15.114.8}},
  year = {2026},
  url = {https://stacks.math.columbia.edu/tag/09EE},
  note = {Tags 09EE and 0BU5}
}

@misc{C5AEnriquez2007,
  author = {Enriquez, Benjamin},
  title = {{Quasi-reflection algebras and cyclotomic associators}},
  year = {2007},
  howpublished = {arXiv:math/0408035, version 2},
  url = {https://arxiv.org/pdf/math/0408035v2},
  note = {Theorem 8.1, equation (50), and its proof including Lemmas 8.2--8.5, author pp. 30--32},
  month = {17 October}
}

@misc{C6ABoggiSymmetric2026,
  author = {Boggi, Marco},
  title = {A congruence subgroup property for symmetric mapping class groups},
  year = {2026},
  howpublished = {arXiv:2408.12486v3},
  url = {https://arxiv.org/pdf/2408.12486v3},
  note = {Theorem A and Corollary B, p. 1; Section 2.1, equations (2)--(3), pp. 2--3; Lemma 2.3 and proof, pp. 4--5},
  month = {29 November}
}

@misc{C5AIhara1999,
  author = {Ihara, Yasutaka},
  title = {{On beta and gamma functions associated with the Grothendieck--Teichm{\"u}ller group}},
  year = {1999},
  howpublished = {London Mathematical Society Lecture Note Series 256, pp. 144--179},
  url = {https://www.kurims.kyoto-u.ac.jp/~kenkyubu/emeritus/ihara/papers.html},
  note = {Proposition~1.6.1, as reported by Furusho (2003), section~2.3, p.~101}
}

@article{C5AHerfortRibes1985,
 author = {Herfort, Wolfgang and Ribes, Luis},
 title = {{Torsion Elements and Centralizers in Free Products of Profinite Groups}},
 journal = {Journal f{\"u}r die reine und angewandte Mathematik},
 volume = {358}, pages = {155--161}, year = {1985},
 url = {https://www.academia.edu/104225124/Torsion_elements_and_centralizers_in_free_products_of_profinite_groups},
 note = {Theorems A and B; Section 4, Theorem B'}
}

@misc{C5AH17RelationIV2026,
 author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode}},
 editor = {{Claude Fable 5.2 (Anthropic) at effort max}},
 title = {{Relations {(III')} and {(IV)} of {Nakamura} and {Schneps} Hold on the Profinite {Grothendieck--Teichm{\"u}ller} Group, with an Application to the Two Elliptic Points of the Modular Curve}},
 year = {2026}, month = nov,
 howpublished = {Hexagon preprint 2611.00940v2},
 url = {https://hexagonmath.org/pdf/2611.00940v2},
 note = {Version 2, 24 November 2026}
}

@article{C5ALochak2025,
 author = {Lochak, Pierre},
 title = {{Automorphisms of Profinite and Procongruence Curve Complexes and the {Grothendieck--Teichm{\"u}ller} Group}},
 journal = {Algebra i Analiz}, volume = {37}, number = {2},
 pages = {89--155}, year = {2025},
 url = {https://webusers.imj-prg.fr/~pierre.lochak/textes/automorphisms.pdf},
 note = {Author version: relation IV on p. 58 and the redundancy question on p. 62}
}

@article{IVHS2000,
 author = {Harbater, David and Schneps, Leila},
 year = {2000},
 title = {Fundamental groups of moduli and the {Grothendieck--Teichm{\"u}ller} group},
 journal = {Transactions of the American Mathematical Society},
 volume = {352},
 number = {7},
 pages = {3117--3148},
 url = {https://webusers.imj-prg.fr/~leila.schneps/HS.pdf},
 note = {Locators refer to the author version.}
}

@article{IVMH1975,
 author = {Maclachlan, C. and Harvey, W. J.},
 year = {1975},
 title = {On mapping-class groups and {Teichm{\"u}ller} spaces},
 journal = {Proceedings of the London Mathematical Society},
 volume = {s3-30},
 number = {4},
 pages = {496--512},
 doi = {10.1112/plms/s3-30.4.496}
}

@misc{IVBZFinite2024,
 author = {Boggi, Marco and Zalesskii, Pavel},
 year = {2024},
 title = {Finite subgroups of the profinite completion of good groups},
 eprint = {2406.08639},
 archivePrefix = {arXiv},
 url = {https://arxiv.org/abs/2406.08639},
 note = {Version 2, October 28, 2024}
}

@misc{IVBZMagnus,
 author = {Boggi, Marco and Zalesskii, Pavel},
 year = {2017},
 title = {A restricted {Magnus} property for profinite surface groups},
 eprint = {1408.5419},
 archivePrefix = {arXiv},
 url = {https://arxiv.org/abs/1408.5419}
}

@article{IVBoggi2014,
 author = {Boggi, Marco},
 year = {2014},
 title = {On the procongruence completion of the {Teichm{\"u}ller} modular group},
 journal = {Transactions of the American Mathematical Society},
 volume = {366},
 number = {10},
 pages = {5185--5221},
 url = {https://arxiv.org/abs/0910.4305}
}

@article{IVBekka2024,
  author = {Bekka, Bachir},
  title = {On {Bohr} compactifications and profinite completions of group extensions},
  journal = {Mathematical Proceedings of the Cambridge Philosophical Society},
  year = {2024},
  volume = {176},
  number = {2},
  pages = {373--393},
  doi = {10.1017/S0305004123000555},
  url = {https://doi.org/10.1017/S0305004123000555},
  note = {Theorem B and Corollaries C and E(ii), pp. 375--376; proofs of the corollaries in Sections 4.1 and 4.3, pp. 385--386. Published version.}
}

@misc{IVWilkes2021,
  author = {Wilkes, Gareth},
  title = {{Profinite Groups and Group Cohomology: {Part III}, {Lent Term 2021}}},
  year = {2021},
  howpublished = {University of Cambridge lecture notes},
  url = {https://www.dpmms.cam.ac.uk/~grw46/LectureNotes2021.pdf},
  note = {Lemma 1.2.18, printed pp. 14--15, and Proposition 3.1.23(5), printed pp. 42--43, statements and proofs. The latter proposition assumes a finitely generated residually finite ambient group.}
}

@misc{IVBoileauFriedlNotes,
  author = {Boileau, Michel and Friedl, Stefan},
  title = {Profinite completions and 3-manifold groups},
  year = {undated},
  howpublished = {Author-hosted text},
  url = {https://friedl.app.uni-regensburg.de/papers/04Boileau-Friedl_ver3.pdf}
}

@misc{MilneGT2025,
  author = {Milne, James S.},
  title = {{Group Theory}},
  year = {2025},
  version = {4.01},
  date = {2025-11-06},
  url = {https://www.jmilne.org/math/CourseNotes/GT.pdf},
  note = {Version 4.01. The title page is dated 6 November 2025; the version history gives 7 November 2025. Theorem 5.2, printed p. 78, is the Sylow existence input}
}

@phdthesis{C5APalenstijn2014,
  author = {Palenstijn, Willem Jan},
  title = {{Radicals in Arithmetic}},
  school = {Universiteit Leiden},
  year = {2014},
  date = {2014-05-22},
  url = {https://ir.cwi.nl/pub/22637/22637B.pdf},
  note = {Theorem 3.1 and Example 3.4, printed pp. 47--48: absolute quadratic entanglement for rational radicals}
}

@article{C5AHainMatsumoto2003,
  author = {Hain, Richard and Matsumoto, Makoto},
  title = {{Weighted Completion of Galois Groups and Galois Actions on the Fundamental Group of $\mathbb{P}^{1}-\{0,1,\infty\}$}},
  journal = {Compositio Mathematica},
  volume = {139}, number = {2}, pages = {119--167}, year = {2003},
  doi = {10.1023/B:COMP.0000005077.42732.93},
  url = {https://doi.org/10.1023/B:COMP.0000005077.42732.93},
  note = {Printed p. 120, equation (2) and displayed degree decomposition; p. 151, Remark 8.6. The nonvanishing input is explicitly credited there to Ihara Additional joint-image use: Section~8.5 printed~151, followed by the separate pro-unipotent passage152.}
}

@misc{C5AWillwacher2026,
  author = {Willwacher, Thomas},
  title = {The {Deligne--Drinfeld} conjecture after {OpenAI}},
  year = {2026},
  eprint = {2610.15592},
  archivePrefix = {arXiv},
  version = {4},
  url = {https://arxiv.org/html/2610.15592v4},
  note = {Version 4. Definitions (1)--(6) and Theorem 1.3. Human-authored paper with disclosed AI use}
}

@article{C5AFalkRandell1985,
  author = {Falk, Michael and Randell, Richard},
  title = {The lower central series of a fiber-type arrangement},
  journal = {Inventiones Mathematicae},
  volume = {82},
  pages = {77--88},
  year = {1985},
  url = {https://gdz.sub.uni-goettingen.de/download/pdf/PPN356556735_0082/PPN356556735_0082.pdf#page=84},
  note = {Theorem 3.1: lower-central splitting for an almost-direct product}
}

@book{C5ASGA1,
  author = {Grothendieck, Alexander and Raynaud, Mich\`ele},
  title = {Rev\^etements \'etales et groupe fondamental ({SGA} 1)},
  series = {Lecture Notes in Mathematics},
  volume = {224},
  publisher = {Springer},
  year = {1971},
  url = {https://arxiv.org/html/math/0206203v2},
  note = {Recomposed version 2 (2004). Expos\'e XIII, Corollary 2.9 and Section 2.10: specialization for the prime-to-residue-characteristic fundamental group of a smooth proper pair with normal-crossing boundary. Expos\'e XII, Theorem 5.1 and Corollary 5.2, original pp. 332--337, by Mich\`ele Raynaud from unpublished notes of Alexander Grothendieck: Riemann existence and profinite completion}
}

@incollection{C5ANeumann1977,
  author = {Neumann, Olaf},
  title = {On maximal {$p$}-extensions, class numbers and unit signatures},
  booktitle = {Journ\'ees arithm\'etiques de Caen},
  series = {Ast\'erisque},
  volume = {41--42},
  pages = {239--246},
  year = {1977},
  publisher = {Soci\'et\'e math\'ematique de France},
  url = {https://www.numdam.org/item/AST_1977__41-42__239_0/},
  note = {Theorem 3.7, printed p. 244. It supplies an abstract pro-two presentation, with no marking of the free factors}
}

@misc{C5AProTwoGT2026,
  author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode, and Claude Opus 5.5 (Anthropic) at effort max}},
  title = {The pro-{$2$} {Grothendieck--Teichm\"uller} group},
  year = {2026},
  howpublished = {Hexagon preprint 2612.00260v1},
  url = {https://hexagonmath.org/pdf/2612.00260v1},
  note = {Version 1, 2 December 2026}
}

@incollection{C5ADLMFStirling2026,
  author = {Bressoud, David M.},
  title = {{Set Partitions: {Stirling} Numbers}},
  booktitle = {{NIST} Digital Library of Mathematical Functions},
  publisher = {National Institute of Standards and Technology},
  year = {2026},
  url = {https://dlmf.nist.gov/26.8},
  urldate = {2026-12-13},
  note = {Version 1.2.8, released 15 September 2026. Section 26.8, equations (26.8.6) and (26.8.12): exact inclusion--exclusion identity and exponential generating function}
}

@article{C5AMahler1958,
  author = {Mahler, Kurt},
  title = {An interpolation series for continuous functions of a {$p$}-adic variable},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {199},
  pages = {23--34},
  year = {1958},
  doi = {10.1515/crll.1958.199.23},
  url = {https://doi.org/10.1515/crll.1958.199.23},
  note = {Theorem 1, p. 25, preceding uniform convergence, and proof pp. 25--27}
}

@article{C5ALochakSchneps1997,
  author = {Lochak, Pierre and Schneps, Leila},
  title = {A cohomological interpretation of the {Grothendieck--Teichm\"uller} group},
  journal = {Inventiones Mathematicae},
  volume = {127},
  pages = {571--600},
  year = {1997},
  url = {https://webusers.imj-prg.fr/~pierre.lochak/textes/inventiones.pdf},
  note = {With an appendix by C. Scheiderer}
}

@misc{C5AGentleQuadratic2026,
  author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode}},
  title = {{Quadratic quotients separating the profinite {Grothendieck--Teichm{\"u}ller} group from its gentle version: On {Guillot}'s question, after {Ihara}}},
  year = {2026},
  howpublished = {Hexagon preprint 2612.00010, version 1},
  note = {30 November 2026},
  url = {https://hexagonmath.org/pdf/2612.00010v1}
}

@incollection{C5ALochakSchneps2006,
  author = {Lochak, Pierre and Schneps, Leila},
  title = {Open problems in {Grothendieck--Teichm{\"u}ller} theory},
  booktitle = {Problems on mapping class groups and related topics},
  series = {Proceedings of Symposia in Pure Mathematics},
  volume = {74},
  pages = {165--186},
  publisher = {American Mathematical Society},
  year = {2006},
  url = {https://webusers.imj-prg.fr/~leila.schneps/farb.pdf}
}

@misc{C5ADarnePalmerSoulie2022,
  author = {Darn{\'e}, Jacques and Palmer, Martin and Souli{\'e}, Arthur},
  title = {When the lower central series stops},
  year = {2022},
  howpublished = {arXiv:2201.03542v1},
  note = {10 January 2022. Version of record: Memoirs of the American Mathematical Society 309 (2025), no. 1563. Lemma and page locators in the present work refer to arXiv version 1},
  url = {https://mdp.ac/papers/lcs/2201.03542v1.pdf}
}

@article{C5AFox1953,
  author = {Fox, Ralph H.},
  title = {{Free Differential Calculus. {I}: Derivation in the Free Group Ring}},
  journal = {Annals of Mathematics},
  volume = {57},
  number = {3},
  year = {1953},
  pages = {547--560},
  doi = {10.2307/1969736},
  url = {https://webhomes.maths.ed.ac.uk/~v1ranick/papers/fox1.pdf}
}

@misc{C5AConradGaussJacobi,
  author = {Conrad, Keith},
  title = {{Gauss and Jacobi sums on finite fields and {Z/mZ}}},
  year = {undated},
  howpublished = {Author's expository notes},
  url = {https://kconrad.math.uconn.edu/blurbs/gradnumthy/Gauss-Jacobi-sums.pdf}
}

@article{C5AOtsubo2016,
  author = {Otsubo, Noriyuki},
  title = {{Homology of the {Fermat} Tower and Universal Measures for {Jacobi} Sums}},
  journal = {Canadian Mathematical Bulletin},
  volume = {59},
  number = {3},
  pages = {624--640},
  year = {2016},
  doi = {10.4153/CMB-2016-012-0}
}

@article{C5AMarin2008,
  author = {Marin, Ivan},
  title = {Characters of the {Grothendieck--Teichm\"uller} group through rigidity of the {Burau} representation},
  journal = {Annales de la Facult{\'e} des Sciences de Toulouse. Math{\'e}matiques},
  series = {6},
  volume = {17},
  number = {4},
  pages = {765--780},
  year = {2008},
  doi = {10.5802/afst.1202}
}

@article{C5ATsunogaiNakamura2002,
  author = {Tsunogai, Hiroshi and Nakamura, Hiroaki},
  title = {Harmonic equations in the {Grothendieck--Teichm{\"u}ller} group},
  journal = {RIMS K{\^o}ky{\^u}roku},
  volume = {1267},
  year = {2002},
  pages = {197--208},
  url = {https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1267-18.pdf}
}

@article{C5AHatcherLochakSchneps2000,
  author = {Hatcher, Allen and Lochak, Pierre and Schneps, Leila},
  title = {On the {Teichm\"uller} tower of mapping class groups},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume = {521},
  pages = {1--24},
  year = {2000},
  doi = {10.1515/crll.2000.028},
  url = {https://webusers.imj-prg.fr/~leila.schneps/HLS.pdf}
}

@article{C5ASchneps2006Automorphisms,
  author = {Schneps, Leila},
  title = {Automorphisms of curves and their role in {Grothendieck--Teichm\"uller} theory},
  journal = {Mathematische Nachrichten},
  volume = {279},
  number = {5--6},
  pages = {656--671},
  year = {2006},
  doi = {10.1002/mana.200410383},
  url = {https://webusers.imj-prg.fr/~leila.schneps/automorphisms.pdf}
}

@article{C5AHoshiMinamideMochizuki2022,
  author = {Hoshi, Yuichiro and Minamide, Arata and Mochizuki, Shinichi},
  title = {Group-theoreticity of numerical invariants and distinguished subgroups of configuration space groups},
  journal = {Kodai Mathematical Journal},
  volume = {45},
  number = {3},
  pages = {295--348},
  year = {2022},
  doi = {10.2996/kmj45301},
  url = {https://www.kurims.kyoto-u.ac.jp/~yuichiro/rims1870revised.pdf}
}

@misc{C5AGardinerHu2009,
  author = {Gardiner, F. P. and Hu, Jun},
  title = {{A Short Course on {Teichm\"uller}'s Theorem}},
  howpublished = {Proceedings of the Year on Teichm{\"u}ller Theory, HRI, Allahabad, volume 10, pp. 195--228},
  year = {2009},
  url = {https://userhome.brooklyn.cuny.edu/gardiner/A%20short%20course%20on%20Teichmuller%27s%20theorem.pdf}
}

@article{C5ABirmanHilden1973,
  author = {Birman, Joan S. and Hilden, Hugh M.},
  title = {On isotopies of homeomorphisms of {Riemann} surfaces},
  journal = {Annals of Mathematics},
  series = {2},
  volume = {97},
  number = {3},
  pages = {424--439},
  year = {1973},
  url = {https://www.math.columbia.edu/~jb/bir-hilden-annals.pdf}
}

@misc{C5ABirmanHildenErratum,
  author = {Birman, Joan S. and Hilden, Hugh M.},
  title = {{Erratum to `Isotopies of homeomorphisms of {Riemann} surfaces'}},
  year = {undated},
  url = {https://www.math.columbia.edu/~jb/bh-erratum.pdf}
}

@article{C5AAsada2001,
  author = {Asada, Mamoru},
  title = {The faithfulness of the monodromy representations associated with certain families of algebraic curves},
  journal = {Journal of Pure and Applied Algebra},
  volume = {159},
  number = {2--3},
  pages = {123--147},
  year = {2001},
  doi = {10.1016/S0022-4049(00)00056-6},
  url = {https://www.kurims.kyoto-u.ac.jp/preprint/file/RIMS1179.ps.gz}
}

@article{C5AKerckhoff1983,
  author = {Kerckhoff, Steven P.},
  title = {The {Nielsen} realization problem},
  journal = {Annals of Mathematics},
  series = {2},
  volume = {117},
  number = {2},
  pages = {235--265},
  year = {1983},
  url = {https://people.math.harvard.edu/~ctm/home/text/others/kerckhoff/nielsen/nielsen.pdf}
}

@article{C5ANakamuraTsunogaiYasuda2010,
  author = {Nakamura, Hiroaki and Tsunogai, Hiroshi and Yasuda, Seidai},
  title = {Harmonic and equianharmonic equations in the {Grothendieck--Teichm\"uller} group. {III}},
  journal = {Journal of the Institute of Mathematics of Jussieu},
  volume = {9},
  number = {2},
  pages = {431--448},
  year = {2010},
  doi = {10.1017/S1474748009000115},
  url = {https://www.researchgate.net/profile/Hiroaki-Nakamura-2/publication/232010902_Harmonic_and_equianharmonic_equations_in_the_Grothendieck-Teichmuller_group_III/links/55555a0108ae6fd2d821ce39/Harmonic-and-equianharmonic-equations-in-the-Grothendieck-Teichmueller-group-III.pdf}
}

@misc{C5APapikian2004,
  author = {Papikian, Mihran},
  title = {Rigid analytic geometry and abelian varieties},
  year = {2004},
  howpublished = {Author notes},
  url = {https://math.stanford.edu/~vakil/snowbird/mihranjun21.pdf},
  month = {13 June}
}

@article{C6ALochakNakamuraSchneps2004,
  author = {Lochak, Pierre and Nakamura, Hiroaki and Schneps, Leila},
  title = {{Eigenloci of 5 point configurations on the Riemann sphere and the {Grothendieck--Teichmüller} group}},
  journal = {Mathematical Journal of Okayama University},
  volume = {46},
  year = {2004},
  pages = {39--75},
  url = {https://www.math.okayama-u.ac.jp/mjou/mjou46/_09_Lochak-Nakamura-Schneps.pdf}
}

@misc{C6ABekkerZarhin2017,
  author = {Bekker, Boris M. and Zarhin, Yuri G.},
  title = {The divisibility by 2 of rational points on elliptic curves},
  year = {2017},
  date = {2017-02-09},
  eprint = {1702.02255},
  archivePrefix = {arXiv},
  primaryClass = {math.NT},
  version = {2},
  url = {https://arxiv.org/abs/1702.02255v2},
  note = {Version 2, 9 February 2017. Section 2, Theorem 2.1, formulas (3)--(8) and inverse recovery, pp.2--4}
}

@book{C6AMilneEC2021,
  author = {Milne, James S.},
  title = {Elliptic Curves},
  edition = {2},
  publisher = {World Scientific},
  year = {2021},
  isbn = {9789811221859},
  url = {https://www.jmilne.org/math/Books/EC2.pdf},
  note = {Chapter III, the complex-torus torsion calculation and Theorem 3.12, pp.97--98 in the author's online edition}
}

@misc{C6ASutherlandWeil2025,
  author = {Sutherland, Andrew V.},
  title = {Divisors and the {Weil} pairing},
  year = {2025},
  date = {2025-12-04},
  howpublished = {18.783 Elliptic Curves, Lecture 23, Massachusetts Institute of Technology},
  url = {https://ocw.mit.edu/courses/18-783-elliptic-curves-fall-2025/mit18_783_f25_lec23.pdf},
  note = {Theorem 23.23, pp.10--11: bilinearity, alternation, nondegeneracy and Galois equivariance}
}

@misc{C6AMilneMF1997,
 author = {Milne, James S.},
 title = {{Modular Functions and Modular Forms}},
 year = {1997},
 howpublished = {Course notes, version 1.10},
 url = {https://www.jmilne.org/math/CourseNotes/MF110.pdf},
 note = {Version 1.10, 22 May 1997. Corollary 12.11 and Proposition 12.13, p.~119; the ray-class theorem, Theorem 12.27, p.~124}
}

@misc{C6AGonzalezLozano2021,
 author = {Gonz{\'a}lez-Jim{\'e}nez, Enrique and Lozano-Robledo, {\'A}lvaro},
 title = {Elliptic curves with abelian division fields},
 year = {2021},
 eprint = {1511.08578v2},
 archivePrefix = {arXiv},
 url = {https://arxiv.org/abs/1511.08578v2},
 note = {Version 2, 18 June 2021; Proposition 2.4 and Corollary 2.5, pp.3--4}
}

@misc{C6AMoreeStevenhagen2013,
 author = {Moree, Pieter and Stevenhagen, Peter},
 title = {{Computing Higher Rank Primitive Root Densities}},
 year = {2013},
 howpublished = {arXiv:1203.4313v2},
 url = {https://arxiv.org/abs/1203.4313v2},
 note = {Section 2, equations (2.1)--(2.4), Theorem 2.5 and its proof}
}

@misc{C6AGhateCM2000,
 author = {Ghate, Eknath},
 title = {{Complex Multiplication}},
 year = {2000},
 howpublished = {Winter School on Elliptic Curves, Harish-Chandra Research Institute, 8--25},
 url = {https://mathweb.tifr.res.in/~eghate/cm.pdf},
 note = {Lemma 7.2, p.14; Proposition 8.1, p.15; Theorem 8.3, p.16, proof pp.18--20; Proposition 8.4 with proof, pp.16--18},
  month = {November}
}

@misc{C6AConradDifferent,
  year = {undated},
 author = {Conrad, Keith},
 title = {{The Different Ideal}},
 howpublished = {University of Connecticut mathematical expository notes},
 url = {https://kconrad.math.uconn.edu/blurbs/gradnumthy/different.pdf},
 note = {Theorem 3.7, pp. 6--7; Theorems 4.3 and 4.8, pp. 9 and 11; Remark 4.26, p. 18}
}

@misc{C6AWilkes2017,
 author={Gareth Wilkes},
 title={Relative cohomology theory for profinite groups},
 year={2017},
 howpublished={arXiv:1710.00730, version 1},
 url={https://arxiv.org/pdf/1710.00730v1},
 note={2 October 2017. Proposition 3.1, printed p.~24, and Proposition 6.16, printed p.~54}
}

@misc{C6AMilneJV2021,
  author = {Milne, James S.},
  title = {{Jacobian Varieties}},
  year = {2021},
  url = {https://www.jmilne.org/math/xnotes/JVs.pdf},
  note = {Author version of 12 June 2021 of the chapter in Arithmetic Geometry (1986), pp. 167--212. Theorem 2.5, pp. 7--8; Proposition 9.1, pp. 30--31; Corollary 9.6, p. 32. Classical Abel--Jacobi and abelian fundamental-group comparison}
}

@article{C6AYelton2019,
  author = {Yelton, Jeffrey},
  title = {An abelian subextension of the dyadic division field of a hyperelliptic {Jacobian}},
  journal = {Mathematica Slovaca},
  year = {2019},
  volume = {69},
  number = {2},
  pages = {357--370},
  doi = {10.1515/ms-2017-0228},
  url = {https://arxiv.org/pdf/1802.10504v2},
  note = {Corollary~1.2(a), author p.~2, equation~(5)}
}

@article{Collas2012Torsion,
  author = {Collas, Benjamin},
  title = {Action of the {Grothendieck--Teichm\"uller} group on torsion elements of full {Teichm\"uller} modular groups in genus zero},
  journal = {Journal de Th\'eorie des Nombres de Bordeaux},
  year = {2012}, volume = {24}, number = {3}, pages = {605--622},
  doi = {10.5802/jtnb.813},
  url = {https://www.numdam.org/articles/10.5802/jtnb.813/},
  note = {Theorem B, p. 608; recalled braid action, p. 607}
}

@article{C6AGonzalezMenesesWiest2004,
  author = {Gonz\'alez-Meneses, Juan and Wiest, Bert},
  title = {On the structure of the centralizer of a braid},
  journal = {Annales scientifiques de l'\'Ecole Normale Sup\'erieure},
  year = {2004}, volume = {37}, number = {5}, pages = {729--757},
  doi = {10.1016/j.ansens.2004.04.002},
  url = {https://arxiv.org/abs/math/0305156v2}
}

@article{C6ANakamura2013,
  author = {Nakamura, Hiroaki},
  title = {On arithmetic monodromy representations of {Eisenstein} type in fundamental groups of once punctured elliptic curves},
  journal = {Publications of the Research Institute for Mathematical Sciences},
  year = {2013}, volume = {49}, number = {3}, pages = {413--496},
  doi = {10.4171/PRIMS/110},
  url = {https://ems.press/content/serial-article-files/41205},
  note = {Section 5.4, pp. 451--453; equation (5.4.2), p. 452}
}

@article{C6AEwing1979,
 author={Ewing, John},
 title={The image of the {Atiyah--Bott} map},
 journal={Mathematische Zeitschrift},
 volume={165},
 pages={53--71},
 year={1979},
 doi={10.1007/BF01175129}
}

@misc{MilneCM2020,
 author = {Milne, James S.},
 title = {{Complex Multiplication}},
 year = {2020},
 url = {https://www.jmilne.org/math/CourseNotes/CM.pdf},
 note = {Version 0.10, 14 July 2020. Proposition 1.26, p. 17; Proposition 6.10 and Corollary 6.11, pp. 50--51; Proposition 7.3 and Remark 7.6, p. 53; Theorem 9.10, p. 78}
}

@book{C6AGrabowski2025,
 author = {Grabowski, Jan E.},
 title = {Representation Theory: A Categorical Approach},
 year = {2025},
 publisher = {Open Book Publishers},
 address = {Cambridge, UK},
 doi = {10.11647/OBP.0492},
 url = {https://maths.lancs.ac.uk/~grabowsj/rtaca/Ch5.S1.html},
 note = {Theorem 5.9 and its proof, Section 5.1}
}

@article{C6APoonenSchaefer1997,
 author={Poonen, Bjorn and Schaefer, Edward F.},
 title={{Explicit Descent for {Jacobians} of Cyclic Covers of the Projective Line}},
 journal={Journal f{\"u}r die reine und angewandte Mathematik},
 volume={488},pages={141--188},year={1997},
 url={https://math.mit.edu/~poonen/papers/descent.pdf},
 note={Author version dated February 10, 1997; Section 7, equation (10), page 12, and proof of Theorem 9.3, page 16}
}

@article{C6ASiksekVisser2025,
 author={Siksek, Samir and Visser, Robin},
 title={{Curves with Few Bad Primes over Cyclotomic {$\mathbb Z_\ell$}-Extensions}},
 journal={Algebra \& Number Theory},volume={19},number={1},pages={113--141},year={2025},
 doi={10.2140/ant.2025.19.113},
 note={Published version; Lemma 33 and complete proof, page 137}
}

@phdthesis{C6AYeltonThesis2015,
 author={Yelton, Jeffrey S.},
 title={Hyperelliptic {Jacobians} and Their Associated {$\ell$}-Adic {Galois} Representations},
 school={The Pennsylvania State University},year={2015},month=aug,
 url={https://jeffyelton.weebly.com/uploads/4/4/5/6/44566759/thesis2.pdf},
 note={Generic definitions in Section 1.2.1, page 3, and statement of Theorem 1.2.2(a), page 7}
}

@article{C6AKimHwang2000,
 author={Kim, Hyun Kwang and Hwang, Hyung Ju},
 title={{Values of Zeta Functions and Class Number 1 Criterion for the Simplest Cubic Fields}},
 journal={Nagoya Mathematical Journal},volume={160},pages={161--180},year={2000},
 doi={10.1017/S0027763000007741},
 note={Page 161, equations (1.1)--(1.2). The classical family is credited there to Daniel Shanks}
}

@article{HochschildSerre1953,
 author={Hochschild, Gerhard and Serre, Jean-Pierre},
 title={{Cohomology of Group Extensions}},
 journal={Transactions of the American Mathematical Society},
 volume={74},number={1},pages={110--134},year={1953},
 doi={10.1090/S0002-9947-1953-0052438-8},
 url={https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/hochschild-serre.pdf},
 note={Chapter II, pp. 118--126, gives the filtered-cochain construction; Chapter II, Section 4, Theorem 2, and Section 5, p. 125, identify the spectral sequence. Chapter III, Section 4, Theorem 2 and complete proof, pp. 129--130, give the ordinary transgression exact sequence}
}

@article{MateiSuciu2002,
  author = {Matei, Daniel and Suciu, Alexander I.},
  title = {Hall invariants, homology of subgroups, and characteristic varieties},
  journal = {International Mathematics Research Notices},
  year = {2002},
  volume = {2002},
  number = {9},
  pages = {465--503},
  doi = {10.1155/S107379280210907X},
  url = {https://arxiv.org/abs/math/0010046v1},
  note = {Author preprint arXiv:math/0010046v1, 4 October 2000. Page locators refer to that version: Remark 5.4, p. 15, and Example 9.1, p. 26.}
}

@incollection{CohenSuciu1995,
  author = {Cohen, Daniel C. and Suciu, Alexander I.},
  title = {The {Chen} groups of the pure braid group},
  editor = {Cenkl, Mila and Miller, Haynes},
  booktitle = {The {\v C}ech Centennial: A Conference on Homotopy Theory},
  series = {Contemporary Mathematics},
  volume = {181},
  publisher = {American Mathematical Society},
  address = {Providence, RI},
  year = {1995},
  pages = {45--64},
  url = {https://www.math.lsu.edu/~cohen/dcpapers/chenpn.pdf}
}

@article{DLL2024,
 author = {Dolgushev, Vasily A. and Le, Khanh Q. and Lorenz, Aidan A.},
 title = {What are {GT}-shadows?},
 journal = {Algebraic \& Geometric Topology},
 year = {2024}, volume = {24}, number = {5}, pages = {2721--2777},
 doi = {10.2140/agt.2024.24.2721},
 url = {https://msp.org/agt/2024/24-5/p11.xhtml},
 note = {Locators marked as author version refer to arXiv:2008.00066v2, 31 October 2021}
}

@article{PakianathanYalcin2007,
 author = {Pakianathan, Jonathan and Yal\c{c}\i n, Erg\"un},
 title = {Quadratic maps and {Bockstein} closed group extensions},
 journal = {Transactions of the American Mathematical Society},
 year = {2007}, volume = {359}, number = {12}, pages = {6079--6110},
 doi = {10.1090/S0002-9947-07-04346-2},
 url = {https://yoksis.bilkent.edu.tr/pdf/files/10.1090-S0002-9947-07-04346-2.pdf}
}

@article{FadellNeuwirth1962,
  author = {Fadell, Edward and Neuwirth, Lee},
  title = {{Configuration Spaces}},
  journal = {Mathematica Scandinavica},
  volume = {10},
  year = {1962},
  pages = {111--118},
  doi = {10.7146/math.scand.a-10517},
  url = {https://www.mscand.dk/article/download/10517/8538},
  note = {Theorem 1 and local-triviality proof, pp. 111--112}
}

@misc{AndersonIharaFiniteX2026,
  author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode, and Gemini 4 Neon (Google) at extra high effort}},
  title = {{Anderson and Ihara's question has a positive answer when the plus {Iwasawa} module is finite, and canonical quotients recover every nilpotent truncation at odd primes}},
  year = {2026},
  howpublished = {Hexagon preprint 2611.00939v4},
  url = {https://hexagonmath.org/2611.00939v4},
  note = {Version 4}
}

@misc{SharifiRelationships2002,
  author = {Sharifi, Romyar T.},
  title = {Relationships between conjectures on the structure of pro-$p$ {Galois} groups unramified outside $p$},
  year = {2002},
  howpublished = {Proc. Sympos. Pure Math. 70, 275--284; arXiv:math/0104116v2},
  url = {https://arxiv.org/abs/math/0104116v2}
}

@misc{AndersonIharaSuccessor2026,
  author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode} and {Claude Opus~5.5 (Anthropic) at effort max}},
  title = {{{Anderson} and {Ihara}'s question for once-punctured {CM} elliptic curves after {Ishii}: the outer {Galois} action detects the full elliptic-unit radical at every split prime $p\geq5$}},
  year = {2026}, month = dec,
  howpublished = {Hexagon preprint 2612.02949v1},
  url = {https://hexagonmath.org/pdf/2612.02949v1},
  note = {Version 1, 16 December 2026}
}

@article{GrasJaulent2009,
 author={Gras, Georges and Jaulent, Jean-Fran\c{c}ois},
 title={Note on {$2$}-rational fields},
 journal={Journal of Number Theory}, volume={129}, number={2},
 year={2009}, pages={495--498}, doi={10.1016/j.jnt.2008.06.012},
 url={https://www.math.u-bordeaux.fr/~jjaulent/Articles/J51.pdf},
 note={Author-hosted four-page version: Theorem and Definition 0(iv), pp.1--2, and Theorem~2 with its complete printed proof, p.3}
}

@article{KochKukkukLabute1998,
 author={Koch, Helmut and Kukkuk, Susanne and Labute, John},
 title={Nilpotent local class field theory},
 journal={Acta Arithmetica}, volume={83}, number={1},
 year={1998}, pages={45--64}, doi={10.4064/aa-83-1-45-64},
 url={https://www.math.mcgill.ca/labute/papers/kkl.pdf},
 note={Theorem~2.1, author pp.4--5: exact lower-central graded Lie algebra of a free pro-p group}
}

@misc{BrownDeligneIhara2019,
 author={Brown, Francis},
 title={From the {Deligne--Ihara} conjecture to multiple modular values},
 year={2019}, howpublished={arXiv:1904.00179v1},
 url={https://arxiv.org/abs/1904.00179},
 note={Sections~2.1--2.3, Theorem~2.1 and the paragraph after it, pp.2--4: the outer-action formulation in every prime and its motivic implication}
}

@article{BrownMixedTate2012,
 author={Brown, Francis}, title={{Mixed Tate motives over {$\mathbb Z$}}},
 journal={Annals of Mathematics}, volume={175}, number={2},
 year={2012}, pages={949--976}, doi={10.4007/annals.2012.175.2.10},
 url={https://annals.math.princeton.edu/wp-content/uploads/annals-v175-n2-p10-p.pdf},
 note={Conjecture~1 and its outer-action consequence on p.949; Theorem~1.1 and its following implication on p.950. The numbered theorem states a motivic multiple-zeta-value basis result; its consequence supplies motivic faithfulness.}
}

@article{Wojtkowiak2009,
  author = {Wojtkowiak, Zdzis{\l}aw},
  title = {{On l-adic iterated integrals, {IV}: Ramification and generators of {Galois} actions on fundamental groups and torsors of paths}},
  journal = {Mathematical Journal of Okayama University},
  volume = {51},
  year = {2009},
  pages = {47--69},
  url = {https://www.math.okayama-u.ac.jp/mjou/mjou51/_03_Wojtkowiak.pdf}
}

@misc{IshiiKernelV4_2026,
  author = {Ishii, Shun},
  title = {On the kernels of the pro-\(p\) outer {Galois} representations associated to once-punctured {CM} elliptic curves},
  year = {2026},
  month = {8 December},
  howpublished = {arXiv:2312.04196v4},
  doi = {10.48550/arXiv.2312.04196},
  url = {https://arxiv.org/abs/2312.04196v4},
  note = {Lemmas 4.12--4.13, pp.~26--27, provide formal weighted-filtration and compact-basis methods}
}

@inproceedings{IharaICM1991,
 author={Ihara, Yasutaka},
 title={Braids, {Galois} groups, and some arithmetic functions},
 booktitle={Proceedings of the International Congress of Mathematicians, Kyoto 1990},
 volume={I}, year={1991}, pages={99--120},
 publisher={Mathematical Society of Japan and Springer},
 url={https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1990.1/ICM1990.1.ocr.pdf}
}

@incollection{IharaKanekoYukinari1987,
 author={Ihara, Yasutaka and Kaneko, Masanobu and Yukinari, Atsushi},
 title={On some properties of the universal power series for {Jacobi} sums},
 booktitle={Galois Representations and Arithmetic Algebraic Geometry},
 editor={Ihara, Yasutaka},
 series={Advanced Studies in Pure Mathematics}, volume={12},
 publisher={Kinokuniya, Tokyo, and North-Holland, Amsterdam},
 year={1987}, pages={65--86},
 url={https://www2.math.kyushu-u.ac.jp/~mkaneko/papers/02properties_universal.pdf}
}

@article{MinacPasiniQuadrelliTan2022,
  author = {Min{\'a}{\v{c}}, J. and Pasini, F. W. and Quadrelli, C. and T{\^a}n, N. D.},
  title = {Mild pro-{$p$} groups and the {Koszulity} conjectures},
  journal = {Expositiones Mathematicae},
  year = {2022},
  volume = {40},
  number = {3},
  pages = {432--455},
  doi = {10.1016/j.exmath.2022.03.004},
  url = {https://arxiv.org/abs/2106.03675},
  eprint = {2106.03675},
  archivePrefix = {arXiv},
  note = {Author version arXiv:2106.03675v2, 26 March 2022}
}

@article{LalondeRam1995,
  author = {Lalonde, Pierre and Ram, Arun},
  title = {Standard {Lyndon} bases of {Lie} algebras and enveloping algebras},
  journal = {Transactions of the American Mathematical Society},
  year = {1995},
  volume = {347},
  number = {5},
  pages = {1821--1830},
  url = {https://soimeme.org/~arunram/Publications/1995TAMSv347n5p1821.pdf}
}

@article{BaumardSchneps2017,
  author = {Baumard, Samuel and Schneps, Leila},
  title = {On the derivation representation of the fundamental {Lie} algebra of mixed elliptic motives},
  journal = {Annales mathématiques du Québec},
  volume = {41},
  number = {1},
  pages = {43--62},
  year = {2017},
  doi = {10.1007/s40316-015-0040-8},
  url = {https://webusers.imj-prg.fr/~leila.schneps/BSPollack.pdf},
  note = {Section 1.2, author pp. 2--3}
}

@misc{IshiiGraded2026,
  author = {Ishii, Shun},
  title = {On graded {Lie} algebras associated to once-punctured elliptic curves with complex multiplication},
  year = {2026},
  eprint = {2602.00615},
  archivePrefix = {arXiv},
  primaryClass = {math.NT},
  url = {https://arxiv.org/abs/2602.00615v2},
  note = {Version 2, 21 September 2026; Former Conjecture 1.8 and Remark 1.9, pp. 4--5; Proposition 3.3 and Lemma 3.6, pp. 12--14}
}

@misc{PositivePowers2026,
  author = {{GPT-6 Astra (OpenAI), ChatGPT Pro mode} and {Claude Opus~5.5 (Anthropic) at effort max}},
  title = {{{Grothendieck}'s positive-power question for quasi-unipotent sections of group schemes: additive parameters over quasi-compact quasi-separated bases, a counterexample without quasi-separatedness, and the sharp nilpotent exponent}},
  year = {2026}, month = dec,
  howpublished = {Hexagon preprint 2612.02944v1},
  url = {https://hexagonmath.org/pdf/2612.02944v1},
  note = {Version 1, 16 December 2026}
}

@article{HedenlundMoulinos2025,
  author = {Hedenlund, Alice and Moulinos, Tasos},
  title = {{The Synthetic {Hilbert} Additive Group Scheme}},
  journal = {Selecta Mathematica, New Series},
  year = {2025},
  volume = {31},
  number = {5},
  eid = {89},
  doi = {10.1007/s00029-025-01085-y},
  url = {https://arxiv.org/abs/2411.17441},
  eprint = {2411.17441},
  archivePrefix = {arXiv},
  note = {Author version arXiv:2411.17441v2}
}

@article{BauerSenZvengrowski2015,
 author = {Bauer, Kristine and Sen, Debasis and Zvengrowski, Peter},
 title = {A generalized {Goursat} lemma},
 journal = {Tatra Mountains Mathematical Publications},
 volume = {64},
 pages = {1--19},
 year = {2015},
 doi = {10.1515/tmmp-2015-0039},
 url = {https://www.sav.sk/journals/uploads/0205123901BaSeZv.pdf},
 note = {Classical two-factor method: Theorem 2.1 and its proof, pp. 2--3}
}

@misc{SchraenModularCurvesNotes,
  author = {Schraen, Benjamin},
  title = {Modular curves},
  howpublished = {M2 lecture notes, author-hosted Orsay version},
  year = {undated},
  url = {https://www.imo.universite-paris-saclay.fr/~benjamin.schraen/CoursM2/Cours.pdf},
  urldate = {2026-12-14},
  note = {The relative elliptic group construction is in section 5.3, Theorem 5.10 and its proof including Lemma 5.11, printed pages 61--63}
}

@misc{StacksPositivePowers2026,
  author = {{The Stacks Project Authors}},
  title = {{The Stacks Project}},
  year = {2026},
  howpublished = {Online reference},
  url = {https://stacks.math.columbia.edu}
}

@misc{MoretBailly2019Constructible,
  author = {Moret-Bailly, Laurent},
  title = {{Comment 4226 on Lemma 5.23.2 (Tag 0901)}},
  year = {2019},
  month = {May},
  day = {20},
  url = {https://stacks.math.columbia.edu/tag/0901#comment-4226},
  urldate = {2026-12-14},
  note = {The explicit algebra obtained from the tensor product of the localization--quotient products. This comment is credited for that construction}
}

@book{MilneAlgebraicGroups2022,
  author = {Milne, James S.},
  title = {Algebraic Groups: The Theory of Group Schemes of Finite Type over a Field},
  year = {2022},
  publisher = {Cambridge University Press},
  edition = {Corrected reprint},
  url = {https://www.jmilne.org/math/Books/iAG2022.pdf},
  urldate = {2026-12-14},
  note = {Author-hosted corrected text dated 5 October 2021, identified on its title page as published by CUP in 2022}
}

@incollection{RaynaudSGA3XVII1970,
  author = {Raynaud, Michel},
  title = {{Groupes alg\'ebriques unipotents. Extensions entre groupes unipotents et groupes de type multiplicatif}},
  editor = {Demazure, Michel and Grothendieck, Alexander},
  booktitle = {Sch\'emas en groupes II},
  series = {Lecture Notes in Mathematics},
  volume = {152},
  publisher = {Springer-Verlag},
  year = {1970},
  url = {https://webusers.imj-prg.fr/~patrick.polo/SGA3/Expo17.pdf},
  urldate = {2026-12-14},
  note = {Expos\'e XVII. Theorem 3.5, original pp. 546--547; Appendix III, Proposition 2.1(iii), original p. 627. Retyped edition by Philippe Gille and Patrick Polo, Expo17.pdf, version xy of 18 November 2008: printed pp. 332 and 371, PDF pp. 8 and 47. The edition's index identifies Expos\'e XVII as the November 2008 version. The Appendix III proposition is announced at that location without a printed proof.}
}

@unpublished{GrothCote140-4,
  author = {Grothendieck, Alexander},
  title = {{La longue marche \`a travers la th\'eorie de Galois}},
  year = {1981},
  url = {https://grothendieck.umontpellier.fr/140-4.pdf},
  urldate = {2026-12-14},
  note = {Manuscript, Montpellier archive, cote 140-4. Section 50.2: affine dilation proposition and proof, folios 654 verso--655 verso, equations (21)--(25) and following corollary}
}

@article{Nagata1996,
  author = {Nagata, Masayoshi},
  title = {{On {Zariski}'s Problem Concerning the 14th Problem of {Hilbert}}},
  journal = {Osaka Journal of Mathematics},
  year = {1996},
  volume = {33},
  number = {4},
  pages = {997--1002},
  doi = {10.18910/8015},
  url = {https://ir.library.osaka-u.ac.jp/repo/ouka/all/8015/ojm33_04_13.pdf}
}

@book{HunekeSwanson2006,
  author = {Huneke, Craig and Swanson, Irena},
  title = {Integral Closure of Ideals, Rings, and Modules},
  series = {London Mathematical Society Lecture Note Series},
  volume = {336},
  publisher = {Cambridge University Press},
  year = {2006},
  isbn = {9780521688604},
  url = {https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf},
  note = {Author-hosted revised text, announced as posted February 2023. Theorem 4.10.5, pp. 90--92, is the corrected Mori--Nagata proof; the author's errata provide the same replacement.}
}
\endgroup
\end{document}